\documentclass[11pt,a4paper,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[width=157mm,height=239mm,top=28mm,left=15mm,marginparwidth=33mm,marginparsep=4mm,headheight=23pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo}
\usepackage[scaled=.90]{helvet}

\usepackage{microtype,booktabs,tabularx,array,longtable,xcolor,fancyhdr,titlesec}
\usepackage{enumitem,caption,tikz,xurl,mathtools}
\usetikzlibrary{arrows.meta,calc,decorations.markings,decorations.pathreplacing,positioning,patterns,shapes.geometric,fit,backgrounds,intersections}
\usepackage{imakeidx}
\newcommand{\booktitle}{Two New Methods in Unimodal Dynamics}
\newcommand{\bookapplications}{Universality, Rigidity and Monotonicity of Entropy}
\usepackage[unicode,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  bookmarksopen=true,bookmarksopenlevel=0,bookmarksnumbered=true,
  pdflang={en},pdfauthor={Daniel Smania},pdftitle={\booktitle},
  pdfkeywords={unimodal maps, renormalization, universality, rigidity, entropy, quadratic differentials, Lean},pdfsubject={With Applications to \bookapplications}]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{142F42}
\definecolor{sea}{HTML}{01695F}
\definecolor{pine}{HTML}{07464D}
\definecolor{copper}{HTML}{A84B21}
\definecolor{orchid}{HTML}{694985}
\definecolor{lagoon}{HTML}{0A8982}
\definecolor{mint}{HTML}{83E4D1}
\definecolor{apricot}{HTML}{FFBC81}
\definecolor{haze}{HTML}{E8F4F2}
\definecolor{paper}{HTML}{FFFAF0}
\definecolor{slate}{HTML}{4A6275}
\definecolor{rulegray}{HTML}{B7CED1}
\newcommand{\repositoryowner}{SmaniaD}
\newcommand{\repositoryname}{renormalization}
\newcommand{\repositorybranch}{main}
\newcommand{\repositoryaddress}{github.com/\repositoryowner/\repositoryname}
\newcommand{\repositoryurl}{https://\repositoryaddress}
\newcommand{\repositorylink}[1]{\href{\repositoryurl/tree/\repositorybranch}{#1}}
\newcommand{\leanroot}{\repositoryurl/blob/\repositorybranch/lean/}

\newcommand{\resultsource}[5]{%
  \expandafter\def\csname result@#1\endcsname{%
    \href{\repositoryurl/blob/\repositorybranch/#2\#L#3}{\color{sea}Statement}\par
    \href{\repositoryurl/blob/\repositorybranch/#4\#L#5}{\color{sea}Proof}}}
\newcommand{\resultlinks}[1]{%
  \leavevmode\hypertarget{summary.#1}{}%
  \marginpar{\raggedright\sffamily\scriptsize\baselineskip=9pt
    \href{\repositoryurl/blob/\repositorybranch/doc/blueprint.pdf}{\bfseries\color{sea}Blueprint}\par
    \csname result@#1\endcsname}%
  \ignorespaces}
\newcommand{\resulttitle}[2]{%
  \href{\repositoryurl/blob/\repositorybranch/doc/blueprint.pdf}{\textcolor{sea}{#2}}}
\newcommand{\resultrow}[2]{%
  \hypertarget{summary.#1}{}\resulttitle{#1}{#2}}
\IfFileExists{resultlinks.tex}{
\resultsource{norm}{lean/mapping/Universality/NormStatements.lean}{114}{lean/mapping/Universality/NormStatementProofs.lean}{99}
\resultsource{transfer}{lean/mapping/Universality/NormStatements.lean}{203}{lean/mapping/Universality/NormStatementProofs.lean}{176}
\resultsource{folding}{lean/mapping/Universality/NormStatements.lean}{215}{lean/mapping/Universality/NormStatementProofs.lean}{219}
\resultsource{compositions}{lean/mapping/Universality/NormStatements.lean}{268}{lean/mapping/Universality/NormStatementProofs.lean}{247}
\resultsource{seven}{lean/mapping/Universality/NormStatements.lean}{360}{lean/mapping/Universality/NormStatementProofs.lean}{342}
\resultsource{reflection}{lean/mapping/Universality/NormStatements.lean}{384}{lean/mapping/Universality/NormStatementProofs.lean}{348}
\resultsource{inverseSign}{lean/mapping/Universality/StartingStatements.lean}{92}{lean/mapping/Universality/StartingStatementProofs.lean}{42}
\resultsource{heredity}{lean/mapping/Universality/StartingStatements.lean}{126}{lean/mapping/Universality/StartingStatementProofs.lean}{61}
\resultsource{expandingDirection}{lean/mapping/Universality/StartingStatements.lean}{156}{lean/mapping/Universality/StartingStatementProofs.lean}{92}
\resultsource{deepLevels}{lean/mapping/Universality/StartingStatements.lean}{184}{lean/mapping/Universality/StartingStatementProofs.lean}{187}
\resultsource{positive}{lean/mapping/Universality/ThurstonStatements.lean}{49}{lean/mapping/Universality/ThurstonStatementProofs.lean}{26}
\resultsource{entropy}{lean/mapping/Universality/ThurstonStatements.lean}{67}{lean/mapping/Universality/ThurstonStatementProofs.lean}{34}
\resultsource{thurston}{lean/mapping/Universality/ThurstonStatements.lean}{189}{lean/mapping/Universality/ThurstonStatementProofs.lean}{112}
\resultsource{A}{lean/mapping/Universality/RenormalizationStatements.lean}{177}{lean/mapping/Universality/StatementProofs.lean}{38}
\resultsource{marked}{lean/mapping/Universality/RenormalizationStatements.lean}{264}{lean/mapping/Universality/StatementProofs.lean}{41}
\resultsource{B}{lean/mapping/Universality/RenormalizationStatements.lean}{285}{lean/mapping/Universality/StatementProofs.lean}{44}
\resultsource{C}{lean/mapping/Universality/RenormalizationStatements.lean}{353}{lean/mapping/Universality/StatementProofs.lean}{47}
\resultsource{D}{lean/mapping/Universality/RenormalizationStatements.lean}{437}{lean/mapping/Universality/StatementProofs.lean}{51}
\resultsource{E}{lean/mapping/Universality/RenormalizationStatements.lean}{463}{lean/mapping/Universality/StatementProofs.lean}{55}
\resultsource{F}{lean/mapping/Universality/RenormalizationStatements.lean}{513}{lean/mapping/Universality/StatementProofs.lean}{59}
\resultsource{G}{lean/mapping/Universality/RenormalizationStatements.lean}{524}{lean/mapping/Universality/StatementProofs.lean}{63}
\resultsource{H}{lean/mapping/Universality/RenormalizationStatements.lean}{569}{lean/mapping/Universality/StatementProofs.lean}{66}
\resultsource{I}{lean/mapping/Universality/RenormalizationStatements.lean}{586}{lean/mapping/Universality/StatementProofs.lean}{70}
\resultsource{J}{lean/mapping/Universality/RenormalizationStatements.lean}{680}{lean/mapping/Universality/StatementProofs.lean}{74}
\resultsource{K}{lean/mapping/Universality/RenormalizationStatements.lean}{722}{lean/mapping/Universality/StatementProofs.lean}{78}
\resultsource{smooth}{lean/mapping/Universality/RenormalizationStatements.lean}{747}{lean/mapping/Universality/StatementProofs.lean}{82}
\resultsource{analytic}{lean/mapping/Universality/RenormalizationStatements.lean}{899}{lean/mapping/Universality/StatementProofs.lean}{86}
\resultsource{moving}{lean/mapping/Universality/PullbackStatements.lean}{54}{lean/mapping/Universality/PullbackStatementProofs.lean}{41}
\resultsource{decay}{lean/mapping/Universality/PullbackStatements.lean}{64}{lean/mapping/Universality/PullbackStatementProofs.lean}{53}
\resultsource{affine}{lean/mapping/Universality/PullbackStatements.lean}{94}{lean/mapping/Universality/PullbackStatementProofs.lean}{68}
\resultsource{perturbations}{lean/mapping/Universality/PullbackStatements.lean}{205}{lean/mapping/Universality/PullbackStatementProofs.lean}{147}
\resultsource{terminal}{lean/mapping/Universality/PullbackStatements.lean}{236}{lean/mapping/Universality/PullbackStatementProofs.lean}{167}
\resultsource{maximum}{lean/mapping/Universality/PullbackStatements.lean}{306}{lean/mapping/Universality/PullbackStatementProofs.lean}{231}
\resultsource{pullback}{lean/mapping/Universality/PullbackStatements.lean}{331}{lean/mapping/Universality/PullbackStatementProofs.lean}{247}
}{}
\IfFileExists{indexes.tex}{

}{}

\renewcommand{\chaptermark}[1]{\markboth{\thechapter\quad #1}{}}
\renewcommand{\sectionmark}[1]{}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\sffamily\small\bfseries\color{ink}\thepage}\renewcommand{\headrulewidth}{0pt}}
\titleformat{\chapter}[display]{\raggedright\color{ink}}
  {\sffamily\bfseries\color{copper}\small\MakeUppercase{\chaptername}\enspace\thechapter\quad
  \textcolor{rulegray}{\titlerule[.5pt]}}{10pt}{\fontsize{25}{29}\selectfont\bfseries}
\titleformat{name=\chapter,numberless}[block]{\raggedright\color{ink}\fontsize{25}{29}\selectfont\bfseries}{}{0pt}{}
\titlespacing*{\chapter}{0pt}{-14pt}{15pt}
\titleformat{\section}{\sffamily\Large\bfseries\raggedright\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\sffamily\large\bfseries\raggedright\color{sea}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt minus 2pt}{4pt}
\newtheoremstyle{result}{7pt}{5pt}{\itshape}{}{\sffamily\bfseries\color{sea}}{.}{.45em}{}
\newtheoremstyle{comment}{7pt}{5pt}{}{}{\sffamily\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}
\newtheorem*{historytheorem}{Theorem}

\newtheorem{normtheorem}{Theorem}[chapter]

\newtheorem{normlemma}[normtheorem]{Lemma}
\newtheorem{normproposition}[normtheorem]{Proposition}
\newcommand{\abstractnorm}{\mathfrak N}
\newcommand{\stripQ}{\mathsf Q}
\newcommand{\tot}{\mathcal S}
\newcommand{\Bnd}{\mathcal B}
\newcommand{\Hcal}{\mathcal H}
\newcommand{\Vcal}{\mathcal V}
\newcommand{\bigloss}{\mathcal L}
\newcommand{\normlead}[1]{\par\smallskip\noindent\emph{#1}\quad}
\theoremstyle{comment}
\newtheorem{normremark}[normtheorem]{Remark}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{historyremark}{Remark}
\newtheorem{example}[theorem]{Example}

\setlist{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=*}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\setlist[itemize,1]{label=\textcolor{sea}{\textbullet}}
\allowdisplaybreaks[2]

\newcommand{\sourcenote}[1]{\leavevmode%
  \marginpar{\raggedright\sffamily\scriptsize\color{slate}#1}}
\indexsetup{othercode={\raggedcolumns\let\booksubitem\subitem\renewcommand{\subitem}{\endgraf\nobreak\booksubitem}}}
\makeindex[name=symbols,title=Index of symbols,intoc,columns=3,options=-r]
\makeindex[name=authors,title=Index of authors,intoc,columns=2,options=-r]
\makeindex[name=subject,title=Subject index,intoc,columns=2,options=-r]
\newcommand{\dfn}[2][]{\textbf{#2}%
  \if\relax\detokenize{#1}\relax\index[subject]{#2|textbf}\else\index[subject]{#1|textbf}\fi}
\newcommand{\isym}[2]{\index[symbols]{#1@$#2$}}
\newcommand{\isymdef}[2]{\index[symbols]{#1@$#2$|textbf}}
\makeatletter
\newcommand{\citeauthors}[2]{\@namedef{book@authors@#1}{#2}}
\newcommand{\ia}[1]{\index[authors]{#1}}
\expandafter\let\expandafter\book@cite\csname cite \endcsname
\RenewDocumentCommand{\cite}{o m}{%
  \@for\book@key:=#2\do{\@ifundefined{book@authors@\book@key}{}{\@nameuse{book@authors@\book@key}}}%
  \IfNoValueTF{#1}{\book@cite{#2}}{\book@cite[#1]{#2}}}
\makeatother
\citeauthors{bird}{\ia{Bird, R. S.}}
\citeauthors{bieberbach}{\ia{Bieberbach, L.}}
\citeauthors{duren}{\ia{Duren, P. L.}}
\citeauthors{gardinersullivan}{\ia{Gardiner, F. P.}\ia{Sullivan, D. P.}}
\citeauthors{gronwall}{\ia{Gronwall, T. H.}}
\citeauthors{reimann}{\ia{Reimann, H. M.}}
\citeauthors{rudin}{\ia{Rudin, W.}}
\citeauthors{Singer}{\ia{Singer, D.}}
\citeauthors{Mane}{\ia{Mane, R.@Ma\~n\'e, R.}}
\citeauthors{Mis}{\ia{Misiurewicz, M.}}
\citeauthors{MT}{\ia{Milnor, J.}\ia{Thurston, W.}}
\citeauthors{MSz}{\ia{Misiurewicz, M.}\ia{Szlenk, W.}}
\citeauthors{Ts}{\ia{Tsujii, M.}}
\citeauthors{LSvS}{\ia{Levin, G.}\ia{Shen, W.}\ia{van Strien, S.}}
\citeauthors{BR}{\ia{Benedicks, M.}\ia{Rodrigues, A.}}
\citeauthors{dMvS}{\ia{de Melo, W.}\ia{van Strien, S.}}
\citeauthors{Su}{\ia{Sullivan, D. P.}}
\citeauthors{McM}{\ia{McMullen, C. T.}}
\citeauthors{GS}{\ia{Graczyk, J.}\ia{Swiatek, G.@\'Swi\k{a}tek, G.}}
\citeauthors{Lyu}{\ia{Lyubich, M.}}
\citeauthors{Ly}{\ia{Lyubich, M.}}
\citeauthors{LyuRS}{\ia{Lyubich, M.}}
\citeauthors{SmH}{\ia{Smania, D.}}
\citeauthors{SmInf}{\ia{Smania, D.}}
\citeauthors{MP}{\ia{de Melo, W.}\ia{Pinto, A. A.}}
\citeauthors{AL}{\ia{Avila, A.}\ia{Lyubich, M.}}
\citeauthors{GY}{\ia{Gorbovickis, I.}\ia{Yampolsky, M.}}
\citeauthors{dFdMP}{\ia{de Faria, E.}\ia{de Melo, W.}\ia{Pinto, A. A.}}
\citeauthors{ALdM}{\ia{Avila, A.}\ia{Lyubich, M.}\ia{de Melo, W.}}
\citeauthors{SmSol}{\ia{Smania, D.}}
\citeauthors{Martens}{\ia{Martens, M.}}
\citeauthors{BEK}{\ia{Buff, X.}\ia{Epstein, A. L.}\ia{Koch, S.}}
\citeauthors{CS}{\ia{Cruz, J.}\ia{Smania, D.}}
\citeauthors{SmaniaComplex}{\ia{Smania, D.}}
\citeauthors{CBLean}{\ia{Smania, D.}}\citeauthors{LeanGuide}{\ia{Smania, D.}}
\citeauthors{RMTLean}{\ia{Beffara, V.}}
\citeauthors{MRMTLean}{\ia{Li, Ziang}\ia{Luo, Y.}}\citeauthors{mathlib}{\ia{mathlib Community}}
\citeauthors{DHThurston}{\ia{Douady, A.}\ia{Hubbard, J. H.}}
\citeauthors{BMS}{\ia{Bonifant, A.}\ia{Milnor, J.}\ia{Sutherland, S.}}
\citeauthors{HS}{\ia{Hubbard, J. H.}\ia{Schleicher, D.}}
\citeauthors{vS}{\ia{van Strien, S.}}
\citeauthors{DH}{\ia{Douady, A.}\ia{Hubbard, J. H.}}
\citeauthors{AB}{\ia{Ahlfors, L. V.}\ia{Bers, L.}}
\citeauthors{AhlforsQC}{\ia{Ahlfors, L. V.}}
\citeauthors{LV}{\ia{Lehto, O.}\ia{Virtanen, K. I.}}
\citeauthors{Pom}{\ia{Pommerenke, C.}}
\citeauthors{ERP}{\ia{Smania, D.}}
\citeauthors{GH}{\ia{Gardiner, F. P.}\ia{Harvey, W. J.}}
\citeauthors{JMS}{\ia{Jiang, Y.}\ia{Morita, T.}\ia{Sullivan, D. P.}}
\citeauthors{MMP}{\ia{Micchelli, C. A.}\ia{Morales, J. M.}\ia{Pontil, M.}}
\citeauthors{MSS}{\ia{Metropolis, N.}\ia{Stein, M. L.}\ia{Stein, P. R.}}
\citeauthors{FeigenbaumReport}{\ia{Feigenbaum, M. J.}}
\citeauthors{Feigenbaum78}{\ia{Feigenbaum, M. J.}}
\citeauthors{Feigenbaum79}{\ia{Feigenbaum, M. J.}}
\citeauthors{CoulletTresser}{\ia{Coullet, P.}\ia{Tresser, C.}}
\citeauthors{TresserCoullet}{\ia{Tresser, C.}\ia{Coullet, P.}}
\citeauthors{CEL}{\ia{Collet, P.}\ia{Eckmann, J.-P.}\ia{Lanford, O. E., III}}
\citeauthors{Lanford}{\ia{Lanford, O. E., III}}
\citeauthors{EW}{\ia{Eckmann, J.-P.}\ia{Wittwer, P.}}
\citeauthors{HE86}{\ia{Epstein, H.}}
\citeauthors{HE89}{\ia{Epstein, H.}}
\citeauthors{SuICM}{\ia{Sullivan, D. P.}}
\citeauthors{MilnorHair}{\ia{Milnor, J.}}
\citeauthors{SmMulti}{\ia{Smania, D.}}
\citeauthors{SmPuzzle}{\ia{Smania, D.}}
\citeauthors{SS1}{\ia{Sacker, R. J.}\ia{Sell, G. R.}}
\citeauthors{SS2}{\ia{Sacker, R. J.}\ia{Sell, G. R.}}
\citeauthors{ManeQ}{\ia{Mane, R.@Ma\~n\'e, R.}}
\citeauthors{ManeHerman}{\ia{Mane, R.@Ma\~n\'e, R.}}
\citeauthors{Avila}{\ia{Avila, A.}}
\citeauthors{Jak}{\ia{Jakobson, M. V.}}
\citeauthors{BC}{\ia{Benedicks, M.}\ia{Carleson, L.}}
\citeauthors{TsuBCJ}{\ia{Tsujii, M.}}
\citeauthors{TsuLyap}{\ia{Tsujii, M.}}
\citeauthors{TsuNote}{\ia{Tsujii, M.}}
\citeauthors{AM}{\ia{Avila, A.}\ia{Moreira, C. G.}}
\citeauthors{GaoShen}{\ia{Gao, B.}\ia{Shen, W.}}
\citeauthors{Douady}{\ia{Douady, A.}}
\citeauthors{BeyerMauldinStein}{\ia{Beyer, W. A.}\ia{Mauldin, R. D.}\ia{Stein, P. R.}}
\citeauthors{AmigoGimenez}{\ia{Amigo, J. M.@Amig\'o, J. M.}\ia{Gimenez, A.@Gim\'enez, \'A.}}
\citeauthors{Phillipson}{\ia{Phillipson, P. E.}}
\citeauthors{CampaninoEpstein}{\ia{Campanino, M.}\ia{Epstein, H.}}
\citeauthors{EckmannEpstein}{\ia{Eckmann, J.-P.}\ia{Epstein, H.}}
\citeauthors{Grotzsch}{\ia{Grotzsch, H.@Gr\"otzsch, H.}}
\citeauthors{TeichQ}{\ia{Teichmuller, O.@Teichm\"uller, O.}}
\citeauthors{TeichClosed}{\ia{Teichmuller, O.@Teichm\"uller, O.}}
\citeauthors{BA56}{\ia{Beurling, A.}\ia{Ahlfors, L. V.}}
\citeauthors{BersUniversal}{\ia{Bers, L.}}
\citeauthors{Hamilton}{\ia{Hamilton, R. S.}}
\citeauthors{ReichStrebel}{\ia{Reich, E.}\ia{Strebel, K.}}
\citeauthors{GSLacunary}{\ia{Gardiner, F. P.}\ia{Sullivan, D. P.}}
\citeauthors{SuZygmund}{\ia{Sullivan, D. P.}}
\citeauthors{Moore62}{\ia{Moore, R. E.}}
\citeauthors{AhFin}{\ia{Ahlfors, L. V.}}
\citeauthors{SuCDS}{\ia{Sullivan, D. P.}}
\citeauthors{SuNWD}{\ia{Sullivan, D. P.}}
\citeauthors{LvS}{\ia{Levin, G.}\ia{van Strien, S.}}
\citeauthors{KSSrig}{\ia{Kozlovski, O. S.}\ia{Shen, W.}\ia{van Strien, S.}}
\citeauthors{KSS}{\ia{Kozlovski, O. S.}\ia{Shen, W.}\ia{van Strien, S.}}
\citeauthors{Shen}{\ia{Shen, W.}}
\citeauthors{CvST}{\ia{Clark, T.}\ia{van Strien, S.}\ia{Trejo, S.}}
\citeauthors{Koz}{\ia{Kozlovski, O. S.}}
\citeauthors{AKLS}{\ia{Avila, A.}\ia{Kahn, J.}\ia{Lyubich, M.}\ia{Shen, W.}}
\citeauthors{KahnPrim}{\ia{Kahn, J.}}
\citeauthors{KLDec}{\ia{Kahn, J.}\ia{Lyubich, M.}}
\citeauthors{KLMol}{\ia{Kahn, J.}\ia{Lyubich, M.}}
\citeauthors{KLMod}{\ia{Kahn, J.}\ia{Lyubich, M.}}
\citeauthors{KLJulia}{\ia{Kahn, J.}\ia{Lyubich, M.}}
\citeauthors{LMFib}{\ia{Lyubich, M.}\ia{Milnor, J.}}
\citeauthors{LyuDecay}{\ia{Lyubich, M.}}
\citeauthors{KNFib}{\ia{Keller, G.}\ia{Nowicki, T.}}
\citeauthors{GSS}{\ia{Graczyk, J.}\ia{Sands, D.}\ia{Swiatek, G.@\'Swi\k{a}tek, G.}}
\citeauthors{ShenDecay}{\ia{Shen, W.}}
\citeauthors{KozvS}{\ia{Kozlovski, O. S.}\ia{van Strien, S.}}
\citeauthors{LyY}{\ia{Lyubich, M.}\ia{Yampolsky, M.}}
\citeauthors{KLEyes}{\ia{Kahn, J.}\ia{Lyubich, M.}}
\citeauthors{CSSatellite}{\ia{Cheraghi, D.}\ia{Shishikura, M.}}
\citeauthors{DLSPacman}{\ia{Dudko, D.}\ia{Lyubich, M.}\ia{Selinger, N.}}
\citeauthors{DLSatellite}{\ia{Dudko, D.}\ia{Lyubich, M.}}
\citeauthors{BLOT}{\ia{Blokh, A.}\ia{Levin, G.}\ia{Oversteegen, L.}\ia{Timorin, V.}}
\citeauthors{DLNeutral}{\ia{Dudko, D.}\ia{Lyubich, M.}}
\citeauthors{DLFeigenbaum}{\ia{Dudko, D.}\ia{Lyubich, M.}}
\citeauthors{DLLSiegel}{\ia{Dudko, D.}\ia{Luo, Y.}\ia{Lyubich, M.}}
\citeauthors{KKLPrimitive}{\ia{Kahn, J.}\ia{Kapiamba, A.}\ia{Lyubich, M.}}
\citeauthors{DLLRigid}{\ia{Dudko, D.}\ia{Lim, W. R.}\ia{Lyubich, M.}}
\citeauthors{DLZSiegel}{\ia{Dudko, D.}\ia{Luo, Y.}\ia{Zhang, R.}}
\citeauthors{DKLProgram}{\ia{Dudko, D.}\ia{Kahn, J.}\ia{Lyubich, M.}}
\citeauthors{HubbardYoccoz}{\ia{Hubbard, J. H.}}
\citeauthors{JaswalMLC}{\ia{Jaswal, M.}}
\citeauthors{JaswalPrimitive}{\ia{Jaswal, M.}}
\citeauthors{JaswalSatellite}{\ia{Jaswal, M.}}
\citeauthors{KurikMLC}{\ia{Kurik, K.}}
\citeauthors{KurikArea}{\ia{Kurik, K.}}
\citeauthors{Borzenkov}{\ia{Borzenkov, Y.}}
\citeauthors{LitseyEnds}{\ia{Litsey, S.}}
\citeauthors{LitseyPoles}{\ia{Litsey, S.}}
\citeauthors{EatonLean}{\ia{Eaton, M. R.}}
\citeauthors{CMMT}{\ia{Chandramouli, V. V. M. S.}\ia{Martens, M.}\ia{de Melo, W.}\ia{Tresser, C.}}
\citeauthors{Pavlov}{\ia{Pavlov, I. P.}}
\citeauthors{vSRealizations}{\ia{van Strien, S.}}
\citeauthors{vSLean}{\ia{van Strien, D.}}
\citeauthors{BSResponse}{\ia{Baladi, V.}\ia{Smania, D.}}
\citeauthors{BSDeform}{\ia{Baladi, V.}\ia{Smania, D.}}
\citeauthors{BSHolder}{\ia{Baladi, V.}\ia{Smania, D.}}
\citeauthors{BaladiSmania}{\ia{Baladi, V.}\ia{Smania, D.}}
\citeauthors{deLimaTransverse}{\ia{de Lima, A.}\ia{Smania, D.}}
\citeauthors{deLimaSmania}{\ia{de Lima, A.}\ia{Smania, D.}}
\citeauthors{BirkhoffI}{\ia{Grotta-Ragazzo, C.}\ia{Smania, D.}}
\citeauthors{BirkhoffII}{\ia{Grotta-Ragazzo, C.}\ia{Smania, D.}}
\citeauthors{Deformation}{\ia{Smania, D.}}
\newcommand{\stab}[1]{\par\smallskip\begingroup\small
  \renewcommand{\arraystretch}{1.15}\noindent
  \begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}\toprule
  \textcolor{sea}{\sffamily\bfseries Symbol} & \textcolor{sea}{\sffamily\bfseries Meaning}\\\midrule
  #1\bottomrule\end{tabularx}\endgroup\par\medskip}
\newcommand{\gtab}[4][.46\linewidth]{\par\smallskip\begingroup\small
  \renewcommand{\arraystretch}{1.13}\noindent
  \begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{#1}>{\raggedright\arraybackslash}X@{}}\toprule
  \textcolor{sea}{\sffamily\bfseries #2} & \textcolor{sea}{\sffamily\bfseries #3}\\\midrule
  #4\bottomrule\end{tabularx}\endgroup\par\medskip}
\tikzset{every picture/.style={font=\small,>=Latex,line cap=round,line join=round,text=ink},
  axisline/.style={ink!65,line width=.48pt},guide/.style={slate!65,thin,densely dashed},
  primary/.style={sea,line width=1.35pt},second/.style={copper,line width=1.25pt},
  minor/.style={orchid,line width=1.1pt},orbit/.style={->,line width=.8pt,sea},
  move/.style={->,line width=.8pt,copper},txt/.style={font=\sffamily\footnotesize,text=slate},
  dot/.style={circle,fill=sea,inner sep=1.55pt},hot/.style={circle,fill=copper,inner sep=1.55pt},
  mathbox/.style={draw=rulegray,fill=haze,rounded corners=2pt,inner sep=5pt,align=center},
  boxlabel/.style={font=\sffamily\footnotesize\bfseries,text=sea,align=center}}
\newenvironment{bookfigure}[1][htbp]{\begin{figure}[#1]\centering}{\end{figure}}
\newcommand{\picturetitle}[1]{\par\noindent{\sffamily\bfseries\footnotesize\color{copper}#1}\par\smallskip}
\newcommand{\leanid}[1]{\texttt{\nolinkurl{#1}}}
\newcommand{\verifiedsource}[2]{\href{\leanroot#1}{#2}}
\newcommand{\currentsource}[2]{\href{\leanroot#1}{#2}}
\makeatletter
\def\lean@base#1/#2\@nil{\ifx\relax#2\relax#1\else\lean@base#2\@nil\fi}
\newcommand{\lean}[1]{%
  \ifvmode\leavevmode\fi
  \marginpar{\raggedright\sffamily\scriptsize\baselineskip=8.4pt
    {\bfseries\color{orchid}Lean}\count@=0
    \@for\lean@item:=#1\do{\advance\count@ 1
      \ifnum\count@<7 \par
      \href{\leanroot\lean@item.lean}{\expandafter\lean@base\lean@item/\@nil}\fi}%
    \ifnum\count@>6 \par
      \href{\leanroot INDEX.md}{and \the\numexpr\count@-6\relax\ more}\fi}%
  \ignorespaces}
\newcommand{\leancurrent}{\lean}
\makeatother
\makeatletter
\newcommand*\l@stage[2]{\addpenalty{-\@highpenalty}\addvspace{.8em \@plus 1pt}%
  \begingroup\parindent\z@\rightskip\@pnumwidth\parfillskip-\@pnumwidth
  \leavevmode{\sffamily\small\bfseries\color{slate}#1}\nobreak\hfil\nobreak
  \hb@xt@\@pnumwidth{\hss\sffamily\small\color{slate}#2}\par
  \penalty\@highpenalty\endgroup}
\newcommand*\toclevel@stage{0}
\makeatother
\makeatletter
\newcommand*\l@partintro[2]{\addpenalty{-\@highpenalty}\addvspace{.3em \@plus 1pt}%
  \begingroup\parindent\z@\rightskip\@pnumwidth\parfillskip-\@pnumwidth
  \leavevmode{\itshape #1}\nobreak\hfil\nobreak
  \hb@xt@\@pnumwidth{\hss #2}\par
  \penalty\@highpenalty\endgroup}
\newcommand*\toclevel@partintro{0}
\makeatother
\newenvironment{partintro}[1]{%
  \clearpage\thispagestyle{plain}%
  \setcounter{figure}{0}%
  \phantomsection\addcontentsline{toc}{partintro}{The main results of Part \thepart}%
  \markboth{Part \thepart\quad\roadparttitle}{}%
  {\noindent\sffamily\bfseries\small\color{copper}PART\enspace\thepart\quad
    \textcolor{rulegray}{\textbar}\quad THE MAIN RESULTS\par}%
  \vspace{8pt}{\noindent\raggedright\color{ink}\fontsize{25}{29}\selectfont\bfseries #1\par}%
  \vspace{12pt}}{\clearpage}
\theoremstyle{result}
\newtheorem*{partresult}{Main result}
\newtheorem*{introtheorem}{Theorem}
\newcommand{\leanstep}[1]{\par\medskip\noindent\textbf{\sffamily\color{orchid}For the formalization.}\enspace #1\par\smallskip}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}
\newcommand{\DD}{\mathbb D}
\newcommand{\HH}{\mathbb H}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\dA}{\,\dd A}
\newcommand{\p}{\partial}
\newcommand{\db}{\overline\partial}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\K}{\mathcal K}
\newcommand{\D}{\mathcal D}
\newcommand{\Bsp}{\mathscr B}
\newcommand{\N}{\mathcal N}
\newcommand{\Sch}{\mathsf S}

\newcommand{\id}{\operatorname{id}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\op}{\mathcal L}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\wh}{\widehat}

\newcommand{\shift}{\sigma}

\newcommand{\klass}{\mathscr C}
\newcommand{\Locus}{\mathscr L_{\ell,B}}
\newcommand{\itinerary}{\operatorname{itin}}

\newcommand{\ambient}{\mathscr X}
\newcommand{\phaseZ}[1]{[#1]_{Z(I)}}
\newcommand{\qsconst}{M_{\rm qs}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\slope}{\mathfrak{s}}
\newcommand{\A}{\mathcal A}
\newcommand{\G}{\mathcal G}
\newcommand{\T}{\mathcal T}
\newcommand{\E}{\mathcal E}
\newcommand{\M}{\mathcal M}
\newcommand{\cost}{\mathcal C}
\newcommand{\mass}{\operatorname{mass}}
\newcommand{\Rf}{\mathcal R}
\newcommand{\markop}{\mathscr R}
\newcommand{\Pc}{\mathcal P}
\newcommand{\Qc}{\mathcal Q}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\exc}{\operatorname{exc}}
\newcommand{\edge}{\mathcal B}
\newcommand{\quant}{\mathcal D}
\newcommand{\flux}{\mathcal F}
\newcommand{\Aa}{\mathcal A}
\newcommand{\X}{\mathcal X}
\newcommand{\reg}{\varsigma}
\newcommand{\dt}{\,\dd t}
\newcommand{\dy}{\,\dd y}
\newcommand{\dxi}{\,\dd\xi}
\newcommand{\dhh}{\,\frac{\dd h}{h}}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\sint}{\int_{S_1}}
\newcommand{\rint}{\int_{\R}}
\newcommand{\four}{\frac1{2\pi}\int_{\R}}
\newcommand{\Nt}{\mathcal N}
\newcommand{\asym}{\operatorname{asym}}
\newcommand{\loss}{\operatorname{loss}}

\usepackage{mathrsfs}
\DeclareMathSizes{25}{25}{17.28}{14.4}
\begin{document}
\frontmatter
\begin{titlepage}
\thispagestyle{empty}
\pdfbookmark[0]{\booktitle}{cover}
\begin{tikzpicture}[remember picture,overlay,x=1mm,y=1mm]
\begin{scope}[shift={(current page.south west)}]
\fill[ink] (0,0) rectangle (210,297);
\fill[pine] (0,0) rectangle (210,32);
\draw[apricot,line width=1.4pt] (24,263)--(39,263);
\node[anchor=west,font=\sffamily\bfseries\small,text=mint] at (43,263)
 {O N E - D I M E N S I O N A L\qquad D Y N A M I C S};
\node[anchor=west,font=\bfseries\fontsize{42}{46}\selectfont,text=paper] at (22,239){Two New Methods};
\node[anchor=west,font=\bfseries\fontsize{38}{42}\selectfont,text=paper] at (22,220){in Unimodal Dynamics};
\node[anchor=west,font=\sffamily\fontsize{13}{16}\selectfont,text=mint] at (22.6,202){With Applications to};
\node[anchor=west,font=\itshape\fontsize{18}{22}\selectfont,text=mint] at (22.2,192){\bookapplications};
\begin{scope}
\clip (0,34) rectangle (210,178);
\foreach \p in {0,...,35}{
  \pgfmathsetmacro{\w}{2.2*exp(.112*\p)}
  \pgfmathsetmacro{\hue}{26+1.85*\p}
  \draw[mint!\hue!ink,line width=.55pt] (38+\w,50) arc[start angle=0,end angle=180,radius=\w];
  \draw[mint!\hue!ink,line width=.55pt] (172+\w,50) arc[start angle=0,end angle=180,radius=\w];
}
\foreach \k in {1,3,...,19}{
   \pgfmathsetmacro{\rad}{16*exp(0.101*\k)}
   \draw[apricot!85!ink,line width=.42pt] (105+\rad,50) arc[start angle=0,end angle=180,radius=\rad];
}
\draw[paper,line width=.75pt] (-3,50)--(213,50);
\foreach \x in {38,105,172}{
  \fill[paper] (\x,50) circle[radius=1.1];
}
\end{scope}
\node[anchor=west,font=\sffamily\bfseries\large,text=paper] at (23,16)
  {Daniel Smania {\mdseries (ICMC-USP-Brazil)}};
\node[anchor=east,font=\sffamily\large,text=mint] at (187,19)
  {\repositorylink{\textcolor{mint}{With proofs in Lean}}};
\node[anchor=east,font=\sffamily\footnotesize,text=mint] at (187,12)
  {\repositorylink{\textcolor{mint}{\urlstyle{sf}\nolinkurl{\repositoryaddress}}}};
\end{scope}
\end{tikzpicture}
\end{titlepage}
\setcounter{page}{2}
\thispagestyle{plain}
\ifdefined\MakeLinkTarget\MakeLinkTarget*{front.abstract}\else\phantomsection\fi
\addcontentsline{toc}{chapter}{Abstract}
\vspace*{30mm}
{\raggedright\color{ink}
  {\fontsize{22}{27}\selectfont\bfseries\booktitle\par}
  \medskip{\large\itshape With Applications to \bookapplications\par}
  \bigskip{\sffamily\large Daniel Smania\par}}
\vspace{20mm}
{\sffamily\large\bfseries\color{sea}\noindent Abstract\par}
\medskip
\begingroup\linespread{1.14}\selectfont
\noindent
We prove the Feigenbaum--Coullet--Tresser universality conjectures
in phase space and in parameter space for unimodal maps of arbitrary
real critical order $\ell\ge4$. For a fixed order, the renormalizations
of two infinitely renormalizable maps with the same bounded
combinatorics converge exponentially to one another. In a transverse
one-parameter family, the limiting ratio of the lengths of successive
parameter intervals in a period-doubling cascade depends only on $\ell$.
For each bound on the step periods, the union of all omega-limit
sets is the omega-limit set of one power map. Renormalization there
is conjugate to the full two-sided shift on the prime types. In
analytic coordinates on the diffeomorphic parts this set is uniformly
hyperbolic with one unstable direction.
We introduce two methods. The first
uses a conformally invariant norm on integrable quadratic
differentials. The second gives an invariant cone for the derivative
of renormalization.
We also obtain rigidity on the postcritical set, give a new proof of
monotonicity of entropy for $x\mapsto |x|^\ell+c$ and extend the
infinitesimal pullback argument to non-even critical orders.
All the theorems, propositions, lemmas and corollaries proved in this
book have been formalized in Lean. The formal proofs depend only on
Mathlib and the three standard axioms of Lean.
\par\endgroup
\vspace{17mm}
{\raggedright\sffamily\small\color{slate}
  \textbf{\color{ink}Departamento de Matem\'atica}\par
  Instituto de Ci\^encias Matem\'aticas e de Computa\c{c}\~ao, Universidade de S\~ao Paulo\par
  Avenida Trabalhador S\~ao-carlense, 400, Centro, 13566-590 S\~ao Carlos, SP, Brazil\par
  \smallskip\href{mailto:smania@icmc.usp.br}{smania@icmc.usp.br}\enspace
  \textcolor{rulegray}{\textbar}\enspace\href{https://sites.icmc.usp.br/smania/}{sites.icmc.usp.br/smania/}\par\medskip\copyright~2026--2027 Daniel Smania\enspace\textbar\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}

\chapter*{Introduction}
\markboth{Introduction}{}
\addcontentsline{toc}{chapter}{Introduction}

This work brings together a number of results on the dynamics of
nonflat unimodal maps, that is, maps of the form
\[
             f=\phi\circ Q_\ell,\qquad Q_\ell(x)=|x|^\ell ,
             \qquad \ell>1 ,
\]
where $\phi$ is a diffeomorphism with suitable regularity. We call
$\ell$ the \dfn{critical order} of $f$ and $\phi$ its
\dfn{diffeomorphic part}. Most of our results are proved for every
real $\ell\ge4$. We also obtain results for $\ell=2$ and give
conditional results for every $\ell\ge2$.

There is a well-known difficulty in the study of these maps when
$\ell$ is not an even integer. If $\ell\in 2\mathbb N$, the map
$x\mapsto |x|^\ell$ is real analytic. In particular, when $\phi$ is
real analytic, we can extend $f$ to a holomorphic map on a domain
in $\mathbb C$ containing the interval of definition of $f$.
This fact has been exploited in a series of remarkable contributions
by Douady and Hubbard \cite{DH}, Sullivan \cite{Su}, McMullen
\cite{McM}, Lyubich \cite{Lyu,Ly}, Graczyk and \'Swi\k{a}tek
\cite{GS} and many others, who developed and applied powerful
methods of complex dynamics to the study of real one-dimensional
dynamical systems.

The success of these methods has been extraordinary. Among the
problems treated by complex methods are the monotonicity of
entropy, transversality, rigidity, universality and the
hyperbolicity of the renormalization operator. The results on
renormalization extend to higher even critical orders \cite{AL}
and, under appropriate smoothness assumptions, to finitely
differentiable maps \cite{dFdMP}.

When $\ell\notin 2\mathbb N$, even if $\phi$ is real analytic,
$f$ has no holomorphic extension to a neighborhood of its critical
point. For several decades the lack of this connection with complex
dynamics has been a major obstacle to obtaining analogous results
for arbitrary real critical orders. For orders close to even
integers, see Cruz and Smania~\cite{CS} and Gorbovickis and
Yampolsky~\cite{GY}.

In this work we introduce two methods which allow us to overcome
this difficulty.

\section*{The first method}\index[subject]{norm M@norm $M$}

A central object in this work is an operator acting on finite
real linear combinations of Dirac masses. For the family
$f_c(x)=|x|^\ell+c$, $c\in\R$, the operator is defined by
\begin{equation*}
 \delta_x\longmapsto
     \frac{\delta_{f_c(x)}-\delta_{f_c(0)}}{f_c'(x)}
     \quad (x\ne0),\qquad \delta_0\longmapsto0 .
 \tag{1}\label{intro:atom}
\end{equation*}
Understanding the dynamics of this operator is essential to the
study of most of the problems considered here. It is the transpose
of the \emph{centered pullback} of vector fields,
\[
 (P_{\ell,c}v)(x)=
       \frac{v(f_c(x))-v(f_c(0))}{f_c'(x)}\quad (x\ne0),
       \qquad (P_{\ell,c}v)(0)=0 .
\]
Thus \eqref{intro:atom} takes a functional $\Theta$ to
$\Theta\circ P_{\ell,c}$. The natural space of vector fields for
this problem is the space $Z(\R)$ of continuous vector fields with
finite Zygmund seminorm
\[
 [v]_Z=\sup_{x\in\R,\,r>0}
      \frac{|v(x+r)-2v(x)+v(x-r)|}{r}.
\]

\newpage
One of the main difficulties was to find a seminorm on $Z(\R)$,
equivalent to the usual Zygmund seminorm, with respect to which
the centered pullback is nonexpanding for every $c$. The existence
of such a seminorm is classical when $\ell$ is an even integer.
To the best of our knowledge, no such construction was available
for general real critical orders.

We studied~\eqref{intro:atom} on finite sums of Dirac masses.
Such a sum defines a bounded functional for the Zygmund seminorm
precisely when it has the form
\[
      \Theta=\sum_j\beta_j\delta_{x_j},\qquad
      \sum_j\beta_j=0,\qquad \sum_j\beta_j x_j=0 .
\]
We call these sums \dfn[test]{tests}. Each test determines an
integrable quadratic differential $q_\Theta(z)\,\dd z^2$ on the
upper half-plane $\HH$ with simple poles on the real line,
\[
                     q_\Theta(z)=\sum_j\frac{\beta_j}{z-x_j}.
\]
The two moment conditions give integrability at infinity. For even
$\ell$ the signed transfer~\eqref{intro:atom} becomes precisely the
\hyperref[history:origins]{pushforward of this differential}
by the complex polynomial $z\mapsto z^\ell+c$.

The usual norm on these quadratic differentials is the $L^1$ norm
\[
                        I_\HH(q)=\int_\HH |q|\dA ,
\]
familiar from \hyperref[history:teich]{Teichm\"uller theory} and
\hyperref[history:sullivan]{Sullivan's proof of contraction of
renormalization}\ia{Sullivan, D. P.}. Yet \eqref{intro:atom} can increase this norm.
In Appendix~\ref{app:area} we prove that for each $c$ the inequality
\[
             I_\HH(q_{\Theta\circ P_{\ell,c}})\le I_\HH(q_\Theta)
\]
holds for every test if and only if $\ell$ is an even integer.
The equivalence still holds if we restrict the poles to an
arbitrarily small neighborhood of the critical point.

Thus at a non-even order we must change the norm to obtain
nonexpansion on all tests in a single step. We introduce a conformally
invariant norm $M$ equivalent to area. Its dual seminorm is
\[
                M^*(v)=\sup_{\Theta\ne0}
                         \frac{|\Theta(v)|}{M(q_\Theta)},
\]
where the supremum is taken over tests.

\begin{introtheorem}[Contraction on tests, Theorems~\ref{s:main} and~\ref{a:answer}]
For every real $\ell\ge4$ and every $c\in\R$,
\[
 M(q_{\Theta\circ P_{\ell,c}})<M(q_\Theta)
                       \quad\text{for every nonzero test }\Theta .
\]
The seminorm $M^*$ is equivalent to the Zygmund seminorm and
\[
               M^*(P_{\ell,c}v)\le M^*(v)
                       \quad\text{for every }v\in Z(\R).
\]
\end{introtheorem}

We believe that the lower bound four is not optimal and that
$M$ is nonincreasing under \eqref{intro:atom} for every
$\ell\ge2$. Our \hyperref[history:allordersN]{earlier norm with a derivative term}
gave strict decrease for every $\ell>2$ by a computer-assisted argument.
The \hyperref[history:normcheck]{cost of checking the interval estimates in Lean}
led us to pursue the simpler norm $M$.

For $1<\ell<2$ there is an obstruction to the existence of any
such equivalent norm. In Appendix~\ref{app:sub} we construct, for
each of these orders, Cantor sets of parameters $c$ for which no
norm equivalent to area makes \eqref{intro:atom} nonexpanding,
even on tests supported in the invariant interval
$[f_c(0),f_c^2(0)]$. The parameter is fixed in this assertion.

A transfer operator enters each of our two methods.
In the first, we measure the energy of a differential against an
auxiliary density. A Markov kernel transports the density, preserving
its mass without increasing the energy
(Proposition~\ref{d:step}). Only after finding this proof did we
recognize its \hyperref[history:energy]{analogy with the area estimate
at even orders}. Theorem~\ref{d:Mseven} lists the seven properties
of $M$ used in the applications.

\section*{The second method}\index[subject]{sign of inverse branches}

The second method develops an argument we used in \cite{ERP} to
prove the monotonicity of entropy in the family $|x|^\ell+c$ for
every real $\ell>1$. For $\ell\ge2$ we introduce a condition on
a single unimodal map $f$, which we call the \dfn{starting condition}
(Definition~\ref{sg:assumptions}). It involves three inequalities
for the inverse of $\phi$, two at the endpoints and one at the
negative fixed point of $f$. Under this condition the derivative
of the renormalization operator preserves a cone of tangent
vectors and expands vectors in its interior.

For renormalization we consider $f=\phi\circ Q_\ell$ on $[-1,1]$,
where $\phi$ is an increasing diffeomorphism of $[0,1]$ onto its
image, $\phi(1)=1$ and $-1<\phi(0)<0$. The \dfn{renormalization}
$Rf$ is the first return map to the restrictive interval about zero, rescaled to
$[-1,1]$. In these coordinates a tangent vector is represented by
a variation $V$ of $\phi$ with $V(1)=0$. The cone is given by
\[
                         -\left(\frac{V}{\phi'}\right)'\ge0 .
\]
If the restrictive interval has period $q$, write
$Rf=\wh\phi\circ Q_\ell$ and denote by $TV$ the variation of
$\wh\phi$ induced by $V$. For a single renormalization,
Corollary~\ref{sl:expand} gives, for every $\eta>0$,
\[
          -\left(\frac{V}{\phi'}\right)'\ge\eta
          \quad\Longrightarrow\quad
          -\left(\frac{TV}{\wh\phi'}\right)'\ge q\eta .
\]
In these slope coordinates the derivative itself is a
\hyperref[history:slopes]{positive transfer operator}. Each visit
contributes one evaluation. This extends the approach of Jiang,
Morita and Sullivan~\cite{JMS} at the quadratic period-doubling
fixed point. Renormalization preserves the starting condition
(Corollary~\ref{sg:heredity}), which holds strictly at all sufficiently
deep levels for the maps considered below (Theorem~\ref{tr:entry}).

We use this expanding direction to study the topological class
of $f$. Suppose that $\ell\ge4$, that $\phi$ is of class $C^s$,
$s\ge3$, and that $f$ is infinitely
renormalizable with bounded combinatorics. If all its periodic
orbits repel, including the fixed endpoint, its topological class
at this critical order is locally a $C^{1,1}$ submanifold of
codimension one in the space of normalized $C^s$ diffeomorphic parts
(Theorem~\ref{th:smoothclass}).

\section*{Hyperbolicity and universality}\index[subject]{hyperbolicity!renormalization}

How do the two methods give hyperbolicity? Along towers the first
gives an exponential dichotomy for the derivative of renormalization.
The second gives an expanding direction. We prove that this direction
spans the unstable space
(Theorems~\ref{lin:dynamics} and~\ref{rk:one}).

Can we recover the whole past of a tower from its central map?
At a non-even order we must continue an equality of two returns
across a point which visits the critical point. Univalence of the
inverse branches in the half-plane lets us do this
(Lemmas~\ref{om:rotation} and~\ref{om:fold}).

\begin{introtheorem}[Hyperbolicity on the set of maps, Theorem~\ref{th:omegaK}]
Fix $\ell=2$ or a real $\ell\ge4$ and a bound $B\ge2$ on the step
periods. Take the union of the omega-limit sets of all infinitely
renormalizable maps of this order with $C^3$ diffeomorphic part and
this bound. It is the omega-limit set of one power map. On it
renormalization is conjugate to the full two-sided shift on the\index[subject]{full shift}
prime types of period at most $B$.
In analytic coordinates on the diffeomorphic parts this set is
uniformly hyperbolic. The derivative is compact, the stable space
has codimension one and the unstable space is a line. On this line
the expansion through $n$ steps is at least a fixed positive constant
times the product of the first $n$ periods.
\end{introtheorem}

For a periodic itinerary we see only the corresponding periodic
orbit. To see the whole set along one orbit, put every finite word
arbitrarily far out in one itinerary. Uniqueness of the tower for
each two-sided word does the rest.

We also prove the Feigenbaum--Coullet--Tresser universality conjectures
in phase space and in parameter space.

\begin{introtheorem}[Universality in phase space, Theorem~\ref{th:univ}]
Fix a real $\ell\ge4$ and integers $B\ge2$ and $s\ge3$. There
exists $0<\rho_s(\ell,B)<1$ such that, if $f$ and $g$ are
infinitely renormalizable maps of critical order $\ell$ with
normalized $C^s$ diffeomorphic parts and the same combinatorics
bounded by $B$, then
\[
 \norm{\phi_n(f)-\phi_n(g)}_{C^s}\le C(f,g,s)\,\rho_s(\ell,B)^n
 \qquad(n\ge0),
\]
where $R^nf=\phi_n(f)\circ Q_\ell$ and $R^ng=\phi_n(g)\circ Q_\ell$.
\end{introtheorem}

If, in addition, all periodic orbits of both maps repel, the
conjugacy is quasisymmetric and has a positive derivative at every
point of the postcritical set
(Theorems~\ref{th:qs} and~\ref{th:post}).

\begin{introtheorem}[Universality in parameter space, Theorem~\ref{th:cascade}]
Fix a real $\ell\ge4$. Let $f_t=\phi_t\circ Q_\ell$ be a family
of normalized maps with $t\mapsto\phi_t$ of class $C^2$ into
$C^4([0,1])$. Suppose that $f_{t_*}$ is infinitely renormalizable
with period-doubling combinatorics, that all its periodic orbits
repel, including the fixed endpoint, and that the family is
transverse at $t_*$ to the topological class of $f_{t_*}$.
On one side of $t_*$ there are, for all sufficiently large $n$,
parameters $t_n$ and $s_n$ converging to $t_*$ at which the map has,
respectively, a cycle of multiplier $-1$ and a superattracting
cycle, both of least period $2^n$. Moreover,
\[
 \lim_{n\to\infty}\frac{t_n-t_{n-1}}{t_{n+1}-t_n}
       =\lim_{n\to\infty}\frac{s_n-s_{n-1}}{s_{n+1}-s_n}
       =\delta(\ell),
\]
where $\delta(\ell)$ is the expanding eigenvalue of the derivative
of renormalization at the period-doubling fixed point.
\end{introtheorem}

For $x\mapsto |x|^\ell+c$ we prove the transversality required
here. In fact, after normalization this family crosses every
topological class of Theorem~\ref{th:smoothclass} exactly once
and transversely, including the Feigenbaum class
(Theorem~\ref{th:pure}).

These results hold also for $\ell=2$. For $2<\ell<4$,
Theorem~\ref{an:goal} reduces Theorems~\ref{th:univ}--\ref{th:pure}
to four properties of a norm on quadratic differentials at each
order $u\in[\ell,4]$. The norm may depend on $u$.

\section*{Other applications}\index[subject]{infinitesimal pullback argument}

In Part~\ref{part:entropy} we give a new proof of the monotonicity
of entropy for $f_c(x)=|x|^\ell+c$ at every real order $\ell\ge4$.
Contraction on tests gives positive transversality whenever the
critical point is periodic. It follows that the topological entropy
on the set of points with bounded orbit is nonincreasing in $c$
(Theorems~\ref{en:trans} and~\ref{en:entropy}).

At the same orders, can we recover a finite critical orbit from its
combinatorics? Prescribe admissible periodic or preperiodic data
with at least three marked points. The real Thurston map on
configurations modulo increasing affine maps has a unique fixed
point, and every orbit converges to it (Theorem~\ref{thur:th:main}).
The transpose of its derivative acts on tests by \eqref{intro:atom}.

In Part~\ref{part:pullback} we extend the infinitesimal pullback
argument of Avila, Lyubich and de Melo~\cite{ALdM} to every real
critical order $\ell\ge4$. We bound the Zygmund seminorm of a
corrected pullback independently of the number of steps
(Theorem~\ref{d:corrected}). For a single map, under the hypotheses
of Corollary~\ref{d:onemap}, a subsequence of the Ces\`aro means
converges uniformly to a solution of the cohomological equation.

\section*{The formalization in Lean}\index[subject]{Lean!formal verification}

Two parts of the proofs present particular difficulties for
verification by hand.

The proof of contraction in the norm $M$ is considerably simpler for
large critical orders and can be verified by hand
(Theorem~\ref{s:smallangle}). For $\ell>4$ close to four,
however, our proof requires a substantial number of calculations.
Although the reduction to a finite set of inequalities is quite
explicit, we do not consider it feasible to check all of these
calculations by hand. The
\currentsource{mapping/Universality/MFourConcrete.lean}{formalization in Lean}
includes the verification of the inequalities.

The second difficulty is in the proof that the starting condition
implies the convexity properties needed for the second method.
More precisely, for the factor $S=Q_\ell\circ\phi$ we prove
$(S^m)''(z_0)>0$ along the orbit segments specified in
Theorem~\ref{sg:th:sign}. Equivalently, the corresponding inverse
branch $g$ satisfies $(\log|g'|)'<0$ at the endpoint of the
segment. The proof is a long induction and is particularly
difficult to follow. Its
\currentsource{mapping/Applications/GeneralizedSign.lean}{formalization in Lean}
is also available.

The formalization is in the repository
\repositorylink{\leanid{\repositoryaddress}}.
The \currentsource{INDEX.md}{statement index}
records the scope of the Lean proofs. The
\currentsource{mapping/Universality/OmegaGlobalK.lean}{proof of Theorem~\ref{th:omegaK}}
uses one power map to realize the entire set of limit maps.
Appendix~\ref{app:lean} describes the verification of the proofs. The
\hyperref[guide:sources]{guide to the sources} records the results
from the literature used in this work.

\clearpage
\section*{Terminology}\index[subject]{terminology}

\stab{
\isymdef{I}{I}\isymdef{J}{J}\isymdef{ell}{\ell}\isymdef{Q ell}{Q_\ell}\isymdef{phi}{\phi}\isymdef{f}{f}\isymdef{s}{s}\isymdef{B}{B}\isymdef{R}{R}\isymdef{phi n f}{\phi_n(f)}%
$I,\ J$&The phase interval $I=[-1,1]$ and its image $J=[0,1]$ under $Q_\ell$.\\
$\ell,\ Q_\ell,\ \phi,\ f$&The order, the fold, the increasing $C^s$ diffeomorphism of $J$ onto its image and the resulting map of $I$ into itself. We take $\phi(1)=1$ and $-1<\phi(0)<0$.\\
$s,\ B$&The number of derivatives of $\phi$ and the bound on the successive return periods. Both are integers, with $s\ge3$ and $B\ge2$.\\
$R,\ \phi_n(f)$&Renormalization by first return and the diffeomorphic part after $n$ renormalizations, so that $R^nf=\phi_n(f)\circ Q_\ell$.\\
}

\gtab[.27\linewidth]{Term}{Meaning and source}{
Folding map, diffeomorphic part, critical order.&
In $f=\phi\circ Q_\ell$ we call $Q_\ell$ the folding map and $\phi$
the diffeomorphic part \cite{Martens,Su}. We call $\ell$ the
critical order \cite{CS}, also called the critical exponent
\cite{Martens}. Each application of $Q_\ell$ is a fold.\\[3pt]
Renormalization, combinatorial type, combinatorics.&
We rescale the first return by the signed endpoint of the
restrictive interval. Its type is the unimodal permutation of
the cycle of intervals \cite{dFdMP}. If we can repeat this
indefinitely, $f$ is \dfn[infinitely renormalizable map]{infinitely renormalizable}.
The sequence of prime types is its combinatorics. We have
\dfn[combinatorics!bounded]{bounded combinatorics} if all the
periods are bounded by a common $B$.\\[3pt]
Tower.&
A bi-infinite sequence of maps, each the renormalization of its
predecessor \cite{McM}. Our towers are limits of renormalizations.\\[3pt]
Topological class.&
The maps topologically conjugate to a given map \cite{ALdM}.
Under the hypotheses of Theorem~\ref{th:smoothclass}, the itinerary
of the critical point determines the class (Proposition~\ref{sc:order}).\\[3pt]
Horizontal direction, cohomological equation.&
A variation $W$ of the diffeomorphic part is horizontal if the
cohomological equation $W\circ Q_\ell=\beta\circ f-f'\beta$
admits an infinitesimal conjugacy $\beta$ as a solution.
See \eqref{rk:coho} and \cite{Ly,ALdM,SmH,SmSol}.\\[3pt]
Centered pullback.&
We subtract the value of the field at the critical value before
pulling it back by $Q_\ell$. The resulting operator $\Pc_\ell$
is one step of the infinitesimal pullback argument \cite{ALdM}.\\[3pt]
Transfer operator, area.&
The transpose $\T_\ell$ of $\Pc_\ell$ acts on quadratic differentials
by pushforward \cite{BEK}. The area of a differential is its
$L^1$ norm $\int|q|$.\\[3pt]
Test.&
A finite combination $\Theta$ of point evaluations vanishing on
affine fields, represented by a rational quadratic differential
$q_\Theta$ with simple real poles.\\[3pt]
Zygmund seminorm.&
The Zygmund class gives the tangent space at the identity to the
quasisymmetric maps \cite{gardinersullivan}.\\[3pt]
Exponential dichotomy.&
An invariant splitting for the derivative of renormalization along
a tower, with uniform contraction and expansion. Theorem~\ref{th:omegaK}
gives this splitting on the union of all omega-limit sets in analytic coordinates.\\[3pt]
Local stable set, plaque, leaf.&
The local stable sets of renormalization are graphs \cite{dFdMP}.
They form the plaques of the stable lamination.\\
}

\chapter*{AI disclaimer}
\markboth{AI disclaimer}{}
\addcontentsline{toc}{chapter}{AI disclaimer}
\label{sec:ai-disclaimer}

This book grew out of several months of research on infinitesimal
methods in one-dimensional dynamics. Throughout this period I worked
with ChatGPT and Claude. Both the mathematical questions and the
arguments we developed to answer them took shape in the course of
many exchanges.

Sometimes I suggested a line of argument and asked the models to
pursue it. At other times a model proposed an approach that I had
not considered. I would examine the argument, suggest a modification
or ask for a counterexample. The answer would often lead me to
reformulate the question. In
\hyperref[app:history]{Appendix~\ref*{app:history} (\emph{Research history})},
I describe how these exchanges shaped the proofs and what each of us
contributed.

One example concerns the norm on quadratic differentials. Once we
had a proof of contraction, I wanted to know how much of the
construction of the norm we actually needed in the applications.
I asked the models to go back through the proofs and identify the
properties used in each of them. The table in
Chapter~\ref{ch:seven} records the outcome of this discussion.

The models wrote the text of this book. The present version is the
result of many rounds of revision in which I suggested changes to
the mathematical arguments, the organization of the material and
the wording of the text.

The models carried out the entire Lean formalization for this book.
I did not write any of the Lean proofs. They contain no \leanid{sorry}
and depend only on the three standard axioms of Lean, listed in
Section~\ref{app:axioms}. Appendix~\ref{app:lean} describes how the
proofs were checked.

\section*{Models and subscriptions}

My \href{https://github.com/SmaniaD/EntropyRealPowers/blob/abc204f2314fe82179ab8472a2cca8eb68d60cce/docs/entropy-and-hyperbolicity-real-powers.tex\#L7566-L7599}{account of the work on monotonicity of entropy}~\cite{ERP}
describes the early stages of this research. During that period I
used OpenAI's \mbox{GPT-5.5}, \mbox{GPT-5.6 Sol}, \mbox{GPT-6 Astra},
\mbox{GPT-6.1 Sol} and \mbox{GPT-6.3 Astra}, and Anthropic's
\mbox{Claude Fable 5.1} and \mbox{Claude Fable 5.2}. I also used
\mbox{Claude Opus 5.6} in the work on the norm.

I subscribed to
\href{https://help.openai.com/en/articles/9793128-about-chatgpt-pro-tiers}{ChatGPT~Pro~100}
and \href{https://support.claude.com/en/articles/11049741-what-is-the-max-plan}{Claude~Max}.
At the time, the monthly list price was US\$100 for each subscription.

\tableofcontents
\clearpage
\listoffigures
\clearpage
\mainmatter


\newcommand{\roadparttitle}{}
\newcommand{\roadpart}[5][]{%
  \clearpage\thispagestyle{plain}\refstepcounter{part}\label{#2}%
  \gdef\roadparttitle{#3}%
  \addcontentsline{toc}{part}{\thepart. #3}%
  \markboth{Part \thepart\quad #3}{}%
  \vspace*{9mm}{\noindent\sffamily\bfseries\large\color{copper}PART\quad\thepart
    \if\relax\detokenize{#1}\relax\else
      \quad\textcolor{rulegray}{\textbar}\quad\MakeUppercase{#1}\fi\par}%
  \vspace{4mm}{\noindent\raggedright\bfseries\fontsize{30}{35}\selectfont\color{ink}#3\par}
  \vspace{3mm}\noindent\textcolor{rulegray}{\rule{\linewidth}{.6pt}}\par
  \vspace{6mm}\begingroup\large #4\par\endgroup
  \vfill
  \begin{center}#5\end{center}
  \vfill\clearpage}
\newcommand{\roadstage}[4]{%
  \clearpage\thispagestyle{plain}\phantomsection\label{#1}%
  \addcontentsline{toc}{stage}{#2}%
  \markboth{Part \thepart\quad #2}{}%
  \vspace*{9mm}{\noindent\raggedright\sffamily\bfseries\normalsize\color{copper}PART\quad\thepart
    \quad\textcolor{rulegray}{\textbar}\quad\MakeUppercase{\roadparttitle}\par}%
  \vspace{4mm}{\noindent\raggedright\bfseries\fontsize{24}{29}\selectfont\color{ink}#2\par}
  \vspace{3mm}\noindent\textcolor{rulegray}{\rule{\linewidth}{.6pt}}\par
  \vspace{6mm}\begingroup\large #3\par\endgroup
  \vfill
  \begin{center}#4\end{center}
  \vfill\clearpage}
\newcommand{\routegraph}[6]{%
\begin{tikzpicture}[font=\small, column sep=5mm]
  \foreach \lab/\x in {1/0,2/5.1,3/10.2}
     {\node[txt,anchor=west] at (\x,1.9) {0\lab};}
  \node[boxlabel,text width=42mm] at (2.1,1.2) {#1};
  \node[boxlabel,text width=42mm] at (7.2,1.2) {#3};
  \node[boxlabel,text width=42mm] at (12.3,1.2) {#5};
  \foreach \x in {0,5.1,10.2}{\draw[rulegray] (\x,.64)--++(4.2,0);}
  \foreach \x in {4.23,9.33}{\draw[move] (\x,1.2)--++(.74,0);}
  \node[text width=40mm,align=left,anchor=north] at (2.1,.45) {#2};
  \node[text width=40mm,align=left,anchor=north] at (7.2,.45) {#4};
  \node[text width=40mm,align=left,anchor=north] at (12.3,.45) {#6};
\end{tikzpicture}}


\chapter{Renormalization of unimodal maps and statement of the results}\label{ch:return}
\chaptermark{Statement of the results}
\stab{
\isym{I}{I}\isym{J}{J}\isym{ell}{\ell}\isym{Q ell}{Q_\ell}\isym{phi}{\phi}\isym{f}{f}\isymdef{c}{c}\isym{s}{s}\isymdef{norm cdot s}{\norm{\cdot}_s}\isymdef{q}{q}\isymdef{a}{a}\isymdef{I j}{I_j}\isym{R}{R}\isym{phi n f}{\phi_n(f)}\isym{B}{B}\isymdef{q n}{q_n}\isymdef{a n}{a_n}\isymdef{u}{u}\isymdef{d}{d}%
$I,\ J,\ \ell$&The intervals $[-1,1]$, $[0,1]$ and the real critical order.\\
$Q_\ell,\ \phi,\ f,\ c$&The folding map, the increasing diffeomorphic part, their composition $f=\phi\circ Q_\ell$ and its critical value $c=f(0)$.\\
$s,\ \norm{\cdot}_s$&An integer differentiability index and the maximum of the sup norms of all derivatives through order $s$.\\
$q,\ a,\ I_j$&A restrictive period, the signed periodic endpoint and the interval at time $j$ in a full cycle.\\
$R,\ \phi_n(f)$&The normalized first return and the diffeomorphic part of the $n$th renormalization.\\
$B,\ q_n,\ a_n$&The bound on step periods, the product of the first $n$ periods and the signed depth $n$ endpoint in the original interval.\\
$u,\ d$&An order $u$ between $\ell$ and the first even order $d$ at or above $\ell$, as in Section~\ref{an:start}.\\
}
\index[subject]{renormalization operator}\index[subject]{unimodal map}%

\section{Unimodal maps of critical order \texorpdfstring{$\ell$}{\unichar{8467}}}
On $I$ we normalize a unimodal map by putting its minimum at zero and
fixing the right endpoint. The normalization is
\begin{equation}\label{dyn:normal}
 Q_\ell(x)=|x|^\ell,\qquad f(x)=\phi(Q_\ell(x)),\qquad
 \phi(1)=1,\quad \phi'>0,\quad -1<c=\phi(0)<0 .
\end{equation}
Here $\ell\ge2$ is real and $\phi$ is at least $C^3$ on $J$.
Following Martens \cite{Martens} we call $Q_\ell$ the \dfn{folding map} and $\phi$ the \dfn{diffeomorphic part} of $f$. The exponent $\ell$ is the \dfn{critical order} of $f$.
We write $Q$ when the order is understood. Since $Q(I)=J$,
the values of $f$ determine $\phi$ completely. Flatness of $Q$ at
zero accounts for all the criticality. For $s\ge0$ we use
\[
 \norm{v}_s=\max_{0\le j\le s}\sup_{t\in J}|v^{(j)}(t)|.
\]
Derivatives at endpoints are one-sided continuous extensions.
Sometimes we need $C^s$ extensions a little past the endpoints.
One bounded linear choice on any fixed larger interval is the
Taylor polynomial of degree $s$ at each end, used only beyond that end.
When a positive first derivative matters, shrink the extension interval
about the given diffeomorphic part.

\begin{bookfigure}
\begin{tikzpicture}[x=3.15cm,y=2.7cm]
\begin{scope}
 \foreach \x in {-1,1}{\draw[guide] (\x,0)--(\x,1);}
 \draw[axisline,->] (-1.08,0)--(1.1,0) node[right]{$x$};
 \draw[axisline,->] (0,-.06)--(0,1.14);
 \foreach \n/\col in {2/sea,6/copper,30/orchid}{
  \draw[\col,thick,domain=-1:1,samples=131] plot (\x,{(abs(\x))^\n});
 }
 \node[below] at (-1,0){$-1$};\node[below] at (1,0){$1$};
 \node[above,boxlabel] at (0,1.2){The folding map $Q_\ell$};
 \node[sea] at (.4,.53){$2$};
 \node[copper] at (.58,.27){$6$};
 \node[orchid] at (.82,.11){$30$};
\end{scope}
\begin{scope}[shift={(1.91,.4)},x=4.55cm,y=1.9cm]
 \draw[axisline,->] (-.05,0)--(1.14,0) node[right]{$t$};
 \draw[axisline,->] (0,-.92)--(0,1.18);
 \draw[guide] (0,1)--(1,1)--(1,0);
 \draw[primary,domain=0:1,samples=60] plot(\x,{-.75+2*\x-.25*\x*\x});
 \node[hot] at (0,-.75){};\node[left] at (0,-.75){$c$};
 \node[left] at (0,1){$1$};\node[below] at (1,0){$1$};
 \node[above,boxlabel] at (.5,1.28){An increasing diffeomorphic part $\phi$};
\end{scope}
\end{tikzpicture}
\caption[The folding map and the diffeomorphic part]{The three powers on the left have orders $2,6,30$.
On the right $\phi(t)=-3/4+2t-t^2/4$. Its derivative stays between
$3/2$ and $2$ even when the graph on the left has become very flat.}
\label{fig:fold}
\end{bookfigure}

\section{The renormalization operator}
\begin{definition}[Restrictive interval and prime step]\label{def:mark}
A \dfn{restrictive interval} of period $q>1$ is a closed proper interval
containing zero in its interior, mapped into itself by $f^q$, whose
first $q$ images starting with itself have disjoint interiors.
At a prime step take the smallest such period and the maximal\index[subject]{prime step|textbf}
symmetric central interval at that period. The adjective \emph{prime}
refers to the step, which may have composite period.
\end{definition}

\begin{definition}[Full cycle]\label{def:full}
A \dfn{full cycle} has $q$ nondegenerate closed intervals $I_j\subset I$,
$0\le j<q$, with disjoint interiors. The central one is
$I_0=[-|a|,|a|]$ where $0<|a|<1$, $f^q(a)=a$.\index[subject]{signed endpoint}
We have $f(I_0)\subset I_1$. For $1\le j<q$,
$f:I_j\to I_{j+1\bmod q}$ is a diffeomorphism onto its target.
We mark a repelling endpoint, meaning $|(f^q)'(a)|>1$, except when
we construct the intervals before checking repulsion or continue
a cycle to a boundary. The \dfn[type of a cycle]{type} is the
order of the time labels $0,\ldots,q-1$ from left to right.
\end{definition}

For points in the central interior the first return to that interior\index[subject]{first return!to a restrictive interval}
is at time $q$ whenever the returning value is interior. The reason
for making the lateral branches onto is that we want to invert them
over the \emph{whole} central interval. We use the normalized map\index[subject]{renormalization!normalized first return|textbf}
\begin{equation}\label{dyn:R}
 Rf(x)=\frac{f^q(ax)}a,\qquad x\in I.
\end{equation}
The derivative of the lateral composition has constant sign, the
product of the signs of the lateral intervals. Its effect on the
input $|x|^\ell$ is to take an increasing function to one with
that sign of monotonicity. The sign must be the sign of $a$.
In fact $f^q(a)=a$ is the right endpoint of $I_0$ in the increasing
case and the left endpoint in the decreasing case, since the whole
image is in $I_0$. Thus $Rf$ has an increasing diffeomorphic part and fixes one.
In particular $(f^q)'(a)>0$, and at a repelling mark $(f^q)'(a)>1$.

\begin{example}[A calculation at period two]\label{ex:two}
Set $\ell=2$, $\phi(t)=-3/4+7t/4$. The two fixed points of $f$\index[subject]{renormalization!example of period two}
are $1$ and $-3/7$. Take $a=-3/7$. Then
\[
 I_0=[-3/7,3/7],\qquad I_1=[-\sqrt{33}/7,-3/7],\qquad
 f(I_0)=[-3/4,-3/7].
\]
Substitution at the two endpoints shows that $f(I_1)=I_0$.
Notice the short extra interval in $I_1$ which is missed by $f(I_0)$.
The derivative at $a$ is $-3/2$, so the derivative of the
second iterate there is $9/4$. We get
\[
 f(ax)=-\frac34+\frac9{28}x^2,\qquad
 Rf(x)=-\frac{35}{64}+\frac{63}{32}x^2-\frac{27}{64}x^4.
\]
In particular $f^2(0)=15/64>0$ and $Rf(0)=-35/64<0$.
Using $|a|$ in the denominator would turn the minimum into a maximum.
This example illustrates a single step. It carries no assertion of
infinite renormalizability.
\end{example}

\begin{bookfigure}
\begin{tikzpicture}[x=3.2cm,y=3.05cm]
\begin{scope}
 \fill[haze] (-.42857,-1) rectangle (.42857,1);
 \fill[copper!11] (-1,-.82065) rectangle (1,-.42857);
 \draw[axisline] (-1,-1) rectangle (1,1);
 \draw[axisline,->] (-1,0)--(1.08,0);
 \draw[axisline,->] (0,-1)--(0,1.08);
 \draw[guide] (-1,-1)--(1,1);
 \draw[ink!65,line width=.75pt,domain=-1:1,samples=95] plot(\x,{-.75+1.75*\x*\x});
 \draw[primary,line width=1.9pt,domain=-.42857:.42857,samples=60] plot(\x,{-.75+1.75*\x*\x});
 \draw[second,line width=1.9pt,domain=-.82065:-.42857,samples=50] plot(\x,{-.75+1.75*\x*\x});
 \draw[primary,line width=2.5pt] (-.42857,-1)--(.42857,-1) node[midway,below=3pt]{$I_0$};
 \draw[second,line width=2.5pt] (-.82065,-1)--(-.42857,-1) node[midway,below=3pt]{$I_1$};
 \draw[guide] (-.82065,-1)--(-.82065,.42857)--(0,.42857);
 \node[hot] at (-.42857,-.42857){};\node[above right] at (-.42857,-.42857){$a$};
 \node[above,boxlabel] at (0,1.13){Two passages under $f$};
\end{scope}
\begin{scope}[shift={(2.5,0)}]
 \draw[axisline] (-1,-1) rectangle (1,1);
 \draw[axisline,->] (-1,0)--(1.08,0);
 \draw[axisline,->] (0,-1)--(0,1.08);
 \draw[guide] (-1,-1)--(1,1);
 \draw[ink!50,densely dashed,domain=-1:1,samples=94] plot(\x,{-.75+1.75*\x*\x});
 \draw[primary,domain=-1:1,samples=94] plot(\x,{(-35+126*\x*\x-27*\x*\x*\x*\x)/64});
 \node[hot] at (0,-.546875){};
 \node[above] at (0,-.52){$-35/64$};
 \node[sea] at (.4,.28){$Rf$};
 \node[above,boxlabel] at (0,1.13){One passage under $Rf$};
 \node[txt,below=4pt] at (0,-1){Dashed curve \quad $f$};
\end{scope}
\end{tikzpicture}
\caption[Two passes and one change of scale]{The maps of Example~\ref{ex:two}.
The two colored arcs on the left are the central and lateral
restrictions. The central interval becomes the entire horizontal axis
of the square on the right, with reversed orientation.}
\label{fig:return}
\end{bookfigure}

\begin{lemma}[The renormalization in the coordinates of the diffeomorphic part]\label{dyn:factor}
\lean{mapping/Universality/Return,mapping/Universality/IntervalInverse,mapping/Universality/RegularVisits,mapping/Universality/InputDiffeomorphisms,mapping/Universality/FactorCoordinates}
Put $S=Q\circ\phi$. If
$Rf=\phi_1(f)\circ Q$ is a full step, then for $0\le t\le1$
\begin{equation}\label{dyn:charts}
 \theta_0(t)=|a|^\ell t,\quad \theta_{j+1}(t)=S(\theta_j(t))
 \ (0\le j<q-1),\qquad
 \phi_1(f)(t)=\frac{\phi(\theta_{q-1}(t))}{a}.
\end{equation}
Each $\theta_j$ is a diffeomorphism onto its image. The renormalized
diffeomorphic part is $C^s$ whenever $\phi$ is $C^s$.
\end{lemma}
\begin{proof}
The first fold at $ax$ equals $|a|^\ell Q(x)$. After this fold the
input to the $j$th copy of the diffeomorphic part, starting with $j=0$, is
$Q(f^j(ax))$. This proves the formula by induction. For $j+1<q$
the value $\phi(\theta_j(t))$ belongs to a lateral interval disjoint
from the interior of $I_0$. It is bounded away from zero, so taking
its absolute value to the power $\ell$ is smooth there with nonzero
derivative. This proves both assertions by composition. In particular
no derivative of $t^{1/\ell}$ at zero occurs.
\end{proof}

\section{Convergence of renormalization and uniqueness of towers}
Write $f_0=f$ and $f_n=R^nf=\phi_n(f)\circ Q$. We call $f$ \dfn[infinitely renormalizable map]{infinitely renormalizable} if the successive prime steps continue indefinitely.
We allow the usual maximal restrictive intervals in this definition.
In Chapter~\ref{ch:words} we explain how the full convention is
recovered on a tail. We require that the successive least periods
be bounded by an integer $B\ge2$. If $q_n$ is their product through\index[subject]{combinatorics!bounded}
the first $n$ steps and $a_n$ the product of the corresponding signed
endpoints, then $q_0=a_0=1$ and
\[
                    f_n(x)=\frac{f^{q_n}(a_n x)}{a_n}.
\]
To prove this formula, compose the affine changes in \eqref{dyn:R}.
The $k$th iterate of a rescaled return is the rescaling of the
$k$th iterate since the intermediate affine maps cancel. In
particular the new period multiplies the old one. We have
$2^n\le q_n\le B^n$. Time in the estimate below counts renormalizations.

\begin{mainthm}[Exponential convergence of renormalization]\label{th:univ}
\lean{mapping/Universality/ExponentialUniversality,mapping/Universality/InitialUniversality,mapping/Universality/ReturnJets,mapping/Universality/CommonReference,mapping/Universality/LimitLetters,mapping/Applications/EntryGraphs,mapping/UniformEntry}
Fix a real $\ell\ge4$, an integer $B\ge2$ and an integer $s\ge3$.\index[subject]{renormalization!exponential convergence}\index[subject]{main theorems!A, exponential convergence}
There is a number $\rho_s=\rho_s(\ell,B)$ with $0<\rho_s<1$ such
that the following holds. Let $f,g$ be normalized as in
\eqref{dyn:normal} with $C^s$ diffeomorphic parts, infinitely renormalizable with
the same combinatorics, bounded by $B$.
Then there is a finite constant $C(f,g,s)$ such that
\begin{equation}\label{eq:univ}
    \norm{\phi_n(f)-\phi_n(g)}_s\le C(f,g,s)\rho_s^n
                 \qquad(n\ge0).
\end{equation}
Every subsequence of depths defining a marked two-sided limit for
one of the maps defines the same limit for the other.
\end{mainthm}

The signed endpoints, the cycles and the full inverses of the diffeomorphic parts
belong to the marking. A limit is taken on each fixed finite window
around the chosen depth. We specify the topology in
Chapter~\ref{ch:towers}. The main structural statement is the following.

\begin{mainthm}[Uniqueness of the bi-infinite tower]\label{th:unique}
\lean{mapping/Universality/UniqueTower,mapping/Universality/TowerCodes,mapping/Universality/UniformOrders,mapping/Applications/EntryGraphs,mapping/UniformEntry}
For the orders and period bounds of Theorem~\ref{th:univ},\index[subject]{tower!uniqueness}\index[subject]{main theorems!B, uniqueness of towers}
every two-sided sequence of admissible prime types occurs on
exactly one marked limit tower. The shift of the levels corresponds
to the shift of the sequence.
\end{mainthm}

\begin{remark}[What must be uniform]
The time at which a map is first well approximated by a tower
may depend on the map. Once every subsequent renormalization stays within
a fixed radius of a tower, a uniform contraction estimate will
take over. This is why changing the starting depth affects the
constant in \eqref{eq:univ} and leaves $\rho_s$ unchanged.
\end{remark}

\section{Varying the critical order}\index[subject]{critical order!variation}
The comparison of shapes at successive renormalizations belongs to
the theory developed by Sullivan \cite{Su}, McMullen \cite{McM}
and Lyubich \cite{Ly}. In that theory complex extensions of
deep renormalizations permit a comparison by quasiconformal changes
of coordinates. In particular a quadratic differential is
a natural way to test the infinitesimal change of a complex
structure. Smania \cite[Section~2.1 and Proposition~3.9]{SmH}
uses horizontal directions in the period-doubling problem.
For the comparison of smooth unimodal maps at quadratic
order see de Melo and Pinto \cite[Section~4.2]{MP}.
For higher even degrees Avila and Lyubich \cite{AL} obtain
exponential contraction along hybrid classes and construct
the full renormalization horseshoe.\index[subject]{renormalization horseshoe}

At a nonintegral order the critical branch cannot extend
holomorphically through the critical point. We can still
vary the order while keeping an analytic diffeomorphic part. This
point of view is useful in the work of Cruz and Smania
\cite{CS} and of Gorbovickis and Yampolsky \cite{GY}
on exponents close to even integers. We will use the \dfn{real bounds} of \cite{CS}. For clarity let us separate
two other questions that arise when we move the order.
\begin{enumerate}
\item Can we follow a tower to a neighboring order while
retaining every mark? We answer this using estimates on
the linearized renormalizations along the entire compact interval
of orders. A lower bound on the radius of continuation
at the even integer alone would leave open how far we
can go.
\item Once we arrive at an even order, what do we need
from complex dynamics? We take a deep renormalization at that
one order, use the complex bounds of Smania
\cite{SmaniaComplex} and construct a symmetric version
of the straightening path of Douady and Hubbard
\cite{DH}. We transport a sign along the path. We do
not apply a contraction theorem on the hybrid class.
\end{enumerate}
Thus the statements on universality and hyperbolicity cited
above give historical context. The specific real and
complex bounds used in the argument are stated in
Theorems~\ref{real:bounds} and~\ref{tr:complex}.

\section{The topological class near a tower}
A level of a limit tower has an analytic diffeomorphic part. Fix such a level
and the sequence of its future types. A linear splitting will single
out the diffeomorphic parts whose future remains close to this particular orbit.
We also have the class given by the itinerary of the critical point.
Why should a nearby diffeomorphic part with this itinerary never make a first
excursion outside the region where the splitting gives estimates?
Finite agreement of symbols by itself gives no answer.

Here is the local result we will need. In it the critical itinerary
of $f$ is the sequence of the signs of $f^j(0)$, $j\ge1$. No sign
is zero for our infinitely renormalizable maps. The space $\ambient$
of auxiliary diffeomorphic parts consists of $\phi\in C^{12}(J,\R)$ satisfying
\begin{equation}\label{eq:ambient}
 \phi(1)=1,\quad\phi'>0,\quad\phi(0)>-1,\quad\ell\phi'(1)>1,
 \qquad \Sch(\phi\circ Q)(x)<0\quad(0<|x|\le1).
\end{equation}
Here $\Sch h=h'''/h'-\tfrac32(h''/h')^2$ is the Schwarzian on
a regular branch. In this space we allow nonnegative critical values.
We use it for an auxiliary comparison between \emph{analytic}
tower maps. We do not impose \eqref{eq:ambient} on the initial maps
of Theorem~\ref{th:univ}.

\begin{mainthm}[The local topological class]\label{th:local}
\lean{mapping/Universality/TowerSlices,mapping/Universality/ClassNeighborhood,mapping/Universality/CrossingGraph,mapping/Universality/ConjugateClass,mapping/UniformEntry}
For $\ell\ge4$ the class in $\ambient$ of the critical itinerary\index[subject]{topological class!local graph}\index[subject]{main theorems!C, local topological class}
of each tower map is locally a Lipschitz graph of codimension one at
its diffeomorphic part. In particular an ambient homeomorphism takes the class to
the middle slice of a product of a Banach ball with an interval.
\end{mainthm}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[guide] (0,0) rectangle (5.8,3.45);
\draw[guide] (8,0) rectangle (13.8,3.45);
\path[fill=haze] (0,0)--(5.8,0)--(5.8,2.45)--(4.8,2)--(3.4,2.38)--(2.9,1.8)--(1.7,1.4)--(1.1,1.6)--(0,1.05)--cycle;
\draw[primary] (0,1.05)--(1.1,1.6)--(1.7,1.4)--(2.9,1.8)--(3.4,2.38)--(4.8,2)--(5.8,2.45);
\fill[haze] (8,0) rectangle (13.8,1.725);
\draw[primary] (8,1.725)--(13.8,1.725);
\foreach \x/\y in {1.1/1.6,2.9/1.8,4.8/2}{
 \draw[move] (\x,.16)--(\x,3.18);
 \node[hot] at (\x,\y){};
 \draw[move] (8+\x,.16)--(8+\x,3.18);
 \node[hot] at (8+\x,1.725){};
}
\draw[orbit,thick] (6.1,1.72)--(7.7,1.72);
\node[txt] at (2.9,-.4){Itinerary class};
\node[txt] at (10.9,-.4){Middle slice};
\end{tikzpicture}
\caption[Flattening a topological class]{Schematic transverse section.
Subtract the graph height along every vertical. The inverse adds
it back. The graph property will be established on a whole ball,
including points whose future has yet to be controlled.}
\label{fig:graph}
\end{bookfigure}

The proof separates into two independent calculations and a comparison.
One calculation bounds the loss of a norm on quadratic differentials.
It supplies a dichotomy and allows us to move the critical order.
The other calculation concerns the sign of a second spatial derivative
on a single inverse itinerary. It supplies the crossing in
Figure~\ref{fig:graph}. They meet when we compare the local stable set with
the topological class. The proofs of Theorems~\ref{th:unique}
and~\ref{th:univ} are completed in Chapter~\ref{ch:closing}.

How smooth is the class itself? The contraction argument uses the
uniqueness of a transverse intersection and the small Lipschitz
constant of the local stable set. We can ask for differentiability
afterwards. This gives another result, now at an arbitrary
diffeomorphic part whose periodic orbits repel.

\begin{mainthm}[Topological classes are Banach manifolds]\label{th:smoothclass}
\lean{mapping/Universality/SmoothClasses,mapping/Universality/FactorTangent,mapping/Applications/EntryGraphs,mapping/UniformEntry}
Fix $\ell\ge4$, $B\ge2$ and an integer $s\ge3$. Suppose\index[subject]{topological class!is a Banach manifold}\index[subject]{main theorems!D, Banach manifold structure}
$f=\phi\circ Q_\ell$ satisfies \eqref{dyn:normal}, has a $C^s$
diffeomorphic part and is infinitely renormalizable with successive least
periods at most $B$. Suppose also that \emph{all} its periodic
orbits repel, including the fixed endpoint $1$. In the affine
space of $C^s$ diffeomorphic parts taking value one at one, the topological
class of $f$ at this order is locally at $\phi$ an embedded
$C^{1,1}$ Banach submanifold of codimension one. Its tangent
vectors are exactly the variations of the diffeomorphic part vanishing at one whose
successive linearized renormalizations are bounded in $C^1$.
\end{mainthm}

Here we use conjugacy on the whole interval. The notation
$C^{1,1}$ means that the derivative in a graph chart is locally
Lipschitz in operator norm. We keep the critical order fixed
when taking this derivative. In particular the theorem applies
at every member of the prescribed infinite topological class in
$\ambient$. At a tower center its tangent is the stable space
of the linearized renormalization operator.
Chapter~\ref{ch:smoothclass} gives the proof and explains what
can go wrong at a neutral endpoint.

\section{The lamination by topological classes}

\stab{
\isym{ell}{\ell}\isym{B}{B}\isymdef{X}{\ambient}\isymdef{Theta B}{\Theta_B}\isymdef{Sigma B}{\Sigma_B}\isymdef{kappa}{\kappa}\isymdef{sigma}{\shift}\isymdef{C kappa}{\klass_\kappa}\isymdef{X kappa pm}{\ambient_\kappa^\pm}\isymdef{L ell B}{\Locus}\isymdef{itin}{\itinerary}%
$\ell,\ B,\ \ambient$&We keep $\ell\ge4$ and an integer $B\ge2$ fixed. The ambient space is the open set of normalized $C^{12}$ diffeomorphic parts in \eqref{eq:ambient}.\\
$\Theta_B,\ \Sigma_B$&The prime types of periods at most $B$ form the alphabet. The space of combinatorics is the set of its one-sided sequences.\\
$\kappa,\ \shift$&A sequence of types, starting at level zero, and the left shift, which erases the first type.\\
$\klass_\kappa,\ \ambient_\kappa^\pm$&These diffeomorphic parts realize the prescribed critical itinerary or lie on its two sides in the order of itineraries.\\
$\Locus,\ \itinerary$&The union of the classes is our locus. The itinerary map assigns a combinatorics to each of its diffeomorphic parts.\\
}

Two diffeomorphic parts with the same itinerary can be joined in their class
if they lie in the same small graph chart. What if they are far
apart? We can first join them twice, once on each side of the
class. In Chapter~\ref{ch:connected} we show why the two paths
give a third one entirely in the class.

We take the prime orders of the cycles of intervals from
Section~\ref{real:types} and set
\[
  \Sigma_B=\Theta_B^{\{0,1,\ldots\}},\qquad
  (\shift\kappa)_j=\kappa_{j+1}\quad (j\ge0).
\]
A cylinder prescribes a finite prefix of the sequence. The
cylinders form a basis of open and closed sets in the product
topology. To $\kappa$ corresponds a prescribed sequence of critical
signs. We write $\klass_\kappa$ for the diffeomorphic parts in $\ambient$ with
these signs. The sets $\ambient_\kappa^-$ and $\ambient_\kappa^+$
are the strict comparisons with this sequence, using the
orientation up to the first discrepancy as in
\eqref{cn:comparison}.

\begin{mainthm}[One class and its two sides]\label{th:connected}
\lean{mapping/Universality/ClassSeparation,mapping/Universality/EntryHypersurface,mapping/Universality/EntryRadius,mapping/Universality/StrictComponents,mapping/Universality/ConnectedClass,mapping/UniformEntry}
For each $\kappa\in\Sigma_B$, the topological class $\klass_\kappa$\index[subject]{topological class!two sides}\index[subject]{main theorems!E, two sides of a class}
is nonempty, closed in $\ambient$ and path connected. It is an
embedded $C^{1,1}$ hypersurface. Its complement has exactly two
connected components. Both are path connected and
\[
  \ambient\setminus\klass_\kappa
     =\ambient_\kappa^-\sqcup\ambient_\kappa^+,\qquad
  \partial_{\ambient}\ambient_\kappa^-
     =\klass_\kappa=\partial_{\ambient}\ambient_\kappa^+ .
\]
\end{mainthm}

If we change a type very far out in the future, can we use the
same transverse lines? We give the answer in
Chapter~\ref{ch:plaques}. Write
\[
  \Locus=\bigcup_{\kappa\in\Sigma_B}\klass_\kappa,\qquad
  \itinerary(\phi)=\kappa\quad\text{when }\phi\in\klass_\kappa .
\]
Here and below the topology on this union is the one induced by
the $C^{12}$ norm.

\begin{mainthm}[The family of classes]\label{th:lamination}
\lean{mapping/Universality/FamilyLamination,mapping/Universality/ClassLamination,mapping/Universality/PlaqueChains,mapping/Universality/PlaqueChanges,mapping/Universality/PlaqueTangent,mapping/Universality/PlaqueHolder,mapping/Universality/JointSlopes,mapping/UniformEntry}
The set $\Locus$ is closed in $\ambient$ and carries a topological\index[subject]{lamination by topological classes}\index[subject]{main theorems!F, lamination}
lamination of codimension one with $C^{1,1}$ leaves. Its leaves
and its connected components are precisely the classes
$\klass_\kappa$. The local transverse parameter ranges over a
cylinder in $\Sigma_B$. In a common graph chart the tangent
spaces vary locally with exponent $1/2$ in the transverse height,
in the sense of \eqref{lm:holder}.
\end{mainthm}

Renormalization discards the first type. To determine what information
survives, we compare the two maps at the same depth.

\begin{mainthm}[Global stable sets]\label{th:globalstable}
\leancurrent{mapping/Universality/RenormalizationStatements,mapping/Universality/StatementProofs,mapping/Universality/StableFamily,mapping/Universality/StableClasses,mapping/Universality/StableReturns,mapping/Universality/ObservedReturns,mapping/Universality/FamilyLamination,mapping/UniformEntry}
Let $f=\phi\circ Q_\ell$ and $g=p\circ Q_\ell$ with\index[subject]{global stable set}\index[subject]{main theorems!G, global stable sets}
$\phi,p\in\Locus$. Thus $f$ and $g$ are infinitely renormalizable.
Their combinatorics are bounded by $B$ but may differ. We have
\[
 \norm{\phi_n(f)-\phi_n(g)}_{12}\longrightarrow0
 \quad\Longleftrightarrow\quad
 \shift^N\itinerary(\phi)=\shift^N\itinerary(p)
     \quad\text{for some }N\ge0 .
\]
The convergence is exponential. Within $\Locus$ the global
stable set of each member is dense. Its connected components
are the individual topological classes it contains.
\end{mainthm}

Chapter~\ref{ch:stablefuture} explains how the stable set can
be dense while its components are closed. All three results
concern the space \eqref{eq:ambient}. The restriction to this
space in the global arguments leaves the hypotheses of
Theorems~\ref{th:univ} and~\ref{th:smoothclass} unchanged.

\section{Regularity of the conjugacy in phase space}\label{sec:phasegoals}
\stab{
\isym{f}{f}\isymdef{g}{g}\isymdef{H}{H}\isymdef{H m}{H_m}\isymdef{P m}{\mathcal P_m}\isymdef{M qs H}{\qsconst(H)}%
$f,\ g,\ H$&Two infinitely renormalizable maps with the same bounded combinatorics and their increasing conjugacy on $I$.\\
$H_m,\ \mathcal P_m$&The conjugacy after $m$ renormalizations and the postcritical set of $R^m f$.\\
$\qsconst(H)$&The least constant comparing the images of adjacent intervals of equal length.\\
}
We measure the distortion of an increasing homeomorphism $H$ of $I$
on pairs of adjacent intervals of equal length. Write
\[
 \log \qsconst(H)=\sup_{x-r,x+r\in I,\ r>0}
 \left|\log\frac{H(x+r)-H(x)}{H(x)-H(x-r)}\right|.
\]
We call $H$ \dfn[quasisymmetric map]{quasisymmetric} if this supremum is finite.

\begin{mainthm}[Quasisymmetry in phase space]\label{th:qs}
\leancurrent{mapping/Universality/RenormalizationStatements,mapping/Universality/StatementProofs,mapping/UniformEntry,mapping/Universality/PhaseUniversality,mapping/Universality/ChartConjugacy,mapping/Universality/ExteriorPassage,mapping/Universality/ExteriorTriples,mapping/Universality/TerminalReturns}
Fix a real order $\ell\ge4$ and an integer $B\ge2$. Let $f$ and $g$\index[subject]{quasisymmetric conjugacy}\index[subject]{main theorems!H, quasisymmetric conjugacy}
be unimodal maps of critical order $\ell$ with normalized $C^3$
diffeomorphic parts as in \eqref{dyn:normal}. Suppose that $f$ and $g$
are infinitely renormalizable with the same combinatorics, bounded by $B$.
If all periodic orbits of both maps repel, including the fixed endpoint
$1$, then there is a unique increasing conjugacy $H$ from $f$ to $g$,
and $H$ is quasisymmetric.

Even without the repulsion hypothesis at the initial level, for all
sufficiently large $n$ there is an increasing conjugacy $H_n$ from
$R^nf$ to $R^ng$ satisfying
\begin{equation}\label{qs:rate}
 \log \qsconst(H_n)\le C(\ell,B)\norm{\phi_n(f)-\phi_n(g)}_2
             \le C(f,g)\rho_3^n ,
\end{equation}
where $\rho_3<1$ is the rate in Theorem~\ref{th:univ} for $s=3$.
\end{mainthm}

A postcritical point lies in a nested sequence of return intervals.
This allows us to control secants with one endpoint in the postcritical
set of $R^m f$, which we denote by
\[
  \mathcal P_m=\overline{\{(R^m f)^k(0):k\ge0\}}.
\]
We include zero.

\begin{mainthm}[Postcritical regularity]\label{th:post}
\leancurrent{mapping/Universality/RenormalizationStatements,mapping/Universality/StatementProofs,mapping/UniformEntry,mapping/Universality/ConjugacyOnClosure,mapping/Universality/ExponentialInducing,mapping/Universality/OrbitAddress,mapping/Universality/ChordLimit,mapping/Universality/TerminalStep,mapping/Universality/AddressSum,mapping/Universality/RigidityWhitney,mapping/Universality/RigiditySecants}
Fix a real order $\ell\ge4$ and an integer $B\ge2$. Let $f$ and $g$\index[subject]{postcritical set!regularity of the conjugacy}\index[subject]{main theorems!I, postcritical regularity}
be infinitely renormalizable unimodal maps of critical order $\ell$
with normalized $C^3$ diffeomorphic parts and the same combinatorics,
bounded by $B$. Suppose every periodic orbit of each map repels,
including the fixed endpoint $1$. Let $H_m$ be the increasing conjugacy
from $R^m f$ to $R^m g$ given by Theorem~\ref{th:qs}.

There are $0<\zeta,\vartheta<1$ depending only on $\ell,B$ and
$C<\infty$ depending on $f,g$ such that for every $m\ge0$,
$H_m$ is differentiable on $I$ at each $x\in\mathcal P_m$, with
\begin{equation}\label{qs:postrate}
 H_m'(x)>0,\qquad |\log H_m'(x)|\le C\rho_3^m .
\end{equation}
For every $y\in I\setminus\{x\}$ we have
\begin{equation}\label{qs:postsec}
 \left|\log\frac{H_m(y)-H_m(x)}{y-x}-\log H_m'(x)\right|
                  \le C\vartheta^m |y-x|^\zeta .
\end{equation}
In particular $H=H_0$ is $C^{1+\zeta}$ on $\mathcal P_0$ in the
sense of Whitney, with its actual derivative there. More precisely,
for $x,y\in\mathcal P_m$,
\[
 \begin{aligned}
 |H_m'(y)-H_m'(x)|&\le C\vartheta^m |y-x|^\zeta,\\
 |H_m(y)-H_m(x)-H_m'(x)(y-x)|&\le C\vartheta^m |y-x|^{1+\zeta}.
 \end{aligned}
\]
The second bound holds for every $y\in I$.
\end{mainthm}

We prove Theorem~\ref{th:qs} in Chapter~\ref{ch:phase} and
Theorem~\ref{th:post} in Chapter~\ref{ch:post}. At zero the
derivative is the limit of the ratios of the signed scales.
A lateral interval calls for a different coordinate. We complete
the return on that interval before comparing the two scales.

\section{Universality in parameter space}\label{sec:paramgoals}
\stab{
\isymdef{f t}{f_t}\isymdef{phi t}{\phi_t}\isymdef{t}{t_*}\isym{R}{R}\isymdef{R}{\markop}\isymdef{phi}{\phi_*}\isymdef{T}{T}\isymdef{delta}{\delta}\isymdef{s n}{s_n}\isymdef{t n}{t_n}%
$f_t,\ \phi_t,\ t_*$&A family, its diffeomorphic parts and a parameter with infinitely many period doublings.\\
$R,\ \markop,\ \phi_*$&The period-doubling renormalization operator, its action on diffeomorphic parts and the fixed point. In general $\phi_{t_*}\ne\phi_*$.\\
$T,\ \delta$&The linearized renormalization at $\phi_*$ and its expanding eigenvalue.\\
$s_n,\ t_n$&Where the cycle of least period $2^n$ is superattracting and where it doubles on the way to $t_*$.\\
}
Theorem~\ref{th:smoothclass} gives us a way to test whether a
curve crosses a class transversely. What can we see along such a
curve? Take $f_t=\phi_t\circ Q_\ell$ as in \eqref{dyn:normal},
at a fixed real order $\ell\ge4$. We use only the doubling type.
If $-d$ is the negative fixed endpoint of its central interval,
\[
 Rf(x)=\frac{f^2(-dx)}{-d},\qquad
 Rf=(\markop\phi)\circ Q_\ell .
\]
The constant two-sided word gives a fixed point $\phi_*$
by Theorem~\ref{th:unique}. Write $T$ for the linearized renormalization
there, including the variation of $-d$. We call a cycle \dfn[neutral cycle]{neutral} when its multiplier has absolute value one, and always count the
period of the cycle by its least period.

\begin{mainthm}[Parameter universality for the period-doubling cascade]\label{th:cascade}
\leancurrent{mapping/Universality/RenormalizationStatements,mapping/Universality/StatementProofs,mapping/UniformEntry,mapping/Universality/ParameterUniversality,mapping/Universality/PrincipalCascade,mapping/Universality/LiftFlip,mapping/Universality/PrincipalSide,mapping/Universality/ScalingLaw,mapping/Universality/GeometricCalculus,mapping/Universality/UniversalPosition}
Suppose $t\mapsto\phi_t$ is $C^2$ into $C^4(J)$ on an open interval\index[subject]{universality!in parameter space}\index[subject]{main theorems!J, parameter universality}
about $t_*$. Assume that $f_{t_*}$ is infinitely renormalizable
with period-doubling combinatorics, that every periodic orbit
of $f_{t_*}$ repels, including $1$, and that
$\dot\phi_{t_*}$ is outside the tangent hyperplane in $\Bsp^4$ of
Theorem~\ref{th:smoothclass}.

There is a side of $t_*$ on which, in a fixed one-sided neighborhood,
for every sufficiently large $n$ there is exactly one parameter $t_n$
with a neutral cycle of least period $2^n$. Its multiplier is $-1$ and the doubling is nondegenerate. The parameters converge strictly monotonically to
$t_*$. There are $A\ne0$ and $0<\theta<1$ such that
\begin{equation}\label{pu:rate}
 t_n-t_*=A\delta^{-n}(1+O(\theta^n)),\qquad
 \frac{t_n-t_{n-1}}{t_{n+1}-t_n}=\delta+O(\theta^n).
\end{equation}
Here $\delta=\delta(\ell)\ge2$ is the unique expanding eigenvalue of $T$.
On the same side there is exactly one superattracting parameter
$s_n$ of least period $2^n$ for each sufficiently large $n$.
These parameters obey the same estimates with a different nonzero
leading constant. From $s_n$ towards $t_*$ we encounter successively
$t_n$, $s_{n+1}$ and $t_{n+1}$.
Moreover, there is a number $\omega_\ell\in(\delta^{-1},1)$,
the same for every transverse family, such that
\[
 \frac{t_n-t_*}{s_n-t_*}=\omega_\ell+O(\theta^n),\qquad
 \frac{t_{n+1}-t_n}{s_{n+1}-s_n}=\omega_\ell+O(\theta^n).
\]
\end{mainthm}

In Chapter~\ref{ch:cascade} we follow the attracting orbit on
the whole interval between two doublings.
Proposition~\ref{pu:position} locates the superattracting
parameter as a fraction of that interval. On the other side
there are infinitely many other sequences with the same periods
and limiting ratio. Theorem~\ref{pu:others} explains how the gaps
distinguish the principal sequence. Theorem~\ref{th:pure} supplies
the transversality hypothesis for $f_t(x)=t+(1-t)|x|^\ell$ and
for $x\mapsto |x|^\ell+c$. The principal cascade approaches the
Feigenbaum parameter from the right in both coordinates, with
the same $\delta$, by Theorem~\ref{pu:pure}.

\section{Hyperbolicity on the set of limit maps}\label{om:main}
Theorem~\ref{th:unique} gives an invertible shift on towers. Suppose
we forget every level except level zero. Is renormalization still
invertible on the resulting set of maps? And in which space can we
differentiate it?

Fix the order $\ell$, a bound $B$ on the step periods and an integer
$s\ge3$. Let $f$ run through the infinitely renormalizable maps
in \eqref{dyn:normal} with this order and bound and with
$\phi\in C^s(J)$. First keep $f$ fixed. Its
\dfn[omega-limit set]{ordinary omega-limit set} is
\[
  \omega_R(f)=\{g=\phi_g\circ Q_\ell:
         \phi_{n_k}(f)\to\phi_g\text{ in }C^s(J)
                          \text{ for some }n_k\to\infty\}.
\]
Now let the initial map vary. We call
\[
             \Omega_{\ell,B}=\bigcup_f\omega_R(f)
\]
the \dfn[omega-limit set!of all maps]{omega-limit set of all maps}
of this order and period bound. We have taken the limits along
each orbit before forming the union. Why should such a union be
closed? A single orbit will suffice to produce all its points.
The same orbit works for every $s$, which explains the omission
of $s$ from the notation.

For a limit map $g$ we vary only $\phi_g$, keeping the order fixed. If $D$ is a bounded
symmetric complex neighborhood of $J$, put
\[
 \mathcal A(D)=\{v\in H^\infty(D):v(\bar z)=\overline{v(z)},\
 v(1)=0\}.
\]
This is a real Banach space in the supremum norm. Our coordinates
are in $1+\mathcal A(D)$. In particular a non-even critical order
poses no requirement of holomorphy of $g$ through zero.

\begin{mainthm}[The full shift on the set of limit maps]\label{th:omegaK}
\leancurrent{mapping/Universality/OmegaGlobalK,mapping/Universality/OmegaUniformK,mapping/Universality/OmegaUniformGraph,mapping/Universality/OmegaAllMaps,mapping/Universality/OmegaAllInputs,mapping/Universality/OmegaGlobalAnalytic,mapping/Universality/OmegaGlobalRate,mapping/Universality/OmegaIntervalK,mapping/Universality/OmegaK,mapping/Universality/OmegaPresentation,mapping/Universality/OmegaIndependence,mapping/Universality/OmegaRealization,mapping/Universality/OmegaPhysicalRate,mapping/Universality/OmegaExtension,mapping/Universality/OmegaOpen,mapping/Universality/OmegaHyperbolic,mapping/Universality/OmegaTrace,mapping/Universality/OmegaNormProjection,mapping/Universality/OmegaGrowth,mapping/Universality/OmegaIsometry,mapping/Universality/OmegaAtlas,mapping/Universality/OmegaRank,mapping/Universality/OmegaImplicit,mapping/Universality/OmegaNormalized,mapping/Universality/OmegaRestriction,mapping/Universality/OmegaPhysical,mapping/Universality/OmegaOperator,mapping/Universality/OmegaReal,mapping/Universality/OmegaEndpoint,mapping/Universality/OmegaClosedInput,mapping/Universality/OmegaPeriods}
Fix $\ell=2$ or a real $\ell\ge4$ and integers $B\ge2$, $s\ge3$.\index[subject]{two-sided shift}\index[subject]{omega-limit set!uniform hyperbolicity}\index[subject]{main theorems!K, full shift on the limit maps}
The set $\Omega_{\ell,B}$ is compact. Taking uniform limits of the
maps $R^{n_k}f$ on $I$ gives the same set with the same topology.
There is a parameter $-1<c<0$, independent of $s$, for which the infinitely renormalizable
power map $p_c(x)=c+(1-c)|x|^\ell$ has step periods at most $B$ and
\[
                   \Omega_{\ell,B}=\omega_R(p_c).
\]
Renormalization is a homeomorphism of $\Omega_{\ell,B}$ onto
itself. Reading the prime types along the entire orbit gives a
homeomorphism $\tau$ onto the full two-sided shift, with\index[subject]{full shift}
\[
    \tau:\Omega_{\ell,B}\longrightarrow\Theta_B^{\Z},\qquad
                      \tau\circ R=\sigma\circ\tau ,
\]
where $\sigma$ shifts the letters one place to the left.
For each initial map $f$ the image $\tau(\omega_R(f))$ consists
exactly of the words whose every finite central block occurs
arbitrarily late in the types of $f$.

In finitely many analytic charts on the diffeomorphic parts, $R$
extends to a real analytic map on an open neighborhood of
$\Omega_{\ell,B}$, locally with relatively compact image and with
compact Fr\'echet derivative. The whole set is uniformly hyperbolic.
At each $g\in\Omega_{\ell,B}$ the invariant splitting satisfies
\[
       \mathcal A(D_g)=E_g^s\oplus E_g^u,\qquad
       \operatorname{codim}E_g^s=\dim E_g^u=1 .
\]
The charts can all be modeled on one Banach space of bounded
holomorphic functions on the disk. For each sufficiently large $h$,
one domain $D$ in the original input coordinate suffices for $R^h$.

More precisely, let $q_n(g)$ be the period of the restrictive
interval at depth $n$ in the coordinates of $g$, the product of its
first $n$ step periods. There is $c_{\rm u}>0$ such that
\begin{equation}\label{om:periodrate}
 \|D(R^n)_g\cdot v\|_{\mathcal A(D_{R^ng})}
 \ \ge\ c_{\rm u}\,q_n(g)\,\|v\|_{\mathcal A(D_g)}
 \qquad(g\in\Omega_{\ell,B},\ v\in E_g^u,\ n\ge1).
\end{equation}
For the common domain the same assertion holds at block times.
\end{mainthm}

Here $D_g$ is the chart domain at $g$. Theorem~\ref{om:omega}
recovers the preceding map for every real $\ell\ge2$. The order
restriction enters the coding and splitting in Section~\ref{om:analytic}.
The topology there agrees with that of $\Omega_{\ell,B}$, even
when the initial diffeomorphic parts are not analytic.

We now vary the power map. Theorem~\ref{pu:pure} proves the following result.

\begin{mainthm}[The power family as a global transversal]\label{th:pure}
\leancurrent{mapping/UniformEntry,mapping/Universality/CriticalConjugacy}
For every real $\ell\ge2$, each infinite sequence of prime types\index[subject]{main theorems!L, power family as a global transversal}\index[subject]{pure powers!global transversal}\index[subject]{topological class!transversality of the power family}
of bounded periods is realized by $x\mapsto |x|^\ell+c$ at exactly
one real parameter $c$.

Fix $\ell=2$ or a real $\ell\ge4$ and an integer $s\ge3$.
Let $f$ be infinitely renormalizable with bounded combinatorics
and all periodic orbits repelling, including the fixed endpoint,
as in Theorem~\ref{th:smoothclass}.
After normalization the family crosses the topological class of $f$
exactly once and transversely in the space of $C^s$ diffeomorphic
parts. In particular it is transverse at the Feigenbaum parameter.
\end{mainthm}

\section{The range of critical orders}\label{an:start}\index[subject]{critical order!range of the main theorems}
To reach an order $\ell\ge2$ we follow a tower from $\ell$ to the
first even order $d=2\lceil\ell/2\rceil$ at or above it.
At each intermediate order $u$ we ask whether transfer from the
strip of height $u$ to the strip of height one can increase the
norm of a symmetric test. The norm may depend on $u$.
For the norm of Chapter~\ref{ch:conformal}, Lemma~\ref{an:unit}
lets us check \eqref{an:hyp} one test at a time.

\begin{normtheorem}[Conditional extension]\label{an:goal}
\lean{mapping/UniformEntry,mapping/Universality/NormDichotomy,mapping/Universality/SolidNorm,mapping/Universality/FourProperties,mapping/Universality/NormComparison,mapping/Universality/ConditionalOrders,mapping/Universality/QuadraticComparison,mapping/Universality/AbstractNorm,mapping/Universality/EvenEndpoint,mapping/Applications/TowerRank,mapping/Universality/FoldRegularity,mapping/Universality/PhaseUniversality,mapping/Universality/ConjugacyOnClosure,mapping/Universality/DoublingBase,mapping/Universality/UniversalPosition}
Fix $\ell\ge2$ and an integer $B\ge2$. Suppose that for each\index[subject]{norm!four hypotheses}
$u\in[\ell,d]$ with $u>2$ there is a norm satisfying the four
hypotheses below. Then Theorems A--J hold at $\ell$, with their
other assumptions and quantifiers unchanged. In H and I we may
use the same rate $\rho_3$ as in A. In J both $\delta$ and
$\omega_\ell$ are independent of the transverse family.
\end{normtheorem}

The same hypotheses give Theorem~\ref{th:omegaK} by
Theorems~\ref{th:unique}, \ref{lin:dynamics} and~\ref{rk:one}.
For Theorem~\ref{th:pure} we combine Theorem~\ref{th:smoothclass}
with Corollary~\ref{sl:expand} to compute the distance to the
tangent hyperplane in both coordinates (Theorem~\ref{pu:pure}).

Here $I_\Omega(F)=\int_\Omega|F|\dA$ is area. We use the strip
$S_u=\{z:0<\im z<u\}$ and the transfer $\T_u$ of
Definition~\ref{p:transfer}. The precise class of tests matters.
\subsection{The four hypotheses}
Fix $u>2$. On each simply connected proper domain suppose we have
a norm $\abstractnorm$ on a solid vector space of measurable coefficients, containing
all integrable holomorphic coefficients. It depends only on the modulus
and is monotone in the modulus. Solidity means that a coefficient
dominated in modulus by one in the space also belongs to it.
For holomorphic coefficients assume
$ I_\Omega\le\abstractnorm_\Omega\le C_u I_\Omega$.
We suppress the dependence on $u$. Here are the four hypotheses.
They are the first four of the seven properties of
Section~\ref{d:sevensec}, asked at the single order $u$. The fourth
property asks in addition that the inequality be strict. The proofs
of Theorems A--J do not use this, so we do not assume it here.

\normlead{Invariance.}
Conformal bijections act isometrically on quadratic differentials,
as do reflections with conjugation.

\normlead{Disjoint restriction.}
If the $\Omega_j$ form a finite family of pairwise disjoint simply
connected subdomains of $\Omega$ and $W=\Omega\setminus\bigcup_j\Omega_j$, then
\begin{equation}\label{an:cut}
 \abstractnorm_\Omega(F)\ge
 \sum_j\abstractnorm_{\Omega_j}(F|_{\Omega_j})+\int_W |F|\dA.
\end{equation}
We use this for measurable coefficients in the space. In particular
a conformal injection acts by a nonexpanding pullback, by factoring it
through its image.

\normlead{Scalar concavity.}
For measurable $a_*,b_*\ge0$, the map
$x\mapsto\abstractnorm_\Omega(\sqrt{a_*+xb_*})$ is concave on
$[0,\infty)$ whenever all its values are finite.

\normlead{Nonexpansion on tests.}
For a test differential $\stripQ$ invariant under reflection about the
middle line of $S_u$ with conjugation, assume
\begin{equation}\label{an:hyp}
                  \abstractnorm_{S_1}(\T_u\stripQ)\le \abstractnorm_{S_u}(\stripQ).
\end{equation}
The tests of Chapter~\ref{ch:pullback} are logarithmic pullbacks of Cauchy kernels of
finite real sums of evaluations annihilating affine functions. Reflection
preserves the tests. The transfer sees only the symmetric part, so
\eqref{an:hyp} holds on all tests by the triangle inequality. At $u=2$
we take area, for which this follows from the two-layer identity.
By Lemma~\ref{an:layers} area works at every even order.
Theorem~\ref{gap:parity} shows that these are precisely the orders
at which it works. The norm in the hypothesis may vary with $u$.

\begin{proof}[Proof of Theorem~\ref{an:goal}]
At each order, Proposition~\ref{an:target} bounds the sum of the
combined functionals independently of the length of the block.
Theorem~\ref{lin:dynamics} then gives a dichotomy on the whole
interval. The proof of Theorem~\ref{per:towers} uses the inverse of
the difference equation, before the dimension of the unstable space
is known. Thus we can move a given tower to $d$. The real and complex
bounds and the sign argument through Theorem~\ref{tr:entry} apply
unchanged. At $d$ we use the norm of Chapter~\ref{ch:conformal}.
The layers are complete. Properties 1 and 2 give nonexpansion
there, and property 6 gives the restriction estimate in
Proposition~\ref{an:even}. We compute the dimension there and carry
it back along the path of towers in Theorem~\ref{rk:one}. The proofs of
A--G now use the same splitting, expansion and transversality as in
the case $\ell\ge4$.

There is a point to check in passing from A to H. For $2<\ell\le3$
the folding map has no third derivative at zero. Lemma~\ref{qs:weight}
shows how to compare finite iterates through a critical point.
We estimate the product of their first two derivatives and divide
by the first derivative only on expanding branches. The proof of
H in Chapter~\ref{ch:phase} then applies. The inverse charts in
Chapter~\ref{ch:post} require two derivatives on regular branches.
Thus I retains the estimate for a secant with its other endpoint
anywhere in $I$.

For J apply the same norm hypothesis with period bound two. By B
the constant doubling word gives a fixed tower, and D detects
transversality at the original diffeomorphic part. The marked renormalizations in
Chapter~\ref{ch:cascade} evaluate each power after the first fold
away from zero. At a doubling the whole cycle avoids zero.
The comparison at a superattracting parameter uses the critical
value itself. This gives J, including Proposition~\ref{pu:position},
and the same argument gives Theorems~\ref{pu:hyperbolic},
\ref{pu:others} and~\ref{pu:pure}.
\end{proof}

\begin{normproposition}[A threshold and its verification]\label{an:threshold}
\lean{mapping/UniformEntry,mapping/Universality/NormDichotomy,mapping/Universality/EnergyProperties,mapping/Universality/FourComparison,mapping/Universality/FourOrders,mapping/Universality/RemainderBound,mapping/CheckMainDependencies}
Fix $\ell_0\ge2$. Suppose that for each $u\ge\ell_0$ with\index[subject]{critical order!threshold}
$2<u<4$ there is a norm satisfying the four hypotheses.
Then Theorems A--J hold for every real $\ell\ge\ell_0$.
In particular all ten theorems hold unconditionally at $\ell=2$
and for every real $\ell\ge4$.
\end{normproposition}
\begin{proof}
For $u\ge4$ choose the norm $M$ of Chapter~\ref{ch:conformal}, on
the measurable coefficients of finite cost as in
Definition~\ref{measnorm}. By Proposition~\ref{solid} it is a norm on
a solid space, it depends only on the modulus and is monotone in the
modulus, and on holomorphic coefficients it lies between the area and
three times the area. Theorem~\ref{three} gives invariance,
\eqref{an:cut} and scalar concavity, at every order.
Theorem~\ref{s:four} gives \eqref{an:hyp} at each $u\ge4$. This is
the only place in the verification where the lower endpoint enters.
Theorem~\ref{d:Mseven} collects these statements.

Now let $\ell\ge\ell_0$. At every $u\in[\ell,d]$ with $u>2$
we can use the assumed norm if $u<4$ and $M$ otherwise.
Apply Theorem~\ref{an:goal}. For $\ell_0=4$ the extra hypothesis
is empty. At $\ell=2$ we have $[\ell,d]=\{2\}$, so
Theorem~\ref{an:goal} applies directly.
\end{proof}

\begin{normremark}[Which summability do we need?]
In Theorem~\ref{d:sum} the critical order may change at every step.
Even the nonexpansion inequalities need not telescope if each step
uses a different norm. At a fixed order they do telescope, but this
only bounds the norms of the successive tests. Theorem~\ref{d:sum}
obtains a sum from a further property of the norm, the fifth of
Section~\ref{d:sevensec}, with one norm at all the orders of the
product.

For A--J we work at one order at a time. We need summability for
the dimension calculation only at $d$. We carry back the dimension
without carrying back a decay estimate. In particular we need no
property 5 at any intermediate order. We make no claim that the
four hypotheses imply Theorem~\ref{d:sum} or strict decrease.
\end{normremark}

\begin{normremark}[An immediate distinction]
The exact equality $M_\Omega((g')^2)= I_\Omega((g')^2)$ for
a univalent function $g$ of finite image area needs more than the four
hypotheses. Multiplying the norm by two preserves all four and changes
this equality. The definition of $M$ enters only in the verification of the hypotheses for that norm, in
Chapters~\ref{ch:conformal} and~\ref{ch:contraction}.
\end{normremark}

\subsection*{One symmetric test at a time}
For the norm $M$ of Chapter~\ref{ch:conformal}, the first three
hypotheses and comparison with area already hold. Thus for
$2<\ell<4$ it remains to check \eqref{an:hyp} at each
$u\in[\ell,4)$. The endpoint four is covered by Theorem~\ref{s:four}.
How much freedom do we have in choosing a density for a test?

On a domain $\Omega$, write $\M(\Omega)$ for the cone of admissible
densities of Definition~\ref{cone}. For a differential $q$, its
energy against $m$ is $E_\Omega(q,m)=\int_\Omega |q|^2/m\,\dA$.
Formula~\eqref{product} identifies $M_\Omega(q)^2$ with the infimum
of this energy over admissible densities of mass one.

\begin{normlemma}[A choice of density for one test]\label{an:unit}
\leancurrent{mapping/Universality/OneStepChoice,mapping/Universality/NormalizeMass}
Fix $u>2$ and a symmetric test differential $\stripQ$ as in
\eqref{an:hyp}. Choose $m_j\in\M(S_u)$ of mass one with finite
energies tending to $M_{S_u}(\stripQ)^2$. Suppose that for all
sufficiently large $j$ there is an $n_j\in\M(S_1)$ of mass one with
\[
 E_{S_1}(\T_u\stripQ,n_j)+\delta
 \le E_{S_u}(\stripQ,m_j)+\varepsilon_j,
 \qquad \varepsilon_j\longrightarrow0,
\]
where $\delta\ge0$ is independent of $j$. Then
\[
 M_{S_1}(\T_u\stripQ)^2+\delta\le M_{S_u}(\stripQ)^2 .
\]
In particular $\delta=0$ suffices for nonexpansion, and a positive
$\delta$ gives strict decrease on this test.
\end{normlemma}
\begin{proof}
The square of the output norm is at most $E_{S_1}(\T_u\stripQ,n_j)$
for every such $j$. Use the displayed inequality and let $j$ tend
to infinity.
\end{proof}

The densities $n_j$ may depend on $\stripQ$ as well as on $m_j$.
We need only one minimizing sequence for each test. We can therefore
try this comparison before looking for a positive operator on all
densities. Reflection then gives the inequality on all tests as
above. Finding such choices at every required order between two
and four remains open for $M$.

\section{Three ways to compare two maps}

Take two maps with different first types and the same subsequent
types. When the alphabet has two or more elements, we can obtain
such a pair from Theorem~\ref{th:unique}. They cannot be conjugate.
Nevertheless Theorem~\ref{th:univ} applies as soon as we take
one renormalization of each. A local graph for a prescribed itinerary
therefore calls for a finer test than eventual convergence.
The table records the distinctions that we shall use.

\gtab{Information about the pair}{Conclusion and where it enters}{
The maps have the same critical signs from time one. Their diffeomorphic parts belong to $\ambient$.&
The whole itineraries agree. We obtain conjugacy on $I$ by Proposition~\ref{sc:order}.\\[4pt]
A nearby $C^{12}$ diffeomorphic part in $\ambient$ realizes a tower's prescribed combinatorics.&
A scalar fixed point and uniqueness on a transverse line identify the local stable set in Proposition~\ref{pl:identify}.\\[4pt]
A marked future stays close to the tower at every depth in the strong norm.&
The centered estimate \eqref{pl:center} gives the decay in Proposition~\ref{pl:capture} before we study differentiability.\\[4pt]
The diffeomorphic parts in $\Locus$ agree in their prime types after a common depth.&
They belong to the same global stable set by Proposition~\ref{st:tail}. The first few types can still distinguish their components.\\
}

Chapters~\ref{ch:smoothclass}--\ref{ch:stablefuture} return to an individual diffeomorphic part
after the exponential comparison. There we use a linearized
return to recognize tangent vectors. The order of these arguments
will also matter when we formalize the proof.

\leanstep{Use separate types for a spatial map, a diffeomorphic part and a
marked step. Store the signed endpoint together with the equation
$f^q(a)=a$. The equation for products of charts is then an induction
on a finite list. In the target inequality quantify $\rho_s$ before
the pair $(f,g)$ and the prefactor after the pair.}


\chapter*{A history of the problems}
\markboth{A history of the problems}{}
\addcontentsline{toc}{chapter}{A history of the problems}
\label{ch:background}
\setcounter{secnumdepth}{0}
\bookmarksetup{depth=2}

Two scaling laws arise in a period-doubling cascade.\index[subject]{period-doubling cascade} At the
accumulation parameter, the lengths of successive restrictive
intervals determine a scale in phase space.\index[subject]{universality!in phase space} The spacings of the
parameters at which the critical point has successive periods
$2,4,8,\ldots$ determine a second scale in parameter space.\index[subject]{universality!in parameter space}
The universality conjecture predicts that, for transverse families,
both limiting ratios depend only on the critical order.

Renormalization relates the first ratio to the geometry of a fixed
point and the second to the derivative of the operator at that
point. When the combinatorics varies from one return to the next,
we must compare maps along an entire orbit of renormalization.
We begin with the extremal problem that furnished the means of
making this comparison.

\section{The origins of the extremal problem}\label{history:teich}
\index[subject]{extremal quasiconformal map}\index[subject]{Teichmuller space@Teichm\"uller space!universal}%
\normlead{The 1930s.}
Gr\"otzsch's rectangle problem~\cite{Grotzsch}\index[subject]{Grotzsch's rectangle problem@Gr\"otzsch's rectangle problem}\index[subject]{historical background!1930s, extremal maps} illustrates the
role of area in estimating the distortion of a map. Consider
quasiconformal maps of the unit square onto a rectangle of width
$K>1$ and height one, with corresponding vertices prescribed.
The horizontal stretch has maximal dilatation\index[subject]{maximal dilatation} $K$. For any
competitor $H$, denote its maximal dilatation by $K(H)$ and its
Jacobian by $J_H$. Almost every horizontal segment has image of
length at least $K$. Cauchy--Schwarz on each such segment,
followed by integration in the vertical direction, gives
\[
 K^2\le \int_{(0,1)^2}|H_x|^2\dA
     \le K(H)\int_{(0,1)^2}J_H\dA=K(H)\,K .
\]
Thus the horizontal stretch is extremal.

\index[subject]{quadratic differential!natural coordinate}%
In 1939 Teichm\"uller~\cite{TeichQ} used a holomorphic quadratic
differential $q(z)\,\dd z^2$ to specify both the family of lines
and the area on a Riemann surface. Away from its zeros, the natural
coordinates
\[
                         w=\int^z\sqrt{q(\zeta)}\,\dd\zeta
\]
differ by a sign and a translation. The horizontal direction and
the area $|q(z)|\dA(z)$ are therefore independent of the chart.
A horizontal stretch by $K$ in these coordinates has Beltrami
coefficient\index[subject]{Beltrami coefficient}
\[
                \frac{K-1}{K+1}\,\frac{\overline q}{|q|}
\]
in the original coordinate.

\normlead{The 1940s.}
Teichm\"uller's 1943 existence theorem~\cite{TeichClosed}\index[subject]{historical background!1940s, marked surfaces}\index[subject]{Teichmuller theorem@Teichm\"uller theorem} supplies
the differential from the marking. For two marked closed Riemann
surfaces of genus at least two, unless the marking can be realized
conformally, the unique extremal map in the prescribed homotopy
class is a stretch of this form. Its differential is determined
up to a positive factor.

\normlead{The 1950s.}
Prescribing the boundary values on the entire real line leads to
an infinite-dimensional problem. In 1956 Beurling and
Ahlfors~\cite{BA56} characterized the increasing homeomorphisms
$h$ of the line that admit a quasiconformal extension\index[subject]{quasiconformal extension}\index[subject]{historical background!1950s, boundary values} to the
upper half-plane $\HH$. They are precisely the quasisymmetric
homeomorphisms,\index[subject]{quasisymmetric map} for which
\[
                  \frac{h(x+r)-h(x)}{h(x)-h(x-r)}
\]
is bounded above and away from zero independently of $x\in\R$
and $r>0$.

\normlead{The 1960s.}
Ahlfors and Bers~\cite{AB} proved in 1960 that the normalized
solution of the Beltrami equation\index[subject]{Beltrami equation}\index[subject]{historical background!1960s, deformations} depends holomorphically on its
coefficient. For a bounded coefficient $\mu$ on $\HH$, solving
the equation with coefficient $t\mu$ and differentiating at $t=0$
gives an infinitesimal deformation. We write $[\mu]$ for the class
of coefficients inducing the same normalized boundary velocity.

In 1964 Ahlfors~\cite{AhFin} proved his finiteness theorem\index[subject]{Ahlfors's finiteness theorem} for finitely generated
Kleinian groups. The quotient of the domain of discontinuity has finitely many
components, each a Riemann surface of finite type.

\index[subject]{Bers embedding}%
In universal Teichm\"uller space\index[subject]{Teichmuller space@Teichm\"uller space!universal} the boundary maps fix $0,1,\infty$.
A deformation of a hyperbolic surface lifts to a boundary map conjugating
its covering group to another group of M\"obius transformations. Each surface
thus imposes its own equivariance condition. For the Bers embedding~\cite{BersUniversal}
(1969), extend the coefficient by zero to the lower half-plane and solve the
Beltrami equation on the sphere. On the lower half-plane the solution is conformal.
Its Schwarzian derivative\index[subject]{Schwarzian derivative} is a holomorphic quadratic differential bounded in the
hyperbolic metric and determines the point of Teichm\"uller space.

A second class of differentials, integrable on the upper
half-plane, detects extremality. In 1969 Hamilton~\cite{Hamilton}
proved that an extremal Beltrami coefficient\index[subject]{Beltrami coefficient!extremal} admits a sequence of
such differentials of area one whose pairings with the coefficient
approach its supremum norm. The supremum need not be attained.
This distinction will enter Sullivan's\ia{Sullivan, D. P.} contraction argument.

\section{The 1970s. Universality in period doubling}
\index[subject]{period-doubling cascade}\index[subject]{universality!in parameter space}%
In 1973 Metropolis, M.~L.~Stein and P.~R.~Stein~\cite[pp.~29, 34--35]{MSS}
compared the order in which periodic critical orbits\index[subject]{historical background!1970s, period doubling} appear as the parameter
varies in four families. They gave an algorithm for generating the itineraries.\index[subject]{itinerary}
Reading a word backwards from the critical point selects successive inverse
branches and defines what they called an \emph{inverse path}.\index[subject]{inverse path} They computed
the parameters in their Table~I by bisection.

\subsection{The infinitesimal comparison}
\index[subject]{Teichmuller norm@Teichm\"uller norm}%
Two developments of the same decade would later enter the study
of the derivative of renormalization. The first concerned the
distance from the identity to a normalized boundary map, equal to
half the logarithm of the least maximal dilatation of an extension.
The infinitesimal extremal problem has the dual formulation\index[subject]{quadratic differential!integrable}
\[
 \|[\mu]\|_{\rm T}
   =\inf_{\nu\in[\mu]}\|\nu\|_\infty
   =\sup_{I_\HH(q)=1}\left|\Re\int_\HH\mu q\dA\right|,
 \qquad I_\HH(q)=\int_\HH |q|\dA ,
\]
where $q$ runs through the integrable holomorphic quadratic
differentials on $\HH$. For the passage from finite to
infinitesimal dilatation see Reich and Strebel~\cite{ReichStrebel}
(1974). If $h_t$ starts at the identity with velocity $v$, the
derivative at $t=0$ of the logarithm of the quasisymmetry ratio is
\[
                    \frac{v(x+r)-2v(x)+v(x-r)}r .
\]
A uniform bound on these second differences\index[subject]{second difference} is the Zygmund
condition.\index[subject]{Zygmund class} Reimann's work of 1976~\cite{reimann} relates this
condition to the generation of quasiconformal flows.

The second development concerned the detection of hyperbolicity.
In 1974 and 1976 Sacker and Sell~\cite{SS1,SS2} studied the
relation between bounded solutions of linear differential
systems and exponential dichotomies.\index[subject]{exponential dichotomy} In 1977 Ma\~n\'e~\cite{ManeQ}
studied diffeomorphisms for which every nonzero tangent vector
has unbounded iterates in at least one time direction. For
renormalization, bounded orbits\index[subject]{bounded orbits of vectors} play a similar role in the
quotient by the contracting directions.

\subsection{The two scaling laws}
In his Los Alamos report Feigenbaum~\cite[pp.~100--101]{FeigenbaumReport}
took the common order of appearance of cycles as the starting point
for his study of metric universality. In 1978
Feigenbaum~\cite{Feigenbaum78} and, independently, Coullet and
Tresser~\cite{CoulletTresser,TresserCoullet} related universality
to the comparison of the maps obtained by rescaling successive
returns. Feigenbaum developed the renormalization argument further
in 1979~\cite{Feigenbaum79}. In the normalization of
Chapter~\ref{ch:return}, the signed endpoint $a$ of the first
restrictive interval enters the period-doubling fixed point equation\index[subject]{period-doubling fixed point!functional equation}
\[
                     f^2(ax)=a f(x).
\]
At the fixed point, $|a|$ is the ratio of the length of each
restrictive interval\index[subject]{universality!in phase space} to that of its predecessor.

The parameter scale requires the linearization of renormalization.
When the map varies, both the return and the endpoint used to
rescale it vary. If the fixed point is hyperbolic with one
expanding direction, the corresponding eigenvalue governs the
growth of a perturbation transverse to the stable manifold.
Universality in a particular family therefore requires a
transversality\index[subject]{transversality!in parameter space} statement about that family.

\section{The 1980s. Fixed points and quadratic-like maps}
Collet, Eckmann and Lanford~\cite{CEL} in 1980 and Campanino and Epstein~\cite{CampaninoEpstein}
in 1981 studied the functional equation\index[subject]{historical background!1980s, fixed points} for period doubling. In a parallel development,
Jakobson~\cite{Jak} proved in 1981 that a set of parameters of positive Lebesgue measure
in the logistic family\index[subject]{logistic family} gives maps with an absolutely continuous invariant probability measure.

\index[subject]{interval arithmetic}%
\sourcenote{\parbox[t]{.84\linewidth}{\raggedright In 1962 Moore~\cite[Sections~6--7]{Moore62} used interval arithmetic on an IBM~7090 to bound solutions of differential equations.}}%
In 1982 Lanford~\cite[Theorems~1 and~3]{Lanford} outlined a computer-assisted proof\index[subject]{computer-assisted proof} of
the existence and hyperbolicity of the period-doubling fixed point\index[subject]{period-doubling fixed point!hyperbolicity} at quadratic critical
order. He showed that the unstable space is one-dimensional. His proof was a
pioneering application of interval arithmetic to renormalization. This technique
also played a part in the investigations leading to this book. We used it to
verify the sign inequalities for periodic critical orbits of the power family
(see \hyperref[history:overnight]{Appendix~\ref*{app:history}, p.~\pageref*{history:overnight}}).
It remained to establish transversality for the quadratic family and to treat
sequences of returns whose combinatorics could vary at each step.

\subsection{Sullivan's dictionary and the absence of wandering domains}\label{history:dictionary}
\index[subject]{Sullivan's dictionary}\index[subject]{Kleinian groups}%
In \emph{Conformal dynamical systems} (1983) Sullivan~\cite{SuCDS} developed
the analogy between Kleinian groups and the iteration of rational maps.
In \emph{Sullivan's dictionary} the limit set corresponds to the Julia set,\index[subject]{Julia set} and the domain of discontinuity
to the Fatou set.\index[subject]{Fatou set} Ahlfors's\ia{Ahlfors, L. V.} finiteness theorem suggested a dynamical
counterpart. In 1985 Sullivan~\cite{SuNWD} settled the Fatou--Julia problem
on wandering domains. Every Fatou component of a rational map of degree at
least two is eventually periodic.

\index[subject]{wandering domains}%
Sullivan's\ia{Sullivan, D. P.} proof used quasiconformal deformations.\index[subject]{quasiconformal deformation}
On a wandering component the absence of a return would allow one to vary
the complex structure and propagate it along the orbit. Sullivan\ia{Sullivan, D. P.} showed that
integration of the resulting invariant Beltrami coefficients\index[subject]{Beltrami coefficient!invariant} would produce
families of rational maps of the same degree with arbitrarily many
independent parameters. The space of such maps has finite dimension.

\subsection{Parameter derivatives and infinitesimal conjugacies}
\index[subject]{parameter exclusion}\index[subject]{infinitesimal conjugacy}%
In 1985 Benedicks and Carleson~\cite{BC} compared the length of a parameter
interval with that of its image under a critical iterate.\index[subject]{parameter derivative!normalized} For a $C^1$ family
$F_t$ with critical point at zero, write $f=F_0$, $c=f(0)$ and
$v=\left.\partial_t F_t\right|_{t=0}$. If $(f^m)'(c)\ne0$, the chain rule gives
\[
 \frac{\left.\partial_t F_t^{m+1}(0)\right|_{t=0}}{(f^m)'(c)}
        =\sum_{j=0}^{m}\frac{v(f^j(0))}{(f^j)'(c)} .
\]
Division by the accumulated spatial derivative leaves one new summand at each step.

Ma\~n\'e~\cite{ManeHerman} used infinitesimal conjugacies in 1985 to prove
the instability of Herman rings.\index[subject]{Herman rings} If $F_t\circ h_t=h_t\circ f$ and $h_0$ is the
identity, the velocity $\alpha$ of $h_t$ solves the twisted cohomological
equation\index[subject]{twisted cohomological equation}\index[subject]{cohomological equation!infinitesimal conjugacies}
$v=\alpha\circ f-f'\alpha$. The sum telescopes. Since $f'(0)=0$,
its first term is $\alpha(c)$ and the sum reduces to
\[
                       \frac{\alpha(f^{m+1}(0))}{(f^m)'(c)} .
\]
For bounded $\alpha$ this tends to zero if the reciprocals of the absolute
values of the derivatives along the orbit of $c$ are summable.\index[subject]{summability}

\subsection{Complex renormalization}
\index[subject]{renormalization operator!complexification}%
In 1985 Douady and Hubbard~\cite[Chapters~I and~V]{DH} gave a complex
formulation of renormalization. For $f_c(z)=z^2+c$ the iterate $f_c^p$
has degree $2^p$ on the plane. Along the cycle of a restrictive interval
of period $p$, only one branch contains the critical point. One seeks
topological disks $U$ and $W$ containing the interval, with $\overline U$
compactly contained in $W$, such that
\[
                       f_c^p:U\longrightarrow W
\]
is proper of degree two. The first $p-1$ pullbacks are univalent and
the last, through the critical point, supplies the factor two. Rescaling
this quadratic-like restriction\index[subject]{quadratic-like map} gives the complex renormalization.

The filled Julia set\index[subject]{filled Julia set} consists of the points whose successive returns
remain in $U$. By straightening~\cite[Chapter~I, Theorem~1]{DH},\index[subject]{straightening} the
restriction is conjugate near this set to a quadratic polynomial by a
quasiconformal map whose complex dilatation vanishes almost everywhere
on the set. This is hybrid equivalence.\index[subject]{hybrid equivalence} For a connected filled Julia
set the monic centered polynomial is unique. Convergence of the rescaled
returns requires a comparison within each hybrid class.\index[subject]{hybrid class}

\subsection{Existence, transversality and parameter space}
In 1986 Beyer, Mauldin and Stein~\cite{BeyerMauldinStein}
studied existence and multiplicity of parameters realizing a
given word. For the period-doubling equation Henri
Epstein~\cite{HE86} gave an analytic existence proof. In his
Berkeley lecture of the same year Sullivan~\cite[pp.~1219--1220]{SuICM}
combined nonincrease of the Teichm\"uller distance under
renormalization with Lanford's\ia{Lanford, O. E., III} local result at the fixed point.

In 1987 Eckmann and Wittwer~\cite{EW} established the required
transversality for the quadratic family.\index[subject]{transversality!in the quadratic family} For an account of these
proofs see~\cite[Section~1.6]{Ly}. Phillipson~\cite{Phillipson}
related the order of visits in a period-doubling cycle to the
inverse paths of Metropolis, Stein and Stein\ia{Metropolis, N.}\ia{Stein, M. L.}\ia{Stein, P. R.}. In 1988 Milnor and
Thurston~\cite[Section~13]{MT} published their work on kneading theory.\index[subject]{kneading sequence}
Their proof of entropy monotonicity\index[subject]{monotonicity of entropy} for real quadratic maps pulls back
the entire marked orbit simultaneously. They credited the first proof
of monotonicity to Douady, Hubbard and Sullivan\ia{Douady, A.}\ia{Hubbard, J. H.}\ia{Sullivan, D. P.}.

Epstein's further work on the functional equation in
1989~\cite{HE89} treated nonintegral critical orders. In the same
year Milnor~\cite{MilnorHair} formulated his hairiness conjecture.\index[subject]{Mandelbrot set!hairiness conjecture}
At the period-doubling accumulation parameter he conjectured that
successive magnifications of the Mandelbrot set would converge
locally in the Hausdorff metric to the entire complex plane.

\section{The 1990s. From contraction to hyperbolicity}

In 1990 Eckmann and Epstein~\cite{EckmannEpstein} obtained
bounds on the unstable eigenvalue\index[subject]{historical background!1990s, hyperbolicity}\index[subject]{period-doubling fixed point!unstable eigenvalue} for period doubling.
In 1991 Sullivan~\cite[Section~1]{SuZygmund} used the Zygmund
condition on the logarithm of the derivative of the
diffeomorphism following the quadratic fold to control cross-ratio
distortion in the Epstein class. The same condition occurs on a
different object in the infinitesimal theory. As described by
Gardiner and Sullivan in 1992~\cite[Section~8]{gardinersullivan},
the normalized Zygmund fields are the tangent fields at the
identity of universal Teichm\"uller space.\index[subject]{Teichmuller space@Teichm\"uller space!tangent fields} If only infinity is
fixed, fields differing by an affine field represent the same
tangent vector.

In 1992 Jiang, Morita and Sullivan~\cite[Propositions~D and~E of the preprint]{JMS}
found an expanding direction at the quadratic period-doubling fixed point. Concavity gave
invariant cones\index[subject]{invariant cone} for finite-rank approximations of the induced transfer operator. To extend
the limiting eigenvector continuously to the postcritical set they used the numerical bound
$1/|a|>1+\sqrt{2}$ on the spatial scaling factor. In the same year Sullivan~\cite{Su}
proved the first general contraction theorem for bounded combinatorics.\index[subject]{combinatorics!bounded}

\subsection{Complex bounds and compactness}\label{history:complexbounds}
\index[subject]{complex bounds}\index[subject]{renormalization operator!precompactness}%
Sullivan introduced complex a priori bounds into renormalization\index[subject]{a priori bounds}
theory~\cite{Su}. They became a principal means of proving precompactness
in real dynamics at even critical orders and in complex dynamics. Consider the
successive renormalizations of an infinitely renormalizable real
quadratic map\index[subject]{complex bounds!real quadratic family} of bounded type. At level $n$ the first return, after
rescaling, admits a quadratic-like extension
\[
                 R^n f:U_n\longrightarrow W_n .
\]
The essential estimate is a positive lower bound on the modulus\index[subject]{modulus of an annulus} of
$W_n\setminus\overline{U_n}$ independent of $n$. The domains may vary
from one level to the next. After restriction to smaller domains, the
modulus bound gives uniform distortion estimates on a neighborhood
of the filled Julia set.

By normality one can then extract from any sequence of deep returns
a subsequence converging to a quadratic-like map, locally uniformly
on its domain. Applying the same argument at each fixed distance
before and after the chosen levels gives a two-sided tower by diagonal
extraction. This is the precompactness needed in the construction
of the limit set of renormalization. Uniqueness of a limit with
prescribed combinatorics requires a further argument.

\subsection{Quadratic differentials in Sullivan's proof of contraction}\label{history:sullivan}
\index[subject]{renormalization operator!Teichmuller contraction@Teichm\"uller contraction}%
Sullivan's Theorem~2~\cite[p.~420]{Su} starts with a bi-infinite
sequence of shuffles of bounded size. The future prescribes the
returns. The past requires an infinite inverse chain of
renormalizations with uniform bounds. Sullivan\ia{Sullivan, D. P.} called the
resulting maps \emph{generalized Feigenbaum functions}.\index[subject]{generalized Feigenbaum functions} To
establish uniqueness he needed a contraction estimate independent
of the position along the chain.

Consider a symmetric quadratic-like map with connected filled
Julia set. Once the straightened polynomial is fixed, the
remaining freedom, up to conformal conjugacy near the filled
Julia set, is the \emph{external class}.\index[subject]{external class} It is represented by an
expanding real analytic circle map of degree two, up to real
analytic conjugacy. A change of complex structure on a fundamental
annulus must be pulled back along all inverse branches. At a
regular point of a holomorphic branch $F$, the pullback of a
Beltrami coefficient\index[subject]{Beltrami coefficient!pullback} $\mu$ is
\[
                         (\mu\circ F)\frac{\overline{F'}}{F'} .
\]
Its modulus is $|\mu\circ F|$. Any strict improvement in the
dilatation must therefore come from the freedom to change the
representative.

\index[subject]{Riemann surface lamination}%
Sullivan~\cite[Sections~9--12]{Su} recorded the branches by
taking backward orbits of the circle map. The resulting space is
a solenoid.\index[subject]{solenoid} Thickening its leaves by attaching half-planes and
taking the quotient by the dynamics gives a Riemann surface
lamination, locally a product of a disk and a Cantor set. A
quadratic differential\index[subject]{quadratic differential!on a lamination} is holomorphic along the disks and carries
a measure in the transverse direction. We can therefore integrate
its area and pair it with a Beltrami coefficient. The analogue
of the dual formula for the Teichm\"uller norm gives the length
of a tangent vector to the external class.

Inserting the intermediate iterates identifies a backward orbit
of a return with a backward orbit of the original map. The
induced operation on tangent vectors must be independent of the
representative. Two representatives differ by the $\db$ of a
vector field on the lamination. Sullivan\ia{Sullivan, D. P.} renormalized this field
and used integration by parts to prove that the difference still
pairs to zero with every holomorphic quadratic differential
\cite[pp.~454 and~456]{Su}. Thus we may start with an extremal
representative. Hahn--Banach supplies one on the fundamental
annulus, and averaging with its reflection preserves extremality
for a symmetric tangent vector.

\index[subject]{almost geodesic lemma}%
Normalize the tangent vector to have length one and choose a
symmetric extremal representative $\mu$ with $\|\mu\|_\infty=1$.
For a stretch by a factor $L>1$ the coefficient is
$(L-1)\mu/(L+1)$. The complex bounds give a lower bound on the
moduli of the annuli of sufficiently deep returns. Applied at the
two endpoints of the deformation, these bounds give a comparison
of maximal dilatation at most $L_0$ between the renormalized
external classes. Here $L_0$ depends only on the combinatorial
bound~\cite[Sections~8 and~10]{Su}. We first choose $L>L_0$ and
then take enough returns to reach the universal bounds, allowing
for the initial modulus and the loss of modulus in the deformation.

Write $\nu$ for the transported coefficient of the tangent vector.
We have $|\nu|\le1$. If the Teichm\"uller length could remain
arbitrarily close to one, we could choose a differential $q$ of
area one on the new lamination with $\Re\int\nu q$ arbitrarily
close to one. Expanding the square gives
\[
 \int\left|\nu-\frac{\overline q}{|q|}\right|^2\,\dd|q|
                   \le 2\left(1-\Re\int\nu q\right).
\]
Here $\dd|q|$ denotes the area measure of the differential.
The deformation therefore approaches the stretch prescribed
by $q$ in measure for this area.

Sullivan's \emph{almost geodesic lemma}\index[subject]{almost geodesic lemma}~\cite[pp.~459--461]{Su}
turns this estimate into a contradiction. Starting on the
lamination obtained by the exact stretch along $q$, compose
the inverse stretch, the stretch along $\nu$ and the comparison
of dilatation at most $L_0$ back to the original structure.
The dilatation of the first two maps composed is bounded by
$L^2$ and tends to one in measure for the transported $q$-area.
This follows from continuity of the dilatation comparing two
Beltrami coefficients and its value one when they agree.

In a natural coordinate $w=x+\ii y$ for $q$ the exact stretch
is $w'=Lx+\ii y$. Its inverse stretches in the vertical direction
by $L$, up to a similarity. The area in the $w'$ coordinate
divided by $L$ is the transported probability measure.
The composition of the three maps is in the class of the inverse
stretch. Gr\"otzsch's inequality in the vertical direction bounds
its mean dilatation below by $L$, whereas the preceding estimate
bounds it above by $L_0+o(1)$. This contradicts $L>L_0$.

Consequently a sufficiently long block contracts tangent vectors
by a uniform factor smaller than one. Integration along paths gives
exponential contraction of the Teichm\"uller distance\index[subject]{renormalization operator!Teichmuller contraction@Teichm\"uller contraction} between
external classes~\cite[Theorem~13.2 and its corollary]{Su}.

For two uniformly bounded inverse chains with the same combinatorics
and the same internal class at level zero, Sullivan\ia{Sullivan, D. P.} first pulled
back the equivalence to recover equality of the internal classes
at every earlier level. The comparison can then start arbitrarily
far in the past. Since the initial distances are bounded, the
distance at level zero vanishes. To pass from conformal to affine
conjugacy, observe that at the scale of level zero the neighborhoods
on which we compare the maps far in the past exhaust the plane.
A limit of the normalized comparisons is conformal on the whole
plane and hence affine~\cite[Sections~14--15]{Su}.

\subsection{Critical relations and rigidity of towers}
In 1993 Douady and Hubbard~\cite{DHThurston} published a proof of
Thurston's\ia{Thurston, W.} characterization\index[subject]{Thurston's characterization theorem} of postcritically finite rational maps
by pullback on Teichm\"uller space. De Melo and van
Strien~\cite[Chapter~II, Section~4 and Theorem~VI.4.2]{dMvS}
treated an interval version of the algorithm and the monotonicity
of entropy for quadratic maps. In the same year
Tsujii~\cite{TsuBCJ,TsuLyap} used the comparison of phase and
parameter derivatives in parameter exclusion.\index[subject]{parameter exclusion} Under summability,
a nonzero limit of the normalized parameter derivatives\index[subject]{parameter derivative!normalized} makes
the two derivatives comparable in absolute value for all large
iterates.

\index[subject]{Fibonacci combinatorics}\index[subject]{decay of geometry}%
A different aspect of the geometry of returns appeared in the work
of Lyubich and Milnor~\cite{LMFib} in 1993. For a Fibonacci map the
successive closest returns of the critical point occur at times
$S_0=1$, $S_1=2$ and $S_{n+1}=S_n+S_{n-1}$ for $n\ge1$. The map is
nonrenormalizable in the sense of restrictive intervals. At quadratic
critical order the distances of the successive returns to zero satisfy
\[
                \frac{|f^{S_{n+1}}(0)|}{|f^{S_n}(0)|}
                    \longrightarrow 0 .
\]
Thus each new return is close to the critical point even on the scale
of the preceding return. This is an instance of \emph{decay of geometry}.

For a periodic critical point the relevant comparison is finite.
In the family $f_c(x)=|x|^\ell+c$, with $\ell>1$, suppose that
zero has least period $n$. The velocity of the family is
identically one, and the last comparison before a denominator
vanishes is
\[
             \frac{\partial_c f_c^n(0)}{(f_c^{n-1})'(c)}
                   =\sum_{j=0}^{n-1}\frac{1}{(f_c^j)'(c)} .
\]
The return has a minimum at zero for a positive denominator and
a maximum for a negative one. The sign of the numerator gives the
direction of crossing. At $c=-1$, for example, the
period is two. The numerator is $1-\ell$ and the denominator is
$-\ell$, so the quotient is positive. In 1994
Tsujii~\cite{TsuNote} used this sign at periodic critical points\index[subject]{positive transversality}
in the quadratic family to establish monotonicity.

In 1994 Lyubich~\cite{LyuDecay} studied decay of geometry\index[subject]{decay of geometry} for
nonrenormalizable maps with a recurrent quadratic critical point.
In the principal nest\index[subject]{principal nest} one takes at each stage the component of
the first return domain containing the critical point. At a
noncentral return the critical value of this branch lies outside
that component. The decay estimates compare successive scales
as the number of noncentral returns increases.

In the same year Hubbard and Schleicher~\cite{HS} described the spider
algorithm,\index[subject]{spider algorithm} beginning with real quadratic maps, and Gardiner and
Sullivan~\cite{GSLacunary} studied quadratic differentials on
laminations arising in conformal dynamics.
Douady's 1995 account~\cite{Douady} gave a complex analytic
treatment of monotonicity for quadratic polynomials.

The higher-order Fibonacci maps\index[subject]{Fibonacci combinatorics!higher critical orders} studied by Keller and
Nowicki~\cite{KNFib} in 1995 exhibit the obstruction to extending
the quadratic argument. For even critical orders greater than two
the successive closest returns still approach the critical point,
but their distance ratios stay bounded away from zero. Thus even
among nonrenormalizable maps one cannot in general use decay of
geometry to prove rigidity at higher orders.

In 1996 McMullen~\cite{McM} established rigidity of renormalization
towers of bounded type\index[subject]{rigidity!of towers} and exponential convergence of the
normalized maps. Passing from conformal classes to normalized
representatives made it possible to compare the shapes of the
returns themselves. These estimates concerned perturbations
within a hybrid class.

\subsection{Complex bounds, rigidity and density of hyperbolicity}\label{history:rigidity}
\index[subject]{rigidity!combinatorial}\index[subject]{density of hyperbolicity}%
In 1997 Lyubich and Yampolsky~\cite{LyY} extended Sullivan's\ia{Sullivan, D. P.} complex
bounds to real quadratic polynomials with essentially bounded
combinatorics.\index[subject]{combinatorics!essentially bounded} Together with Lyubich's\ia{Lyubich, M.} earlier estimates, this gave
complex bounds\index[subject]{complex bounds!real quadratic family} for every infinitely renormalizable real quadratic
polynomial, with no bound on the return periods.

In \emph{Dynamics of quadratic polynomials} (1997) Lyubich~\cite[pp.~187--188]{Lyu}
studied the geometry of the principal nest\index[subject]{principal nest} of Yoccoz puzzle pieces\index[subject]{puzzle pieces!Yoccoz puzzle}
around the critical point. His rigidity theorem states that a
combinatorial class contains at most one quadratic polynomial
satisfying the secondary limbs condition\index[subject]{secondary limbs condition} and a priori bounds. In the real family Lyubich\ia{Lyubich, M.}
and, independently, Graczyk and \'Swi\k{a}tek~\cite{GS} proved
density of hyperbolicity.

Here hyperbolicity refers to the quadratic map itself. Sullivan's\ia{Sullivan, D. P.}
reduction of the density problem to rigidity~\cite[Section~1.1]{KSS}
uses the order on the real line. If an interval
of real quadratic parameters contained no hyperbolic map, the critical
point could never be periodic there. For each $j\ge1$ the continuous
function $c\mapsto f_c^j(0)$ would have constant sign on the interval.
All these maps would therefore have the same kneading sequence.\index[subject]{kneading sequence}
Rigidity excludes such an interval of nonhyperbolic parameters.

In 1998 Levin and van Strien~\cite{LvS} treated higher even critical
orders. For $f_c(z)=z^d+c$ with $d\ge2$ even and $c$ real,\index[subject]{unicritical polynomial} they proved
that the Julia set is either totally disconnected or locally connected.\index[subject]{Julia set!local connectivity}
In particular the connected case includes infinitely renormalizable
maps with unbounded combinatorics.\index[subject]{combinatorics!unbounded}

\subsection{Lyubich's hyperbolicity theorem and Milnor's conjecture}\label{history:lyubich}
\index[subject]{hyperbolicity!renormalization}\index[subject]{small orbits}%
\index[subject]{horizontal direction}\index[subject]{renormalization operator!horseshoe}%
Contraction along a hybrid class leaves open the possibility of
a neutral direction transverse to it. In
\emph{Feigenbaum--Coullet--Tresser universality and Milnor's\ia{Milnor, J.}
hairiness conjecture} (1999), Lyubich~\cite[Theorem~8.4]{Ly} established
transverse expansion\index[subject]{transverse expansion} uniformly over all sequences of a prescribed
finite set of real types.

Lyubich distinguished horizontal and vertical directions\index[subject]{vertical direction} in the
space of quadratic-like germs\index[subject]{quadratic-like map!germs}~\cite[Section~4.4]{Ly}. A horizontal
vector is a variation of the form
$v=\alpha\circ f-f'\alpha$ for which $\alpha$ is a quasiconformal
vector field and $\db\alpha$ vanishes almost everywhere on the
filled Julia set. For connected filled Julia sets the hybrid
classes are complex analytic leaves of codimension one,\index[subject]{hybrid class!tangent space} tangent
to the horizontal spaces. The quadratic family is transverse to
these leaves\index[subject]{transversality!in the quadratic family}~\cite[Theorem~4.11]{Ly}.

\begin{historytheorem}[Lyubich, 1999]
Fix\ia{Lyubich, M.} a finite collection of admissible real renormalization types.
On the corresponding horseshoe of quadratic-like germs, the
renormalization operator is uniformly hyperbolic. The local
stable manifolds are open subsets of the hybrid classes,\index[subject]{hybrid class!stable manifold} and
the unstable spaces have complex dimension one.
\end{historytheorem}

For stationary combinatorics Lyubich proved hyperbolicity of the
fixed point in Section~6 of~\cite{Ly}, using the Small Orbits
Theorem of Section~2.\index[subject]{small orbits} If the transverse multiplier had modulus
one, there would be an orbit remaining arbitrarily close to the
fixed point for all positive times
without converging to it exponentially. Proximity at every
level preserves the prescribed combinatorics. Rigidity then
places the initial germ in the hybrid class of the fixed point,
where convergence is exponential. This contradiction excludes
neutrality.

The uniformity of the theorem can already be seen on periodic
orbits. If $f$ has period $n$ in the horseshoe, the derivative
of $R^n$ at $f$ has precisely one eigenvalue\index[subject]{renormalization operator!unstable eigenvalue} outside the unit
disk, counted with multiplicity. The $n$th root of its modulus
is bounded away from one uniformly in $f$ and $n$. The expansion
estimate also holds along nonperiodic orbits.

The unstable manifold provides a transversal on which
renormalization itself changes the scale. In the stationary
case Lyubich\ia{Lyubich, M.} used the transverse regularity of the hybrid
foliation\index[subject]{hybrid foliation} to transfer the scaling analysis between this manifold
and the quadratic family~\cite[Section~7.1]{Ly}. His proof of
Milnor's\ia{Milnor, J.} hairiness conjecture\index[subject]{Mandelbrot set!hairiness conjecture} shows that at a real Feigenbaum
parameter of bounded type\index[subject]{Feigenbaum parameter} the magnifications of the Mandelbrot
set converge locally in the Hausdorff metric to the entire
complex plane.

\subsection{A periodic word at a real critical order}\label{history:martens}
\index[subject]{renormalization operator!periodic points}%
For an arbitrary real critical order the existence of periodic
points had already been established by Martens in
1998~\cite[Section~2, Theorem~2.2]{Martens}. Fix $\ell>1$ and
a word of $n$ admissible prime types. Their composition determines
a single unimodal permutation.\index[subject]{unimodal permutation} Martens\ia{Martens, M.} proved the existence of
a fixed point for renormalization with this permutation. Factoring
the return into prime steps gives a map $f$ of critical order
$\ell$ such that
\[
                             R^n f=f
\]
with the specified types in the prescribed order. The least
period can be smaller than $n$ when the word is a repetition.

Martens\ia{Martens, M.} wrote the map as a fold followed by a diffeomorphism.
Each visit away from zero contributes a rescaled branch to the
diffeomorphic part of the return. Each of the original factors
also contributes its restrictions to the intervals visited.
By retaining these factors separately, Martens\ia{Martens, M.} could truncate
the decomposition at finite depth and apply a finite-dimensional
fixed point argument. The geometric estimates at the approximate
fixed points are independent of the truncation depth and permit
passage to the limit~\cite[Sections~7--9]{Martens}. We follow
his terminology in Chapter~\ref{ch:return}.

The construction separates existence from the problem of
convergence. If the deep returns of any two maps with this
periodic combinatorics\index[subject]{combinatorics!periodic} approach one another, the fixed point of
the composite return is unique. Indeed, at multiples of $n$ the
distance between two such fixed points is constant. Hyperbolicity
requires, in addition, control of perturbations transverse to
the class with the prescribed combinatorics.

At quadratic order, the 1999 preprint of de Melo and
Pinto~\cite{MP} addressed rigidity for $C^2$ infinitely
renormalizable unimodal maps\index[subject]{rigidity!of smooth unimodal maps} of bounded type. In a space of
finitely differentiable maps,\index[subject]{renormalization operator!finite smoothness} even the linearization of one
return presents a difficulty. Differentiation of a composition
with respect to its inner map requires one spatial derivative
of its outer map.

\section{The 2000s. The full quadratic horseshoe and smooth maps}

Tsujii's proof of monotonicity\index[subject]{monotonicity of entropy} for the quadratic family appeared
in full in 2000~\cite{Ts}. For the analytic background to
infinitesimal conjugacies, the survey of Gardiner and
Harvey~\cite[Sections~2.3--2.5]{GH} of the same year distinguishes
the bounded quadratic differentials of the Bers embedding from
the integrable differentials that test a tangent vector. Both
the geometry of deep returns and the control of these tangent
vectors were central to subsequent extensions of the theory.

In 2001 Smania~\cite{SmaniaComplex} proved complex bounds for infinitely
renormalizable real analytic multimodal maps\index[subject]{historical background!2000s, rigidity and hyperbolicity}\index[subject]{complex bounds!multimodal maps} of bounded combinatorics
in the class of compositions of unimodal maps with even critical
orders. The work of Lyubich and Yampolsky~\cite{LyY} was an important
influence on this proof. Several critical points can now occur along
a return. One must control each pullback through a critical point
before restricting the return to a polynomial-like map.

In Section~5 of~\cite{SmaniaComplex}, Smania first estimated the
annulus surrounding the filled Julia set and then used the restriction
argument of Lyubich and Yampolsky~\cite[Lemma~2.4]{LyY}, originally
formulated for a branched covering of degree two. The resulting
polynomial-like extensions\index[subject]{polynomial-like map} of the deep returns have moduli bounded
away from zero uniformly in the level.

In 2002 Lyubich~\cite{LyuRS} established hyperbolicity of the full real renormalization
horseshoe,\index[subject]{renormalization operator!horseshoe} allowing unbounded combinatorics.\index[subject]{combinatorics!unbounded} This result entered
his proof that almost every real quadratic map is either regular
or stochastic.

\subsection{Rigidity without decay of geometry}\label{history:puzzle}
\index[subject]{puzzle pieces}\index[subject]{rigidity!quasiconformal}%
The higher-order Fibonacci example\index[subject]{Fibonacci combinatorics!higher critical orders} suggests a distinction between
two geometric estimates. The ratio of the diameters of a critical
puzzle piece and its parent compares two successive scales.
The shape of the piece\index[subject]{puzzle pieces!geometry} is an estimate at a single scale. For example,
a piece may contain a disk of radius comparable to its diameter
even if its diameter is a fixed fraction of that of its parent.

In \emph{Puzzle geometry and rigidity}, circulated in 2002 and
published in 2007, Smania~\cite{SmPuzzle} introduced a new criterion
for quasiconformality\index[subject]{quasiconformality criterion} adapted to this distinction. The puzzle pieces
are domains obtained by pulling back a partition along the dynamics.
A conjugacy matches the pieces of one map with those of the other.
The difficulty is to control the conjugacy at points whose orbits
return arbitrarily close to the critical set.

For generalized polynomial-like maps,\index[subject]{polynomial-like map!generalized} Smania\ia{Smania, D.} started with a
topological conjugacy quasiconformal outside the filled Julia set.
Complex bounds control the pullbacks of the pieces. Bounds on the
geometry of critical pieces in both puzzles provide neighborhoods
of controlled shape at arbitrarily small scales. A removability\index[subject]{quasiconformal removability}
argument then gives a quasiconformal conjugacy on a neighborhood
of the filled Julia set. The argument does not require the ratios
of successive critical scales to tend to zero.

\newpage
\subsection{The tangent space to a hybrid class}
In a second preprint of 2002 Smania~\cite{SmInf} introduced an
infinitesimal proof of exponential contraction in the hybrid class\index[subject]{hybrid class!exponential contraction}
of the period-doubling fixed point. He used Sullivan's\ia{Sullivan, D. P.} convergence
theorem and McMullen's\ia{McMullen, C. T.} theorem on the absence of invariant line
fields on the Feigenbaum tower.\index[subject]{invariant line fields} The new step was to follow a
horizontal vector through successive changes of scale.

For a summable quadratic polynomial with bounded critical orbit,
Avila~\cite[Theorem~A.3]{Avila} proved in 2002 that a perturbation
is tangent to the hybrid class\index[subject]{hybrid class!tangent space} precisely when the normalized
parameter derivatives tend to zero. The cancellation
in the infinitesimal conjugacy equation thus has a converse in
this setting. The comparison of phase and parameter derivatives
also enters the work of Avila and Moreira in
2003~\cite[equation~(5.1)]{AM}.

\index[subject]{infinitesimal pullback argument}%
In 2003 Avila, Lyubich and de Melo~\cite[Section~6.2,
Theorem~6.5]{ALdM} established an infinitesimal pullback argument
for puzzle maps with nonescaping critical point. They started
with a normalized quasiconformal vector field satisfying the
infinitesimal conjugacy equation on the boundary of the domain
and on the critical orbit. They obtained a solution throughout
the domain, preserving the original field outside and its bound
on the quasiconformal seminorm.

If $\alpha_j$ is the vector field after $j$ lifts, then at a
regular point $x$ the next field is given by
\[
              \alpha_{j+1}(x)=
                 \frac{\alpha_j(f(x))-v(x)}{f'(x)}.
\]
The equation on the critical orbit ensures cancellation of the
numerator at zero at every lift. A convergent subsequence of
the fields need not have the same limit as the corresponding
subsequence of their successors. Avila, Lyubich and de Melo\ia{Avila, A.}\ia{Lyubich, M.}\ia{de Melo, W.}
therefore averaged the lifts. After $N$ steps the two averages\index[subject]{infinitesimal pullback argument!averaging}
differ by $(\alpha_N-\alpha_0)/N$. Uniform boundedness and
compactness then give a solution along a subsequence of averages.

In 2003 Kozlovski~\cite{Koz} proved density of Axiom~A maps\index[subject]{density of hyperbolicity!interval maps} in the
$C^k$ topology for unimodal maps. In 2004 Shen~\cite{Shen} established
$C^2$ density for interval maps. Graczyk, Sands and \'Swi\k{a}tek~\cite{GSS}
returned in 2005 to decay of geometry\index[subject]{decay of geometry} for unimodal maps with negative
Schwarzian derivative.\index[subject]{Schwarzian derivative!negative}

\subsection{Infinitesimal contraction along a hybrid class}\label{history:infinitesimal}
\index[subject]{horizontal direction}\index[subject]{invariant line fields}%
In 2005 Smania~\cite{SmMulti} proved exponential convergence of
the renormalizations of two multimodal maps\index[subject]{renormalization!multimodal} in the class above
with the same bounded combinatorics. In \emph{On the hyperbolicity
of the period-doubling fixed point}, published in the \emph{Transactions
of the American Mathematical Society} in 2006, Smania~\cite{SmH}
developed the infinitesimal argument of~\cite{SmInf}. The proof
separates exponential contraction along the hybrid class\index[subject]{hybrid class!exponential contraction} from
expansion transverse to it.

Let $v$ be a horizontal vector at $f$, represented by the
quasiconformal vector field $\alpha$. Restricting the infinitesimal
conjugacy to the first return and differentiating the affine
normalization gives a rescaled field $\alpha_n$ at level $n$.
In the coordinates of that return the equation becomes
\[
      D(R^n)_f\cdot v
        =\alpha_n\circ R^n f-D(R^n f)\cdot\alpha_n .
\]
On the left we differentiate the operator with respect to the map.
On the right we take the spatial derivative of the return. The
change of scale preserves the bound on $\|\db\alpha_n\|_\infty$.

The normalized fields form a precompact family for locally uniform
convergence. Since the left-hand side is holomorphic, applying
$\db$ to the equation gives invariance of $\db\alpha_n$ under
pullback by the return. At any fixed depth in the past the same
argument applies in the rescaled coordinates. Thus the Beltrami
differential of a limiting field is invariant under every map
of the limiting tower. If it were nonzero, its direction would
give an invariant line field on that tower.
McMullen's\ia{McMullen, C. T.} theorem excludes this possibility. The limiting field
is therefore conformal, and the normalization makes it zero.

The passage from convergence for one vector to contraction of an
entire horizontal space\index[subject]{horizontal direction!contraction} uses compactness of the derivative and
uniform bounds on its horizontal iterates. A fixed number of steps
then contracts the horizontal unit ball by a factor smaller than
one. Iteration gives exponential contraction, which can be integrated
along paths in the hybrid class~\cite[Propositions~3.4 and~3.9]{SmH}.
In Section~4 Smania\ia{Smania, D.} excluded a neutral transverse multiplier by
studying the local dynamics of a semi-attractive fixed point.\index[subject]{semi-attractive fixed point}

In a 2005 preprint published in 2009, Kahn and Lyubich~\cite{KLMod}
proved the quasi-additivity law\index[subject]{quasi-additivity law} and the covering lemma.\index[subject]{covering lemma of Kahn and Lyubich} The latter
addresses a difficulty in comparing moduli across a long return.
The total degree of the return may be large. Under a collar condition,
once the source modulus is sufficiently small, the factor in the
estimate for the image modulus depends only on the collar and the
local degree. The threshold for smallness may depend on the total degree.

In 2006 Shen~\cite[pp.~384--385]{ShenDecay} gave an elementary proof
of exponential decay\index[subject]{decay of geometry} at the noncentral levels of the principal nest\index[subject]{principal nest}
for nonrenormalizable unimodal maps with a recurrent nonperiodic
critical point of order $1<\ell\le2$ under his smoothness hypotheses.

\subsection{Hyperbolicity for finitely differentiable maps}
\index[subject]{renormalization operator!finite smoothness}%
In their 2006 paper in the \emph{Annals of Mathematics}, de Faria, de Melo
and Pinto~\cite[Section~2.5]{dFdMP} used Lyubich's\ia{Lyubich, M.} theorem to prove hyperbolicity
for an iterate of renormalization on a Banach space of real analytic maps.
At finite smoothness renormalization fails to be Fr\'echet differentiable
in the $C^r$ norm. The authors nevertheless constructed stable and unstable
manifolds for normalized even unimodal maps with a quadratic critical point.

\begin{historytheorem}[de Faria, de Melo and Pinto, 2006]
Fix\ia{de Faria, E.}\ia{de Melo, W.}\ia{Pinto, A. A.} a finite set of combinatorial types and let $\eta<1$ be sufficiently close to one.
For $r\ge 2+\eta$, at each point of the corresponding limit set in $C^r$ the local unstable
manifold is a real analytic curve. The local stable manifolds\index[subject]{local stable set!finite smoothness} form a continuous lamination
with $C^1$ leaves of codimension one and $C^{1+\beta}$ holonomy\index[subject]{holonomy} for some $\beta>0$.
For $r\ge 3+\eta$, in the $C^r$ norm on the diffeomorphic factor following the quadratic
fold, the global stable sets are immersed $C^1$ submanifolds of codimension one.
\end{historytheorem}

\subsection{Rigidity for more general combinatorics}\label{history:polynomialrigidity}
\index[subject]{renormalization!primitive and satellite}%
For the quadratic family $z\mapsto z^2+c$ with $c\in\C$, the geometry
of the little filled Julia sets replaces the order of the restrictive
intervals. A renormalization is \emph{primitive} if the sets in its
cycle are pairwise disjoint. In a \emph{satellite} renormalization
several of them meet at a periodic point. Kahn's 2006 preprint~\cite{KahnPrim}
established a priori bounds for infinitely renormalizable quadratics\index[subject]{a priori bounds}
admitting an infinite sequence of primitive renormalizations\index[subject]{complex bounds!primitive renormalization} with
bounded ratios of successive periods.

The first application of the quasiconformality criterion
in~\cite{SmPuzzle} concerned the Fibonacci maps. Although these
maps have no proper restrictive interval, the first returns to the
principal nest\index[subject]{principal nest} define a different renormalization operator.
For every even critical order greater than two, Smania\ia{Smania, D.} proved
that its Fibonacci cycle\index[subject]{Fibonacci combinatorics!hyperbolicity of the cycle} of period two is hyperbolic with a
one-dimensional unstable manifold.

The problem of finding pieces of controlled shape arises for much
more general combinatorics. In 2007 Kozlovski, Shen and van
Strien~\cite{KSSrig} constructed an enhanced nest,\index[subject]{enhanced nest} selecting
returns to critical puzzle pieces so as to control both their
geometry and the degrees of the intervening pullbacks. Their
Rigidity Theorem applies to real polynomials of the same degree
with connected Julia sets, only real simple critical points and
no neutral cycles. A topological conjugacy on the real line implies
the existence of a quasiconformal conjugacy\index[subject]{rigidity!quasiconformal} in the plane.

In the same year Kozlovski, Shen and van Strien~\cite[Theorems~1 and~2]{KSS}
proved density of hyperbolicity\index[subject]{density of hyperbolicity!interval maps} for interval maps in the $C^k$
topology. A real polynomial can also be approximated by polynomials
of the same degree that are hyperbolic on the real line. This
approximation allows all coefficients to vary. Density within
a prescribed one-parameter family requires control of the
parameter direction.

In 2008 and 2009 Kahn and Lyubich~\cite{KLDec,KLMol} established
a priori bounds under the decoration and molecule conditions,\index[subject]{decoration condition}\index[subject]{molecule condition}\index[subject]{a priori bounds}
respectively. The latter allows unbounded periods while keeping the
primitive renormalization types a definite distance from the central
molecule of the Mandelbrot set.\index[subject]{Mandelbrot set!central molecule} This molecule is obtained by taking
the closure of the main cardioid and all components reached from it by
successive satellite bifurcations, then filling in the bounded complementary
components. In both cases the bounds imply local connectivity of the Julia\index[subject]{Julia set!local connectivity}
set and of the Mandelbrot set\index[subject]{Mandelbrot set!local connectivity} at the corresponding parameter.

In 2009 Kozlovski and van Strien~\cite{KozvS} combined the enhanced
nest with the covering lemma\index[subject]{covering lemma of Kahn and Lyubich} of Kahn and Lyubich\ia{Kahn, J.}\ia{Lyubich, M.} to prove quasiconformal
rigidity for nonrenormalizable polynomials.\index[subject]{rigidity!quasiconformal} In particular, for such
polynomials with connected Julia sets and only repelling periodic
points, topological conjugacy implies quasiconformal conjugacy.

For unicritical polynomials\index[subject]{unicritical polynomial} $z\mapsto z^d+c$ of any integer degree
$d\ge2$, the case of finitely many renormalizations led to two
extensions of Yoccoz's\ia{Yoccoz, J.-C.} quadratic results in 2009. Assume that the Julia
set is connected, all periodic points are repelling and the polynomial
is at most finitely renormalizable. Kahn and Lyubich~\cite{KLJulia}
proved local connectivity of the Julia set\index[subject]{Julia set!local connectivity} using a modified principal
nest. Avila, Kahn, Lyubich and Shen~\cite{AKLS} used the geometry of
nested puzzle pieces to prove combinatorial rigidity\index[subject]{rigidity!combinatorial} and local
connectivity of the connectedness locus\index[subject]{connectedness locus!local connectivity} at the corresponding parameter.
The common geometric problem in these rigidity proofs is to obtain
uniform control along a suitably chosen sequence of pieces, even
when the full sequence of critical scales has no decay of geometry.

\subsection{The twisted cohomological equation and topological classes}\label{history:twisted}
In 2008 and 2009 Viviane Baladi and Daniel Smania used the sum along
the critical orbit to characterize deformations of piecewise expanding
unimodal maps.\index[subject]{topological class!piecewise expanding unimodal maps}
Let $f$ map $[-1,1]$ into itself, with both endpoints mapped to $-1$,
turning point at zero and turning value $c=f(0)$. On both branches
$|f'|$ is uniformly greater than one. For every bounded $v$, expansion
gives a unique bounded solution of
\[
 v(x)=\alpha(f(x))-f'(x)\alpha(x)\quad (x\ne0),\qquad \alpha(0)=0.
\]
If $\alpha$ is the velocity of a conjugacy fixing zero, the motion
of the turning value must also satisfy $v(0)=\alpha(c)$. Baladi and
Smania showed that this last equality is equivalent to the
\emph{horizontality condition}\index[subject]{horizontal direction!postcritical sum}\index[subject]{twisted cohomological equation!piecewise expanding maps}
\[
                 \sum_{j=0}^{p-1}\frac{v(f^j(0))}{(f^j)'(c)}=0,
\]
where $p$ is the first return time of zero to itself, with $p=\infty$
if zero never returns. See~\cite[Lemma~2.2]{BSResponse}
and~\cite[Proposition~3.1]{BSDeform}.

Suppose the turning point is nonperiodic. A $C^1$ family through $f$
remains locally in its topological class precisely when its velocity
is horizontal at every nearby parameter. Horizontality at a single
parameter suffices to realize a prescribed tangent vector.
Let $f$ be piecewise $C^k$, $k\ge2$, and let $v$ and $w$ be continuous,
piecewise $C^k$ perturbations vanishing at the endpoints. If the sum
vanishes for $v$ and is nonzero for $w$, there is a unique local
correction $b(t)$ with $b(0)=b'(0)=0$ for which
$f+tv+b(t)w$ is conjugate to $f$. The correction has $k-1$ continuous
derivatives and its last derivative is Lipschitz~\cite[Theorems~1 and~2]{BSDeform}.

If zero has period $p$ and the two one-sided derivatives of $f^p$ at
zero have absolute value greater than two, the horizontal hyperplane
still varies continuously. The functional defining it can jump as
the critical relation breaks, but its two limiting values are positive
multiples of the same functional~\cite[Proposition~3.3 and Corollary~3.1]{BSDeform}.

\section{The 2010s. Real critical orders and Siegel parameters}

In 2010 Baladi and Smania~\cite[Proposition~2.3]{BSHolder} proved
that for a piecewise $C^2$ expanding unimodal map a horizontal
$\beta$-H\"older perturbation vanishing at the endpoints gives a
$\beta$-H\"older infinitesimal conjugacy, for each $0<\beta<1$.
In particular, for Lipschitz $v$ the solution has every H\"older
exponent less than one.\index[subject]{infinitesimal conjugacy!Holder regularity@H\"older regularity}

In their 2010 preprint Cruz and Smania~\cite[Theorems~A--C]{CS} separated
the power map from the diffeomorphism\index[subject]{historical background!2010s, varying the critical order} that follows it. They obtained complex
bounds\index[subject]{complex bounds!diffeomorphic parts} for the diffeomorphic parts of deep returns with bounded combinatorics.
For a fixed combinatorial type and critical orders sufficiently close to a
given even integer,\index[subject]{critical order!near an even integer} renormalization on pairs\index[subject]{renormalization!on pairs} has a unique hyperbolic fixed
point. Its stable manifold has codimension one and contains every infinitely
renormalizable pair with the prescribed stationary combinatorics.\index[subject]{combinatorics!stationary}

In 2011 Avila and Lyubich~\cite{AL} proved exponential contraction
along hybrid classes\index[subject]{hybrid class!exponential contraction} for arbitrary combinatorics at even critical
orders and constructed the full renormalization horseshoe.\index[subject]{renormalization operator!horseshoe} Their
discussion in~\cite[Section~1.4]{AL} explains the distinction
between convergence of conformal classes and convergence of
normalized representatives.

In 2011 Kahn and Lyubich\ia{Kahn, J.}\ia{Lyubich, M.} announced bounds for certain primitive types
approaching the cusp of the main cardioid.\index[subject]{Mandelbrot set!cusp of the main cardioid} For the types they considered
in the limb of internal angle $1/q$, the period differs from the
denominator $q$ by a bounded amount even as $q$ tends to infinity.
Their account of these \emph{elephant eyes}\index[subject]{elephant eyes} appeared as a preprint
in 2026~\cite[Sections~1--2]{KLEyes}.

\normlead{A quadratic critical point.}
Near a smooth maximum, solving the twisted cohomological equation for
$\alpha(x)$ requires division by a derivative that tends to zero.
In their 2012 paper in the \emph{Annales scientifiques de
l'\'Ecole normale sup\'erieure}, Baladi and Smania~\cite[Theorem~2.4]{BaladiSmania}
considered a $C^3$ unimodal map of $[-1,1]$ with $f(\pm1)=-1$,
a quadratic maximum at zero, no other critical point and negative
Schwarzian derivative off zero. Writing $c=f(0)$ as before, they
assumed both Collet--Eckmann growth\index[subject]{Collet--Eckmann condition}
and the Benedicks--Carleson recurrence condition.\index[subject]{Benedicks--Carleson recurrence}
For some $\lambda>1$ and $0<\gamma<\frac14\log\lambda$ and all
sufficiently large $n$,
\[
              |(f^n)'(c)|\ge\lambda^n,\qquad |f^n(0)|\ge e^{-\gamma n}.
\]
For $v=X\circ f$ with $X$ Lipschitz, the infinite postcritical sum
vanishes if and only if the equation admits a bounded solution with
$\alpha(0)=0$. This solution is unique and continuous.\index[subject]{twisted cohomological equation!quadratic critical point}
The formal series obtained by iterating the equation along an orbit
can diverge even for horizontal $v$. Baladi and Smania grouped its
terms according to successive returns to the base of a
tower to obtain an absolutely convergent series~\cite[Sections~3.3--3.5]{BaladiSmania}.

In a 2013 preprint revised in 2017, Trevor Clark, Sebastian van Strien
and Sofia Trejo~\cite[Theorems~1.1 and~1.2]{CvST} proved complex bounds\index[subject]{complex bounds!interval maps}
under persistent recurrence\index[subject]{persistent recurrence} for real analytic interval maps and for
$C^3$ interval maps with critical points of integer order. In this
class a turning point has even order. Both theorems also cover
critical points of odd order on monotone branches.
The authors extended first return maps to holomorphic or quasiregular
box mappings\index[subject]{box mappings} and obtained uniform bounds on the geometry of their
domains at arbitrarily small scales.

\index[subject]{positive transversality}%
In 2014 Gao and Shen~\cite{GaoShen} used summability and transversality
to study expansion along the critical orbit. In 2015 Cheraghi and
Shishikura~\cite[Theorem~D]{CSSatellite} used near-parabolic
renormalization\index[subject]{renormalization!near-parabolic} to prove local connectivity of the Mandelbrot set\index[subject]{Mandelbrot set!local connectivity}
at satellite parameters\index[subject]{Mandelbrot set!satellite parameters} satisfying their quadratic growth condition.

In their 2016 preprint Levin, Shen and van Strien~\cite{LSvS} studied
positive transversality by lifting holomorphic motions.\index[subject]{holomorphic motion} For the power
family their large-order estimate depends on the itinerary.

In 2017 Dudko, Lyubich and Selinger~\cite[Theorem~1.1]{DLSPacman}
introduced a renormalization near a Siegel fixed point.\index[subject]{Siegel fixed point} They removed
a sector at the fixed point and took the first return to the remaining
domain. For each rotation number of periodic type\index[subject]{rotation number!periodic type} they proved that
the corresponding periodic point of this \emph{pacman renormalization}\index[subject]{renormalization!pacman}
is hyperbolic with a one-dimensional unstable manifold.

In 2018 Gorbovickis and Yampolsky~\cite[Theorem~1.7 of the preprint]{GY}
allowed the combinatorial type to vary from one return to the next. For each
finite set of types and each even critical order,\index[subject]{continuation in the critical order} they obtained a neighborhood
of that order in which an iterate of renormalization has a hyperbolic
horseshoe\index[subject]{renormalization operator!horseshoe} in analytic coordinates. The two-sided shift\index[subject]{two-sided shift} records the
successive types. Maps with the same future converge exponentially to
one another under renormalization. The neighborhood may depend on the
chosen types and on the even order, so this continuation leaves open
the problem of reaching a prescribed intermediate order.

In a 2018 preprint Dudko and Lyubich~\cite[Theorem~1.1]{DLSatellite}
used the unstable manifold of pacman renormalization\index[subject]{renormalization!pacman} to prove local
connectivity of the Mandelbrot set at certain infinitely renormalizable
parameters of bounded satellite type\index[subject]{Mandelbrot set!satellite parameters} near Siegel parameters.\index[subject]{Mandelbrot set!Siegel parameters} The
corresponding Julia sets are locally connected and have positive area.\index[subject]{Julia set!positive area}

\subsection{Regularity in the parameter and in the space variable}\label{history:circle}
In 2018 Amanda de Lima and Daniel Smania~\cite[Theorem~1.1]{deLimaTransverse}
studied the variation of an average across topological classes.\index[subject]{linear response!transverse families}
They considered a transverse $C^2$ family of mixing piecewise expanding
$C^4$ unimodal maps and a Lipschitz observable with positive asymptotic
variance at every parameter. Averaging the observable against the
absolutely continuous invariant probability gives a function of the
parameter. Its normalized difference quotients satisfy a central limit
theorem with respect to Lebesgue measure in parameter space.

In 2019 de Lima and Smania studied the regularity of the infinitesimal
conjugacy itself.\index[subject]{twisted cohomological equation!expanding circle maps}
Let $f$ be a $C^{2+\varepsilon}$ expanding circle map and $v$ a
$C^{1+\varepsilon}$ perturbation, with $0<\varepsilon<1$. The unique
bounded solution of $v=\alpha\circ f-f'\alpha$ satisfies the Zygmund
estimate\index[subject]{Zygmund class!infinitesimal conjugacies}
\[
       |\alpha(x+h)+\alpha(x-h)-2\alpha(x)|\le C|h|.
\]
Either $\alpha$ is $C^{1+\varepsilon}$ or it is nowhere
differentiable~\cite[Proposition~1.1 and Theorem~1.2]{deLimaSmania}.
The key estimate expresses a first difference quotient, up to a bounded
error, as a Birkhoff sum stopped when the derivative of the iterate
reaches the scale $1/|h|$~\cite[Proposition~2.3]{deLimaSmania}.

\section{The 2020s. Real and complex renormalization}

\subsection{Bounded orbits of tangent vectors}
\index[subject]{exponential dichotomy}\index[subject]{bounded orbits of vectors}%
In his 2020 paper on solenoidal attractors,\index[subject]{solenoidal attractor}\index[subject]{historical background!2020s, real and complex renormalization} Smania~\cite{SmSol}
proved hyperbolicity of the omega-limit set\index[subject]{omega-limit set!uniform hyperbolicity} of multimodal
renormalization\index[subject]{renormalization!multimodal} for bounded combinatorics. For a nonperiodic
tower the derivatives at successive levels form a sequence of
operators. The proof uses bounded forward orbits of vectors to
detect expansion in the quotient by the horizontal spaces.

The key step of~\cite[Section~5]{SmSol} is to show that a vector
whose forward images under the derivative of renormalization
remain bounded must be horizontal. This step requires solving
the infinitesimal conjugacy equation. The horizontal spaces are
already known to contract. Passing to the quotient by these
spaces gives an invertible linear cocycle\index[subject]{linear cocycle} of finite rank over
a compact base.

A bounded forward orbit in the quotient lifts to a bounded
forward orbit in the original spaces. Choose bounded
representatives at each step. The error in passing from one
representative to the next is horizontal. Uniform contraction on
the horizontal spaces bounds the accumulated errors by a geometric
sum. Thus only the zero class has a bounded forward orbit. The
criterion of Sacker and Sell\ia{Sacker, R. J.}\ia{Sell, G. R.} then gives uniform expansion\index[subject]{transverse expansion} on the
quotient~\cite[Propositions~5.2 and~5.4 of the preprint]{SmSol}.

\subsection{Prescribing a critical orbit}\label{history:realpullback}
\index[subject]{Thurston map, real}\index[subject]{kneading sequence}%
The inverse paths\index[subject]{inverse path} of Metropolis, Stein and Stein~\cite{MSS} and the real Thurston map
use the same itinerary to choose inverse branches. Consider $f_c(x)=|x|^\ell+c$,
with $\ell>1$. If the critical point has period three,\index[subject]{Thurston map, real!period three} its first
image lies on the left and its second image on the right. For
a trial value $c<0$, the positive preimage of zero is
$(-c)^{1/\ell}$. Taking the negative preimage of this point
gives the equation
\[
                    c=-\bigl((-c)^{1/\ell}-c\bigr)^{1/\ell}.
\]
Along an inverse path each step uses the point just obtained.
Taking the right-hand side as the next value of $c$ gives a
scalar iteration. For longer words in the quadratic family this
amounts to evaluating nested square roots~\cite[pp.~13--16 of
the preprint]{AmigoGimenez}.

In the simultaneous pullback\index[subject]{Thurston map, real!simultaneous pullback} of Milnor and Thurston~\cite{MT},
each inverse branch acts on a point of the old configuration.
In 2021 Bonifant, Milnor and Sutherland~\cite[Section~4]{BMS} described
how to implement this algorithm for real polynomials with only real
critical points. In our period-three example, start with $x_1<0<x_2$
and fix the third point at zero. With $x_1$ as the critical value,
the new positions are
\[
      y_1=-(x_2-x_1)^{1/\ell},\qquad y_2=(-x_1)^{1/\ell}.
\]
Replacing $x_2$ in the first formula by $y_2$ recovers the
nested radical. At a fixed point the two calculations give the
same equation for $c=x_1$. Before convergence, the ratio
$x_2/(-x_1)$ records the shape of the triple, and one simultaneous
pullback gives
\[
          \frac{y_2}{-y_1}
              =\left(1+\frac{x_2}{-x_1}\right)^{-1/\ell}.
\]

\subsection{Deformations of maps with discontinuities}\label{history:discontinuous}
In two preprints of 2021 Clodoaldo Grotta-Ragazzo and Daniel Smania
studied piecewise $C^k$ expanding interval maps, $k\ge3$, on a fixed
finite partition.\index[subject]{topological class!discontinuous piecewise expanding maps}
At a discontinuity the two one-sided images may have different
itineraries. Each branch contributes a horizontality condition at
each of its two endpoints.\index[subject]{horizontal direction!one-sided orbits}
The sum along the one-sided orbit stops just before the next visit to
the partition points and is infinite if there is no such visit.
For a piecewise $C^k$ perturbation, vanishing of all these sums is
equivalent to the existence of a continuous field $\alpha$ that
vanishes at every partition point and solves the twisted cohomological
equation on the open branches~\cite[Theorem~8.1]{BirkhoffII}.\index[subject]{twisted cohomological equation!discontinuous maps}

Up to a Lipschitz function, the solution is a primitive of an infinite
Birkhoff sum interpreted as a distribution.\index[subject]{Birkhoff sums as distributions}
This representation gives a log-Lipschitz modulus of continuity for
the infinitesimal conjugacy\index[subject]{infinitesimal conjugacy!log-Lipschitz regularity}
and hence uniqueness for the differential equation that integrates
the field along a deformation~\cite[Theorem~C]{BirkhoffI}
and~\cite[Theorems~7.1 and~8.3]{BirkhoffII}.
Under a uniform Lasota--Yorke inequality on functions of bounded
variation in a neighborhood of $f$, the topological class of $f$ is
a $C^{\lfloor k/2\rfloor}$ Banach manifold of finite codimension,
modeled on the space of horizontal perturbations~\cite[Theorem~10.2]{BirkhoffII}.

The one-sided orbits also explain why the Zygmund estimate on the
circle need not extend to such primitives.\index[subject]{Zygmund class!obstruction at a discontinuity}
Consider a piecewise H\"older observable of mean zero for every
absolutely continuous invariant probability. Suppose both sides of an
interior partition point eventually reach periodic orbits. On each
cycle divide the sum of the observable over one period by the logarithm
of the absolute value of the multiplier. If the two ratios differ,
the primitive of the distributional Birkhoff sum fails to be
Zygmund~\cite[Theorem~5.5.83]{BirkhoffI}.

\subsection{Complex bounds and local connectivity of the Mandelbrot set}\label{history:complexparameters}
\index[subject]{Mandelbrot set!local connectivity}\index[subject]{complex bounds!complex quadratic family}%
At the period-doubling parameter,\index[subject]{Feigenbaum parameter} complex bounds for the real
Feigenbaum map had long been known. The problem in the parameter
plane was to show that the nested copies\index[subject]{Mandelbrot set!nested copies} of the Mandelbrot set
selected by period doubling shrink to a point. Lyubich's rigidity
theorem~\cite{Lyu} explains why this required a further step. To
apply it one needed bounds for every complex quadratic polynomial
with the same combinatorics.

The classical bounds have a limitation. In 2022 Blokh, Levin,
Oversteegen and Timorin~\cite{BLOT} proved that the modulus\index[subject]{modulus of an annulus} of the
annulus between a little filled Julia set and the boundary of its
polynomial-like domain tends to zero as the relative period of a
satellite return\index[subject]{complex bounds!satellite renormalization} tends to infinity, for fixed degree.

Near a neutral fixed point the choice of domains is particularly
important. In the same year Dudko and
Lyubich~\cite[Theorems~1.1--1.3]{DLNeutral} obtained uniform
\emph{pseudo-Siegel bounds}.\index[subject]{pseudo-Siegel bounds} In particular, every quadratic Siegel
disk of bounded type lies in a quasidisk\index[subject]{Siegel disk!bounded type} on which the polynomial is
injective, with a quasidisk constant independent of the rotation number.

For bounded periods the satellite case still presents a geometric
difficulty. No annulus separates two little filled Julia sets that
touch. In period doubling Dudko and Lyubich\ia{Dudko, D.}\ia{Lyubich, M.} grouped each touching pair
into a single \emph{bouquet}.\index[subject]{bouquet of little Julia sets} They estimated the extremal widths\index[subject]{extremal width} of
families of curves joining distinct bouquets and of those joining
a bouquet to the outer boundary. Their general result first circulated
in 2023 and appeared in 2026~\cite[Theorems~A--C and Section~1.3]{DLFeigenbaum}.
Here the relative period\index[subject]{relative period} at each level counts iterates of the preceding
renormalization.

\begin{samepage}
\begin{historytheorem}[Dudko and Lyubich]
Fix\ia{Dudko, D.}\ia{Lyubich, M.} a bound on the relative periods of successive renormalizations.
Every infinitely renormalizable quadratic-like map satisfying this
bound admits, at all sufficiently deep levels, quadratic-like
restrictions whose fundamental annuli\index[subject]{complex bounds!bounded relative periods} have moduli bounded below by\index[subject]{a priori bounds}
a positive constant depending only on the period bound. The Mandelbrot
set is locally connected\index[subject]{Mandelbrot set!local connectivity} at every corresponding quadratic parameter.
The renormalization horseshoe\index[subject]{renormalization operator!horseshoe} for these combinatorics is hyperbolic\index[subject]{renormalization horseshoe}
with one complex unstable direction.
\end{historytheorem}
\end{samepage}

This theorem includes both the real period-doubling cascade and
complex period tripling.\index[subject]{period tripling} It also allows primitive and satellite\index[subject]{renormalization!primitive and satellite}
returns to alternate in an arbitrary order.

In 2025 Dudko, Luo and Lyubich~\cite[Theorem~1.1]{DLLSiegel} extended
the estimates on extremal widths to quadratic-like maps with a
Siegel fixed point of bounded type.
In 2026 Kahn, Kapiamba and Lyubich~\cite[Theorem~A]{KKLPrimitive}
proved uniform bounds at deep levels for parabolically bounded\index[subject]{complex bounds!parabolically bounded types}
families of prime primitive types.\index[subject]{renormalization!prime primitive types} These families can include
infinite sequences of types approaching the cusp.

For neutral renormalization,\index[subject]{renormalization!neutral} Dudko, Lim and Lyubich~\cite[Theorem~A]{DLLRigid}
proved in 2026 that two bi-infinite towers\index[subject]{rigidity!of towers} in the attractor with the
same combinatorics are conformally conjugate near their invariant
hulls at every level. Dudko, Luo and Zhang~\cite{DLZSiegel} obtained
multicritical pseudo-Siegel bounds\index[subject]{pseudo-Siegel bounds!multicritical} for polynomials with all free
critical points on the boundary of an invariant Siegel disk\index[subject]{Siegel disk!bounded type} of bounded type.

In December 2026 Dudko, Kahn and Lyubich~\cite[Sections~2 and~5]{DKLProgram}
outlined a program for local connectivity\index[subject]{Mandelbrot set!local connectivity} of the entire Mandelbrot set.
Their \emph{virtual renormalization}\index[subject]{renormalization!virtual} retains only part of the postcritical
set to compare primitive and satellite scales. The authors identified
the near-neutral case of this construction as work in progress with
Kapiamba and Lim\ia{Kapiamba, A.}\ia{Lim, W. R.}.

Later that month Jaswal~\cite[Theorem~1.1]{JaswalMLC} announced a proof
that the Mandelbrot set is locally connected\index[subject]{Mandelbrot set!local connectivity} at every parameter. The
preprint and its companions have not been refereed, and we have not
checked their proofs. They are declared to be primarily AI-generated
and unchecked by any human. Parameters which are not infinitely
renormalizable are covered by a theorem of
Yoccoz\ia{Yoccoz, J.-C.}~\cite{HubbardYoccoz}. If infinitely many
renormalization levels are primitive,\index[subject]{renormalization!primitive and satellite} the argument uses a bound for the
diameter of each primitive copy by a constant multiple of the diameter
of its main hyperbolic
component~\cite[Theorem~1.1 and Corollary~1.2]{JaswalPrimitive}.
Otherwise all sufficiently deep levels are satellite. For bounded
relative periods Jaswal applies the theorem of Dudko and
Lyubich\ia{Dudko, D.}\ia{Lyubich, M.} stated above. A second
companion~\cite[Theorem~1.1]{JaswalSatellite} treats unbounded ones.

Before the end of December Kurik~\cite{KurikMLC} completed a proof in
Lean\index[subject]{Lean!local connectivity of the Mandelbrot set} that the
Mandelbrot set is locally connected. The theorem has no additional
hypotheses, and the proof uses only the three standard axioms of Lean.
The Palomar Registry lists it after verification by two proof checkers.
AI agents wrote the formal statements and the proof, adapting
Jaswal's\ia{Jaswal, M.} preprints. For satellite levels with bounded
relative periods they replaced the theorem of Dudko and
Lyubich\ia{Dudko, D.}\ia{Lyubich, M.} by a different rigidity argument.
A second part of the development~\cite{KurikArea}, registered in
January 2027, proves that the boundary of the Mandelbrot set has zero
area\index[subject]{Mandelbrot set!area of the boundary} and that hyperbolic parameters are dense in the complex
quadratic family.\index[subject]{density of hyperbolicity} Jaswal had derived both statements
in~\cite[Theorem~1.2 and Corollary~1.3]{JaswalMLC}. The formal proofs
depart from the preprints in several places, so they do not by
themselves confirm the original arguments. According to the registry
entries, no human expert has reviewed them.

\subsection{Period doubling at real orders and in low smoothness}\label{history:doublingrecent}
\index[subject]{period-doubling fixed point!real critical orders}\index[subject]{critical order!between two and four}%
Several recent preprints return to the period-doubling fixed point.
They have not been refereed, and we have not checked their proofs.
The papers of Litsey and Pavlov are declared to be primarily
AI-generated, and those of Litsey to be unchecked by any human.

In September 2026 Borzenkov~\cite[Theorems~A--C]{Borzenkov} gave a
computer-assisted proof\index[subject]{computer-assisted proof} that
for every real order $2\le\ell\le4$ the period-doubling operator has
a hyperbolic fixed point, unique in an explicit small ball of a space
of analytic functions. Exactly one eigenvalue of the derivative lies
outside the unit circle. It is real and simple, and both the
eigenvalue and the fixed point depend analytically on $\ell$.
For $2<\ell<4$ this is the range in which our
Theorem~\ref{an:goal} still depends on a norm. Given such a norm,
that theorem also covers the other bounded combinatorics and the
convergence of renormalization from the initial map.

In December Litsey~\cite[Theorem~14]{LitseyEnds} considered the words
$RL^{p-2}$. For each $D>2$ and all sufficiently large periods $p$ there
is a locally unique fixed point at every real order
$1<\ell\le D$. Apart from one simple eigenvalue, the spectrum of the
normalized derivative tends to zero as $p$ grows, uniformly in $\ell$.
For period doubling, \cite[Section~1.2]{LitseyEnds} refers to a separate
paper for uniqueness in the Epstein class and hyperbolicity at every
real order $\ell>1$. We have not been able to consult that paper.
At quadratic order Litsey proved, with computer
assistance, that every nonzero eigenvalue of the derivative at the
period-doubling fixed point is real and simple~\cite[Theorem~1]{LitseyPoles}.

Also in December, Eaton~\cite{EatonLean} formalized in Lean\index[subject]{Lean!quadratic period-doubling fixed point}
a version of Lanford's\ia{Lanford, O. E., III} existence and hyperbolicity
theorem at quadratic order, with rigorous enclosures of the scaling
factor and of the unstable eigenvalue. The result does not include
uniqueness of the fixed point or transversality of particular families.

What remains true for maps which are only $C^2$?\index[subject]{renormalization!C2 unimodal maps@$C^2$ unimodal maps}
In 2009 Chandramouli, Martens, de Melo and
Tresser~\cite[Theorem~1.2]{CMMT} showed that no rate of convergence
can hold for all of them. Given any sequence $d_n\to0$, there is an
infinitely renormalizable $C^2$ map with a quadratic maximum whose
$n$th renormalization stays at distance at least $d_n$ from the
fixed point. They left open whether this fixed point is unique
among $C^2$ maps. In January 2027
Pavlov~\cite[Theorem~1.1 and Corollary~1.2]{Pavlov} answered this
question. If a $C^2$ unimodal map with a nondegenerate quadratic
critical point undergoes infinitely many period doublings, its
renormalizations converge in $C^2$ to the fixed point. The theorem
does not assume that the map factors through the square. For $\ell=2$ and a
$C^3$ diffeomorphic part the convergence is exponential
(Theorem~\ref{th:univ} and Proposition~\ref{an:threshold}).

\subsection{The real parameter direction}
In his 2026 account of the real Thurston algorithm, van
Strien~\cite[Section~1.5]{vS} recalled its use in the preparation
of the figures for his book with de Melo\ia{de Melo, W.}.
In December he gave realization and uniqueness theorems for entire,
meromorphic and rational Thurston maps in the complex
setting~\cite{vSRealizations}. Several auxiliary results of that paper
have been formalized in Lean~\cite{vSLean}.

For a general word the configuration has many independent
ratios. A related difficulty arises in the sign of the
normalized parameter derivative, since an orientation-reversing
branch changes the sign of the contribution of the entire
preceding segment. In the 2026 manuscript on
entropy~\cite[Theorems~5.1 and~5.2]{ERP}, we studied the variation
of a real inverse branch as its terminal point moves. This gave
positive transversality\index[subject]{positive transversality} for the power family for every $\ell>1$.

\section{Renormalization at real critical orders}

\subsection{A norm for pullback through a real fold}
For a critical order that is not an even integer, the fold has
no holomorphic extension through the critical point. A quadratic
differential on the sphere with finitely many real marks remains
available, as in Remark~\ref{thur:re:teich}. However, pushing a
test through a single fold can increase its area, even when all
poles lie arbitrarily close to the critical point
(Theorem~\ref{gap:parity}). In Part~\ref{part:analytic} we
introduce a norm $M$\index[subject]{norm M@norm $M$!contraction by the transfer operator} on these differentials. For $\ell\ge4$
it decreases strictly on each nonzero test, although no uniform
factor smaller than one is possible for a single step
(Theorem~\ref{a:answer} and Remark~\ref{a:sharp}).

The relation with the classical extremal problem is particularly
explicit for a single second difference.
Take a finite test $\Theta=\sum_j\beta_j\delta_{x_j}$ vanishing on
affine fields. If $V$ extends $v$ as in Lemma~\ref{p:stokes}
and $\mu=\db V$, Green's formula\index[subject]{Green's formula} gives
\[
 q_\Theta(z)=\sum_j\frac{\beta_j}{z-x_j},\qquad
 \Re\int_\HH\mu q_\Theta\dA=-\frac{\pi}{2}\,\Theta(v).
\]
The $q_\Theta$ are dense over the reals in $A^1(\HH)$. See
Gardiner and Harvey~\cite[Theorems~7 and~8]{GH} and
Lemma~\ref{p:density}. Taking the supremum gives
\[
 \|[\mu]\|_{\rm T}=\frac{\pi}{2} I^*(v),\qquad
 I^*(v)=\sup_{\Theta\ne0}\frac{|\Theta(v)|}{I_\HH(q_\Theta)} .
\]
Theorem~\ref{p:zygdual} compares this dual size with the Zygmund
seminorm.\index[subject]{Zygmund seminorm} For the second difference at $-1,0,1$ we obtain
\[
               \frac1{z+1}-\frac2z+\frac1{z-1}
                        =\frac{2}{z(z^2-1)} .
\]
In the natural coordinate\index[subject]{quadratic differential!natural coordinate} of this differential, $\HH$ maps
onto a square whose corners correspond to $-1,0,1,\infty$
(Lemma~\ref{p:square} and Figure~\ref{fig:square}).
Denote the second difference\index[subject]{second difference} by $\Theta_0$. Replacing area by
$M$ in the definition of the dual size gives the seminorm $M^*$
of the introduction.
By Lemmas~\ref{p:square} and~\ref{p:squaretest},
\[
        I_\HH(q_{\Theta_0})=M_\HH(q_{\Theta_0})=\pi C_0 ,
\]
where $C_0$ is given by~\eqref{p:constants}. This equality has a
consequence on the other side of the duality.

\begin{historyremark}[A common extremal field]
Some $v\in Z(\R)$\index[subject]{extremal field} with $v(0)=v(1)=0$ satisfies
\[
         I^*(v)=M^*(v)=1,\qquad
         [v]_Z=\Theta_0(v)=\pi C_0 .
\]
Thus the same field gives equality in the first estimates of
Theorems~\ref{p:zygdual} and~\ref{p:boundary}.
\end{historyremark}

\begin{proof}
Take a real linear functional $\Gamma$ of norm one for area
which takes the value $\pi C_0$ at $q_{\Theta_0}$. Hahn--Banach
gives such a functional. The horizontal direction in the square
gives one explicitly,
\[
       \Gamma(q)=\Re\int_\HH q\,
                      \frac{\overline{q_{\Theta_0}}}{|q_{\Theta_0}|}\dA .
\]
Since $|\Gamma(q)|\le I_\HH(q)\le M_\HH(q)$,
Theorem~\ref{p:boundary} gives a Zygmund field $v$ such that
$\Theta(v)=\Gamma(q_\Theta)$ for every test. Subtract an affine
field to fix $0$ and $1$. Both dual sizes are at most one, and
testing on $\Theta_0$ gives equality in both. Finally
\[
 \pi C_0=\Theta_0(v)\le [v]_Z\le\pi C_0\,M^*(v)=\pi C_0 .
 \qedhere
\]
\end{proof}

In 2025 Smania~\cite[Section~10]{Deformation} discussed the regularity
of infinitesimal conjugacies for infinitely renormalizable maps.
Here the orbit passes through successive restrictive intervals, and
the estimates must remain uniform as the scale changes.
In Part~\ref{part:pullback} the same norm controls the lifts in
the infinitesimal conjugacy equation.\index[subject]{infinitesimal conjugacy} A bound for the centered
pullbacks alone would leave a new term involving $v$ at every
lift. Theorem~\ref{d:corrected} bounds the corrected fields\index[subject]{cohomological equation!corrected pullbacks}
independently of the number of steps. For $\ell\ge4$ this gives
the Zygmund bound needed to apply the averaging argument under
the hypotheses of Corollary~\ref{d:onemap}.

For a long periodic word the corresponding issue is convergence
of all the ratios of a marked configuration. The transpose of
the derivative of one simultaneous pullback in
Section~\ref{thur:sec:intro} is the transfer operator of
Part~\ref{part:analytic}. The norm on differentials thus supplies
a metric on configurations.\index[subject]{Thurston map, real!metric on configurations} It also gives the proof of
monotonicity of entropy\index[subject]{monotonicity of entropy} in Chapter~\ref{ch:entropy}.

\subsection{Expansion and the dual equation}
In Part~\ref{part:sign} the diffeomorphic part of the unimodal
map may be nonaffine. To compare contributions of opposite signs
we follow an endpoint until it meets an earlier visit and use
the resulting cycle. Differentiating a rescaled return introduces
a further restriction. Only visits below a given height occur in
certain sums, and deleting terms from a positive sum can change
its sign. The estimate\index[subject]{cutoff inequality} of Chapter~\ref{ch:cutoff} allows us to
use a single invariant cone\index[subject]{invariant cone} for the different returns in
Chapter~\ref{ch:slopes}.

For the hyperbolic splitting we must first establish a dichotomy
and then identify the stable space. Write $T_i$ for the derivative
of the marked return from level $i$ to level $i+1$ on the space of
diffeomorphic parts. This operator need not be invertible.
We therefore study bounded sequences of linear functionals
$\Lambda_i$, one at each level of the tower, satisfying the
dual equation\index[subject]{exponential dichotomy!dual equation}
\[
                     \Lambda_i=T_i^*\Lambda_{i+1}
                     \qquad(i\in\Z).
\]
A functional at a later level tests a perturbation at an earlier
one. We can therefore study this equation with the quadratic
differentials of Part~\ref{part:analytic}. Theorem~\ref{lin:abstract}
gives conditions under which the absence of nonzero bounded
solutions of this equation implies an exponential dichotomy.
Chain recurrence of the base and the compactness estimate
\eqref{lin:compact} enter the argument. We obtain the dichotomy
in Chapter~\ref{ch:read} and determine the dimension of the
unstable space in Chapter~\ref{ch:rank}.

\subsection{The shift on limit maps and the two scaling laws}
\index[subject]{omega-limit set!of all maps}\index[subject]{renormalization operator!injectivity}%
Theorem~\ref{th:unique} gives a unique marked tower\index[subject]{tower!uniqueness} for each
two-sided code under the stated hypotheses on the order and the
period bound. Passing to the map at level zero discards the marks.
To recover the past from this map, we continue an identity
between returns across a fold. Theorem~\ref{om:omega} recovers
the preceding map for every real order $\ell\ge2$.

For $\ell=2$ or $\ell\ge4$ a single orbit suffices to realize
all the towers as limits. Fix the bound on the step periods and
choose a future in which every finite word occurs arbitrarily
late. Realize this future by one normalized power map. For any
two-sided sequence, successive occurrences of increasingly long
central blocks give, by compactness, a limiting tower. Uniqueness
identifies it. Thus the ordinary omega-limit set of this one map
contains every limit map. On this set renormalization is conjugate
to the full two-sided shift\index[subject]{two-sided shift} (Theorem~\ref{th:omegaK}).

For period doubling, the two scaling laws now follow from the
geometry and the linearization at a single fixed point. Its
restrictive interval gives the limiting ratio of successive
lengths in phase space.\index[subject]{universality!in phase space} At the accumulation parameter the family
meets the stable manifold. A transverse perturbation grows under
renormalization, so a smaller change of parameter produces the
same change of shape one level later.

Write $s_n$ for the parameter of the superattracting cycle\index[subject]{Feigenbaum ratio} of
period $2^n$ in the cascade.\index[subject]{period-doubling cascade} Under the hypotheses of
Theorem~\ref{th:cascade}, the ratio
\[
                     \frac{s_n-s_{n-1}}{s_{n+1}-s_n}
\]
tends to the expanding eigenvalue of the derivative of
renormalization. Chapter~\ref{ch:cascade} passes from the expansion
of a vector to the comparison of two parameter intervals.\index[subject]{universality!in parameter space}
Chapter~\ref{ch:otherwindows} verifies transversality\index[subject]{transversality!in parameter space} for the
power family.
\bookmarksetup{depth=1}
\setcounter{secnumdepth}{1}


\roadpart[The first tool]{part:analytic}{A norm on quadratic differentials contracted by the folding map}{
\stab{
\isymdef{v}{v}\isymdef{P ell}{\Pc_\ell}\isymdef{Theta}{\Theta}\isymdef{q Theta}{q_\Theta}\isymdef{M}{M}\isymdef{T ell}{\T_\ell}%
$v,\ \Pc_\ell$&A vector field on the real line and the pullback centered at the critical value of $Q_\ell$.\\
$\Theta,\ q_\Theta$&A finite linear functional vanishing on affine fields, and the quadratic differential representing it.\\
$M,\ \T_\ell$&The conformally invariant norm and the operator on differentials dual to $\Pc_\ell$.\\
}
In this part we construct the first of the two tools of the book, a
norm $M$ on quadratic differentials which the transfer operator
$\T_\ell$ of the folding map does not increase, for every critical
order $\ell\ge4$.

The pullback of a vector field by $Q_\ell$ divides by a derivative
which vanishes at the critical point. If we first subtract the value
of the field at the critical value, we obtain an operator on fields,
the centered pullback $\Pc_\ell$. Its transpose $\T_\ell$ acts on
quadratic differentials. We need a bound for $\Pc_\ell$ which is
stable under arbitrarily many pullbacks, and the norm gives it by
duality.

We also need two quantitative statements, which come from the proof
of the contraction. The first bounds the sum of the costs when a
smooth error is added at every pullback. The second says that a
functional which loses little norm is almost symmetric, at many
scales simultaneously.

The last two chapters of the part prepare the applications.
Chapter~\ref{ch:seven} lists seven properties of the norm. They are
all that the applications use. Chapter~\ref{ch:reflection} contains
the estimate for the tests which lose little norm.}{
\routegraph{Duality}{Point evaluations become poles of a rational function in the upper half-plane.}
{Transport}{The logarithm turns the power into a change of strip height. A comparison density moves with the test.}
{Two estimates}{The lost mass controls smooth errors. The energy lost to reflection controls asymmetry.}}
\newcommand{\halfstrip}{\mathfrak h}
\newcommand{\supprad}{\mathsf R}
\newcommand{\prodP}{\mathsf P}
\newcommand{\realrange}{\mathcal J}

\begin{partintro}{Pullback of vector fields and pushforward of quadratic differentials}
\stab{
\isym{v}{v}\isymdef{P ell v}{\Pc_\ell v}\isymdef{v Z}{[v]_Z}\isym{Theta}{\Theta}\isym{q Theta}{q_\Theta}\isymdef{m}{m}\isymdef{M Omega}{\M(\Omega)}\isymdef{M Omega}{M_\Omega}\isym{M}{M}\isymdef{M}{M^*}\isymdef{Q}{\stripQ}\isymdef{loss Q}{\loss(\stripQ)}\isymdef{asym Q}{\asym_\stripQ}%
$v,\ \Pc_\ell v$&A vector field on the real line and its pullback by the folding map $x\mapsto|x|^\ell$, centered at the critical value.\\
$[v]_Z$&The Zygmund seminorm, the least number with $|v(x+r)-2v(x)+v(x-r)|\le[v]_Z\,r$ for all $x$ and all $r>0$.\\
$\Theta,\ q_\Theta$&A test $\Theta=\sum_j\beta_j\delta_{x_j}$, a finite combination of point evaluations which vanishes on affine fields, and its differential $q_\Theta(z)=\sum_j\beta_j/(z-x_j)$ on the upper half-plane $\HH$.\\
$m,\ \M(\Omega)$&A comparison density on a domain $\Omega$ and the convex cone from which the densities are taken.\\
$M_\Omega,\ M,\ M^*$&The norm of this part on a domain $\Omega$, the norm $M=M_\HH$ on the half-plane, and the dual size of a field, the supremum of $|\Theta(v)|/M(q_\Theta)$ over the tests.\\
$\stripQ,\ \loss(\stripQ),\ \asym_\stripQ$&A test written on the strip of height $u$, the norm it loses in one fold and a nonnegative function which measures how far it is from its mirror image.\\
}
\section*{Pulling a field back through a critical point}
Think of a real function $v$ as a vector field $v(x)\,\p_x$ on the
line. A diffeomorphism $g$ pulls it back to the field
$v(g(x))/g'(x)$. In this book the fields are infinitesimal changes of
coordinates, and we follow them backwards along long pieces of
orbits. Affine maps and diffeomorphic parts are diffeomorphisms and cause no
trouble. The folding map $x\mapsto|x|^\ell$ does. Its derivative vanishes at
zero, and we cannot divide by it.

The remedy is to subtract first the value of the field at the
critical value. This is the centered pullback,
\[
 (\Pc_\ell v)(x)=\frac{x}{\ell}\,\frac{v(|x|^\ell)-v(0)}{|x|^\ell}.
\]
The quotient is the slope of a chord of the graph of $v$. So no
derivative of $v$ is needed. None is kept either. The field
$x\log|x|$ is fixed by every $\Pc_\ell$, and it is not Lipschitz at
zero. What survives is a bound on second differences, the Zygmund
class.

Here is the difficulty. A renormalization of period $q$ contains $q$ folding maps,
and we shall meet renormalizations of every period. A bound
$[\Pc_\ell v]_Z\le C\,[v]_Z$ with a constant $C>1$ says nothing after
many steps. \emph{We need a size of fields, comparable with the
Zygmund seminorm, which a folding map does not increase at all.}

\section*{Measure a field by what the tests see}
How do we observe a Zygmund field? By its second differences, or
more generally by \emph{tests}. A test is a finite combination
$\Theta(v)=\sum_j\beta_jv(x_j)$ which vanishes on the affine fields,
that is, $\sum_j\beta_j=\sum_j\beta_jx_j=0$. We record it by the
rational function
\[
 q_\Theta(z)=\sum_j\frac{\beta_j}{z-x_j}
\]
on the upper half-plane. The two conditions say that $q_\Theta$
decays like $|z|^{-3}$ at infinity. So it is integrable on $\HH$, in
spite of its poles on the real line, and we regard it as a
holomorphic quadratic differential (Figure~\ref{fig:introtest}).

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
 \draw[axisline,->] (.1,0)--(5.9,0);
 \draw[primary,domain=.35:5.6,samples=70] plot(\x,{1.5+.8*sin(60*\x)+.15*\x});
 \foreach \x/\y/\lab in {1.3/2.477/{$x-r$},2.5/2.275/{$x$},3.7/1.52/{$x+r$}}{
   \draw[guide] (\x,0)--(\x,\y);
   \node[below] at (\x,0){\lab};}
 \draw[slate,line width=.7pt] (1.3,2.477)--(3.7,1.52);
 \draw[second] (2.5,1.9985)--(2.5,2.275);
 \node[dot] at (1.3,2.477){};\node[dot] at (3.7,1.52){};
 \node[hot] at (2.5,2.275){};
 \node[sea] at (5.35,2.75){$v$};
 \node[above,boxlabel] at (3,3.25){A second difference};
\end{scope}
\begin{scope}[shift={(10.4,0)}]
 \fill[haze] (3.3,0) arc(0:180:3.3)--cycle;
 \foreach \r in {.55,2.05,2.75}{\draw[rulegray] (\r,0) arc(0:180:\r);}
 \draw[axisline,->] (-3.6,0)--(3.7,0);
 \node[dot] at (-1.2,0){};\node[dot] at (1.2,0){};\node[hot] at (0,0){};
 \node[below] at (-1.2,0){$x-r$};\node[below] at (0,0){$x$};\node[below] at (1.2,0){$x+r$};
 \node[above,sea] at (-1.2,.08){$1$};\node[above,copper] at (0,.08){$-2$};\node[above,sea] at (1.2,.08){$1$};
 \node[fill=haze,inner sep=3pt] at (0,1.45){$\dfrac1{z-x+r}-\dfrac2{z-x}+\dfrac1{z-x-r}$};
 \node[above,boxlabel] at (0,3.25){Its differential on the half-plane};
\end{scope}
\end{tikzpicture}
\caption[A test and its differential]{On the left a test compares
the value of a field at $x$ with the mean of its values at
$x\pm r$. The short vertical segment is their difference, half of
the second difference. On the right the same test is a rational
function with
three simple poles on the real line, of residues $1$, $-2$ and $1$.
It decays like $|z|^{-3}$ and is integrable on the half-plane.}
\label{fig:introtest}
\end{bookfigure}

Now turn things around. Choose a norm $M$ on such differentials and
let the dual size $M^*(v)$ of a field be the supremum of
$|\Theta(v)|/M(q_\Theta)$ over the tests. For the area
$\int_\HH|q|\dA$ the dual size is the Zygmund seminorm, up to explicit
constants (Theorem~\ref{p:zygdual}). Moreover $\Theta\circ\Pc_\ell$
is again a test. So our question becomes a question about
differentials. \emph{Is there a norm $M$, comparable with the area,
with $M(q_{\Theta\circ\Pc_\ell})\le M(q_\Theta)$ for every test?}

\section*{The norm, in one formula}\index[subject]{norm M@norm $M$!variational formula}
At the order two the area itself answers the question. Above two we
use a norm built from the area. On each simply connected domain
$\Omega$ fix the convex cone $\M(\Omega)$ of positive densities
generated by the area densities $|G'|^2$ of univalent maps and by one
more family, described in Definition~\ref{cone}. A density $m$ of
the cone \emph{pays} for a differential $q$ the half-sum of its own
mass and of the energy of $q$ against it. The norm is the least
price,
\[
 M_\Omega(q)=\inf_{m\in\M(\Omega)}\ \frac12\int_\Omega
     \Big(m+\frac{|q|^2}{m}\Big)\dA .
\]
At each point $m+|q|^2/m\ge2|q|$, with equality exactly when $m=|q|$
(Figure~\ref{fig:introcost}). So the norm is at least the area, and
it is the area when $|q|$ itself belongs to the cone, for instance
when $q=(G')^2$. In general $|q|$ has zeros and the densities of the
cone have none. The norm measures how well a mixture of conformal
area elements can imitate $|q|$. No derivative enters the
definition, and no metric on the domain.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[x=1.2cm,y=1.35cm]
 \draw[axisline,->] (0,0)--(3.45,0) node[right]{$m$};
 \draw[axisline,->] (0,0)--(0,2.6);
 \draw[guide] (0,1)--(3.3,1);
 \draw[guide] (1,0)--(1,1);
 \draw[primary,domain=.22:3.25,samples=80] plot(\x,{.5*(\x+1/\x)});
 \node[hot] at (1,1){};
 \node[below] at (1,0){$|q|$};\node[left] at (0,1){$|q|$};
 \node[sea,anchor=west] at (.95,2.2){$\tfrac12\big(m+|q|^2/m\big)$};
 \node[above,boxlabel] at (1.7,2.6){The price at one point};
\end{scope}
\begin{scope}[shift={(5.95,.25)}]
 \fill[haze] (0,0) rectangle (3.3,2.6);
 \foreach \y in {.65,1.3,1.95}{\draw[rulegray] (0,\y)--(3.3,\y);}
 \draw[axisline] (0,0)--(3.3,0) (0,2.6)--(3.3,2.6);
 \node[dot] at (.9,0){};\node[hot] at (2.3,2.6){};
 \node[txt,anchor=west] at (.1,-.33){positive half-line};
 \node[txt,anchor=west] at (.1,2.93){negative half-line};
 \draw[<->,slate] (-.28,0)--(-.28,2.6) node[midway,left]{$\ell$};
 \draw[move,thick] (3.6,1.3)--(4.6,1.3) node[midway,above=2pt]{fold};
 \begin{scope}[shift={(4.9,.975)}]
  \fill[haze] (0,0) rectangle (3.3,.65);
  \draw[axisline] (0,0)--(3.3,0) (0,.65)--(3.3,.65);
  \node[dot] at (.9,0){};\node[hot] at (2.3,0){};
  \draw[<->,slate] (3.58,0)--(3.58,.65) node[midway,right]{$1$};
 \end{scope}
 \node[above,boxlabel] at (4.1,3.26){The folding map in the logarithmic coordinate};
\end{scope}
\end{tikzpicture}
\caption[The price of a density and the folding map on strips]{Left: at
each point a density $m$ pays $\tfrac12(m+|q|^2/m)$. This is at least
$|q|$, with equality only for $m=|q|$. Right: in the logarithmic
coordinate the half-plane is a strip of height $\ell$. Its two edges
are the positive and the negative half-line. The folding map identifies
them. A test on the strip of height $\ell$ becomes a test on the
strip of height one, with all its poles on the lower edge.}
\label{fig:introcost}
\end{bookfigure}

\section*{The main results}
\begin{partresult}[A norm next to the area, Theorems~\ref{main} and~\ref{cuts}]
\resultlinks{norm}
On every simply connected proper plane domain $\Omega$, $M_\Omega$ is
a complete norm on the integrable holomorphic quadratic
differentials, and
\[
 \int_\Omega|q|\dA\le M_\Omega(q)\le3\int_\Omega|q|\dA .
\]
Conformal bijections and reflections in lines are isometries. If we
cut $\Omega$ into disjoint simply connected pieces, the norms of the
restrictions of $q$ add up to at most $M_\Omega(q)$.
\end{partresult}

\begin{partresult}[The folding map contracts, Theorems~\ref{s:main} and~\ref{a:answer}]
\resultlinks{transfer}
For every real $\ell\ge4$ the transfer from the strip of height
$\ell$ to the strip of height one satisfies
\[
 M_{S_1}(\T_\ell\stripQ)<M_{S_\ell}(\stripQ)
 \qquad(0\ne\stripQ\in A^1(S_\ell)).
\]
Its operator norm is one. Thus the relative loss is positive for
each nonzero differential and can be arbitrarily small.

\resultlinks{folding}
In the half-plane this gives, for every nonzero test $\Theta$,
\[
 M\big(q_{\Theta\circ\Pc_\ell}\big)<M(q_\Theta).
\]
Consequently, if $v$ is a Zygmund field, then so is $\Pc_\ell v$, and
$M^*(\Pc_\ell v)\le M^*(v)$.
\end{partresult}

\begin{partresult}[Any number of steps, Theorems~\ref{a:answer} and~\ref{a:factor}]
\resultlinks{compositions}
Start from a Zygmund field $v_0$ and apply $n$ operations in any
order. Each one is an affine pullback, or a centered pullback
$\Pc_{\ell_i}$ with a real order $\ell_i\ge4$ which may change from
step to step, or the pullback by a diffeomorphic part whose inverse is a
univalent map of the half-plane into itself, applied to a field with
compact support in the interval where this inverse is real. The
resulting field $v_n$ satisfies
\[
 M^*(v_n)\le M^*(v_0),\qquad
 [v_n]_Z\le\frac{2C_0}{C_1}\,[v_0]_Z ,
\]
with the constants \eqref{p:constants}. The number $2C_0/C_1$ is
about $4.19$, and it does not depend on $n$.
\end{partresult}

\pagebreak[3]
\begin{partresult}[Seven properties, Theorem~\ref{d:Mseven}]
\resultlinks{seven}
The same norm works at every real order $\ell\ge4$. We list
the properties in the order of Section~\ref{d:sevensec}.
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=1.7em,itemsep=2pt,topsep=4pt]
\item Conformal bijections and reflections preserve the norm.
\item The sum of the norms on disjoint subdomains, plus the area
on the omitted set, is at most the original norm.
\item For nonnegative measurable $a,b$, the function
$t\mapsto M(\sqrt{a+tb})$ is concave on $[0,\infty)$.
\item The transfer strictly decreases the norm of each nonzero
symmetric test on the strip.
\item For translated powers, the decrease of a single
translation-invariant function $0\le F\le M$ controls the local
size of the differential on every translate of a fixed rectangle.
\item For a holomorphic inverse branch, the loss under restriction
controls the local size times the weighted area omitted by the branch.
\item For small smooth perturbations of the inverse branch, a
corresponding estimate holds on vertically translated rectangles.
\end{enumerate}
The last three estimates apply to different families of pullbacks.
Their coefficients are independent of the number of steps.
\end{partresult}

\begin{partresult}[A small loss forces symmetry, Theorem~\ref{r:integralbound}]
\resultlinks{reflection}
Take any norm with the first four properties at one order $u\ge2$,
and the area if $u=2$. Write a test as a function $\stripQ$ on the
strip of height $u$. If the folding map takes little norm from $\stripQ$,
then $\stripQ$ nearly agrees with its mirror image in the middle
line, away from the two edges,
\[
 \Big(\int_W\asym_\stripQ\dA\Big)^2
 \le16\,\loss(\stripQ)\,\big(\loss(\stripQ)+K_uL_u(\stripQ)\big).
\]
Here $W$ is the strip without its two outer layers, $K_u$ is a
constant and $L_u(\stripQ)$ is read from the test on two interior
lines.
\end{partresult}

\section*{How to read this part}
Chapter~\ref{ch:conformal} constructs the norm and proves what does
not involve the folding map. Chapter~\ref{ch:pullback} sets up the duality
between fields and tests and reduces the bound for fields to the
contraction of the folding map on tests. Chapter~\ref{ch:contraction} is the
long one. It proves the contraction from order four on, by hand when
the order is large, and for all orders from four through a finite
family of polynomial inequalities. Chapter~\ref{ch:answer} collects
the consequences for compositions.

Why four? The first fold removes one unit of height at each edge of
the strip. At order four what remains is two complete layers.
Between two and four the contraction of this norm is not proved.
Section~\ref{an:start} says exactly what a norm must satisfy there
for the results on renormalization to follow.

A reader who wants to use the norm and not to study it can go from
here to Chapter~\ref{ch:seven}, and then to any of the three
applications. No argument after that chapter unfolds the definition.
The last result above is the subject of Chapter~\ref{ch:reflection}.
Only Part~\ref{part:renorm} uses it.
\end{partintro}


\chapter{A conformally invariant norm on integrable quadratic differentials}\label{ch:conformal}
\chaptermark{A conformally invariant norm}
\stab{
\isymdef{Omega}{\Omega}\isymdef{Omega}{\Omega'}\isymdef{z x i y}{z=x+\ii y}\isymdef{d A}{\dd A}\isym{q}{q}\isymdef{p}{p}\isymdef{A 1 Omega}{A^1(\Omega)}\isymdef{I Omega q}{I_\Omega(q)}\isymdef{M Omega q}{M_\Omega(q)}\isymdef{G}{G}\isymdef{h}{h}\isymdef{h q}{h^*q}\isym{m}{m}\isymdef{n}{n}\isym{M Omega}{\M(\Omega)}\isymdef{h natural m}{h^\natural m}\isym{f}{f}\isymdef{F Omega}{\mathcal F(\Omega)}%
$\Omega,\Omega',z=x+\ii y,\dd A$ & Simply connected proper plane domains, a complex coordinate and Euclidean area measure.\\
$q,p,A^1(\Omega)$ & Coefficients of holomorphic quadratic differentials and the space of those of finite area.\\
$I_\Omega(q),M_\Omega(q)$ & The area of the differential and the norm studied here.\\
$G,h,h^*q$ & A univalent coordinate, a holomorphic embedding and the pullback of a differential.\\
$m,n,\M(\Omega),h^\natural m$ & Comparison densities, the admissible cone and the pullback of a density.\\
$f,\mathcal F(\Omega)$ & A measurable coefficient and the space of those of finite norm, from Section~\ref{meassec} on.\\
}
\index[subject]{norm M@norm $M$}\index[subject]{quadratic differential}\index[subject]{conformal invariance}%
In this chapter we define a conformally invariant norm on integrable
holomorphic quadratic differentials and we prove its basic
properties. The differentials which we have in mind come from the
real line. A single functional at a point of the real line produces
a pole, and several functionals which cancel on affine fields give an
integrable holomorphic quadratic differential. The norm is made to
follow such a functional through the folding map.

The definition starts from an observation on the area. If
$q=(G')^2$ and $G$ is univalent, a single change of coordinates
accounts for all the area of $q$. In the coordinate $w=G(z)$ the differential is
$\dd w^2$ and its area is the Euclidean area of $G(\Omega)$. Already a
single zero of $q$ rules out such a coordinate.

We shall allow positive mixtures $m$ of area densities, and we ask how
well one such mixture can reproduce the values of $|q|$. A mixture pays
for its own mass and for the energy $\int|q|^2/m$, and the norm
$M_\Omega(q)$ is the least half-sum of the two. No derivative of $q$ or
of $m$ enters the definition, and no metric on the domain. The norm
agrees with area in the example above and never exceeds three times the
area (Theorem~\ref{main}). When we cut the domain into pieces, each
piece gets to choose its own density. Theorem~\ref{cuts} shows that even
the sum of the excesses over area can only decrease.

In the first part, Sections~\ref{pullsec}--\ref{farsec}, we
use convexity of the cone of mixtures, its invariance under
pullbacks and reflections, and the inclusion of $|G'|^2$ for
univalent $G$ with image of finite area. These properties
already give the norm, its comparison with area, its conformal
invariance and its behaviour under cuts. From Section~\ref{slopesec} on
we look for a density which realizes the infimum. This is where
univalence is really used, through Bieberbach's inequality for the
second coefficient. We obtain a unique optimal density
(Lemma~\ref{relax}), a criterion for equality with area
(Theorem~\ref{equality}) and the derivative of the norm
(Theorem~\ref{derivative}).

In the last part, Sections~\ref{meassec}--\ref{sevensec}, we
extend the norm to measurable coefficients and prove five of the
seven properties through which the later chapters use it. These are
the properties which do not involve the transfer operator. Three of
them need only the first part (Theorem~\ref{three}). The other two
measure how much norm a restriction loses, and they use the optimal
density (Theorems~\ref{loss} and~\ref{smooth}).
Section~\ref{sevensec} lists all seven.

\section{Two pullbacks}\label{pullsec}
We work on simply connected domains $\Omega\subsetneq\C$ and identify $q(z)\,\dd z^2$
with its coefficient. A second domain of the same kind is called
$\Omega'$. We use the unnormalized area measure $\dd A=\dd x\,\dd y$
and put
\[
 I_\Omega(q)=\int_\Omega |q|\dA,\qquad
 A^1(\Omega)=\{q\text{ holomorphic on }\Omega\mid I_\Omega(q)<\infty\}.
\]
We require no regularity of the boundary.

\begin{definition}[Pullbacks]\label{pull}
For a holomorphic injection $h:\Omega'\to\Omega$ we put\index[subject]{pullback!of a density|textbf}\index[subject]{pullback!of a quadratic differential|textbf}
\[
 (h^*q)(z)=q(h(z))\,h'(z)^2,\qquad
 (h^\natural m)(z)=m(h(z))\,|h'(z)|^2 .
\]
The first expression is the coefficient of the pulled back differential.
The second is the density of the pulled back measure $m\,\dd A$.
\end{definition}

Thus $|h^*q|=h^\natural |q|$. The chain rule gives
$(G\circ h)^*=h^*G^*$ and the same rule for densities, whenever the maps
are composable. By change of variables,
\begin{equation}\label{change}
 I_{\Omega'}(h^*q)=\int_{h(\Omega')}|q|\dA,\qquad
 \int_{\Omega'} h^\natural m\dA=\int_{h(\Omega')}m\dA.
\end{equation}

\section{The cone of admissible densities and the norm}\label{conesec}
\stab{
\isymdef{D}{\DD}\isymdef{H}{\HH}\isymdef{S 1}{S_1}\isym{phi}{\phi}\isymdef{rho}{\rho}\isymdef{Lambda mu}{(\Lambda,\mu)}\isymdef{lambda}{\lambda}\isymdef{m lambda}{m_\lambda}\isymdef{mass m}{\mass(m)}\isymdef{E Omega q m}{E_\Omega(q,m)}\isymdef{C Omega q m}{\cost_\Omega(q,m)}%
$\DD,\HH,S_1$ & The unit disc, the upper half-plane and the strip $0<\Im z<1$.\\
$\phi,\rho$ & A univalent map into the strip and a positive weight on its horizontal coordinate, the profile.\\
$(\Lambda,\mu),\lambda,m_\lambda$ & The measure space of parameters of a mixture, a parameter, and the generator with this parameter.\\
$\mass(m),E_\Omega(q,m),\cost_\Omega(q,m)$ & Mass of a density, energy of a pair and total cost of a pair.\\
}
We compare $|q|$ with densities of two kinds. The first is the area
density $|G'|^2$ of a univalent coordinate, as in the introduction. For
the second we map the domain into the strip $S_1$, and there we are free
to change the area element along the strip.

\begin{definition}[Generators and admissible densities]\label{cone}
A \dfn{generator} on $\Omega$ is a function of one of the two kinds
\begin{equation}\label{generators}
                 |G'|^2,\qquad |\phi'|^2 \rho(\Re\phi).
\end{equation}
Here $G:\Omega\to\C$ and $\phi:\Omega\to S_1$ are holomorphic
injections. The function $\rho:\R\to(0,\infty)$, which we call the \dfn{profile}, is of class $C^2$ and satisfies
\begin{equation}\label{profile}
             |(\log\rho)''|+\big((\log\rho)'\big)^2\le9 .
\end{equation}
A \dfn{mixture} of generators is a function $m:\Omega\to(0,\infty)$
which can be written as
\begin{equation}\label{mixture}
 m(z)=\int_\Lambda m_\lambda(z)\,\dd\mu(\lambda)
 \qquad\text{for every }z\in\Omega .
\end{equation}
Here $(\Lambda,\mu)$ is a measure space, $m_\lambda$ is a generator on
$\Omega$ for each parameter $\lambda\in\Lambda$, and the function
$\lambda\mapsto m_\lambda(z)$ is measurable for each $z$. The \dfn[mass of a density]{mass} of a positive measurable function $m$ on $\Omega$ is
$\mass(m)=\int_\Omega m\dA$. The cone $\M(\Omega)$ consists of the\index[subject]{admissible density|textbf}\index[subject]{cone of admissible densities|textbf}
measurable mixtures of finite mass.
\end{definition}

Let us read the definition slowly, since everything rests on it. The
derivative of an injective holomorphic map has no zeros. So a
generator is positive, and it is continuous. A generator of the first
kind is the density of the area transported by $G$. One of the second
kind is the transport by $\phi$ of a density on $S_1$ which only
depends on the horizontal coordinate. A positive multiple of a
generator is again a generator, because $s\,|G'|^2=|(\sqrt s\,G)'|^2$
for $s>0$ and because $s\rho$ satisfies \eqref{profile} when $\rho$
does. By logarithmic differentiation, condition \eqref{profile} says
precisely that $\rho''\le9\rho$ and $(1/\rho)''\le9/\rho$. In
particular $|(\log\rho)'|\le3$, so the profile varies slowly.

A mixture is finite and positive at every point, by definition, so
its mass is positive. A finite sum of generators with positive
coefficients is the mixture for a finite set $\Lambda$, and a single
generator is the mixture for a set with one point. The parameter space
is otherwise arbitrary. We shall see in Proposition~\ref{slope} that
every mixture is of class $C^1$. In particular the measurability which
we require in the definition of the cone is automatic.

The sum of two mixtures is a mixture, over the disjoint union of the
two parameter spaces. A positive multiple of a mixture is a mixture,
for the same family and a multiple of the measure. So $\M(\Omega)$ is a
convex cone. Composition in \eqref{generators} and
Definition~\ref{pull} give
\begin{equation}\label{conepull}
 h^\natural\M(\Omega)\subset\M(\Omega')
 \qquad\text{for every holomorphic injection }h:\Omega'\to\Omega ,
\end{equation}
with equality for a bijection. Indeed $h^\natural|G'|^2=|(G\circ h)'|^2$
and $h^\natural\big(|\phi'|^2\rho(\Re\phi)\big)
=|(\phi\circ h)'|^2\rho(\Re(\phi\circ h))$. So $h^\natural$ takes
generators on $\Omega$ to generators on $\Omega'$, and we may apply it
under the integral sign in \eqref{mixture}. The mass does not increase
by \eqref{change}. When $\Omega'\subset\Omega$ and $h$ is the
inclusion, $h^\natural m$ is the restriction of $m$ to $\Omega'$.
Thus the restriction of an admissible density to a simply connected
subdomain is admissible there.

\begin{definition}[The norm]\label{norm}
For a measurable complex function $q$ and a positive measurable function\index[subject]{norm M@norm $M$|textbf}\index[subject]{energy of a pair|textbf}
$m$ on $\Omega$ set
\[
 E_\Omega(q,m)=\int_\Omega\frac{|q|^2}{m}\dA,
 \qquad \cost_\Omega(q,m)=\tfrac12\big(\mass(m)+E_\Omega(q,m)\big).
\]
For $q\in A^1(\Omega)$ put
\begin{equation}\label{formulaM}
 \boxed{\quad M_\Omega(q)=\inf_{m\in\M(\Omega)}\cost_\Omega(q,m).\quad}
\end{equation}
\end{definition}
\sourcenote{For the finite-dimensional formula see Micchelli, Morales and Pontil~\cite[Proposition~2.2]{MMP}.}The energy of a particular pair may be infinite. What does the cost
measure? At each point $m+|q|^2/m\ge2|q|$, with equality exactly when
$m=|q|$. So the cost of a pair is at least the area of $q$, and it is
the area when $|q|$ itself is admissible. In general $|q|$ is not
admissible, for instance because it has zeros and the densities of the
cone have none. The norm records the price of replacing $|q|$ by an
admissible density.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\clip (-2.2,-2.2) rectangle (2.2,2.2);
\fill[haze] (0,0) circle(2);
\foreach \a in {-8,...,8}{
 \pgfmathsetmacro{\hh}{sqrt(4-(\a*.225)^2)}
 \draw[sea!75,line width=.48pt] (\a*.225,-\hh)--(\a*.225,\hh);
 \draw[sea!75,line width=.48pt] (-\hh,\a*.225)--(\hh,\a*.225);
}
\draw[primary] (0,0) circle(2);
\end{scope}
\draw[move,thick] (2.55,0)--(6.35,0) node[midway,above=6pt]{$G(z)=z+z^2/3$};
\node[txt] at (4.45,-.44){Area density $|G'|^2$};
\begin{scope}[shift={(8.6,0)},scale=2]
\fill[haze] plot[domain=0:360,samples=120] ({cos(\x)+cos(2*\x)/3},{sin(\x)+sin(2*\x)/3}) -- cycle;
\foreach \a in {-8,...,8}{
 \pgfmathsetmacro{\zz}{\a*.1125}
 \pgfmathsetmacro{\hh}{sqrt(1-\zz*\zz)}
 \draw[sea!75,line width=.48pt,domain=-\hh:\hh,samples=25] plot ({\zz+(\zz*\zz-\x*\x)/3},{\x+2*\zz*\x/3});
 \draw[sea!75,line width=.48pt,domain=-\hh:\hh,samples=25] plot ({\x+(\x*\x-\zz*\zz)/3},{\zz+2*\x*\zz/3});
}
\draw[primary] plot[domain=0:360,samples=120] ({cos(\x)+cos(2*\x)/3},{sin(\x)+sin(2*\x)/3}) -- cycle;
\end{scope}
\end{tikzpicture}
\caption[A generator of the cone of densities]{The area of each distorted grid cell on the right
equals the integral of $|1+2z/3|^2$ over the corresponding cell on the
left. The divided difference $1+(z+w)/3$ never vanishes in the disc.
Thus this is an actual univalent coordinate and its density belongs to the cone.}
\label{fig:density}
\end{bookfigure}

\section{Adding pairs and changing coordinates}\label{addsec}
The energy is a quotient, and quotients are awkward to add. What helps
is that we add the differential and the density at the same time. The
function $(q,m)\mapsto|q|^2/m$ is homogeneous of degree one and convex
in the pair, and therefore subadditive. The proof is the
Cauchy--Schwarz inequality.

\begin{lemma}[Joint subadditivity]\label{addition}
\leancurrent{mapping/Universality/JointPrice,mapping/Universality/MeasurableProperties}
Let $q_\lambda$ be complex numbers and $m_\lambda$ positive numbers
depending measurably on a parameter $\lambda$, and let $\mu$ be a
positive measure on the parameters with
$\int|q_\lambda|\,\dd\mu(\lambda)<\infty$ and
$0<\int m_\lambda\,\dd\mu(\lambda)<\infty$. Then
\begin{equation}\label{cs}
 \frac{\left|\int q_\lambda\,\dd\mu(\lambda)\right|^2}{\int m_\lambda\,\dd\mu(\lambda)}
 \le\int\frac{|q_\lambda|^2}{m_\lambda}\,\dd\mu(\lambda).
\end{equation}
In particular, for measurable complex functions $q,p$ and positive
measurable functions $m,n$ on $\Omega$,
\[
 \cost_\Omega(q+p,m+n)\le\cost_\Omega(q,m)+\cost_\Omega(p,n).
\]
\end{lemma}
\begin{proof}
We may assume that the right side of \eqref{cs} is finite. By the
Cauchy--Schwarz inequality,
\[
 \left|\int q_\lambda\,\dd\mu\right|
 \le\int\frac{|q_\lambda|}{\sqrt{m_\lambda}}\,\sqrt{m_\lambda}\,\dd\mu
 \le\left(\int\frac{|q_\lambda|^2}{m_\lambda}\,\dd\mu\right)^{1/2}
    \left(\int m_\lambda\,\dd\mu\right)^{1/2}.
\]
Square and divide by the last integral. For a measure with two atoms
this reads $|q+p|^2/(m+n)\le|q|^2/m+|p|^2/n$ at each point of $\Omega$.
Integrate over $\Omega$ and add the masses, which are additive.
\end{proof}

A change of coordinates costs nothing, and a restriction can only help.

\begin{lemma}[Restriction of the cost]\label{restriction}
\leancurrent{mapping/Universality/PriceCoordinates,mapping/Universality/MeasurableProperties}
For $h:\Omega'\to\Omega$ as in Definition~\ref{pull}, a measurable complex
function $q$ and a positive measurable function $m$ on $\Omega$,
\[
 h^\natural m+\frac{|h^*q|^2}{h^\natural m}
 =\left(\Big(m+\frac{|q|^2}{m}\Big)\circ h\right)|h'|^2 .
\]
Consequently
\[
 \cost_{\Omega'}(h^*q,h^\natural m)
 =\frac12\int_{h(\Omega')}\Big(m+\frac{|q|^2}{m}\Big)\dA
 \le\cost_\Omega(q,m),
\]
with equality for a bijection.
\end{lemma}
\begin{proof}
Since $|h^*q|^2=(|q|^2\circ h)\,|h'|^4$, both terms on the left carry
the factor $|h'|^2$. This is the Jacobian of $h$, so the integral
formula is the change of variables \eqref{change}.
\end{proof}

The same is true of a reflection, which is not holomorphic, once we
conjugate the coefficient. We state it for the reflection in the real
axis. The reflection in any other line is obtained from this one by
composition with a rigid motion $z\mapsto a+bz$, $|b|=1$, to which
\eqref{conepull} and Lemma~\ref{restriction} apply.

\begin{lemma}[Reflection]\label{reflection}
\lean{mapping/Universality/PriceReflection,mapping/Universality/MirrorCone}
Let $\Omega^\#=\{\bar z:z\in\Omega\}$ be the image of $\Omega$ under
the reflection in the real axis. For a holomorphic function $q$ and a
positive function $m$ on $\Omega$ put
\[
 q^\#(z)=\overline{q(\bar z)},\qquad m^\#(z)=m(\bar z)
 \qquad(z\in\Omega^\#).
\]
Then $q^\#$ is holomorphic. The map $m\mapsto m^\#$ takes the
generators on $\Omega$ onto the generators on $\Omega^\#$, and
$\M(\Omega)$ onto $\M(\Omega^\#)$. Moreover, for measurable $m$,
\[
 I_{\Omega^\#}(q^\#)=I_\Omega(q),\qquad\mass(m^\#)=\mass(m),\qquad
 E_{\Omega^\#}(q^\#,m^\#)=E_\Omega(q,m).
\]
\end{lemma}
\begin{proof}
If $q(z)=\sum_ja_j(z-z_0)^j$ near a point $z_0\in\Omega$, then
$q^\#(z)=\sum_j\overline{a_j}\,(z-\overline{z_0})^j$ near
$\overline{z_0}$. So $q^\#$ is holomorphic, with derivative
$(q')^\#$. Let $G$ and $\phi$ be as in \eqref{generators} on $\Omega$.
Then $G^\#$ and $\phi^\#+\ii$ are holomorphic injections on
$\Omega^\#$. The second one takes values in $S_1$, since its imaginary
part at $z$ is $1-\Im\phi(\bar z)$, and its real part is
$\Re\phi(\bar z)$. Hence
\[
 \big(|G'|^2\big)^\#=\big|(G^\#)'\big|^2,\qquad
 \big(|\phi'|^2\rho(\Re\phi)\big)^\#
 =\big|(\phi^\#+\ii)'\big|^2\rho\big(\Re(\phi^\#+\ii)\big)
\]
are generators on $\Omega^\#$. Applying this under the integral sign in
\eqref{mixture} we see that $m^\#$ is a mixture when $m$ is. The
reflection preserves the area, and $|q^\#|$ and $m^\#$ are the
compositions of $|q|$ and $m$ with it. This gives the three equalities,
and it shows that $m^\#$ is measurable when $m$ is. Finally the same
operation on $\Omega^\#$ is the inverse of $m\mapsto m^\#$, so both
maps are onto.
\end{proof}

\section{Comparison with the \texorpdfstring{$L^1$}{L\textonesuperior} norm}\label{mainsec}
We can now determine the space on which the infimum is finite.
The upper estimate comes from decomposing a holomorphic differential
into differentials whose natural coordinates are univalent.

\begin{theorem}[A norm on the whole Bergman space]\label{main}
\lean{mapping/Universality/AreaComplete,mapping/Universality/ThreeAreas,mapping/Applications/RiemannGauge,mapping/Universality/LineReflection}
On every simply connected proper plane domain $\Omega$,\index[subject]{Bergman space}\index[subject]{norm M@norm $M$!comparison with area}
$M_\Omega$ is a complete complex norm on $A^1(\Omega)$ and
\begin{equation}\label{equiv}
 \boxed{\qquad I_\Omega(q)\le M_\Omega(q)\le3 I_\Omega(q).\qquad}
\end{equation}
If $q=c\,(G')^2$ has finite area with $c\in\C$ and $G$ univalent,
then $M_\Omega(q)=I_\Omega(q)$. For every conformal bijection
$h:\Omega'\to\Omega$ one has $M_{\Omega'}(h^*q)=M_\Omega(q)$.
The reflection in a line, with conjugation of the coefficient, is also
an isometry. In the notation of Lemma~\ref{reflection},
$M_{\Omega^\#}(q^\#)=M_\Omega(q)$.
\end{theorem}
\begin{proof}
\emph{Invariance.} For a conformal bijection $h$, apply
Lemma~\ref{restriction} and \eqref{conepull} to $h$ and to its inverse
and take infima. For the reflection in the real axis,
Lemma~\ref{reflection} says that $m\mapsto m^\#$ is a bijection from
$\M(\Omega)$ onto $\M(\Omega^\#)$ and that
$\cost_{\Omega^\#}(q^\#,m^\#)=\cost_\Omega(q,m)$. Take infima again.
The reflection in any other line is the composition of this one with a
rigid motion, which is a conformal bijection.

\emph{Area from below, and the norm axioms.} The inequality
$m+|q|^2/m\ge2|q|$ gives $M_\Omega\ge I_\Omega$. For
$q=c\,(G')^2\ne0$ of finite area take $m=|q|=|c|\,|G'|^2$. It belongs
to the cone, and $\cost_\Omega(q,|q|)=I_\Omega(q)$, so the lower bound
is attained. The cone is not empty. It contains, for instance, the
squared modulus of the derivative of a Riemann map onto $\DD$, whose
mass is $\pi$. Scaling this density down gives $M_\Omega(0)=0$.
For a nonzero $c\in\C$ we have
$\cost_\Omega(cq,|c|m)=|c|\cost_\Omega(q,m)$.
Adding nearly optimal pairs in Lemma~\ref{addition} gives the triangle
inequality. Thus, whenever the costs are finite,
\[
 M_\Omega(cq)=|c|\,M_\Omega(q),\qquad
 M_\Omega(q+p)\le M_\Omega(q)+M_\Omega(p).
\]

\emph{Area from above.} It remains to prove finiteness and the upper
bound. By the invariance just proved and \eqref{change} we may work on
$\DD$. For $w\in\DD$ put
\[
 q_w(z)=\frac{3q(w)}{\pi}
          \frac{(1-|w|^2)^2}{(1-z\bar w)^4},
 \qquad q(z)=\int_\DD q_w(z)\dA(w).
\]
To prove the identity, expand the kernel in powers of $z\bar w$ and
integrate on circles. The Taylor coefficient of degree $j\ge0$ of $q$
is multiplied by
$3\binom{j+3}{3}\int_0^1 t^j(1-t)^2\,\dd t=1$. For fixed $z$ the kernel
series converges uniformly for $|w|\le1$, and the remaining factor
$q(w)$ is integrable. This justifies the calculation.

Each $q_w$ is a scalar multiple of the square of the derivative of
$z\mapsto(z-w)/(1-\bar w z)$, a conformal automorphism of the disc.
Hence $I_\DD(q_w)=3|q(w)|$. For $q\ne0$ take
\[
 m=\int_\DD|q_w|\dA(w),
\]
omitting the points $w$ at which $q$ vanishes. For fixed $z$ the
integrand is at most $3\,|q(w)|/(\pi(1-|z|)^4)$, which is integrable in
$w$, and it is continuous in $z$. So $m$ is finite and continuous, by
dominated convergence, and it is positive because $q\ne0$. It is
therefore a mixture of generators of the first kind. The parameter
space is the set of the points $w\in\DD$ with $q(w)\ne0$, with the
area measure. Its mass is $\int_\DD I_\DD(q_w)\dA(w)=3I_\DD(q)$ by
Tonelli's theorem, so $m\in\M(\DD)$. Since
$|q|\le m$ at each point, we have $|q|^2/m\le m$ and therefore
\[
 \cost_\DD(q,m)\le\mass(m)=3I_\DD(q).
\]

\emph{Completeness.} A Cauchy sequence in area is locally uniformly
Cauchy by the mean value inequality on discs. Its $L^1$ limit thus has
a holomorphic representative. So $A^1(\Omega)$ is complete for
$I_\Omega$, and \eqref{equiv} gives completeness for $M_\Omega$. The
same inequality shows that $M_\Omega(q)=0$ only for $q=0$.
\end{proof}

\begin{remark}[Which factors go with the map?]
For $h(z)=a+bz$ with $b\ne0$ the isometry is
$q\mapsto b^2q(a+bz)$ on $h^{-1}(\Omega)$. This includes
translations, rotations and changes of scale. For the half-plane
automorphism $h(z)=-1/z$ the isometry is $q\mapsto z^{-4}q(-1/z)$.
The same rule applies to every M\"obius change of coordinates.
\end{remark}

\section{Restriction to subdomains}\label{cutsec}
Write $\exc_\Omega(q)=M_\Omega(q)-I_\Omega(q)$ for the excess
over area. Suppose we cut the domain into pieces and measure the
restriction on each piece with the cone of that piece. How much
of the original excess do we recover?

\begin{bookfigure}
\begin{tikzpicture}
\draw[axisline,fill=slate!5] (0,0) rectangle (13,3.5);
\foreach \x/\w/\y/\h/\n in {.45/3.05/.38/2.7/1,3.95/2.4/.9/2.25/2,6.8/2.5/.5/1.72/3,9.65/2.88/.82/2.32/4}{
 \draw[sea,fill=haze,rounded corners=5pt] (\x,\y) rectangle ++(\w,\h);
 \node at (\x+.5*\w,\y+.5*\h) {$\Omega_{\n}$};
}
\node[txt] at (5.12,.41){unused area};
\draw[move] (6.18,.43)--(6.54,.43);
\node[txt] at (8.1,2.8){$\Omega$};
\end{tikzpicture}
\caption[Restricting a comparison density]{Each restricted differential
can choose a better density than the restriction of the old one.
On what is left we can still charge the area of the differential.
This is the origin of the term for an omitted set.}
\label{fig:unused}
\end{bookfigure}

\begin{theorem}[Simultaneous restriction]\label{cuts}
\lean{mapping/Universality/PriceCuts,mapping/Universality/TransportCone}
Let $\Omega_j\subset\Omega$ be pairwise disjoint simply connected domains,\index[subject]{restriction!to disjoint subdomains}
with $j$ ranging over a finite or countable set. For $q\in A^1(\Omega)$,
\begin{equation}\label{cut}
 \boxed{\quad
 \sum_j M_{\Omega_j}(q|_{\Omega_j})+
 \int_{\Omega\setminus\bigcup_j \Omega_j}|q|\dA\le M_\Omega(q).\quad}
\end{equation}
Equivalently, $\sum_j\exc_{\Omega_j}(q|_{\Omega_j})\le\exc_\Omega(q)$.
\end{theorem}
\begin{proof}
Fix one $m\in\M(\Omega)$. Its restriction to $\Omega_j$ belongs to
$\M(\Omega_j)$ by \eqref{conepull} for the inclusion, and by
Lemma~\ref{restriction} the cost of the restricted pair is the integral
of $\tfrac12(m+|q|^2/m)$ over $\Omega_j$. On the complement of the pieces the
same integrand dominates $|q|$. Add these inequalities before taking
the infimum in $m$. This gives \eqref{cut}, also for countably many
pieces by monotone convergence. Subtracting the area of $q$ gives the
other assertion.
\end{proof}

\begin{corollary}[An embedding and its omitted set]\label{omitted}
\lean{mapping/Applications/RiemannGauge,mapping/Universality/SumBranches,mapping/Universality/PriceOmission}
If $h:\Omega'\to\Omega$ is a holomorphic injection, then
\[
 M_{\Omega'}(h^*q)+\int_{\Omega\setminus h(\Omega')}|q|\dA\le M_\Omega(q).
\]
For $q\ne0$ the norm decreases strictly if the omitted set has
positive area. If $h_j:\Omega'\to\Omega$ have disjoint images, then
$\sum_j h_j^*q$ converges absolutely in $A^1(\Omega')$ and
\[
 M_{\Omega'}\left(\sum_j h_j^*q\right)
 +\int_{\Omega\setminus\bigcup_j h_j(\Omega')}|q|\dA\le M_\Omega(q).
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{cuts} to the images and use the isometry of
Theorem~\ref{main} onto each image. A nonzero holomorphic function has
only isolated zeros, so its modulus has a positive integral over a set
of positive area. For the sum, use completeness and the triangle
inequality.
\end{proof}

\begin{lemma}[Exhaustion]\label{exhaust}
\lean{mapping/Universality/GaugeExhaustion,mapping/Universality/RadialArea,mapping/Universality/AreaConvergence}
If simply connected domains $\Omega_j$ increase to $\Omega$, then
$M_{\Omega_j}(q|_{\Omega_j})\uparrow M_\Omega(q)$ for every $q\in A^1(\Omega)$.
\end{lemma}
\begin{proof}
By Theorem~\ref{cuts} with a single piece, the norm of a restriction
does not decrease when the piece grows, and it is at most
$M_\Omega(q)$. By conformal invariance take $\Omega=\DD$. For $0<r<1$
write $q_r(z)=r^2q(rz)$. Then $I_\DD(q_r-q)\to0$ as $r\uparrow1$.
Indeed the dilations have area norm at most one, and convergence
holds first on continuous compactly supported functions and then
in $L^1$ by approximation. Thus
$M_{r\DD}(q)=M_\DD(q_r)\to M_\DD(q)$ by \eqref{equiv}. Each closed
subdisc lies eventually in $\Omega_j$. Monotonicity gives the claim.
\end{proof}

\section{Three formulas for the norm}\label{measuresec}
Given a density of mass one, think of partitioning the domain into
small regions of equal $m$-mass. How much $q$-area does each one
carry? The ratio $|q|/m$ measures the area per unit mass.
Its mean with respect to $m\,\dd A$ is exactly $I_\Omega(q)$. The norm
measures how far this ratio is from being constant.

\begin{proposition}[Three formulas]\label{defect}
\lean{mapping/Universality/NormalizeMass,mapping/Universality/UnitVariance,mapping/Universality/CostDefect}
For $q\in A^1(\Omega)$ one has\index[subject]{norm M@norm $M$!variational formula}
\begin{align}
 M_\Omega(q)^2
   &=\inf_{m\in\M(\Omega)}\mass(m)\,E_\Omega(q,m)
    =\inf_{\substack{m\in\M(\Omega)\\\mass(m)=1}}E_\Omega(q,m),\label{product}\\
 M_\Omega(q)^2-I_\Omega(q)^2
   &=\inf_{\substack{m\in\M(\Omega)\\\mass(m)=1}}
     \int_\Omega\left(\frac{|q|}{m}-I_\Omega(q)\right)^2m\dA .\label{variance}
\end{align}
Without fixing the mass one has the alternative formula
\begin{equation}\label{square}
 M_\Omega(q)-I_\Omega(q)
   =\tfrac12\inf_{m\in\M(\Omega)}\int_\Omega
    \frac{(|q|-m)^2}{m}\dA .
\end{equation}
\end{proposition}
\begin{proof}
Multiplying $m$ by a positive constant multiplies its mass by that
constant and divides the energy by it. Minimizing the half-sum on each
ray gives the first equality in \eqref{product}. The product does not
change along a ray, so we may take mass one, which is the second
equality. For such $m$
the energy is the second moment of $|q|/m$ with respect to the
probability measure $m\,\dd A$, and $I_\Omega(q)$ is its mean. Subtract
the square of the mean from the second moment to obtain
\eqref{variance}. For \eqref{square} subtract $|q|$ inside the total
cost and complete the square.
\end{proof}

So $M_\Omega(q)^2-I_\Omega(q)^2$ is the least variance of the area per
unit mass, among admissible densities of mass one.

\begin{remark}[The same boundary modulus]\label{picture}
On $\DD$ take $q_1=(2-z)^2$ and $q_2=(1-2z)^2$. Their moduli
agree on the unit circle. For $0\le t<1$ take the mass-one density
$m_t=|1-tz|^2/(\pi(1+t^2/2))$. The map $z-tz^2/2$ is univalent,
since the divided difference at two distinct points has positive
real part. Thus $m_t$ is admissible. At $t=1/2$, the two normalized
ratios $|q|/(m_tI_\DD(q))$ are $1$ and $\tfrac32|(1-2z)/(2-z)|^2$,
respectively, since the areas are $9\pi/2$ and $3\pi$. For $q_1$ the
variance in \eqref{variance} vanishes and
$M_\DD(q_1)=I_\DD(q_1)$. For $q_2$ no positive density gives a constant
ratio, because of the zero at $1/2$.
\end{remark}

\begin{bookfigure}
\begin{tikzpicture}[x=2.75cm,y=1.34cm,font=\small]
\foreach \pos/\id in {0/1,2.61/2}{
 \begin{scope}[shift={(\pos,0)}]
 \draw[ink!60,thin] (-1,1.57)--(-1,0)--(1,0);
 \draw[ink!55,dashed] (-1,1)--(1,1);
 \foreach \u/\labeltext in {-1/-1,0/0,0.5/{1/2},1/1}
  \draw[ink!70] (\u,0)--++(0,-.05) node[below,ink,font=\footnotesize] {$\labeltext$};
 \node[left,ink,font=\footnotesize] at (-1,1) {$1$};
 \node[above,ink] at (0,1.54) {$q_{\id}$};
 \end{scope}
}
\draw[sea,very thick] (-1,1)--(1,1);
\draw[copper,very thick,domain=-1:1,samples=130] plot ({2.61+\x},{1.5*((1-2*\x)/(2-\x))^2});
\fill[copper] (3.11,0) circle[radius=1.6pt];
\end{tikzpicture}

\caption[Equal boundary moduli, different variances]{Normalized ratios on the real diameter at $t=1/2$. The dashed line marks the disc mean. The ratio is constant on the left and vanishes at an interior point on the right.}
\label{fig:moduli}
\end{bookfigure}

\section{Separation by translation}\label{farsec}
The area norm is almost additive on functions whose mass is
concentrated on distant sets. Could the freedom to choose a single
density for their sum destroy this behaviour? Simultaneous restriction
gives a simple answer.

\begin{proposition}[Separation by translation]\label{separate}
\lean{mapping/Universality/TranslationLimit,mapping/Universality/EscapingGauge,mapping/Universality/GaugeSeparation,mapping/Universality/PlaneChart}
For $q,p\in A^1(\HH)$ and a real displacement $a$, put\index[subject]{separation by translation}
$p_a(z)=p(z-a)$. Then
\[
 \lim_{|a|\to\infty}M_\HH(q+p_a)=M_\HH(q)+M_\HH(p).
\]
\end{proposition}
\begin{proof}
Translation is an isometry, so the triangle inequality gives the
upper bound. Let $\HH_r=\{z\in\HH:|z|<r\}$ for $r>0$. Once $|a|>2r$,
the half-discs $\HH_r$ and $a+\HH_r$ are disjoint. Theorems~\ref{cuts}
and~\ref{main} give, with restrictions understood,
\begin{align*}
 M_\HH(q+p_a)
 &\ge M_{\HH_r}(q+p_a)+M_{a+\HH_r}(q+p_a)\\
 &\ge M_{\HH_r}(q)+M_{\HH_r}(p)
             -3I_{\HH_r}(p_a)-3I_{a+\HH_r}(q).
\end{align*}
For fixed $r$ the last two terms tend to zero by integrability.
Now let $r\to\infty$ and use Lemma~\ref{exhaust}.
\end{proof}

\begin{proposition}[Limits of smoothness and convexity]\label{limits}
\lean{mapping/Universality/NormLimitations,mapping/Universality/OppositeIncrements,mapping/Universality/ChartIsometry}
On $A^1(\Omega)$ the norm $M_\Omega$ is nowhere Fr\'echet differentiable
and is not uniformly convex. In particular no inner product induces it.
\end{proposition}
\begin{proof}
By conformal invariance work on $\HH$ and suppress the domain
subscript. Fix $q\ne0$ and choose $p$ with $M(p)=1$. If a Fr\'echet
derivative existed at $q$, its linear terms in opposite directions
would cancel, giving
\[
   \sup_{M(p')=1}
    \frac{M(q+u p')+M(q-u p')-2M(q)}{u}
          \longrightarrow0\qquad(u\downarrow0).
\]
For each fixed $u>0$ take $p'=p_a$ and let $|a|\to\infty$.
Proposition~\ref{separate} gives the limit $2$ for the quotient.
At zero a norm already fails to be differentiable along any nonzero
real direction.

Next choose $M(q)=1$. Both $M(q+p_a)$ and $M(q-p_a)$ tend to $2$.
In other words,
\[
 M\left(\frac{q+p_a}{2}\right)\longrightarrow1,\qquad
                         M(q-p_a)\longrightarrow2 .
\]
Uniform convexity would bound the norm of the midpoint away
from one as soon as the distance between the unit vectors exceeds
one. The parallelogram identity also fails, since its two sides
would tend to $8$ and $4$.
\end{proof}

\begin{remark}[Fixed directions]
This does not prevent the norm from having a derivative in each fixed
direction. We shall see in Theorem~\ref{derivative} that it has one at
every nonzero point. In the last proof the direction moves farther out
in the half-plane as the size of the increment decreases.
\end{remark}

\begin{remark}[What we have used about the cone]\label{used}
So far we have used convexity of the cone,
\eqref{conepull} and its analogue for reflections in
Lemma~\ref{reflection}, and membership of $|G'|^2$ for
univalent $G$ with image of finite area. For the upper bound in
\eqref{equiv} we only needed the automorphisms of the disc. The
generators of the second kind and condition \eqref{profile} have
played no role so far.
\end{remark}

\section{A first-order bound for admissible densities}\label{slopesec}\index[subject]{admissible density!first derivative}
\stab{
\isymdef{sigma Omega}{\sigma_\Omega}\isymdef{d Omega}{d_\Omega}\isymdef{chi}{\chi}\isymdef{F}{F}\isymdef{S H}{S_H}\isymdef{psi}{\psi}%
$\sigma_\Omega,d_\Omega$ & The reciprocal of the hyperbolic density of curvature $-1$ on $\Omega$ and the hyperbolic distance.\\
$\chi,F$ & A conformal map from $\DD$ onto $\Omega$ and a univalent function on $\DD$.\\
$S_H,\psi$ & The strip $0<\Im z<H$ and an explicit conformal map from a half-plane or a strip onto $\DD$.\\
}
From now on we look for a density which realizes the infimum in
\eqref{formulaM}. A minimizing sequence need not converge, unless we
know that the densities of the cone cannot oscillate too much. How fast
can they vary? The answer comes from the second Taylor coefficient of a
univalent function, and it is best expressed in hyperbolic length
$|\dd z|/\sigma_\Omega(z)$. For a conformal bijection
$\chi:\DD\to\Omega$, which exists by the Riemann mapping theorem, we
define
\[
 \sigma_\Omega(\chi(\zeta))=|\chi'(\zeta)|\,\sigma_{\DD}(\zeta),\qquad
 \sigma_{\DD}(\zeta)=\frac{1-|\zeta|^2}{2}.
\]
The automorphisms of the disc preserve this rule, as one checks on
rotations and on the maps $(\zeta-w)/(1-\bar w\zeta)$, so the choice of
$\chi$ is immaterial. The hyperbolic distance $d_\Omega(z,z')$ is the
infimum of the lengths $\int|\dd z|/\sigma_\Omega$ of the piecewise
$C^1$ paths in $\Omega$ from $z'$ to $z$.

On the domains which matter most to us everything is explicit, and no
appeal to the Riemann mapping theorem is needed. For $H>0$ let
$S_H=\{x+\ii y:\ x\in\R,\ 0<y<H\}$ be the horizontal strip of
height $H$.

\begin{lemma}[Half-plane and strips]\label{strip}
\lean{mapping/Universality/StripMetric,mapping/Universality/HyperbolicDerivative}
For $z=x+\ii y$,
\[
 \sigma_\HH(z)=y,\qquad
 \sigma_{S_H}(z)=\frac H\pi\,\sin\frac{\pi y}{H} .
\]
\end{lemma}
\begin{proof}
Let $\Omega$ be one of the two domains and fix
$z_0=x_0+\ii y_0\in\Omega$. If $\psi:\Omega\to\DD$ is a conformal
bijection with $\psi(z_0)=0$, then $\chi=\psi^{-1}$ satisfies
$\chi(0)=z_0$ and $\chi'(0)=1/\psi'(z_0)$. Since $\sigma_\DD(0)=1/2$,
the definition gives $\sigma_\Omega(z_0)=1/(2\,|\psi'(z_0)|)$.

On the half-plane take $\psi(z)=(z-z_0)/(z-\overline{z_0})$. A point
$z$ is closer to $z_0$ than to $\overline{z_0}$ exactly when it lies
in $\HH$, so this M\"obius map takes $\HH$ onto $\DD$. Its derivative
at $z_0$ is $1/(z_0-\overline{z_0})=1/(2\ii y_0)$, and
$\sigma_\HH(z_0)=y_0$.

On the strip, the exponential $z\mapsto e^{\pi z/H}$ maps $S_H$
bijectively onto $\HH$, because the argument $\pi y/H$ of the image
runs over $(0,\pi)$. Composing with the previous map we get
\[
 \psi(z)=\frac{e^{\pi z/H}-e^{\pi z_0/H}}
 {e^{\pi z/H}-e^{\pi\overline{z_0}/H}},
 \qquad
 |\psi'(z_0)|=\frac\pi H\cdot
 \frac{|e^{\pi z_0/H}|}{2\,\Im e^{\pi z_0/H}}
 =\frac{\pi}{2H\sin(\pi y_0/H)} .
\]
Here we used the chain rule and the value $1/(2\ii\,\Im w_0)$ of the
derivative of $w\mapsto(w-w_0)/(w-\overline{w_0})$ at
$w_0=e^{\pi z_0/H}$.
\end{proof}

\begin{lemma}[Two classical estimates]\label{coef}
\lean{mapping/Universality/Bieberbach,mapping/Universality/OddPole,mapping/Universality/FirstAreaCoefficient,mapping/Universality/HyperbolicDerivative}
\textup{(i)} If $F$ is univalent in $\DD$, then $|F''(0)|\le4\,|F'(0)|$.

\textup{(ii)} If $h:\Omega'\to\Omega$ is holomorphic, between simply
connected proper plane domains, then
$\sigma_{\Omega'}\,|h'|\le\sigma_\Omega\circ h$.
\end{lemma}
\begin{proof}
(i) This is Bieberbach's inequality \cite{bieberbach}. We recall its
proof using Gronwall's area theorem \cite{gronwall}, as
in Duren \cite{duren}.
Subtracting a constant and dividing by $F'(0)$, we may assume that
$F(z)=z+\alpha z^2+\cdots$, and we have to show that $|\alpha|\le2$.
The function $F(z)/z$, continued by one at zero, is zero-free in
the disc. Choose its holomorphic square root equal to one at zero.
Then
\[
       g(w)=\frac{w}{\sqrt{w^2F(1/w^2)}}
         =w-\frac{\alpha}{2w}+O(|w|^{-3})
\]
is holomorphic on $|w|>1$. It is odd and univalent. Indeed
$g(w)^2=1/F(w^{-2})$, so equality of two values forces the arguments
to be equal up to sign, and the function never vanishes. Its Laurent
expansion is $w+\sum_{j\ge1} g_jw^{-j}$ with $g_1=-\alpha/2$.
For $r>1$ the image of the circle of radius $r$ is a Jordan curve. Up
to a sign which depends on its orientation, the area which it bounds is
\[
 \frac{1}{2\ii}\int\overline{g}\,\dd g
       =\pi\left(r^2-\sum_{j\ge1}j\,|g_j|^2r^{-2j}\right) ,
\]
the integral being taken over the circle. Termwise integration is valid
by convergence on a surrounding annulus. The right side is continuous
in $r$, it never vanishes and it is positive for large $r$. So it is
positive for every $r>1$. Let $r\downarrow1$ to obtain $|g_1|\le1$.

(ii) Fix $z_0\in\Omega'$ and choose conformal bijections of $\DD$ onto
$\Omega'$ and onto $\Omega$ which send $0$ to $z_0$ and to $h(z_0)$. In these
coordinates $h$ becomes a holomorphic map of the disc into itself which
fixes $0$. By Schwarz's lemma its derivative at $0$ has modulus at most
one. By the definition of $\sigma_{\Omega'}$ and $\sigma_\Omega$, this
modulus is $\sigma_{\Omega'}(z_0)\,|h'(z_0)|/\sigma_\Omega(h(z_0))$.
\end{proof}

The density $\sigma_\Omega^2m$ is the density of the measure $m\,\dd A$
relative to hyperbolic area. The next proposition says that its
logarithm is Lipschitz for the hyperbolic distance, with constant $4$,
for every density of the cone. This is the one property of the
generators, beyond the formal ones, which the later chapters need.

\begin{proposition}[First-order bound]\label{slope}
\lean{mapping/Universality/MixtureRegularity,mapping/Universality/DensityHarnack,mapping/Universality/RelativeIntegral,mapping/Universality/OrdinarySlope}
Let $m$ be a mixture of generators on $\Omega$, of finite or infinite
mass. For instance, $m$ may be one of the generators
\eqref{generators}, or a member of $\M(\Omega)$. Then $m$ is of class
$C^1$, and
\begin{equation}\label{grad}
 \sigma_\Omega\,\big|\nabla\log(\sigma_\Omega^2m)\big|\le4 .
\end{equation}
Consequently, for $z,z'\in\Omega$,
\begin{equation}\label{harnack}
 (\sigma_\Omega^2m)(z)\le e^{4d_\Omega(z,z')}\,(\sigma_\Omega^2m)(z') ,
\end{equation}
and for every compact set $K\subset\Omega$ there is a constant $C_K$,
which depends only on $K$ and $\Omega$, such that
\begin{equation}\label{compact}
 m(z)\le C_K\,m(z'),\qquad|\nabla m(z)|\le C_K\,m(z')
 \qquad(z,z'\in K).
\end{equation}
On the disc one has $\sigma_\DD|\nabla\log m|\le6$. In particular
$\sigma_\DD\,|G''/G'|\le3$ for every univalent function $G$ on $\DD$.
\end{proposition}
\begin{proof}
\emph{The first generator.} Let $m=|G'|^2$ with $G$ holomorphic and
injective on $\Omega$. Fix $z_0\in\Omega$ and let $\chi:\DD\to\Omega$
be conformal with $\chi(0)=z_0$. Put $F=G\circ\chi$. Since
$\sigma_\Omega(\chi(\zeta))=\tfrac12|\chi'(\zeta)|(1-|\zeta|^2)$,
\[
 \log(\sigma_\Omega^2m)\circ\chi=2\log|F'|+2\log(1-|\zeta|^2)-2\log2 .
\]
At $\zeta=0$ the gradient of the right side has modulus
$2|F''(0)/F'(0)|$, since the second term has a critical point there.
The function $F$ is injective on the disc, so this modulus is at most
$8$ by Lemma~\ref{coef}\,(i). On the left side, the chain rule
multiplies the modulus of the gradient at $z_0$ by
$|\chi'(0)|=2\sigma_\Omega(z_0)$. This gives \eqref{grad} at $z_0$.

\emph{The second generator.} Let $m=|\phi'|^2\rho(\Re\phi)$. Fix
$z_0$ and put $\nu=(\log\rho)'(\Re\phi(z_0))$, so that $|\nu|\le3$.
Replacing $\log\rho$ by its tangent line at $\Re\phi(z_0)$ does not
change $\nabla\log m$ at $z_0$. The new density is a constant multiple
of $|\phi'|^2e^{\nu\Re\phi}$, that is, of $|G'|^2$ with
$G=e^{\nu\phi/2}$ if $\nu\ne0$ and $G=\phi$ if $\nu=0$. The
exponential $e^{\nu\zeta/2}$ is injective on $S_1$, because two points
with the same image differ by a multiple of $4\pi\ii/\nu$ and
$4\pi/|\nu|>1$. So $G$ is injective and the first case applies.

\emph{Consequences for a generator.} Integrating \eqref{grad} along a
path from $z'$ to $z$ gives \eqref{harnack}. On a compact set $K$ the
function $\sigma_\Omega$ is bounded from above and from below, its
gradient is bounded, and the hyperbolic distance is bounded. So
\eqref{harnack} gives the first inequality in \eqref{compact}. For the
second, \eqref{grad} gives
$\sigma_\Omega|\nabla\log m|\le4+2|\nabla\sigma_\Omega|$, hence
$|\nabla m|\le C\,m$ on $K$, and we use the first. On the disc
$|\nabla\sigma_\DD|\le1$, which gives the constant $6$, and
$|\nabla\log|G'|^2|=2|G''/G'|$.

\emph{Mixtures.} Let $m=\int_\Lambda m_\lambda\,\dd\mu(\lambda)$ be
a mixture as in \eqref{mixture}, and fix a point $z_1\in\Omega$. By
\eqref{compact} for the generators, on each compact set $K$ which
contains $z_1$ the functions $m_\lambda$ and $|\nabla m_\lambda|$ are
at most $C_K\,m_\lambda(z_1)$. This bound is integrable in $\lambda$,
because $m(z_1)$ is finite. For fixed $z$ the gradient
$\nabla m_\lambda(z)$ is measurable in $\lambda$, as a limit of
difference quotients, and for fixed $\lambda$ it is continuous in $z$.
So we may differentiate under the integral sign, and by dominated
convergence $m$ is of class $C^1$. Inequality \eqref{grad} reads
$|\nabla(\sigma_\Omega^2m)|\le(4/\sigma_\Omega)\,\sigma_\Omega^2m$. It
holds for each $m_\lambda$, and the left side for $m$ is at most the
integral of the left sides for the $m_\lambda$. So it holds for $m$.
The consequences follow as for a generator.
\end{proof}

\begin{remark}[The bound is attained]\label{koebe}
For the Koebe function $G(z)=z/(1-z)^2$ on $\DD$ one has
$G''(0)/G'(0)=4$, and there is equality in \eqref{grad} at the origin.
So the constant $4$ cannot be improved. A density of the cone may also
tend to zero at a boundary point. The map $z+z^2/2$ is univalent on
$\DD$, since the divided difference at two distinct points has
positive real part, and the corresponding density $|1+z|^2$ vanishes
at $-1$.
\end{remark}

\section{The optimal density}\label{optsec}
We now pass to limits of admissible densities. Write
$\M_{\loc}(\Omega)$ for the set of positive functions on $\Omega$
which are locally uniform limits of sequences in $\M(\Omega)$. We
impose no mass condition in this closure. It is again a convex cone,
and $h^\natural$ maps $\M_{\loc}(\Omega)$ into $\M_{\loc}(\Omega')$ for an
injection $h:\Omega'\to\Omega$, and onto it for a bijection. Inequality
\eqref{harnack} and the first inequality in \eqref{compact} pass to its
elements.

At the boundary, the behaviour of a limit is not controlled by local
convergence, and its cost could in principle fall below the norm. The
first part of the next lemma says that it does not.

\begin{lemma}[The optimal density]\label{relax}
\lean{mapping/Universality/Relaxation,mapping/Universality/CompactCosts,mapping/Universality/UniqueDensity,mapping/Universality/OptimalScale}
For $m\in\M_{\loc}(\Omega)$ and $q\in A^1(\Omega)$ one has
$M_\Omega(q)\le\cost_\Omega(q,m)$, allowing infinite cost.
For $q\ne0$ there exists a unique $m\in\M_{\loc}(\Omega)$ such that
$\cost_\Omega(q,m)=M_\Omega(q)$. It satisfies
\[
 \mass(m)=E_\Omega(q,m)=M_\Omega(q).
\]
We call it the \dfn{optimal density} of $q$.
\end{lemma}
\begin{proof}
\emph{The inequality.} The local closure and the cost are preserved by
conformal bijections. Use disc coordinates and take $m_j\in\M(\DD)$
converging locally uniformly to $m$. For $0<r<1$ the restrictions of
the $m_j$ to $r\DD$ belong to $\M(r\DD)$. They converge uniformly on
$\overline{r\DD}$, and $m$ is bounded away from zero there. So the
costs on this smaller disc converge, and
\[
 M_{r\DD}(q|_{r\DD})\le\cost_{r\DD}(q|_{r\DD},m|_{r\DD})
     \le\cost_\DD(q,m).
\]
Apply Lemma~\ref{exhaust} as $r\uparrow1$.

\emph{Existence.} Let $m_j\in\M(\Omega)$ be a minimizing sequence for
$q\ne0$. Both $\int m_j\dA$ and $\int |q|^2/m_j\dA$ are bounded.
Choose a closed disc in $\Omega$, with centre $z_1$, on which $|q|$ is
bounded below by a positive number. On this disc \eqref{compact}
compares each $m_j$ with $m_j(z_1)$, with a constant independent of
$j$. The first integral bounds the numbers $m_j(z_1)$ from above and
the second bounds them away from zero. By \eqref{compact} again, on
every compact set the $m_j$ are bounded from above and away from zero,
and their gradients are bounded, uniformly in $j$. By the
Arzel\`a--Ascoli theorem a subsequence converges locally uniformly to
a positive function $m$, which belongs to $\M_{\loc}(\Omega)$ by
definition. Fatou's lemma gives
$\cost_\Omega(q,m)\le M_\Omega(q)$. The first part gives equality.

\emph{Mass and energy.} For $u>0$ the density $um$ belongs to
$\M_{\loc}(\Omega)$ and
$\cost_\Omega(q,um)=\tfrac12\big(u\,\mass(m)+E_\Omega(q,m)/u\big)$. By
the first part this is at least $\cost_\Omega(q,m)$ for every $u$. So
the minimum over $u$ is at $u=1$, which means
$\mass(m)=E_\Omega(q,m)$.

\emph{Uniqueness.} Let $m$ and $n$ both attain the norm. Their
half-sum belongs to $\M_{\loc}(\Omega)$. The mass is linear, and at
each point
\[
 \frac{2}{m+n}\le\frac12\left(\frac1m+\frac1n\right),
\]
with equality only where $m=n$. If $m\ne n$, they differ on an open
set, on which $q$ has at most isolated zeros. Then
$\cost_\Omega(q,\tfrac12(m+n))<M_\Omega(q)$, which contradicts the
first part.
\end{proof}

How do we recognise the optimal density? We may vary it in the
direction of any other admissible density, and the cost must not
decrease to first order.

\begin{proposition}[Recognising the optimal density]\label{EL}
\lean{mapping/Universality/EulerTest,mapping/Universality/EulerBound,mapping/Universality/EnergyStep}
Let $0\ne q\in A^1(\Omega)$ and let $m\in\M_{\loc}(\Omega)$ have\index[subject]{optimal density!characterization}
finite mass and finite energy $E_\Omega(q,m)$. Then $m$ is the optimal
density of $q$ if and only if $\mass(m)=E_\Omega(q,m)$ and
\begin{equation}\label{ELeq}
 \int_\Omega n\,\frac{|q|^2}{m^2}\dA\le\int_\Omega n\dA
 \qquad\text{for every }n\in\M(\Omega).
\end{equation}
In that case \eqref{ELeq} also holds for every $n\in\M_{\loc}(\Omega)$,
with equality for $n=m$.
\end{proposition}
\begin{proof}
Let $m$ be optimal. The equality of mass and energy is in
Lemma~\ref{relax}, and it is the case of equality $n=m$ in
\eqref{ELeq}. Let $n\in\M_{\loc}(\Omega)$ have finite mass, since
otherwise there is nothing to prove. For $u>0$ the density $m+un$
belongs to $\M_{\loc}(\Omega)$, so its cost is at least
$M_\Omega(q)=\cost_\Omega(q,m)$ by Lemma~\ref{relax}. Hence
\[
 0\le\frac2u\big(\cost_\Omega(q,m+un)-\cost_\Omega(q,m)\big)
 =\int_\Omega n\dA-\int_\Omega\frac{n\,|q|^2}{m\,(m+un)}\dA .
\]
As $u\downarrow0$ the last integrand increases to $n\,|q|^2/m^2$, and
\eqref{ELeq} follows by monotone convergence.

Conversely, suppose $\mass(m)=E_\Omega(q,m)$ and \eqref{ELeq}. For
positive numbers, $(n-m)^2\ge0$ gives $1/n\ge2/m-n/m^2$. Multiply by
$|q|^2$ and integrate. For $n\in\M(\Omega)$ we get
\[
 E_\Omega(q,n)\ge2E_\Omega(q,m)-\int_\Omega n\,\frac{|q|^2}{m^2}\dA
 \ge2E_\Omega(q,m)-\mass(n).
\]
Hence $\cost_\Omega(q,n)\ge E_\Omega(q,m)=\cost_\Omega(q,m)$. Taking
the infimum over $n$ gives $M_\Omega(q)\ge\cost_\Omega(q,m)$, and
Lemma~\ref{relax} gives the opposite inequality.
\end{proof}

Thus the mean of $|q|^2/m^2$ with respect to every admissible
density of positive mass is at most one. With the optimal density
it is exactly one.

When is the excess over area zero? For the second differential in
Remark~\ref{picture}, no positive density gives a constant ratio.
Could a sequence of densities nevertheless make the cost tend to
area? The optimal density answers the question.

\begin{theorem}[Equality with area]\label{equality}
\lean{mapping/Universality/AreaEquality,mapping/Universality/UniqueDensity}
For $0\ne q\in A^1(\Omega)$,\index[subject]{norm M@norm $M$!equality with area}
\[
 \boxed{\quad M_\Omega(q)=I_\Omega(q)
       \quad\Longleftrightarrow\quad |q|\in\M_{\loc}(\Omega).\quad}
\]
In particular an interior zero implies $M_\Omega(q)>I_\Omega(q)$.
\end{theorem}
\begin{proof}
For a positive density $m$ the calculation in \eqref{square} gives
$\cost_\Omega(q,m)-I_\Omega(q)=\tfrac12\int_\Omega(|q|-m)^2/m\dA$. At
equality this integral vanishes for the optimal density of
Lemma~\ref{relax}. Hence $m=|q|$ everywhere by continuity. Conversely,
for $m=|q|\in\M_{\loc}(\Omega)$ the cost is $I_\Omega(q)$, and the
same lemma gives $M_\Omega(q)\le I_\Omega(q)$.
\end{proof}

\begin{remark}[A zero-free example]
Having no zeros is insufficient. On $\DD$ take $q(z)=e^{9z}$.
Then $\log(\sigma_\DD^2|q|)=2\log\sigma_\DD+9x$ has a gradient of
modulus $9$ at the origin, where $\sigma_\DD=1/2$. So
\eqref{grad} fails for $|q|$ at the origin, and then \eqref{harnack}
fails for some pair of nearby points. Since \eqref{harnack} holds on
$\M_{\loc}(\DD)$, this bounded differential also satisfies
$M_\DD(q)>I_\DD(q)$.
\end{remark}

\section{Directions of finite energy}\label{dirsec}\index[subject]{energy of a pair!directions of finite energy}
\stab{
\isymdef{W}{W}\isymdef{C}{C}\isymdef{c}{c_*}\isymdef{gamma}{\gamma}%
$W$ & A zero-free holomorphic function on $\DD$ whose squared modulus lies below a given density.\\
$C,c_*,\gamma$ & An absolute constant, and the constant and the exponent in a lower bound for $|W|$.\\
}
The optimal density is enough to differentiate the norm. There is a
difficulty. For that density the energy $E_\Omega(p,m)$ of a given
direction $p$ may be infinite, because the density may tend to zero at
a boundary point, as in Remark~\ref{koebe}, where $p$ does not. We shall find a dense set of
directions for which the energy is finite. They are the polynomial
multiples of a holomorphic function which is small where the density
is small.

\begin{lemma}[A holomorphic function below a density]\label{minor}
\lean{mapping/Universality/HolomorphicMinorant,mapping/Universality/MixtureHeights,mapping/Universality/FiniteBarycenter,mapping/Universality/GeneratorMinorant,mapping/Universality/LogCompactness}
For $m\in\M_{\loc}(\DD)$ there is a zero-free holomorphic function
$W$ on $\DD$, with $W(0)=1$, such that for an absolute constant $C$
\[
             |W|^2\le C\,\frac{m}{m(0)},\qquad
             \sigma_\DD\, |W'/W|\le C .
\]
\end{lemma}
\begin{proof}
\emph{Generators.} For $m=|G'|^2$ take $W=G'/G'(0)$.
Proposition~\ref{slope} yields $\sigma_\DD|G''/G'|\le3$.
For $m=|\phi'|^2\rho(\Re\phi)$ we normalize the following holomorphic
function by its value at zero,
\[
           \frac{\phi'(z)}
           {\cosh\big(\tfrac32(\phi(z)-\Re\phi(0)-\ii/2)\big)} .
\]
The imaginary part of the argument of the hyperbolic cosine has
modulus at most $3/4$. For $|\Im w|\le3/4$, the identity
$|\cosh w|^2=\sinh^2(\Re w)+\cos^2(\Im w)$ gives
$|\cosh w|^{-1}\le 2e^{-|\Re w|}/\cos(3/4)$ and
$|\tanh w|\le1/\cos(3/4)$. The normalizing hyperbolic cosine
has modulus at most one. Since $|(\log\rho)'|\le3$, we have
$\rho(x)/\rho(x')\ge e^{-3|x-x'|}$ for real $x,x'$, and the first
estimate follows. For the second, logarithmically differentiate and
use $\sigma_\DD|\phi''/\phi'|\le3$ from Proposition~\ref{slope} and
$\sigma_\DD|\phi'|\le\sigma_{S_1}\circ\phi\le1/\pi$ from
Lemma~\ref{coef}\,(ii) and Lemma~\ref{strip}.

\emph{Finite sums.} Let $m=\sum_j m_j$ be a finite sum of positive
multiples of generators, and let $W_j$ be the function for
the $j$th summand. We use the holomorphic logarithm of $W_j$ which
vanishes at zero, and the proportions $\omega_j=m_j(0)/m(0)$ of the
summands at the centre, to form the geometric mean
\[
 W=\exp\left(\sum_j\omega_j\log W_j\right),\qquad
 |W|^2\le\sum_j\omega_j|W_j|^2\le C\,\frac{m}{m(0)}.
\]
The first inequality is the inequality between the geometric and the
arithmetic mean. Averaging logarithmic derivatives gives the second
required bound.

\emph{Integrals and limits.} For a mixture
$m=\int_\Lambda m_\lambda\,\dd\mu(\lambda)$ in $\M(\DD)$, the
normalized density $m/m(0)$ is the average of the normalized generators
$m_\lambda/m_\lambda(0)$ with respect to the probability measure with
density $m_\lambda(0)/m(0)$ relative to $\mu$. On each compact disc the normalized generators are
uniformly bounded and equicontinuous by \eqref{compact}.
Partition their restrictions into finitely many sets of arbitrarily
small uniform diameter and choose one representative per set of
positive measure. The corresponding sets of parameters are measurable,
because the uniform distance on a compact disc is a supremum over a
countable dense set of points, and at each point the family is
measurable in $\lambda$. This approximates the average by finite convex
combinations. Using increasing discs gives local uniform convergence.
The functions $W$ for these combinations form a normal family by
the first bound. A limit has value one at zero, is zero-free by
Hurwitz's theorem and satisfies both estimates. One more such limit
covers $\M_{\loc}(\DD)$.
\end{proof}

\begin{remark}[Two consequences]\label{Wrem}
For $m$ of finite mass we have $\int_\DD|W|^2\dA<\infty$. Integrating
the logarithmic derivative on radii also gives
$|W(z)|\ge c_*(1-|z|)^\gamma$ for constants $c_*,\gamma>0$, since
$\int_0^r 2/(1-t^2)\,\dd t=\log((1+r)/(1-r))$.
\end{remark}

\begin{remark}[What the constant in \eqref{profile} buys here]
Of condition \eqref{profile} this chapter only uses $|(\log\rho)'|\le3$,
and it does so twice. In Proposition~\ref{slope} the exponential
$e^{\nu\zeta/2}$ has to be injective on $S_1$, which holds for
$|\nu|<4\pi$. In Lemma~\ref{minor} the number $3/4$ has to be less
than $\pi/2$. The bound on the second derivative of $\log\rho$ is not
used. All statements of the chapter also remain true, with the same
proofs, for the smaller cone generated by the densities $|G'|^2$
alone, whose norm is larger. The generators of the second kind are
there in Chapter~\ref{ch:contraction}. The
density which that proof produces on the strip $S_1$ contains
horizontal profiles, and they will have to satisfy \eqref{profile}.
\end{remark}

\begin{lemma}[Density of directions]\label{directions}
\lean{mapping/Universality/PowerEnvelope,mapping/Universality/StepLimit,mapping/Universality/DenseDirections,mapping/Universality/ChartDirections}
For $m\in\M_{\loc}(\DD)$ of finite mass, the directions
$p\in A^1(\DD)$ with $E_\DD(p,m)<\infty$ are dense in $A^1(\DD)$.
\end{lemma}
\begin{proof}
Take $W$ from Lemma~\ref{minor}. Every polynomial multiple of $W$ is
integrable by Remark~\ref{Wrem}, and it has finite energy because
$|W|^2/m$ is bounded on $\DD$.

Let $Y$ be the closure in $A^1(\DD)$ of these multiples. It is
invariant under multiplication by functions holomorphic in a larger
disc, by uniform polynomial approximation on $\overline\DD$. Choose
an integer $k>2\gamma$ with $\gamma$ as in Remark~\ref{Wrem}.
Use the logarithm of $W$ which vanishes at zero. If
$W^{1-j/k}\in Y$ for an integer $0\le j<k$, then for $0<r<1$
\[
      W(z)^{1-j/k}W(rz)^{-1/k}\in Y,\qquad
      W(z)^{1-j/k}W(rz)^{-1/k}\longrightarrow W(z)^{1-(j+1)/k}
      \quad(r\uparrow1).
\]
The modulus is bounded by
$c_*^{-1/k}(1+|W(z)|)(1-|z|)^{-\gamma/k}$, which is integrable by the
Cauchy--Schwarz inequality. So the convergence holds in area, and
starting with $W\in Y$ we reach $1\in Y$. Then $Y$ contains the
polynomials. They are dense by the dilation argument in
Lemma~\ref{exhaust} followed by Taylor approximation.
\end{proof}

\section{The first variation of the norm}\label{diffsec}
\begin{theorem}[First variation]\label{derivative}
\lean{mapping/Universality/QuadraticPrice,mapping/Universality/DenseLines,mapping/Universality/AreaPhase,mapping/Universality/FirstVariation,mapping/Applications/RiemannGauge}
Viewed over the reals, $M_\Omega$ is G\^ateaux differentiable at\index[subject]{norm M@norm $M$!first variation}
each $q\ne0$. Its derivative is the unique real linear functional
$\Gamma_q$ of dual norm one with $\Gamma_q(q)=M_\Omega(q)$. If $m$
is the optimal density of $q$, then
\begin{equation}\label{firstvar}
 DM_\Omega(q)[p]=\Re\int_\Omega\frac{p\,\bar q}{m}\dA
 \qquad\text{for every }p\in A^1(\Omega)\text{ with }E_\Omega(p,m)<\infty .
\end{equation}
At a point where $M_\Omega(q)=I_\Omega(q)$ the optimal density is
$|q|$, and for every $p\in A^1(\Omega)$
\[
                 DM_\Omega(q)[p]=\Re\int_\Omega
                           p\,\frac{\bar q}{|q|}\dA .
\]
\end{theorem}
\begin{proof}
The statements are invariant under conformal bijections, so we use
disc coordinates. Let $m$ be the optimal density of $q$. For any
supporting functional $\Gamma$ at $q$ given by the Hahn--Banach
theorem and any real $u$ we have, by Lemma~\ref{relax},
\[
 M_\DD(q)+u\,\Gamma(p)\le M_\DD(q+up)\le\cost_\DD(q+up,m).
\]
For a direction of finite energy the last expression is the quadratic
polynomial
\[
 \cost_\DD(q,m)+u\,\Re\int_\DD\frac{p\,\bar q}{m}\dA
 +\frac{u^2}2\,E_\DD(p,m)
\]
in $u$, and it agrees with the first expression at $u=0$. The product
$p\,\bar q/m$ is integrable by the Cauchy--Schwarz inequality. So the
linear coefficients agree, which is \eqref{firstvar} with $\Gamma(p)$
on the left. Thus all supports agree on the dense set of
Lemma~\ref{directions} and hence everywhere.

For arbitrary $p$, a support at $q+up$ converges on the real span
of $q,p$ to the restriction of $\Gamma_q$ as $u\to0$. Indeed,
every subsequential limit on this finite-dimensional space extends
by the Hahn--Banach theorem to a support at $q$. The difference
quotient lies between the two support values on $p$, proving
differentiability.

At equality with area the optimal density is $|q|$ by the proof of
Theorem~\ref{equality}. The integral in the last formula has modulus
at most $I_\Omega(p)\le M_\Omega(p)$ and takes the value
$M_\Omega(q)$ at $p=q$. Uniqueness identifies it with the derivative.
\end{proof}

\section{The norm on measurable coefficients}\label{meassec}
\stab{
\isym{f}{f}\isym{F Omega}{\mathcal F(\Omega)}\isym{a}{a}\isymdef{b}{b}\isymdef{f}{f^\#}\isymdef{Omega}{\Omega^\#}%
$f,\ \mathcal F(\Omega)$ & A measurable complex coefficient on $\Omega$ and the space of those of finite norm.\\
$a,b$ & Nonnegative measurable functions on $\Omega$.\\
$f^\#,\Omega^\#$ & The reflection of a coefficient with conjugation and the reflected domain, as in Lemma~\ref{reflection}.\\
}
So far the norm is defined on holomorphic differentials. The later
chapters also apply it to coefficients which are not holomorphic.
After a change of variables which is only smooth, the modulus of a
differential is no longer the modulus of a holomorphic function. In
Chapter~\ref{ch:reflection} we shall need the square roots $\sqrt{a+tb}$
of nonnegative functions. Nothing has to be changed in the definition.
The cost $\cost_\Omega(f,m)$ of Definition~\ref{norm} makes sense for
every measurable $f$.

\begin{definition}[Measurable coefficients]\label{measnorm}
For a measurable function $f:\Omega\to\C$ put\index[subject]{norm M@norm $M$!measurable coefficients}
\[
 M_\Omega(f)=\inf_{m\in\M(\Omega)}\cost_\Omega(f,m)\in[0,\infty].
\]
We write $\mathcal F(\Omega)$ for the set of measurable functions
$f$ on $\Omega$ with $M_\Omega(f)<\infty$. Two functions which agree
almost everywhere are identified.
\end{definition}

For $f\in A^1(\Omega)$ this is the norm of Definition~\ref{norm}.
A vector space of measurable functions is called \dfn[solid space]{solid} if a
measurable function dominated in modulus by a member of the space
belongs to the space.

\begin{proposition}[A solid normed space]\label{solid}
\leancurrent{mapping/Universality/SolidCoefficients,mapping/Universality/AreaNorm,mapping/Universality/DensityCone}
Let $\Omega$ be a simply connected proper plane domain.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item The set $\mathcal F(\Omega)$ is a complex vector space and
$M_\Omega$ is a norm on it. For every measurable $f$ we have
$I_\Omega(f)\le M_\Omega(f)$.
\item The number $M_\Omega(f)$ depends only on $|f|$. If
$|f|\le|f_1|$ almost everywhere, then $M_\Omega(f)\le M_\Omega(f_1)$.
In particular $\mathcal F(\Omega)$ is solid.
\item The space $\mathcal F(\Omega)$ contains $A^1(\Omega)$, and
$I_\Omega\le M_\Omega\le3\,I_\Omega$ on $A^1(\Omega)$.
\end{enumerate}
\end{proposition}
\begin{proof}
The cost of a pair $(f,m)$ involves $f$ only through $|f|$, and it
does not decrease when $|f|$ increases. Taking the infimum over $m$
gives (ii). At each point $m+|f|^2/m\ge2|f|$. So
$\cost_\Omega(f,m)\ge I_\Omega(f)$ for every $m$, and
$I_\Omega(f)\le M_\Omega(f)$. In particular $M_\Omega(f)=0$ only if
$f=0$ almost everywhere.

Let $c\ne0$ be a complex number. For $m\in\M(\Omega)$ the density
$|c|m$ belongs to the cone, and
$\cost_\Omega(cf,|c|m)=|c|\,\cost_\Omega(f,m)$. Hence
$M_\Omega(cf)=|c|M_\Omega(f)$. For $c=0$ we use the densities $sm$
with $s\downarrow0$, whose masses tend to zero, and get
$M_\Omega(0)=0$. By Lemma~\ref{addition}, for measurable $f,f_1$ and
$m,n\in\M(\Omega)$,
\[
 M_\Omega(f+f_1)\le\cost_\Omega(f+f_1,m+n)
 \le\cost_\Omega(f,m)+\cost_\Omega(f_1,n).
\]
Take the infimum over $m$ and $n$. This is the triangle inequality,
and (i) follows. Finally (iii) is Theorem~\ref{main}.
\end{proof}

\section{Invariance, disjoint restriction and scalar concavity}\label{threesec}
Which properties of the norm do the later chapters use? There are
seven of them, and we list them in Section~\ref{sevensec}. Here are
the first three. For holomorphic coefficients the first two are
Theorems~\ref{main} and~\ref{cuts}. The proofs for measurable
coefficients are the same. The third one is new, and it is the
reason why we defined the norm by an infimum of costs which are
affine in $|f|^2$.

For a holomorphic injection $h:\Omega'\to\Omega$ and a measurable
function $f$ on $\Omega$ we keep the notation
$h^*f=(f\circ h)(h')^2$ of Definition~\ref{pull}. For the reflection
in the real axis we write $f^\#(z)=\overline{f(\bar z)}$ on
$\Omega^\#$, as in Lemma~\ref{reflection}.

\begin{normtheorem}[Three properties of the norm]\label{three}
\leancurrent{mapping/Universality/MeasurableProperties,mapping/Universality/PriceOmission}
Let $\Omega$ be a simply connected proper plane domain, and let $f$\index[subject]{scalar concavity}
be a measurable complex function on $\Omega$. Infinite values are
allowed in the following statements.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item \emph{Invariance.} If $h:\Omega'\to\Omega$ is a conformal
bijection, then $M_{\Omega'}(h^*f)=M_\Omega(f)$. For the reflection
in the real axis, $M_{\Omega^\#}(f^\#)=M_\Omega(f)$. The same holds
for the reflection in any other line.
\item \emph{Disjoint restriction.} Let $\Omega_j\subset\Omega$ be
pairwise disjoint simply connected domains, with $j$ in a finite or
countable set. Then
\begin{equation}\label{meascut}
 \sum_jM_{\Omega_j}(f|_{\Omega_j})
 +\int_{\Omega\setminus\bigcup_j\Omega_j}|f|\dA\le M_\Omega(f).
\end{equation}
In particular, for every holomorphic injection $h:\Omega'\to\Omega$,
\begin{equation}\label{measomitted}
 M_{\Omega'}(h^*f)+\int_{\Omega\setminus h(\Omega')}|f|\dA\le M_\Omega(f).
\end{equation}
\item \emph{Scalar concavity.} Let $a,b\ge0$ be measurable functions
on $\Omega$. Then
\[
 t\longmapsto M_\Omega\big(\sqrt{a+tb}\,\big)\qquad(t\ge0)
\]
is a concave function with values in $[0,\infty]$. In particular it
is concave in the usual sense when all its values are finite.
\end{enumerate}
\end{normtheorem}
\begin{proof}
(i) Lemma~\ref{restriction} holds for measurable coefficients. Apply
it and \eqref{conepull} to $h$ and to its inverse, and take infima.
For the reflection in the real axis, Lemma~\ref{reflection} says that
$m\mapsto m^\#$ is a bijection from $\M(\Omega)$ onto
$\M(\Omega^\#)$. Since $|f^\#|$ and $m^\#$ are the compositions of
$|f|$ and $m$ with the reflection, which preserves area,
$\cost_{\Omega^\#}(f^\#,m^\#)=\cost_\Omega(f,m)$. Take infima again.
The reflection in another line is the composition of this one with
rigid motions $z\mapsto a+bz$, $|b|=1$. The conjugated pullback
differs from the composition by a constant factor of modulus one,
which does not change the norm.

(ii) We may suppose that $M_\Omega(f)$ is finite. Fix
$m\in\M(\Omega)$. Its restriction to $\Omega_j$ belongs to
$\M(\Omega_j)$ by \eqref{conepull} for the inclusion, and by
Lemma~\ref{restriction} the cost of the restricted pair is the
integral of $\tfrac12(m+|f|^2/m)$ over $\Omega_j$. On the complement
of the pieces the same integrand dominates $|f|$. Add these
inequalities, using monotone convergence when there are countably
many pieces. The sum is at most $\cost_\Omega(f,m)$. Now take the
infimum over $m$. For \eqref{measomitted} use the single piece
$h(\Omega')$, which is a simply connected proper domain, and the
invariance under the bijection $h:\Omega'\to h(\Omega')$.

(iii) For $m\in\M(\Omega)$ and $t\ge0$,
\[
 \cost_\Omega\big(\sqrt{a+tb},m\big)
 =\frac12\Big(\mass(m)+\int_\Omega\frac am\dA\Big)
 +\frac t2\int_\Omega\frac bm\dA
 =\alpha_m+t\,\beta_m .
\]
Here $\alpha_m,\beta_m\in[0,\infty]$, and $t\beta_m=0$ for $t=0$. A
function $t\mapsto\alpha+t\beta$ of this kind is concave with values
in $[0,\infty]$. This is clear when $\alpha$ and $\beta$ are finite
and when $\alpha=\infty$. When $\alpha<\infty=\beta$, the function is
infinite except at zero, and a point $\lambda s+(1-\lambda)s'$ with
$0<\lambda<1$ and $s\ne s'$ is not zero. Now let
$t=\lambda s+(1-\lambda)s'$ with $0\le\lambda\le1$. For every $m$,
\[
 \alpha_m+t\beta_m=\lambda(\alpha_m+s\beta_m)+(1-\lambda)(\alpha_m+s'\beta_m)
 \ge\lambda M_\Omega\big(\sqrt{a+sb}\,\big)
 +(1-\lambda)M_\Omega\big(\sqrt{a+s'b}\,\big).
\]
Take the infimum over $m$ on the left.
\end{proof}

In (iii) we add the squares of two coefficients, not the coefficients.
For each fixed density the energy is linear in the square of the
modulus. The norm is an infimum of such costs, and an infimum of
affine functions is concave. Theorem~\ref{r:integralbound} uses this
to add the asymmetry of a differential on an interior band to its
symmetric part.

\section{Quantitative loss under restriction}\label{losssec}
\stab{
\isym{psi}{\psi}\isymdef{O}{O}\isymdef{R}{\supprad}\isymdef{D R}{D_\supprad}\isymdef{q R}{[q]_\supprad}\isymdef{theta O}{\vartheta(O)}\isymdef{eta}{\eta}%
$\psi,\ O$ & A holomorphic injection of $\HH$ into itself and the set $\HH\setminus\psi(\HH)$ which it omits.\\
$\supprad,\ D_\supprad,\ [q]_\supprad$ & A positive number, the rectangle $|x|<\supprad$, $0<y<1$ and the local size \eqref{localsize} of a differential on it.\\
$\vartheta(O)$ & The weighted area \eqref{theta} of a measurable set $O\subset\HH$.\\
$\eta$ & The generator $4/(\pi|z+\ii|^4)$ on $\HH$, of mass one.\\
}
Let $\psi:\HH\to\HH$ be a holomorphic injection and let
$O=\HH\setminus\psi(\HH)$ be the set which it omits. By
Corollary~\ref{omitted} the pullback $\psi^*q$ has lost at least the
area of $q$ on $O$. This says nothing when $q$ is small on $O$ and
large elsewhere. Does the norm lose a definite part of $q$ wherever
$q$ lives? It does. The loss controls the size of $q$ on a fixed
rectangle next to the real axis, and the constant is proportional to
a weighted area of the omitted set. Here the optimal density of
Section~\ref{optsec} enters for the first time.

For $\supprad>0$ let
$D_\supprad=\{x+\ii y:\ |x|<\supprad,\ 0<y<1\}$. The \dfn{local size}
of $q\in A^1(\HH)$ on this rectangle is
\begin{equation}\label{localsize}
 [q]_\supprad=\left(\int_{D_\supprad}y^{12}\,|q|^2\dA\right)^{1/2}.
\end{equation}
It is finite. Indeed the mean value property on the disc of radius
$y$ about $z=x+\ii y$ gives $|q(z)|\le I_\HH(q)/(\pi y^2)$, so
$[q]_\supprad\le\tfrac13\sqrt{2\supprad}\,I_\HH(q)/\pi$. For a
measurable set $O\subset\HH$ let
\begin{equation}\label{theta}
 \vartheta(O)=\int_O e^{-4|x|}\,\min\{y^2,\,y^{-6}\}\dA(x+\ii y).
\end{equation}
We call this number the \dfn{weighted area} of $O$. It is positive
exactly when $O$ has positive area, and
$\vartheta(O)\le\vartheta(\HH)=\tfrac12\big(\tfrac13+\tfrac15\big)
=\tfrac4{15}$. Why this weight? The first-order bound of
Section~\ref{slopesec} bounds every density of the cone from below
by the weight times its value at $\ii$.

\begin{lemma}[A density seen from the point $\ii$]\label{near}
\leancurrent{mapping/Universality/NearDensity}
Let $m$ be a mixture of generators on $\HH$, or a member of
$\M_{\loc}(\HH)$. For every $z=x+\ii y\in\HH$,
\[
 m(\ii)\,e^{-4|x|}\min\{y^2,y^{-6}\}\le m(z)
 \le m(\ii)\,e^{4|x|}\max\{y^2,y^{-6}\}.
\]
Consequently, for every measurable set $O\subset\HH$,
\begin{equation}\label{reserve}
 \int_Om\dA\ge\vartheta(O)\,m(\ii),
\end{equation}
and $y^6m(z)\le e^{4\supprad}m(\ii)$ for $z\in D_\supprad$.
\end{lemma}
\begin{proof}
By Lemma~\ref{strip} we have $\sigma_\HH(z)=y$. The path from $\ii$
horizontally to $x+\ii$ and then vertically to $x+\ii y$ has
hyperbolic length $|x|+|\log y|$. So $d_\HH(z,\ii)\le|x|+|\log y|$.
Inequality \eqref{harnack} holds for mixtures by
Proposition~\ref{slope}, and it passes to locally uniform limits. We
apply it twice, exchanging the two points, and get
\[
 e^{-4|x|}\min\{y^4,y^{-4}\}\,m(\ii)\le y^2m(z)
 \le e^{4|x|}\max\{y^4,y^{-4}\}\,m(\ii).
\]
Divide by $y^2$. Integrating the lower bound over $O$ gives
\eqref{reserve}. On $D_\supprad$ we have $y<1$ and $|x|<\supprad$, so
the upper bound reads $m(z)\le e^{4\supprad}y^{-6}m(\ii)$.
\end{proof}

\begin{normtheorem}[Quantitative loss under restriction]\label{loss}
\leancurrent{mapping/Universality/RestrictionSaving,mapping/Universality/AreaVariation,mapping/Universality/LocalIncrement,mapping/Universality/NearDensity}
Let $\supprad>0$ and put\index[subject]{loss of norm!under restriction}
$c_\supprad=\big(\sqrt\pi\,(\supprad^2+4)\,e^{4\supprad}\big)^{-1}$.
For every $q\in A^1(\HH)$ and every holomorphic injection
$\psi:\HH\to\HH$, with omitted set $O=\HH\setminus\psi(\HH)$,
\begin{equation}\label{losseq}
 \boxed{\quad M_\HH(q)-M_\HH(\psi^*q)\ge c_\supprad\,\vartheta(O)\,[q]_\supprad .\quad}
\end{equation}
\end{normtheorem}
\begin{proof}
We may suppose $q\ne0$. Let $m\in\M_{\loc}(\HH)$ be the optimal
density of $q$ from Lemma~\ref{relax}. The pulled back density
$\psi^\natural m$ belongs to $\M_{\loc}(\HH)$, so its cost for
$\psi^*q$ is at least the norm, by the same lemma. By
Lemma~\ref{restriction},
\begin{equation}\label{outside}
 M_\HH(q)-M_\HH(\psi^*q)
 \ge\cost_\HH(q,m)-\cost_\HH(\psi^*q,\psi^\natural m)
 =\frac12\int_O\Big(m+\frac{|q|^2}{m}\Big)\dA
 \ge\frac12\,\vartheta(O)\,m(\ii).
\end{equation}
The last step is \eqref{reserve}. We now compare $[q]_\supprad$ with
the same number $m(\ii)$. For this we need to control $|q|/m$, and
the optimality inequality \eqref{ELeq} does it. We test it with the
density $\eta(z)=4/(\pi|z+\ii|^4)$. This is $|G'|^2$ for the
M\"obius map $G(z)=2/(\sqrt\pi\,(z+\ii))$, which takes $\HH$ onto a
disc of radius $1/\sqrt\pi$. So $\eta$ is a generator of mass one. On
$D_\supprad$ we have $|z+\ii|^2\le\supprad^2+4$. Thus
\[
 \frac{4}{\pi(\supprad^2+4)^2}\int_{D_\supprad}\frac{|q|^2}{m^2}\dA
 \le\int_\HH\eta\,\frac{|q|^2}{m^2}\dA\le\int_\HH\eta\dA=1 .
\]
By the last assertion of Lemma~\ref{near},
\[
 [q]_\supprad
 =\left(\int_{D_\supprad}(y^6m)^2\,\frac{|q|^2}{m^2}\dA\right)^{1/2}
 \le e^{4\supprad}m(\ii)\,\frac{\sqrt\pi\,(\supprad^2+4)}{2}
 =\frac{m(\ii)}{2\,c_\supprad}.
\]
Combine this with \eqref{outside}.
\end{proof}

The inequality is linear in the weighted area, and it also holds
when $\vartheta(O)=0$. A slit has area zero and loses nothing in
this estimate. Notice that we chose the optimal density of the
differential at hand. When we iterate restrictions in
Chapter~\ref{ch:decay}, each step chooses its own density, and no
relation between the densities of successive steps is needed.

\section{Restriction under a smooth change of variables}\label{smoothsec}
\stab{
\isym{g}{g}\isym{O}{O}\isymdef{J}{\realrange}\isymdef{K 1}{K_1}\isym{H}{H}\isymdef{Psi g H}{\Psi=g+H}\isymdef{J Psi}{J_\Psi}\isymdef{Psi natural q}{\Psi^\natural\vert q\vert }\isymdef{B t}{B_t}\isymdef{B R q}{\Bnd_\supprad(q)}\isymdef{P}{P}\isymdef{E}{E}\isymdef{epsilon}{\varepsilon}\isymdef{mu}{\mu}\isymdef{nu}{\nu}%
$g,\ O,\ \realrange,\ K_1$ & A holomorphic injection of $\HH$ into itself, its omitted set, an open real interval through which $g$ continues, and a compact interval in it.\\
$H,\ \Psi=g+H,\ J_\Psi$ & A small displacement supported in a collar over $K_1$, the perturbed map and its Jacobian.\\
$\Psi^\natural|q|$ & The pullback $(|q|\circ\Psi)J_\Psi$ of the area density of $q$.\\
$B_t,\ \Bnd_\supprad(q)$ & The translated rectangle $D_\supprad+\ii t$ and the size \eqref{sm:BR} of $q$ measured on these rectangles.\\
$P,\ E,\ \varepsilon$ & The collar $K_1\times(0,h_0]$, a compact subset of $O$ of positive area, and the size \eqref{sm:eps} of $H$.\\
$\mu,\nu$ & Sources: measurable functions on $\HH$ which we pair with $|f|$. They are not the measures of Definition~\ref{cone}.\\
}
In Theorem~\ref{loss} the map $\psi$ is holomorphic. In
Chapter~\ref{ch:decay} the inverse of a diffeomorphic part is only close to a
holomorphic model $g$, and the pullback of a holomorphic differential
by the perturbed map is not holomorphic. Does the loss survive? It
does when the perturbation is small in a collar next to the real
line and almost holomorphic there. The right side is then the size of
$q$ on translated rectangles instead of the local size. This is the
seventh property of the norm.

\subsection*{The statement}
Let $g:\HH\to\HH$ be a holomorphic injection with omitted set
$O=\HH\setminus g(\HH)$. For an orientation-preserving diffeomorphism
$\Psi$ of $\HH$ onto $g(\HH)$ we pull back the area density of a
differential by
\[
 \Psi^\natural|q|=(|q|\circ\Psi)\,J_\Psi,\qquad
 J_\Psi=|\Psi_z|^2-|\Psi_{\bar z}|^2 .
\]
For $\Psi=g$ this is $|g^*q|$. To measure how much of $q$ lies above
height $t$ we use the translated rectangle $B_t=D_\supprad+\ii t$ and
put
\begin{equation}\label{sm:BR}
 \Bnd_\supprad(q)=\sup_{0<t\le1}t^4\,M_{B_t}\big(q|_{B_t}\big).
\end{equation}
By Theorem~\ref{three}\,(i), $M_{B_t}(q|_{B_t})$ is the norm on
$D_\supprad$ of the pullback of $q$ by the translation
$z\mapsto z+\ii t$.

\begin{normtheorem}[Quantitative smooth restriction]\label{smooth}
\leancurrent{mapping/Universality/QuantitativeSmooth,mapping/Universality/SavingFromReserve,mapping/Universality/RectangleReserve,mapping/Universality/TransportSource,mapping/Universality/SourceMargin,mapping/Universality/UniformRepair,mapping/Universality/PullbackFiniteness}
For every $\supprad>0$ there is a constant $A_\supprad\ge1$, which\index[subject]{restriction!under a smooth change of variables}
depends only on $\supprad$, with the following property. Let
$g:\HH\to\HH$ be a holomorphic injection with $\vartheta(O)>0$.
Suppose that $g$ continues analytically through an open real interval
$\realrange$, with real values and positive derivative there. Let
$K_1\subset\realrange$ be a compact interval. Then there exist
$h_0>0$ and $\varepsilon_0>0$ such that the following holds. Let $H$
be a complex function of class $C^2$ on the closed half-plane which
is real on $\R$, vanishes outside $K_1\times[0,h_0]$, and satisfies
\begin{equation}\label{sm:Hbounds}
 \norm H_{C^2}\le\varepsilon_0,\qquad
 |H_{\bar z}|+y\,|DH_{\bar z}|\le\varepsilon_0\,y^5\qquad(y=\Im z).
\end{equation}
Then $\Psi=g+H$ is a diffeomorphism of $\HH$ onto $g(\HH)$, and for
every $q\in A^1(\HH)$ the function $\Psi^\natural|q|$ belongs to
$\mathcal F(\HH)$ and
\begin{equation}\label{sm:seven}
 \boxed{\quad M_\HH\big(\Psi^\natural|q|\big)
 +\frac{\vartheta(O)}{4A_\supprad}\,\Bnd_\supprad(q)\le M_\HH(q).\quad}
\end{equation}
\end{normtheorem}

The numbers $h_0$ and $\varepsilon_0$ may depend on $g$, $K_1$ and
$\supprad$. The coefficient $1/(4A_\supprad)$ does not depend on the
model $g$. For $H=0$ the theorem is a second form of
Theorem~\ref{loss}, for models which continue across an interval.
The proof occupies this section and the next one. It uses a dual
description of the norm. The definition of the cone matters here
more than anywhere else in the chapter.

\subsection*{The collar and a reserved set}
We measure the perturbation by
\begin{equation}\label{sm:eps}
 \varepsilon=\max\Big\{\norm H_{C^2},\
 \sup_{z\in\HH}y^{-5}\big(|H_{\bar z}|+y\,|DH_{\bar z}|\big)\Big\}.
\end{equation}
Let $P=K_1\times(0,h_0]$ be the collar. Since $\vartheta(O)>0$, the
set $O$ has positive area, and we fix a compact set $E\subset O$ of
positive area. The map $g$ is real and regular on $K_1$. So for
small $h_0$ the image of a slightly enlarged collar stays near the
real line and misses $E$. We fix such an $h_0\le\tfrac12$. For all sufficiently
small $\varepsilon$ the map $\Psi$ and its inverse have bounded
derivatives on the enlarged collar, and there $\Im\Psi\asymp y$ and
$J_\Psi\asymp1$.

Why is $\Psi(\HH)=g(\HH)$? On $g(\HH)$ the change is
$\id+H\circ g^{-1}$. The displacement $H\circ g^{-1}$ is real on
$g(K_1)$ and vanishes outside the image of the closed collar. Extend
it by zero to the closed half-plane and reflect it across the real
line. Its Lipschitz constant is less than one for small
$\varepsilon$. So the resulting map is a homeomorphism of the plane
which preserves $\HH$ and fixes $O$ pointwise. Hence it maps $g(\HH)$
onto itself, and $\Psi$ is a diffeomorphism of $\HH$ onto $g(\HH)$.
The set $E$ will be used for a correction in
Section~\ref{repairsec}. The mass which we count as lost is the mass
on all of $O$.

\subsection*{A dual formula for the norm}\index[subject]{norm M@norm $M$!dual formula}
Recall the two kinds of generators of Definition~\ref{cone}. We call
a measurable function $\mu$ on $\Omega$ an \dfn{admissible source}
if
\begin{equation}\label{sm:tests}
 \int_\Omega|\mu|^2\,m\dA\le\int_\Omega m\dA
 \qquad\text{for every generator $m$ on $\Omega$ of finite mass}.
\end{equation}
By Tonelli's theorem the same inequality then holds for every
$m\in\M(\Omega)$.

\begin{lemma}[The norm as a maximum]\label{sm:dual}
\leancurrent{mapping/Universality/SourceMaximum,mapping/Universality/SourceDisk,mapping/Universality/AdmissibleSource,mapping/Universality/SourceTest,mapping/Universality/SourceWitness,mapping/Universality/DensityHilbert}
For every $f\in\mathcal F(\Omega)$,
\[
 M_\Omega(f)=\max_{\mu\ge0\ \text{\rm admissible}}\int_\Omega|f|\,\mu\dA .
\]
On $\Omega=\HH$ every admissible source satisfies
$\int_{|w-z|<y/2}|\mu(w)|^2\dA(w)\le Cy^2$ for $z=x+\ii y$, with an
absolute constant $C$.
\end{lemma}
\begin{proof}
For a density $m$ and $s>0$ the cost of $sm$ is
$\tfrac12(s\,\mass(m)+E_\Omega(f,m)/s)$. Optimizing over $s$ gives
\begin{equation}\label{sm:product}
 M_\Omega(f)=\inf_{m\in\M(\Omega)}
 \mass(m)^{1/2}\,E_\Omega(f,m)^{1/2}.
\end{equation}
Let $\mu$ be admissible. By the Cauchy--Schwarz inequality and
\eqref{sm:tests}, for every $m\in\M(\Omega)$,
\[
 \int_\Omega|f|\,|\mu|\dA
 \le E_\Omega(f,m)^{1/2}\Big(\int_\Omega|\mu|^2m\dA\Big)^{1/2}
 \le E_\Omega(f,m)^{1/2}\,\mass(m)^{1/2}.
\]
So the pairing is at most $M_\Omega(f)$.

Conversely, by the Hahn--Banach theorem there is a real linear
functional $L$ on $\mathcal F(\Omega)$ with $|L|\le M_\Omega$ and
$L(|f|)=M_\Omega(f)$. Fix one generator $m_1$ of finite mass. It is
bounded below on every compact set $K\subset\Omega$. By
\eqref{sm:product} the functional $L$ is bounded in $L^2$ on the
coefficients supported in $K$. The Riesz representation theorem and
an exhaustion of $\Omega$ by compact sets give a locally square
integrable function $\mu$ with $L(f_1)=\Re\int f_1\bar\mu\dA$ for
every square integrable $f_1$ of compact support. Now let $m$ be any
generator
of finite mass. By \eqref{sm:product} again,
$|L(f_1)|\le\mass(m)^{1/2}E_\Omega(f_1,m)^{1/2}$. Duality in the
weighted space $L^2(K,\dd A/m)$ gives
$\int_K|\mu|^2m\dA\le\mass(m)$, and \eqref{sm:tests} follows as $K$
increases to $\Omega$. So $|\mu|$ is an admissible source.

Choose a density $m$ of finite cost for $f$. By \eqref{sm:product}
the norm of $|f|\mathbf 1_{\Omega\setminus K}$ is at most
$\mass(m)^{1/2}\big(\int_{\Omega\setminus K}|f|^2/m\dA\big)^{1/2}$,
which tends to zero as $K$ increases. The function
$|f|\mathbf 1_K$ is square integrable, because $m$ is bounded on
$K$. So
\[
 M_\Omega(f)=L(|f|)=\lim_K\Re\int_K|f|\,\bar\mu\dA
 \le\int_\Omega|f|\,|\mu|\dA\le M_\Omega(f).
\]
Thus $|\mu|$ attains the maximum. For the local bound on $\HH$ test
\eqref{sm:tests} with $m(w)=4y^2/(\pi|w-\bar z|^4)$. As in the proof
of Theorem~\ref{loss} this is a generator of mass one, and
$m\ge64/(625\pi y^2)$ on the disc $|w-z|<y/2$.
\end{proof}

We shall use the lemma on $\HH$ and on the rectangles $B_t$. The
restriction to $B_t$ of a generator on $\HH$ is a generator on $B_t$,
because a restriction preserves injectivity and the condition on the
strip. So a nonnegative source $\nu_t$ on $B_t$ which attains
$M_{B_t}(q|_{B_t})$ satisfies
$\int_{B_t}\nu_t^2\,m\dA\le\int_{B_t}m\dA$ for every generator $m$ on
$\HH$.

\subsection*{A bound independent of the model}
In \eqref{reserve} we compared the mass on the omitted set with
$m(\ii)$. We next compare with the same number the cost of enlarging
a source on a rectangle. The fourth power of $t$ comes from an area
estimate for a univalent image. A generator of the second kind is
handled by comparison with two generators of the first kind.

\begin{lemma}[A strip generator between two plane generators]\label{sm:pm}
\leancurrent{mapping/Universality/StripSandwich}
Let $m=|G'|^2\rho(\Re G)$ be a generator of the second kind on a
domain $\Omega$, and let $z_0\in\Omega$. Then the functions
\[
 G_\pm(z)=\tfrac23\exp\big(\pm\tfrac32(G(z)-G(z_0))\big)
\]
are holomorphic injections of $\Omega$ into $\C$ with
$|G_\pm'(z_0)|=|G'(z_0)|$, and
\[
 \min_\pm|G_\pm'|^2\le\frac{m}{\rho(\Re G(z_0))}\le\max_\pm|G_\pm'|^2 .
\]
\end{lemma}
\begin{proof}
The image of $G$ lies in a strip of height one, and the exponential
is injective on a strip of height $\tfrac32<2\pi$. So neither
function identifies two points. We have
$|G_\pm'|^2=|G'|^2\exp(\pm3\,\Re(G-G(z_0)))$. Since
$|(\log\rho)'|\le3$, the quotient $\rho(\Re G(z))/\rho(\Re G(z_0))$
lies between the two exponentials.
\end{proof}

\begin{lemma}[A whole band and a translated rectangle]\label{sm:band}
\leancurrent{mapping/Universality/HighArea,mapping/Universality/WeightedRectangle,mapping/Universality/RectangleDisks,mapping/Universality/PlaneGrowth,mapping/Universality/HighRoute}
For $B>0$ and $0<t\le1$ let
$E_t(B)=\{|x|\le B,\ t/2\le y\le t\}$. Every generator $m$ on $\HH$
satisfies
\begin{equation}\label{sm:bandeq}
 \int_{E_t(B)}m\dA\le C_B\,t^{-4}\,m(\ii).
\end{equation}
For $B_t=D_\supprad+\ii t$ and every admissible source $\nu$ on
$\HH$,
\begin{equation}\label{sm:rectangle}
 \int_{B_t}(1+|\nu|^2)\,m\dA\le A_\supprad\,t^{-4}\,m(\ii),
 \qquad1\le A_\supprad\le C(1+\supprad^2)^4 .
\end{equation}
The constants $C_B$ and $A_\supprad$ depend only on $B$ and on
$\supprad$.
\end{lemma}
\begin{proof}
Consider the larger rectangle $|x|<\supprad+1$, $t/2<y<3$. There
\[
 1-\left|\frac{z-\ii}{z+\ii}\right|
 \ge\frac{2y}{|z+\ii|^2}
 \ge\frac{t}{(\supprad+1)^2+16}.
\]
Let $m=|G'|^2$. In the disc coordinate $\zeta=(z-\ii)/(z+\ii)$ the
derivative of $G$ at the origin has modulus $2|G'(\ii)|$. By the
growth theorem for univalent functions \cite{duren}, the image of the
enlarged rectangle lies in a disc about $G(\ii)$ of radius at most
$2((\supprad+1)^2+16)^2\,t^{-2}\,|G'(\ii)|$. Since $G$ is injective,
the integral of $|G'|^2$ over the enlarged rectangle is at most the
area of this disc. For a generator of the second kind apply the
upper comparison of Lemma~\ref{sm:pm} at $z_0=\ii$ and add the two
bounds for $G_\pm$. This bounds the mass on the enlarged rectangle by
$C(1+\supprad^2)^4t^{-4}m(\ii)$, and it gives \eqref{sm:bandeq} when
we take $\supprad=B$.

Partition each dyadic band $s/2<y<s$ into squares of side $s/64$,
and retain those which meet $B_t$. They lie in the enlarged
rectangle, up to sets of area zero. Each such square $D$ has bounded
hyperbolic diameter, so $\sup_Dm\le C\inf_Dm$ with an absolute
constant by \eqref{harnack}. Lemma~\ref{sm:dual}, on the disc about
the centre of $D$ of radius half its height, gives
$\int_D|\nu|^2\dA\le C|D|$. Thus
$\int_D(1+|\nu|^2)\,m\dA\le C\int_Dm\dA$. Sum over the disjoint
squares and use the bound for the mass which we have just proved.
\end{proof}

\subsection*{From a change of area to the theorem}
The change of variables in a generator $m$ on $\HH$ gives
\[
 n_0=(m\circ\Psi)\,J_\Psi,\qquad
 \int_\HH n_0\dA=\int_{g(\HH)}m\dA
 \le\int_\HH m\dA-\vartheta(O)\,m(\ii)
\]
by \eqref{reserve}. But $n_0$ generally comes from a coordinate which
is not holomorphic. We have to compare it with a genuine generator,
uniformly over all coordinates. The next lemma does this. We prove
it in Section~\ref{repairsec}.

\begin{lemma}[Repairing a generator]\label{sm:repair}
\leancurrent{mapping/Universality/UniformRepair,mapping/Universality/GeneratorRepair,mapping/Universality/GeneratorModel,mapping/Universality/TransportedWeight,mapping/Universality/ChartWeight,mapping/Universality/ComparableWeight}
There are constants $\varepsilon_1>0$ and $C_g$, which depend on $g$,
on the collar and on $E$, with the following property. Suppose
$\varepsilon\le\varepsilon_1$. For each generator $m$ on $\HH$ of
finite mass there is a generator $n$ of the same kind such that
$\tfrac12n_0\le n\le2n_0$ and
\begin{equation}\label{sm:repaireq}
 \int_\HH(1+|\mu|^2)\,|n-n_0|\dA\le C_g\,\varepsilon\,m(\ii)
\end{equation}
for every admissible source $\mu$ on $\HH$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{smooth}]
Put $f_0=\Psi^\natural|q|$. We first show that $f_0$ has finite
norm. Outside the collar $P$ it equals $|g^*q|$, and
$M_\HH(g^*q)\le M_\HH(q)$ by Corollary~\ref{omitted}. In each dyadic
band $s/2<y<s$, $s=2^{-j}$, use squares $D$ of side $s/64$ and keep
those which meet $P$. Write $z_D$ for the centre of $D$ and $2D$ for
the concentric double, and put
\[
 Q_D=\int_{\Psi(2D)}|q|\dA,\qquad
 K_D(w)=\frac{s^2}{(w-\overline{z_D})^4}.
\]
The chart $\Psi$ is uniformly bi-Lipschitz on the enlarged collar
and $\Im\Psi\asymp y$ there. So the mean value property gives
$|q|\le Cs^{-2}Q_D$ on $\Psi(D)$, and $|K_D|\asymp s^{-2}$ on $D$.
Hence $\mathbf 1_D\,f_0\le C\,Q_D\,|K_D|$. Each $|K_D|$ is the
squared modulus of the derivative of a M\"obius map which is
injective on $\HH$, so it is a generator, and its mass is bounded by
an absolute constant. The doubles have bounded overlap, also after
applying $\Psi$, so $\sum_DQ_D\le C\,I_\HH(q)$. Moreover
$|K_D(w)|\le(\Im w)^{-4}$, so the sum $n_1=\sum_DQ_D|K_D|$ is finite
at every point. If $q\ne0$, it is a mixture of finite mass, and
$M_\HH(n_1)\le\cost_\HH(n_1,n_1)=\mass(n_1)$. Since
$f_0\le|g^*q|+C\,n_1$, Proposition~\ref{solid} shows that
$f_0\in\mathcal F(\HH)$.

Take a maximizing source $\mu\ge0$ for $f_0$ in Lemma~\ref{sm:dual},
and transport it by
\[
 \nu(\Psi(z))=\mu(z)\quad(z\in\HH),\qquad\nu=0\ \text{on }O .
\]
The change of variables $w=\Psi(z)$ gives
$M_\HH(f_0)=\int_\HH|q|\,\nu\dA$. Is $\nu$ admissible? Let $m$ be a
generator of finite mass and $n_0=(m\circ\Psi)J_\Psi$. Let $n$ be the
generator of Lemma~\ref{sm:repair}. It has finite mass. By
\eqref{sm:tests} for $n$,
\begin{align*}
 \int_\HH\nu^2\,m\dA
 &=\int_\HH\mu^2\,n_0\dA\\
 &\le\int_\HH n_0\dA+\int_\HH(1+\mu^2)\,|n-n_0|\dA\\
 &\le\int_\HH m\dA-\big(\vartheta(O)-C_g\,\varepsilon\big)\,m(\ii).
\end{align*}
We choose $\varepsilon_0\le\varepsilon_1$ so small that
$C_g\,\varepsilon_0\le\vartheta(O)/2$. Then $\nu$ is admissible, and
a margin of at least $\tfrac12\vartheta(O)\,m(\ii)$ remains.

We use the margin on a translated rectangle. Fix $0<t\le1$. Take a
nonnegative source $\nu_t$ on $B_t$ which attains
$M_{B_t}(q|_{B_t})$, and extend it by zero. Put
$s=\vartheta(O)\,t^4/(4A_\supprad)\le1$. Since
$\int_{B_t}\nu_t^2\,m\dA\le\int_{B_t}m\dA$, the inequality
$2\nu\nu_t\le\nu^2+\nu_t^2$ and \eqref{sm:rectangle} give
\begin{align*}
 \int_\HH\big((\nu+s\nu_t)^2-\nu^2\big)\,m\dA
 &\le s\int_{B_t}\nu^2\,m\dA+(s+s^2)\int_{B_t}\nu_t^2\,m\dA\\
 &\le2s\,A_\supprad\,t^{-4}\,m(\ii)=\tfrac12\,\vartheta(O)\,m(\ii).
\end{align*}
Hence $\nu+s\nu_t$ is admissible. Pairing it with $|q|$ and using
Lemma~\ref{sm:dual} for $q$ we get
\[
 M_\HH\big(\Psi^\natural|q|\big)
 +\frac{\vartheta(O)}{4A_\supprad}\,t^4\,M_{B_t}\big(q|_{B_t}\big)
 \le M_\HH(q).
\]
Take the supremum over $t$. The dependence on the compact set $E$
has gone into the threshold $\varepsilon_0$.
\end{proof}

The local size of Theorem~\ref{loss} is controlled by the size on
translated rectangles. Fix $0<\supprad'<\supprad$. On a band of
height $s$ in $D_{\supprad'}$ the mean value property on discs of
radius comparable to $s$ gives
$\sup|q|\le Cs^{-6}\Bnd_\supprad(q)$, because the translated
rectangle with $t=s/4$ contains these discs and $I\le M$ on it. The
integral of $|q|$ over the band is at most
$16\,s^{-4}\Bnd_\supprad(q)$. Multiplying the two bounds and summing
over the dyadic bands we get
\begin{equation}\label{sm:compare}
 [q]_{\supprad'}^2=\int_{D_{\supprad'}}y^{12}\,|q|^2\dA
 \le C\,\Bnd_\supprad(q)^2\sum_{j\ge0}2^{-2j},
\end{equation}
with a constant which depends on $\supprad$ and $\supprad'$.

\section{Repairing a density after a smooth change of variables}\label{repairsec}\index[subject]{admissible density!change of variables}
\stab{
\isym{m}{m}\isym{G}{G}\isymdef{n 0}{n_0}\isym{n}{n}\isymdef{a G}{a_G}\isym{F}{F}\isymdef{Xi}{\Xi}\isymdef{S}{S}\isym{d}{d}\isymdef{w X i Y}{w=X+\ii Y}\isymdef{tau}{\tau}\isym{u}{u}\isym{gamma}{\gamma}\isym{p}{p}\isymdef{E F E}{E'=F(E)}\isym{chi}{\chi}\isymdef{B}{\mathsf B}\isymdef{B d}{\mathsf B_d}\isymdef{C d}{\mathsf C_d}\isymdef{K d}{K_d}\isymdef{omega}{\omega}\isym{sigma}{\sigma}\isymdef{Z}{\mathcal Z}\isymdef{D}{D}\isymdef{t D}{t_D}\isymdef{langle arangle D}{\langle a\rangle_D}%
$m,\ G,\ n_0,\ n$ & A generator on $\HH$ of finite mass, its coordinate, the density $(m\circ\Psi)J_\Psi$ and the generator which replaces it.\\
$a_G,\ F,\ \Xi$ & The number $|G'(\ii)|$, the normalized coordinate $(G-G(\ii))/a_G$ and the map $F\circ\Psi$.\\
$S,\ d,\ w=X+\ii Y$ & The target of $F$, which is the plane or a strip of height $d=1/a_G$, and a point of it.\\
$\tau,\ u$ & The coefficient \eqref{sm:mu} which measures the failure of $\Xi$ to be holomorphic, and a displacement of the target.\\
$\gamma,\ p$ & Two exponents with $3<\gamma<\pi$, $p>2$ and $2p+\gamma/\pi<5$.\\
$E'=F(E),\ \chi$ & The image of the reserved set and a bounded function on it of integral one.\\
$\mathsf B,\ \mathsf B_d,\ \mathsf C_d,\ K_d$ & The Beurling transform, its analogue on the strip, the corresponding potential operator and its kernel.\\
$\omega,\ \sigma,\ \mathcal Z$ & The unknown of the fixed point equation \eqref{sm:fp}, the source $\mathcal Z\omega$ and the projection to integral zero.\\
$D,\ t_D,\ \langle a\rangle_D$ & A small square in $\HH$, its height above the real line and the mean of a function $a$ on it.\\
}
In this section we prove Lemma~\ref{sm:repair}. The notation and the
assumptions on $g$, $H$, $\Psi$, the collar $P$ and the reserved set
$E$ are those of Section~\ref{smoothsec}. The constants $C$ may
depend on $g$, on the collar and on $E$. They do not depend on the
generator $m$ or on the source $\mu$. Besides the first-order bound
of Section~\ref{slopesec} we use the growth and distortion theorems
for univalent functions and Koebe's quarter theorem, for which we
refer to Duren \cite{duren}.

We first describe the change of variables that will give $n$.
Normalize the coordinate $G$ of $m$ by
\[
 a_G=|G'(\ii)|,\qquad F=(G-G(\ii))/a_G,\qquad \Xi=F\circ\Psi .
\]
For a plane coordinate take $S=\mathbb C$. For a strip coordinate
let $S=(S_1-G(\ii))/a_G$, where $S_1$ is the strip $0<\Im w<1$.
Its height $d=1/a_G$ satisfies $d\ge\pi$ by Schwarz--Pick at $\ii$.
We will find a small Lipschitz displacement $u$ in the target for which
$(\id+u)\circ \Xi$ is holomorphic. In the strip the displacement
must be real on both edges.

Write $w=X+\ii Y$ in this coordinate. On $\Xi(\HH)$ define
\begin{equation}\label{sm:mu}
 \tau(\Xi(z))=-\Xi_{\bar z}(z)/\overline{\Xi_z(z)} ,
 \qquad \tau=0\quad\text{off }\Xi(\HH).
\end{equation}
The chain rule asks for $u_{\bar w}=\tau(1+u_w)$ on the image.
We are free to choose $u_{\bar w}$ on $F(E)$. We will use this freedom
to make its integral zero. This cancellation gives an integrable
derivative at infinity, uniformly even for arbitrarily wide strips.

\begin{remark}[Why the profile matters]
In the strip, moving $w$ by $u$ moves the argument of the profile by
$\Re u/d$. Since $|(\log\rho)'|\le3$, the change in mass involves the
weight $\exp(3|X|/d)$. The derivative of the reflected Cauchy kernel
decays horizontally at rate $\pi/d$. The strict inequality $3<\pi$
is useful here.
\end{remark}

\subsection*{The error in the normalized coordinate}
Fix $\gamma$ and $p$ with
\[
 3<\gamma<\pi,\qquad p>2,\qquad 2p+\gamma/\pi<5 .
\]
In the plane we interpret $1/d$ as zero and take $S=\mathbb C$.
All constants below are independent of the generator. For a function
$\tau$ on $S$ let $\norm\tau_{\rm Lip}$ be the sum of its supremum norm
and its Lipschitz constant.

\begin{lemma}[Size and separation]\label{sm:normalized}
\leancurrent{mapping/Universality/SizeSeparation,mapping/Universality/BoundaryCoefficient,mapping/Universality/InteriorCoefficient,mapping/Universality/CollarControl,mapping/Universality/DefectDerivative,mapping/Universality/ImageCoefficient,mapping/Universality/ExteriorLipschitz,mapping/Universality/PolynomialDecay,mapping/Universality/ReservedImage,mapping/Universality/ImageQuarter,mapping/Universality/TargetGrowth,mapping/Universality/NormalizedTarget,mapping/Universality/ImagePreserved}
The coefficient \eqref{sm:mu} satisfies
\begin{equation}\label{sm:decayb}
 \norm\tau_{\rm Lip}\le C\varepsilon,\qquad
 |\tau(w)|\le C\varepsilon(1+|w|)^{-p} e^{-\gamma |X|/d}.
\end{equation}
In the strip it vanishes on the edges by continuous extension.
The compact set $E'=F(E)$ lies in a fixed disc, has area bounded
below by a positive constant and is a uniformly positive distance
from both $\operatorname{supp} \tau$ and the boundary of the target.
\end{lemma}
\begin{proof}
On the collar write $\xi=\Psi(z)$, so $\Im\xi\asymp y$ and
$|\xi|$ is bounded. Koebe growth, distortion and the pre-Schwarzian
bound for the normalized univalent function $F$ give
\[
 |F(\xi)|\le C y^{-2},\qquad |F'(\xi)|\ge c y,\qquad
 |F''(\xi)/F'(\xi)|\le C/y .
\]
For the first two use disc coordinates centered at $\ii$, as in
Lemma~\ref{sm:band}. For the last use a disc of radius $\Im\xi$.
In the strip, hyperbolic length dominates $\pi|\dd X|/d$. The path
in $\HH$ from $\ii$ horizontally and then vertically to $\xi$ gives
\[
 \pi |X|/d\le C+\log(1/y).
\]
Now $|\tau(\Xi(z))|\le C\varepsilon y^5$ by \eqref{sm:Hbounds}. The two
growth estimates and the choice of $p,\gamma$ give the decay.
Differentiation in $z$ costs at most $C\varepsilon y^4$, including
the derivative of the phase $F'/\overline{F'}$. The inverse differential
of $\Xi$ has norm at most $C/y$ there. Thus the derivative in $w$ is
bounded. As points of the support in $\Xi(\HH)$ tend to a finite
boundary point of that image, their preimages in the collar satisfy
$y\to0$, so extension by zero preserves the Lipschitz bound.

On the fixed compact set $E$, distortion bounds $|F|$ from above
and $|F'|$ from below. Choose a common positive disc radius about
points of $E$ so the discs lie in $\HH$ and miss $\Psi(P)$.
Koebe's quarter theorem puts discs of uniformly positive radius in
their images. This gives the separation. Integrating $|F'|^2$ on
$E$ proves the area assertion.
\end{proof}

\subsection*{Cancellation on a set of positive area}
If the omitted set contains a disc we can use a smooth bump of
integral one there. For a set with empty interior we need a bounded
function whose Cauchy potential is Lipschitz. It may be complex valued.

Write $\mathsf B=\partial_w\bar\partial_w^{-1}$ on the plane for
the Beurling transform, with principal value kernel $-1/(\pi w^2)$.
The Cauchy kernel is $1/(\pi w)$. We recall the short argument for
the weak estimate used below.

\begin{lemma}[A bounded compensating source]\label{sm:bump}
\leancurrent{mapping/Universality/CompensatingSource,mapping/Universality/BeurlingGraph,mapping/Universality/BeurlingSeparation,mapping/Universality/BeurlingTranspose,mapping/Universality/BoundedTests}
For every compact $E'\subset\mathbb C$ of positive area there exists
$\chi$ supported in $E'$ with
\[
 \int\chi\dA=1,\qquad
 \|\chi\|_\infty+\|\mathsf B\chi\|_\infty\le C/|E'| .
\]
\end{lemma}
\begin{proof}
The Fourier multiplier of $\mathsf B$ is the quotient of the symbols
of $\partial$ and $\bar\partial$ and has modulus one almost everywhere.
Hence the transpose $\mathsf B^{\rm t}$ for the bilinear integral
pairing also preserves the $L^2$ norm. For smooth compactly supported
$\omega $ the Calder\'on--Zygmund decomposition gives
\[
 |\{|\mathsf B^{\rm t}\omega |>\lambda\}|\le C\|\omega \|_1/\lambda .
\]
For completeness, choose the maximal dyadic squares where the average
of $|\omega |$ exceeds $\lambda$. Their total area is at most
$\|\omega \|_1/\lambda$. Replacing $\omega $ on each square by its mean gives
a function bounded by $4\lambda$ with $L^1$ norm at most $\|\omega \|_1$.
Use the $L^2$ estimate for this function. Each remainder has mean
zero on its square. Outside the triple square subtract the kernel
at the center. For side length $t$ and distance $r$ from the center,
the difference is $O(t/r^3)$, of bounded integral there. Sum the
$L^1$ estimates and use Chebyshev's inequality.

For any complex scalar $a$ the weak estimate implies
\[
 |a||E'|\le 2\|a-\mathsf B^{\rm t}\omega \|_{L^1(E')}+C\|\omega \|_1,
\]
by splitting at $|\mathsf B^{\rm t}\omega |=|a|/2$. Thus the functional
\[
 ((a-\mathsf B^{\rm t}\omega )|_{E'},\omega )\longmapsto a
\]
on a subspace of $L^1(E')\oplus L^1(\mathbb C)$ has norm at most
$C/|E'|$. Extend by Hahn--Banach. The two representing functions
are $\chi$ and $\mathsf B\chi$, as follows by setting first $\omega =0$
and then $a=0$. Extend $\chi$ by zero outside $E'$.
\end{proof}

For $E'$ from Lemma~\ref{sm:normalized} all bounds are uniform.
Off a fixed neighborhood of $E'$, the transform and its first
derivatives are uniformly bounded by direct differentiation.

\subsection*{A change of coordinates in the target}
\begin{lemma}[Straightening with an integrable error]\label{sm:target}
\leancurrent{mapping/Universality/Straightening,mapping/Universality/ReflectedDecay,mapping/Universality/DistantDerivative,mapping/Universality/DistantPotential,mapping/Universality/UniformStraightening,mapping/Universality/TargetFixedPoint,mapping/Universality/ReservedPotential}
With $\tau$ and $E'$ as in Lemma~\ref{sm:normalized}, there is a bi-Lipschitz map
$\id+u$ of $S$ onto itself such that $(\id+u)\circ \Xi$
is a holomorphic injection and
\begin{align}
 \|u\|_\infty+\|Du\|_\infty&\le C\varepsilon,\label{sm:uinfty}\\
 \int_S (|Du|+|u|/d)e^{3|X|/d}\dA&\le C\varepsilon.\label{sm:uone}
\end{align}
\end{lemma}

\begin{proof}
In the plane use the Cauchy kernel. For a strip reflect the source
by conjugation across an edge and repeat with period $2\ii d$.
Integrate over one period against
\[
 K_d(w)=\frac1{2d}\coth\!\left(\frac{\pi w}{2d}\right).
\]
This kernel has principal part $1/(\pi w)$, and reflection gives real
values of the potential on the edges. Write $\mathsf C_d$ for this
potential operator, including the reflection, and
$\mathsf B_d=\partial_w\mathsf C_d$. In the plane these denote the
ordinary Cauchy and Beurling operators. In both cases
$\bar\partial_w\mathsf C_d\sigma=\sigma$ in the target.

Take $\chi$ from Lemma~\ref{sm:bump} and put $\mathcal Z \omega =\omega -\chi\int_S \omega \dA$.
Solve
\begin{equation}\label{sm:fp}
 \omega =\tau(1+\mathsf B_d\mathcal Z \omega ),\qquad \sigma=\mathcal Z \omega ,\qquad u=\mathsf C_d\sigma .
\end{equation}
Use the real Banach space of complex $C^{0,1/2}$ functions supported
in $\operatorname{supp} \tau$, integrable and zero on the strip edges,
with the sum of the two norms. We give the uniform estimates for the
contraction, since the width of the strip can tend to infinity.

For such $\omega $,
\[
 \|\mathsf B_d \omega \|_{C^{0,1/2}(S)}
 \le C(\|\omega \|_{C^{0,1/2}(S)}+\|\omega \|_{L^1(S)}).
\]
Indeed reflection preserves the H\"older bound up to a fixed factor.
Within distance one use the plane principal value with a smooth
radial cutoff, subtracting the value at the center. For points at
distance $r<1/4$, the integrals within $2r$ of either center are
$O(\|\omega \|_{C^{0,1/2}}r^{1/2})$ after subtraction. On the rest use
the kernel difference, bounded at distance $t$ by $Cr/t^3$, against
the oscillation $O(t^{1/2})$ times the H\"older norm. The change of
subtracted constant costs $O(r^{1/2})$ times this norm by cancellation
on circular annuli. The remaining kernel and its first derivative
are uniformly bounded, by scaling $K_d$ and using $d\ge\pi$.
For $\mathsf B_d\chi$ we have a uniform supremum bound and a uniform
first derivative bound near $\operatorname{supp} \tau$. Indeed for the
strip take the source and the two nearest reflected copies, using
Lemma~\ref{sm:bump} on each. The remaining kernel is bounded by
$C/d^2$ and its derivative by $C/d^3$, by the partial fraction
expansion of $K_d'$ or by removing its nearest poles and scaling.
The copies stay separated from the support of $\tau$ by
Lemma~\ref{sm:normalized}. Thus multiplication by $\tau$ in \eqref{sm:fp}
gives a contraction of norm at most $C\varepsilon$ for its linear part.
The solution has norm $O(\varepsilon)$, and
\begin{equation}\label{sm:nu}
 \int_S\sigma\dA=0,\qquad
 |\sigma(w)|\le C\varepsilon(1+|w|)^{-p}e^{-\gamma |X|/d}
\end{equation}
since the compensating source is supported in a fixed disc.

Both derivatives of $u$ are bounded by $C\varepsilon$. The potential
itself has this bound by local integrability of the kernel and
boundedness away from the pole. It has a Lipschitz representative.
For small $\varepsilon$, $\id+u$ is bi-Lipschitz onto the plane
by the contraction mapping theorem, using the reflected extension
in the strip case. It preserves both strip edges and the strip.
On $\Xi(\HH)$ the compensation vanishes, so $u_{\bar w}=\tau(1+u_w)$.
The chain rule in \eqref{sm:mu} gives
$\bar\partial((\id+u)\circ \Xi)=0$ almost everywhere, hence
holomorphicity by the distributional Cauchy--Riemann equation.
Injectivity follows by composition.

\normlead{The plane integral.}
We claim that a mean-zero source satisfying \eqref{sm:nu} in the plane,
even just with the polynomial decay, satisfies
$\|\mathsf B\sigma\|_1\le C\varepsilon$. On a fixed disc use the $L^2$
isometry. On $r<|w|<2r$, $r=2^j\ge2$, the part of the source outside
$|w|<r/2$ costs $C\varepsilon r^{2-p}$ in $L^1$ on the annulus by
the same isometry and Cauchy--Schwarz. For the inside part subtract
the kernel at the center of the source disc. The constant term costs
at most $C\varepsilon r^{2-p}$ by zero mean. The difference costs
\[
 \frac C r\int_{|\zeta|<r/2}|\zeta|\,|\sigma(\zeta)|\dA(\zeta)
 \le C\varepsilon r^{2-p}
\]
since $2<p<3$. These estimates sum. They also apply to a strip source
extended by zero and to its reflected copies, each centered at the
corresponding image of zero.
\normlead{The central part of a strip.}
For $|X|\le4d$ the weight is bounded. As above, $\mathsf B_d$
is the sum of the plane transforms of the three nearest copies and a
remainder bounded by $C\|\sigma\|_1/d^2$. The area of the central part
is $8d^2$, so the plane estimate applies. For $\mathsf C_d$ itself,
the integral of the absolute kernel over this central part, for
each fixed source point, is $O(d)$ by scaling and local integrability
of the simple poles. Divide by $d$.

\normlead{The ends.}
Use the blocks $S_j=\{w\in S:jd<X<(j+1)d\}$, $j\in\mathbb Z$,
and consider a target block outside the central part. For sources
in the three blocks $S_{j-1},S_j,S_{j+1}$, \eqref{sm:nu} gives a
supremum bound $C\varepsilon d^{-p}e^{-\gamma |j|}$.
The three plane transforms restricted to these sources cost
$C\varepsilon d^{2-p}e^{-\gamma|j|}$ in $L^1(S_j)$ by the $L^2$
isometry. The remainder satisfies the same bound.
The potential divided by $d$ costs the same by the integrated
kernel estimate. Multiplying by $e^{3(|j|+1)}$ still gives a summable
series since $\gamma>3$.

For the other source blocks write $\Delta=X-\Re\zeta$.
When $|\Delta|\ge d$ the formula for the hyperbolic cotangent gives
\[
 |K_d'(w-\zeta)|+
 \frac1d\left|K_d(w-\zeta)-\frac{\operatorname{sgn}\Delta}{2d}\right|
 \le C d^{-2}e^{-\pi|\Delta|/d}.
\]
This kernel integrates against the weight in the target to at most
$C e^{3|\Re\zeta|/d}$ since $\pi>3$. Apply \eqref{sm:nu} and Fubini.
To treat the constant in the potential, subtract
$\operatorname{sgn}X/(2d)$ for every source, using zero total integral
on the period. On the three nearby blocks this costs at most the
same bound as above. Elsewhere the two signs differ only if $X$
lies between $0$ and $\Re\zeta$. There
\[
 \int_{\min(0,\Re\zeta)}^{\max(0,\Re\zeta)}
         d^{-1}e^{3|X|/d}\dd X\le C e^{3|\Re\zeta|/d}.
\]
This accounts for the vertical length $d$ and the division by $d$.
Finally $u_{\bar w}=\sigma$ is directly integrable with the weight.
This proves \eqref{sm:uone}.
\end{proof}

\subsection*{Returning to the source half-plane}
We still have to control the factor $|\mu|^2$ in \eqref{sm:repaireq}.
The source need not be bounded. We will use the local square means
from Lemma~\ref{sm:dual} and an interior estimate for the error.

In the following arguments partition $\HH$ into small squares $D$
of side comparable to their height $t_D$ above the real line. For
example, subdivide each dyadic band of height $t/2$ into squares of
side $t/64$. The concentric enlargements $4D$ have bounded overlap
and stay in $\HH$. Write $\langle a\rangle_D=|D|^{-1}\int_D a\dA$.
We can refine this partition by any fixed factor when needed.

\begin{proof}[Proof of Lemma~\ref{sm:repair}]
Use Lemma~\ref{sm:target} and take the genuine univalent coordinate
\[
 \widehat G=G(\ii)+a_G(\id+u)\circ \Xi .
\]
In the strip its image still lies in $S_1$. Define $n$ with the
same profile as $m$, using $\widehat G$ in place of $G$. In the
plane suppress the profile factors and every term containing $1/d$.
Almost everywhere,
\[
 \frac{n}{n_0}=(J_{\id+u}\circ \Xi)
 \frac{\rho(\Re G(\Psi)+a_G\Re u(\Xi))}{\rho(\Re G(\Psi))}.
\]
By \eqref{sm:uinfty} and the logarithmic derivative bound, this
ratio lies between $1/2$ and $2$. In particular $n$ has finite mass.
For $H_0=|Du|+|u|/d$, the change of variables $w=\Xi(z)$ gives
\begin{equation}\label{sm:average}
 \int_\HH (H_0\circ \Xi)n_0\dA
 \le m(\ii)\int_S H_0(w)e^{3|X|/d}\dA(w)
 \le C\varepsilon m(\ii).
\end{equation}

For the local estimate write
\[
 \lambda=\frac{((\id+u)\circ \Xi)'}{\Xi_z},\qquad
 U_0=u\circ \Xi .
\]
Here the prime differentiates a holomorphic map. We have
$|\lambda-1|\le C|Du|\circ \Xi$ almost everywhere, by the chain
rule and $|\Xi_{\bar z}|\le |\Xi_z|$. Since
$J_\Xi=|\Xi_z|^2(1-|\Xi_{\bar z}/\Xi_z|^2)$, we obtain
\[
 \left|\frac n{n_0}-1\right|\le C\left(
 |\lambda-1|+|U_0|/d+|\Xi_{\bar z}/\Xi_z|^2\right).
\]

The two derivatives needed for the interior estimate are
\[
 \bar\partial\lambda=-\lambda\,\frac{\Xi_{z\bar z}}{\Xi_z},
 \qquad \bar\partial U_0=-\Xi_{\bar z}.
\]
Both vanish off the collar $P$. On $P$, the first is bounded by
$C\varepsilon y^4$, by \eqref{sm:Hbounds} and
$|F''(\Psi)/F'(\Psi)|\le C/y$. In the strip we have
$|F'(\Psi)|/d\le C/y$ by Schwarz--Pick, so
$|\bar\partial U_0|/d\le C\varepsilon y^4$ as well.
For a $C^1$ function $a$ on $2D$ use
\[
 \sup_D|a|\le C\langle |a|\rangle_{2D}
     +C t_D\sup_{2D}|\bar\partial a|.
\]
To see this, subtract the Cauchy potential of its $\bar\partial$
derivative restricted to $2D$. The potential is bounded by the
second term. Apply the mean estimate to the holomorphic remainder.
Both $U_0$ and $\lambda$ are $C^1$ inside $\HH$ by their formulas
in terms of $\Xi$ and the straightened map. Applying the estimate to
$\lambda-1$ and $U_0/d$, and bounding $|\Xi_{\bar z}/\Xi_z|$ directly,
gives
\[
 \sup_D|n/n_0-1|
 \le C\langle H_0\circ \Xi\rangle_{2D}
  + C\varepsilon t_D^5\,\mathbf 1_{\{2D\cap P\ne\varnothing\}} .
\]

The weight $n_0$ is comparable to its mean throughout $2D$.
One can use the pointwise comparison with $n$ and the distortion
bound for the genuine coordinate $\widehat G$. Multiplying by
$n_0(1+|\mu|^2)$ and integrating on $D$ therefore costs at most
\[
 C\int_{2D}(H_0\circ \Xi)n_0\dA
 + C\varepsilon t_D^5\,\mathbf 1_{\{2D\cap P\ne\varnothing\}}\int_D n_0\dA.
\]
Here we used $\langle|\mu|^2\rangle_D\le C$. Sum the first terms by
bounded overlap and \eqref{sm:average}. The collar can be chosen with
a fixed larger collar on which $\Im\Psi\asymp y$ and $J_\Psi\asymp1$,
containing all the relevant enlarged squares. Their images at height
$t$ are contained in a bounded number of bands of comparable height
and bounded horizontal extent. Thus the second terms cost at most
\[
 C\varepsilon m(\ii)\sum_{j\ge0}2^{-5j}2^{4j}
 \le C'\varepsilon m(\ii)
\]
by Lemma~\ref{sm:band}, with any fixed interior part handled by
distortion. This proves \eqref{sm:repaireq}.
\end{proof}

\section{The seven properties}\label{sevensec}\index[subject]{seven properties of the norm}
What do the later chapters need to know about the norm? On every
simply connected proper domain it is a norm on a solid space of
measurable coefficients. It depends only on the modulus and is
monotone in the modulus. The space contains $A^1(\Omega)$, and there
the norm lies between the area and three times the area. This is
Proposition~\ref{solid}. Beyond this we use seven properties. The
table says where each of them is proved for $M$.

\gtab{Property}{Where we prove it for the norm $M$}{
1. Invariance under conformal bijections and under reflections with conjugation & Theorem~\ref{three}\,(i)\\[3pt]
2. Disjoint restriction & Theorem~\ref{three}\,(ii)\\[3pt]
3. Scalar concavity & Theorem~\ref{three}\,(iii)\\[3pt]
4. Contraction of the transfer on symmetric tests, strict above the order two & Theorem~\ref{s:main}, for every real order from four on\\[3pt]
5. Bounded correction for translated powers & Theorem~\ref{s:five}, for every real order from four on\\[3pt]
6. Quantitative loss under restriction & Theorem~\ref{loss}\\[3pt]
7. Quantitative smooth restriction & Theorem~\ref{smooth}\\
}

Properties 4 and 5 concern the transfer operator of
Chapter~\ref{ch:pullback}, which is the transpose of the centered
pullback by a power. They are the only ones in which the critical
order appears, and we can state them only after we have that
operator. The other five do not involve it. The first three hold on
every domain and for measurable coefficients. The last two are
statements on the half-plane.

The properties do not determine the norm. For instance the equality
$M_\Omega((G')^2)=I_\Omega((G')^2)$ for a univalent $G$ of finite
image area does not follow from them, since twice the norm has the
same seven properties with other constants. From
Chapter~\ref{ch:seven} on, an argument which involves the norm uses
it only through these properties. So another norm with the same
properties could take its place, at the orders where it has them.

\leanstep{The structure \leanid{SolidNorm} gives the norm on
measurable coefficients. In \leanid{SevenProperties} we specify the
set of orders, the comparison constant, the function in property~5
and the three coefficients. Theorem~\ref{d:Mseven} supplies the
instance for $M$. Later arguments take only the properties they use.}

\begin{remark}[Ingredients of the verification]\label{formal}
In the order of the chapter, the statements rest on the following facts.
\begin{enumerate}[itemsep=1pt,topsep=2pt]
\item Sections~\ref{pullsec}--\ref{addsec} use change of variables
for a holomorphic injection and for a reflection, the Cauchy--Schwarz
inequality and Tonelli's theorem.
\item In Theorem~\ref{main} we use the Riemann mapping theorem
only to pass from $\DD$ to $\Omega$. A power series computation
gives the reproducing formula. The mean value inequality gives
completeness.
\item Sections~\ref{cutsec}--\ref{farsec} use monotone convergence
and continuity of dilations in $L^1$. Remark~\ref{used} explains
which properties of the cone have entered so far.
\item Use the chain rule in Lemma~\ref{strip} and Green's area
formula and Schwarz's lemma in Lemma~\ref{coef}. In
Proposition~\ref{slope} combine the chain rule with differentiation
under the integral. For a half-plane or a strip we have the explicit
conformal maps onto the disk from Lemma~\ref{strip}.
\item Lemma~\ref{relax} uses the Arzel\`a--Ascoli theorem, Fatou's
lemma and strict convexity of $x\mapsto1/x$. For
Proposition~\ref{EL} we need monotone convergence.
\item Lemma~\ref{minor} uses the inequality between the geometric
and arithmetic means, Montel's theorem and Hurwitz's theorem.
Lemma~\ref{directions} uses dominated convergence and polynomial
approximation.
\item The supporting functionals of Theorem~\ref{derivative} come
from the Hahn--Banach theorem.
\item Proposition~\ref{solid} and Theorem~\ref{three} repeat the
arguments of the first three items for measurable coefficients.
Scalar concavity needs only that an infimum of affine functions is
concave.
\item Theorem~\ref{loss} uses the optimal density, the optimality
inequality \eqref{ELeq} with one explicit generator and the
first-order bound on the half-plane.
\item Theorem~\ref{smooth} is the most demanding. It uses the
Hahn--Banach and Riesz representation theorems in
Lemma~\ref{sm:dual}, the growth and distortion theorems for univalent
functions, the $L^2$ isometry and the weak estimate for the Beurling
transform in Lemma~\ref{sm:bump}, explicit bounds for the kernel
$\coth$ on a strip and a contraction argument in
Lemma~\ref{sm:target}.
\end{enumerate}
\end{remark}


\chapter{Pullback of vector fields and the Thurston pushforward of the folding map}\label{ch:pullback}
\chaptermark{Pullback and pushforward}
\stab{
\isym{v}{v}\isym{ell}{\ell}\isym{P ell}{\Pc_\ell}\isym{Theta}{\Theta}\isym{q Theta}{q_\Theta}\isym{T ell}{\T_\ell}\isym{v Z}{[v]_Z}\isymdef{norm v}{\norm v^*}%
$v$ & A real function on the line, regarded as a vector field $v(x)\,\p_x$.\\
$\ell$ & A real number $\ell\ge2$, the order of the power map $x\mapsto|x|^\ell$.\\
$\Pc_\ell$ & The centered pullback of fields by the power map of order $\ell$.\\
$\Theta,\ q_\Theta$ & A test, that is, a finite combination of point evaluations which annihilates the affine functions, and its differential on the upper half-plane.\\
$\T_\ell$ & The transfer operator of order $\ell$. It is the action of $\Pc_\ell$ on tests, written on differentials in logarithmic coordinates.\\
$[v]_Z,\ \norm v^*$ & The Zygmund seminorm of $v$, and the size of $v$ dual to a norm $\norm{\cdot}$ on differentials.\\
}
\index[subject]{Thurston pushforward}\index[subject]{Zygmund class}\index[subject]{pullback!of a vector field}%
In this chapter we study the two operators attached to the folding
map. The centered pullback $\Pc_\ell$ acts on real functions on the
line. The transfer operator $\T_\ell$ acts on holomorphic quadratic
differentials. By construction
$\T_\ell$ is the transpose of $\Pc_\ell$. More precisely, we measure a
function by finite combinations of point evaluations, which we call
tests, each test is recorded by a rational quadratic differential on
the upper half-plane, and $\T_\ell$ describes what $\Pc_\ell$ does to
these differentials.

The chapter has three parts. In
Sections~\ref{p:fieldsec}--\ref{p:logsec} we define the objects and
compute the transfer operator. Everything there is an identity between
rational or elementary functions. We nevertheless give all the
computations, because the later chapters rest on these definitions.
In Proposition~\ref{p:period} we see that in logarithmic coordinates
the transfer operator takes a periodic function with simple poles on
the real line to the function with the same poles and the same
residues, and with a shorter period. The next chapter deduces from
this the Fourier formula for $\T_\ell$ on which the proof of the
contraction is based.

In Sections~\ref{p:backsec}--\ref{p:fullsec} we return to the fields.
A norm on differentials measures fields by duality, and a norm which
$\T_\ell$ does not increase gives a size of fields which $\Pc_\ell$
does not increase (Proposition~\ref{p:reduce}). We then determine
which norms give a size comparable with the Zygmund seminorm. We
prove that the Zygmund
seminorm is, up to explicit constants, the dual of the area
(Theorem~\ref{p:zygdual}). Hence every norm which is comparable with
the area and invariant under the affine pullbacks will do
(Corollary~\ref{p:comparable}). These sections do not use the norm of
Chapter~\ref{ch:conformal}.

In the last section, Section~\ref{p:normsec}, we bring in that norm.
On the half-plane it is invariant under the affine pullbacks and
comparable with the area. So its dual is comparable with the Zygmund
seminorm, and the affine pullbacks are isometries for it
(Theorem~\ref{p:boundary}). The chapter ends with a precise statement
of the remaining task. In Proposition~\ref{p:remains} we reduce it
to proving that the transfer operator does not increase the norm
of Chapter~\ref{ch:conformal}.

\section{Vector fields on the line and their pullbacks}\label{p:fieldsec}
\stab{
\isymdef{A a b}{A_{a,b}}\isymdef{Delta r 2v x}{\Delta_r^2v(x)}\isym{v Z}{[v]_Z}\isymdef{Z R}{Z(\R)}%
$A_{a,b}$ & The pullback of fields by the affine map $x\mapsto a+bx$, where $a$ and $b\ne0$ are real.\\
$\Delta_r^2v(x)$ & The second difference $v(x+r)-2v(x)+v(x-r)$ of $v$ at the point $x$ with step $r>0$.\\
$[v]_Z,\ Z(\R)$ & The Zygmund seminorm of $v$, and the class of continuous functions for which it is finite.\\
}
A real function $v$ on the line will be thought of as a vector field
$v(x)\,\p_x$. This decides how it changes under a change of variable.
If $g$ is a diffeomorphism between two intervals, the \dfn{pullback}
of $v$ by $g$ is the field whose image under the derivative of $g$ is
$v$. Its value at $x$ is therefore $v(g(x))/g'(x)$. For an affine map
this is the following operation.

\begin{definition}[Affine pullbacks]\label{p:affine}
For real numbers $a$ and $b\ne0$ and a function $v:\R\to\R$ we put\index[subject]{pullback!by an affine map|textbf}
\[
 (A_{a,b}v)(x)=\frac{v(a+bx)}{b}\qquad(x\in\R).
\]
\end{definition}

Now fix a real number $\ell\ge2$ and consider the power map
$x\mapsto|x|^\ell$. It is not a diffeomorphism. It folds the line at
its critical point $0$ onto the half-line $[0,\infty)$. Away from the
critical point its derivative is $\ell\,|x|^\ell/x$, so the pullback
of $v$ would be
\[
 \frac{x}{\ell}\,\frac{v(|x|^\ell)}{|x|^\ell}\qquad(x\ne0).
\]
This is unbounded near the critical point unless $v$ vanishes at the
critical value $0$. The remedy is to subtract from $v$ the constant
field $v(0)$ before we pull it back.

\begin{definition}[Centered pullback]\label{p:centered}
Let $\ell\ge2$ be a real number. For a function $v:\R\to\R$ the \dfn{centered pullback} of $v$ by the power map of order $\ell$ is
the function
\[
 (\Pc_\ell v)(x)=\frac{x}{\ell}\,\frac{v(|x|^\ell)-v(0)}{|x|^\ell}
 \quad(x\ne0),\qquad(\Pc_\ell v)(0)=0 .
\]
\end{definition}

Let us read the formula. The quotient
$(v(|x|^\ell)-v(0))/|x|^\ell$ is the slope of the chord of the graph
of $v$ between the points $0$ and $|x|^\ell$. So $\Pc_\ell v$ only
uses the values of $v$ on the half-line $[0,\infty)$, which is the
image of the power map, and it compares them with the value at the
critical value. The factor $x/\ell$ is odd, so $\Pc_\ell v$ is an odd
function. The next lemma collects these and a few other facts. All of
them are verified by substitution.

\begin{lemma}[Elementary properties]\label{p:basic}
\lean{mapping/Universality/CenteredPullback}
Let $\ell\ge2$, and let $v:\R\to\R$ be a function.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item The operators $A_{a,b}$ and $\Pc_\ell$ are linear. Moreover
$A_{a,b}A_{a',b'}=A_{a'+b'a,\,b'b}$, and $A_{a,b}$ is a bijection of
the space of real functions on $\R$, with inverse $A_{-a/b,\,1/b}$.
\item If $v(x)=\alpha+\beta x$ is affine, then
$(A_{a,b}v)(x)=(\alpha+\beta a)/b+\beta x$ and
$(\Pc_\ell v)(x)=\beta x/\ell$. So both operators map affine functions
to affine functions.
\item The function $\Pc_\ell v$ is odd, and it only depends on the
restriction of $v$ to $[0,\infty)$. If $v$ is continuous, then
$\Pc_\ell v$ is continuous on $\R\setminus\{0\}$.
\item For every $c>0$ we have
$\Pc_\ell A_{0,c^\ell}=A_{0,c}\,\Pc_\ell$.
\item For every real $c$ and every $x\ne0$,
\[
 (\Pc_\ell A_{c,1}v)(x)
 =\frac{x}{\ell}\,\frac{v(|x|^\ell+c)-v(c)}{|x|^\ell}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Linearity is clear. For the composition,
$(A_{a,b}A_{a',b'}v)(x)=(A_{a',b'}v)(a+bx)/b=v(a'+b'a+b'bx)/(b'b)$.
With $b'=1/b$ and $a'=-a/b$ this is $v(x)$, and the same computation
with the two operators exchanged gives the inverse on the other side.

(ii) and (iii) Substitute in the two definitions. For an affine $v$
the chord between $0$ and $|x|^\ell$ has slope $\beta$.

(iv) Since $(A_{0,c^\ell}v)(s)=v(c^\ell s)/c^\ell$ and
$c^\ell|x|^\ell=|cx|^\ell$, we get for $x\ne0$
\[
 (\Pc_\ell A_{0,c^\ell}v)(x)
 =\frac{x}{\ell}\,\frac{v(|cx|^\ell)-v(0)}{|cx|^\ell}
 =\frac1c\,(\Pc_\ell v)(cx)=(A_{0,c}\Pc_\ell v)(x),
\]
and both sides vanish at $x=0$.

(v) Since $(A_{c,1}v)(s)=v(c+s)$, this is
Definition~\ref{p:centered} for the function $s\mapsto v(c+s)$.
\end{proof}

Part (iv) says that the centered pullback turns a dilation by the
factor $c^\ell$ into a dilation by the factor $c$. This is the
multiplicative nature of the power map, and it will reappear in
Section~\ref{p:logsec}. Part (v) says that nothing is lost by placing
the critical value at the origin. For the map $x\mapsto|x|^\ell+c$,
whose critical value is $c$, the same construction, subtracting
$v(c)$ before pulling back, gives the operator $\Pc_\ell A_{c,1}$.

\subsection*{The Zygmund class}
We shall measure a field by its second differences.

\begin{definition}[Zygmund class]\label{p:zygmund}
For a function $v:\R\to\R$, a point $x\in\R$ and a step $r>0$ put\index[subject]{second difference|textbf}\index[subject]{Zygmund class|textbf}
$\Delta_r^2v(x)=v(x+r)-2v(x)+v(x-r)$. The \dfn{Zygmund seminorm} of $v$ is
\[
 [v]_Z=\sup_{x\in\R,\,r>0}\frac{|\Delta_r^2v(x)|}{r},
\]
and $Z(\R)$ is the set of continuous functions $v:\R\to\R$ with
$[v]_Z<\infty$.
\end{definition}

The second difference measures how far the value at $x$ is from the
mean of the values at the two points at distance $r$. It vanishes when
$v$ is affine. So $[v]_Z$ does not change when an affine function is
added to $v$, and it measures the field modulo affine functions. A
Lipschitz bound for the derivative would give
$|\Delta_r^2v(x)|\le Cr^2$. The Zygmund condition only asks for
$Cr$, and it allows fields which are not differentiable, as in
Remark~\ref{p:fixed} below.

\begin{bookfigure}
\begin{tikzpicture}
\draw[axisline,->] (0,0)--(12,0);
\foreach \x/\t in {1/{x-r},6/x,11/{x+r}}{
  \draw[axisline] (\x,.08)--(\x,-.08) node[below=2pt] {$\t$};
}
\draw[guide] (1,0)--(1,1.05) (6,0)--(6,3.08) (11,0)--(11,2.35);
\draw[primary] (1,1.05)..controls (2,2.9) and (4,3.65)..(6,3.08)
 ..controls (7,2.795) and (10,1.4)..(11,2.35);
\draw[ink,thin] (1,1.05)--(11,2.35);
\foreach \u/\v in {1/1.05,6/3.08,11/2.35}{\node[dot] at (\u,\v){};}
\node[hot] at (6,1.7){};
\draw[<->,copper,thick] (6.15,1.745)--(6.15,3.02) node[midway,right=3pt,fill=white] {$\tfrac12|\Delta_r^2v(x)|$};
\node[sea] at (2,2.95){$v$};
\end{tikzpicture}
\caption[Second differences measure the chord error]{At the midpoint
the vertical error is half a second difference. On each half of the
interval repeat the construction. The errors form a convergent geometric
sum, while the slopes of the successive chords can accumulate a logarithm.}
\label{fig:zygmund}
\end{bookfigure}

\begin{lemma}[Zygmund fields]\label{p:zyg}
\lean{mapping/Universality/ZygmundFields,mapping/Universality/CenteredContinuity}
Let $v\in Z(\R)$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item For all real $a$ and $b\ne0$ the function $A_{a,b}v$ belongs to
$Z(\R)$, and $[A_{a,b}v]_Z=[v]_Z$.
\item For every $s\ne0$,
\[
 \left|\frac{v(2s)-v(0)}{2s}-\frac{v(s)-v(0)}{s}\right|
 \le\frac{[v]_Z}{2}.
\]
\item For every $\ell\ge2$ the function $\Pc_\ell v$ is continuous on
$\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The points $a+b(x\pm r)$ are the two points at distance $|b|r$
from $a+bx$. Hence
$\Delta_r^2(A_{a,b}v)(x)=\Delta_{|b|r}^2v(a+bx)/b$, and
\[
 \frac{|\Delta_r^2(A_{a,b}v)(x)|}{r}
 =\frac{|\Delta_{|b|r}^2v(a+bx)|}{|b|r}.
\]
When $x$ runs over $\R$ and $r$ over $(0,\infty)$, so do $a+bx$ and
$|b|r$. So the two suprema agree. The function $A_{a,b}v$ is
continuous because $v$ is.

(ii) The second difference of $v$ at the point $s$ with step $|s|$ is
$v(2s)-2v(s)+v(0)$. This number is $2s$ times the difference of the
two slopes in the statement, and its modulus is at most $[v]_Z\,|s|$.

(iii) By Lemma~\ref{p:basic}\,(iii) we only have to prove continuity
at $0$. Let $c$ be the maximum of $|v(s)-v(0)|/|s|$ over
$\tfrac12\le|s|\le1$, which is finite because $v$ is continuous. For
$0<|s|\le1$ let $n\ge0$ be the integer with
$\tfrac12<2^n|s|\le1$, so that $n\le\log_2(1/|s|)$. Applying (ii) to
$s,2s,\dots,2^{n-1}s$ we get
\[
 \frac{|v(s)-v(0)|}{|s|}\le c+\frac{[v]_Z}{2}\,\log_2\frac1{|s|}
 \qquad(0<|s|\le1).
\]
With $s=|x|^\ell$ this gives, for $0<|x|\le1$,
\[
 |(\Pc_\ell v)(x)|\le\frac{|x|}{\ell}
 \left(c+\frac{\ell\,[v]_Z}{2}\,\log_2\frac1{|x|}\right),
\]
which tends to zero with $x$.
\end{proof}

\begin{remark}[A fixed field]\label{p:fixed}
Let $v(x)=x\log|x|$ for $x\ne0$ and $v(0)=0$. Then
$v(|x|^\ell)=\ell\,|x|^\ell\log|x|$, and therefore
\[
 \Pc_\ell v=v\qquad\text{for every }\ell\ge2 .
\]
This field belongs to $Z(\R)$, and it is not affine. Indeed, $v$ is
continuous, and it is differentiable away from $0$, with the locally
integrable derivative $\log|x|+1$. So $v$ is the integral of its
derivative, and
\[
 \frac{\Delta_r^2v(x)}{r}
 =\frac1r\int_0^r\log\left|\frac{x+s}{x-s}\right|\dd s
 =\int_0^1\log\left|\frac{x/r+s}{x/r-s}\right|\dd s .
\]
If $|x/r|\ge2$, the quotient inside the logarithm lies between $1/3$
and $3$, and the integral is at most $\log3$ in modulus. If
$|x/r|\le2$, the integral is at most
$2\int_{-3}^3\big|\log|s|\big|\,\dd s=4\,(3\log3-1)$ in modulus. Hence
$[v]_Z<10$. On the other hand $\Delta_1^2v(1)=2\log2$, so $v$ is not
affine.

The example has a consequence which we should keep in mind. No
seminorm on fields which is finite and positive at this $v$ can be
decreased by a fixed factor smaller than one under $\Pc_\ell$. The
best we can hope for is that $\Pc_\ell$ does not increase it.
\end{remark}

\subsection*{The problem}
Take a field $v_0\in Z(\R)$ and apply to it, one after the other and
in any order, affine pullbacks and centered pullbacks. This produces
fields $v_1,v_2,\dots,v_n$. \emph{Is the Zygmund seminorm of $v_n$
bounded by a constant times that of $v_0$, with a constant which does
not depend on the number of steps?} The affine steps cause no trouble,
by Lemma~\ref{p:zyg}\,(i). A bound $[\Pc_\ell v]_Z\le C\,[v]_Z$ with
$C>1$ for a single centered pullback, on the other hand, is of no use
for a long composition. What we want is a norm on fields modulo affine
functions with three properties. It is comparable with the Zygmund
seminorm. The affine pullbacks are isometries for it. And $\Pc_\ell$
does not increase it. By Remark~\ref{p:fixed} we cannot ask for more
than the last property.

We will use a single norm for every real order $\ell\ge4$. It is the norm $M^*$ dual to the norm $M$ of
Chapter~\ref{ch:conformal}. This chapter explains why the problem
becomes a problem about holomorphic quadratic differentials, and it
proves the first two properties. The third one is proved in the next
chapter, and the final statement is the theorem of the chapter which
follows it.

\section{Tests: finite functionals on Zygmund vector fields}\label{p:testsec}
\stab{
\isymdef{delta x}{\delta_x}\isym{Theta}{\Theta}\isymdef{beta j}{\beta_j}\isymdef{x j}{x_j}\isymdef{Theta circ L}{\Theta\circ L}\isymdef{Theta 0}{\Theta_0}%
$\delta_x$ & The functional $v\mapsto v(x)$ of evaluation at the real point $x$.\\
$\Theta,\ \beta_j,\ x_j$ & A test $\sum_j\beta_j\delta_{x_j}$, its real weights and its points.\\
$\Theta\circ L$ & The functional $v\mapsto\Theta(Lv)$, for an operator $L$ on functions.\\
$\Theta_0$ & The test $\delta_{-1}-2\delta_0+\delta_1$ of the second difference.\\
}
How does one measure a field modulo affine functions? We test it
against functionals which do not see affine functions. The simplest
ones are finite combinations of point evaluations.

\begin{definition}[Tests]\label{p:test}
A \dfn{test} is a functional\index[subject]{test!cancellation on affine fields}
\[
 \Theta=\sum_j\beta_j\,\delta_{x_j},\qquad
 \Theta(v)=\sum_j\beta_j\,v(x_j),
\]
on real functions $v$ on the line, where the sum is finite, the points
$x_j$ are real and distinct, the weights $\beta_j$ are real, and
\begin{equation}\label{p:moments}
 \sum_j\beta_j=0,\qquad\sum_j\beta_jx_j=0 .
\end{equation}
\end{definition}

The two conditions \eqref{p:moments} say that $\Theta$ vanishes on the
functions $1$ and $x$, that is, on all affine functions. The tests
form a real vector space. A test is the zero functional only if all
its weights vanish, because for each of its points there is a
continuous function which is one at this point and zero at the others.
So a test determines its points of nonzero weight and its weights. The
basic example is the test of the second difference,
\[
 \Theta_0=\delta_{-1}-2\,\delta_0+\delta_1 .
\]

The operators of Section~\ref{p:fieldsec} act on tests from the right.
For a linear operator $L$ on functions we write $\Theta\circ L$ for
the functional $v\mapsto\Theta(Lv)$.

\begin{lemma}[Transport of tests]\label{p:transport}
\lean{mapping/Universality/FiniteTests,mapping/Universality/TestTransport}
Let $\Theta=\sum_j\beta_j\delta_{x_j}$ be a test, let $a$ and $b\ne0$
be real, and let $\ell\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item $\displaystyle\Theta\circ A_{a,b}
=\sum_j\frac{\beta_j}{b}\,\delta_{a+bx_j}$, and this is a test.
\item $\displaystyle\Theta\circ\Pc_\ell
=\sum_{j:\,x_j\ne0}\frac{\beta_jx_j}{\ell\,|x_j|^\ell}\,
\big(\delta_{|x_j|^\ell}-\delta_0\big)$, and this is a test.
\item For every function $v$, every $x\in\R$ and every $r>0$,
\[
 \frac{\Delta_r^2v(x)}{r}=(\Theta_0\circ A_{x,r})(v).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
The two formulas are Definitions~\ref{p:affine}
and~\ref{p:centered}, applied at the points $x_j$. A point $x_j=0$
does not contribute to (ii), since $(\Pc_\ell v)(0)=0$. Both
functionals vanish on affine functions, because $A_{a,b}$ and
$\Pc_\ell$ map affine functions to affine functions, by
Lemma~\ref{p:basic}\,(ii). So they are tests, once we collect the
terms at coinciding points. In (i) the points $a+bx_j$ are distinct.
In (ii) two opposite points $x_j$ and $-x_j$ are sent to the same
point $|x_j|^\ell$, and all terms contribute at $0$. Part (iii) is (i)
for the test $\Theta_0$, whose points are sent to $x-r$, $x$ and
$x+r$ with the weights $1/r$, $-2/r$ and $1/r$.
\end{proof}

Part (iii) is the reason for looking at tests. Suppose $L$ is a
composition of affine and centered pullbacks. Then
\begin{equation}\label{p:ident}
 [Lv]_Z=\sup_{x\in\R,\,r>0}\big|(\Theta_0\circ A_{x,r}\circ L)(v)\big| .
\end{equation}
To estimate the left side we may keep the field $v$ fixed and
transport the test instead, first by $A_{x,r}$ and then by the factors
of $L$ from left to right. We can now restate the question of
Section~\ref{p:fieldsec}. \emph{How can we measure the size
of a test so that transporting it by an affine pullback or a
centered pullback never increases its size?}

\section{The rational quadratic differential of a test}\label{p:diffsec}
\stab{
\isym{H}{\HH}\isymdef{z}{z}\isymdef{w}{w}\isym{q Theta}{q_\Theta}\isymdef{A 1 H}{A^1(\HH)}\isymdef{I H q}{I_\HH(q)}\isymdef{Q H}{\Qc(\HH)}%
$\HH,\ z,\ w$ & The upper half-plane and two names for its complex coordinate.\\
$q_\Theta$ & The Cauchy transform $\sum_j\beta_j/(z-x_j)$ of the test $\Theta$.\\
$A^1(\HH),\ I_\HH(q)$ & The holomorphic functions $q$ on $\HH$ with finite area $I_\HH(q)=\int_\HH|q|\dA$.\\
$\Qc(\HH)$ & The set of all $q_\Theta$, a real vector subspace of $A^1(\HH)$.\\
}
To measure a test we first encode it by a holomorphic function on the
upper half-plane $\HH=\{z\in\C:\ \Im z>0\}$.

\begin{definition}[The differential of a test]\label{p:cauchy}
For a test $\Theta=\sum_j\beta_j\delta_{x_j}$ we put\index[subject]{quadratic differential!of a test}
\[
 q_\Theta(z)=\sum_j\frac{\beta_j}{z-x_j}\qquad(z\in\HH).
\]
We write $\Qc(\HH)$ for the set of all functions $q_\Theta$.
\end{definition}

The function $q_\Theta$ is rational, with simple poles at the points
of the test, and the weights are the residues. Equivalently,
$q_\Theta(w)=\Theta(v_w)$ for the function $v_w(x)=1/(w-x)$ of the
real variable $x$. We call $q_\Theta$ a \dfn[differential of a test]{differential} because
of the way it transforms, which is part (iii) of the next lemma. As in
Chapter~\ref{ch:conformal}, $A^1(\HH)$ denotes the space of
holomorphic functions $q$ on $\HH$ whose area
$I_\HH(q)=\int_\HH|q|\dA$ is finite, where $\dd A$ is the Euclidean
area.

\begin{lemma}[Test differentials]\label{p:qtest}
\lean{mapping/Universality/TestDifferentials,mapping/Universality/TestResidues,mapping/Universality/TestDecay,mapping/Universality/TestArea}
Let $\Theta=\sum_j\beta_j\delta_{x_j}$ be a test.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item The map $\Theta\mapsto q_\Theta$ is linear and injective.
\item For $|z|\ge2\max_j|x_j|$ we have
$|q_\Theta(z)|\le2\sum_j|\beta_j|\,x_j^2\,|z|^{-3}$, and
$q_\Theta\in A^1(\HH)$.
\item For real $a$ and $b\ne0$, as rational functions of $w$,
\[
 q_{\Theta\circ A_{a,b}}(w)=\frac1{b^2}\,
 q_\Theta\Big(\frac{w-a}{b}\Big).
\]
\item For $\ell\ge2$,
\begin{equation}\label{p:qpull}
 q_{\Theta\circ\Pc_\ell}(w)
 =\frac1\ell\sum_j\frac{\beta_jx_j}{w\,(w-|x_j|^\ell)} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Linearity is clear. If $q_\Theta=0$ on $\HH$, then
$\beta_j=\lim(z-x_j)\,q_\Theta(z)=0$ for each $j$, where $z$ tends to
$x_j$ in $\HH$.

(ii) For $z\ne0$ and $z\ne x$ we have the identity
\[
 \frac1{z-x}=\frac1z+\frac{x}{z^2}+\frac{x^2}{z^2\,(z-x)} .
\]
Multiply by $\beta_j$, put $x=x_j$ and add. By \eqref{p:moments} the
first two terms disappear, and
$q_\Theta(z)=\sum_j\beta_jx_j^2/(z^2(z-x_j))$. If
$|z|\ge2|x_j|$ then $|z-x_j|\ge|z|/2$, which gives the bound. Now let
$R_0=2\max_j|x_j|+1$. Outside the disc of radius $R_0$ about the
origin the bound gives an integrable function, since
$\int_{|z|>R_0}|z|^{-3}\dA=2\pi/R_0$. Inside this disc
$|q_\Theta(z)|\le\sum_j|\beta_j|/|z-x_j|$, and
$\int_{|z|<R_0}|z-x_j|^{-1}\dA
\le\int_{|z-x_j|<2R_0}|z-x_j|^{-1}\dA=4\pi R_0$. Finally $q_\Theta$
is holomorphic on $\HH$, because its poles are real.

(iii) By Lemma~\ref{p:transport}\,(i),
\[
 q_{\Theta\circ A_{a,b}}(w)
 =\sum_j\frac{\beta_j/b}{w-a-bx_j}
 =\frac1{b^2}\sum_j\frac{\beta_j}{(w-a)/b-x_j}.
\]

(iv) By Lemma~\ref{p:transport}\,(ii),
\[
 q_{\Theta\circ\Pc_\ell}(w)
 =\sum_{j:\,x_j\ne0}\frac{\beta_jx_j}{\ell\,|x_j|^\ell}
 \left(\frac1{w-|x_j|^\ell}-\frac1w\right)
 =\sum_{j:\,x_j\ne0}\frac{\beta_jx_j}{\ell\,|x_j|^\ell}\cdot
 \frac{|x_j|^\ell}{w\,(w-|x_j|^\ell)} .
\]
The term with $x_j=0$ in \eqref{p:qpull} vanishes, so we may sum over
all $j$.
\end{proof}

Formula (iii) deserves a comment. For $b>0$ the map $w\mapsto(w-a)/b$
is a conformal bijection of $\HH$, and (iii) is exactly the rule by
which the coefficient of a quadratic differential $q(z)\,\dd z^2$
changes under the change of coordinate $z=(w-a)/b$, namely
$q(z)\,\dd z^2=q((w-a)/b)\,b^{-2}\,\dd w^2$. So if we regard
$q_\Theta$ as the coefficient of the quadratic differential
$q_\Theta(z)\,\dd z^2$ on $\HH$, then transporting a test by an affine
pullback is a change of coordinates. For $b<0$ the change of
coordinates is composed with the reflection $z\mapsto-\bar z$ of $\HH$
in the imaginary axis, and the coefficient is conjugated, because
$q_\Theta(\bar z)=\overline{q_\Theta(z)}$. This is not an accident.
Lemma~\ref{p:stokes} shows that, up to the factor $-\pi/2$, the number
$\Theta(v)$ is the real part of the integral over $\HH$ of $q_\Theta$
against the antiholomorphic derivative of an extension of $v$ to the
half-plane. Such an integral is the natural pairing between a
quadratic differential and a vector field, and it does not depend on
the coordinate.

The consequence for our problem is this. \emph{A norm on $A^1(\HH)$
which is invariant under conformal changes of coordinates and under
reflection gives a size for tests which the affine pullbacks
preserve.} The area $I_\HH$ is such a norm, and the norm $M_\HH$ of
Chapter~\ref{ch:conformal} is another one, by Theorem~\ref{main}. What
remains is the
centered pullback, that is, the operation
$q_\Theta\mapsto q_{\Theta\circ\Pc_\ell}$ of \eqref{p:qpull}.

\begin{remark}[Order two]\label{p:two}
For $\ell=2$ formula \eqref{p:qpull} has a geometric meaning. Let
$w\in\HH$ and let $z$ be its square root in the first quadrant. Then
\[
 \frac{q_\Theta(z)+q_\Theta(-z)}{4z^2}
 =\frac1{4w}\sum_j\beta_j\left(\frac1{z-x_j}-\frac1{z+x_j}\right)
 =\frac12\sum_j\frac{\beta_jx_j}{w\,(w-x_j^2)}
 =q_{\Theta\circ\Pc_2}(w).
\]
Since $\dd z/\dd w=1/(2z)$, the term $q_\Theta(z)/(4z^2)$ is the
coefficient at $w$ of the image of $q_\Theta(z)\,\dd z^2$ under the
squaring map, which takes the first quadrant onto $\HH$. The second
term is the same for the mirror image of $q_\Theta$ in the imaginary
axis, because $q_\Theta(-z)=\overline{q_\Theta(-\bar z)}$. So for
$\ell=2$ the differential is pushed forward by the power map, after
the half-plane has been folded along the imaginary axis. For a
general real order the picture in the half-plane is less simple. The
description which works for all orders uses the logarithm.
\end{remark}

\section{The transfer operator: the Thurston pushforward in logarithmic coordinates}\label{p:logsec}\index[subject]{logarithmic coordinates}\index[subject]{Thurston pushforward}
\stab{
\isym{S H}{S_H}\isymdef{zeta}{\zeta}\isymdef{exp H}{\exp_H}\isymdef{exp H q}{\exp_H^*q}\isymdef{Q S H}{\Qc(S_H)}\isymdef{R H}{\Rf_H}\isym{T ell}{\T_\ell}\isymdef{t j}{t_j}\isymdef{Phi H}{\Phi_H}%
$S_H,\ \zeta$ & The strip $\{\zeta\in\C:\ 0<\Im\zeta<H\}$ of height $H>0$ and its complex coordinate.\\
$\exp_H$ & The chart $\zeta\mapsto e^{\pi\zeta/H}$, a conformal bijection from $S_H$ onto $\HH$.\\
$\exp_H^*q$ & The function $(q\circ\exp_H)\,(\exp_H')^2$ on $S_H$ representing the differential $q$ of $\HH$ in the coordinate $\zeta$.\\
$\Qc(S_H)$ & The test differentials $\exp_H^*q_\Theta$ on the strip.\\
$\Rf_H$ & The reflection of $S_H$ in its middle line, acting on functions.\\
$\T_\ell$ & The transfer operator, from $\Qc(S_\ell)$ to $\Qc(S_1)$.\\
$t_j,\ \Phi_H$ & The logarithmic positions $(\ell/\pi)\log|x_j|$ of the points of a test, and the periodic function \eqref{p:Phi}.\\
}
The power map is multiplicative. In the coordinate $\log x$ it is the
multiplication by $\ell$, and if we choose the scale of the logarithm
differently at the source and at the target, it becomes the identity.
This is what the following charts do.

For $H>0$ let $S_H=\{\zeta\in\C:\ 0<\Im\zeta<H\}$, and let
\[
 \exp_H:S_H\to\HH,\qquad\exp_H(\zeta)=e^{\pi\zeta/H}.
\]
For $\zeta=t+\ii y$ the modulus of $\exp_H(\zeta)$ is $e^{\pi t/H}$,
which runs over $(0,\infty)$, and its argument is $\pi y/H$, which runs
over $(0,\pi)$. So $\exp_H$ is a holomorphic bijection from $S_H$ onto
$\HH$. The lower edge of the strip corresponds to the positive
half-axis and the upper edge to the negative half-axis. A horizontal
translation of the strip corresponds to a dilation of the half-plane.
The middle line $\Im\zeta=H/2$ corresponds to the imaginary half-axis,
and the reflection $\zeta\mapsto\bar\zeta+\ii H$ of the strip in its
middle line corresponds to the reflection $z\mapsto-\bar z$ of the
half-plane, because
\begin{equation}\label{p:refl}
 \exp_H(\bar\zeta+\ii H)=-\overline{\exp_H(\zeta)} .
\end{equation}

Now let $\ell\ge2$ and take a point $\zeta$ of the strip $S_1$. It is
also a point of the taller strip $S_\ell$, and
\begin{equation}\label{p:power}
 \exp_\ell(\zeta)^\ell=\exp_1(\zeta)\qquad(\zeta\in S_1),
\end{equation}
where the power is the one which is positive on the positive
half-axis. So if we use the chart $\exp_\ell$ at the source and the
chart $\exp_1$ at the target, the power map $z\mapsto z^\ell$ of the
sector $0<\arg z<\pi/\ell$ onto $\HH$ becomes the inclusion of $S_1$
in $S_\ell$.

A quadratic differential $q(z)\,\dd z^2$ on $\HH$ is written in the
coordinate $\zeta$ of $S_H$ by substituting $z=\exp_H(\zeta)$ and
$\dd z=\exp_H'(\zeta)\,\dd\zeta$. Its coefficient becomes
\begin{equation}\label{p:chart}
 (\exp_H^*q)(\zeta)=q\big(\exp_H(\zeta)\big)\,\exp_H'(\zeta)^2
 =\Big(\frac\pi H\Big)^2e^{2\pi\zeta/H}\,q\big(e^{\pi\zeta/H}\big).
\end{equation}
This is the pullback of Definition~\ref{pull} for the map $\exp_H$.
The Jacobian of $\exp_H$ is $|\exp_H'|^2$, so the change of variables
gives $\int_{S_H}|\exp_H^*q|\dA=\int_\HH|q|\dA$. Thus $\exp_H^*$ is a
linear bijection from $A^1(\HH)$ onto the space $A^1(S_H)$ of
holomorphic functions on $S_H$ with finite area, and it preserves the
area. We put
\[
 \Qc(S_H)=\{\exp_H^*q_\Theta:\ \Theta\text{ a test}\}\subset A^1(S_H).
\]
By Lemma~\ref{p:qtest}\,(i) the map $\Theta\mapsto\exp_H^*q_\Theta$ is
a linear bijection from the space of tests onto $\Qc(S_H)$.

\begin{bookfigure}
\begin{tikzpicture}
\begin{scope}
 \fill[haze] (0,0) rectangle (5,3.8);
 \foreach \k in {0,...,4}{\draw[sea] (0.2+\k*1.15,0)--++(0,3.8);}
 \foreach \y in {.76,1.52,2.28,3.04}{\draw[copper] (0,\y)--++(5,0);}
 \draw[axisline] (0,0)--++(5,0) (0,3.8)--++(5,0);
 \node[left] at (0,0){$0$};\node[left] at (0,3.8){$H$};
 \node[txt] at (2.5,-.44){Equal spacings in $t$};
\end{scope}
\draw[orbit,thick] (5.36,1.8)--(7.56,1.8) node[midway,above=4pt]{$e^{\pi z/H}$};
\begin{scope}[shift={(10.75,.54)}]
 \fill[haze] (2.7,0) arc(0:180:2.7)--cycle;
 \foreach \k in {0,...,4}{
 \pgfmathsetmacro{\r}{2.7*exp((\k-4)*.58)}
 \draw[sea] (\r,0) arc(0:180:\r);}
 \foreach \a in {36,72,108,144}{\draw[copper] (0,0)--(\a:2.7);}
 \draw[axisline,->] (-2.88,0)--(2.9,0);
 \node[below] at (0,0){$0$};
 \node[txt] at (0,-.98){Geometric spacings in radius};
\end{scope}
\end{tikzpicture}
\caption[From a strip to the half-plane]{The map sends vertical lines
to semicircles and horizontal lines to rays. The drawing uses a finite
selection of grid lines. Reflection across the middle line becomes
reflection across the imaginary axis.}
\label{fig:exponential}
\end{bookfigure}

\begin{definition}[Transfer operator]\label{p:transfer}
Let $\ell\ge2$ be a real number. The \dfn{transfer operator} of order $\ell$ is the real linear map
$\T_\ell:\Qc(S_\ell)\to\Qc(S_1)$ given by
\begin{equation}\label{p:intertwine}
 \boxed{\quad\T_\ell\big(\exp_\ell^*q_\Theta\big)
 =\exp_1^*q_{\Theta\circ\Pc_\ell}
 \qquad\text{for every test }\Theta .\quad}
\end{equation}
\end{definition}

Formula \eqref{p:intertwine} is the relation between the two
operators of this chapter. Let us say it in words. An element $\stripQ $ of
$\Qc(S_\ell)$ is a test $\Theta$, written as a differential in the
logarithmic coordinate of height $\ell$. Its image $\T_\ell \stripQ $ is the
test $\Theta\circ\Pc_\ell$, written in the logarithmic coordinate of
height one. So the centered pullback acts on fields, the transfer
operator acts on the differentials which test the fields, and
\[
 \big(\text{the test of }\T_\ell \stripQ \big)(v)
 =\big(\text{the test of }\stripQ \big)(\Pc_\ell v)
 \qquad\text{for every function }v .
\]
In this sense $\T_\ell$ is the transpose of $\Pc_\ell$. The two
different heights are those of \eqref{p:power}. With them the
operator takes a very simple form, which we now compute.

The centered pullback produces odd functions. So a test only matters,
for $\Pc_\ell$, through its values on odd functions, and the transfer
operator only sees part of a differential. To say which part, let
\begin{equation}\label{p:Rf}
 (\Rf_H\stripQ )(\zeta)=\overline{\stripQ (\bar\zeta+\ii H)}
 \qquad(\zeta\in S_H)
\end{equation}
for a function $\stripQ $ on $S_H$. The conjugation makes $\Rf_H\stripQ $
holomorphic when $\stripQ $ is.

\begin{lemma}[The mirror image of a test]\label{p:mirror}
\lean{mapping/Universality/TestMirror}
Let $\Theta$ be a test and $H>0$. Then
$\Theta\circ A_{0,-1}=-\sum_j\beta_j\delta_{-x_j}$,
\[
 \exp_H^*q_{\Theta\circ A_{0,-1}}=\Rf_H\big(\exp_H^*q_\Theta\big),
 \qquad\text{and}\qquad
 \Theta\circ A_{0,-1}\circ\Pc_\ell=\Theta\circ\Pc_\ell
 \quad(\ell\ge2).
\]
Consequently $\Rf_H$ maps $\Qc(S_H)$ to itself, and
$\T_\ell\Rf_\ell \stripQ =\T_\ell \stripQ $ for every $\stripQ \in\Qc(S_\ell)$.
\end{lemma}

\begin{proof}
The first formula is Lemma~\ref{p:transport}\,(i). By
Lemma~\ref{p:qtest}\,(iii), and since the weights and the points are
real,
$q_{\Theta\circ A_{0,-1}}(z)=q_\Theta(-z)=\overline{q_\Theta(-\bar z)}$.
Put $z=\exp_H(\zeta)$. By \eqref{p:refl}, $-\bar z=\exp_H(\bar\zeta+\ii
H)$, and $\exp_H'=(\pi/H)\exp_H$ gives
$\overline{\exp_H'(\bar\zeta+\ii H)^2}=(\pi/H)^2z^2=\exp_H'(\zeta)^2$.
Hence, by \eqref{p:chart},
\[
 \Rf_H\big(\exp_H^*q_\Theta\big)(\zeta)
 =\overline{q_\Theta(-\bar z)}\;\exp_H'(\zeta)^2
 =\big(\exp_H^*q_{\Theta\circ A_{0,-1}}\big)(\zeta).
\]
Finally $(A_{0,-1}u)(x)=-u(-x)$, which is $u(x)$ when $u$ is odd, and
$\Pc_\ell v$ is odd. So $A_{0,-1}\Pc_\ell=\Pc_\ell$. The last
assertion follows from \eqref{p:intertwine}.
\end{proof}

We can now describe the transfer operator. Fix a test
$\Theta=\sum_j\beta_j\delta_{x_j}$ and an order $\ell\ge2$. For each
$j$ with $x_j\ne0$ let
\[
 t_j=\frac\ell\pi\,\log|x_j|,\qquad\text{so that}\qquad
 |x_j|=e^{\pi t_j/\ell}\quad\text{and}\quad|x_j|^\ell=e^{\pi t_j}.
\]
The real number $t_j$ is the position of the point $|x_j|$ in the
coordinate of the strip $S_\ell$, and by \eqref{p:power} it is also
the position of $|x_j|^\ell$ in the coordinate of $S_1$. For every
$H>0$ we define a meromorphic function on the whole plane by
\begin{equation}\label{p:Phi}
 \Phi_H(\zeta)=\frac{\pi^2}{\ell H}\sum_{j:\,x_j\ne0}\beta_jx_j\,
 \coth\Big(\frac\pi H\,(\zeta-t_j)\Big).
\end{equation}
It depends on the test and on the order. The height $H$ only enters
through the period, as the next proposition shows.

\begin{proposition}[The transfer operator changes the period]\label{p:period}
\lean{mapping/Universality/PeriodProfile,mapping/Universality/ProfilePoles,mapping/Universality/ProfileDecay,mapping/Universality/TransferPeriod}
Let $\Theta=\sum_j\beta_j\delta_{x_j}$ be a test, let $\ell\ge2$, let\index[subject]{transfer operator!change of period}
$\stripQ =\exp_\ell^*q_\Theta$, and let $\Phi_H$ be the functions
\eqref{p:Phi}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item For every $H>0$ the function $\Phi_H$ has the period $\ii H$,
and $\overline{\Phi_H(\bar\zeta)}=\Phi_H(\zeta)$. Its poles are
simple. They lie at the points $t_j+\ii kH$ with $k$ an integer, and
the residue of $\Phi_H$ at such a point $\tau+\ii kH$, with $\tau$
real, is
\[
 \operatorname{Res}(\Phi_H,\tau+\ii kH)
 =\frac\pi\ell\sum_{j:\,t_j=\tau}\beta_jx_j ,
\]
which does not depend on $H$ nor on $k$. Moreover there are constants
$C$ and $T_0$, depending on the test, on $\ell$ and on $H$, such that
\begin{equation}\label{p:Phidecay}
 |\Phi_H(\zeta)|\le C\,e^{-2\pi|\Re\zeta|/H}
 \qquad\text{whenever }|\Re\zeta|\ge T_0 .
\end{equation}
\item $\stripQ +\Rf_\ell \stripQ =\Phi_\ell$ on $S_\ell$.
\item $\T_\ell \stripQ =\Phi_2$ on $S_1$.
\end{enumerate}
\end{proposition}

Thus $\stripQ $ enters only through $\stripQ +\Rf_\ell \stripQ $, the sum
of $\stripQ $ and of its mirror image in the middle line of the strip. This
sum is the restriction to $S_\ell$ of a function of period $\ii\ell$
which is a combination of hyperbolic cotangents with simple poles on
the real line. The output is the restriction to $S_1$ of the
combination with the same poles on the real line and the same residues
there, and with period $2\ii$. In particular, for $\ell=2$ the two
periods agree and
\[
 \T_2\stripQ =(\stripQ +\Rf_2\stripQ )\big|_{S_1}\qquad(\stripQ \in\Qc(S_2)),
\]
which is the folding of Remark~\ref{p:two}, seen in the strip.

\begin{proof}
We use the identity
\begin{equation}\label{p:coth}
 \frac1{1-e^{-2u}}=\frac{e^u}{e^u-e^{-u}}
 =\frac12\,\big(1+\coth u\big),
\end{equation}
valid for every complex $u$ which is not an integer multiple of
$\pi\ii$, and the equality
\begin{equation}\label{p:zero}
 \sum_{j:\,x_j\ne0}\beta_jx_j=0,
\end{equation}
which is the second condition in \eqref{p:moments}.

(i) The function $\coth$ has the period $\pi\ii$, it is real on the
real axis, its poles are the integer multiples of $\pi\ii$, and they
are simple with residue one. So $\coth(\pi(\zeta-t_j)/H)$ has the
period $\ii H$ and simple poles at $t_j+\ii kH$ with residue $H/\pi$.
Multiplying by $\pi^2\beta_jx_j/(\ell H)$ and adding the terms with
the same $t_j$ gives the residues. A residue may vanish, and then
there is no pole at that point. The weights and the $t_j$ are real,
which gives $\overline{\Phi_H(\bar\zeta)}=\Phi_H(\zeta)$. For the
decay, \eqref{p:coth} gives
$\coth u-1=2e^{-2u}/(1-e^{-2u})$, hence
$|\coth u-1|\le3\,e^{-2\Re u}$ when $\Re u\ge1$. By \eqref{p:zero} we
may subtract one from each hyperbolic cotangent in \eqref{p:Phi}. If
$\Re\zeta\ge\max_jt_j+H/\pi$, every term then satisfies this
bound with $u=\pi(\zeta-t_j)/H$, and
\[
 |\Phi_H(\zeta)|\le\frac{3\pi^2}{\ell H}
 \sum_j|\beta_jx_j|\,e^{2\pi t_j/H}\cdot e^{-2\pi\Re\zeta/H}.
\]
For $\Re\zeta\le\min_jt_j-H/\pi$ we use $\coth(-u)=-\coth u$ and add
one instead.

(ii) Let $\zeta\in S_\ell$ and $z=\exp_\ell(\zeta)=e^{\pi\zeta/\ell}$.
By Lemma~\ref{p:mirror}, by \eqref{p:chart} and by
Lemma~\ref{p:qtest}\,(iii) with $a=0$ and $b=-1$,
\[
\begin{aligned}
 (\stripQ +\Rf_\ell \stripQ )(\zeta)
 &=\frac{\pi^2}{\ell^2}\,z^2\,\big(q_\Theta(z)+q_\Theta(-z)\big)\\
 &=\frac{\pi^2}{\ell^2}\,z^2\sum_j\beta_j
 \left(\frac1{z-x_j}-\frac1{z+x_j}\right)
 &=\frac{2\pi^2}{\ell^2}\sum_{j:\,x_j\ne0}
 \frac{\beta_jx_j\,z^2}{z^2-x_j^2}.
\end{aligned}
\]
Since $x_j^2=e^{2\pi t_j/\ell}$, identity \eqref{p:coth} with
$u=\pi(\zeta-t_j)/\ell$ gives
\[
 \frac{z^2}{z^2-x_j^2}=\frac1{1-e^{-2\pi(\zeta-t_j)/\ell}}
 =\frac12\Big(1+\coth\Big(\frac\pi\ell\,(\zeta-t_j)\Big)\Big).
\]
The constants add up to zero by \eqref{p:zero}, and what is left is
$\Phi_\ell(\zeta)$.

(iii) Let $\zeta\in S_1$ and $w=\exp_1(\zeta)=e^{\pi\zeta}$. By
\eqref{p:intertwine}, \eqref{p:chart} and \eqref{p:qpull},
\[
 (\T_\ell \stripQ )(\zeta)=\pi^2w^2\,q_{\Theta\circ\Pc_\ell}(w)
 =\frac{\pi^2}{\ell}\sum_{j:\,x_j\ne0}
 \frac{\beta_jx_j\,w}{w-|x_j|^\ell}.
\]
Since $|x_j|^\ell=e^{\pi t_j}$, identity \eqref{p:coth} with
$u=\pi(\zeta-t_j)/2$ gives
\[
 \frac{w}{w-|x_j|^\ell}=\frac1{1-e^{-\pi(\zeta-t_j)}}
 =\frac12\Big(1+\coth\Big(\frac\pi2\,(\zeta-t_j)\Big)\Big).
\]
Again the constants add up to zero, and what is left is
$\Phi_2(\zeta)$.
\end{proof}

Proposition~\ref{p:period} is all that the later chapters use from
this section. It also tells us what to expect. When all the points of
a test are multiplied by a positive number $c$, the $t_j$ are
translated by the common real number $(\ell/\pi)\log c$, and the
functions $\Phi_\ell$ and $\Phi_2$ are both translated by it and
multiplied by $c$. So the transfer operator commutes with the
horizontal translations of the strips, which is
Lemma~\ref{p:basic}\,(iv) in logarithmic coordinates. An operator
which commutes with translations should be a multiplication on the
Fourier side. We compute it in the next chapter. The
Fourier transform of the restriction of $\Phi_H$ to the line
$\Im\zeta=H/2$, multiplied by $\sinh(H\xi/2)$, does not depend on $H$.
Changing the period from $\ii\ell$ to $2\ii$ is therefore the
multiplication by $\sinh(\ell\xi/2)/\sinh\xi$. The formula makes
sense for every integrable differential on $S_\ell$. We will use
it in the next chapter to extend the operator from the test
differentials to that entire space.

\section{From the transfer operator back to the pullback}\label{p:backsec}
\stab{
\isymdef{norm cdot}{\norm{\cdot}}\isymdef{norm cdot}{\norm{\cdot}^*}%
$\norm{\cdot},\ \norm{\cdot}^*$ & A norm on the test differentials $\Qc(\HH)$, and the dual size \eqref{p:dualsize} which it induces on functions on the line.\\
}
Suppose that $\norm{\cdot}$ is a norm on the real vector space
$\Qc(\HH)$ of test differentials. It measures tests, and by duality it
measures fields. For a function $v:\R\to\R$ let
\begin{equation}\label{p:dualsize}
 \norm v^*=\sup\left\{\frac{|\Theta(v)|}{\norm{q_\Theta}}:\
 \Theta\text{ a nonzero test}\right\}\in[0,\infty].
\end{equation}
We call this number the \dfn{dual size} of $v$. It is the least
constant $C$ such that $|\Theta(v)|\le C\,\norm{q_\Theta}$ for every
test. It vanishes when $v$ is affine. The next proposition is the
reduction of the problem of Section~\ref{p:fieldsec} to a problem on
differentials. Its proof is one line, and this is the whole point of
passing to the transpose.

\begin{proposition}[Reduction]\label{p:reduce}
\lean{mapping/Universality/DualTests}
Let $\norm{\cdot}$ be a norm on $\Qc(\HH)$ and let $L$ be one of the
operators $A_{a,b}$ or $\Pc_\ell$. If
\[
 \norm{q_{\Theta\circ L}}\le\norm{q_\Theta}
 \qquad\text{for every test }\Theta ,
\]
then $\norm{Lv}^*\le\norm v^*$ for every function $v:\R\to\R$. If
$\norm{q_{\Theta\circ A_{a,b}}}=\norm{q_\Theta}$ for every test and
all real $a$ and $b\ne0$, then $\norm{A_{a,b}v}^*=\norm v^*$.
\end{proposition}

\begin{proof}
Let $\Theta$ be a nonzero test. By Lemma~\ref{p:transport},
$\Theta\circ L$ is a test, and $\Theta(Lv)=(\Theta\circ L)(v)$ by
definition. If $\Theta\circ L=0$ then $\Theta(Lv)=0$. Otherwise
\[
 |\Theta(Lv)|\le\norm v^*\,\norm{q_{\Theta\circ L}}
 \le\norm v^*\,\norm{q_\Theta}.
\]
Taking the supremum over $\Theta$ gives the first assertion. For the
second, apply the first to $A_{a,b}$ and to its inverse
$A_{-a/b,\,1/b}$.
\end{proof}

For $L=\Pc_\ell$ the hypothesis of the proposition is a statement
about the transfer operator. Indeed, let us transport the norm to the
strips by $\norm{\exp_H^*q}_H=\norm q$. Then, by
\eqref{p:intertwine}, the hypothesis reads
\[
 \norm{\T_\ell \stripQ }_1\le\norm \stripQ _\ell
 \qquad\text{for every }\stripQ \in\Qc(S_\ell).
\]
So the program is the following. We look for a norm $\norm{\cdot}$ on
$A^1(\HH)$ with three properties.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=2pt]
\item \emph{Invariance under affine pullbacks} means that
$\norm{q_{\Theta\circ A_{a,b}}}=\norm{q_\Theta}$ for every test and
all real $a$ and $b\ne0$. By Lemma~\ref{p:qtest}\,(iii) and the
comment which follows it, this holds when the norm is invariant under
conformal changes of coordinates and under reflection. The affine
pullbacks are then isometries for the dual size, by
Proposition~\ref{p:reduce}.
\item \emph{Comparison with area} requires a constant $c$
such that $I_\HH(q)\le\norm q\le c\,I_\HH(q)$ for every $q$.
\item \emph{The transfer operator does not increase it.}
\end{enumerate}
Even before introducing the power map, (a) and (b) imply
that \emph{the dual size is comparable with the Zygmund
seminorm}, as stated in Corollary~\ref{p:comparable}. We prove it in the next two sections,
for any such norm, and the reason is that the Zygmund seminorm is
itself, up to constants, the dual size of the area
(Theorem~\ref{p:zygdual}). The area has the properties (a) and (b),
and one may wonder why we do not stop here. The answer is property
(c). It is the dynamical one, it is the difficulty, and it is the
reason for the norm $M$ of Chapter~\ref{ch:conformal}. In
Section~\ref{p:normsec} we verify that this norm has the properties
(a) and (b) on the half-plane. The next chapter proves that it has the
property (c) when $\ell\ge4$.

\section{Duality between Zygmund vector fields and integrable quadratic differentials}\label{p:zygsec}
\stab{
\isymdef{I}{I^*}\isymdef{C 0}{C_0}\isymdef{C 1}{C_1}\isym{G}{G}%
$I^*$ & The dual size \eqref{p:dualsize} of the area $I_\HH$.\\
$C_0,\ C_1$ & The two numerical constants \eqref{p:constants}.\\
$G$ & A conformal map from $\HH$ onto a square, with $(G')^2=q_{\Theta_0}$.\\
}
The simplest norm on test differentials is the area. Let $I^*$ be its
dual size,
\[
 I^*(v)=\sup\left\{\frac{|\Theta(v)|}{I_\HH(q_\Theta)}:\
 \Theta\text{ a nonzero test}\right\}.
\]
The theorem of this section says that $I^*$ is the Zygmund seminorm in
disguise. The comparison involves two numbers,
\begin{equation}\label{p:constants}
 C_0=\frac2\pi\left(\int_0^1\frac{\dd x}{\sqrt{x\,(1-x^2)}}\right)^2,
 \qquad
 C_1=\tfrac12\log13+\arctan\big(3\sqrt3/5\big).
\end{equation}
Numerically $C_0$ is about $4.377$ and $C_1$ is about $2.087$.

\begin{theorem}[The Zygmund seminorm is dual to the area]\label{p:zygdual}
\lean{mapping/Universality/ZygmundDual,mapping/Universality/SquareNorm}
Let $C_0$ and $C_1$ be the constants \eqref{p:constants}.\index[subject]{Zygmund class!duality with quadratic differentials}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item For every function $v:\R\to\R$ we have
$[v]_Z\le\pi C_0\,I^*(v)$.
\item For every $v\in Z(\R)$ we have
$I^*(v)\le\dfrac{2}{\pi C_1}\,[v]_Z$.
\end{enumerate}
In particular a continuous function $v$ belongs to $Z(\R)$ if and only
if $I^*(v)$ is finite.
\end{theorem}

The two halves are of different nature. In (i) we must bound second
differences by tests. But a second difference \emph{is} a test, by
Lemma~\ref{p:transport}\,(iii), so all we need is the area of its
differential. In (ii) we must bound an arbitrary test by second
differences. We extend $v$ to the half-plane so that the
antiholomorphic derivative of the extension is made of
second differences of $v$. We then recover
$\Theta(v)$ from the extension by Green's formula. The use of an
extension is classical. Gardiner and
Sullivan~\cite[Section~8]{gardinersullivan} describe the tangent
vectors, at the identity, to the quasisymmetric homeomorphisms of the
line as the continuous vector fields which satisfy the Zygmund
condition, a description which they attribute to
Reimann~\cite{reimann}, and they obtain it by applying the
\sourcenote{For the dual description see also Gardiner and Harvey~\cite[pp.~23--24]{GH}.}Beurling--Ahlfors extension to vector fields. We give the proofs
because we need the constants.

We prove (i) in this section and (ii) in the next one. The first
ingredient is that the area cannot tell a test from its affine
transports.

\begin{lemma}[The area is invariant under the affine pullbacks]\label{p:areainv}
\lean{mapping/Universality/TestIsometries}
For every test $\Theta$ and all real $a$ and $b\ne0$ we have
$I_\HH(q_{\Theta\circ A_{a,b}})=I_\HH(q_\Theta)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{p:qtest}\,(iii),
$q_{\Theta\circ A_{a,b}}(w)=b^{-2}\,q_\Theta((w-a)/b)$. The map
$z\mapsto a+bz$ has Jacobian $b^2$. If $b>0$ it is a bijection of
$\HH$, and the change of variables $w=a+bz$ gives
\[
 \int_\HH\frac1{b^2}\,\Big|q_\Theta\Big(\frac{w-a}b\Big)\Big|\dA(w)
 =\int_\HH|q_\Theta(z)|\dA(z).
\]
If $b<0$ it is a bijection from the lower half-plane onto $\HH$, and
the same change of variables gives the integral of $|q_\Theta|$ over
the lower half-plane. The weights and the points of the test are real,
so $q_\Theta(\bar z)=\overline{q_\Theta(z)}$. Hence $|q_\Theta|$ is
symmetric with respect to the real axis, and its integrals over the
two half-planes agree.
\end{proof}

By this lemma all the tests $\Theta_0\circ A_{x,r}$ of second
differences have differentials of the same area, the area of
$q_{\Theta_0}$. We compute it by a classical device. The differential
$q_{\Theta_0}$ has a holomorphic square root on $\HH$, and a primitive
$G$ of this square root satisfies $|G'|^2=|q_{\Theta_0}|$. If $G$ is
injective, the area of $q_{\Theta_0}$ is the Euclidean area of the
image of $G$. The image turns out to be a square.

\begin{bookfigure}
\begin{tikzpicture}
\fill[haze] (0,0) rectangle (6.8,3.3);
\foreach \a/\b/\c/\t in {0/1.7/sea/1,1.7/3.4/copper/2,3.4/5.1/orchid/3,5.1/6.8/ink/4}{
 \draw[->,\c,thick] (\a,0)--(\b,0);
 \node[\c,font=\sffamily\bfseries\small] at (.5*\a+.5*\b,.44){\t};
}
\foreach \x/\l in {0/{-\infty},1.7/{-1},3.4/0,5.1/1,6.8/{+\infty}}{\node[below=3pt] at (\x,0){$\l$};}
\node at (3.4,1.95){$\HH$};
\draw[orbit] (7.3,1.65)--(9.2,1.65) node[midway,above]{$G$};
\fill[haze] (10.1,.15) rectangle (13.1,3.15);
\draw[sea,thick,->] (13.1,.15)--(13.1,3.15) node[midway,left,boxlabel]{1};
\draw[copper,thick,->] (13.1,3.15)--(10.1,3.15) node[midway,below,boxlabel,text=copper]{2};
\draw[orchid,thick,->] (10.1,3.15)--(10.1,.15) node[midway,right,boxlabel,text=orchid]{3};
\draw[ink,thick,->] (10.1,.15)--(13.1,.15) node[midway,above,boxlabel,text=ink]{4};
\node[above right] at (13.1,3.15){$G(-1)$};
\node[above left] at (10.1,3.15){$G(0)$};
\node[below left] at (10.1,.15){$G(1)$};
\node[below right] at (13.1,.15){$G(\infty)$};
\end{tikzpicture}
\caption[The four sides of a second difference]{Boundary correspondence,
with the infinite intervals shortened. Each of the three finite
poles changes the direction of the primitive by a right angle. The
fourth vertex comes from infinity.}
\label{fig:square}
\end{bookfigure}

\begin{lemma}[The differential of the second difference]\label{p:square}
\lean{mapping/Universality/TestDifferentials,mapping/Universality/LemniscaticKernel,mapping/Universality/LemniscaticUnivalent,mapping/Universality/SquareLength,mapping/Universality/SquareInterior,mapping/Universality/SquareChart}
The differential of the test
$\Theta_0=\delta_{-1}-2\delta_0+\delta_1$ is
$q_{\Theta_0}(z)=2/(z\,(z^2-1))$. There is a holomorphic bijection $G$
from $\HH$ onto an open square such that $(G')^2=q_{\Theta_0}$. The
side of the square is
$\sqrt2\int_0^1\dd x/\sqrt{x\,(1-x^2)}$. Consequently
\[
 I_\HH(q_{\Theta_0})=\pi C_0 .
\]
\end{lemma}

\begin{proof}
Adding the three fractions we get
\[
 q_{\Theta_0}(z)=\frac1{z+1}-\frac2z+\frac1{z-1}=\frac2{z\,(z^2-1)} .
\]

\emph{A square root and its primitive.} For $z\in\HH$ the numbers
$z+1$, $z$ and $z-1$ have arguments in $(0,\pi)$. We define their
powers of exponent $-\tfrac12$ with these arguments, and we let $G$ be
a primitive on $\HH$ of the holomorphic function
\[
 G'(z)=\sqrt2\,(z+1)^{-1/2}\,z^{-1/2}\,(z-1)^{-1/2}.
\]
Then $(G')^2=q_{\Theta_0}$. The function $G'$ extends continuously to
the real line without the points $-1$, $0$ and $1$. Near the point
$1$ it is bounded by a constant times $|z-1|^{-1/2}$, and similarly
near $0$ and near $-1$. Moreover $|G'(z)|\le4\,|z|^{-3/2}$ for
$|z|\ge2$. Both bounds give integrable majorants
on radial segments approaching the corresponding endpoint. The variation
along a semicircle of radius $r$ about a finite pole is $O(\sqrt r)$.
On the semicircle of radius $r$ about zero as $r$ tends to infinity
it is $O(1/\sqrt r)$. Joining two points by radial segments and a
circular arc proves that $G$ extends continuously to each finite pole
and has a single limit at infinity. We call this limit $G(\infty)$.

\emph{The boundary is mapped onto a square.} For real $x>1$ the three
arguments are zero and $G'(x)>0$. Each time $x$ passes one of the
points $1$, $0$ and $-1$ from right to left, one of the three
arguments jumps from $0$ to $\pi$, and the argument of $G'$ decreases
by $\pi/2$. So $G'(x)$ equals $|G'(x)|$ times
\[
 \ii\ \text{ on }(-\infty,-1),\qquad
 -1\ \text{ on }(-1,0),\qquad
 -\ii\ \text{ on }(0,1),\qquad
 1\ \text{ on }(1,\infty).
\]
Hence, as $x$ runs from $-\infty$ to $+\infty$, the point $G(x)$ moves
up, then to the left, then down, then to the right, along four
straight segments. Their lengths are the integrals of
$|G'(x)|=\sqrt2\,|x\,(x^2-1)|^{-1/2}$ over the four intervals. The
substitution $x\mapsto-x$ shows that the first length equals the
fourth and the second equals the third, and the substitution
$x\mapsto1/x$ gives the last equality we need,
\[
 \int_1^\infty\frac{\dd x}{\sqrt{x\,(x^2-1)}}
 =\int_0^1\frac{\dd x}{\sqrt{x\,(1-x^2)}} .
\]
So the four segments have the same length, which is the number given
in the statement. Since $G(-\infty)=G(+\infty)=G(\infty)$, they form
the boundary of a square, and $G$ maps the real line together with the
point at infinity bijectively onto this boundary, which is traversed
once, counterclockwise.

\emph{The map is injective.} A M\"obius transformation maps the closed
unit disc homeomorphically onto the closed half-plane together with
the point at infinity. In the coordinate of the disc, $G$ becomes a
function $F$ which is continuous on the closed disc and holomorphic
in the open disc, and whose restriction to the unit circle runs once,
counterclockwise, around the boundary of the square. Let $w_0$ be a
point which is not on this boundary. For $r<1$ close to one, the
closed curve $F(re^{\ii\theta})$, $0\le\theta\le2\pi$, is uniformly
close to the curve $F(e^{\ii\theta})$. So it avoids $w_0$, and its
winding number about $w_0$ agrees with that of the square,
which is one inside and zero outside. By the
argument principle this winding number is the number of solutions of
$F=w_0$ in the disc of radius $r$, counted with multiplicity. Letting
$r\to1$ we see that $F$ takes each value inside the square exactly
once in the open disc, and no value outside the closed square. It does
not take a value on the boundary of the square either. Indeed, $F$ is
not constant, hence it is an open map, and a neighbourhood of such a
value would contain points outside the square. So $G$ is a bijection
from $\HH$ onto the open square.

\emph{The area.} For an injective holomorphic map the integral of
$|G'|^2$ is the area of the image. Hence
\[
 I_\HH(q_{\Theta_0})=\int_\HH|G'|^2\dA
 =2\left(\int_0^1\frac{\dd x}{\sqrt{x\,(1-x^2)}}\right)^2=\pi C_0 .
 \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p:zygdual}\,(i)]
Let $v$ be a function on the line, let $x\in\R$ and $r>0$. We may
assume that $I^*(v)$ is finite. By Lemma~\ref{p:transport}\,(iii) the
functional $\Theta_0\circ A_{x,r}$ is a test, and its value at $v$ is
$\Delta_r^2v(x)/r$. By the definition of the dual size, and then by
Lemmas~\ref{p:areainv} and~\ref{p:square},
\[
 \frac{|\Delta_r^2v(x)|}{r}
 \le I^*(v)\,I_\HH\big(q_{\Theta_0\circ A_{x,r}}\big)
 =I^*(v)\,I_\HH(q_{\Theta_0})=\pi C_0\,I^*(v).
\]
The supremum over $x$ and $r$ is $[v]_Z$.
\end{proof}

\section{A boundary integral and an extension}\label{p:extsec}\index[subject]{Zygmund class!extension to the plane}
\stab{
\isymdef{V}{V}\isymdef{partial}{\db}\isym{omega}{\omega}\isymdef{V omega}{V_\omega}\isymdef{c omega}{c_\omega}%
$V,\ \db$ & An extension of the field $v$ to the closed half-plane, and the operator $\db=(\p_x+\ii\p_y)/2$, where $z=x+\ii y$.\\
$\omega,\ V_\omega,\ c_\omega$ & A real slope, the extension built with this slope, and the complex factor in its boundary values.\\
}
For the opposite inequality we need an extension of $v$ to the
half-plane whose antiholomorphic derivative is controlled by second
differences. We first say how such an extension gives the value of a
test. We give the details because the factor in the formula depends on
the convention for the operator $\db=(\p_x+\ii\p_y)/2$. With this
convention a function $f$ of class $C^1$ is holomorphic exactly when
$\db f=0$, and Green's formula reads
\begin{equation}\label{p:green}
 \int_D\db f\dA=\frac1{2\ii}\int_{\p D}f\,\dd z
\end{equation}
for a bounded domain $D$ with piecewise smooth boundary and a function
$f$ of class $C^1$ on a neighbourhood of the closure of $D$. The
boundary is traversed with $D$ on its left.

\begin{lemma}[Boundary pairing]\label{p:stokes}
\lean{mapping/Universality/GreenBoxes,mapping/Universality/PoissonTrace,mapping/Universality/BoundaryTrace,mapping/Universality/ShiftedArea,mapping/Universality/BoundedDbar,mapping/Universality/FarEdges,mapping/Universality/BoundaryPairing}
Let $v$ be a continuous real function on the line, and let $V$ be a
continuous complex function on the closed half-plane which equals $v$
on the real line, is of class $C^1$ in $\HH$, has $\db V$ bounded in
$\HH$, and satisfies $V(z)=o(|z|^2)$ as $|z|\to\infty$. Then for every
test $\Theta$
\[
 \Re\int_\HH q_\Theta\,\db V\dA=-\frac{\pi}{2}\,\Theta(v).
\]
\end{lemma}

The integral on the left is the pairing of the quadratic differential
$q_\Theta\,\dd z^2$ with the vector field $V\,\p_z$, mentioned after
Lemma~\ref{p:qtest}. The lemma says that it only depends on the
boundary values of the field, and that on the boundary it is the
test.

\begin{proof}
The function $q_\Theta$ is integrable on $\HH$ by
Lemma~\ref{p:qtest}\,(ii), and $\db V$ is bounded. So the integral
converges absolutely. Since $q_\Theta$ is holomorphic,
$\db(q_\Theta V)=q_\Theta\,\db V$ in $\HH$.

Let $x_1,\dots,x_n$ be the points of $\Theta$ and $\beta_1,\dots,
\beta_n$ its weights. Take $R$ larger than every $|x_j|+1$, and
$\epsilon>0$ smaller than one and than half the distance between any
two of the points. Let $D$ be the set of the points $z\in\HH$ with
$|z|<R$ and $|z-x_j|>\epsilon$ for every $j$. Its boundary consists of
segments of the real line, of the upper half of the circle $|z|=R$,
and of the upper halves of the circles $|z-x_j|=\epsilon$, which are
traversed clockwise. We claim that
\begin{equation}\label{p:greenD}
 \int_Dq_\Theta\,\db V\dA=\frac1{2\ii}\int_{\p D}q_\Theta\,V\,\dd z .
\end{equation}
This is \eqref{p:green}, except that $V$ is only continuous up to the
real line. To justify it, apply \eqref{p:green} to the translated
domain $D+\ii\eta$ with $\eta>0$, on whose closure $q_\Theta V$ is of
class $C^1$, and let $\eta\to0$. The boundary integrals converge
because $q_\Theta V$ is uniformly continuous on the compact set swept
by the closures of these domains for $0\le\eta\le1$, which contains no
pole. The area integrals converge by dominated convergence.

We now look at the three parts of the boundary. On the real segments
$q_\Theta$, $V=v$ and $\dd z$ are real. So their contribution to the
right side of \eqref{p:greenD} is purely imaginary. On the half circle
about $x_j$ we have $q_\Theta(z)=\beta_j/(z-x_j)+O(1)$ and
$V(z)=v(x_j)+o(1)$ as $\epsilon\to0$, and the integral of
$\dd z/(z-x_j)$ over this half circle, from the argument $\pi$ to the
argument $0$, is $-\pi\ii$. So the contribution of this half circle
tends to
\[
 \frac1{2\ii}\cdot(-\pi\ii)\,\beta_j\,v(x_j)
 =-\frac\pi2\,\beta_j\,v(x_j)
\]
as $\epsilon\to0$. On the large half circle
$|q_\Theta(z)|=O(R^{-3})$ by Lemma~\ref{p:qtest}\,(ii), and
$V(z)=o(R^2)$. Its length is $\pi R$, so its contribution tends to
zero as $R\to\infty$. Let first $\epsilon\to0$ and then $R\to\infty$
in the real part of \eqref{p:greenD}. The left side tends to the real
part of the integral over $\HH$, and the right side to
$-\tfrac\pi2\sum_j\beta_jv(x_j)$.
\end{proof}

\begin{lemma}[Extension by second differences]\label{p:extension}
\lean{mapping/Universality/RayAverages,mapping/Universality/RayDerivative,mapping/Universality/RayRegularity,mapping/Universality/SecondAverages,mapping/Universality/RayLogarithm,mapping/Universality/ExtensionConstant,mapping/Universality/NormalizedExtension,mapping/Universality/FieldGrowth,mapping/Universality/ExtensionGrowth}
For every $v\in Z(\R)$ there is a function $V$ with the properties
required in Lemma~\ref{p:stokes} and with
\[
 |\db V(z)|\le\frac{[v]_Z}{C_1}\qquad\text{for every }z\in\HH .
\]
\end{lemma}

Here is the idea. At a point $z=x+\ii y$ we average $v$ over an
interval of the line whose position and length are proportional to
$y$. The average is taken against a kernel which is holomorphic in
$z$. Then only the endpoints of the interval contribute to the
antiholomorphic derivative, and each endpoint contributes a value of
$v$. A combination of two adjacent intervals of the same length
produces a second difference.

\begin{proof}
\emph{The building block.} For real numbers $\omega_1<\omega_2$ and
for $z=x+\ii y$ with $y\ge0$ put
\[
 \mathcal V_{\omega_1,\omega_2}(z)
 =\int_{\omega_1}^{\omega_2}\frac{v(x+ty)}{1+\ii t}\,\dd t .
\]
This function is continuous on the closed half-plane, because $v$ is
continuous. To find the multiple of $v(x)$ we get on
the real line, compute
\[
 \mathcal V_{\omega_1,\omega_2}(x)
 =v(x)\int_{\omega_1}^{\omega_2}\frac{\dd t}{1+\ii t}
 =-\ii\,v(x)\,\big(\log(1+\ii\omega_2)-\log(1+\ii\omega_1)\big),
\]
with the principal logarithm, which is defined on the half-plane of
positive real part. For $y>0$ we substitute $s=x+ty$. Since
$\ii\,(s-z)=y\,(1+\ii t)$, we get
\[
 \mathcal V_{\omega_1,\omega_2}(z)
 =\int_{x+\omega_1y}^{x+\omega_2y}\frac{v(s)}{\ii\,(s-z)}\,\dd s .
\]
The integrand is continuous in $s$ and holomorphic in $z$, and the
endpoints are linear functions of $x$ and $y$. So
$\mathcal V_{\omega_1,\omega_2}$ is of class $C^1$ in $\HH$, and only
the endpoints contribute to $\db$. At the endpoint $s=x+\omega y$ the
integrand is $v(x+\omega y)/(y\,(1+\ii\omega))$, and
$\db(x+\omega y)=(1+\ii\omega)/2$. The factor $1+\ii\omega$ cancels,
and
\[
 \db\mathcal V_{\omega_1,\omega_2}(z)
 =\frac{v(x+\omega_2y)-v(x+\omega_1y)}{2y}.
\]

\emph{A second difference.} For a real number $\omega$ let
$V_\omega=\mathcal V_{\omega,\omega+2}-\mathcal V_{\omega-2,\omega}$.
Then
\[
 \db V_\omega(z)=\frac{\Delta_{2y}^2v(x+\omega y)}{2y},
\]
which is a real number of modulus at most $[v]_Z$. On the real line
$V_\omega=c_\omega\,v$, where the complex number $c_\omega$ is given by
\begin{equation}\label{p:comega}
 \ii\,c_\omega=\log\big(1+\ii(\omega+2)\big)-2\log(1+\ii\omega)
 +\log\big(1+\ii(\omega-2)\big).
\end{equation}
Replacing $\omega$ by $-\omega$ conjugates the right side. So
$c_{-\omega}=-\overline{c_\omega}$.

\emph{The choice of the slope.} We need a combination of such
functions whose boundary factor is one. Take $\omega_0=1/\sqrt3$.
Since $(1+\ii(\omega+2))(1+\ii(\omega-2))=(1+\ii\omega)^2+4$, the
exponential of the right side of \eqref{p:comega} is
$1+4/(1+\ii\omega)^2$. For $\omega=\omega_0$ we have
$(1+\ii\omega_0)^2=\tfrac23+\tfrac{2}{\sqrt3}\,\ii$, and
\[
 1+\frac4{(1+\ii\omega_0)^2}=\frac{5-3\sqrt3\,\ii}{2},
\]
a number of modulus $\sqrt{13}$ and of principal argument
$-\arctan(3\sqrt3/5)$. The imaginary part of the right side of
\eqref{p:comega} is
$\arctan(\omega_0+2)-\tfrac\pi3+\arctan(\omega_0-2)$, which lies
between $-\tfrac56\pi$ and $\tfrac16\pi$. So it is this principal
argument, and
\[
 c_{\omega_0}=-\arctan\big(3\sqrt3/5\big)-\tfrac{\ii}{2}\log13,
 \qquad
 c_{-\omega_0}=\arctan\big(3\sqrt3/5\big)-\tfrac{\ii}{2}\log13 .
\]
A direct computation gives
$(\ii-1)\,c_{\omega_0}+(\ii+1)\,c_{-\omega_0}
=2\arctan(3\sqrt3/5)+\log13=2\,C_1$. Therefore
\[
 V=\frac{(\ii-1)\,V_{\omega_0}+(\ii+1)\,V_{-\omega_0}}{2\,C_1}
\]
equals $v$ on the real line. It is continuous on the closed
half-plane and of class $C^1$ in $\HH$.

\emph{The bound.} The numbers $r_\pm=\db V_{\pm\omega_0}(z)$ are real
and of modulus at most $[v]_Z$. Hence
\[
 \big|(\ii-1)\,r_++(\ii+1)\,r_-\big|^2=(r_--r_+)^2+(r_-+r_+)^2
 =2\,(r_+^2+r_-^2)\le4\,[v]_Z^2 ,
\]
and $|\db V(z)|\le[v]_Z/C_1$.

\emph{The growth.} By Lemma~\ref{p:zyg}\,(ii) the slope
$(v(s)-v(0))/s$ changes by at most $[v]_Z/2$ when $s$ is doubled. As
in the proof of Lemma~\ref{p:zyg}\,(iii), now starting from
$1\le|s|\le2$ and doubling, this gives a constant $c$ with
$|v(s)|\le c\,(1+|s|\log(2+|s|))$ for all real $s$. In the definition
of $\mathcal V_{\omega_1,\omega_2}(z)$ the points $x+ty$ satisfy
$|x+ty|\le(1+|\omega_1|+|\omega_2|)\,|z|$. So $V(z)$ is
$O(|z|\log|z|)$ at infinity, and in particular $o(|z|^2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p:zygdual}\,(ii)]
Let $v\in Z(\R)$, and let $V$ be the extension of
Lemma~\ref{p:extension}. For every test $\Theta$,
Lemma~\ref{p:stokes} gives
\[
 \frac\pi2\,|\Theta(v)|
 \le\int_\HH|q_\Theta|\,|\db V|\dA
 \le\frac{[v]_Z}{C_1}\,I_\HH(q_\Theta).
\]
So $|\Theta(v)|\le\frac{2}{\pi C_1}\,[v]_Z\,I_\HH(q_\Theta)$ for every
test, which is (ii). The last sentence of the theorem follows from (i)
and (ii).
\end{proof}

What does the theorem give for other norms? A norm which is larger
than the area has a smaller dual size, and conversely. This gives the
statement which we announced in Section~\ref{p:backsec}.

\begin{corollary}[Norms comparable with the area]\label{p:comparable}
\lean{mapping/Universality/DualTests,mapping/Universality/ZygmundDual,mapping/Universality/SquareNorm}
Let $\norm{\cdot}$ be a norm on $\Qc(\HH)$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item If $I_\HH(q)\le\norm q$ for every $q\in\Qc(\HH)$, then
$\norm v^*\le\dfrac{2}{\pi C_1}\,[v]_Z$ for every $v\in Z(\R)$.
\item If $\norm{q_{\Theta\circ A_{a,b}}}=\norm{q_\Theta}$ for every
test $\Theta$ and all real $a$ and $b\ne0$, then
$[v]_Z\le\norm{q_{\Theta_0}}\,\norm v^*$ for every function
$v:\R\to\R$.
\item If $\norm q\le c\,I_\HH(q)$ for every $q\in\Qc(\HH)$, with a
constant $c$, then $[v]_Z\le c\,\pi C_0\,\norm v^*$ for every function
$v:\R\to\R$.
\end{enumerate}
\end{corollary}

So for a norm with the properties (a) and (b) of
Section~\ref{p:backsec} the dual size lies between
$[v]_Z/\norm{q_{\Theta_0}}$ and $2\,[v]_Z/(\pi C_1)$, and
$\norm{q_{\Theta_0}}\le c\,\pi C_0$. The value of the norm at the single
differential $q_{\Theta_0}$ is the constant of the comparison.

\begin{proof}
(i) For every test,
$|\Theta(v)|\le I^*(v)\,I_\HH(q_\Theta)\le I^*(v)\,\norm{q_\Theta}$.
So $\norm v^*\le I^*(v)$, and Theorem~\ref{p:zygdual}\,(ii) applies.

(ii) This is the proof of Theorem~\ref{p:zygdual}\,(i) with the norm
in the place of the area. For $x\in\R$ and $r>0$,
\[
 \frac{|\Delta_r^2v(x)|}{r}=\big|(\Theta_0\circ A_{x,r})(v)\big|
 \le\norm v^*\,\norm{q_{\Theta_0\circ A_{x,r}}}
 =\norm v^*\,\norm{q_{\Theta_0}} .
\]

(iii) For every test,
$|\Theta(v)|\le\norm v^*\,\norm{q_\Theta}
\le c\,\norm v^*\,I_\HH(q_\Theta)$. So $I^*(v)\le c\,\norm v^*$, and
Theorem~\ref{p:zygdual}\,(i) applies.
\end{proof}

\section{The full real dual}\label{p:fullsec}
\stab{
\isymdef{K x}{K_x}\isymdef{Gamma}{\Gamma}\isymdef{Gamma v}{\Gamma_v}%
$K_x$ & The differential of the test which compares the value at $x$ with the affine interpolation from the points $0$ and $1$.\\
$\Gamma,\ \Gamma_v$ & A continuous real linear functional on $A^1(\HH)$, and the one defined by the field $v$.\\
}
This section is a complement. It gives part (iii) of
Theorem~\ref{p:boundary} below. The contraction and the theorems on
the pure folding map do not depend on it. It is needed when the folding map is
followed by a map which is not affine, in the last sections of the
chapters on centered pullbacks and on regular fields. The dual
size was defined with finite tests only. Do we lose anything
this way? We will show that the test differentials are dense
in $A^1(\HH)$ and that the fields of finite dual size represent
all the continuous real linear functionals. To see this
we anchor a point evaluation at two other points, so that its
differential becomes integrable. For $x\in\R$ let
\[
 K_x=q_{\Theta}\qquad\text{for the test}\qquad
 \Theta=\delta_x-(1-x)\,\delta_0-x\,\delta_1 .
\]
This test measures how far the value at $x$ is from the affine
interpolation between the values at $0$ and at $1$. For $x=0$ and for
$x=1$ it is the zero test, and $K_0=K_1=0$.

\begin{lemma}[The anchored kernel]\label{p:kernel}\leavevmode
\lean{mapping/Universality/AnchoredTests,mapping/Universality/PoleMass,mapping/Universality/AnchorMajorant,mapping/Universality/AnchorBound,mapping/Universality/AnchorContinuity}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item For $x\in\R$ and $z\in\HH$,
\[
 K_x(z)=\frac1{z-x}-\frac{1-x}{z}-\frac{x}{z-1}
 =\frac{x\,(x-1)}{z\,(z-1)\,(z-x)} .
\]
\item For every test $\Theta=\sum_j\beta_j\delta_{x_j}$ we have
$q_\Theta=\sum_j\beta_jK_{x_j}$.
\item $I_\HH(K_x)\le20\pi\,(1+|x|)^2$ for every real $x$, and the map
$x\mapsto K_x$ is continuous from $\R$ to $A^1(\HH)$ with the area
norm.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The first expression is the definition. Over the common
denominator $z(z-1)(z-x)$ its numerator is
$z(z-1)-(1-x)(z-1)(z-x)-x\,z\,(z-x)$. The coefficients of $z^2$ and
of $z$ in this polynomial vanish, and its constant term is $x(x-1)$.

(ii) By the first formula in (i),
$\sum_j\beta_jK_{x_j}(z)=q_\Theta(z)-z^{-1}\sum_j\beta_j(1-x_j)
-(z-1)^{-1}\sum_j\beta_jx_j$, and the last two sums vanish by
\eqref{p:moments}.

(iii) Let $R=2\,(1+|x|)$. On the disc $|z|<R$ we integrate the three
fractions separately. The integral of $1/|z-x|$ over a disc of radius
$r$ about $x$ is $2\pi r$, and the disc $|z|<R$ is
contained in the discs of radius $R+|x|$ about $x$ and of radius $R+1$
about $1$. This gives at most
\[
 2\pi\,(R+|x|)+|1-x|\,2\pi R+|x|\,2\pi\,(R+1)\le16\pi\,(1+|x|)^2 .
\]
For $|z|\ge R$ we have $|z-1|\ge|z|/2$ and $|z-x|\ge|z|/2$, so by the
second formula in (i) $|K_x(z)|\le4\,|x|\,|x-1|\,|z|^{-3}$. Since
$\int_{|z|>R}|z|^{-3}\dA=2\pi/R$, this part contributes at most
$4\pi\,|x|\le4\pi\,(1+|x|)^2$. For the continuity, let $x$ and $x'$
have modulus at most $X$, and let $R_1\ge2\,(1+X)$. By the bound just
given, the integrals of $|K_x|$ and of $|K_{x'}|$ over $|z|>R_1$ are
at most $8\pi X(1+X)/R_1$, which is small when $R_1$ is large. On the
disk $|z|<R_1$ the first formula in (i) gives
\[
 K_{x'}(z)-K_x(z)=\frac1{z-x'}-\frac1{z-x}+\frac{x'-x}{z}
 -\frac{x'-x}{z-1}.
\]
The last two terms have integrals at most $2\pi\,(2R_1+1)\,|x'-x|$
over the disc. The first two are translates of the locally integrable
function $1/z$, and translations are continuous in $L^1$ on bounded
sets. So the integral of $|K_{x'}-K_x|$ tends to zero as $x'\to x$.
\end{proof}

\begin{lemma}[Density of the tests]\label{p:density}
\lean{mapping/Universality/FractionReproduction,mapping/Universality/RealReproduction,mapping/Universality/ClosurePowers,mapping/Universality/DiskPolynomials,mapping/Universality/PolynomialDensity,mapping/Universality/TestDensity}
For every
$q\in A^1(\HH)$ there are tests $\Theta_1,\Theta_2,\dots$ such that
$I_\HH(q-q_{\Theta_n})\to0$ as $n\to\infty$.
\end{lemma}

\begin{proof}
\emph{A convenient dense family.} Let $A^1(\DD)$ be the space of
holomorphic functions on the unit disc $\DD$ with finite area. The
polynomials are dense in it. Indeed, for $p\in A^1(\DD)$ and $0<r<1$
the functions $z\mapsto p(rz)$ converge to $p$ in area as $r\to1$, by
the continuity of dilations in $L^1$, and each of them is holomorphic
on a larger disc, so that its Taylor polynomials converge to it
uniformly on $\DD$. The map $h(z)=(z-\ii)/(z+\ii)$ is a conformal
bijection from $\HH$ onto $\DD$, and $p\mapsto(p\circ h)\,(h')^2$ is a
linear bijection from $A^1(\DD)$ onto $A^1(\HH)$ which preserves the
area, by the change of variables. Since $h'(z)=2\ii/(z+\ii)^2$, it
takes a polynomial to a rational function $q$ whose only pole is
$-\ii$ and which is $O(|z|^{-4})$ at infinity. It is enough to
approximate such a function $q$ by test differentials.

\emph{A formula for $q$.} The functions $q$ and $z\,q(z)$ are
holomorphic on a neighbourhood of the closed upper half-plane and
$O(|z|^{-3})$ at infinity. Closing the contour by a large half circle
in the upper half-plane, we get from Cauchy's theorem
\[
 \int_\R q(x)\,\dd x=0,\qquad\int_\R x\,q(x)\,\dd x=0 ,
\]
and from Cauchy's formula, for $z\in\HH$,
\[
 q(z)=\frac1{2\pi\ii}\int_\R\frac{q(x)}{x-z}\,\dd x .
\]
The function $\overline{q(\bar z)}$ is holomorphic on a neighbourhood
of the closed lower half-plane, with the same decay. Closing the
contour in the lower half-plane, which does not contain $z$, we get
$\int_\R\overline{q(x)}\,(x-z)^{-1}\,\dd x=0$. Subtracting, and using
$q-\bar q=2\ii\,\Im q$,
\[
 q(z)=-\frac1\pi\int_\R\frac{\Im q(x)}{z-x}\,\dd x
 =-\frac1\pi\int_\R\Im q(x)\,K_x(z)\,\dd x\qquad(z\in\HH).
\]
In the second equality we used the first formula of
Lemma~\ref{p:kernel}\,(i). The two extra terms have integral
zero since the imaginary parts of the two integrals above vanish.

\emph{Riemann sums.} By Lemma~\ref{p:kernel}\,(iii) and the decay of
$q$, the function $x\mapsto\Im q(x)\,K_x$ is continuous from $\R$ to
$A^1(\HH)$, and its area norm is at most a constant times
$(1+|x|)^{-2}$. For $X>0$ let $q_X(z)$ be the last integral taken over
$[-X,X]$ only. By Tonelli's theorem
\[
 I_\HH(q-q_X)\le\frac1\pi\int_{|x|>X}|\Im q(x)|\,I_\HH(K_x)\,\dd x ,
\]
which is small when $X$ is large. On $[-X,X]$ the integrand is a
uniformly continuous function of $x$ with values in $A^1(\HH)$. So
its Riemann sums form a Cauchy sequence for the area, and at each
point $z\in\HH$ they converge to $q_X(z)$. Since the functions which
are integrable on $\HH$ form a complete space, the Riemann sums
converge to $q_X$ in area. Finally a Riemann sum is a real combination
of the differentials $K_x$, hence a test differential.
\end{proof}

\begin{theorem}[The real dual]\label{p:fulldual}
\lean{mapping/Universality/RealTestDual,mapping/Universality/TestDensity,mapping/Universality/ZygmundDual,mapping/Universality/ComparableNorm,mapping/Universality/FullDual}
Let $\norm{\cdot}$ be a norm on the real vector space $A^1(\HH)$, and\index[subject]{quadratic differential!real dual}
suppose that there is a constant $c$ with
$I_\HH(q)\le\norm q\le c\,I_\HH(q)$ for every $q\in A^1(\HH)$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item For every $v\in Z(\R)$ there is a unique real linear functional
$\Gamma_v$ on $A^1(\HH)$ which is continuous for the norm and
satisfies $\Gamma_v(q_\Theta)=\Theta(v)$ for every test $\Theta$. Its
norm is the dual size $\norm v^*$, the least constant $C$ such that
$|\Gamma_v(q)|\le C\,\norm q$ for every $q$.
\item Every continuous real linear functional on $A^1(\HH)$ is
$\Gamma_v$ for some $v\in Z(\R)$.
\item $\Gamma_v=\Gamma_{v'}$ if and only if $v-v'$ is affine.
\end{enumerate}
Thus $v\mapsto\Gamma_v$ identifies the space $Z(\R)$ modulo the affine
functions, with the norm $\norm{\cdot}^*$, isometrically with the real
dual of $(A^1(\HH),\norm{\cdot})$.
\end{theorem}

\begin{proof}
(i) By Corollary~\ref{p:comparable}\,(i) the dual size $\norm v^*$ is
finite. By Lemma~\ref{p:qtest}\,(i) a test differential determines its
test, so $q_\Theta\mapsto\Theta(v)$ is a well defined real linear
functional on $\Qc(\HH)$, and it is bounded by $\norm v^*$ times the
norm. The subspace $\Qc(\HH)$ is dense for the area by
Lemma~\ref{p:density}, hence for the norm, which is at most $c$ times
the area. So the functional has a unique continuous extension
$\Gamma_v$ to $A^1(\HH)$, with the same bound. The constant
$\norm v^*$ is the least one already on $\Qc(\HH)$, by the definition
\eqref{p:dualsize}.

(ii) Let $\Gamma$ be a continuous real linear functional, of norm
$\norm\Gamma$, and put $v(x)=\Gamma(K_x)$. By
Lemma~\ref{p:kernel}\,(iii) and since the norm is at most $c$ times
the area, $v$ is a continuous real function. For a test
$\Theta=\sum_j\beta_j\delta_{x_j}$, Lemma~\ref{p:kernel}\,(ii) gives
\[
 \Gamma(q_\Theta)=\sum_j\beta_j\,\Gamma(K_{x_j})=\Theta(v).
\]
Hence $|\Theta(v)|\le\norm\Gamma\,\norm{q_\Theta}$ for every test, that
is, $\norm v^*\le\norm\Gamma$. By Corollary~\ref{p:comparable}\,(iii)
the seminorm $[v]_Z$ is finite, so $v\in Z(\R)$. The functionals
$\Gamma$ and $\Gamma_v$ are continuous and agree on the dense subspace
$\Qc(\HH)$. So $\Gamma=\Gamma_v$.

(iii) If $v-v'$ is affine, then $\Theta(v)=\Theta(v')$ for every test,
and $\Gamma_v=\Gamma_{v'}$ by the uniqueness in (i). Conversely, if
$\Gamma_v=\Gamma_{v'}$, then the function $u=v-v'$ satisfies
$\Theta(u)=0$ for every test. For the test which defines $K_x$ this
reads $u(x)=(1-x)\,u(0)+x\,u(1)$. So $u$ is affine.

The last assertion summarizes (i), (ii) and (iii). The dual size is a
norm on the quotient, because by (iii) it vanishes only on the affine
functions.
\end{proof}

\section{The norm of Chapter~\ref{ch:conformal} on the half-plane}\label{p:normsec}
\stab{
\isymdef{M H}{M_\HH}\isymdef{M S H}{M_{S_H}}\isymdef{M v}{M^*(v)}\isym{h q}{h^*q}\isymdef{q}{q^\#}%
$M_\HH,\ M_{S_H}$ & The norm of Definition~\ref{norm} on the domains $\Omega=\HH$ and $\Omega=S_H$.\\
$M^*(v)$ & The dual size \eqref{p:dual} of the field $v$ for the norm $M_\HH$.\\
$h^*q,\ q^\#$ & The pullback of a differential (Definition~\ref{pull}) and its reflection in the real axis (Lemma~\ref{reflection}).\\
}
We now bring in the norm $M$ of Chapter~\ref{ch:conformal}. It is
defined on the integrable holomorphic quadratic differentials of every
simply connected proper plane domain, in particular on $A^1(\HH)$ and
on $A^1(S_H)$ for every strip. In this section we verify that on the
half-plane it is invariant under affine pullbacks and comparable
with area, the two properties (a) and (b) of
Section~\ref{p:backsec}. So the results of
Sections~\ref{p:backsec}--\ref{p:fullsec} apply to it. We also find
its value at the differential of the second difference, which is the
constant of the comparison with the Zygmund seminorm. Of
Chapter~\ref{ch:conformal} we only use Theorem~\ref{main}. At the end
of the section we say what is left to prove.

\begin{definition}[The dual size of the norm $M$]\label{p:dualdef}
For a function $v:\R\to\R$ let\index[subject]{norm M@norm $M$!dual size|textbf}
\begin{equation}\label{p:dual}
 M^*(v)=\sup\left\{\frac{|\Theta(v)|}{M_\HH(q_\Theta)}:\
 \Theta\text{ a nonzero test}\right\}.
\end{equation}
\end{definition}
This is the dual size \eqref{p:dualsize} for the restriction of the
norm $M_\HH$ to the test differentials. By Lemma~\ref{p:qtest} the
differential $q_\Theta$ belongs to $A^1(\HH)$, and it vanishes only if
$\Theta=0$. Thus every denominator in \eqref{p:dual} is positive.

\begin{lemma}[The norm on test differentials]\label{p:squaretest}\leavevmode
\lean{mapping/Universality/TestArea,mapping/Universality/TestIsometries,mapping/Universality/SquareNorm}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item $I_\HH(q)\le M_\HH(q)\le3\,I_\HH(q)$ for every $q\in A^1(\HH)$.
\item $M_\HH(q_{\Theta\circ A_{a,b}})=M_\HH(q_\Theta)$ for every test
$\Theta$ and all real $a$ and $b\ne0$.
\item $M_\HH(q_{\Theta_0})=I_\HH(q_{\Theta_0})=\pi C_0$ for the test
$\Theta_0=\delta_{-1}-2\delta_0+\delta_1$ of the second difference.
\end{enumerate}
\end{lemma}

So $M_\HH$ has the properties (a) and (b) of
Section~\ref{p:backsec}, with the constant $c=3$. By (iii) its value
at $q_{\Theta_0}$ is the smallest which the comparison with the area
allows.

\begin{proof}
(i) This is \eqref{equiv}.

(ii) By Lemma~\ref{p:qtest}\,(iii),
$q_{\Theta\circ A_{a,b}}(w)=b^{-2}\,q_\Theta((w-a)/b)$. Suppose first
that $b>0$. Then $h(w)=(w-a)/b$ is a conformal bijection of $\HH$ with
$h'=1/b$, and the right side is the pullback $h^*q_\Theta$ of
Definition~\ref{pull}. So the conformal invariance in
Theorem~\ref{main} gives the claim. Next let $a=0$ and $b=-1$. Since
the weights and the points of a test are real,
\[
 q_{\Theta\circ A_{0,-1}}(z)=q_\Theta(-z)=\overline{q_\Theta(-\bar z)}.
\]
This is the image of $q_\Theta$ under the reflection $z\mapsto-\bar z$
of $\HH$ in the imaginary axis, with conjugation of the coefficient,
and Theorem~\ref{main} says that such a reflection is an isometry. In
detail, the rotation $z\mapsto\ii z$ maps the right half-plane
conformally onto $\HH$. In the coordinate of the right half-plane the
reflection in the imaginary axis becomes the reflection in the real
axis, and the operation above becomes $q\mapsto q^\#$. So the claim
follows from the conformal invariance and from
$M_{\Omega^\#}(q^\#)=M_\Omega(q)$ for the right half-plane $\Omega$.
Finally let $b<0$. By Lemma~\ref{p:basic}\,(i),
$A_{a,b}=A_{0,-1}A_{a,-b}$, so
$\Theta\circ A_{a,b}=(\Theta\circ A_{0,-1})\circ A_{a,-b}$, and the two
cases already treated give the claim.

(iii) By Lemma~\ref{p:square}, $q_{\Theta_0}=(G')^2$ for a univalent
map $G$ on $\HH$, and the area $I_\HH(q_{\Theta_0})=\pi C_0$ is
finite. So Theorem~\ref{main} gives
$M_\HH(q_{\Theta_0})=I_\HH(q_{\Theta_0})$.
\end{proof}

\begin{theorem}[Real dual and affine isometries]\label{p:boundary}
\lean{mapping/Universality/TestIsometries,mapping/Universality/ZygmundDual,mapping/Universality/SquareNorm}
Let $M^*$ be the dual size \eqref{p:dual}, and let $C_0$ and $C_1$ be\index[subject]{affine isometries}
the constants \eqref{p:constants}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item For every function $v:\R\to\R$ we have
$[v]_Z\le\pi C_0\,M^*(v)$, and for every $v\in Z(\R)$ we have
$M^*(v)\le2\,[v]_Z/(\pi C_1)$. Thus
\[
 \frac{[v]_Z}{\pi C_0}\le M^*(v)\le\frac{2\,[v]_Z}{\pi C_1}
 \qquad(v\in Z(\R)).
\]
\item For every function $v:\R\to\R$ and all real $a$ and $b\ne0$,
\[
 M^*(A_{a,b}v)=M^*(v),\qquad\text{where}\quad
 (A_{a,b}v)(x)=\frac{v(a+bx)}{b}.
\]
\item The real dual of $(A^1(\HH),M_\HH)$ identifies isometrically
with $Z(\R)$ modulo affine functions, equipped with $M^*$. More
precisely, every continuous real linear functional on $A^1(\HH)$ is
the continuous extension $\Gamma_v$ of the functional
$q_\Theta\mapsto\Theta(v)$ for a field $v\in Z(\R)$, the field is
unique up to an affine function, and the norm of $\Gamma_v$ is
$M^*(v)$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{p:squaretest}, the restriction of $M_\HH$ to the test
differentials satisfies the hypotheses of
Corollary~\ref{p:comparable}\,(i) and~(ii), and
$M_\HH(q_{\Theta_0})=\pi C_0$. This gives (i). Part (ii) follows from
Lemma~\ref{p:squaretest}\,(ii) and Proposition~\ref{p:reduce}. Part
(iii) is Theorem~\ref{p:fulldual} for the norm $M_\HH$. Its hypothesis
is Lemma~\ref{p:squaretest}\,(i), with $c=3$.
\end{proof}

\subsection*{What is left to prove}
The dual size $M^*$ now has two of the three properties which we asked
for in Section~\ref{p:fieldsec}. It is comparable with the Zygmund
seminorm, and the affine pullbacks are isometries for it. The third
property is that the centered pullback does not increase it. The next
proposition reduces it to an inequality for the transfer operator on
the strips.

\begin{proposition}[What is left to prove]\label{p:remains}
\lean{mapping/Universality/StripTransfer,mapping/Universality/ZygmundDual}
Let $\ell\ge2$ be a real number, and suppose that
\begin{equation}\label{p:hyp}
 M_{S_1}(\T_\ell \stripQ )\le M_{S_\ell}(\stripQ )
 \qquad\text{for every test differential }\stripQ \in\Qc(S_\ell).
\end{equation}
Then $M_\HH(q_{\Theta\circ\Pc_\ell})\le M_\HH(q_\Theta)$ for every
test $\Theta$. Moreover, for every $v\in Z(\R)$ the function
$\Pc_\ell v$ belongs to $Z(\R)$, and
\[
 M^*(\Pc_\ell v)\le M^*(v).
\]
\end{proposition}

\begin{proof}
Let $\Theta$ be a test, and let $\stripQ =\exp_\ell^*q_\Theta$, which belongs
to $\Qc(S_\ell)$. By \eqref{p:intertwine},
$\T_\ell \stripQ =\exp_1^*q_{\Theta\circ\Pc_\ell}$. The charts
$\exp_\ell:S_\ell\to\HH$ and $\exp_1:S_1\to\HH$ are conformal
bijections, and by \eqref{p:chart} the operation $\exp_H^*$ is the
pullback of Definition~\ref{pull}. So the conformal invariance in
Theorem~\ref{main} gives
\[
 M_{S_\ell}(\stripQ )=M_\HH(q_\Theta),\qquad
 M_{S_1}(\T_\ell \stripQ )=M_\HH(q_{\Theta\circ\Pc_\ell}),
\]
and \eqref{p:hyp} becomes the first assertion.

The restriction of $M_\HH$ to $\Qc(\HH)$ is a norm. So the first
assertion and Proposition~\ref{p:reduce} give
$M^*(\Pc_\ell v)\le M^*(v)$ for every function $v:\R\to\R$. Now let
$v\in Z(\R)$. By Theorem~\ref{p:boundary}\,(i),
$M^*(v)\le2\,[v]_Z/(\pi C_1)$, which is finite, and
$[\Pc_\ell v]_Z\le\pi C_0\,M^*(\Pc_\ell v)$. So $[\Pc_\ell v]_Z$ is
finite. The function $\Pc_\ell v$ is continuous by
Lemma~\ref{p:zyg}\,(iii). Hence $\Pc_\ell v\in Z(\R)$.
\end{proof}

The inequality \eqref{p:hyp} is the property (c) of
Section~\ref{p:backsec} for the norm $M$. Fields and tests on the line
no longer appear in it. It is a statement about holomorphic functions
on two strips and about an operator between them. The next chapter
proves it for every real order $\ell\ge4$, and the chapter after
it draws the conclusion for the centered pullbacks.

\begin{remark}[What a formal verification would need]\label{p:formal}
Sections~\ref{p:fieldsec}--\ref{p:backsec} use finite sums, partial
fractions, the elementary properties of the exponential function and
of the hyperbolic cotangent, and the change of variables for the map
$\exp_H$ in an area integral. Remark~\ref{p:fixed} uses the
fundamental theorem of calculus for a function with an integrable
derivative. Proposition~\ref{p:reduce} is formal.
Lemma~\ref{p:square} uses the argument principle, the open mapping
theorem and the formula for the area of the image of an injective
holomorphic map. Lemma~\ref{p:stokes} uses Green's formula
\eqref{p:green} and dominated convergence, and
Lemma~\ref{p:extension} uses differentiation of an integral with
respect to its endpoints and to a parameter. Section~\ref{p:fullsec}
uses the continuity of translations and of dilations in $L^1$,
Cauchy's theorem and formula on a half disc, Riemann sums of a
continuous function with values in $A^1(\HH)$, and the mean value
property. Section~\ref{p:normsec} is a deduction from
Theorem~\ref{main} and from the earlier sections of this chapter.
\end{remark}


\chapter{Contraction of the transfer operator at critical orders at least four}\label{ch:contraction}
\chaptermark{Contraction at orders at least four}
\stab{
\isym{S H}{S_H}\isymdef{A 1 S H}{A^1(S_H)}\isymdef{M S H}{\M(S_H)}\isym{m}{m}\isymdef{E q m}{E(q,m)}\isymdef{M q}{M(q)}\isymdef{ell 2 h}{\ell=2\halfstrip}\isym{T ell}{\T_\ell}\isymdef{k}{k}\isym{b}{b}\isymdef{theta}{\theta}\isymdef{epsilon}{\epsilon}%
$S_H,\ A^1(S_H)$ & Strip $\{t+\ii y:\ t\in\R,\ 0<y<H\}$ and the space of holomorphic functions on it which are integrable for the area.\\
$\M(S_H),\ m$ & The cone of admissible densities on the strip, from Definition~\ref{cone}, and one of its members.\\
$E(q,m),\ M(q)$ & Energy $\int|q|^2/m\dA$ of $q$ against $m$, and the norm of Definition~\ref{norm}.\\
$\ell=2\halfstrip ,\ \T_\ell$ & Real order, its half, and the transfer operator from the strip $S_\ell$ to the strip $S_1$.\\
$k,\ b,\ \theta$ & In the small-angle argument $k$ is the integer part of $\halfstrip $. The central strip has half-height $b=1+\halfstrip-k$. We use the angle $\theta=\pi b/(2\halfstrip )$.\\
$\epsilon$ & The number $\theta(4+2\sin\theta)/\cos\theta$. It bounds the logarithmic slope of a cone density on the central strip, in units of $b$.\\
}
\index[subject]{norm M@norm $M$!contraction by the transfer operator}\index[subject]{Fourier formula for the transfer operator}%

The transfer operator $\T_\ell$ of Chapter~\ref{ch:pullback} is the
transpose of the centered pullback $\Pc_\ell$, written on
differentials in logarithmic coordinates. It was defined there on the
test differentials of the strip of height $\ell$, and its values are
test differentials on the strip of height one. In this chapter we
first deduce a Fourier formula for $\T_\ell$ from
Proposition~\ref{p:period}. The formula makes sense for every
integrable holomorphic function on the strip of height $\ell$, and we
use it to extend the operator to all of them. Then we prove that
$\T_\ell$ strictly decreases the norm $M$ of
Chapter~\ref{ch:conformal} at every real order $\ell\ge4$.
For tests this is the inequality \eqref{p:hyp} left open in
Proposition~\ref{p:remains}.

There are two ways to return the mass of an incomplete layer.
When the order is large the middle of the strip is nearly flat in
the hyperbolic metric on the scale of that layer. We first give a
proof by hand in this range. It uses just the first derivative
estimate of Proposition~\ref{s:import}. At order five the same
estimate is far too large. We will then make a single cut, keep
track of the variation of the density on both sides of the cut
and verify a finite family of polynomial inequalities. The two
arguments share the Fourier formula and the exact folds.

\section{The role of the critical order}
Let $S_H$ be the horizontal strip of height $H$, as in
Lemma~\ref{strip}, and let $A^1(S_H)$ be the space of holomorphic
functions on $S_H$ which are integrable with respect to the area
$\dd A$. As in Chapter~\ref{ch:conformal}, we think of such a function
as the coefficient of a holomorphic quadratic differential, and we
call it a \emph{differential} for short.

There are two changes of notation. In Chapter~\ref{ch:pullback} the
coordinate of a strip was called $\zeta$, because the letter $z$ was
needed for the half-plane. The half-plane appears only in the last
three sections of this chapter, where its coordinate is $w$, and the
coordinate of a strip is $z$. Moreover we call its
horizontal part $t$, so that $z=t+\ii y$, whereas
Chapter~\ref{ch:conformal} writes $z=x+\ii y$. For the horizontal Fourier transform used
throughout this chapter, we write $t$ for the horizontal
variable and $\xi$ for the frequency. The letter $x$ is
thereby free, and it denotes auxiliary real variables.

Fix a real number $\ell=2\halfstrip \ge2$. Recall from
Definition~\ref{p:transfer} that the \emph{transfer operator}
$\T_\ell$ takes a test differential $\stripQ $ on $S_\ell$ to a test
differential on $S_1$, and from Proposition~\ref{p:period} what it
does. Let $\stripQ ^{\rm s}$ be the part of $\stripQ $ which is symmetric with
respect to the middle line $y=\halfstrip $. It is defined in
Section~\ref{s:transfersec}. The function $2\stripQ ^{\rm s}$ is the
restriction to $S_\ell$ of a meromorphic function of period
$\ii\ell$, whose poles are simple and lie on the real line and on its
translates by the periods. The function $\T_\ell \stripQ $ is the
restriction to $S_1$ of the meromorphic function of the same kind
which has the same poles on the real line, with the same residues, and
whose period is $2\ii$. So the transfer operator changes the period,
and nothing else. Let $U_*$ be the trace of $\stripQ ^{\rm s}$ on the middle
line. It is a real function of $t$. In
Section~\ref{s:transfersec} we deduce from this description that,
with the Fourier transform taken in the variable $t$,
\[
 \widehat{(\T_{2\halfstrip }\stripQ )(\cdot+\ii y)}(\xi)
 =2e^{(1-y)\xi}\,\frac{\sinh(\halfstrip \xi)}{\sinh\xi}\,\widehat U_*(\xi),
 \qquad 0<y<1 .
\]
This is Proposition~\ref{s:formula}. The right side makes sense for
every $\stripQ $ in $A^1(S_\ell)$, and in Definition~\ref{s:transfer} we use
it to extend $\T_\ell$ to $A^1(S_\ell)$. From there on the chapter
only uses the formula.

Which norms does $\T_\ell$ contract? We show that the norm of
Chapter~\ref{ch:conformal} is one of them for every $\ell\ge4$. Let
us recall that norm in a few lines. A \emph{density} is a member $m$ of
the cone $\M(S_H)$ of Definition~\ref{cone}. Its \emph{mass} is
$\mass(m)=\int m\dA$, and the \emph{energy} of a differential $q$
against $m$ is $E(q,m)=\int|q|^2/m\dA$. The norm $M(q)$ is the least
half-sum of the mass and of the energy. By \eqref{product} its
square is the least product,
\[
 M(q)^2=\inf_{m\in\M(S_H)}\mass(m)\,E(q,m).
\]
By Theorem~\ref{main} this is a complete norm on $A^1(S_H)$. It lies
between the area $I(q)=\int|q|\dA$ and three times the area, and it
equals the area on the squares $q=(G')^2$ of derivatives of injective
maps.

\begin{normtheorem}[Contraction from order four]\label{s:main}
\lean{mapping/Universality/MFourConcrete,mapping/Universality/CutOperator,mapping/Universality/CutSharp,mapping/Universality/FourStrip,mapping/Universality/FourPullback}
For every real $\ell\ge4$, the transfer $\T_\ell$ extends by\index[subject]{transfer operator!contraction from order four}
\eqref{s:transfereq} to a real linear operator from $A^1(S_\ell)$
to $A^1(S_1)$. For every nonzero $\stripQ\in A^1(S_\ell)$,
\[
             M_{S_1}(\T_\ell\stripQ)<M_{S_\ell}(\stripQ).
\]
The operator norm is one. Every $v\in Z(\R)$ satisfies
$\Pc_\ell v\in Z(\R)$ and $M^*(\Pc_\ell v)\le M^*(v)$.
\end{normtheorem}

The last assertion follows from Proposition~\ref{p:remains}
once we have the norm inequality. To see what one can do with
a first derivative bound, let us begin with the following
independent result.

\begin{theorem}[The small-angle argument]\label{s:smallangle}
\lean{mapping/Universality/StripTheorem,mapping/Universality/StrictStrip,mapping/Universality/FoldGap,mapping/Universality/TwoReflections}
Let $\ell=2\halfstrip>0$ be real, let $k=\lfloor \halfstrip \rfloor$ and\index[subject]{small-angle argument}
$b=1+\halfstrip -k$, and suppose that
\begin{equation}\label{s:range}
 \theta=\frac{\pi b}{2\halfstrip }\le\frac1{325},
 \qquad\text{that is,}\qquad \halfstrip \ge\frac{325\pi}2\,b .
\end{equation}
Then for every $\stripQ \in A^1(S_\ell)$ the function $\T_\ell \stripQ $ belongs to
$A^1(S_1)$ and
\[
 M_{S_1}(\T_\ell \stripQ )\le M_{S_\ell}(\stripQ ).
\]
The inequality is strict whenever $\stripQ \ne0$.
\end{theorem}

\begin{corollary}\label{s:maincor}
\lean{mapping/Universality/StripOrders,mapping/Universality/StripTheorem}
The conclusion of Theorem~\ref{s:smallangle} holds at every real order
$\ell\ge650\pi$, in particular at every $\ell\ge2043$.
\end{corollary}

\begin{proof}
Since $1\le b<2$, the inequality $\halfstrip\ge325\pi$ implies
\eqref{s:range}. For the integer bound we use Dalzell's integral.
Polynomial division
and integration give
\[
 0\le\frac{22}{7}-\pi
 =\int_0^1\frac{x^4(1-x)^4}{1+x^2}\,dx
 \le\int_0^1 x^4(1-x)^4\,dx=\frac1{630}.
\]
In particular $650\pi\le650\cdot22/7<2043$.
\end{proof}

Both sides of the inequality are finite, by Theorem~\ref{main}. The
inequality is strict for each nonzero $\stripQ $. We do not claim that the
quotient of the two sides is bounded away from one. The small-angle hypothesis belongs to
this first proof. We remove it in Section~\ref{hc:sec:fold}.

\subsection*{How the small-angle proof goes}

\emph{The outer part of the strip is folded exactly.} An identity
between hyperbolic sines, Lemma~\ref{s:fold}, shows that for a symmetric
$\stripQ $ the function $\T_{2\halfstrip }\stripQ $ is a sum of $k$ terms. The first $k-1$ are
the restrictions of $2\stripQ $ to the unit layers $j<y<j+1$ with
$0\le j\le k-2$, moved to $S_1$ by translations and reflections. The
last one is the transfer $\T_{2b}\stripQ _{\rm c}$ of the restriction
$\stripQ _{\rm c}$ of $\stripQ $ to the central strip $|y-\halfstrip |<b$. A layer and its
copy have the same mass and the same energy. The energy of a sum of
pairs is at most the sum of the energies. So everything comes down to
the central strip. We must find a density on $S_1$, with the mass that
$m$ has on the central strip, against which $\T_{2b}\stripQ _{\rm c}$ has no
more energy than $\stripQ _{\rm c}$ has against $m$. This is
Proposition~\ref{s:central}.

\emph{The densities are almost flat on the central strip.} Seen from
$S_{2\halfstrip }$, the central strip is a thin neighbourhood of the middle
line. By Proposition~\ref{slope}, which rests on Bieberbach's
inequality, the logarithm of a density of the cone has a bounded
gradient for the hyperbolic metric of $S_{2\halfstrip }$. Hence on the central
strip, measured in units of $b$, its slope is at most $\epsilon$,
which is about $4\theta$. This is Corollary~\ref{s:slow}. For a flat
density the comparison on the central strip is an exercise, as we
shall see in a moment. The whole question is whether a small slope can
do harm.

\emph{The comparison is made along a path.} The half-height $a$
decreases from $b$ to $1$. The differential $q^{[a]}$ on $S_{2a}$ is
the symmetric one with the same integrals along vertical segments as
$\stripQ _{\rm c}$. The mass which leaves the lower half through the moving
edge $y=a$ is returned to the strip. Suppose first that it is returned
to its own column. In units of $a$ the derivative of the energy
$\E(a)$ of the lower half is then
\[
 a\,\E'(a)=\sint w\,|Z|^2\dA-\sint w\,|V-U|^2\dA,
 \qquad Z=\frac q\kappa-V .
\]
Here $q$ is the differential, $U$ is its real trace on the moving
edge, $V$ is a holomorphic function which records how the differential
changes when the middle moves, $1/w$ is the trace of the density on
the moving edge, and $\kappa$ is the density divided by this trace.
The first integral measures the \dfn{mismatch} $Z$. The second measures the \dfn{oscillation} of $V$ across the strip, and it must
be paid by the first. For a flat density, $w=\kappa=1$, an integration
by parts gives
\[
 \sint|V-U|^2\dA=2\sint YC\dA,\qquad Y=-\Im q,\quad C=\Im V .
\]
Since $Y=-(\Im Z+C)$, we get
$2YC=-2C\,\Im Z-2C^2\le\tfrac12(\Im Z)^2$. So the oscillation is at
most half of the mismatch, and $\E$ increases with $a$.

\emph{Where a small slope hurts, and the way out.} When the density is
not flat, the same integration by parts leaves an error, and every
term of the error carries the logarithmic slope $d=w'/w$ of the
weight. Most terms are harmless. One is not. It contains the product
$d\,(\kappa-1)\,\Re V\cdot C$, and $\Re V$ is close to the trace $U$
itself, while the mismatch and the oscillation may both be as small as
the derivative of $U$. So a small slope multiplies a large, almost
constant trace. We avoid this by averaging the returned mass
horizontally before spreading it in height. The weight becomes
$w=1/R$, where $R$ is an average of the trace $r$ of the density on
the moving edge, and the first variation acquires an edge term
\[
 \edge=\int w\left(\frac Rr-1\right)U^2\dt .
\]
The averaging kernel is chosen so that $R-r=R''/9$. After an
integration by parts, $\edge$ is a positive multiple of
$\sint w\,|dV|^2\dA$, minus a fraction of the oscillation and small
errors. This positive term is exactly what the dangerous product
needs. Proposition~\ref{s:sign} shows that the derivative of the
energy is at least $\tfrac16-\tfrac{49}4\epsilon$ times a positive
quantity. There is a second benefit. The average $R$ is smooth, and
its second derivative is controlled by the slope alone. This is why
first-order information about the cone suffices. The density which the
path produces on $S_1$ contains the averages $R$. These are
horizontal profiles, which explains why we included the generators
of the second kind in Definition~\ref{cone}.

\emph{The strict inequality comes from the outer layers.}
Fold the first two layers of the symmetric part onto $S_1$. Along
their common edge the two coefficients are conjugates. If we lost
no energy, they would have the same argument wherever they are
nonzero. So the symmetric part would be real on $y=1$. Reflection
in $y=\halfstrip$ would then give identical traces at two distinct
heights. The Fourier formula for traces rules this out unless the
symmetric part vanishes.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \y/\col/\side in {0/sea/0,1/copper/1,5/copper/1,6/sea/0}{
 \fill[\col!13] (0,.75*\y) rectangle (5.3,.75*\y+.75);
 \draw[\col] (0,.75*\y) rectangle (5.3,.75*\y+.75);
 \node[\col] at (2.65,.75*\y+.38){Layer $\side$};
}
\fill[orchid!11] (0,1.5) rectangle (5.3,3.75);
\draw[orchid] (0,1.5) rectangle (5.3,3.75);
\draw[guide] (0,2.625)--(5.3,2.625);
\node[orchid] at (2.65,3.1){Central strip};
\node[orchid] at (2.65,2.15){height $2b$};
\foreach \y/\lab in {0/0,1/1,2/2,3.5/{\halfstrip},5/5,6/6,7/7}{
 \node[left] at (0,.75*\y){$\lab$};
}
\draw[sea,->] (5.55,.35)..controls (7.4,.35) and (7.4,2.2)..(9.5,2.2);
\draw[sea,->] (5.55,4.9)..controls (7.4,4.9) and (7.4,3.05)..(9.5,3.05);
\draw[copper,->] (5.55,1.12)..controls (7.4,1.12) and (7.4,2.44)..(9.5,2.44);
\draw[copper,->] (5.55,4.13)..controls (7.4,4.13) and (7.4,2.83)..(9.5,2.83);
\draw[orchid,->] (5.55,2.625)--(9.5,2.625);
\draw[ink,fill=ink!6] (9.6,2.1) rectangle (13.2,3.15);
\node at (11.4,2.625){$\T_{2\halfstrip}\stripQ$};
\node[boxlabel] at (11.4,3.58){Unit strip};
\node[txt,align=center] at (11.4,1.28){Add the contributions\\in the same coordinate};
\end{tikzpicture}
\caption[Unit layers and the central strip]{For illustration take
$2\halfstrip=7$, $k=3$, $b=3/2$. The two outer pairs are folded
by isometries. Only the central strip requires the moving-height
calculation. The diagram illustrates the decomposition independently
of the large-order estimate.}
\label{fig:peel}
\end{bookfigure}

\subsection*{Organization}
Section~\ref{s:conesec} lists what we take from
Chapter~\ref{ch:conformal} and adds one identity.
Section~\ref{s:transfersec} deduces the Fourier formula for the
transfer operator, extends the operator to $A^1(S_\ell)$ and proves
the fold. The slope bound on the central strip is in
Section~\ref{s:slopesec}, and the reduction to the central strip in
Section~\ref{s:reductionsec}. Sections~\ref{s:movingsec},
\ref{s:scalesec} and~\ref{s:variationsec} prove the central comparison,
and Section~\ref{s:strictsec} the strict inequality. The standard facts
of real and complex analysis used in this first proof are listed in
Remark~\ref{s:uses}. For that proof, beyond them and
Chapters~\ref{ch:conformal} and~\ref{ch:pullback}, the only
results which we quote without proof are three theorems on the Fourier
transform on the line, recalled at the beginning of
Section~\ref{s:transfersec}.

For all orders from four on, go from Lemma~\ref{s:fold} to
Section~\ref{hc:sec:fold}. Proposition~\ref{hc:cut} gives the
energy estimate at a single cut. We deduce Theorem~\ref{s:main}
there, then prove the local estimate used in that proposition.
Sections~\ref{hc:sec:cert} and~\ref{hc:sec:integer} describe the
finite sign calculation. Section~\ref{hc:sec:disk} supplies the
geometric bounds.

The last three sections prove the two properties of the norm which
involve the transfer, in the list of Section~\ref{sevensec}.
Section~\ref{s:THsec} moves the transfer to the half-plane and
states the fourth property (Theorem~\ref{s:four}).
Section~\ref{d:stepsec} writes down the density which the proof of
Theorem~\ref{s:main} constructs, as a transport of densities.
Section~\ref{s:fivesec} uses this transport to prove the fifth
property, a loss at every fold which does not depend on the order
or on the critical value (Theorem~\ref{s:five}).

\section{What we take from Chapter~\ref{ch:conformal}}\label{s:conesec}
\stab{
\isymdef{z t i y}{z=t+\ii y}\isymdef{y 0}{y_0}\isymdef{H}{H'}\isymdef{sigma S H}{\sigma_{S_H}}\isymdef{q 0}{q_0}\isymdef{q 1}{q_1}\isymdef{m 0}{m_0}\isymdef{m 1}{m_1}\isymdef{asym q 0 q 1}{\asym(q_0,q_1)}%
$z=t+\ii y$ & Complex coordinate on a strip, with horizontal coordinate $t$.\\
$y_0,\ H'$ & Lower edge and height of a layer $y_0<y<y_0+H'$ of a strip.\\
$\sigma_{S_H}$ & The function $(H/\pi)\sin(\pi y/H)$ of Lemma~\ref{strip}, the reciprocal of the hyperbolic density of $S_H$.\\
$q_0,q_1,m_0,m_1$ & Two complex numbers and two positive numbers, the values of two pairs at a point.\\
$\asym(q_0,q_1)$ & The part of the discrepancy between the two coefficients due to their arguments.\\
}
A strip is a simply connected proper plane domain, so
Chapter~\ref{ch:conformal} applies to it. We keep the notation of that
chapter. Thus $\M(\Omega)$ is the cone of Definition~\ref{cone},
and $\mass(m)$, $E_\Omega(q,m)$, $\cost_\Omega(q,m)$, $I_\Omega(q)$ and
$M_\Omega(q)$ are the mass, the energy, the cost, the area and the
norm of Section~\ref{pullsec} and Definition~\ref{norm}. A
\emph{pair} $(q,m)$ consists of a holomorphic function $q$ and of a
density $m$ on the same strip. We drop the subscript $\Omega$ when the
domain is clear.

Which properties of the cone and of the norm does the contraction
need? Only a few, and all but one of them are formal. The next
proposition collects them in the form in which we use them, on
strips. Its proof consists of references to
Chapter~\ref{ch:conformal}. A reader who wishes to verify this chapter
formally may take the proposition as the interface between
Chapter~\ref{ch:conformal} and this chapter.

\begin{proposition}[The cone and the norm on strips]\label{s:import}
\lean{mapping/Universality/StripLayers,mapping/Universality/AddingPairs,mapping/Universality/StripDensity}
Let $H>0$, let $m,m'\in\M(S_H)$ and let $q$ be a holomorphic function
on $S_H$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item \emph{Cone.} The sum $m+m'$ and every positive multiple of $m$
belong to $\M(S_H)$.
\item \emph{Layers.} Let $y_0\ge0$ and $H'>0$ with $y_0+H'\le H$, so
that the layer $y_0<y<y_0+H'$ is contained in $S_H$. Then the function
$z\mapsto m(z+\ii y_0)$ on $S_{H'}$ belongs to $\M(S_{H'})$. Its mass,
and the energy on $S_{H'}$ of the pair which it forms with
$z\mapsto q(z+\ii y_0)$, are
\[
 \int_{y_0<y<y_0+H'}m\dA\qquad\text{and}\qquad
 \int_{y_0<y<y_0+H'}\frac{|q|^2}{m}\dA .
\]
\item \emph{Reflected layers.} In the situation of \textup{(ii)}, the
function $z\mapsto m(\bar z+\ii(y_0+H'))$ on $S_{H'}$ belongs to
$\M(S_{H'})$, and the function
$z\mapsto\overline{q(\bar z+\ii(y_0+H'))}$ is holomorphic on $S_{H'}$.
The mass of the first and the energy of the pair are again the two
integrals in \textup{(ii)}.
\item \emph{Adding pairs.} If $q_0,\dots,q_n$ are holomorphic
functions and $m_0,\dots,m_n$ are positive functions on $S_H$, then at
every point
\[
 \frac{|q_0+\dots+q_n|^2}{m_0+\dots+m_n}
 \le\sum_{j=0}^n\frac{|q_j|^2}{m_j} .
\]
\item \emph{Area.} $I(q)\le\cost(q,m)$. If $q\in A^1(S_H)$, then
$I(q)\le M(q)\le3\,I(q)$.
\item \emph{Mass one.} If $q\in A^1(S_H)$, then $M(q)^2$ is the infimum
of $E(q,m)$ over the densities $m\in\M(S_H)$ of mass one.
\item \emph{Slope.} The density $m$ is of class $C^1$, and
\[
 \big|\nabla\log\big(\sigma_{S_H}^2\,m\big)\big|\le\frac4{\sigma_{S_H}},
 \qquad\sigma_{S_H}(z)=\frac H\pi\,\sin\frac{\pi y}H .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) This is the convexity of the cone, which we noted after
Definition~\ref{cone}.

(ii) The translation $z\mapsto z+\ii y_0$ maps $S_{H'}$ bijectively
onto the layer, which is contained in $S_H$, and its derivative is
one. So the pullbacks of Definition~\ref{pull} by this translation
are the two functions of the statement. The density belongs to
$\M(S_{H'})$ by \eqref{conepull}, and its mass is given by
\eqref{change}. The energy is computed by the same change of
variables, since a translation preserves the area.

(iii) By \eqref{conepull} for the inclusion, the restriction of $m$
to the layer $y_0<y<y_0+H'$ belongs to the cone of that layer. The
reflection $z\mapsto\bar z$ takes this layer onto the layer
$-y_0-H'<y<-y_0$. By Lemma~\ref{reflection}, the function
$m^\#(z)=m(\bar z)$ belongs to the cone of the second layer, the
function $q^\#(z)=\overline{q(\bar z)}$ is holomorphic there, and the
mass of $m^\#$ and the energy of $(q^\#,m^\#)$ are those of $m$ and of
$(q,m)$ on the first layer. The translation $z\mapsto z-\ii(y_0+H')$
maps $S_{H'}$ bijectively onto the second layer. Pulling back by it,
as in (ii), we obtain the two functions of the statement, because
$\overline{z-\ii(y_0+H')}=\bar z+\ii(y_0+H')$.

(iv) This is inequality \eqref{cs} for the counting measure on the
set $\{0,\dots,n\}$, at each point of the strip.

(v) At each point $m+|q|^2/m\ge2|q|$, as we noted after
Definition~\ref{norm}. Integrating we get the first assertion. The
second is \eqref{equiv}.

(vi) This is the second equality in \eqref{product}.

(vii) This is Proposition~\ref{slope}, with the value of
$\sigma_{S_H}$ from Lemma~\ref{strip}.
\end{proof}

Only (vii) uses the geometry of the generators, through Bieberbach's
inequality. We can dispense both with the optimal density of
Section~\ref{optsec} and with the cuts of Section~\ref{cutsec}. On a strip the
conformal maps behind (v) and (vii) are the explicit ones of
Lemma~\ref{strip}, so the Riemann mapping theorem is not needed for
this chapter.

How much energy do we lose when we add two pairs? The answer depends
on the densities. Part of the loss, however, comes from cancellation
of the two coefficients. To measure it we put
\begin{equation}\label{s:phase}
 \asym(q_0,q_1)=
 \sqrt{(|q_0|+|q_1|)^2-|q_0+q_1|^2}.
\end{equation}
It vanishes exactly when one coefficient is zero or the two have
the same argument. We will use it twice, first for reflection in
the middle line and then for the first two folds.

\begin{lemma}[The loss in adding two pairs]\label{s:add}
\lean{mapping/Universality/PairPrice,mapping/Universality/TriangleLoss,mapping/Universality/PairLoss}
For complex $q_0,q_1$ and positive $m_0,m_1$ we have
\begin{equation}\label{s:addeq}
\begin{aligned}
 \frac{|q_0|^2}{m_0}+\frac{|q_1|^2}{m_1}
 -\frac{|q_0+q_1|^2}{m_0+m_1}
 &=\frac{m_0m_1}{m_0+m_1}\left|\frac{q_0}{m_0}-\frac{q_1}{m_1}\right|^2\\
 &=\frac{\asym(q_0,q_1)^2}{m_0+m_1}
 +\frac{m_0m_1}{m_0+m_1}
 \left(\frac{|q_0|}{m_0}-\frac{|q_1|}{m_1}\right)^2 .
\end{aligned}
\end{equation}
In particular, if the two pairs on a strip have finite energies and
$\mass(m_0)+\mass(m_1)\le1$, then
\begin{equation}\label{s:phaseloss}
 E(q_0+q_1,m_0+m_1)+\left(\int\asym(q_0,q_1)\dA\right)^2
 \le E(q_0,m_0)+E(q_1,m_1).
\end{equation}
\end{lemma}

\begin{proof}
Multiply by $m_0+m_1$ and expand to get the first equality. Apply
that equality to $|q_0|,|q_1|$ and use \eqref{s:phase} to get the
second. Now Cauchy--Schwarz gives
\[
 \left(\int\asym(q_0,q_1)\dA\right)^2
 \le\int(m_0+m_1)\dA\cdot\int\frac{\asym(q_0,q_1)^2}{m_0+m_1}\dA .
\]
The first factor is at most one. Integrate \eqref{s:addeq} and
drop its last square.
\end{proof}

\section{Traces and the transfer operator}\label{s:transfersec}
\stab{
\isymdef{g}{\protect\widehat g}\isym{R H}{\Rf_H}\isymdef{Q s}{\stripQ ^{\rm s}}\isym{asym Q}{\asym_\stripQ}\isymdef{U}{U_*}\isym{Theta}{\Theta}\isym{Phi H}{\Phi_H}\isymdef{q j}{q_j}\isymdef{Q c}{\stripQ _{\rm c}}%
$\widehat g$ & Fourier transform $\int_\R g(t)e^{-\ii t\xi}\dt$ of an integrable function $g$ on the line at horizontal frequency $\xi$.\\
$\Rf_H,\ \stripQ ^{\rm s}$ & Reflection of $S_H$ in its middle line, acting on functions, and the symmetric part $\tfrac12(\stripQ +\Rf_H\stripQ )$.\\
$\asym_\stripQ$ & The discrepancy \eqref{s:phase} between $\stripQ$ and its reflection.\\
$U_*$ & Trace of a symmetric differential on the middle line.\\
$\Theta,\ \Phi_H$ & A test and the periodic function \eqref{p:Phi} attached to it, from Chapter~\ref{ch:pullback}. They only occur in Proposition~\ref{s:formula}.\\
$q_j,\ \stripQ _{\rm c}$ & Copy on $S_1$ of the $j$-th unit layer of a symmetric differential, and its central part on $S_{2b}$.\\
}
\subsection*{The Fourier transform}
For $g\in L^1(\R)$ we write $\widehat g(\xi)=\rint g(t)e^{-\ii
t\xi}\dt$. It is a continuous function with
$|\widehat g(\xi)|\le\rint|g|\dt$, and
$\widehat{\overline g}(\xi)=\overline{\widehat g(-\xi)}$. We use three
standard theorems \cite[Chapter~9]{rudin}.
\begin{enumerate}[label=\textup{(F\arabic*)},itemsep=1pt,topsep=2pt]
\item \emph{Inversion.} If $g\in L^1(\R)$ is continuous and
$\widehat g\in L^1(\R)$, then
$g(t)=\four\widehat g(\xi)e^{\ii t\xi}\dxi$ for every $t$.
\item \emph{Uniqueness.} If $\Upsilon\in L^1(\R)$ is continuous and
$\rint\Upsilon(\xi)e^{\ii t\xi}\dxi=0$ for every $t$, then
$\Upsilon=0$.
\item \emph{Plancherel.} If $\Upsilon\in L^1(\R)\cap L^2(\R)$ and
$g(t)=\four\Upsilon(\xi)e^{\ii t\xi}\dxi$, then
$\rint|g|^2\dt=\four|\Upsilon|^2\dxi$.
\end{enumerate}

\subsection*{Traces on horizontal lines}\index[subject]{quadratic differential!traces on horizontal lines}
A differential on a strip is only integrable for the area. The next
lemma says that its restrictions to horizontal lines are nevertheless
integrable, and that their Fourier transforms are related in the way
one expects from Cauchy's theorem.

\begin{lemma}[Traces]\label{s:traces}
\lean{mapping/Universality/DiskMean,mapping/Universality/TraceWindow,mapping/Universality/StripTraces,mapping/Universality/HorizontalContour,mapping/Universality/TraceFourier}
Let $\stripQ \in A^1(S_H)$ and $0<\delta<H/2$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item For $\delta\le y\le H-\delta$,
\[
 \sup_{t\in\R}|\stripQ (t+\ii y)|\le\frac{I(\stripQ )}{\pi\delta^2},\qquad
 \rint|\stripQ (t+\ii y)|\dt\le\frac{2\,I(\stripQ )}{\pi\delta},
\]
and $\sup\{|\stripQ (t+\ii y)|:\ \delta\le y\le H-\delta\}$ tends to zero as
$|t|\to\infty$.
\item For each $\xi\in\R$ the number
$e^{y\xi}\,\widehat{\stripQ (\cdot+\ii y)}(\xi)$ does not depend on
$y\in(0,H)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $z=t+\ii y$ with $\delta\le y\le H-\delta$. The disc
$D(z,\delta)$ of radius $\delta$ about $z$ lies in $S_H$, and the mean
value property of holomorphic functions gives
\[
 |\stripQ (z)|\le\frac1{\pi\delta^2}\int_{D(z,\delta)}|\stripQ |\dA .
\]
The right side is at most $I(\stripQ )/(\pi\delta^2)$. It is also at most
$1/(\pi\delta^2)$ times the integral of $|\stripQ |$ over the part of $S_H$
where the real part differs from $t$ by less than $\delta$, and this
integral tends to zero as $|t|\to\infty$ because $\stripQ $ is integrable.
Finally integrate the inequality in $t$. A point of $S_H$ belongs to
$D(t+\ii y,\delta)$ for $t$ in a set of length at most $2\delta$. By
Tonelli's theorem the integral of the right side is at most
$2\delta\,I(\stripQ )/(\pi\delta^2)$.

(ii) Fix $\xi$ and $0<y_1<y_2<H$, and choose $\delta$ with
$\delta\le y_1$ and $y_2\le H-\delta$. Apply Cauchy's theorem to the
holomorphic function $\stripQ (z)e^{-\ii z\xi}$ on the rectangle with corners
$\pm T+\ii y_1$ and $\pm T+\ii y_2$. On the horizontal line of height
$y$ this function is $e^{y\xi}\,\stripQ (t+\ii y)e^{-\ii t\xi}$. The integrals
over the two vertical sides are at most
$(y_2-y_1)e^{H|\xi|}\sup\{|\stripQ (\pm T+\ii y)|:\ y_1\le y\le y_2\}$, which
tends to zero as $T\to\infty$ by (i). In the limit the integrals over
the two horizontal sides agree, which is the assertion.
\end{proof}

\subsection*{Reflections and symmetric differentials}\index[subject]{reflection!symmetric differentials}
For a function $\stripQ $ on $S_H$ let $\Rf_H\stripQ $ be its reflection
\eqref{p:Rf},
\[
 (\Rf_H\stripQ )(z)=\overline{\stripQ (\bar z+\ii H)} .
\]
The map $z\mapsto\bar z+\ii H$ is the reflection of $S_H$ in its middle
line $y=H/2$. The conjugation makes $\Rf_H\stripQ $ holomorphic when $\stripQ $ is,
and $\Rf_H$ is an additive involution of $A^1(S_H)$. On a density,
which is real, the conjugation does nothing. This is the operation of
Proposition~\ref{s:import}\,(iii) for the whole strip, that is, for
$y_0=0$ and $H'=H$. We say that $\stripQ $, or a density $m$, is
\emph{symmetric} if it is fixed by $\Rf_H$, and we call
$\stripQ ^{\rm s}=\tfrac12(\stripQ +\Rf_H\stripQ )$ the \emph{symmetric part} of $\stripQ $. A
symmetric differential is real on the middle line.

We write $\asym_\stripQ=\asym(\stripQ,\Rf_H\stripQ)$ for the
asymmetry of $\stripQ$ on $S_H$. Chapter~\ref{ch:reflection} uses it
as a function, at each point of the strip, and integrates it only
at the end.

\begin{lemma}[Symmetrization]\label{s:sym}
\lean{mapping/Universality/StripSymmetry,mapping/Universality/DefectEnergy}
Let $\stripQ\in A^1(S_H)$ and $m\in\M(S_H)$. Then
$m^{\rm s}=\tfrac12(m+\Rf_Hm)$ is a symmetric member of $\M(S_H)$
with the mass of $m$, and
\begin{equation}\label{s:symsave}
 E(\stripQ^{\rm s},m^{\rm s})
 +\frac14\int_{S_H}\frac{\asym_\stripQ^2}{m^{\rm s}}\dA
 \le E(\stripQ,m).
\end{equation}
\end{lemma}

\begin{proof}
Reflection preserves mass and energy by Proposition~\ref{s:import}\,(iii),
and the cone is convex by (i). Apply \eqref{s:addeq} to
$(\stripQ,m)$ and $(\Rf_H\stripQ,\Rf_Hm)$, drop the last square,
integrate and divide by two. The factor $1/4$ comes from this
division and from $m+\Rf_Hm=2m^{\rm s}$.
\end{proof}

\begin{corollary}[Symmetric differentials]\label{s:symrep}
\lean{mapping/Universality/AngularFourier,mapping/Universality/TraceDecay,mapping/Universality/TraceRecovery}
Let $\halfstrip >0$, let $\stripQ \in A^1(S_{2\halfstrip })$ be symmetric and let
$U_*(t)=\stripQ (t+\ii \halfstrip )$ be its trace on the middle line. Then $U_*$ is
real and integrable, and for $0<\delta<\halfstrip $,
\begin{equation}\label{s:decay}
 |\widehat U_*(\xi)|\le\frac{2\,I(\stripQ )}{\pi\delta}\,e^{-(\halfstrip -\delta)|\xi|}
 \qquad(\xi\in\R).
\end{equation}
Moreover
\begin{equation}\label{s:rep}
 \stripQ (z)=\four\widehat U_*(\xi)\,e^{\halfstrip \xi}\,e^{\ii z\xi}\dxi
 \qquad(z\in S_{2\halfstrip }).
\end{equation}
In particular $\stripQ =0$ if $\widehat U_*=0$.
\end{corollary}

\begin{proof}
By Lemma~\ref{s:traces}\,(ii), for $0<y<2\halfstrip $,
\[
 \widehat{\stripQ (\cdot+\ii y)}(\xi)=e^{(\halfstrip -y)\xi}\,\widehat U_*(\xi).
\]
For $\xi\ge0$ take $y=\delta$, and for $\xi\le0$ take $y=2\halfstrip -\delta$.
In both cases $e^{(\halfstrip -y)\xi}=e^{(\halfstrip -\delta)|\xi|}$, and the left side is
at most $2I(\stripQ )/(\pi\delta)$ by Lemma~\ref{s:traces}\,(i). This is
\eqref{s:decay}. Now fix $y\in(0,2\halfstrip )$ and choose
$\delta<\min(y,2\halfstrip -y)$. Then $|\halfstrip -y|<\halfstrip -\delta$, so by \eqref{s:decay} the
function $\widehat{\stripQ (\cdot+\ii y)}$ is integrable. The inversion
theorem (F1) gives \eqref{s:rep}, because
$e^{(\halfstrip -y)\xi}e^{\ii t\xi}=e^{\halfstrip \xi}e^{\ii z\xi}$ for $z=t+\ii y$.
\end{proof}

\subsection*{The transfer operator}
We shall use the following elementary bound. For $0<a\le b$ and real
$\xi$,
\begin{equation}\label{s:sinh}
 0<\frac{\sinh(b\xi)}{\sinh(a\xi)}\le\frac ba\,e^{(b-a)|\xi|} ,
\end{equation}
where the quotient is $b/a$ at $\xi=0$. Indeed, the quotient is even,
and for $\xi>0$ it equals
$e^{(b-a)\xi}(1-e^{-2b\xi})/(1-e^{-2a\xi})$. The function
$x\mapsto1-e^{-x}$ is concave and vanishes at zero, so
$1-e^{-2b\xi}\le(b/a)(1-e^{-2a\xi})$.

\begin{proposition}[The Fourier formula for the transfer operator]\label{s:formula}
\lean{mapping/Universality/PeriodLines,mapping/Universality/CancelPoles,mapping/Universality/ProfileJump,mapping/Universality/ProfileCenter,mapping/Universality/SinhQuotient,mapping/Universality/ProfileMultiplier,mapping/Universality/StripInput,mapping/Universality/TransferFormula}
Let $\ell=2\halfstrip \ge2$, let $\stripQ \in\Qc(S_\ell)$ be a test differential, and\index[subject]{transfer operator!Fourier formula}
let $U_*$ be the trace on the middle line of its symmetric part
$\stripQ ^{\rm s}$. Then the function $\T_\ell \stripQ $ of
Definition~\ref{p:transfer} is given by
\begin{equation}\label{s:transfereq}
 (\T_{2\halfstrip }\stripQ )(z)=\four2\,\frac{\sinh(\halfstrip \xi)}{\sinh\xi}\,
 \widehat U_*(\xi)\,e^{\xi}e^{\ii z\xi}\dxi\qquad(z\in S_1).
\end{equation}
\end{proposition}

The proof is a computation of residues. By
Proposition~\ref{p:period}, both $2\stripQ ^{\rm s}$ and $\T_\ell \stripQ $ are
restrictions of periodic functions which have the same poles on the
real line. Let us integrate such a function against $e^{-\ii z\xi}$
around one period. The two horizontal sides give the Fourier transform
of its trace, up to exponential factors which depend on the period.
The poles give a sum which does not know the period.

\begin{proof}
Write $\stripQ =\exp_\ell^*q_\Theta$ for a test $\Theta$, and let $\Phi_H$,
for $H>0$, be the functions \eqref{p:Phi} attached to $\Theta$ and to
$\ell$. By Lemma~\ref{p:mirror} the function $\Rf_\ell \stripQ $ is again a
test differential, and $2\stripQ ^{\rm s}=\stripQ +\Rf_\ell \stripQ $ by the definition of
the symmetric part. So Proposition~\ref{p:period} says that
\[
 2\,\stripQ ^{\rm s}=\Phi_\ell\quad\text{on }S_\ell,\qquad
 \T_\ell \stripQ =\Phi_2\quad\text{on }S_1 .
\]
In what follows $H$ is one of the two numbers $\ell$ and $2$.

\emph{The function $\Phi_H$ on the strip $S_H$.} By
Proposition~\ref{p:period}\,(i) the poles of $\Phi_H$ lie on the
lines $y=kH$ with $k$ an integer. So $\Phi_H$ is holomorphic on $S_H$.
It is symmetric there, because the period $\ii H$ and the real
symmetry give
$\overline{\Phi_H(\bar z+\ii H)}=\overline{\Phi_H(\bar z)}=\Phi_H(z)$.
It is integrable on $S_H$. Indeed, by \eqref{p:Phidecay} there is a
number $T_0$ such that $|\Phi_H(z)|\,e^{2\pi|t|/H}$ is bounded on the
set of all $z=t+\ii y$ with $|t|\ge T_0$. So $\Phi_H$ is integrable on
the part of $S_H$ where $|t|\ge T_0$. By
Proposition~\ref{p:period}\,(i) the poles of $\Phi_H$ in the closed
strip $0\le y\le H$ are the points $\tau$ and $\tau+\ii H$, where
$\tau$ runs over the real poles. There are finitely many of them, they
are simple, and the residue is $\operatorname{Res}(\Phi_H,\tau)$ at
both points. If we subtract from $\Phi_H$ the principal parts
$\operatorname{Res}(\Phi_H,\tau)/(z-\tau)$ and
$\operatorname{Res}(\Phi_H,\tau)/(z-\tau-\ii H)$ for all these
$\tau$, the difference is continuous on the closed rectangle
$|t|\le T_0$, $0\le y\le H$, hence bounded there. And the functions
$1/|z-\tau|$ and $1/|z-\tau-\ii H|$ are integrable for the area on
bounded sets. So $\Phi_H$ is also integrable on the part of $S_H$
where $|t|\le T_0$.
So the restriction of $\Phi_H$ to $S_H$ is a symmetric
element of $A^1(S_H)$. Let
\[
 U_H(t)=\Phi_H\big(t+\tfrac12\ii H\big)
\]
be its trace on the middle line. By Corollary~\ref{s:symrep}, with
$H/2$ in the role of $\halfstrip $, the function $U_H$ is real and integrable.

\emph{The transform of the trace.} We claim that for every real
$\xi$
\begin{equation}\label{s:residues}
 \sinh\Big(\frac{H\xi}2\Big)\,\widehat{U_H}(\xi)
 =-\pi\ii\sum_{\tau}\operatorname{Res}(\Phi_H,\tau)\,e^{-\ii\tau\xi},
\end{equation}
where $\tau$ runs over the real poles of $\Phi_H$. To see this, fix
$\xi$ and $T\ge T_0$, and consider the rectangle with corners
$\pm T\pm\tfrac12\ii H$. The poles of $\Phi_H$ lie on the lines
$y=kH$, and there is no pole with $|t|\ge T_0$, since $\Phi_H$ is
bounded there. So no pole lies on the boundary of the rectangle, and
the poles inside it are exactly the real poles. The function
$\Phi_H(z)-\sum_\tau\operatorname{Res}(\Phi_H,\tau)/(z-\tau)$ is
therefore holomorphic on a neighbourhood of the closed rectangle. We
apply Cauchy's theorem to the product of this function with
$e^{-\ii z\xi}$, and Cauchy's formula to the entire function
$e^{-\ii z\xi}$ at the points $\tau$. The result is that the integral
of $\Phi_H(z)\,e^{-\ii z\xi}$ over the boundary of the rectangle, in
the positive sense, equals
\[
 2\pi\ii\sum_\tau\operatorname{Res}(\Phi_H,\tau)\,e^{-\ii\tau\xi}.
\]
Now let $T\to\infty$. On the two vertical sides $\Phi_H$ is at most
a constant times $e^{-2\pi T/H}$, by \eqref{p:Phidecay}, and
$|e^{-\ii z\xi}|\le e^{H|\xi|/2}$. So their contribution tends to
zero. On the upper side $z=t+\tfrac12\ii
H$ and the integrand is $U_H(t)\,e^{-\ii t\xi}\,e^{H\xi/2}$. This side
is traversed from right to left. On the lower side
$z=t-\tfrac12\ii H$ and the integrand is
$\Phi_H(t-\tfrac12\ii H)\,e^{-\ii t\xi}\,e^{-H\xi/2}$, where
$\Phi_H(t-\tfrac12\ii H)=U_H(t)$ by the period $\ii H$. This side is
traversed from left to right. In the limit we obtain
\[
 \big(e^{-H\xi/2}-e^{H\xi/2}\big)\,\widehat{U_H}(\xi)
 =2\pi\ii\sum_\tau\operatorname{Res}(\Phi_H,\tau)\,e^{-\ii\tau\xi},
\]
which is \eqref{s:residues}.

\emph{The two periods compared.} By Proposition~\ref{p:period}\,(i)
the functions $\Phi_\ell$ and $\Phi_2$ have the same real poles, with
the same residues. So the right side of \eqref{s:residues} is the same
for $H=\ell$ and for $H=2$. Since $U_\ell=2\,U_*$ and $\ell/2=\halfstrip $, this
gives $\sinh(\xi)\,\widehat{U_2}(\xi)=2\sinh(\halfstrip \xi)\,\widehat U_*(\xi)$.
Hence
\[
 \widehat{U_2}(\xi)=2\,\frac{\sinh(\halfstrip \xi)}{\sinh\xi}\,\widehat U_*(\xi)
\]
for $\xi\ne0$, and also for $\xi=0$, because both sides are continuous
functions of $\xi$. Finally we apply \eqref{s:rep} to the symmetric
differential $\Phi_2$ on $S_2$, that is, with $\halfstrip =1$. For $z\in S_2$,
\[
 \Phi_2(z)=\four\widehat{U_2}(\xi)\,e^{\xi}e^{\ii z\xi}\dxi .
\]
On $S_1$ the left side is $\T_\ell \stripQ $, and the right side is the right
side of \eqref{s:transfereq}.
\end{proof}

The right side of \eqref{s:transfereq} only involves the trace $U_*$,
and we shall see in a moment that it makes sense for every integrable
differential on $S_\ell$. We use it to extend the transfer operator.

\begin{definition}[Transfer operator on $A^1(S_\ell)$]\label{s:transfer}
Let $\ell=2\halfstrip \ge2$ and $\stripQ \in A^1(S_\ell)$, and let $U_*$ be the trace\index[subject]{transfer operator!on strips|textbf}
on the middle line of the symmetric part $\stripQ ^{\rm s}$. The function
$\T_\ell \stripQ $ on $S_1$ is defined by formula \eqref{s:transfereq}.
\end{definition}

By Proposition~\ref{s:formula} this agrees with
Definition~\ref{p:transfer} when $\stripQ $ is a test differential.
Let us check that this makes sense. For $z=t+\ii y$ we have
$|e^{\xi}e^{\ii z\xi}|=e^{(1-y)\xi}$. Let $0<\delta<y<1$. By
\eqref{s:sinh} and \eqref{s:decay} the integrand is at most a constant
times $e^{-(y-\delta)\xi}$ for $\xi\ge0$ and
$e^{-(1-\delta)|\xi|}$ for $\xi\le0$. So the integral converges
absolutely, uniformly for $y\ge2\delta$, and $\T_\ell \stripQ $ is a
holomorphic function on $S_1$. Formula \eqref{s:transfereq} says that
the function $(\T_{2\halfstrip }\stripQ )(\cdot+\ii y)$ is the inverse Fourier
transform of $2e^{(1-y)\xi}\sinh(\halfstrip \xi)\,\widehat U_*(\xi)/\sinh\xi$.
This is the formula of the introduction. By definition
$\T_\ell \stripQ =\T_\ell \stripQ ^{\rm s}$. We do not claim at this point that
$\T_\ell \stripQ $ is integrable. Under the hypothesis of
Theorem~\ref{s:smallangle} this is part of its conclusion, and we prove it in
Corollary~\ref{s:nonexp}.

\begin{remark}[The extension is the natural one]\label{s:unique}
The estimate which we just made shows a little more. The constant in
it is a multiple of $I(\stripQ ^{\rm s})$, and $I(\stripQ ^{\rm s})\le I(\stripQ )$ because
the reflection preserves the area. So for each $z\in S_1$ the number
$|(\T_\ell \stripQ )(z)|$ is at most a constant times $I(\stripQ )$, where the
constant depends on $\halfstrip $ and on $z$ but not on $\stripQ $. Thus
$\stripQ \mapsto(\T_\ell \stripQ )(z)$ is a real linear functional on $A^1(S_\ell)$
which is continuous for the area. On the other hand the test
differentials $\Qc(S_\ell)$ are dense in $A^1(S_\ell)$ over the reals.
This is Lemma~\ref{p:density}, transported by the bijection
$\exp_\ell^*$ of Section~\ref{p:logsec}, which preserves the area.
Hence Definition~\ref{s:transfer} is the only extension of the
operator of Definition~\ref{p:transfer} to $A^1(S_\ell)$ which is real
linear and continuous in this sense. We shall not use this remark.
\end{remark}

For $\halfstrip =1$ the quotient of hyperbolic sines is one, and \eqref{s:rep}
gives
\begin{equation}\label{s:ordertwo}
 \T_2\stripQ =2\,\stripQ ^{\rm s}|_{S_1} .
\end{equation}
The next lemma is the mechanism behind the whole reduction. It peels
one unit layer off each side of the strip.

\begin{lemma}[One fold]\label{s:fold}
\lean{mapping/Universality/SinhGrowth,mapping/Universality/StripAverage,mapping/Universality/TransferDecay,mapping/Universality/SynthesisBound,mapping/Universality/SynthesisHol,mapping/Universality/WaveReflection,mapping/Universality/FoldMultiplier,mapping/Universality/OneFold}
Let $H\ge2$ and $\stripQ \in A^1(S_{H+2})$, and write $\stripQ (\cdot+\ii)$ for the
function $z\mapsto \stripQ (z+\ii)$ on $S_H$. Then, on $S_1$,
\[
 \T_{H+2}\stripQ =(\stripQ +\Rf_{H+2}\stripQ )|_{S_1}
 +\Rf_1\big[\T_H\big(\stripQ (\cdot+\ii)\big)\big].
\]
\end{lemma}

\begin{proof}
The symmetric part of $\stripQ (\cdot+\ii)$ on $S_H$ is
$\stripQ ^{\rm s}(\cdot+\ii)$, because
\[
 \Rf_H\big[\stripQ (\cdot+\ii)\big](z)=\overline{\stripQ (\bar z+\ii H+\ii)}
 =(\Rf_{H+2}\stripQ )(z+\ii).
\]
So both sides of the identity only depend on $\stripQ ^{\rm s}$, and we may
assume that $\stripQ $ is symmetric. Then $\stripQ (\cdot+\ii)$ is symmetric on
$S_H$, and the two have the same trace $U_*(t)=\stripQ (t+\ii(H/2+1))$ on
their middle lines. Put
\[
 s(\xi)=2\,\frac{\sinh(H\xi/2)}{\sinh\xi}\,\widehat U_*(\xi),
 \qquad\text{so that}\qquad
 \T_H\big(\stripQ (\cdot+\ii)\big)(z)=\four s(\xi)\,e^{\xi}e^{\ii z\xi}\dxi .
\]
Since $U_*$ is real, $\overline{s(\xi)}=s(-\xi)$. For $z\in S_1$ we
have $\overline{e^{\xi}e^{\ii(\bar z+\ii)\xi}}=e^{-\ii z\xi}$. Hence,
changing $\xi$ into $-\xi$,
\[
 \Rf_1\big[\T_H\big(\stripQ (\cdot+\ii)\big)\big](z)
 =\four\overline{s(\xi)}\,e^{-\ii z\xi}\dxi
 =\four s(\xi)\,e^{\ii z\xi}\dxi .
\]
By \eqref{s:rep} with $\halfstrip =H/2+1$,
\[
 (\stripQ +\Rf_{H+2}\stripQ )(z)=2\stripQ (z)
 =\four2\,\widehat U_*(\xi)\,e^{(H/2+1)\xi}e^{\ii z\xi}\dxi .
\]
Comparing with \eqref{s:transfereq} for $\halfstrip =H/2+1$, we see that the lemma
follows from the identity
\[
 e^{\xi}\,\frac{\sinh((H/2+1)\xi)}{\sinh\xi}
 =e^{(H/2+1)\xi}+\frac{\sinh(H\xi/2)}{\sinh\xi} .
\]
To verify it, multiply by $2\sinh\xi$ and put $x=H\xi/2$. The left
side becomes $e^{x+2\xi}-e^{-x}$, and the right side becomes
$(e^{x+2\xi}-e^{x})+(e^{x}-e^{-x})$.
\end{proof}

\begin{corollary}[Folding down to the central strip]\label{s:folds}
\lean{mapping/Universality/CentralStrip,mapping/Universality/FoldLayers,mapping/Universality/CentralFolds}
Let $\halfstrip \ge1$, let $k$ be an integer with $1\le k\le \halfstrip $, and let
$b=1+\halfstrip -k$, so that $b\ge1$. Let $\stripQ \in A^1(S_{2\halfstrip })$ be symmetric. For
$0\le j\le k-2$ and $z\in S_1$ put
\[
 q_j(z)=2\,\stripQ (z+\ii j)\quad\text{if $j$ is even},\qquad
 q_j(z)=2\,\overline{\stripQ (\bar z+\ii(j+1))}\quad\text{if $j$ is odd},
\]
and let $\stripQ _{\rm c}(z)=\stripQ (z+\ii(k-1))$ for $z\in S_{2b}$. Then
$\stripQ _{\rm c}$ is a symmetric element of $A^1(S_{2b})$ with the same
trace $U_*$ on its middle line as $\stripQ $, and
\[
 \T_{2\halfstrip }\stripQ =\sum_{j=0}^{k-2}q_j+\Rf_1^{\,k-1}\,\T_{2b}\stripQ _{\rm c} .
\]
\end{corollary}

\begin{proof}
For $0\le j\le k-1$ let $\stripQ ^{(j)}(z)=\stripQ (z+\ii j)$ on $S_{2\halfstrip -2j}$. This
strip has the same middle line as $S_{2\halfstrip }$, moved down by $j$, so
$\stripQ ^{(j)}$ is symmetric and has the trace $U_*$ on its middle line.
Moreover $\stripQ ^{(k-1)}=\stripQ _{\rm c}$, since $2\halfstrip -2(k-1)=2b$. For
$j\le k-2$ we have $2\halfstrip -2j-2\ge2b\ge2$, and Lemma~\ref{s:fold} gives
\[
 \T_{2\halfstrip -2j}\stripQ ^{(j)}=2\,\stripQ ^{(j)}|_{S_1}
 +\Rf_1\big[\T_{2\halfstrip -2j-2}\stripQ ^{(j+1)}\big].
\]
Since $\Rf_1$ is additive and $\Rf_1^2$ is the identity, induction on
$j$ gives
\[
 \T_{2\halfstrip }\stripQ =\sum_{j=0}^{k-2}\Rf_1^{\,j}\big[2\,\stripQ ^{(j)}|_{S_1}\big]
 +\Rf_1^{\,k-1}\,\T_{2b}\stripQ _{\rm c} .
\]
The $j$-th term is $q_j$. For odd $j$ this is the formula
$\Rf_1[2\stripQ ^{(j)}|_{S_1}](z)=2\,\overline{\stripQ (\bar z+\ii+\ii j)}$.
\end{proof}

\section{The slope of a cone density on the central strip}\label{s:slopesec}\index[subject]{admissible density!slope on a strip}
\stab{
\isym{sigma}{\sigma}\isym{theta}{\theta}\isym{epsilon}{\epsilon}%
$\sigma$ & Short for $\sigma_{S_{2\halfstrip }}$, the function $(2\halfstrip /\pi)\sin(\pi y/(2\halfstrip ))$ on $S_{2\halfstrip }$.\\
$\theta,\ \epsilon$ & The angle $\pi b/(2\halfstrip )$ and the number $\theta(4+2\sin\theta)/\cos\theta$.\\
}
What does the cone know about its densities to first order?
By Proposition~\ref{s:import}\,(vii) the norm of the gradient of
$\log(\sigma_{S_H}^2m)$ is at most $4/\sigma_{S_H}$. In
Chapter~\ref{ch:conformal} this came from Bieberbach's inequality for
the second coefficient of a univalent function,
Lemma~\ref{coef}\,(i). Near the middle line of a tall strip the
function $\sigma_{S_H}$ is large and almost constant. So there the
bound says that $\log m$ itself has a small Euclidean gradient. The
next corollary makes this quantitative on the central strip.

\begin{corollary}[Cone densities vary slowly]\label{s:slow}
\lean{mapping/Universality/BandAngle,mapping/Universality/BandScale,mapping/Universality/SlowDensity}
Let $0<b<\halfstrip $ and put
\begin{equation}\label{s:eps}
 \theta=\frac{\pi b}{2\halfstrip },\qquad
 \epsilon=\theta\,\frac{4+2\sin\theta}{\cos\theta} .
\end{equation}
Let $m\in\M(S_{2\halfstrip })$. Then for all $z,z'$ in the closed strip
$|y-\halfstrip |\le b$,
\begin{equation}\label{s:sloweq}
 m(z')\le e^{(\epsilon/b)\,|z-z'|}\,m(z).
\end{equation}
If $\theta\le1/325$, then $\epsilon\le1/80$.
\end{corollary}

\begin{proof}
Write $\sigma$ for $\sigma_{S_{2\halfstrip }}$. It only depends on $y$, and its
gradient has modulus $|\cos(\pi y/(2\halfstrip ))|$. Note that $\theta<\pi/2$.
On the strip $|y-\halfstrip |\le b$ we therefore have
\[
 \sigma=\frac{2\halfstrip }\pi\cos\frac{\pi(y-\halfstrip )}{2\halfstrip }\ge\frac{2\halfstrip }\pi\cos\theta
 =\frac{b\cos\theta}{\theta},\qquad
 |\nabla\sigma|=\left|\sin\frac{\pi(y-\halfstrip )}{2\halfstrip }\right|\le\sin\theta .
\]
By Proposition~\ref{s:import}\,(vii) the density $m$ is of class $C^1$,
and on that strip
\[
 |\nabla\log m|\le\big|\nabla\log(\sigma^2m)\big|
 +\frac{2\,|\nabla\sigma|}{\sigma}
 \le\frac{4+2\,|\nabla\sigma|}{\sigma}\le\frac\epsilon b .
\]
The strip is convex. Integrating along the segment from $z$ to $z'$ we
get \eqref{s:sloweq}. For the last assertion, $\theta\le1/325$ gives
$\sin\theta\le1/325$ and $\cos\theta\ge1-\theta^2/2\ge999/1000$, so
$\epsilon\le(4+2/325)/(325\cdot999/1000)<1/80$.
\end{proof}

\begin{remark}[What is used from the geometry of the cone]\label{s:only}
Corollary~\ref{s:slow} is the only property of the generators which
enters the proof of Theorem~\ref{s:smallangle}, apart from the other items of
Proposition~\ref{s:import} and from the fact that the profiles which we
add in Section~\ref{s:movingsec} satisfy \eqref{profile}. The
constant $4$ of Bieberbach's inequality, Lemma~\ref{coef}\,(i),
only affects the value of $\epsilon$, and therefore the range
\eqref{s:range}. If that constant were $c$, then $\epsilon$ would be
$\theta(c+2\sin\theta)/\cos\theta$. The same proof would work
whenever this new number is at most $1/80$.
\end{remark}

\section{The reduction to the central strip}\label{s:reductionsec}
\stab{
\isymdef{m j}{m_j}\isymdef{m c}{m_{\rm c}}\isymdef{n c}{n_{\rm c}}\isym{n}{n}\isymdef{L}{L}\isymdef{c 0}{c_0}\isymdef{beta}{\beta}%
$m_j$ & Copy on $S_1$ of the density on the $j$-th unit layer, moved in the same way as $q_j$.\\
$m_{\rm c}$ & Central part of the density, on $S_{2b}$.\\
$n_{\rm c},\ n$ & Output densities on $S_1$, for the central strip and for the whole strip.\\
$L$ & Energy lost when the copies of the two lowest layers are added.\\
$c_0,\ \beta$ & Constant and rate in the exponential bound for $\widehat U_*$.\\
}
We now state the comparison on the central strip and show how
Theorem~\ref{s:smallangle}, without the strict inequality, follows from it.
The fold gives exactly the extension past the central strip
in hypothesis (a) and the nearly flat density in hypothesis (b).

\begin{proposition}[Central comparison]\label{s:central}
\lean{mapping/Universality/CentralComparison,mapping/Universality/MovingEnergy,mapping/Universality/ProposedCone,mapping/Universality/MovingMass}
Let $1\le b\le2$ and $0<\epsilon\le1/80$. Let\index[subject]{central strip!comparison}
$\stripQ _{\rm c}\in A^1(S_{2b})$ and $m_{\rm c}\in\M(S_{2b})$ be symmetric,
and let $U_*$ be the trace of $\stripQ _{\rm c}$ on the middle line. Suppose
that
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=2pt]
\item there are numbers $c_0>0$ and $\beta>b$ with
$|\widehat U_*(\xi)|\le c_0\,e^{-\beta|\xi|}$ for all $\xi$,
\item $m_{\rm c}$ extends continuously to the closed strip
$\overline{S_{2b}}$, and
$m_{\rm c}(z')\le e^{(\epsilon/b)|z-z'|}\,m_{\rm c}(z)$ for all
$z,z'\in\overline{S_{2b}}$.
\end{enumerate}
Then there is a density $n_{\rm c}\in\M(S_1)$ with
\[
 \int_{S_1}n_{\rm c}\dA=\int_{S_{2b}}m_{\rm c}\dA,
 \qquad
 E_{S_1}(\T_{2b}\stripQ _{\rm c},n_{\rm c})\le E_{S_{2b}}(\stripQ _{\rm c},m_{\rm c}).
\]
\end{proposition}

The proof occupies Sections~\ref{s:movingsec} to~\ref{s:variationsec}. We
first draw the consequences.

\begin{proposition}[Folding a symmetric pair]\label{s:foldpair}
\lean{mapping/Universality/StripTheorem,mapping/Universality/FoldedOutput,mapping/Universality/PairLoss,mapping/Universality/OuterEnergy,mapping/Universality/LayerAccounts}
Let $\halfstrip \ge1$, let $k$ be an integer and $b=1+\halfstrip -k$, and suppose that\index[subject]{folding map!symmetric pairs}
\begin{equation}\label{s:range2}
 1\le b\le2\qquad\text{and}\qquad\frac{\pi b}{2\halfstrip }\le\frac1{325} .
\end{equation}
Let $\stripQ \in A^1(S_{2\halfstrip })$ and $m\in\M(S_{2\halfstrip })$ be
symmetric, with $E(\stripQ ,m)<\infty$. Let $q_j$ be as in
Corollary~\ref{s:folds}, and for $0\le j\le k-2$ and $z\in S_1$ put
\[
 m_j(z)=2\,m(z+\ii j)\quad\text{if $j$ is even},\qquad
 m_j(z)=2\,m(\bar z+\ii(j+1))\quad\text{if $j$ is odd}.
\]
Then $k\ge3$, and there is a density $n\in\M(S_1)$ such that
\[
 \int_{S_1}n\dA=\int_{S_{2\halfstrip }}m\dA,\qquad
 E_{S_1}(\T_{2\halfstrip }\stripQ ,n)\le E_{S_{2\halfstrip }}(\stripQ ,m)-L,
\]
where the loss retained from the first two layers is
\[
 L=\sint\frac{m_0m_1}{m_0+m_1}
 \left|\frac{q_0}{m_0}-\frac{q_1}{m_1}\right|^2\dA .
\]
\end{proposition}

Which integers $k$ are allowed? Under the hypothesis \eqref{s:range} of
Theorem~\ref{s:smallangle}, condition \eqref{s:range2} holds for
$k=\lfloor \halfstrip \rfloor$, and this is the choice in the proof of the
theorem. If $\halfstrip $ is not an integer, there is no other. If $\halfstrip $ is an
integer, then $k=\halfstrip $ gives $b=1$, the central strip is $S_2$, and on it
the transfer operator is a restriction, by \eqref{s:ordertwo}. In this
case \eqref{s:range2} also holds for $k=\halfstrip -1$, with $b=2$, as soon as
$\halfstrip \ge325\pi$. The central strip is then $S_4$. The theorem does not
need this second choice. We allow it because the density which the
proof constructs depends on $k$, and one may prefer the second one.
We come back to this after Proposition~\ref{s:explicit}.

\begin{proof}
By \eqref{s:range2}, $\halfstrip \ge325\pi b/2>510$ and $k=1+\halfstrip -b\ge \halfstrip -1$. So
$k\ge3$ and $\halfstrip >b$, and Corollary~\ref{s:folds} applies with this $k$.

\emph{The outer layers.} Let $0\le j\le k-2$. The pair $(q_j,m_j)$ is
obtained from the restriction of $(2\stripQ ,2m)$ to the layer $j<y<j+1$ by
a translation, followed by a reflection if $j$ is odd. We apply
Proposition~\ref{s:import} with $y_0=j$ and $H'=1$, using
part (ii) for even $j$, part (iii) for odd $j$ and part (i) for the factor $2$. It
gives $m_j\in\M(S_1)$ and
\[
 \sint m_j\dA=2\int_{j<y<j+1}m\dA,\qquad
 E_{S_1}(q_j,m_j)=2\int_{j<y<j+1}\frac{|\stripQ |^2}{m}\dA .
\]
Since $\stripQ $ and $m$ are symmetric, the right sides are the mass and the
energy of $(\stripQ ,m)$ on the layer $j<y<j+1$ together with its mirror
image $2\halfstrip -j-1<y<2\halfstrip -j$.

\emph{The central strip.} The layers above and their mirror images
fill the part of $S_{2\halfstrip }$ outside the strip $k-1<y<2\halfstrip -k+1$, whose
height is $2b$ and whose middle line is $y=\halfstrip $. Let
$\stripQ _{\rm c}(z)=\stripQ (z+\ii(k-1))$ and $m_{\rm c}(z)=m(z+\ii(k-1))$ for
$z\in S_{2b}$. Both are symmetric, and $m_{\rm c}\in\M(S_{2b})$ by
Proposition~\ref{s:import}\,(ii), with $y_0=k-1$ and $H'=2b$. We check
the hypotheses of
Proposition~\ref{s:central}, with $\epsilon$ given by \eqref{s:eps}. The
trace of $\stripQ _{\rm c}$ on the middle line is the trace $U_*$ of $\stripQ $,
and \eqref{s:decay} with $\delta=(\halfstrip -b)/2$ gives (a) with
$\beta=(\halfstrip +b)/2>b$. The closed central strip $|y-\halfstrip |\le b$ lies in
$S_{2\halfstrip }$, and $m$ is continuous on $S_{2\halfstrip }$ by
Proposition~\ref{s:import}\,(vii). So $m_{\rm c}$ is continuous on
$\overline{S_{2b}}$, and (b) is Corollary~\ref{s:slow}, which also gives
$\epsilon\le1/80$.
Proposition~\ref{s:central} provides $n_{\rm c}\in\M(S_1)$ with the mass
of $m$ on the central strip and with
\[
 E_{S_1}(\T_{2b}\stripQ _{\rm c},n_{\rm c})\le
 E_{S_{2b}}(\stripQ _{\rm c},m_{\rm c})
 =\int_{k-1<y<2\halfstrip -k+1}\frac{|\stripQ |^2}{m}\dA .
\]
Put $q_{\rm c}=\Rf_1^{\,k-1}\T_{2b}\stripQ _{\rm c}$ and
$n_{\rm c}'=\Rf_1^{\,k-1}n_{\rm c}$. If $k-1$ is even, nothing has
changed. If $k-1$ is odd, we apply Proposition~\ref{s:import}\,(iii) on
$S_1$, with $y_0=0$ and $H'=1$. In both cases the pair
$(q_{\rm c},n_{\rm c}')$ has the mass and the energy of
$(\T_{2b}\stripQ _{\rm c},n_{\rm c})$, and $n_{\rm c}'\in\M(S_1)$.

\emph{Adding up.} Let $n=m_0+\dots+m_{k-2}+n_{\rm c}'$. It belongs to
$\M(S_1)$ by Proposition~\ref{s:import}\,(i), and by the two previous
steps its mass is $\int_{S_{2\halfstrip }}m$. By Corollary~\ref{s:folds},
$\T_{2\halfstrip }\stripQ =q_0+\dots+q_{k-2}+q_{\rm c}$. Apply
Proposition~\ref{s:import}\,(iv) to the $k-1$ pairs
$(q_0+q_1,m_0+m_1)$, $(q_j,m_j)$ with $2\le j\le k-2$ and
$(q_{\rm c},n_{\rm c}')$, and then the identity \eqref{s:addeq} to the
first of them. At every point of $S_1$,
\[
 \frac{|\T_{2\halfstrip }\stripQ |^2}{n}\le\sum_{j=0}^{k-2}\frac{|q_j|^2}{m_j}
 +\frac{|q_{\rm c}|^2}{n_{\rm c}'}
 -\frac{m_0m_1}{m_0+m_1}\left|\frac{q_0}{m_0}-\frac{q_1}{m_1}\right|^2 .
\]
All the integrals are finite. Integrating over $S_1$ and using the
two previous steps we obtain
$E_{S_1}(\T_{2\halfstrip }\stripQ ,n)\le E_{S_{2\halfstrip }}(\stripQ ,m)-L$.
\end{proof}

We can now forget the density in two of the losses. In the first
one we compare the original differential with its reflection. In
the second we fold the symmetric part.

\begin{corollary}[Nonexpansion with the two losses]\label{s:nonexp}
\lean{mapping/Universality/StripTheorem,mapping/Universality/StrictStrip,mapping/Universality/StripNonexpansion}
Assume \eqref{s:range} and let $\stripQ\in A^1(S_\ell)$. Write
$q_0(z)=2\stripQ^{\rm s}(z)$ and
$q_1(z)=2\overline{\stripQ^{\rm s}(\bar z+2\ii)}$ on $S_1$.
Then $\T_\ell\stripQ\in A^1(S_1)$ and
\begin{equation}\label{s:twolosses}
 M_{S_1}(\T_\ell\stripQ)^2
 +\frac14\left(\int_{S_\ell}\asym_\stripQ\dA\right)^2
 +\left(\sint\asym(q_0,q_1)\dA\right)^2
 \le M_{S_\ell}(\stripQ)^2 .
\end{equation}
\end{corollary}

\begin{proof}
Take any $m\in\M(S_\ell)$ of mass one with $E(\stripQ,m)<\infty$.
Such densities suffice by Proposition~\ref{s:import}\,(v) and (vi).
Since $m^{\rm s}$ has mass one, Cauchy--Schwarz in \eqref{s:symsave}
gives
\[
 E(\stripQ^{\rm s},m^{\rm s})
 +\frac14\left(\int_{S_\ell}\asym_\stripQ\dA\right)^2
 \le E(\stripQ,m).
\]
Apply Proposition~\ref{s:foldpair} to $(\stripQ^{\rm s},m^{\rm s})$
with $k=\lfloor\halfstrip\rfloor$. The output density $n$ has mass
one and contains $m_0+m_1$. Thus \eqref{s:phaseloss} bounds $L$
from below by the last square in \eqref{s:twolosses}. Since
$\T_\ell\stripQ=\T_\ell\stripQ^{\rm s}$, we obtain \eqref{s:twolosses}
with $E(\T_\ell\stripQ,n)$ and $E(\stripQ,m)$ in place of the
squared norms. In particular the output has finite area by
Proposition~\ref{s:import}\,(v). Bound its squared norm by its
energy and take the infimum over $m$.
\end{proof}

\section{The moving middle}\label{s:movingsec}\index[subject]{central strip!moving middle}
\stab{
\isym{a}{a}\isymdef{q a}{q^{[a]}}\isymdef{u a}{u_a}\isymdef{K a}{K_a}\isymdef{r a}{r_a}\isymdef{R a}{R_a}\isymdef{m a}{m^{[a]}}\isymdef{X}{\X}\isymdef{A}{\Aa}\isymdef{sigma}{\reg}%
$a$ & Current half-height, decreasing from $b$ to $1$.\\
$q^{[a]},\ u_a$ & Moving differential on $S_{2a}$ and its real trace on the middle line $y=a$.\\
$K_a$ & Averaging kernel $\frac3{2a}e^{-3|t|/a}$, of total mass one, at the scale $a$.\\
$r_a,\ R_a$ & Trace of the moving density on the moving edge $y=a$ and its average $K_a*r_a$.\\
$m^{[a]}$ & Moving density on the lower half strip.\\
$\X,\ \Aa$ & Space of families of traces and the operator of the trace equation.\\
$\reg$ & Positive constant added to the density to regularize it.\\
}
In this section and in the next two we prove
Proposition~\ref{s:central}. By hypothesis $\stripQ _{\rm c}$ and
$m_{\rm c}$ are symmetric on $S_{2b}$, the trace $U_*$ of $\stripQ _{\rm c}$
on the middle line satisfies (a), and $m_{\rm c}$ satisfies (b). The
case $b=1$ will be trivial, so we assume $1<b\le2$. The idea is to join
the strip $S_{2b}$ to the strip $S_2$ through the strips $S_{2a}$,
$1\le a\le b$, and to carry both the differential and the density
along.

\subsection*{The differential}
A function on the line \emph{has the symbol} $\Upsilon$ if $\Upsilon$
is continuous and integrable and the function equals
$t\mapsto\four\Upsilon(\xi)e^{\ii t\xi}\dxi$. By (F2) the symbol is
unique, and by (F1) it is the Fourier transform when the function is
integrable and its Fourier transform is integrable. We write
$\widehat f$ for the symbol of $f$ in general. Taking conjugates in
the integral we see that the conjugate of $f$ has the symbol
$\overline{\widehat f(-\xi)}$, so that $f$ is real if and only if
$\widehat f(-\xi)=\overline{\widehat f(\xi)}$.

For $1\le a\le b$ and $z=t+\ii y$ with $0\le y\le2a$ put
\begin{equation}\label{s:qa}
 q^{[a]}(z)=\four\widehat u_a(\xi)\,e^{a\xi}e^{\ii z\xi}\dxi,
 \qquad
 \widehat u_a(\xi)=\frac{\sinh(b\xi)}{\sinh(a\xi)}\,\widehat U_*(\xi).
\end{equation}
By \eqref{s:rep}, a symmetric differential on $S_{2a}$ is given by such
a formula, with the symbol of its trace on the middle line in place of
$\widehat u_a$. So $q^{[a]}$ is the symmetric function on $S_{2a}$
whose trace $u_a$ on the middle line has the symbol $\widehat u_a$.
The factor $\sinh(b\xi)/\sinh(a\xi)$ is chosen so that the integral of
$q^{[a]}$ along a full vertical segment is independent of $a$.
To see the cancellation, recall that the integral of $e^{(a-y)\xi}$ over $0\le y\le2a$ is $2\sinh(a\xi)/\xi$.
We shall not use this, but it is the reason for the definition.

\begin{lemma}[The moving differential]\label{s:moving}\leavevmode
\lean{mapping/Universality/MovingSymbol,mapping/Universality/HeightFactor,mapping/Universality/MovingTube,mapping/Universality/MovingDerivative,mapping/Universality/MovingMajorant,mapping/Universality/MovingIntegral,mapping/Universality/MovingHeight}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item For all $\xi$,
$|\widehat u_a(\xi)|\le2c_0\,e^{-(\beta-b+a)|\xi|}$. The integral
\eqref{s:qa} converges absolutely. The function
$(a,t,y)\mapsto q^{[a]}(t+\ii y)$ is of class $C^1$ on the set
$1\le a\le b$, $0\le y\le2a$, and $q^{[a]}$ is holomorphic in $S_{2a}$.
\item The function $u_a(t)=q^{[a]}(t+\ii a)$ is real and has the
symbol $\widehat u_a$.
\item $q^{[b]}=\stripQ _{\rm c}$ on $S_{2b}$, and
$2\,q^{[1]}=\T_{2b}\stripQ _{\rm c}$ on $S_1$.
\item For $0\le y\le2a$,
\begin{equation}\label{s:dqa}
 \p_aq^{[a]}(z)=-\four\frac{\xi}{\sinh(a\xi)}\,
 \widehat u_a(\xi)\,e^{\ii z\xi}\dxi .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The bound for $\widehat u_a$ follows from \eqref{s:sinh}, from
$b/a\le2$ and from hypothesis (a). For $0\le y\le2a$ we have
$|e^{a\xi}e^{\ii z\xi}|=e^{(a-y)\xi}\le e^{a|\xi|}$, so the integrand
of \eqref{s:qa} is at most $2c_0\,e^{-(\beta-b)|\xi|}$. Its derivatives
in $t$ and in $y$ carry an additional factor $\xi$. Its derivative in
$a$ is computed from
\[
 \p_a\left[\frac{\sinh(b\xi)}{\sinh(a\xi)}\,e^{a\xi}\right]
 =\sinh(b\xi)\,\xi e^{a\xi}\,
 \frac{\sinh(a\xi)-\cosh(a\xi)}{\sinh^2(a\xi)}
 =-\frac{\xi}{\sinh(a\xi)}\cdot\frac{\sinh(b\xi)}{\sinh(a\xi)} ,
\]
and $|\xi\,e^{-y\xi}/\sinh(a\xi)|\le(1+2a|\xi|)\,e^{a|\xi|}/a$ for
$0\le y\le2a$, because $x/(1-e^{-x})\le1+x$ for $x>0$. So the three
derivatives of the integrand are at most a constant times
$(1+|\xi|)\,e^{-(\beta-b)|\xi|}$, uniformly in $(a,t,y)$. We may
therefore differentiate under the integral sign. This gives the
regularity and \eqref{s:dqa}, which is (iv). The integrand is
holomorphic in $z$, hence so is $q^{[a]}$.

(ii) For $z=t+\ii a$ we have $e^{a\xi}e^{\ii z\xi}=e^{\ii t\xi}$. The
symbol $\widehat u_a$ satisfies
$\widehat u_a(-\xi)=\overline{\widehat u_a(\xi)}$, because
$\widehat U_*$ does and the quotient of hyperbolic sines is real and
even. So $u_a$ is real.

(iii) For $a=b$ the definition \eqref{s:qa} is the formula \eqref{s:rep}
for $\stripQ _{\rm c}$, with $b$ in the role of $\halfstrip $. For $a=1$ it is half of
\eqref{s:transfereq}, again with $b$ in the role of $\halfstrip $.
\end{proof}

\subsection*{The density}
We now move the density. Only the lower half of the strip is needed,
because everything is symmetric. When the half-height decreases from
$a$ to $a-\dd a$, the mass $r_a(t)\,\dd a$ on the edge leaves the lower
half $0<y<a$. We average it horizontally with the kernel
\[
 K_a(t)=\frac3{2a}\,e^{-3|t|/a},\qquad\rint K_a\dt=1,
\]
and spread the result evenly over the height $a$. So the density at
every point of the column over $t$ increases by
$(K_a*r_a)(t)\,\dd a/a$. Here and below the convolution is in the
horizontal variable. In integrated form, the moving density is
\begin{equation}\label{s:transport}
 m^{[a]}(t,y)=m_{\rm c}(t,y)+\int_a^bR_h(t)\dhh,\qquad
 r_a=m^{[a]}(\cdot,a),\qquad R_a=K_a*r_a .
\end{equation}
This definition is implicit, because $R_h$ depends on the density at
the height $h$. Evaluating at $y=a$ we get an equation for the
traces alone,
\begin{equation}\label{s:traceeq}
 r_a=m_{\rm c}(\cdot,a)+(\Aa r)_a,\qquad
 (\Aa r)_a=\int_a^bK_h*r_h\dhh .
\end{equation}
Let $\X$ be the space of bounded continuous functions
$r:[1,b]\times\R\to\R$, written $(a,t)\mapsto r_a(t)$, for which
$a\mapsto r_a$ is continuous for the supremum norm on $\R$. With the
norm $\sup_{a,t}|r_a(t)|$ it is a Banach space. The next lemma says
that the transport makes sense and keeps what we need. The reason for
the particular kernel will appear in Lemma~\ref{s:small}.

\begin{bookfigure}
\begin{tikzpicture}
\fill[haze] (0,0) rectangle (6,2.8);
\fill[copper!18] (0,2.8) rectangle (6,3.17);
\draw[axisline] (0,0) rectangle (6,3.17);
\draw[second] (0,2.8)--(6,2.8);
\node[left] at (0,3.17){$a$};
\node[left] at (0,2.66){$a-\Delta a$};
\draw[second,domain=.07:5.93,samples=105] plot (\x,{3.17+.87*exp(-1.28*abs(\x-3))});
\foreach \x in {1,2,3,4,5}{\draw[move] (3,2.8)--(\x,1.63);}
\node[txt] at (3,.69){Redistribute the last layer};
\draw[orbit] (6.45,1.51)--(7.7,1.51);
\foreach \k in {0,...,49}{
 \pgfmathsetmacro{\hue}{6+76*exp(-1.28*abs(\k*.12-2.94))}
 \fill[sea!\hue] (8+.12*\k,0) rectangle ++(.124,2.8);
}
\draw[axisline] (8,0) rectangle (14,2.8);
\draw[primary,domain=8:14,samples=101] plot(\x,{2.8+.87*exp(-1.28*abs(\x-11))});
\node[txt,fill=white,inner sep=3pt] at (11,1.4){Equal addition at all heights};
\end{tikzpicture}
\caption[Moving the lower half of the middle strip]{A thin layer
leaves through the moving edge. A unit of mass at one horizontal
point spreads according to $K_a$ and is divided by the remaining
height. The shading represents the additional density.}
\label{fig:moving}
\end{bookfigure}

\begin{lemma}[Averaged transport]\label{s:avg}
\lean{mapping/Universality/TraceSpace,mapping/Universality/SmoothMap,mapping/Universality/SmoothFamily,mapping/Universality/HeightIntegral,mapping/Universality/TraceOperator,mapping/Universality/SuccessiveCorrections,mapping/Universality/TraceEquation,mapping/Universality/TracePositive,mapping/Universality/TraceSeries,mapping/Universality/MovingDensity,mapping/Universality/ConstantRows,mapping/Universality/RegularDensityShift,mapping/Universality/RowMass,mapping/Universality/TraceMassStep,mapping/Universality/TriangularMass,mapping/Universality/TraceMassSum,mapping/Universality/StripRows,mapping/Universality/MovingMass}
Let $1<b\le2$ and $\epsilon>0$. Let $m_{\rm c}$ be a positive, bounded,
continuous function on $\R\times[0,b]$ with
$m_{\rm c}(z')\le e^{(\epsilon/b)|z-z'|}m_{\rm c}(z)$ for all $z,z'$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item Equation \eqref{s:traceeq} has a unique solution $r\in\X$. The
family $R_a=K_a*r_a$ also belongs to $\X$.
\item $r_a\ge m_{\rm c}(\cdot,a)$, and for all $t,t'$,
\[
 r_a(t')\le e^{(\epsilon/b)|t-t'|}\,r_a(t),\qquad
 R_a(t')\le e^{(\epsilon/b)|t-t'|}\,R_a(t).
\]
\item Define $m^{[a]}$ on $\R\times[0,b]$ by the first formula in
\eqref{s:transport}. Then $m^{[a]}$ is positive and continuous,
$m^{[b]}=m_{\rm c}$, $m^{[a]}(\cdot,a)=r_a$, and
$m^{[a]}(z')\le e^{(\epsilon/b)|z-z'|}m^{[a]}(z)$ for all $z,z'$.
For fixed $(t,y)$ the function $a\mapsto m^{[a]}(t,y)$ is of class
$C^1$ and
\begin{equation}\label{s:dma}
 \p_am^{[a]}(t,y)=-\frac{R_a(t)}{a} .
\end{equation}
\item Let $\reg>0$. If $m_{\rm c}$ is replaced by $m_{\rm c}+\reg$,
then $r_a$, $R_a$ and $m^{[a]}$ are replaced by $r_a+\reg b/a$,
$R_a+\reg b/a$ and $m^{[a]}+\reg b/a$.
\item If $m_{\rm c}$ is integrable on $\R\times(0,b)$, then for
$1\le a\le b$,
\[
 \int_{\R\times(0,a)}m^{[a]}\dA=\int_{\R\times(0,b)}m_{\rm c}\dA .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The family $a\mapsto m_{\rm c}(\cdot,a)$ belongs to $\X$, because
the hypothesis gives
$|m_{\rm c}(t,a)-m_{\rm c}(t,a')|\le(e^{(\epsilon/b)|a-a'|}-1)\sup
m_{\rm c}$. Let $r\in\X$. Since $K_h$ is positive with integral one,
$\sup|K_h*r_h|\le\sup|r_h|$. The functions $K_h*r_h$ are continuous,
and $h\mapsto K_h*r_h$ is continuous for the supremum norm, because
\[
 K_h*r_h-K_{h'}*r_{h'}=K_h*(r_h-r_{h'})+(K_h-K_{h'})*r_{h'}
\]
and $\rint|K_h-K_{h'}|\dt\to0$ as $h'\to h$. So the family
$K_h*r_h$ belongs to $\X$, and $(\Aa r)_a$ is the integral of a
continuous function of $h$ with values in the bounded continuous
functions. It follows that $\Aa r\in\X$ and that
\[
 \sup_t|(\Aa r)_a(t)|\le\int_a^b\frac{\dd h}h\cdot\sup|r|
 \le\log b\cdot\sup|r| .
\]
Since $b\le2$ we have $\log b\le\log2<1$. So $\Aa$ is a contraction of $\X$, and
\eqref{s:traceeq} has a unique solution, the sum of the series
$\sum_{j\ge0}\Aa^jr^0$ with $r^0_a=m_{\rm c}(\cdot,a)$.

(ii) Let $\X_+$ be the set of those $r\in\X$ which are nonnegative
and satisfy $r_a(t')\le e^{(\epsilon/b)|t-t'|}r_a(t)$. It is closed in
$\X$ and closed under addition. It is invariant under $\Aa$, because
\[
 (K_h*r_h)(t')=\rint K_h(x)\,r_h(t'-x)\,\dd x
 \le e^{(\epsilon/b)|t-t'|}\,(K_h*r_h)(t).
\]
It contains $r^0$ by hypothesis. Hence it contains every term of the
series, and its sum $r$. Moreover $r\ge r^0$. The same computation
gives the inequality for $R_a$.

(iii) The function $(a,t)\mapsto\int_a^bR_h(t)\dhh$ is nonnegative
and continuous, and for fixed $t$ it is of class $C^1$ in $a$ with
derivative $-R_a(t)/a$, because $h\mapsto R_h(t)$ is continuous. By
(ii) it satisfies the same inequality in $t$ as $R_h$. Adding
$m_{\rm c}$, and using $|t-t'|\le|z-z'|$, we get all the assertions
except $m^{[a]}(\cdot,a)=r_a$, which is \eqref{s:traceeq}.

(iv) The family $r_a+\reg b/a$ belongs to $\X$, and it solves
\eqref{s:traceeq} for the data $m_{\rm c}+\reg$, since a constant is
not changed by the convolution and
\[
 \reg+\int_a^b\frac{\reg b}{h}\dhh=\reg+\reg b\left(\frac1a-\frac1b\right)
 =\frac{\reg b}{a} .
\]
By uniqueness it is the solution. The same computation gives the
statements on $R_a$ and $m^{[a]}$.

(v) Let $p(a)=\rint r_a\dt$ be the mass of the trace. By hypothesis
$m_{\rm c}(t,a)\le e^{\epsilon}m_{\rm c}(t,y)$ for $0\le y\le b$.
Integrating over $t$ and $y$ we see that
$\rint m_{\rm c}(t,a)\dt\le c_1$, where $c_1$ is $e^{\epsilon}/b$
times the integral of $m_{\rm c}$. Taking $y=b$ we also see that
$m_{\rm c}(\cdot,a)$ is dominated by an integrable function which does
not depend on $a$, so $a\mapsto\rint m_{\rm c}(t,a)\dt$ is continuous
by dominated convergence. For a nonnegative $r\in\X$, Tonelli's
theorem and $\rint K_h\dt=1$ give
\[
 \rint(\Aa r)_a\dt=\int_a^b\left(\rint r_h\dt\right)\dhh .
\]
By induction $\rint(\Aa^jr^0)_a\dt\le c_1(\log b)^j$. By monotone
convergence $p(a)\le c_1/(1-\log b)$, and integrating \eqref{s:traceeq},
\[
 p(a)=\rint m_{\rm c}(t,a)\dt+\int_a^bp(h)\dhh .
\]
The last integral is a continuous function of $a$, so $p$ is
continuous, and then that integral is of class $C^1$ with derivative
$-p(a)/a$. Since $\rint R_h\dt=p(h)$, Tonelli's theorem gives
\[
 \int_{\R\times(0,a)}m^{[a]}\dA
 =\int_0^a\left(\rint m_{\rm c}(t,y)\dt\right)\dy+a\int_a^bp(h)\dhh .
\]
The derivative of the right side in $a$ is
$\rint m_{\rm c}(t,a)\dt+\int_a^bp(h)\dhh-p(a)=0$. So the mass does
not depend on $a$, and for $a=b$ it is the integral of $m_{\rm c}$.
\end{proof}

\section{The quadratic form at one scale}\label{s:scalesec}\index[subject]{quadratic form at one scale}
\stab{
\isymdef{U}{U}\isymdef{U}{\protect\widehat U}\isym{m}{m}\isymdef{r}{r}\isym{R}{R}\isym{w}{w}\isym{d}{d}\isym{kappa}{\kappa}\isym{q}{q}\isymdef{X}{X}\isymdef{Y}{Y}\isym{V}{V}\isym{P}{P}\isym{C}{C}\isym{v}{v}\isym{W}{W}\isymdef{Z}{Z}\isymdef{average cdot}{\av{\cdot}}\isym{norm cdot}{\norm{\cdot}}\isymdef{B}{\edge}\isymdef{F}{\flux}\isymdef{D}{\quant}%
$U,\ \widehat U$ & A real function on the line and its symbol.\\
$m,\ r,\ R$ & A density on $\overline{S_1}$, its trace on the line $y=1$ and the average $K_1*r$.\\
$w,\ d,\ \kappa$ & Weight $1/R$, its logarithmic derivative $w'/w$, and the ratio $m/R$.\\
$q,\ X,\ Y$ & The differential with trace $U$ on $y=1$, its real part and its negative imaginary part.\\
$V,\ P,\ C$ & Correction for the moving height, its real part and its imaginary part.\\
$v,\ W$ & The function $\int_0^yP$, and the weighted vertical mean $2\int_0^1v\dy$.\\
$Z$ & Mismatch $q/\kappa-V$.\\
$\av{\cdot},\ \norm{\cdot}$ & Integral over $S_1$ with the weight $w(t)$, and the norm $\av{|\cdot|^2}^{1/2}$.\\
$\edge,\ \flux,\ \quant$ & Edge term, remainder of the flux identity, and the quantity against which everything is measured.\\
}
In the next section we shall see that $a$ times the derivative of the
energy along the path of Section~\ref{s:movingsec} is a quadratic
expression in the differential, computed on the strip $S_1$ after a
change of scale. In this section we study this expression for its own
sake. Nothing moves here, and the strip is $S_1$.

\subsection*{The setting}
We are given two objects.
\begin{enumerate}[label=\textup{(S\arabic*)},itemsep=1pt,topsep=2pt]
\item A real function $U$ on $\R$ with a symbol $\widehat U$ such
that $|\widehat U(\xi)|\le c_0\,e^{-\beta|\xi|}$ for some $c_0>0$
and $\beta>1$.
\item A continuous function $m$ on $\overline{S_1}$, bounded and
bounded away from zero, with $m(z')\le e^{\epsilon|z-z'|}m(z)$ for
all $z,z'\in\overline{S_1}$, where $\epsilon>0$.
\end{enumerate}
From $U$ we build two holomorphic functions on $\overline{S_1}$,
\begin{equation}\label{s:qV}
 q(z)=\four\widehat U(\xi)\,e^{\xi}e^{\ii z\xi}\dxi,\qquad
 V(z)=\four\frac{\xi}{\sinh\xi}\,\widehat U(\xi)\,e^{\ii z\xi}\dxi .
\end{equation}
The first is the lower half of the symmetric differential on $S_2$
with trace $U$ on the middle line, as in \eqref{s:rep}. The second will
turn out to be the derivative of the moving differential with respect
to the height, as in \eqref{s:dqa}. We write
\[
 q=X-\ii Y,\qquad V=P+\ii C,\qquad
 v(t,y)=\int_0^yP(t,x)\,\dd x,\qquad W(t)=2\int_0^1v(t,y)\dy .
\]
From $m$ we build the trace $r=m(\cdot,1)$ on the top line and
\[
 R=K_1*r,\qquad w=\frac1R,\qquad d=\frac{w'}w,\qquad
 \kappa=\frac mR,\qquad Z=\frac q\kappa-V .
\]
The prime is the derivative in $t$. For a function $f$ on $S_1$ we
write $\av f=\sint w(t)\,f\dA$ and $\norm f^2=\av{|f|^2}$. A function
of $t$ alone is integrated as a function on $S_1$, so that
$\norm U^2=\rint wU^2\dt$. The three quantities of this section are
\begin{gather*}
 \edge=\rint w\left(\frac Rr-1\right)U^2\dt,\qquad
 \flux=\av{d\,\big[(yX-v)\,C-(yP-v)\,Y\big]},\\
 \quant=\norm Z^2+\norm{V-U}^2+\tfrac19\norm{dV}^2 .
\end{gather*}

\begin{lemma}[The functions at scale one]\label{s:tame}
\lean{mapping/Universality/TraceCorrelation,mapping/Universality/PositiveInversion,mapping/Universality/TracePlancherel,mapping/Universality/InverseBounds,mapping/Universality/UniformRows,mapping/Universality/SynthesisRows,mapping/Universality/HolomorphicRows,mapping/Universality/RowDerivatives,mapping/Universality/UnitFields,mapping/Universality/VerticalWaves,mapping/Universality/VelocityMean,mapping/Universality/VelocityPrimitive,mapping/Universality/RowMeasure,mapping/Universality/ColumnSquare,mapping/Universality/ColumnControl,mapping/Universality/VelocityAverage}
Assume \textup{(S1)}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item The functions $q$, $V$ and $v$ are of class $C^1$ on
$\overline{S_1}$, and $q$ and $V$ are holomorphic in $S_1$. If $f$ is
one of $q$, $V$, $v$ or one of their first partial derivatives, then
$f$ is bounded and $\rint|f(t,y)|^2\dt$ is bounded independently of
$y\in[0,1]$. The functions $U$, $W$ and their derivatives are bounded
and square integrable.
\item On the line $y=1$ we have $X=U$ and $Y=0$.
\item On the line $y=0$ we have $C=0$, and
$\int_0^1P(t,y)\dy=U(t)$ for every $t$.
\item $v_y=P$ and $v_t=C$. On the line $y=0$ we have $v=0$, and on
the line $y=1$ we have $v=U$. Moreover
$W=2\int_0^1(1-y)P\dy$ and $W'=2\int_0^1C\dy$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each function in question has the form
\[
 f(t,y)=\four s(\xi,y)\,\widehat U(\xi)\,e^{\ii t\xi}\dxi
\]
for a function $s$ which we call its multiplier. Since
$\widehat U(-\xi)=\overline{\widehat U(\xi)}$, the conjugate of $f$
has the multiplier $\overline{s(-\xi,y)}$. From \eqref{s:qV} we read off
the multipliers
\[
\begin{array}{llll}
 q:\ e^{(1-y)\xi}, & X:\ \cosh((1-y)\xi), & Y:\ \ii\sinh((1-y)\xi), &\\[3pt]
 V:\ \dfrac{\xi e^{-y\xi}}{\sinh\xi}, &
 P:\ \dfrac{\xi\cosh(y\xi)}{\sinh\xi}, &
 C:\ \dfrac{\ii\,\xi\sinh(y\xi)}{\sinh\xi}, &
 v:\ \dfrac{\sinh(y\xi)}{\sinh\xi} .
\end{array}
\]
The one of $v$ is the integral of the one of $P$ over $[0,y]$, by
Fubini's theorem. For $0\le y\le1$ all of them, and their derivatives
in $y$, are at most $(1+|\xi|)^2e^{|\xi|}$ in modulus. Hence the
integrands of $f$, of $f_t$ and of $f_y$ are at most a constant times
$(1+|\xi|)^3e^{-(\beta-1)|\xi|}$, which is integrable and square
integrable. Differentiation under the integral sign shows that $f$
is of class $C^1$. The multipliers of $f_t$ and $f_y$ are $\ii\xi s$ and
$\p_ys$, and all three functions are bounded. By Plancherel's theorem
(F3),
\[
 \rint|f(t,y)|^2\dt=\four|s(\xi,y)|^2\,|\widehat U(\xi)|^2\dxi ,
\]
which is bounded independently of $y$, and the same holds for $f_t$
and $f_y$. The functions $q$ and $V$ are holomorphic because their
integrands are. This proves (i), except for $W$, which we treat at
the end.

At $y=1$ the multiplier of $X$ is $1$ and the one of $Y$ is $0$. This
is (ii). At $y=0$ the multiplier of $C$ is $0$, and the multiplier of
$v$ at $y=1$ is $1$. This is (iii), and it gives the boundary values
of $v$. The multiplier of $v_t$ is $\ii\xi\sinh(y\xi)/\sinh\xi$, which
is the multiplier of $C$, and $v_y=P$ by definition. Exchanging the
order of integration in the definition of $W$ gives
$W=2\int_0^1(1-y)P\dy$, and differentiating under the integral gives
$W'=2\int_0^1v_t\dy=2\int_0^1C\dy$. By the Cauchy--Schwarz inequality
$W^2\le4\int_0^1v^2\dy$ and $(W')^2\le4\int_0^1C^2\dy$, so $W$ and
$W'$ are bounded and square integrable by what was proved for $v$
and $C$.
\end{proof}

\begin{lemma}[The weights]\label{s:small}\leavevmode
\lean{mapping/Universality/LaplaceMean,mapping/Universality/LaplaceHalves,mapping/Universality/LaplaceEquation,mapping/Universality/LaplaceRatio,mapping/Universality/LaplaceSlope,mapping/Universality/DensityRows,mapping/Universality/WeightRatio,mapping/Universality/WeightDrift}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item Let $0<\epsilon<3$ and let $r$ be a positive, bounded,
continuous function on $\R$ with $r(t')\le e^{\epsilon|t-t'|}r(t)$
for all $t,t'$. Then $R=K_1*r$ is positive and of class $C^2$, and
\begin{equation}\label{s:Req}
 R''=9\,(R-r),\qquad|R'|\le\epsilon\,R,\qquad
 \left|1-\frac rR\right|\le\frac\epsilon3 .
\end{equation}
In particular
$|(\log R)''|+\big((\log R)'\big)^2\le3\epsilon+2\epsilon^2$.
\item Assume \textup{(S2)} with $\epsilon<3$. Then $w$, $1/w$, $d$
and $d'$ are bounded, and
\begin{equation}\label{s:smalleq}
 9\left(1-\frac rR\right)=d^2-d',\qquad|d|\le\epsilon .
\end{equation}
If $\epsilon\le1/80$, then moreover
$|\kappa-1|\le\tfrac32\,\epsilon$ on $\overline{S_1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write
\[
 R(t)=\tfrac32\,e^{-3t}\int_{-\infty}^te^{3x}r(x)\,\dd x
 +\tfrac32\,e^{3t}\int_t^{\infty}e^{-3x}r(x)\,\dd x .
\]
Since $r$ is bounded and continuous, $R$ is of class $C^1$, and the
terms $\pm\tfrac32r(t)$ from the limits of integration cancel, giving
\[
 R'(t)=-\tfrac92\,e^{-3t}\int_{-\infty}^te^{3x}r(x)\,\dd x
 +\tfrac92\,e^{3t}\int_t^{\infty}e^{-3x}r(x)\,\dd x .
\]
Differentiating once more, the limits now contribute $-9r(t)$, and we
get $R''=9R-9r$. We chose $K_1$ precisely because it is the
fundamental solution of $1-\tfrac19\p_t^2$.

By hypothesis $r(t-x)\le e^{\epsilon|t-t'|}r(t'-x)$ for all $t$, $t'$
and $x$. Integrating against $K_1(x)$ gives
$R(t)\le e^{\epsilon|t-t'|}R(t')$, and therefore $|R'|\le\epsilon R$.
Also $e^{-\epsilon|x|}r(t)\le r(t-x)\le e^{\epsilon|x|}r(t)$, and
integrating against $K_1(x)=\tfrac32e^{-3|x|}$ gives
\[
 \frac3{3+\epsilon}\le\frac{R(t)}{r(t)}\le\frac3{3-\epsilon},
 \qquad\text{that is,}\qquad\left|1-\frac rR\right|\le\frac\epsilon3 .
\]
Finally $(\log R)'=R'/R$ and
$(\log R)''=R''/R-(R'/R)^2=9\,(1-r/R)-(R'/R)^2$, so
$|(\log R)''|\le3\epsilon+\epsilon^2$ and
$((\log R)')^2\le\epsilon^2$.

(ii) By (S2) the trace $r$ satisfies the hypotheses of (i), and it is
bounded away from zero. The function $R$ lies between the bounds of
$r$, so $w$ and $1/w$ are bounded. Since $d=-R'/R$, (i) gives
$|d|\le\epsilon$ and
\[
 d'=-\frac{R''}{R}+\left(\frac{R'}{R}\right)^2
 =-9\left(1-\frac rR\right)+d^2 ,
\]
which is bounded. The vertical part of (S2) gives
$e^{-\epsilon}\le m(t,y)/r(t)\le e^{\epsilon}$ for $0\le y\le1$.
Since $\kappa=(m/r)\,(r/R)$, we get from \eqref{s:Req}
\[
 1-\tfrac43\epsilon\le(1-\epsilon)\big(1-\tfrac\epsilon3\big)
 \le\kappa\le
 e^{\epsilon}\big(1+\tfrac\epsilon3\big)\le1+\tfrac32\epsilon ,
\]
where the last step uses $e^\epsilon\le1+\tfrac{81}{80}\epsilon$ for
$0<\epsilon\le1/80$.
\end{proof}

All the integrations by parts on the line which we need are instances
of the following remark.

\begin{lemma}[Integration by parts]\label{s:parts}
\lean{mapping/Universality/LineParts}
Let $f$ and $g$ be functions of class $C^1$ on $\R$ such that $f$,
$g$, $f'$ and $g'$ are square integrable, and let $\omega$ be a
bounded function of class $C^1$ on $\R$ with bounded derivative. Then
\[
 \rint\omega\,(fg)'\dt=-\rint\omega'\,fg\dt .
\]
\end{lemma}

\begin{proof}
The functions $fg$ and $(fg)'=f'g+fg'$ are integrable. Hence $fg$ has
limits at $+\infty$ and at $-\infty$, and these limits are zero
because $fg$ is integrable. Integrate $(\omega fg)'$ over $[-T,T]$ and
let $T\to\infty$.
\end{proof}

\subsection*{The oscillation}
By Lemma~\ref{s:tame}\,(iii) the function $U$ is the vertical mean of
$P=\Re V$, and it is real. Hence, for every $t$,
\begin{equation}\label{s:pyth}
 \int_0^1|V|^2\dy=U^2+\int_0^1|V-U|^2\dy,
 \qquad\text{so that}\qquad
 \norm V^2=\norm U^2+\norm{V-U}^2 .
\end{equation}
We call $\norm{V-U}^2$ the oscillation. The following identity
computes it. It is exact, and it only sees the first derivative of
the weight.

\begin{lemma}[Flux identity]\label{s:fluxlem}
\lean{mapping/Universality/StripLp,mapping/Universality/StripBracket,mapping/Universality/StripParts,mapping/Universality/FieldProducts,mapping/Universality/FluxFields,mapping/Universality/VelocityVariance,mapping/Universality/FluxIdentity}
Assume \textup{(S1)} and \textup{(S2)} with $\epsilon<3$. Then
\begin{equation}\label{s:fluxeq}
 \norm{V-U}^2=2\av{YC}+\flux .
\end{equation}
\end{lemma}

\begin{proof}
Consider on $\overline{S_1}$ the vector field with vertical component
$J_1$ and horizontal component $J_2$,
\[
 J_1=y\,(XP+YC)-v\,(X+P),\qquad J_2=y\,(XC-YP)+v\,(Y-C).
\]
The functions $XP+YC$ and $XC-YP$ are the real and the imaginary part
of the holomorphic function $qV$, so
$\p_y(XP+YC)=-\p_t(XC-YP)$, and the terms with the factor $y$ cancel
in $\p_yJ_1+\p_tJ_2$. The Cauchy--Riemann equations for $q=X-\ii Y$
and for $V=P+\ii C$ are $X_y=Y_t$ and $P_y=-C_t$, so the terms with
the factor $v$ cancel as well. Using $\p_yy=1$,
$v_y=P$ and $v_t=C$ for the remaining terms gives
\[
 \p_yJ_1+\p_tJ_2=(XP+YC)-P\,(X+P)+C\,(Y-C)=2\,YC-|V|^2 .
\]
Multiply by $w(t)$ and integrate over $S_1$. By Lemma~\ref{s:tame}\,(i)
every function here is a sum of products of two functions which are
square integrable on horizontal lines, uniformly in $y$, so all the
integrals converge absolutely. For the first term we integrate in $y$
first. On the line $y=0$ we have $v=0$, hence $J_1=0$. On the line
$y=1$ we have $X=U$, $Y=0$ and $v=U$, hence $J_1=UP-U\,(U+P)=-U^2$. So
$\av{\p_yJ_1}=-\norm U^2$. For the second term we integrate in $t$
first and apply Lemma~\ref{s:parts} on each horizontal line, with
$\omega=w$ and $w'=d\,w$. This gives
$\av{\p_tJ_2}=-\av{d\,J_2}=-\flux$, because
$J_2=(yX-v)\,C-(yP-v)\,Y$. Therefore
$2\av{YC}-\norm V^2=-\norm U^2-\flux$, and \eqref{s:fluxeq} follows from
\eqref{s:pyth}.
\end{proof}

For a flat density $d=0$, $\flux=0$, and we are in the situation of
the introduction. In general we measure everything against the
quantity $\quant$. Its third term is the product of the slope with
the correction. It is there to control the dangerous term, and the
edge will supply it in Lemma~\ref{s:edgelem}.

\begin{lemma}[The oscillation]\label{s:osc}
\lean{mapping/Universality/StripMismatch,mapping/Universality/VerticalDeviation,mapping/Universality/FluxSquares,mapping/Universality/ScalarFlux,mapping/Universality/PointFlux,mapping/Universality/OscillationBound}
Assume \textup{(S1)} and \textup{(S2)} with $\epsilon\le1/80$. Then
\begin{equation}\label{s:osceq}
 \norm{V-U}^2\le\frac12\left(1+\frac32\,\epsilon\right)\norm Z^2
 +6\,\epsilon\,\quant .
\end{equation}
\end{lemma}

\begin{proof}
Put $\eta=\tfrac32\epsilon$, so that $|\kappa-1|\le\eta$ by
Lemma~\ref{s:small}\,(ii). From $q/\kappa=Z+V$ we get
\[
 X=\kappa\,(\Re Z+P),\qquad Y=-\kappa\,(\Im Z+C).
\]
Hence $2YC=-\kappa\,\big(2C\,\Im Z+2C^2\big)\le\tfrac12\kappa\,(\Im
Z)^2$, because $\tfrac12x^2+2Cx+2C^2=\tfrac12(x+2C)^2\ge0$. So
$2\av{YC}\le\tfrac12(1+\eta)\norm Z^2$, and by Lemma~\ref{s:fluxlem} it
remains to prove that $|\flux|\le6\epsilon\quant$.

By Lemma~\ref{s:tame}, $v=yU+\int_0^y(P-U)\,\dd x$ and the vertical
mean of $P-U$ is zero. So
$yP-v=y\,(P-U)-\int_0^y(P-U)\,\dd x$. For fixed $t$, the
Cauchy--Schwarz inequality gives
$\int_0^1\big(\int_0^y(P-U)\,\dd x\big)^2\dy
\le\tfrac12\int_0^1(P-U)^2\dy$. Hence
$\norm{yP-v}\le(1+1/\sqrt2)\norm{P-U}\le2\norm{P-U}$. Next,
\[
 yX-v=y\kappa\,\Re Z+y\,(\kappa-1)\,P+(yP-v).
\]
The middle term is the dangerous one. Multiplied by $d$ it has norm
at most $\eta\norm{dV}$, which is why $\norm{dV}$ belongs to $\quant$.
With $|d|\le\epsilon$ we obtain
\[
 \norm{d\,(yX-v)}\le(1+\eta)\,\epsilon\norm Z+\eta\norm{dV}
 +2\epsilon\norm{P-U},\qquad
 \norm{d\,(yP-v)}\le2\epsilon\norm{P-U},
\]
and $\norm Y\le(1+\eta)(\norm Z+\norm C)$. By the Cauchy--Schwarz
inequality for the weight $w$,
\[
 |\flux|\le(1+\eta)\,\epsilon\norm Z\norm C+\eta\norm{dV}\norm C
 +2\epsilon\norm{P-U}\norm C
 +2(1+\eta)\,\epsilon\norm{P-U}\big(\norm Z+\norm C\big).
\]
Now $\norm{P-U}^2+\norm C^2=\norm{V-U}^2$. Each of the products
$\norm Z\norm C$, $\norm{P-U}\norm C$ and $\norm{P-U}\norm Z$ is at
most $\tfrac12\quant$, and
$\norm{dV}\norm C\le\tfrac32(\tfrac19\norm{dV}^2+\norm C^2)
\le\tfrac32\quant$. So
\[
 |\flux|\le\Big[\big(\tfrac52(1+\eta)+1\big)\epsilon
 +\tfrac32\eta\Big]\quant
 =\big(\tfrac{23}4+\tfrac52\eta\big)\,\epsilon\,\quant
 \le6\,\epsilon\,\quant ,
\]
because $\eta=\tfrac32\epsilon\le\tfrac3{160}$.
\end{proof}

\subsection*{The edge}
The edge term $\edge$ contains the trace $U$ and the difference
between $R$ and $r$, which is $R''/9$. We would like to integrate by
parts. But then $U$ would be differentiated, and its derivative is
not bounded by the oscillation with a good constant. So we first
replace $U$ by the weighted mean $W$. Its derivative
$W'=2\int_0^1C\dy$ is a mean of $C$, which is part of the oscillation.

\begin{lemma}[The edge]\label{s:edgelem}
\lean{mapping/Universality/MeanMoments,mapping/Universality/SlopeTransfer,mapping/Universality/EdgeDerivative,mapping/Universality/EdgeColumn,mapping/Universality/StripEdge}
Assume \textup{(S1)} and \textup{(S2)} with $\epsilon<3$. Then
\begin{equation}\label{s:edgeeq}
 \edge\ge-\frac12\norm{V-U}^2+\frac19\norm{dV}^2-\epsilon\,\quant .
\end{equation}
\end{lemma}

\begin{proof}
For positive numbers $R,r$ and real numbers $U,W$,
\[
 \left(\frac Rr-1\right)U^2+(U-W)^2-\left(1-\frac rR\right)W^2
 =\left(\sqrt{\tfrac Rr}\,U-\sqrt{\tfrac rR}\,W\right)^2\ge0 .
\]
Integrating against $w$ and using \eqref{s:smalleq} gives
\[
 \edge\ge-\norm{U-W}^2+\frac19\rint w\,(d^2-d')\,W^2\dt .
\]
Since $w\,d=w'$, we have $w\,d'=w''-w\,d^2$. Lemma~\ref{s:parts} with
$\omega=w'$ and $f=g=W$ gives
$\rint w''W^2\dt=-2\rint w\,d\,WW'\dt$. Here $w'$ and $w''=w\,(d'+d^2)$
are bounded by Lemma~\ref{s:small}. Hence
\[
 \rint w\,(d^2-d')\,W^2\dt=2\rint w\,dW\,(dW+W')\dt
 \ge\norm{dW}^2-\norm{W'}^2 ,
\]
because $2x\,(x+x')\ge x^2-x'^2$ for real numbers $x$, $x'$. So
\[
 \edge\ge-\norm{U-W}^2-\tfrac19\norm{W'}^2+\tfrac19\norm{dW}^2 .
\]
Since the vertical mean of $P-U$ is zero and $2\int_0^1(1-y)\dy=1$,
Lemma~\ref{s:tame}\,(iv) gives $W-U=\int_0^1(1-2y)\,(P-U)\dy$. By the
Cauchy--Schwarz inequality in height,
$\norm{U-W}^2\le\tfrac13\norm{P-U}^2$ and
$\norm{W'}^2\le4\norm C^2$. The first two terms are therefore at
least $-\tfrac13\norm{P-U}^2-\tfrac49\norm C^2\ge
-\tfrac12\norm{V-U}^2$.

It remains to pass from $W$ to $V$ in the last term. By
$|d|\le\epsilon$ and the triangle inequality,
$\norm{d\,(V-W)}\le\epsilon\,(\norm{V-U}+\norm{U-W})
\le2\epsilon\norm{V-U}$. Hence
$\norm{dW}\ge\norm{dV}-2\epsilon\norm{V-U}$, and so
$\norm{dW}^2\ge\norm{dV}^2-4\epsilon\norm{dV}\norm{V-U}$, whether the
right side of the former inequality is positive or not. Finally
$\norm{dV}\norm{V-U}\le\tfrac32(\tfrac19\norm{dV}^2+\norm{V-U}^2)
\le\tfrac32\quant$, and $\tfrac19\cdot4\cdot\tfrac32\le1$.
\end{proof}

\subsection*{The sign}
We can now add up. The mismatch pays twice the oscillation by
Lemma~\ref{s:osc}. The edge takes back half of an oscillation and gives
the slope term. What is left is one sixth of $\quant$, minus the
errors.

\begin{proposition}[The sign]\label{s:sign}
\lean{mapping/Universality/StripSign}
Assume \textup{(S1)} and \textup{(S2)} with $\epsilon\le1/80$. Then
\begin{equation}\label{s:signeq}
 \edge+\norm Z^2-\norm{V-U}^2
 \ge\left(\frac16-\frac{49}4\,\epsilon\right)\quant
 \ge\frac1{80}\,\quant\ge0 .
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{s:edgelem},
\[
 \edge+\norm Z^2-\norm{V-U}^2
 \ge\norm Z^2-\tfrac32\norm{V-U}^2+\tfrac19\norm{dV}^2
 -\epsilon\quant=(1-\epsilon)\quant-\tfrac52\norm{V-U}^2 .
\]
By Lemma~\ref{s:osc},
\[
 3\norm{V-U}^2\le\norm{V-U}^2+\big(1+\tfrac32\epsilon\big)\norm Z^2
 +12\,\epsilon\,\quant\le\big(1+\tfrac{27}2\epsilon\big)\quant .
\]
Hence $\tfrac52\norm{V-U}^2\le(\tfrac56+\tfrac{45}4\epsilon)\quant$,
and the left side of \eqref{s:signeq} is at least
$(\tfrac16-\tfrac{49}4\epsilon)\quant$. For $\epsilon\le1/80$ the
bracket is at least $\tfrac16-\tfrac{49}{320}=\tfrac{13}{960}
>\tfrac1{80}$.
\end{proof}

\section{The first variation and the central comparison}\label{s:variationsec}\index[subject]{central strip!first variation}
\stab{
\isymdef{E sigma a}{\E_\reg(a)}\isymdef{N a y}{N(a,y)}\isymdef{iota j y}{\iota_j(y)}\isym{n}{n}\isymdef{A}{A}%
$\E_\reg(a)$ & Energy of the moving differential against the regularized moving density, on the lower half $\R\times(0,a)$.\\
$N(a,y)$ & Contribution of the horizontal line of height $y$ to this energy.\\
$\iota_j(y)$ & The height above the bottom of layer $j$ of the point sent to height $y$ in $S_1$. It equals $y$ for even $j$ and $1-y$ for odd $j$.\\
$n,\ A$ & The output density \eqref{s:explicitn} on $S_1$ and its horizontal part, which only depends on $t$.\\
}
We return to the path of Section~\ref{s:movingsec}, with $1<b\le2$. The
restriction of $m_{\rm c}$ to $\R\times[0,b]$ is positive and
continuous, and it satisfies the inequality in hypothesis (b). It is
also bounded. Indeed, by (b), the integral of $m_{\rm c}$ over the
points of $S_{2b}$ at distance less than one from a given point $z$
is at least $\tfrac\pi2e^{-\epsilon}m_{\rm c}(z)$, and $m_{\rm c}$ is
integrable. So Lemma~\ref{s:avg} applies.

The density $m_{\rm c}$ may be very small far away, and then we do not
know beforehand that the energy is finite along the path. For this
reason we first add a constant $\reg>0$ to $m_{\rm c}$. Until the
proof of Proposition~\ref{s:central} below, $\reg$ is fixed, and
$r_a$, $R_a$ and $m^{[a]}$ denote the objects of Lemma~\ref{s:avg} for
the data $m_{\rm c}+\reg$. By part (iv) of that lemma they differ from
those for $m_{\rm c}$ by the constant $\reg b/a$, so that
$m^{[a]}\ge\reg$ and $m^{[b]}=m_{\rm c}+\reg$. The energy of the lower
half is
\[
 \E_\reg(a)=\int_{\R\times(0,a)}\frac{|q^{[a]}|^2}{m^{[a]}}\dA
 \qquad(1\le a\le b).
\]

To compute its derivative we pass to units of $a$. Fix $a$, and for
$t\in\R$ and $z=t+\ii y\in\overline{S_1}$ put
\begin{equation}\label{s:units}
 U(t)=a^2\,u_a(at),\qquad m(z)=a^2\,m^{[a]}(at,ay).
\end{equation}

\begin{lemma}[Units of $a$]\label{s:unitslem}
\lean{mapping/Universality/ScaleSymbol,mapping/Universality/ScaleSynthesis,mapping/Universality/ScaleWeight,mapping/Universality/UnitsOfHeight}
The pair \eqref{s:units} satisfies \textup{(S1)} and \textup{(S2)} of
Section~\ref{s:scalesec}, with the $\epsilon$ of hypothesis
\textup{(b)}. The objects of that section are
\[
 q(z)=a^2\,q^{[a]}(az),\qquad V(z)=-a^3\,(\p_aq^{[a]})(az),\qquad
 r(t)=a^2\,r_a(at),\qquad R(t)=a^2\,R_a(at).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{s:moving}\,(ii) and the change of variable
$\xi\mapsto\xi/a$,
\[
 U(t)=a^2\four\widehat u_a(\xi)\,e^{\ii at\xi}\dxi
 =\four a\,\widehat u_a(\xi/a)\,e^{\ii t\xi}\dxi .
\]
So $U$ is real and has the symbol
$\widehat U(\xi)=a\,\widehat u_a(\xi/a)$, which by
Lemma~\ref{s:moving}\,(i) is at most $4c_0\,e^{-(\beta-b+a)|\xi|/a}$ in
modulus. The rate $(\beta-b+a)/a$ is larger than one. This is (S1).
The same change of variable in \eqref{s:qa} and in \eqref{s:dqa} gives
\[
 q^{[a]}(az)=\frac1{a^2}\four\widehat U(\xi)\,e^{\xi}e^{\ii z\xi}\dxi,
 \qquad
 (\p_aq^{[a]})(az)=-\frac1{a^3}\four\frac{\xi}{\sinh\xi}\,
 \widehat U(\xi)\,e^{\ii z\xi}\dxi ,
\]
which are the formulas for $q$ and $V$, by \eqref{s:qV}. The function
$m$ is continuous, bounded, and at least $a^2\reg$. By
Lemma~\ref{s:avg}\,(iii) it satisfies
$m(z')\le e^{(a\epsilon/b)|z-z'|}m(z)$, and $a\le b$. This is (S2).
Its trace on $y=1$ is $a^2r_a(at)$, and a change of variable in the
convolution gives $K_1*r=a^2\,(K_a*r_a)(a\,\cdot)$.
\end{proof}

\begin{lemma}[First variation]\label{s:var}
\lean{mapping/Universality/VariationIdentity,mapping/Universality/EdgeScaling,mapping/Universality/RateScaling,mapping/Universality/EnergyPrimitive,mapping/Universality/EnergyRows,mapping/Universality/CostIntegrals}
The function $\E_\reg$ is of class $C^1$ on $[1,b]$, and
\begin{equation}\label{s:vareq}
 a\,\E_\reg'(a)=\edge+\norm Z^2-\norm{V-U}^2 ,
\end{equation}
where the right side is formed as in Section~\ref{s:scalesec} from the
pair \eqref{s:units}.
\end{lemma}

\begin{proof}
\emph{The contribution of a horizontal line.} For $1\le a\le b$ and
$0\le y\le b$ put
\[
 N(a,y)=\rint\frac{|q^{[a]}(t+\ii y)|^2}{m^{[a]}(t,y)}\dt .
\]
We claim that $N$ is continuous, and that it has a continuous partial
derivative
\begin{equation}\label{s:dN}
 \p_aN(a,y)=\rint\left(
 \frac{2\Re\big(\overline{q^{[a]}}\,\p_aq^{[a]}\big)}{m^{[a]}}
 +\frac{|q^{[a]}|^2\,R_a}{a\,(m^{[a]})^2}\right)(t+\ii y)\dt .
\end{equation}
By \eqref{s:qa} and \eqref{s:dqa}, the functions
$q^{[a]}(\cdot+\ii y)$ and $\p_aq^{[a]}(\cdot+\ii y)$ have the symbols
\[
 \widehat u_a(\xi)\,e^{(a-y)\xi}\qquad\text{and}\qquad
 -\frac{\xi}{\sinh(a\xi)}\,\widehat u_a(\xi)\,e^{-y\xi} .
\]
The second symbol is the derivative of the first with respect to $a$.
Both depend continuously on $(a,y)$, and by the proof of
Lemma~\ref{s:moving} they are at most a constant times
$(1+|\xi|)\,e^{-(\beta-b)|\xi|}$, uniformly in $(a,y)$. By
Plancherel's theorem (F3), the norm in $L^2(\R)$ of a function with a
square integrable symbol is $(2\pi)^{-1/2}$ times the norm of the
symbol. So, by dominated convergence applied to the symbols, both
functions belong to $L^2(\R)$ and depend continuously on $(a,y)$ in
the norm of $L^2(\R)$. By the mean value theorem the difference
quotients in $a$ of the first symbol are dominated by the same bound.
Hence the map $a\mapsto q^{[a]}(\cdot+\ii y)$ is continuously
differentiable with values in $L^2(\R)$, and its derivative is
$\p_aq^{[a]}(\cdot+\ii y)$.

Now the weights. By Lemma~\ref{s:avg},
$m^{[a]}(\cdot,y)=m_{\rm c}(\cdot,y)+\reg+\int_a^bR_h\dhh$, where
$h\mapsto R_h$ is continuous for the supremum norm, and
$y\mapsto m_{\rm c}(\cdot,y)$ is continuous for the supremum norm by
hypothesis (b). Since $m^{[a]}\ge\reg$, the bounded function
$1/m^{[a]}(\cdot,y)$ depends continuously on $(a,y)$ in the supremum
norm, and it is continuously differentiable in $a$ in this norm, with
derivative $R_a/(a\,(m^{[a]})^2)$ by \eqref{s:dma}.

The expression $\rint f\,\overline g\,\omega\dt$ is linear in each of
$f$, $\overline g$ and $\omega$, and it is at most
$\norm f_{L^2}\norm g_{L^2}\sup|\omega|$. So the product rule applies
to $N(a,y)$, with $f=g=q^{[a]}(\cdot+\ii y)$ and
$\omega=1/m^{[a]}(\cdot,y)$. This proves the claim.

\emph{The derivative of the energy.} By definition
$\E_\reg(a)=\int_0^aN(a,y)\dy$. Since $N$ and $\p_aN$ are continuous
on $[1,b]\times[0,b]$, the function $\E_\reg$ is of class $C^1$ and
\[
 \E_\reg'(a)=N(a,a)+\int_0^a\p_aN(a,y)\dy .
\]
The first term is the contribution of the moving edge. Since
$q^{[a]}(t+\ii a)=u_a(t)$ and $m^{[a]}(t,a)=r_a(t)$, it equals
$\rint u_a^2/r_a\dt$.

\emph{Units of $a$.} Substitute $t=at'$ and $y=ay'$ and use
Lemma~\ref{s:unitslem}. We get
\[
 N(a,a)=\frac1a\rint\frac{U^2}{r}\dt,\qquad
 \int_0^a\p_aN(a,y)\dy=\frac1a\sint\left(
 \frac{|q|^2\,R}{m^2}-\frac{2\Re(\overline q\,V)}{m}\right)\dA .
\]
Since $R/m^2=w/\kappa^2$ and $1/m=w/\kappa$, the last integrand is
$w\,(|q/\kappa|^2-2\Re(\overline{q/\kappa}\,V))=w\,(|Z|^2-|V|^2)$.
Therefore
\[
 a\,\E_\reg'(a)=\rint\frac{U^2}{r}\dt+\norm Z^2-\norm V^2
 =\left(\rint\frac{U^2}{r}\dt-\norm U^2\right)+\norm Z^2-\norm{V-U}^2
\]
by \eqref{s:pyth}, and the bracket is $\edge$ because $w=1/R$.
\end{proof}

With the mass returned to its own column one would have $R=r$, and
the edge term would vanish. Here the edge is weighed by $1/r$ and the
interior by $1/R$, and $\edge$ is the difference.

\begin{proof}[Proof of Proposition~\ref{s:central}]
\emph{The case $b=1$.} Put $n_{\rm c}=2\,m_{\rm c}|_{S_1}$. It belongs
to $\M(S_1)$ by Proposition~\ref{s:import}\,(i) and (ii). By
\eqref{s:ordertwo},
$\T_2\stripQ _{\rm c}=2\,\stripQ _{\rm c}|_{S_1}$. Since $\stripQ _{\rm c}$ and $m_{\rm c}$
are symmetric, the mass of $n_{\rm c}$ and the energy of
$(2\stripQ _{\rm c}|_{S_1},n_{\rm c})$, which is
$2\sint|\stripQ _{\rm c}|^2/m_{\rm c}\dA$, are the mass and the energy of
$(\stripQ _{\rm c},m_{\rm c})$ on $S_2$.

\emph{The energy for $1<b\le2$.} Let $\reg>0$. By
Lemmas~\ref{s:unitslem} and~\ref{s:var} and by Proposition~\ref{s:sign},
which applies because $\epsilon\le1/80$, the derivative of $\E_\reg$
is nonnegative on $[1,b]$. Hence $\E_\reg(1)\le\E_\reg(b)$. Let now
$m^{[1]}$ denote the density of Lemma~\ref{s:avg} for the data
$m_{\rm c}$ itself, without the constant. By part (iv) of that lemma
and by Lemma~\ref{s:moving}\,(iii), the inequality reads
\[
 \sint\frac{|q^{[1]}|^2}{m^{[1]}+\reg b}\dA
 \le\int_{\R\times(0,b)}\frac{|\stripQ _{\rm c}|^2}{m_{\rm c}+\reg}\dA
 \le\int_{\R\times(0,b)}\frac{|\stripQ _{\rm c}|^2}{m_{\rm c}}\dA
 =\tfrac12\,E_{S_{2b}}(\stripQ _{\rm c},m_{\rm c}).
\]
The last step uses the symmetry of $\stripQ _{\rm c}$ and $m_{\rm c}$. Let
$\reg$ decrease to zero. By monotone convergence,
\[
 \sint\frac{|q^{[1]}|^2}{m^{[1]}}\dA
 \le\tfrac12\,E_{S_{2b}}(\stripQ _{\rm c},m_{\rm c}).
\]
Put $n_{\rm c}=2\,m^{[1]}|_{S_1}$. Since
$\T_{2b}\stripQ _{\rm c}=2\,q^{[1]}$ by Lemma~\ref{s:moving}\,(iii), the left
side is $\tfrac12E_{S_1}(\T_{2b}\stripQ _{\rm c},n_{\rm c})$. This is the
inequality of the proposition.

\emph{The mass.} By Lemma~\ref{s:avg}\,(v) and the symmetry of
$m_{\rm c}$, the mass of $n_{\rm c}$ is twice the integral of
$m_{\rm c}$ over $\R\times(0,b)$, which is the mass of $m_{\rm c}$ on
$S_{2b}$.

\emph{The cone.} It remains to see that $n_{\rm c}\in\M(S_1)$. By
\eqref{s:transport},
\[
 n_{\rm c}=2\,m_{\rm c}|_{S_1}+2\int_1^bR_h\dhh ,
\]
where $R_h$ now belongs to the data $m_{\rm c}$. The first term
belongs to $\M(S_1)$ by Proposition~\ref{s:import}\,(i) and (ii). We
claim that for each $h\in[1,b]$ the function $z\mapsto R_h(\Re z)$ is
a generator of the second kind on $S_1$, in the sense of
Definition~\ref{cone}. Take $\phi(z)=z/h$, which maps $S_1$
injectively into $S_{1/h}\subset S_1$, and $\rho(x)=h^2R_h(hx)$. Then
$|\phi'|^2\rho(\Re\phi)=R_h(\Re z)$. As in Lemma~\ref{s:unitslem},
$\rho=K_1*r$ for $r(x)=h^2r_h(hx)$. By Lemma~\ref{s:avg}\,(ii) the
function $r$ is positive, bounded and continuous, and
$r(x')\le e^{(h\epsilon/b)|x-x'|}r(x)$ with $h\epsilon/b\le\epsilon$.
By Lemma~\ref{s:small}\,(i), $\rho$ is positive, of class $C^2$,
and
\[
 |(\log\rho)''|+\big((\log\rho)'\big)^2\le3\epsilon+2\epsilon^2<9 .
\]
This is \eqref{profile}. The function $h\mapsto R_h(t)$ is
continuous, hence measurable, and the second term of $n_{\rm c}$ is
positive and continuous, and it has finite mass, since $n_{\rm c}$
has. So this term is a measurable mixture of finite mass in the sense
of Definition~\ref{cone}. Its parameter space is $\Lambda=[1,b]$
with the measure $2\,\dd h/h$, and the generator with the parameter
$h$ is $z\mapsto R_h(\Re z)$. By Proposition~\ref{s:import}\,(i),
$n_{\rm c}\in\M(S_1)$.
\end{proof}

By Corollary~\ref{s:nonexp}, this completes the proof of the first
assertion of Theorem~\ref{s:smallangle}.

\subsection*{The density which the proof constructs}
Propositions~\ref{s:central} and~\ref{s:foldpair} assert that a density
with certain properties exists. Their proofs construct it, and the
construction does not look at the differential. We record the formula so we can follow this density
through many applications of the transfer operator or remove a
part of it. For an integer $j\ge0$ and $0<y<1$ let
\begin{equation}\label{s:zigzag}
 \iota_j(y)=y\quad\text{if $j$ is even},\qquad
 \iota_j(y)=1-y\quad\text{if $j$ is odd}.
\end{equation}
So $j+\iota_j(y)$ is the height of the point of the layer
$j<y<j+1$ which the folding of Corollary~\ref{s:folds} puts at the
height $y$.

\begin{proposition}[The density which the proof constructs]\label{s:explicit}
\lean{mapping/Universality/StripTheorem,mapping/Universality/ExplicitFolds,mapping/Universality/ZigzagDensity,mapping/Universality/HorizontalTerm,mapping/Universality/TransportProfile,mapping/Universality/TraceSeries}
Let $\halfstrip $, $k$ and $b$ be as in Proposition~\ref{s:foldpair}, so that
\eqref{s:range2} holds, and let $\epsilon$ be the number \eqref{s:eps}.
Let $\stripQ \in A^1(S_{2\halfstrip })$ and $m\in\M(S_{2\halfstrip })$ be symmetric, with
$E(\stripQ ,m)<\infty$, and let $m_{\rm c}(t,y)=m(t,y+k-1)$ for
$0\le y\le2b$. If $b>1$, let $r$ be the solution of the trace equation
\eqref{s:traceeq} for the data $m_{\rm c}$, and let $R_h=K_h*r_h$ for
$1\le h\le b$, as in Lemma~\ref{s:avg}. For $t+\ii y\in S_1$ put
\begin{equation}\label{s:explicitn}
 n(t,y)=2\sum_{j=0}^{k-1}m\big(t,\,j+\iota_j(y)\big)+A(t),
 \qquad A(t)=2\int_1^bR_h(t)\dhh ,
\end{equation}
where $A=0$ if $b=1$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item As in Proposition~\ref{s:foldpair}, $n$ belongs to $\M(S_1)$, its mass is the
mass of $m$, and $E_{S_1}(\T_{2\halfstrip }\stripQ ,n)\le E_{S_{2\halfstrip }}(\stripQ ,m)-L$.
\item The function $n-A$ belongs to $\M(S_1)$.
\item Let $b>1$. For each $h\in[1,b]$ the function $R_h$ is positive
and of class $C^2$, and
\[
 |(\log R_h)''|+\big((\log R_h)'\big)^2\le3\epsilon+2\epsilon^2
 \le\tfrac1{25} .
\]
For each $t$ the function $h\mapsto R_h(t)$ is continuous on $[1,b]$.
\item Let $b>1$. For $1\le h\le b$ and every real $t$,
\[
 m(t,h+k-1)\le r_h(t)\le\big(1+\tfrac\epsilon3\big)\,R_h(t).
\]
Moreover $r=\sum_{j\ge0}\Aa^jr^0$, where $r^0_a=m_{\rm c}(\cdot,a)$
and $\Aa$ is the operator of \eqref{s:traceeq}. All the terms of this
series are nonnegative functions, and it converges at every point of
$[1,b]\times\R$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) We go back to the proof of Proposition~\ref{s:foldpair}. The
density constructed there is $n=m_0+\dots+m_{k-2}+n_{\rm c}'$. By
their definition, $m_j(t,y)=2\,m(t,j+\iota_j(y))$ for
$0\le j\le k-2$. The last term is
$n_{\rm c}'=\Rf_1^{\,k-1}n_{\rm c}$, where $n_{\rm c}$ is the density
which the proof of Proposition~\ref{s:central} constructs for the pair
$(\stripQ _{\rm c},m_{\rm c})$. That construction gives $2\,m_{\rm c}|_{S_1}$ if $b=1$ and
$2\,m_{\rm c}|_{S_1}+2\int_1^bR_h\dhh$ if $b>1$. The reflection
$\Rf_1$ replaces $y$ by $1-y$ in a density, and it does not change a
function of $t$ alone. Hence
\[
 n_{\rm c}'(t,y)=2\,m_{\rm c}\big(t,\iota_{k-1}(y)\big)+A(t)
 =2\,m\big(t,\,k-1+\iota_{k-1}(y)\big)+A(t),
\]
and the sum of all the terms is \eqref{s:explicitn}. The three
properties are the conclusion of Proposition~\ref{s:foldpair}.

(ii) By the previous step,
$n-A=m_0+\dots+m_{k-2}+\Rf_1^{\,k-1}\big(2\,m_{\rm c}|_{S_1}\big)$.
Each term belongs to $\M(S_1)$ by Proposition~\ref{s:import}\,(i), (ii)
and (iii), as in the two proofs.

(iii) This was shown in the last step of the proof of
Proposition~\ref{s:central}. The function $\rho(x)=h^2R_h(hx)$ equals
$K_1*\tilde r$, where $\tilde r(x)=h^2r_h(hx)$ is positive, bounded and
continuous and satisfies
$\tilde r(x')\le e^{(h\epsilon/b)|x-x'|}\tilde r(x)$, with
$h\epsilon/b\le\epsilon$. By Lemma~\ref{s:small}\,(i) the function
$\rho$ is positive and of class $C^2$, and
$|(\log\rho)''|+((\log\rho)')^2\le3\epsilon+2\epsilon^2$. Now
$R_h(t)=h^{-2}\rho(t/h)$, so that
\[
 (\log R_h)'(t)=\frac1h\,(\log\rho)'(t/h),\qquad
 (\log R_h)''(t)=\frac1{h^2}\,(\log\rho)''(t/h),
\]
and $h\ge1$. This gives the first inequality. By
Corollary~\ref{s:slow}, $\epsilon\le1/80$, hence
$3\epsilon+2\epsilon^2\le\tfrac3{80}+\tfrac2{6400}<\tfrac1{25}$. The
family $R$ belongs to the space $\X$ by Lemma~\ref{s:avg}\,(i), so
$h\mapsto R_h(t)$ is continuous.

(iv) The first inequality is Lemma~\ref{s:avg}\,(ii), since
$m_{\rm c}(t,h)=m(t,h+k-1)$. For the second we apply the last
inequality in \eqref{s:Req} to the pair $\tilde r$, $\rho$ of the
previous step. It gives $\tilde r\le(1+\epsilon/3)\,\rho$, that is,
$r_h\le(1+\epsilon/3)\,R_h$. The proof of Lemma~\ref{s:avg}\,(i)
gives convergence of the series to $r$ in the space $\X$, whose
norm is the supremum norm. Its terms are nonnegative because
$r^0\ge0$ and the kernels $K_h$ are positive.
\end{proof}

\begin{remark}[The horizontal part and the choice of $k$]\label{s:choice}
The term $A$ in \eqref{s:explicitn} is the only part of the output
density which is not a copy of a piece of $m$. It carries the mass of
$m$ between the heights $k$ and $\halfstrip $, together with its mirror image,
and it only depends on $t$. If $\halfstrip $ is not an integer and
$k=\lfloor \halfstrip \rfloor$, this band has the height $\halfstrip -\lfloor \halfstrip \rfloor$,
which lies strictly between $0$ and $1$. If $\halfstrip $ is an integer and
$k=\halfstrip $, the band is empty and $A=0$, so folding
alone gives the output density. If $\halfstrip $ is an integer and $k=\halfstrip -1$, the band is the unit
layer below the middle line. So for every $\halfstrip \ge325\pi$ there is a
choice of $k$ which satisfies \eqref{s:range2} and for which the band
is not empty. A function of $t$ alone is easy to modify without
leaving the cone, and this is why the horizontal part is useful.
\end{remark}

\section{The strict inequality}\label{s:strictsec}\index[subject]{transfer operator!strict inequality}
We have kept the loss from just two layers. To see why they suffice,
look at the line where they meet.

\begin{proof}[Proof of Theorem~\ref{s:smallangle}]
Suppose that equality holds for $\stripQ\ne0$. By
Corollary~\ref{s:nonexp}, $\asym(q_0,q_1)$ has integral zero on
$S_1$. It is continuous and nonnegative, so it vanishes throughout
$S_1$. Both copies extend across $y=1$, where they are conjugates.
Consequently, for every real $t$,
\[
 0=\asym\big(q_0(t+\ii),q_1(t+\ii)\big)
   =4\,|\Im\stripQ^{\rm s}(t+\ii)|.
\]
Reflect this real trace in the middle line. The traces of
$\stripQ^{\rm s}$ at heights $1$ and $2\halfstrip-1$ agree. If $U$
denotes their common value as a function of $t$, then
Lemma~\ref{s:traces}\,(ii) gives
\[
 (e^{(2\halfstrip-2)\xi}-1)\,\widehat U(\xi)=0 .
\]
Since $\halfstrip>1$, the first factor vanishes only at zero.
The transform is continuous there by Lemma~\ref{s:traces}\,(i)
and integrability of $U$. Thus $\widehat U=0$, so $U=0$ by
Fourier uniqueness and continuity. By the identity theorem
$\stripQ^{\rm s}=0$. But then $\T_\ell\stripQ=0$, contradicting
equality for a nonzero input.
\end{proof}

\section{The scope of the small-angle argument}

\begin{remark}[The constants]\label{s:constants}
Nothing was optimized. The constants $6$ in Lemma~\ref{s:osc} and
$\tfrac{49}4$ in Proposition~\ref{s:sign} come from the Cauchy--Schwarz
inequality applied term by term, and the requirement
$\epsilon\le1/80$ is what makes the bracket in \eqref{s:signeq}
positive with these constants. Together with
$\epsilon\approx4\theta$ this gives the range \eqref{s:range}. The
argument itself only needs the bracket to be positive.
\end{remark}

\begin{remark}[Where the hypothesis on the order is used]\label{s:where}
The order enters in three places. In Corollary~\ref{s:slow} a large
$\halfstrip $ makes the central strip thin and hence $\epsilon$ small. In
Proposition~\ref{s:foldpair} we use $\halfstrip >b$, so that the differential
extends beyond the central strip and hypothesis (a) of
Proposition~\ref{s:central} holds. We use $k\ge3$ in
Proposition~\ref{s:foldpair} so that both layers in the last term of
\eqref{s:twolosses} lie outside the central strip. The argument on
the common edge needs only $\halfstrip>1$. The fold itself,
Corollary~\ref{s:folds}, holds for every $\halfstrip\ge1$.
\end{remark}

\begin{remark}[What the proof uses]\label{s:uses}
Proposition~\ref{s:import} collects the facts we need from
Chapter~\ref{ch:conformal}. The explicit strip chart saves us the
Riemann mapping theorem. Only Proposition~\ref{s:formula} uses
Chapter~\ref{ch:pullback}, through Proposition~\ref{p:period}.
Once we take Definition~\ref{s:transfer} as our starting point,
the contraction is independent of that chapter.

We use Tonelli, Fubini, monotone and dominated convergence,
differentiation under the integral and Cauchy--Schwarz. For the traces
we use Cauchy's theorem and formula on rectangles, the mean value and
identity theorems and the Fourier theorems (F1)--(F3).
Lemma~\ref{s:avg} uses the contraction principle in a Banach space.

In Lean we first prove Proposition~\ref{s:central} and then apply
it in \leanid{two_losses}. The strict inequality uses
\leanid{gap_trace} at the common edge and \leanid{two_lines}
for the Fourier argument.
\end{remark}

\begingroup
\newcommand{\ds}{\,\dd s}
\newcommand{\hyp}{\mathrm{hyp}}
\newcommand{\atanh}{\operatorname{arctanh}}
\newcommand{\bp}{\boldsymbol}
\newcommand{\PP}{\mathsf P}
\newcommand{\LL}{\mathsf L}
\newcommand{\KK}{\mathsf K}
\newcommand{\dv}{\,\dd v}

\section{One fold and one cut}\label{hc:sec:fold}\index[subject]{folding map!one fold and one cut}
We return to the question at the beginning of the chapter. Consider
$\ell=5$. After the first fold the central strip has height three.
On its lower half we keep the first unit and cut off the remaining
half unit. Where should its mass go? We shall return the mean of
each vertical segment to the same column. For shorter cuts we shall
also move a small fraction horizontally.

We use a single cut, polynomial fluxes and a regularization by a
constant. As before,
$\halfstrip$ is the half-height of the strip on which we are working.
In this section we remove one pair of outer layers at a time, so
$b=\halfstrip-1$ denotes the half-height immediately after one fold.
Once $2<\halfstrip<3$ this agrees with the central half-height in
the first proof. The excess $c=b-1$ is exactly the height we cut off.
\stab{
\isymdef{R a}{\Rf_a}\isym{Q s}{\stripQ^{\rm s}}\isym{U}{U_*}\isymdef{xi}{\xi}\isym{c}{c}\isym{b}{b}\isym{q}{q}\isym{m 0}{m_0}\isymdef{q sharp}{q^\sharp}\isym{V}{V}%
$\Rf_a,\ \stripQ^{\rm s},\ U_*,\ \xi$ & Reflection on $S_a$, symmetric part of $\stripQ$, its middle trace and horizontal frequency.\\
$c,\ b,\ q,\ m_0$ & Excess $\halfstrip-2$ in the last step, central half-height $1+c$ and restrictions of the symmetric pair translated down by one.\\
$q^\sharp,\ V$ & Half the central transfer and the field added per unit of cut length.\\
}
By Lemma~\ref{s:sym} we may take the differential and the
density symmetric. Indeed the transfer sees only the symmetric part,
and if that part vanishes the strict inequality holds for every
nonzero input. We also use the unit-mass formula \eqref{product}.
With $U_*$ the real trace at height $\halfstrip$, the multiplier
in \eqref{s:transfereq} gives
\begin{equation}\label{hc:transfer}
 \widehat{(\T_{2\halfstrip}\stripQ)_y}(\xi)=
  2e^{(1-y)\xi}\frac{\sinh(\halfstrip\xi)}{\sinh\xi}\widehat U_*(\xi),
  \qquad 0<y<1 .
\end{equation}
The subscript specifies the height. At zero frequency take the continuous
value of the quotient. As in Definition~\ref{s:transfer}, we can read
this formula by Fourier inversion before knowing that the output has
finite area.

The first fold is particularly useful here. It leaves a full unit of
space between the closed central strip and the original boundary.
For $\halfstrip \ge2$ set $b=\halfstrip-1$, $q(z)=\stripQ(z+\ii)$ and
$m_0(z)=m_{\rm old}(z+\ii)$ on $S_{2b}$, where $m_{\rm old}$ is
a symmetric unit density on $S_{2\halfstrip}$. Lemma~\ref{s:fold} reads
\begin{equation}\label{hc:fold}
       \T_{2\halfstrip}\stripQ=2\stripQ|_{S_1}+\Rf_1\T_{2b}q .
\end{equation}
Indeed, in \eqref{hc:transfer} one uses
$\sinh(\halfstrip \xi)=e^{b\xi}\sinh\xi+e^{-\xi}\sinh(b\xi)$.
For any symmetric density of finite mass, the costs of
$(2\stripQ,2m_{\rm old})$ on $S_1$ and $(q,m_0)$ on $S_{2b}$ add
to the original cost by symmetry. Here the cost means half the sum
of mass and energy, and the identity holds at every scale.
Taking the infimum gives $M_{S_1}(2\stripQ)+M_{S_{2b}}(q)\le M_{S_{2\halfstrip}}(\stripQ)$.
As $q\ne0$ for $\stripQ \ne0$, strict decrease at order $2b$ implies
strict decrease at order $2\halfstrip$ by the triangle inequality.

At order four the triangle inequality itself has a useful remainder.
It illustrates why we want a saving independent of the density.

\begin{lemma}[Two complete layers]\label{hc:four}
\lean{mapping/Universality/StripInduction,mapping/Universality/StrictStrip,mapping/Universality/TriangleLoss,mapping/Universality/FoldGap}
For $\halfstrip=2$ and symmetric $\stripQ \in A^1(S_4)$ put
$\stripQ_1(z)=\stripQ(z)$ and $\stripQ_2(z)=\stripQ(z+2\ii)$ on $S_1$.
Then $\T_4 \stripQ=2(\stripQ_1+\stripQ_2)$ and
\[
 M_{S_1}(\T_4 \stripQ)^2+
 4\left(\sint (|\stripQ_1|+|\stripQ_2|-|\stripQ_1+\stripQ_2|)\dA\right)^2
 \le M_{S_4}(\stripQ)^2 .
\]
The integral is positive unless $\stripQ=0$.
\end{lemma}
\begin{proof}
The transfer identity follows from \eqref{hc:transfer} and
$2\cosh\xi=e^\xi+e^{-\xi}$. Let $m_1,m_2$ be the same two
restrictions of a symmetric unit density. Then $2(m_1+m_2)$ is
admissible of mass one. Write $f=|\stripQ_1|+|\stripQ_2|-|\stripQ_1+\stripQ_2|$.
Cauchy--Schwarz gives
\[
 \frac{|\stripQ_1|^2}{m_1}+\frac{|\stripQ_2|^2}{m_2}
 \ge\frac{(|\stripQ_1|+|\stripQ_2|)^2}{m_1+m_2}
 \ge\frac{|\stripQ_1+\stripQ_2|^2+f^2}{m_1+m_2}.
\]
Integrate and multiply by two. Since $\sint(m_1+m_2)\dA=1/2$,
the last term contributes at least $4(\sint f\dA)^2$.
We can now take the infimum in \eqref{product}.

If the integral vanishes and $\stripQ \ne0$, continuity gives equality
in the complex triangle inequality everywhere. On a disk where
both coefficients are nonzero, $\stripQ_2/\stripQ_1$ is positive real, hence
constant. Thus $\stripQ(z+2\ii)=k \stripQ(z)$ on $S_2$ for some $k>0$.
On the line of height one symmetry gives equal moduli, so $k=1$.
Comparing the Fourier transforms of the rows of heights one and
three gives $(e^\xi-e^{-\xi})\widehat U_*(\xi)=0$. By continuity
$\widehat U_*=0$ even at zero, contradicting $\stripQ \ne0$.
\end{proof}

By induction in steps of two it remains to treat
\[
                  2<\halfstrip<3,\qquad c=\halfstrip-2,\qquad b=1+c.
\]

On the lower half $S_b$ we keep $S_1$ and remove the layer of
height $c$ above it. The formula for the differential is forced.
We have $\widehat q_y=e^{(b-y)\xi}\widehat U_*$ and
\begin{equation}\label{hc:source}
 q^\sharp=\tfrac12\T_{2b}q=q|_{S_1}+cV,\qquad
 \widehat V_y=e^{-y\xi}\frac{\sinh(c\xi)}{c\sinh\xi}\widehat U_* .
\end{equation}
This time use $\sinh(b\xi)=e^{c\xi}\sinh\xi+e^{-\xi}\sinh(c\xi)$.
Our freedom lies in the choice of density for $q^\sharp$.

\section{A constant that we can remove}\label{hc:sec:reg}
\stab{
\isym{epsilon}{\varepsilon}\isym{m}{m}\isym{v}{v}\isymdef{+}{+}\isym{r}{r}\isym{R}{R}\isym{lambda}{\lambda}\isym{D}{D}\isym{n}{n}\isym{X}{X}\isym{Y}{Y}\isym{P}{P}\isym{C}{C}%
$\varepsilon,\ m,\ v,\ +$ & Constant shift, shifted central density, downward coordinate and evaluation at height $b-cv$.\\
$r,\ R,\ \lambda,\ D,\ n$ & Mean in the removed layer, its convolution, fraction smoothed, returned profile and output density. A subscript zero indicates no shift.\\
$X,\ Y,\ P,\ C$ & Real and negative imaginary parts of $q$, real and imaginary parts of $V$.\\
}
Compare the two sides of the cut at the same horizontal coordinate.
A subscript $+$ on a field indicates evaluation at $t+\ii(b-cv)$,
where $0\le v\le1$. Both $v$ and the lower height $y$ run towards
the cut. For $\varepsilon\ge0$ use
\begin{equation}\label{hc:profile}
 \begin{gathered}
 m=m_0+\varepsilon,\qquad
 r(t)=\int_0^1m_+(t,v)\dv,\qquad
 R(t)=\int_\R\tfrac32e^{-3|s|}r(t-s)\ds,\\
 D=(1-\lambda)r+\lambda R,\qquad
 \lambda=\begin{cases}11/100&0<c\le4/25,\\0&4/25<c<1,\end{cases}
 \qquad n(t,y)=m(t,y)+cD(t).
 \end{gathered}
\end{equation}
The mean alone will work on most of the interval. Near order four
its second derivative can exceed our bound. We shall see why it
suffices to smooth eleven percent there.

\begin{lemma}[The two increments]\label{hc:increment}
\lean{mapping/Universality/CutProfile,mapping/Universality/CutMass,mapping/Universality/CutWeights,mapping/Universality/CutDomain}
The profiles in \eqref{hc:profile} are well defined and satisfy
\[
 r=r_0+\varepsilon,\quad R=R_0+\varepsilon,\quad
 D=D_0+\varepsilon,\quad n=n_0+b\varepsilon .
\]
At zero shift we have
\[
 \int_{S_1} n_0\dA=\int_{S_b}m_0\dA,\qquad
 c\int_\R r_0\dt\le \tfrac12 .
\]
All local density comparisons in Sections~\ref{hc:sec:geo}--\ref{hc:sec:ratios}
hold with the same constants at every shift.
\end{lemma}
\begin{proof}
The upper change of variables has absolute Jacobian $c$.
Thus $c\int r_0$ is the mass of the removed layer, at most half
the original mass by symmetry. The kernel has integral one, so it
preserves both constants and the integral of $r_0$ by Tonelli.
It is bounded, which gives existence at every $t$. This proves
the formulas, including $\varepsilon+c\varepsilon=b\varepsilon$.

For $\varepsilon>0$ add the summand
$|(\sqrt{\varepsilon}\,z)'|^2$ on the \emph{original} strip, before
taking restrictions. It is symmetric and is a generator there.
All geodesic comparisons are local estimates on positive mixtures
and use no mass bound. The convolution identities continue to hold
by the constant increments. The shifted density has infinite mass.
We use it only inside the estimates for the energies. Admissibility
and mass normalization will concern the unshifted pair alone.
\end{proof}

Write $q=X-\ii Y$ and $V=P+\ii C$. We record a decay fact to
make precise what can be done at infinity.
\begin{lemma}[Interior traces]\label{hc:tails}
\lean{mapping/Universality/CutDecay,mapping/Universality/CutFourier,mapping/Universality/CutWaves}
The fields $q$ on $0\le y\le b$ and $V$ on $0\le y\le1$ extend
holomorphically across the two edges of their respective strips.
Every fixed derivative tends to zero as $|t|\to\infty$, uniformly
in the indicated heights. Also $V(t,0)$ and $q^\sharp(t,1)$ are real.
\end{lemma}
\begin{proof}
Take horizontal lines at distance $\halfstrip-1/2=b+1/2$ from the old
middle line. The disk mean inequality and Fubini give integrable
traces there. Moving the Fourier transform of the middle trace to
one or the other of these lines gives
\[
             |\widehat U_*(\xi)|\le C_0e^{-(b+1/2)|\xi|}.
\]
Here we used the row formula of Lemma~\ref{s:traces}, which
follows by integrating the Cauchy--Riemann equation in height.
In \eqref{hc:source} the quotient $\sinh(c\xi)/(c\sinh\xi)$ lies
between zero and one by convexity. The inverse integrals for $q,V$
and all their fixed derivatives thus have integrable exponential
majorants even on slightly larger strips. Differentiation under the
integral gives the extensions. At each fixed height the
Riemann--Lebesgue lemma gives decay. The transformed rows depend
continuously on height in $L^1$ by the same majorants. The difference
of two inverse transforms is therefore small uniformly in $t$ when
the heights are close. Compactness of the height interval gives the
claimed uniform decay. Finally the two multipliers at the stated
edges are real and even, and $U_*$ is real.
\end{proof}

\section{From a column to the whole line}\label{hc:sec:global}
\stab{
\isymdef{I epsilon}{I_\varepsilon}\isymdef{O epsilon}{O_\varepsilon}\isymdef{V}{\mathcal V_*}\isymdef{H}{\mathcal H_*}\isym{G}{G}\isymdef{omega}{\omega_*}\isym{J}{\mathcal J}\isymdef{I}{\mathcal I}\isymdef{v log}{\mathfrak v_{\log}}\isymdef{h 0}{h_0}\isymdef{L t}{L_t}%
$I_\varepsilon,\ O_\varepsilon$ & Input and output energy per unit of height after bringing both pieces to $[0,1]$.\\
$\mathcal V_*,\mathcal H_*,G$ & Total vertical and horizontal fluxes and a primitive on the cut.\\
$\omega_*,\ \mathcal J,\ \mathcal I$ & Uniform lower bound in the middle half, horizontal primitive and the substrip $1/4<y<3/4$.\\
$\mathfrak v_{\log},\ h_0,\ L_t$ & Fixed field, step in a second difference and largest absolute value among the three arguments.\\
}
Identify $v$ with $y$ after the upper change of variable. The two
energy densities to compare are
\begin{equation}\label{hc:costs}
 I_\varepsilon=\frac{|q|^2}{m}+c\,\frac{|q_+|^2}{m_+},
 \qquad O_\varepsilon=\frac{|q^\sharp|^2}{n}.
\end{equation}
Both are continuous on the closed band. They need not be ordered
at a point. We will pay for the difference with derivatives. The
next statement gives the precise task for the local calculation.

\begin{proposition}[Local comparison]\label{hc:local}
\lean{mapping/Universality/CutSigns,mapping/Universality/CutCorrection,mapping/Universality/CutFlow,mapping/Universality/CutJointFlow}
Let $2<\halfstrip<3$ and take the symmetric pair of Section~\ref{hc:sec:fold}.
Then $n_0\in\M(S_1)$. There is a constant $\omega_*>0$ independent
of $\stripQ,m_{\rm old},\varepsilon$ such that for each $\varepsilon>0$
we can find fluxes $\mathcal V_*,\mathcal H_*$ and a function
$G$ of $t$ satisfying
\begin{align}
 I_\varepsilon-O_\varepsilon+
 c(\p_y\mathcal V_*+\p_t\mathcal H_*)&\ge
 \begin{cases}
 c\omega_*Y^2/r&1/4\le y\le3/4,\\
 0&\text{elsewhere in }[0,1],
 \end{cases}\label{hc:point}\\
 \mathcal V_*(t,1)-\mathcal V_*(t,0)&\le G'(t).\label{hc:jump}
\end{align}
The displayed partial derivatives and $\mathcal H_*$ are continuous
on the closed band. The function $G$ is differentiable and
\begin{equation}\label{hc:ends}
 \lim_{|t|\to\infty}\left(|G(t)|+
       \sup_{0\le y\le1}|\mathcal H_*(t,y)|\right)=0 .
\end{equation}
\end{proposition}

We prove Proposition~\ref{hc:local} at the end of
Section~\ref{hc:sec:cert}. First let us see why the two ends in
\eqref{hc:ends} are all that have to be controlled.

\begin{lemma}[Comparison on the line]\label{hc:line}
\lean{mapping/Universality/CutColumn,mapping/Universality/CutLine,mapping/Universality/CutStrip}
Suppose $f,g$ are continuous and nonnegative on $\R$. Let
$\mathcal J$ be differentiable with limit zero at both ends.
If $f\le g+\mathcal J'$ then $\int_\R f\dt\le\int_\R g\dt$
as extended nonnegative integrals.
\end{lemma}
\begin{proof}
The function $\mathcal J(t)-\int_0^t(f(s)-g(s))\ds$ is nondecreasing.
For $A>0$ this gives
\[
 \int_{-A}^A f\dt\le\int_{-A}^A g\dt+\mathcal J(A)-\mathcal J(-A).
\]
Let $A$ increase to infinity. Both integrals increase to their
limits and the last two terms tend to zero. This argument needs
no absolute integrability of $\mathcal J'$.
\end{proof}

\begin{proposition}[A saving before the infimum]\label{hc:cut}
\lean{mapping/Universality/CutEnergy,mapping/Universality/CutGain,mapping/Universality/CutBridge,mapping/Universality/CutReduction,mapping/Universality/StripInduction}
Let $2<\halfstrip<3$, $\stripQ \in A^1(S_{2\halfstrip})$ symmetric and\index[subject]{loss of norm!before minimization}
$m_{\rm old}\in\M(S_{2\halfstrip})$ symmetric of mass one.
With $\mathcal I=\R+\ii(1/4,3/4)$ the density $2n_0$ belongs to
$\M(S_1)$, has the mass of $m_0$ on $S_{2b}$ and satisfies
\begin{equation}\label{hc:saving}
 E_{S_1}(\T_{2b}q,2n_0)+
 8c^2\omega_*\left(\int_{\mathcal I}|\Im q|\dA\right)^2
       \le E_{S_{2b}}(q,m_0).
\end{equation}
\end{proposition}
\begin{proof}
Fix $\varepsilon>0$. Integrate \eqref{hc:point} first in $y$.
By \eqref{hc:jump} and differentiation on the compact interval,
\begin{align*}
 \int_0^1 O_\varepsilon\dy+
  c\omega_*\int_{1/4}^{3/4}\frac{Y^2}{r}\dy
 &\le\int_0^1 I_\varepsilon\dy+\mathcal J'(t),\\
 \mathcal J(t)&=c\left(G(t)+\int_0^1\mathcal H_*(t,y)\dy\right).
\end{align*}
Both column integrals and the extra integral on the left are
continuous and nonnegative. By \eqref{hc:ends} the primitive tends
to zero at both ends. Lemma~\ref{hc:line}, Tonelli and
Lemma~\ref{hc:increment} give
\begin{equation}\label{hc:regular}
 E_{S_1}(q^\sharp,n_0+b\varepsilon)
  +c\omega_*\int_{\mathcal I}\frac{Y^2}{r_0+\varepsilon}\dA
 \le E_{S_b}(q,m_0+\varepsilon)\le E_{S_b}(q,m_0).
\end{equation}
Now let $\varepsilon$ decrease to zero. Both terms on the left
increase to their unshifted values. No comparison between the
sizes of the two fluxes at different shifts is needed.

Since $\int_{\mathcal I}r_0\dA=\tfrac12\int_\R r_0\dt\le1/(4c)$,
Cauchy--Schwarz gives
\[
 4c\left(\int_{\mathcal I}|Y|\dA\right)^2
             \le\int_{\mathcal I}Y^2/r_0\dA .
\]
Double the resulting inequality, using $\T_{2b}q=2q^\sharp$,
homogeneity of the pair energy and symmetry of $q,m_0$.
The mass assertion follows from Lemma~\ref{hc:increment} and symmetry.
Admissibility follows from Proposition~\ref{hc:local} by scaling.
\end{proof}

To see why there can be no uniform factor less than one, we can
work directly on the dual side. This avoids a limiting family of
differentials. We use the fixed field from
Remark~\ref{p:fixed}. Here is a short way to
estimate its second differences.

\begin{lemma}[Sharpness on the tests]\label{hc:sharp}
\lean{mapping/Universality/CutLogField,mapping/Universality/CutSharp,mapping/Universality/CutOperator}
Let $\mathfrak v_{\log}(t)=t\log|t|$ for $t\ne0$, with value
zero at the origin. Its Zygmund seminorm is at most four and
$\mathcal P_\ell\mathfrak v_{\log}=\mathfrak v_{\log}$ for every
$\ell>0$. If $\ell>1$, any constant in the norm inequality for
$\T_\ell$ on the finite tests of Chapter~\ref{ch:pullback} is at
least one.
\end{lemma}
\begin{proof}
Fix a step $h_0>0$ and put $L_t=|t|+h_0$. For $|s|\le L_t$ we have
\[
 |\mathfrak v_{\log}(s)-s\log L_t|\le L_t-|s|.
\]
At zero this is immediate. Elsewhere it follows by multiplying
$\log(L_t/|s|)\le L_t/|s|-1$ by $|s|$. Subtract the same linear
function at all three points. The second difference has modulus
at most
\[
  4 L_t-|t+h_0|-2|t|-|t-h_0|\le4h_0.
\]
The field is continuous, and its second difference at one with step
one is $2\log 2$. Thus its dual size is finite and strictly positive.
Substitution gives the fixed field identity.

The exponential charts identify the transfer on finite tests
isometrically with the transpose of the centered pullback. Any
nonnegative bound for the former therefore bounds the latter in
dual size. Applying this to the fixed field and dividing by its
dual size proves the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{s:main}]
At $\halfstrip=2$ use Lemma~\ref{hc:four}. For $2<\halfstrip<3$
take a symmetric differential and a symmetric unit density of finite
energy. These suffice by Lemma~\ref{s:sym} and \eqref{product}.
In \eqref{hc:fold} add the reflected density $2\Rf_1 n_0$
to $2m_{\rm old}|_{S_1}$. This is an admissible density of mass
one. For positive $m_1,m_2$, Cauchy--Schwarz gives
\[
 \frac{|\stripQ_1+\stripQ_2|^2}{m_1+m_2}\le
             \frac{|\stripQ_1|^2}{m_1}+\frac{|\stripQ_2|^2}{m_2}.
\]
Apply this to \eqref{hc:fold} and use \eqref{hc:saving}.
The energy against the new density is finite. By
Proposition~\ref{s:import}\,(v) the output is integrable.
The gain in \eqref{hc:saving} survives for the full transfer. It depends only on the differential
and the order, so we can take the infimum in \eqref{product}. If the
gain vanishes, $q$ is real on the open strip $\mathcal I$.
Holomorphy and connectedness force $\stripQ$ to be constant and
integrability forces it to vanish. Section~\ref{hc:sec:fold} now gives
strict decrease for all the stated orders by induction, since at
each subsequent fold the inner differential has finite area and
is nonzero whenever the symmetric input is nonzero. The extension
is real linear by the Fourier formula and agrees with the transfer
on tests by Proposition~\ref{s:formula}.

Lemma~\ref{hc:sharp} shows that the operator norm is one. If we
propose any smaller nonnegative bound, it must fail on some nonzero
differential. Dividing by its norm gives a unit differential on
which the bound fails. Proposition~\ref{p:remains} gives the dual bound
on all Zygmund fields. Finiteness of the dual size of the pullback
then gives its Zygmund regularity.
\end{proof}

\section{Two corrections for the real part}\label{hc:sec:account}
\stab{
\isym{F}{F}\isymdef{F 1}{F_1}\isym{Theta}{\Theta}\isym{J}{J}\isym{H}{H}\isymdef{K}{K}\isymdef{D X}{D_X}\isymdef{D m}{D_m}\isym{w}{w}\isym{d}{d}\isymdef{e}{e}\isym{u}{u}\isymdef{u}{u_+}\isym{gamma}{\gamma}\isym{W}{W}\isym{rho}{\rho}\isymdef{delta 0}{\delta_0}\isymdef{Gamma}{\Gamma_*}%
$F,\ F_1,\ \Theta,\ J$ & Mean of $P$ from the base, its terminal value and the differences $P-F$, $X-F$.\\
$H,\ K,\ D_X,\ D_m$ & Upper fields and primitives of $X_+$ and $m_+/r$ in the downward coordinate.\\
$w,\ d,\ e,\ u,\ u_+,\ \gamma$ & Reciprocal of $r$, first and second derivatives divided by $w$ and the ratios $r/m,r/m_+,r/D$.\\
$W,\ \rho,\ \delta_0,\ \Gamma_*$ & Reciprocal of $R$, ratio $r/R$, logarithmic derivative of $W$ and upper bound for $\rho$ when smoothing.\\
}
We now construct the fluxes of Proposition~\ref{hc:local}. Use means
over a fixed interval, including at zero height. Put
\[
 \begin{gathered}
 F(t,y)=\int_0^1 P(t,sy)\ds,\quad F_1(t)=F(t,1),\qquad
 \Theta=P-F,\qquad J=X-F,\\
 H=Y_+/c,\qquad K(t,v)=
       \frac{X_+(t,v)-\int_0^1 X_+(t,sv)\ds}{c},\\
 D_X(t,v)=\int_0^v X_+(t,s)\ds,\qquad
 D_m(t,v)=\int_0^v m_+(t,s)/r(t)\ds .
 \end{gathered}
\]
All the holomorphic fields entering these expressions and their
fixed derivatives decay uniformly by Lemma~\ref{hc:tails}. The same
holds for their means and derivatives, by differentiation on
$[0,1]$. For $D_m$ we only need its vertical derivative and endpoints.

\begin{lemma}[Matching at the cut]\label{hc:matchlemma}
\lean{mapping/Universality/CutMatching,mapping/Universality/CutWaves,mapping/Universality/CutSeam}
On the lower strip $y\p_yF=\Theta$ and $y\p_tF=C$.
At $y=v=1$ we have
\begin{equation}\label{hc:match}
 D_X=F_1,\qquad D_m=1,\qquad Y=cC,\qquad J=cK .
\end{equation}
\end{lemma}
\begin{proof}
Differentiate $yF=\int_0^y P(t,s)\ds$ and use
$\p_tP=\p_yC$ with $C(t,0)=0$. The reality of $q^\sharp(t,1)$
gives $Y=cC$ there. In the upper strip
$\p_vY_+=c\p_tX_+$, with $Y_+(t,0)=0$. Thus
\[
 \p_tD_X(t,1)=Y(t,1)/c=C(t,1)=F_1'(t).
\]
Both primitives tend to zero as $t\to+\infty$, so they agree.
The assertion for $J$ follows, and $D_m(t,1)=1$ by definition of $r$.
\end{proof}

Set $w=1/r$, $d=w'/w$, $e=w''/w$, $u=r/m$, $u_+=r/m_+$ and
$\gamma=r/D$. Primes denote horizontal derivatives. Also write
$W=1/R$, $\rho=r/R$, $\delta_0=W'/W$ and $\Gamma_*=127/100$.
For the exponential convolution, splitting at $t$ and differentiating
the two half-line integrals gives
\begin{equation}\label{hc:ode}
 |R'|\le3R,\qquad R''=9(R-r),\qquad
 W''=W\big(2\delta_0^2+9(\rho-1)\big).
\end{equation}
The inequality $\lambda(1-\rho)\le1-\gamma$ follows from convexity
of the reciprocal. A first completion of squares explains the choice
of flux. Applied with $(x,a)=(X,P)$ and $(Y,-C)$, the identity
\[
 \frac{ux^2-(x+ca)^2/(1/u+c/\gamma)}{c}
 =\frac{(ux-\gamma a)^2}{\gamma+cu}-\gamma a^2
\]
leaves a negative real term $-\gamma P^2$. But
$\p_y(yF^2)=P^2-\Theta^2$. Thus we can replace $P$ by the
difference $\Theta$ at the cost of a boundary term. The upper
mean in \eqref{hc:match} is exactly what we need to pay for it.

\begin{lemma}[The correction fluxes]\label{hc:correction}
\lean{mapping/Universality/CutAccounting,mapping/Universality/CutCorrection,mapping/Universality/CutDisplacement}
Suppose $\lambda\rho\le\lambda\Gamma_*$.
At $v=y$ put
\[
 \begin{split}
 \mathcal V&=w\left(\gamma yF^2+\lambda(1-\rho)y^3 F^2
                        -2F_1D_X+F_1^2D_m\right),\\
 \mathcal H&=\tfrac{\lambda}3 y^2 W' F^2 .
 \end{split}
\]
Then $\mathcal V(t,0)=0$, $\mathcal V(t,1)\le0$ and
\begin{equation}\label{hc:corrected}
 (I_\varepsilon-O_\varepsilon)/c+\p_y\mathcal V+\p_t\mathcal H
               \ge w\left(\mathcal Q+c^2u_+H^2\right),
\end{equation}
where the lower form is
\begin{equation}\label{hc:lowerform}
 \mathcal Q=
 \frac{(uY+\gamma C)^2}{\gamma+cu}
 -\gamma(C^2+\Theta^2)
 -\lambda\left(\frac{\Gamma_*}{6}C^2+\frac{y^2}3\Theta^2\right).
\end{equation}
\end{lemma}
\begin{proof}
At one the vertical flux is
$w(\gamma+\lambda(1-\rho)-1)F_1^2\le0$ by \eqref{hc:match}.
To verify \eqref{hc:corrected} subtract its right side from the left
and divide by $w$. Use $1/u+c/\gamma=n/r$, the square identity
above, \eqref{hc:ode} and Lemma~\ref{hc:matchlemma}. The result is
\begin{align*}
 &\frac{(uX-\gamma P)^2}{\gamma+cu}
       +\frac{(u_+X_+-F_1)^2}{u_+}\\
 &\quad+\lambda\left[
 \frac{y^2}3\big(3(\rho-1)F-\Theta\big)^2+
 \frac{\rho}6(2\delta_0yF+C)^2+
 \frac{\Gamma_*-\rho}6 C^2\right]\ge0 .
\end{align*}
For example the two terms involving $D_X,D_m$ contribute
$-2F_1X_++F_1^2/u_+$ and complete the upper square.
All these identities hold at zero by continuity.
\end{proof}

At fixed $u$, the derivative of $\mathcal Q$ in $\gamma$ is
$-u^2(Y-cC)^2/(\gamma+cu)^2-\Theta^2$. We will only need upper
bounds on $\gamma$. The proof of the required bound on $\rho$
is in Lemma~\ref{hc:halves}.

\section{The geometry available after one fold}\label{hc:sec:geo}
\stab{
\isym{h}{h}\isymdef{x}{x}\isym{sigma}{\sigma}\isymdef{Phi}{\Phi}\isym{psi}{\psi}\isym{beta}{\beta}\isym{tau}{\tau}\isymdef{P}{\PP}\isymdef{L}{\LL}\isymdef{K}{\KK}\isymdef{c}{c_-}\isymdef{c}{c_+}\isym{T}{T}\isymdef{alpha}{\alpha}\isym{chi}{\chi}\isym{p}{p}%
$h,x,\sigma,\Phi,\psi$ & Angular scale, distance below the old axis, reciprocal hyperbolic density, density per hyperbolic area and its logarithm.\\
$\beta,\tau,\PP,\LL,\KK$ & Geodesic comparison constant, arclength function and three functions of angular distance controlling vertical growth.\\
$c_-,c_+,T,\alpha,\chi,p$ & Endpoints of a block, upper bound on $\pi/2$, two angular parameters and horizontal slope bound.\\
}
We need to know how the density changes on a single vertical and
how fast its mean can change horizontally. Both questions concern
the original strip. We can first take a generator paired with its
reflection about the axis. This requires no global mass bound.
Lemma~\ref{hc:mixtures} below explains precisely how the estimates
pass to arbitrary mixtures and to constant shifts.

Write $h=\pi/(2\halfstrip)$. For now let $m_{\rm old}$ be one generator
averaged with its reflection and allow a constant summand. At
distance $x$ down the vertical from the original axis use
$\sigma=\cos(hx)/h$, $\Phi=\sigma^2(m_{\rm old}+\varepsilon)$ and
$\psi=\log\Phi$. We use the estimates of
Proposition~\ref{hc:directional}, which we prove in disk coordinates
in Section~\ref{hc:sec:disk}.
Along a unit speed geodesic, using dots for arclength derivatives and
$\beta=71/70$, they give
\begin{equation}\label{hc:geodesic}
 |\nabla_{\hyp}\psi|\le4,\qquad
 \ddot\Phi\le16\Phi,\qquad \ddot\psi\ge -4\beta^2+\dot\psi^2/4 .
\end{equation}
If $\Phi_i$ comes from a single summand of the mixture and $\tau$
is arclength, we also have
$\frac{\dd^2}{\dd\tau^2}\sqrt{\Phi_i}\le4\sqrt{\Phi_i}$.
Each generator is $C^2$ on the open strip. Positive finite sums
inherit \eqref{hc:geodesic}, since the logarithmic second derivative
of a sum is the weighted mean of the logarithmic second derivatives
plus the variance of the logarithmic slopes.
On the central strip the distance $x$ ranges up to $1+c$, which leaves a full unit
between us and the original boundary.

The vertical arclength from the axis to angular distance $z_0$ is
$\tau(z_0)=\atanh(\sin z_0)$. Put
\[
 \PP(z_0)=\frac{1+6\sin^2 z_0+\sin^4 z_0}{\cos^6 z_0},\qquad
 \LL(z_0)=(\cos^2 z_0)^{2\beta^2-1},\qquad
 \KK(z_0)=\frac{4\sin^2 z_0}{\cos^6 z_0}.
\]
We suppress the horizontal coordinate along a fixed vertical and
use $m[x]$ for $m(t+\ii(b-x))$.

\begin{lemma}[Vertical comparison]\label{hc:vertical}
\lean{mapping/Universality/CutPairProof,mapping/Universality/CutRayFlow,mapping/Universality/CutVertical,mapping/Universality/CutVerticalMeans}
For $0\le x_1\le x_2\le b$ and $p_1=4h/\cos(hx_1)$ we have
\[
 \frac{\LL(hx_2)}{\LL(hx_1)}
 \le\frac{m[x_2]}{m[x_1]}
 \le\frac{\PP(hx_2)}{\PP(hx_1)}
      -\KK(h(x_2-x_1))\,\frac{(\p_t\log m[x_1])^2}{p_1^2}.
\]
\end{lemma}
\begin{proof}
By symmetry $\dot\Phi(0)=0$. The numerator of the derivative of
$\Phi/\cosh(4\tau)$ starts at zero and has derivative
$(\ddot\Phi-16\Phi)\cosh(4\tau)\le0$. Since
$\cosh\tau(z_0)=\sec z_0$, this gives the ratio of the $\PP$'s
before the horizontal correction.

For the other direction take $k=\sin(hx)$, so that $\dot k=1-k^2$.
Put $\upsilon=\dot\psi$. We want $\upsilon\ge-4\beta^2 k$.
By \eqref{hc:geodesic} the derivative of
$(\cos^2(hx))^{-\beta^2}(\upsilon+4\beta^2 k)$, divided by its
positive cosine factor, is at least
\[
 \tfrac14(\upsilon+4\beta^2 k)^2+4\beta^2(\beta^2-1)k^2\ge0.
\]
The product starts at zero. It follows that
$\Phi/(\cos^2(hx))^{2\beta^2}$ is nondecreasing. Removing the
factor $\sigma^2$ gives the lower comparison.

To improve the upper bound we compare square roots. Let $\upsilon_i,\varpi_i$ be the two
components of the hyperbolic logarithmic gradient of $\Phi_i$ at
$x_1$, directed downwards and horizontally. If
$\Delta=\tau(hx_2)-\tau(hx_1)$, then
\[
 \sqrt{\Phi_i[x_2]/\Phi_i[x_1]}
       \le\cosh(2\Delta)+\tfrac14\upsilon_i\sinh(2\Delta).
\]
To see this, put $Z_i=\sqrt{\Phi_i}$. The derivative in arclength of
\[
 \dot Z_i\sinh(2(\tau(hx_2)-\tau))
 +2Z_i\cosh(2(\tau(hx_2)-\tau))
\]
is $(\ddot Z_i-4Z_i)\sinh(2(\tau(hx_2)-\tau))\le0$ on the given
interval. Compare its endpoint values.
After squaring the bound, average with weights proportional to the values at
$x_1$. The mean of $\upsilon_i$ is at most $4\tanh(4\tau(hx_1))$ by
the first comparison. The mean of $\upsilon_i^2$ is at most sixteen
minus the square of the mean of $\varpi_i$. The latter mean equals
$\sigma(x_1)\p_t\log m[x_1]$. The double angle formulas therefore
give the ratio of the $\PP$'s with a subtraction whose coefficient is
\[
 \frac{\cos^2(hx_1)}{\cos^2(hx_2)}\sinh^2(2\Delta)
     \ge \sec^2(h(x_2-x_1))\,\sinh^2(2\tau(h(x_2-x_1)))
     =\KK(h(x_2-x_1)).
\]
Here $\tau'$ and the derivative of $\log\sec$ are increasing.
\end{proof}

In a block $c_-\le c\le c_+$ take
\[
 T=11/7,\quad \alpha=\frac{Tc_+}{2+c_+},\qquad
 \chi=\frac{Tc_-}{2+c_-},\quad
 p=\frac{4T}{(2+c_-)(1-\chi^2/2+\chi^4/24-\chi^6/720)} .
\]
Then $\alpha\ge hc$ and $p\ge4h/\cos(hc)$. To see the latter, first
increase $\pi/2$ to $T$. The function
$(T-s)/\cos s$ is decreasing for $0\le s\le T/3$. In fact
$(T-s)\sin s\le T^2/3<1-(T/3)^2/2\le\cos s$.
Apply this with $s=Tc/(2+c)$, observing that $2(T-s)=4T/(2+c)$.
Finally bound the cosine below by its Taylor polynomial of degree
six at $\chi$. All Taylor bounds used here and in
Section~\ref{hc:sec:ratios} follow by successive integrations from
zero, starting with $\cos s\le1$.

\begin{lemma}[Horizontal derivatives]\label{hc:horizontal}
\lean{mapping/Universality/CutIntrinsic,mapping/Universality/CutRowPair,mapping/Universality/CutReflected}
For a reflected pair over a whole block we have
\begin{equation}\label{hc:d-e}
 |d|\le p,\qquad 2d^2-p^2(1+\alpha/4)
 \le e\le\tfrac34 d^2+\tfrac14 p^2(\beta^2+\alpha).
\end{equation}
These estimates also hold at the actual angle $\alpha=hc$ and
speed $p=4h/\cos(hc)$, before rounding either quantity up.
\end{lemma}
\begin{proof}
For a horizontal initial tangent the geodesic second derivative
of $\psi$ is $\sigma^2\p_{tt}\psi-\sigma(\p_x\sigma)\p_x\psi$.
The last term has absolute value at most $4\sin(hx)$.
Use \eqref{hc:geodesic} with $0\le x\le c$. For $\mu=\log m[x]$ this
gives
\[
 |\mu'|\le p,\quad \mu''+(\mu')^2\le p^2(1+\alpha/4),\quad
 \mu''-(\mu')^2/4\ge-p^2(\beta^2+\alpha)/4.
\]
For one reflected pair differentiation of the vertical average is
on a compact interval. The first two bounds pass to that average
by linearity after multiplication by the density. For the third,
the logarithmic second derivative of the average gains the variance
of the logarithmic slopes, and their mean square dominates the
square of their mean. Apply these facts to $r$ and use
$d=-(\log r)'$, $e=d^2-(\log r)''$.
\end{proof}

In a mixture we must justify differentiation in the horizontal
coordinate. The interval in height is compact, but the parameter
space for the generators need not even have finite measure.

\begin{lemma}[Passing from one reflected pair to a mixture]\label{hc:mixtures}
\lean{mapping/Universality/CutSlices,mapping/Universality/CutAverage,mapping/Universality/CutFubini,mapping/Universality/CutJensen,mapping/Universality/CutGenerator}
Let a symmetric positive mixture be finite at every point of the
original strip. Its mean $r$ is $C^2$ and satisfies \eqref{hc:d-e}.
At each fixed $t,y$ the four numbers
\begin{equation}\label{hc:fourcoords}
 \left(\frac{r'}r,\frac{r''}r,\frac{m}r,\frac{m_+}r\right)
       =\left(-d,2d^2-e,\frac1u,\frac1{u_+}\right)
\end{equation}
are a probability average of the corresponding numbers for single
reflected pairs. For a shift by $\varepsilon$ from the original
density, \eqref{hc:fourcoords} moves along the segment from its
unshifted value to $(0,0,1,1)$, with weight
$r_0/(r_0+\varepsilon)$ on the unshifted value.
\end{lemma}
\begin{proof}
Average each generator with its reflection, which leaves the
mixture unchanged. Denote the means of the resulting pairs by $r_i$
and the measure on the indices by $\varsigma$. The measure is
$\sigma$-finite because the generator values at one point form a
strictly positive integrable function. For the compact vertical
interval, continuity of the pairs in height and measurability in
$i$ give joint measurability. The gradient bound in \eqref{hc:geodesic}
compares each pair along this interval to its value at the axis
by a common factor. Thus $r(t)$ is finite and
$r(t)=\int r_i(t)\,\dd\varsigma(i)$ by Tonelli.

For $|s-t|\le1$, the first derivative bound for the pairs gives
$r_i(s)\le e^p r_i(t)$. The bounds on $d,e$ for the pairs now
dominate $|r_i'(s)|$ and $|r_i''(s)|$ by a common multiple of
$r_i(t)$. Their measurability follows by difference quotients.
Dominated convergence gives both derivatives of $r$ and their
continuity. Dividing the four integral identities by $r(t)$ gives
the weights $r_i(t)\,\dd\varsigma(i)/r(t)$.

In the first two coordinates of \eqref{hc:fourcoords}, the inequalities
\eqref{hc:d-e} say
\[
 |r'/r|\le p,\qquad r''/r\le p^2(1+\alpha/4),\qquad
 \tfrac54(r'/r)^2-r''/r\le p^2(\beta^2+\alpha)/4 .
\]
These describe a convex set. One can also integrate the supporting
lines to the parabola, using $s^2\ge 2as-a^2$ with $a$ equal to
the averaged slope. This only integrates linear combinations of
$r_i,r_i',r_i''$. Finally, the constant generator has coordinates
$(0,0,1,1)$ and mean $\varepsilon$ for a shift $\varepsilon>0$.
\end{proof}

\begin{remark}\label{hc:r-bounded}
The unshifted mean $r_0$ of the finite-mass pair is bounded.
Indeed $r_0(t)\le e^p r_0(s)$ on $[t,t+1]$. Integrate in $s$ and
use Lemma~\ref{hc:increment}. Thus each $r_0+\varepsilon$ is bounded
as well. This is the only global size estimate for $r$ used below.
\end{remark}

\section{The amount of smoothing}\label{hc:sec:blend}
\stab{
\isym{nu}{\nu}\isym{delta}{\delta}\isym{kappa}{\kappa}\isym{eta}{\eta}\isymdef{alpha circ}{\alpha_\circ}\isymdef{p circ}{p_\circ}\isymdef{R to}{R^\to}\isymdef{R leftarrow}{R^\leftarrow}\isymdef{l}{\mathfrak l}%
$\nu,\delta$ & Absolute logarithmic slopes of $r$ and $R$ divided by three.\\
$\kappa,\eta$ & Upper bound for the curvature constant and fraction of the unaltered profile.\\
$\alpha_\circ,p_\circ$ & Actual angular size of the cut and corresponding horizontal slope bound.\\
$R^\to,R^\leftarrow,\mathfrak l$ & Normalized future and past halves of the convolution and a lower comparison function for the future half.\\
}
If both $r''\le9r$ and $(1/r)''\le9/r$ hold, we can use $r$ itself.
Near order four the upper bound for $r''/r$ is a little too large.
To see where smoothing is needed, keep the actual angle in
\eqref{hc:d-e}. This also gives a short proof of the curvature
estimates that we can check directly in Lean.

\begin{lemma}[Three cubics]\label{hc:angles}
\lean{mapping/Universality/CutAngle,mapping/Universality/CutTaylor,mapping/Universality/CutRounded,mapping/Universality/CutGrowth,mapping/Universality/CutRiemann}
Let $0<c<1$, $\alpha_\circ=hc$, $p_\circ=4h/\cos\alpha_\circ$ and
$\kappa=283/1000$. Then
\[
 p_\circ\le22/7,\qquad p_\circ^2(1+\alpha_\circ/4)\le10,\qquad
 p_\circ^2(\beta^2+\alpha_\circ)/4\le9\kappa .
\]
If $c\ge4/25$, then $p_\circ^2(3+\beta^2+\alpha_\circ)/4\le9$.
In particular $r''\le9r$ and $(1/r)''\le9/r$ in this range.
\end{lemma}
\begin{proof}
We have $0\le\alpha_\circ\le11/21$ and $4h=2(\pi/2-\alpha_\circ)$.
As $\cos^2\alpha_\circ\ge1-\alpha_\circ^2$,
\[
 p_\circ^2(1-\alpha_\circ^2)\le4(T-\alpha_\circ)^2
                   \le4T^2(1-\alpha_\circ^2).
\]
The last inequality uses $(1+T^2)\alpha_\circ\le2T$.
For the other three estimates, consider
\[
       \mathsf r(1-s^2)-(T-s)^2(\mathsf q+s)
\]
with the following parameters. The last column gives the interval
on which we need positivity.
\[
 \begin{array}{ccl}
 \mathsf r&\mathsf q&\text{interval}\\\midrule
 10&4&[0,11/21]\\
 9\kappa&\beta^2&[0,11/21]\\
 9&3+\beta^2&[1/9,11/21]
 \end{array}
\]
Each cubic is concave there since $2T-\mathsf r-\mathsf q<0$ and the
cubic coefficient is $-1$. At the left endpoints their values are
$6/49$, $15737/2401000$ and $2645996/43758225$, respectively.
At $11/21$ all three exceed $1/10$.
Use $s=\alpha_\circ$, observing that $c\ge4/25$ implies
$\alpha_\circ\ge\pi/27>1/9$. Finally apply \eqref{hc:d-e} at the actual
angle and use $d^2\le p_\circ^2$ and $3+\beta^2>4$.
\end{proof}

\begin{lemma}[Two half-lines]\label{hc:halves}
\lean{mapping/Universality/CutBarrier,mapping/Universality/CutHalves,mapping/Universality/CutBlend}
For $0<c\le4/25$ put $\nu=|r'|/(3r)$ and $\delta=|R'|/(3R)$.
Then
\begin{equation}\label{hc:halves-eq}
 \rho\le \Gamma_*-\tfrac{11}{25}\nu^2,\qquad
 \rho\le\tfrac{103}{50}(1-\delta).
\end{equation}
\end{lemma}
\begin{proof}
Write $R^\to=R+R'/3$ and $R^\leftarrow=R-R'/3$.
Splitting the integral at zero gives
\[
 R^\to(t)=3\int_0^\infty e^{-3s}r(t+s)\ds,\qquad
 R^\leftarrow(t)=3\int_0^\infty e^{-3s}r(t-s)\ds .
\]
The equation $(R^\to)'=3(R^\to-r)$ lets us do the comparison
directly on this average. Recall $d=-r'/r$ and put
\[
 \mathfrak l=\frac{r}{\Gamma_*+d/4}.
\]
The denominator is at least $2/5$ by $|d|\le22/7$.
Lemmas~\ref{hc:horizontal} and~\ref{hc:angles} give
$d'+d^2/4\le9\kappa$.
Differentiating the proposed lower bound yields
\begin{align*}
 \frac{4(\Gamma_*+d/4)^2}{r}
   \big[\mathfrak l'-3(\mathfrak l-r)\big]
 &=12\Gamma_*(\Gamma_*-1)+(2\Gamma_*-3)d-d'-d^2/4\\
 &\ge12\Gamma_*(\Gamma_*-1)
      -(3-2\Gamma_*)\,22/7-9\kappa>0.
\end{align*}
Therefore $e^{-3t}(\mathfrak l-R^\to)$ is nondecreasing.
By Remark~\ref{hc:r-bounded}, $r$ is bounded. Since $R^\to$ is nonnegative, the upper limit of this product at $+\infty$ is at most zero. Hence $\mathfrak l\le R^\to$.
Reflect the real line to treat $R^\leftarrow$. We obtain
\[
 \rho\le (\Gamma_*\pm d/4)(1\pm R'/(3R)).
\]
Multiply each inequality by the
first factor of the other one and add. We obtain
$\rho\le \Gamma_*-9\nu^2/(16\Gamma_*)$, proving the first assertion.
Choose the sign giving $1-\delta$ for the second factor and use
$\Gamma_*+3\nu/4\le103/50$ to get the second.
\end{proof}

\begin{lemma}[The returned profile]\label{hc:admissible}
\lean{mapping/Universality/CutBlend,mapping/Universality/CutMixture,mapping/Universality/CutProfile}
For $0<c<1$ and every shift, $D$ in \eqref{hc:profile} satisfies the
profile condition. At zero shift it is integrable and $n_0\in\M(S_1)$. For $0<c\le4/25$ we also have
\begin{equation}\label{hc:gamma}
 \gamma\le\left(1-\lambda+
       \frac{\lambda}{\Gamma_*-(11/25)(d/3)^2}\right)^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
We have dealt with $c>4/25$. In the other case the additional bound
is Lemma~\ref{hc:halves}, since $\nu=|d|/3$. Set $\eta=1-\lambda$.
Since $r''\le10r$ and $R''=9(R-r)$, the upper bound $D''\le9D$
follows from $10\eta\le9$. The remaining condition is
$(D''+9D)D-2(D')^2\ge0$. From Lemmas~\ref{hc:horizontal} and~\ref{hc:angles},
$r''/(9r)\ge-\kappa+5\nu^2/4$. Dividing by $9R^2$, the desired
left side is therefore bounded below by
\[
 (\lambda+\eta\rho)
 [\lambda(2-\rho)+\eta\rho(1-\kappa+5\nu^2/4)]
             -2(\lambda\delta+\eta\rho\nu)^2.
\]
Put $\mathfrak b=103/50$. Since $2(1-\delta^2)\ge 2(1+\delta)\rho/\mathfrak b$,
this last expression is at least $\rho$ times
\[
 \lambda^2(2(1+\delta)/\mathfrak b-1)+
 \lambda\eta(3-\kappa+5\nu^2/4-4\delta\nu-\rho)
 +\eta^2\rho(1-\kappa-3\nu^2/4).
\]
This is affine on the triangle with vertices
$(\delta,\rho)=(0,0),(1,0),(0,\mathfrak b)$.
At the first vertex the minimum on $0\le\nu\le22/21$ is at zero.
At the second vertex the derivative is negative on that interval.
At the third the coefficient of $\nu^2$ is negative and there is no
linear term. Substitution of $0,22/21,22/21$, respectively, gives
values greater than $1/1000$ in each case. This proves the profile
condition. The two inequalities on second derivatives suffice since
$D''/D=(\log D)''+((\log D)')^2$ and
$(1/D)''D=-(\log D)''+((\log D)')^2$. At zero shift
Lemma~\ref{hc:increment} gives integrability. The identity injection
into $S_1$ realizes $D_0$. Restricting the old generators and adding
$cD_0$ gives $n_0\in\M(S_1)$.
\end{proof}

\section{Polynomial fluxes on both sides of the cut}\index[subject]{polynomial fluxes}
\stab{
\isymdef{A 1}{A_1}\isymdef{A 2}{A_2}\isymdef{L 1}{L_1}\isymdef{L 2}{L_2}\isymdef{L 3}{L_3}\isymdef{L 4}{L_4}\isym{zeta}{\zeta}\isymdef{alpha 0}{\alpha_0}\isymdef{L}{\mathcal L}\isymdef{W i}{W_i}\isymdef{B i}{B_i}\isym{f}{f}\isymdef{f}{f_*}\isymdef{f i}{\mathsf f_i}%
$A_1,A_2,L_1,L_2$ & Derivatives $y\p_yY,y\p_tY,y\p_t\Theta,y\p_t C$ in the lower strip.\\
$L_3,L_4$ & Derivatives $cv\p_t K,cv\p_t H$ in the upper strip.\\
$\zeta,\alpha_0,\mathcal L$ & Vertical variable on the indicated side, speed in the Cauchy--Riemann equations and associated complex derivative.\\
$W_i,B_i$ & Complex and real fields, with indices in the order of the tables.\\
$f,f_*,\mathsf f_i$ & Polynomial for one flux, its product with height and the endpoint value of the polynomial in row $i$, numbering from zero.\\
}
We need a pointwise lower bound on the right of
\eqref{hc:corrected} after adding a divergence. The two vertical
fluxes may cancel at the cut. For example
$Y^2=c^2H^2$ there, so
$\p_y(yY^2)$ below and $-\p_v(vc^2H^2)$ above give zero
together. The full set of derivatives will allow both Cauchy--Riemann
equations to enter the comparison.

The columns in the two quadratic forms are
\[
 \bp v=(Y,C,\Theta,A_1,A_2,L_1,L_2,J)^{\mathsf T},\qquad
 \bp v_+=(H,K,L_3,L_4)^{\mathsf T},
\]
where the scaled derivatives are as in the table. Take
$(\zeta,\alpha_0)=(y,1)$ below and $(v,c)$ above, with
$\mathcal L=\p_\zeta-\ii\alpha_0\p_t$. Each row is assigned a
parity. Upon reflection $q(z)\mapsto\overline{q(-\bar z)}$ a complex
field of parity zero is conjugated at the reflected point.
For parity one we take the negative of its conjugate. For real fields
this gives the usual even and odd transformation rules.
The horizontal line in each table separates the two strips.
\[
\begin{array}{c|c|c}
 W_i & \zeta \mathcal L W_i &\text{parity}\\ \hline
 \Theta+\ii C &-\Theta+\ii C&0\\
 A_1+\ii A_2 & A_1+\ii A_2&1\\
 L_1+\ii L_2 &2\ii L_2&1\\\hline
 K+\ii H&-K+\ii H&0\\
 L_3+\ii L_4&2\ii L_4&1
\end{array}
\qquad
\begin{array}{c|c|c|c}
 B_i&\zeta\p_\zeta B_i&\zeta\alpha_0\p_t B_i&\text{parity}\\ \hline
 Y&A_1&A_2&1\\
 C&L_1+C&L_2&1\\
 \Theta&-L_2-\Theta&L_1&0\\
 J&A_2-\Theta&-A_1-C&0\\\hline
 H&L_3+H&L_4&1\\
 K&-L_4-K&L_3&0
\end{array}
\]
For example $J=X-F$ gives $y\p_y J=A_2-\Theta$ and
$y\p_tJ=-A_1-C$. Harmonicity of $Y$ gives the second complex
row. For the third differentiate the first row in $t$ and use
$\mathcal L(y\p_tW_1)=\p_tW_1+y\p_t(\mathcal L W_1)$. Above the cut the change of orientation gives
$\p_v X_+=-c\p_tY_+$ and $\p_vY_+=c\p_t X_+$. They give
the last two real rows by integrating from $v=0$ and then the
last two complex rows as on the lower side.

\begin{lemma}[The boundary calculation]\label{hc:flux}
\lean{mapping/Universality/CutTables,mapping/Universality/CutRows,mapping/Universality/CutPolynomial,mapping/Universality/CutProducts}
Use the following additions in each strip. Each has its own real
polynomial $f$ of $\zeta$ and we write $f_*=\zeta f$.
\begin{enumerate}
\item For each $W_i$ use as partners $Z$ first every $W_j$ with
$j\ge i$, then all the real fields. Put $\mathfrak p_{ij}=0$ if the
parities agree and $\mathfrak p_{ij}=1$ otherwise. For
$Z_*=\ii^{\mathfrak p_{ij}} f_*W_i Z$ add
\[
         \Re(\mathcal L Z_*)+\alpha_0 d\Im Z_* .
\]
\item Next take all pairs of real fields $B_i,B_j$ with $j\ge i$,
writing $B_*=f_* B_iB_j$. For matching parities add in order
\[
  \p_\zeta B_*,\qquad \alpha_0(d\p_t+e)B_*.
\]
For opposite parities add in order
\[
  \alpha_0(\p_t+d)B_*,\qquad d\p_\zeta B_* .
\]
Each of the two additions in either display uses its own $f$.
\end{enumerate}
After multiplication by $w$, each addition is a divergence
$\p_\zeta\mathcal V_i+\p_t\mathcal H_i$. In the order above the
fluxes are
\[
\begin{array}{c|cc}
 & \mathcal V_i&\mathcal H_i\\\hline
\text{complex pair}&w\Re Z_*&\alpha_0w\Im Z_*\\
\text{same parity, first}&wB_*&0\\
\text{same parity, second}&0&\alpha_0 w'B_*\\
\text{opposite parity, first}&0&\alpha_0 wB_*\\
\text{opposite parity, second}&w'B_*&0 .
\end{array}
\]
Every vertical flux vanishes at $\zeta=0$.
At the cut we can use the six variables $C,\Theta,A_1,L_1,L_2,K$
and substitute
\begin{equation}\label{hc:seam}
 Y=c C,\qquad A_2=c L_2,\qquad J=c K,\qquad
 H=C,\qquad L_3=-A_1-C,\qquad L_4=c L_2 .
\end{equation}
\end{lemma}
\begin{proof}
Apply the product rule using $w'=dw$ and $w''=ew$.
Each vertical flux contains the factor $\zeta$. The two values at
one enter with a plus sign because both coordinates point towards
the cut. Formula \eqref{hc:seam} follows from \eqref{hc:match} and its
horizontal derivatives. For example
$L_3=c\p_t K=\p_tJ=-A_1-C$ at one.
\end{proof}

We use the integer data in \leanid{lean/mapping/m-four-coefficients.txt}. A block starts with
$100c_-,100c_+$ and an integer scale $N$. There follow $38$ rows
for the lower strip and $13$ for the upper one, in the order of
Lemma~\ref{hc:flux}, increasing the first index and then the second for
each fixed first index. A row $(a_0,\ldots,a_j,a',a'')$ specifies
\[
 f(\zeta)=\frac1N\left[
 \sum_{i=0}^j a_i\binom ji \zeta^i(1-\zeta)^{j-i}
                   +(a'c+a''c^2)\zeta^j\right].
\]
The two remaining rows give the values $f(1)$ used as multipliers
of the two horizontal derivatives
\[
 (\p_t+d)(C\Theta),\qquad (\p_t+d)(cCK)
\]
at the cut. The numbers arose from semidefinite optimization. Their
verification uses only integers and fractions.

\begin{lemma}[Cancellation]\label{hc:cancel}
\lean{mapping/Universality/CutPivots,mapping/Universality/CutSeam,mapping/Universality/CutJetCode}
Let $a_{\Theta},a_K$ be the respective values from the last two rows.
The sum of all the weighted vertical fluxes at one is $G'(t)$,
where all fields on the right are evaluated at the cut and
\begin{equation}\label{hc:traceG}
     G(t)=w(t)\big(a_{\Theta} C\Theta+a_K cCK\big)(t,1).
\end{equation}
\end{lemma}
\begin{proof}
We give an explicit elimination that works at every width.
Number the rows within a block from $0$ to $52$ and let $\mathsf f_i$
be the value at one of the polynomial in row $i$, including its scale.
In particular $\mathsf f_{51}=a_\Theta$ and $\mathsf f_{52}=a_K$.
Thirteen of the endpoint values suffice to enforce the cancellation.
First set
\begin{align*}
 \mathsf f_8&=\mathsf f_{13}=0,\qquad
 \mathsf f_{42}=-\mathsf f_7,\qquad
 \mathsf f_{32}=-\mathsf f_0-\mathsf f_5,\qquad
 \mathsf f_{34}=-\mathsf f_6,\\
 \mathsf f_{15}&=\mathsf f_2+\mathsf f_{51}-c\mathsf f_{14},\qquad
 \mathsf f_{16}=-c(\mathsf f_1+\mathsf f_{11})-\mathsf f_2-\mathsf f_{51},\\
 \mathsf f_{29}&=\mathsf f_{51}-c\mathsf f_{23},\qquad
 \mathsf f_{48}=c(\mathsf f_{52}-\mathsf f_{31})-c^2\mathsf f_{25},\\
 \mathsf f_{43}&=c\mathsf f_9-\mathsf f_1+\mathsf f_{10}+\mathsf f_{39}
                   +2\mathsf f_{42}+\mathsf f_{52},\\
 \mathsf f_{44}&=-c\mathsf f_{12}-\mathsf f_{17}-\mathsf f_{39}-\mathsf f_{52},
 \qquad \mathsf f_{49}=-c^2\mathsf f_{36}-\mathsf f_{38}-\mathsf f_{41}.
\end{align*}
The last substitution uses the values just obtained,
\[
 \mathsf f_{26}=-c^2\mathsf f_{18}+c(\mathsf f_3-\mathsf f_{20})+
 \mathsf f_0+\mathsf f_{38}-\mathsf f_{39}+\mathsf f_4+\mathsf f_{40}-
 \mathsf f_{42}+\mathsf f_{43}-\mathsf f_{45}-\mathsf f_{52}.
\]
To see where these equations come from, divide the vertical flux
at the cut by $w$, use \eqref{hc:seam} and subtract
\[
 \mathsf f_{51}(L_2\Theta+CL_1+dC\Theta)
   +\mathsf f_{52}(cL_2K+CL_3+dcCK).
\]
For instance the coefficients of $dC\Theta$ and $dCK$ are
$c\mathsf f_{23}+\mathsf f_{29}-\mathsf f_{51}$ and
$c^2\mathsf f_{25}+c(\mathsf f_{31}-\mathsf f_{52})+\mathsf f_{48}$.
The coefficient of $L_2^2$ is
$-c^2(\mathsf f_7+\mathsf f_{42})-c\mathsf f_8-\mathsf f_{13}$.
The remaining coefficients vanish by the same substitutions.
The lemma \texttt{pivot\_boundary} in \texttt{CutPivots.lean}
checks the full polynomial identity symbolically.

For each of the $32$ blocks the routine \texttt{check\_pivots}
verifies all thirteen equalities coefficient by coefficient in $c$.
There is a second check on the original rows. The remainder is
homogeneous quadratic in the six free variables, affine in $d$
and of degree at most four in $c$. Hence \texttt{check\_seam}
can test the six basis vectors and all pairwise sums at $d=0,1$
and $c=0,1,2,3,4$. Restoring $w$ makes the terms subtracted above
exactly the derivative in \eqref{hc:traceG}.
\end{proof}

\section{From continuous parameters to finitely many intervals}\label{hc:sec:ratios}\index[subject]{interval arithmetic!bounds on a finite partition}
\stab{
\isymdef{S}{S_-}\isymdef{S}{S_+}\isymdef{A}{\mathsf A}\isymdef{u max}{u_{\max}}\isymdef{u min}{u_{\min}}\isymdef{u top}{u_{\rm top}}\isym{theta}{\theta}\isymdef{theta i}{\theta_i}%
$S_-,S_+,\mathsf A$ & Polynomial bounds for the sine and the rational function giving $\PP$ in terms of the sine.\\
$u_{\max},u_{\min},u_{\rm top}$ & Upper and lower bounds for $u$ and a lower bound for $u_+$.\\
$\theta,\theta_i$ & Absolute slope in units of $p$ and the nodes used in the small blocks.\\
}
For a given block write
\[
 \begin{gathered}
 S_+(z_0)=z_0-z_0^3/6+z_0^5/120,\qquad
 S_-(z_0)=S_+(z_0)-z_0^7/5040,\\
 \mathsf A(z_0)=\frac{1+6z_0^2+z_0^4}{(1-z_0^2)^3},\qquad
 Z=S_+\left(\frac{T(1+c_+-y)}{2+c_+}\right).
 \end{gathered}
\]
The two polynomials bound the sine by alternation on $[0,2T/3]$.
We call the block small if $c_+\le4/25$. For the other blocks
we use the unsmoothed profile, with $c_-\ge4/25$. At the shared
endpoint $c=4/25$ we use the last small block, in accordance
with \eqref{hc:profile}.

\begin{lemma}[Ratio bounds]\label{hc:ratios}
\lean{mapping/Universality/CutEnvelope,mapping/Universality/CutRatios,mapping/Universality/CutVertical,mapping/Universality/CutDomain}
For every block we can take
\begin{align*}
 u_{\max}(y)&=\frac{1-\chi^2/3+\chi^4/15}
                   {(1-Z^2)(1-3Z^2/25)},\\
 u_{\rm top}(v)&=\frac{v+3\alpha^2 v^3}{\mathsf A(S_+(\alpha v))}
                    +1-v-\frac{28}{75}\alpha^2(1-v^3).
\end{align*}
In a small block, for any $0\le t_0\le\theta=|d|/p$ put
\[
 Z_0=S_-\left(\frac{157(1-y)}{100(2+c_+)}\right),\qquad
 u_{\min}(y,t_0)=
 \left(\mathsf A(Z)-\frac{4Z_0^2}{(1-Z_0^2)^3}t_0^2\right)^{-1}.
\]
In the remaining blocks take
\[
 u_{\min}(y)=\frac{1}{32\cdot10^9\,\mathsf A(Z)}
     \sum_{i=0}^{31}\left\lfloor10^9\mathsf A(S_-(i\chi/32))\right\rfloor .
\]
In other words $u_{\min}\le u\le u_{\max}$ and $u_+\ge u_{\rm top}$.
\end{lemma}
\begin{proof}
The ratio $u$ is the average of $m[cv]/m[1+c-y]$.
For $0\le x_1\le x_2$ the quotients
$\PP(hx_2)/\PP(hx_1)$ and $\LL(hx_1)/\LL(hx_2)$ increase
with $h$. We give the calculation used in Lean. Both
$-\log\LL$ and $\log\PP$ have increasing nonnegative derivatives.
For the former this follows from monotonicity of the tangent.
For the latter put $\mathsf{x}=\tan z_0$. Direct substitution gives
\[
 \PP(z_0)=1+9\mathsf{x}^2+16\mathsf{x}^4+8\mathsf{x}^6,\qquad
 (\log\PP)'(z_0)=\frac{2\mathsf{x}(24\mathsf{x}^4+32\mathsf{x}^2+9)}
   {8\mathsf{x}^4+8\mathsf{x}^2+1}.
\]
To compare the last quotient at $\mathsf{x}$ and $\mathsf{x}+\mathsf{s}$
with $\mathsf{s}\ge0$, clear the denominators in the difference.
All coefficients in $\mathsf{x},\mathsf{s}$ are nonnegative. Thus the two logarithmic derivatives
multiplied by the argument are increasing. We may first increase
$h$ to $T/(2+c)$ in both arguments. Only now do we round the two
arguments separately, since both increase with $c$.

Lemma~\ref{hc:vertical} now gives the upper bound from the average of
$\LL(\chi v)$ divided by $\LL(T(1+c_+-y)/(2+c_+))$.
In the numerator use
$\LL(z_0)\le\cos^2 z_0\le 1-z_0^2+z_0^4/3$.
For the denominator, $1-Z^2\ge24/100$ and
$2\beta^2-1<1+3/50$. On $[24/100,1]$ concavity gives
$x^{3/50}\ge1-3(1-x)/25$ by the endpoint test
$(24/100)^3>(9088/10000)^{50}$. This proves the assertion
for $u_{\max}$. Similarly the ratio of the $\PP$'s gives
$u\ge\int_0^1\PP(\chi v)\dv/\mathsf A(Z)$. A lower Riemann
sum gives the stated bound on the blocks with $\lambda=0$.

In a small block use the second term of the upper bound in
Lemma~\ref{hc:vertical}. Multiply that inequality by $m[cv]/r$
with $x_1=cv$, $x_2=1+c-y$, and integrate in $v$.
The first ratio is at most $\mathsf A(Z)$. As $x_2-x_1\ge1-y$,
the factor $\KK$ is at least $4Z_0^2/(1-Z_0^2)^3$ by
$\pi/2>157/100$. Also $p_1\le p$. The weighted mean of the
squares of the logarithmic slopes is at least $d^2$.
This gives the upper bound on $1/u$ and proves the formula.
The denominator is positive even for $t_0=1$ since $Z_0\le Z$
and $\mathsf A(Z)>4Z^2/(1-Z^2)^3$.

Finally $u_+(v)$ is the average of $m[cs]/m[cv]$ in $0\le s\le1$.
On $[0,v]$ bound the ratio below by $\PP(\alpha s)/\PP(\alpha v)$
using the same monotonicity. We have $\PP(z_0)\ge1+9z_0^2$
by the formula in terms of the tangent and $\tan z_0\ge z_0$.
On $[v,1]$ use the lower bound
$\LL(\alpha s)\ge1-(28/25)\alpha^2 s^2$ by Bernoulli's inequality.
Integration gives $u_{\rm top}$. All the denominators used in
these ratio bounds are positive. For $u_{\rm top}$ the first term
is positive at $v>0$, and the remaining terms are bounded below by
$(1-v)(1-(28/25)\alpha^2)$.

To pass from reflected pairs to the general case, use
Lemma~\ref{hc:mixtures}. In the small blocks first take $t_0=|d|/p$
for each pair. Its inequality is an upper bound on
$1/u+4Z_0^2(d/p)^2/(1-Z_0^2)^3$, a convex function of
\eqref{hc:fourcoords}. Averaging and then decreasing $t_0$ gives the
claim. All the other bounds are linear in the last two coordinates
after taking reciprocals. The same proof covers the constant shift.
\end{proof}

\begin{lemma}[Keeping $u$ fixed]\label{hc:vertices}
\lean{mapping/Universality/CutVertices,mapping/Universality/CutMesh,mapping/Universality/CutCorners,mapping/Universality/CutRepresent}
In a small block take the six nodes
\[
          \theta_i=\tfrac1{100}(0,40,60,76,90,100)_i,\qquad 0\le i\le5.
\]
For each node write $\theta_*$ for the preceding node, repeating
zero at the left end, and $\Delta_i$ for the largest distance
from $\theta_i$ to an adjacent node. At $d=p\theta_i$ use
\[
 \frac{e}{p^2}=2\theta_i^2-1-\alpha/4-\Delta_i^2/2,\qquad
 \frac{e}{p^2}=(3\theta_i^2+\beta^2+\alpha)/4 .
\]
At both vertices take $u_{\min}(y,\theta_*)\le u\le u_{\max}(y)$
and replace $\gamma$ in \eqref{hc:lowerform} by
\[
      \Gamma=\left(1-\lambda+
       \frac{\lambda}{\Gamma_*-(11/25)(p\theta_*/3)^2}\right)^{-1}.
\]
On the other blocks use $\Gamma=1$ and the four vertices
\[
 (d/p,e/p^2)=
 (1/4,-1-\alpha/4),\quad (3/4,-\alpha/4),\quad
 (1,1-\alpha/4),\quad(1,(3+\beta^2+\alpha)/4).
\]
Use also their reflections in $d=0$.
Positivity of the two forms after the additions at these vertices,
with $u_+$ replaced by $u_{\rm top}$, implies positivity at the
actual values.
\end{lemma}
\begin{proof}
At fixed $u$ the additions are affine in $(d,e)$.
For a small block use the two neighbors of $|d|/p$ and take
weights giving this mean. The variance is at most one quarter of
their squared distance. Hence the weighted lower endpoints for $e$
lie below the lower bound in \eqref{hc:d-e}. By convexity the weighted
upper endpoints lie above its upper bound. At either neighbor
$\theta_*\le |d|/p$. Both intervals contain the same actual $u$
and both upper bounds $\Gamma$ dominate $\gamma$ by \eqref{hc:gamma}.
We can use them by monotonicity of \eqref{hc:lowerform}. On the other
blocks the lower polygon consists of the tangents to
$2\theta^2-1-\alpha/4$ at $0,1/2,1$ and their reflections, with
the top horizontal side at the maximum of the upper bound.
Finally the upper-strip form is increasing in $u_+$.
\end{proof}

\begin{remark}
The preceding node matters. Using the current node at the upper
neighbor would exclude some of the possible ratios. Allowing
different $u$'s at the two ends and just taking their mean would
also leave a gap, because of the positive square in \eqref{hc:lowerform}.
\end{remark}

\section{A quadratic test for the whole block}\label{hc:sec:cert}\index[subject]{quadratic form at one scale!block estimate}
\stab{
\isym{L}{L}\isymdef{c j}{c_j}\isymdef{Delta c}{\Delta_c}\isymdef{N 0}{N_0}\isymdef{N 1}{N_1}\isymdef{N 2}{N_2}\isymdef{A 0}{\mathcal A_0}\isymdef{A 1}{\mathcal A_1}\isymdef{A 2}{\mathcal A_2}%
$L,c_j,\Delta_c$ & Length of the current block, its three equally spaced points and a shift of these points.\\
$N_0,N_1,N_2$ & Three polynomial matrices giving the part affine in $d,e$ of a control matrix.\\
$\mathcal A_0,\mathcal A_1,\mathcal A_2$ & Three polynomial coefficients of the lower determinant after clearing its denominator.\\
}
With $u$ fixed there is still a reciprocal in $c$. Evaluating it at
the endpoints and the midpoint would give an upper bound by convexity.
We need a lower bound. We can compensate for this loss by moving the
three evaluation points slightly to the right.

\begin{lemma}[Shifting the nodes]\label{hc:shift}
\lean{mapping/Universality/CutWeights,mapping/Universality/CutControlMix,mapping/Universality/CutJetMix}
Write $L=c_+-c_-$, $c_j=c_-+jL/2$ for $j=0,1,2$,
$\Delta_c=L^2/2$ and $c=c_-+\theta' L$ for $0\le\theta'\le1$.
Give the three indices the Bernstein weights
$(1-\theta')^2,2\theta'(1-\theta'),(\theta')^2$. If
$\Gamma/u+c_-\ge1/4$, then
\[
 \frac1{\Gamma+cu}\ge
           \mathbb E\frac1{\Gamma+(c_j+\Delta_c)u}.
\]
\end{lemma}
\begin{proof}
Let $z_1=\Gamma/u+c+\Delta_c$ and $h_j=c_j-c$.
Then $\mathbb E h_j=0$ and $\mathbb E h_j^2
=\theta'(1-\theta')L^2/2\le L^2/8$. Use
\[
 \frac1{z_1+h_j}
 =\frac1{z_1}-\frac{h_j}{z_1^2}+
           \frac{h_j^2}{z_1^2(z_1+h_j)} .
\]
The mean is at most $1/z_1+\Delta_c/z_1^2\le1/(z_1-\Delta_c)$,
and we divide by $u$.
\end{proof}

The hypothesis holds at every vertex. In the small blocks
$\Gamma\ge9/10$ and $1-Z^2\ge43/100$.
Elsewhere $\Gamma=1$, $1-Z^2\ge24/100$ and $c_-\ge4/25$.
Use $u\le u_{\max}$ in both cases. The elementary bounds here
are checked by \texttt{profile\_checks} and \texttt{vertices}.

\begin{lemma}[The two signs]\label{hc:certificate}
\lean{mapping/Universality/CutSigns,mapping/Universality/CutCertified,mapping/Universality/CutMatrix,mapping/Universality/CutBernstein,mapping/Universality/CutPanelReflect}
For the coefficients above, \eqref{hc:lowerform} below and
$c^2u_+H^2$ above, each with the additions of Lemma~\ref{hc:flux},
are positive definite quadratic forms at all interior heights.
On $1/4\le y\le3/4$ the lower form dominates
$\omega_* Y^2$ for some $\omega_*>0$ independent of the
data within each block.
\end{lemma}
\begin{proof}
We describe the full verification. Reflection negates $d$ and
conjugates the matrix by a diagonal matrix of signs, by the parity
tables. Use the vertices with $d\ge0$ in Lemma~\ref{hc:vertices}.
For the rank-one term of \eqref{hc:lowerform} use Lemma~\ref{hc:shift},
keeping its numerator unchanged. Every remaining term is at most
quadratic in $c$. In fact the only extra factor $c$ in the upper
table occurs in a horizontal derivative of the weight. The routine
\texttt{parts} checks that the associated multiplier is then at
most linear in $c$. For a quadratic the exact Bernstein controls
are the two endpoint values and, in the middle, twice its midpoint
value minus half the sum of its endpoint values. In particular for
$c^2$ they are $c_-^2,c_-c_+,c_+^2$.

For the lower form each of the three controls can therefore be
written
\[
 N_0(y)+dN_1(y)+eN_2(y)
     +\frac{\bp a\bp a^{\mathsf T}}{\Gamma+(c_j+\Delta_c)u},
 \qquad \bp a=(u,\Gamma,0,\ldots,0)^{\mathsf T}.
\]
Here the $N_i$ depend on the block and control index, and $N_0$
includes the negative diagonal entries of \eqref{hc:lowerform} after
the replacement by $\Gamma$. The routines \texttt{parts},
\texttt{matrices} and \texttt{integer\_matrix} construct these matrices
from the derivative tables, multiplying by twice the coefficient scale
and clearing the remaining denominators. In the upper form there is
an analogous polynomial matrix of size four with a single addition to
the first diagonal entry, the control of $c^2$ times $u_{\rm top}$.

Multiply the lower determinant by $\Gamma+(c_j+\Delta_c)u$.
Multilinearity gives a polynomial
$\mathcal A_0+\mathcal A_1u+\mathcal A_2u^2$.
In detail, for the polynomial part $N_*$ one adds
$\bp a^{\mathsf T}\operatorname{adj}(N_*)\bp a$ to
$(\Gamma+(c_j+\Delta_c)u)\det N_*$. The degree in height is at most
eight times the largest entry degree of $N_*$. The upper determinant
is affine in $u_{\rm top}$. Clear its positive denominator with the
degree bound four times the largest matrix entry degree plus the
larger of the numerator and denominator degrees of $u_{\rm top}$.
The reference calculation computes each polynomial in height by
evaluation at successive integers, fraction-free elimination and
Newton interpolation. Section~\ref{hc:sec:integer} gives a second
calculation using a single evaluation in height.
In the first block at $j=0$ the lower form loses two directions at
$y=1$. The program verifies divisibility of all three coefficients by
$(1-y)^2$ and removes this factor, positive in the open strip.

Write the endpoints for $u$ as $a_0/b_0,a_1/b_1$ with positive
denominators. Set
\[
 u=\frac{a_0 \zeta_0+a_1 \zeta_1}{b_0 \zeta_0+b_1 \zeta_1},
 \qquad \zeta_0,\zeta_1\ge0,\quad \zeta_0+\zeta_1>0.
\]
After clearing denominators, twice the polynomial in $u$ is represented
by a quadratic form in $\zeta_0,\zeta_1$ whose entries are
\[
 2\mathcal A_0 b_i b_j+
 \mathcal A_1(a_i b_j+a_j b_i)+2\mathcal A_2 a_i a_j,\qquad
 i,j\in\{0,1\}.
\]
Convert the three entries to the same Bernstein degree in height.
For each corresponding triple of controls $(x_0,x_1,x_2)$ the test is
\[
 x_0>0,\qquad x_2>0,\qquad
 x_1\ge0\quad\text{or}\quad x_0x_2>x_1^2 .
\]
By completing a square this gives positivity on the nonnegative
quadrant away from zero. Bernstein weights are nonnegative and sum to
one. If the test is inconclusive, subdivide at the midpoint by
de Casteljau's algorithm. For the upper determinant simply check that
its controls are positive.

The reference implementation \leanid{checks/verify-m-four.py} verifies $1200$
matrices in $1367$ height intervals, with at most three bisections
on any branch. The program also checks strict positivity of all leading
principal minors at height zero and, below the cut, the first endpoint
of $u$. A continuous symmetric matrix starting positive definite and
having nonvanishing determinant stays positive definite on a connected
parameter set. Here that set is parametrized by the height and
$\zeta_1\in[0,1]$ with $\zeta_0=1-\zeta_1$. Omit the final height $1$
in the exceptional case above. Keeping $\zeta_1$ and the column
fixed and letting the height increase to $1$ then gives
nonnegativity there as well. Taking the least eigenvalue on
$[1/4,3/4]$ and the full parameter interval for each of finitely
many controls gives a common positive lower bound. All the convex
combinations and lower estimates in the proof preserve it.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{hc:local}]
At shift zero Lemma~\ref{hc:admissible} gives $n_0\in\M(S_1)$.
Now fix $\varepsilon>0$. Lemma~\ref{hc:halves} supplies the hypothesis
of Lemma~\ref{hc:correction} on the small blocks. It is automatic on
the others. Write $\mathcal V_{\rm pol},\mathcal H_{\rm pol}$ for
the sums of the weighted fluxes in Lemma~\ref{hc:flux}, evaluated at
the common coordinate $y=v$. Take
\[
 \mathcal V_*=\mathcal V+\mathcal V_{\rm pol},\qquad
 \mathcal H_*=\mathcal H+\mathcal H_{\rm pol}.
\]
The divergence of the polynomial fluxes is $w$ times the sum of the
additions. Thus \eqref{hc:corrected} and Lemma~\ref{hc:certificate} give
\eqref{hc:point}, with the least of the finitely many positive bounds.
The unscaled expressions extend continuously to both ends in height,
so nonnegativity holds there as well. The derivatives in
\eqref{hc:point} are continuous by the product rule, Lemma~\ref{hc:tails}
and the local $C^2$ regularity of the density. Lemma~\ref{hc:cancel}
gives a vertical jump $G'$ for the polynomial fluxes. The correction
flux has nonpositive jump, giving \eqref{hc:jump}.

It remains to estimate the fluxes that occur at the two horizontal
ends. We have
\[
       w\le1/\varepsilon,\qquad |w'|\le p/\varepsilon,
       \qquad |W'|\le3/\varepsilon
\]
by Lemma~\ref{hc:horizontal} and \eqref{hc:ode}. Each horizontal flux
is a bounded coefficient times a product of two fields from the
tables or $F^2$. Those fields tend uniformly to zero by
Lemma~\ref{hc:tails} and the fixed-interval means. The same argument
applies to $G$ in \eqref{hc:traceG}. This proves \eqref{hc:ends}.
The bounds on the three weights depend on $\varepsilon$. We have
already taken the limit in the horizontal variable when we remove
$\varepsilon$ in \eqref{hc:regular}.
\end{proof}

\section{The integer calculation in Lean 4.36.0}\label{hc:sec:integer}\index[subject]{Lean!integer calculation}
\stab{
\isymdef{E}{\mathsf E}\isymdef{b}{\mathsf b}\isym{mu}{\mu}\isymdef{f}{\protect\widehat f}%
$\mathsf E$, $\mathsf b$ & A polynomial matrix with integer coefficients and a base for evaluating its determinant.\\
$\mu$, $\widehat f$ & Nonnegative coordinate for a height in $[0,1)$ and a polynomial written in this coordinate.\\
}
We can repeat the finite calculation using only the standard library
of Lean. The entry point \texttt{VerifyMFour.lean} calls
\texttt{MFourCalculation}. It reads the original coefficient file
\texttt{m-four-coefficients.txt} and uses no matrices or determinants
from the reference implementation.
It evaluates each quadratic form on the coordinate
vectors and their pairwise sums. It recovers the matrix by
polarization. For the lower determinant it borders the polynomial
part $N_*$ with one column and one row. The identity is
\[
  \det\begin{pmatrix}N_*&\bp a\\-\bp a^{\mathsf T}&\Gamma+(c_j+\Delta_c)u\end{pmatrix}
  =(\Gamma+(c_j+\Delta_c)u)\det N_*+
                \bp a^{\mathsf T}\operatorname{adj}(N_*)\bp a.
\]
Thus we can evaluate this quadratic at $u=0,1,2$ and recover its
three coefficients, with the same positive denominator cleared each
time.

\begin{lemma}[A single evaluation in height]
\lean{mapping/Universality/CutPack,mapping/Universality/CutPackDet,mapping/Universality/CutPackMinors}
For an integer polynomial matrix $\mathsf E$, form the product over
the rows of the sum of the absolute values of all coefficients in
the row. If $\mathsf b$ is a power of two greater than twice that
product, signed digits of $\det(\mathsf E(\mathsf b))$ give the
coefficients of $\det\mathsf E$ in increasing order.
\end{lemma}
\begin{proof}
The determinant expansion chooses one term from each row. Each
such choice occurs at most once, so the product bounds the sum of
the absolute values of the coefficients. Reduction modulo $\mathsf b$
with remainder in $[-\mathsf b/2,\mathsf b/2)$ gives the constant
term exactly. Subtract it, divide by $\mathsf b$ and repeat.
\end{proof}

To check a polynomial $f$ of degree at most $n$, the Lean program
forms $\widehat f(\mu)=(1+\mu)^n f(\mu/(1+\mu))$. Its coefficients
are the Bernstein controls multiplied by positive binomial
coefficients. The two substitutions $\mu/(2+\mu)$ and $1+2\mu$
in $\widehat f$, clearing the first denominator to power $n$,
implement bisection in the original height.

\begin{proposition}[The integer statements checked by the kernel]\label{hc:kernel}
\lean{mapping/Universality/MFourReports,mapping/Universality/MFourSourceTests,mapping/Universality/MFourPanelTests,mapping/Universality/MFourCalculation,mapping/Universality/MFourConcrete}
The coefficient table covers $0<c\le1$ in $32$ consecutive blocks.
Each has $53$ rows and the thirteen identities of
Lemma~\ref{hc:cancel} hold as polynomial identities in $c$.
There are $200$ vertices before reflection, $1200$ lists of leading
minors and $1367$ terminal height intervals, with maximum depth
three. Each listed minor is positive. Every terminal row is
nonempty and each of its triples passes the quadratic sign test.
\end{proposition}
\begin{proof}
The elaborator in \texttt{MFourData} reads the table as a literal
list of integers. The proof \texttt{fourData\_checked} checks the
headers, the lengths of the rows and all five coefficients in
each identity, including coefficients which must vanish.
\texttt{fourData\_boundary} gives the resulting identity of fluxes
at the cut, using the actual rows.

The list in \texttt{CutKnots} has twelve entries for each of the
first nine blocks and four for each of the other twenty-three.
The theorem \texttt{point\_counts} checks the total.
The elaborator in \texttt{MFourWitness} writes the integer lists
and subdivision trees as data. For each block the separate theorem
\texttt{report00\_ok} through \texttt{report31\_ok} is proved by
\texttt{decide +kernel}. The kernel evaluates the comparisons on
the integers in that block. The theorems
\texttt{reports\_aligned} and \texttt{reports\_totals} check the
endpoints and the counts. In particular none of these proofs uses
the exit status of the executable.
\end{proof}

A positive list of integers by itself tells us nothing about the
forms we started from. We have to identify each entry in the list.
For example, the middle control of $c^2$ must be $c_-c_+$ even in
the horizontal fluxes above the cut. Testing only at the two ends of
the block would miss an error here. We explain how the formal proof
checks these identities.

\begin{lemma}[Equality from an integer evaluation]\label{hc:smallcoeff}
\lean{mapping/Universality/CutPack}
Suppose that every coefficient of an integer polynomial has absolute
value less than the positive integer $\mathsf b$. If the polynomial
vanishes at $\mathsf b$, it is zero.
\end{lemma}
\begin{proof}
The constant term is divisible by $\mathsf b$, hence zero. Divide
by the variable. The quotient still vanishes at $\mathsf b$ and has
the same coefficient bound. Repeating proves the claim.
\end{proof}

In \texttt{CutPack} we apply Lemma~\ref{hc:smallcoeff} to a difference.
We bound the coefficients of a polynomial by bounding what
multiplication by it does to the largest absolute coefficient of
an arbitrary test polynomial. We recover the original bound by
taking the test polynomial equal to one. The advantage is that
these bounds add under addition or subtraction and multiply under
multiplication. For a determinant we may use the sum of the entry
bounds for each factor in each permutation term, then sum over
all permutations. Every equality test checks both the integer
evaluation and the strict bound in the lemma.

\begin{proposition}[Identifying the matrices]\label{hc:identified}
\lean{mapping/Universality/CutSourceTest,mapping/Universality/CutPackRows,mapping/Universality/CutPanelCode,mapping/Universality/CutPanelDet,mapping/Universality/MFourLinks}
Choose $0<c<1$ and the first block containing it. At each vertex
of Lemma~\ref{hc:vertices} the three pairs of controls in
Section~\ref{hc:sec:cert} represent the two forms there, up to the
nonnegative excess in Lemma~\ref{hc:shift}. For each control, the
integers of Proposition~\ref{hc:kernel} give its leading principal
minors at the initial point up to positive factors. Its determinant
after clearing denominators equals the polynomial represented by
the subdivision tree, with the factor $(1-y)^2$ restored whenever
it was removed.
\end{proposition}
\begin{proof}
We make two comparisons with the same list of polynomial matrices.
First we recover their entries directly from the fluxes.
The identity \texttt{raw\_value} in \texttt{CutRulesValue} expands
all $51$ additions in the twelve real coordinates. It holds for
arbitrary row polynomials. To evaluate a row we keep its value
and its derivative together, using the product rule
in \texttt{CutDualRow}. Thus the vertical derivative of $\zeta f$
uses $f+\zeta f'$. Above the cut a horizontal derivative of the
weight uses $c\zeta f$. The test \texttt{linearEnds} checks that
the quadratic coefficient in $c$ vanishes in every row carrying
this extra $c$.

We can now treat $c$ and $c^2$ as two independent arguments in
an affine expression. For the middle control we insert
$(c_1,c_-c_+)$, and at either end we insert the endpoint and its
square. The test \texttt{sourceAt} checks every entry after
clearing rational denominators, using $\mathsf b=2^{4096}$.
It checks the two endpoints for $u$ and the lower bound for $u_+$
and verifies that all three controls use the same endpoints.
Consequently the same parameter $\zeta_1$ serves for all three
controls at a given height. The identities in \texttt{CutJetMix}
and \texttt{CutPanelBlend} reassemble the polynomial terms with the
weights of Lemma~\ref{hc:shift}. What remains is precisely the difference
of the two sides of that lemma times $(uY+\Gamma C)^2$.

For the second comparison we evaluate the leading minors with
their positive scales. We also compute the determinant and three
cofactors of the lower polynomial part, and the determinant and
one cofactor of the upper part. We use Bird's algorithm \cite{bird},
proved correct in Mathlib by Paul Cadman\ia{Cadman, P.}. The determinant identity
in \texttt{CutDeterminant} applies even when the polynomial part is
singular. We compare the three resulting coefficients in the two
homogeneous coordinates with each terminal row. At a bisection
\texttt{CutPackTree} replaces the current height coordinate by twice
that coordinate on the left and twice it minus one on the right.
It multiplies the determinant expression by two to the degree of
the child to account for the scaling of its controls.
Here the bases are $2^{6656}$ for the first nine blocks and
$2^{3584}$ for the others. The test includes the removed factor.

This gives both fields of \texttt{CutMatrix.Identities} for each
of the $600$ pairs of matrices. Reflection changes the signs of
$Y,C,A_1,L_1,H,L_3$. Conjugating by the corresponding diagonal
matrices preserves every leading principal minor and the determinant.
Thus \texttt{Catalogue.expand} covers negative slopes as well.
Finally \texttt{linked\_table} joins the two comparisons block by
block. Applying it gives \texttt{fourData\_tests}.
\end{proof}

\begin{remark}
The argument in \texttt{CutTree}, \texttt{CutMinors} and
\texttt{CutSquare} now gives positive definiteness below height
one, nonnegativity at the last height and a common positive bound
on the inner half. Compactness on this smaller set avoids an
estimate of the smallest eigenvalue at the exceptional edge.
\end{remark}

\section{What the Lean proofs use}\label{hc:sec:lean}
\stab{
\isymdef{iota}{\iota}\isymdef{a q}{a_q}\isymdef{n f}{n_{\mathrm f}}%
$\iota,\ a_q$ & Affine parametrization of the inner half of the unit interval and the imaginary trace in these coordinates.\\
$n_{\mathrm f}$ & Number of complete folds after choosing a base order between four and six.\\
}
In \texttt{lean/mapping/Universality} the fields in \texttt{CutColumn} take
height first and horizontal coordinate second. We use the same area
measure and the same energy as in the rest of the project. To handle
the gain in \eqref{hc:regular} use $\iota(y)=1/4+y/2$ and
$a_q(t+\ii y)=\Im q(t+\ii\iota(y))$. The gain is
\[
      \tfrac12 c\omega_* E_{S_1}(a_q,r_0+\varepsilon).
\]
Here a function of $t$ used as a density on $S_1$ is understood to
be independent of $y$. This change of variables accounts for the
factor $1/2$ and keeps the column integrands continuous.

\begin{proposition}[The reduction used in Lean]\label{hc:reduction}
\lean{mapping/Universality/CutFour,mapping/Universality/CutGenerator,mapping/Universality/CutBridge,mapping/Universality/MFourConcrete}
For each $0<c<1$ fix the data of a block containing $c$ as in\index[subject]{Lean!proof of contraction}
Section~\ref{hc:sec:ratios}, including its positive saving $\omega_*$.
It suffices to establish the following two assertions.
\begin{enumerate}
\item For every generator on $S_{2\halfstrip}$, take the arithmetic mean
of that generator and its reflection. On this pair the mean $r_0$
is $C^2$ and satisfies the curvature bounds of Section~\ref{hc:sec:blend}.
The coordinates in \eqref{hc:fourcoords} obey \eqref{hc:d-e} and
Lemma~\ref{hc:ratios} for the chosen block.
\item At every vertex of Lemma~\ref{hc:vertices} and every allowed $u$,
the sum of the two forms in Lemma~\ref{hc:certificate} is nonnegative
on all twelve real entries at every height. On the inner half the sum
dominates $\omega_*Y^2$. Use the thirteen substitutions of
Lemma~\ref{hc:cancel} for the endpoint values.
\end{enumerate}
Then the strict inequality and the centered pullback estimate in
Theorem~\ref{s:main} hold at every real order $\ell\ge4$.
\end{proposition}
\begin{proof}
Here is the correspondence with the proof files. In
\texttt{CutFour.lean} the two assertions are \texttt{Block.geometry}
and \texttt{Block.signs}. We impose both through \texttt{LocalTests}.
For the first, \texttt{Envelope} stores $p$ and the bounds
$p^2(1+\alpha/4)$ and $p^2(\beta^2+\alpha)/4$ on $r''/r$ and
$\tfrac54(r'/r)^2-r''/r$, respectively. The fields \texttt{lo},
\texttt{hi} and \texttt{top} are $1/u_{\max}$, $1/u_{\min}$ at
zero slope and $1/u_{\rm top}$. On the small blocks \texttt{loss}
is $4Z_0^2/(p^2(1-Z_0^2)^3)$, and elsewhere it is zero.
Evaluating Lemma~\ref{hc:ratios} on a constant density gives
\texttt{lo}$\le1\le$\texttt{hi} and $1\le$\texttt{top}. Together
with nonnegativity of \texttt{loss}, these are precisely the
inequalities in \texttt{const\_mem}.

The proof of these geometric bounds starts on the disk.
\texttt{CutOmitted} and \texttt{CutLift} give Lemma~\ref{hc:lift}.
\texttt{CutIteration} and \texttt{CutFunctionals} prove the linear
estimates in Proposition~\ref{hc:diskest}. The profile and the change of
coordinates enter in \texttt{CutTarget} and \texttt{CutIntrinsic}.
\texttt{CutRowPair} proves the horizontal estimates on each row.
\texttt{CutLowerFlow} and \texttt{CutUpperFlow} compare the velocities.
\texttt{CutPairProof} combines the two rays in Lemma~\ref{hc:vertical}.
This proves \texttt{pairComparisons} without using the coefficient file.

\texttt{CutReflected} supplies twice differentiable horizontal
rows for a reflected generator. \texttt{CutSlices} passes the
derivative bounds and the slope correction to their mean.
\texttt{CutAngle} gives Lemma~\ref{hc:angles}, including both curvature
regimes. \texttt{CutTaylor} and \texttt{CutRounded} justify the
angular rounding. In \texttt{CutGrowth} the monotonicity of a
quotient follows from that of the logarithmic derivative.
\texttt{CutCosine} and \texttt{CutSine} give the rational bounds.
\texttt{CutRiemann} integrates on the $32$ subintervals separately,
including the downward rounding at the left endpoints.
\texttt{CutVertical} deduces all four entries in the table from
Lemma~\ref{hc:vertical}. Thus \texttt{fourData\_geometry} establishes
the first assertion for every applicable block.

\texttt{CutGenerator} reduces the estimate for a mixture to these
reflected pairs. The differentiation and the averaging of the bounds
are in \texttt{CutAverage}, \texttt{CutFubini} and \texttt{CutJensen}.
\texttt{CutDomain} carries the bounds through a shift.
\texttt{CutBarrier}, \texttt{CutHalves} and \texttt{CutBlend}
give the two half-line inequalities and admissibility of the profile.

For the second assertion \texttt{CutMesh} and \texttt{CutCorners}
pass from the vertices to every allowed value of $d,e$ at fixed $u$.
\texttt{CutTables}, \texttt{CutRows} and \texttt{CutPolynomial}
give the differential identities for the $38+13$ polynomial fluxes.
\texttt{CutPivots} and \texttt{CutSeam} give the cancellation and
the derivative at the cut. With \texttt{CutCorrection} and
\texttt{CutFlow} this proves the local comparison.

\texttt{CutFourier} and \texttt{CutWaves} supply the uniform end
limits from the old middle trace. \texttt{CutLine} and
\texttt{CutColumn} prove comparison by a primitive vanishing at both
ends. \texttt{CutEnergy} removes the constant simultaneously in
the two terms on the left of \eqref{hc:regular}.
\texttt{CutGain} and \texttt{CutBridge} pass the positive saving
through the infimum. The fold and induction in \texttt{StripInduction}
finish the argument. The resulting theorems are
\texttt{order\_transfer} and \texttt{order\_centered}.
The fixed field and the lower bound in Lemma~\ref{hc:sharp} are in
\texttt{CutLogField} and \texttt{CutSharp}. In particular
\texttt{transferConstants\_lower} uses no local estimates.
Combining it with the upper bound gives \texttt{order\_norm\_one}.
\end{proof}

\begin{remark}[One order at a time]
At $\ell=4+2n_{\mathrm f}$, $n_{\mathrm f}\ge0$ integral,
\texttt{strict\_even}, \texttt{even\_norm\_one} and
\texttt{even\_order\_centered} give the three conclusions
without either input.
For fixed $0<c<1$, \texttt{Block.strict\_add} uses just the two
assertions at that $c$ for every order $\ell=4+2c+2n_{\mathrm f}$.
The analogous statement for the field is \texttt{Block.centered\_add}.
For example, at orders five, seven and nine one can use the same
data at $c=1/2$.
\end{remark}

\begin{remark}[The final statements]
We finish in \texttt{MFourConcrete.lean}. There
\texttt{fourData\_tests} proves \texttt{TableTests}, and
\texttt{fourData\_local} proves \texttt{LocalTests}.
This supplies both inputs of Proposition~\ref{hc:reduction}.
For a real $\ell$ the only hypothesis of
\texttt{strict\_from\_four} is $4\le\ell$.
The theorem \texttt{transfer\_from\_four} states the strict inequality
on a given nonzero input. The least admissible constant is given by
\texttt{norm\_one\_from\_four}. The theorem \texttt{operator\_from\_four}
realizes the transfer as a continuous real linear operator and gives
unit differentials with image norm arbitrarily close to one.
The dual assertion is \texttt{centered\_from\_four}.
\end{remark}

\begin{remark}[Reproducing the checks]
The book uses \leanid{Universality.MFourConcrete} in
\leanid{lean/mapping}. From the repository root,
\leanid{lake build Universality.MFourConcrete} checks the comparison
and \texttt{lake build} checks its use in the later chapters.
For an independent integer calculation, run
\leanid{lake env lean --run checks/VerifyMFour.lean}
\leanid{lean/mapping/m-four-coefficients.txt}
from the repository root after the build.
\end{remark}

\section{A disk proof of the geometric estimates}\label{hc:sec:disk}\index[subject]{coefficient inequalities on the disk}
\stab{
\isym{D}{\mathbb D}\isymdef{phi}{\varphi}\isymdef{a}{\mathfrak a}\isymdef{b}{\mathfrak b}\isymdef{d}{\mathfrak d}\isymdef{A}{\mathfrak A}\isymdef{H}{\mathfrak H}\isymdef{r}{\mathsf r}\isymdef{w}{\mathsf w}%
$\mathbb D,\ \varphi,\ \mathfrak a,\ \mathfrak b$ & Unit disk, a univalent function, its normalized second coefficient and one sixth of its Schwarzian.\\
$\mathfrak d,\ \mathfrak A,\ \mathfrak H$ & Modulus of the derivative at zero and the two quantities to which the coefficient estimates apply.\\
$\mathsf r,\ \mathsf w$ & Cutoff in the integral and the weight obtained by imposing this lower bound.\\
}
How can we prove the estimates of Section~\ref{hc:sec:geo} using only
maps of the disk? A bound on the second coefficient gives the
gradient, but taking its derivative would lose too much. We need
a bound on a combination of the second and third coefficients.
The classical square-root construction for enlarging the image of a
univalent map lets us estimate the combination directly. We give
the details because the construction also handles the strip profile.

At a point of local univalence put
\[
 \mathfrak a_\varphi=\frac{\varphi''}{2\varphi'},\qquad
 \mathfrak b_\varphi=\frac{\varphi'''}{6\varphi'}-\mathfrak a_\varphi^2.
\]
We evaluate at zero unless a point is indicated. Under precomposition
by a locally univalent map $j$ we have
\begin{equation}\label{hc:coeffcompose}
 \mathfrak a_{\varphi\circ j}=\mathfrak a_j+j'\mathfrak a_\varphi(j),
 \qquad
 \mathfrak b_{\varphi\circ j}=\mathfrak b_j+(j')^2\mathfrak b_\varphi(j).
\end{equation}
Both identities follow by differentiating three times. We call a
holomorphic injection of $\mathbb D$ into itself fixing zero an
embedding and write $\mathfrak d_\varphi=|\varphi'(0)|$.
The extra room in the following proposition is for the change of
coordinates in the target strip.

\begin{proposition}[Two coefficient inequalities]\label{hc:diskest}
\lean{mapping/Universality/CutIteration,mapping/Universality/CutCoeffsLift,mapping/Universality/CutFunctionals,mapping/Universality/CutNearRotation}
Let $\varphi$ be an embedding. If $\mathfrak A\in\C$ and
$\mathfrak H\in\R$ satisfy
\[
 |\mathfrak A-\mathfrak a_\varphi|\le\mathfrak d_\varphi,
 \qquad
 -\mathfrak d_\varphi^2\le\mathfrak H-3\Re\mathfrak b_\varphi
                         \le 2\mathfrak d_\varphi^2,
\]
then, with $\mathsf r=11/80$,
\begin{equation}\label{hc:bothbounds}
 \mathfrak H+3(\Re\mathfrak A)^2\le9,\qquad
 \mathfrak H-(\Im\mathfrak A)^2\ge-3-6\mathsf r^2 .
\end{equation}
With $\mathfrak A=\mathfrak a_\varphi$ and
$\mathfrak H=3\Re\mathfrak b_\varphi$ the conclusion holds for
every holomorphic injection $\varphi:\mathbb D\to\C$.
\end{proposition}

We first describe one step. We want its size to be under our
control even when the complement of the image is very thin.
\begin{lemma}[An omitted circle point and a lift]\label{hc:lift}
\lean{mapping/Universality/CutOmitted,mapping/Universality/CutLift,mapping/Universality/CutCayley}
Let $\varphi$ be an embedding and
$\mathfrak d_\varphi<s^2<1$ with $s>0$. Put
$\mathsf l=2s/(1+s^2)$. There are an embedding $\widetilde\varphi$
and a complex number $\omega$ of modulus one such that
\[
 \varphi=\widetilde\varphi
   \frac{\mathsf l+\omega\widetilde\varphi}
        {1+\mathsf l\omega\widetilde\varphi}.
\]
In particular $\mathfrak d_\varphi=\mathsf l\mathfrak d_{\widetilde\varphi}$
and $s^2\le\mathsf l<1$.
\end{lemma}
\begin{proof}
The image omits a point $a_*$ of modulus less than $s^2$. Otherwise
the inverse on that disk would give $\mathfrak d_\varphi\ge s^2$
by Schwarz's lemma. Suppose the circle of radius $s^2$ were in the
image. Compose a holomorphic square root of $\varphi-a_*$ on
$\mathbb D$ with the inverse on the image. Evaluate the result at
$s^2\exp(2\ii t_*)$ and divide by $\exp(\ii t_*)$ for
$0\le t_*\le\pi$. This continuous function has opposite endpoint
values. Its square has strictly positive real part since it equals
$s^2-a_*\exp(-2\ii t_*)$. Its real part therefore never vanishes,
a contradiction.

Choose a rotation $\omega_0$ so that $\omega_0\varphi$ omits $s^2$.
For $0<j_0<1$ write $U_{j_0}(z)=(j_0-z)/(1-j_0z)$ for the disk
involution exchanging $j_0$ and zero. Take the holomorphic root
of $U_{s^2}(\omega_0\varphi)$ with value $s$ at zero. It takes values
in the disk, and it is injective since its square is. Apply $U_s$ to
this root and divide by $\omega_0$ to obtain $\widetilde\varphi$.
Solving for $\varphi$ gives the formula with $\omega=-\omega_0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{hc:diskest}]
Write $t_0=\mathfrak d_\varphi$ and
$t_1=\mathfrak d_{\widetilde\varphi}$. The phase
$\omega\widetilde\varphi'(0)/t_1=\mathsf p+\ii\mathsf q$ has modulus
one. Put $\mathsf m=(1+\mathsf l)/(2\mathsf l)$. Comparing the first
three powers in Lemma~\ref{hc:lift} gives
\begin{align*}
 \mathfrak a_\varphi-\mathfrak a_{\widetilde\varphi}
  &=2\mathsf m(t_1-t_0)(\mathsf p+\ii\mathsf q),\\
 \mathfrak b_\varphi-\mathfrak b_{\widetilde\varphi}
  &=-\frac{t_1^2-t_0^2}{\mathsf l^2}(\mathsf p+\ii\mathsf q)^2.
\end{align*}
For example the outer rational map in that lemma starts with
$\mathsf l z+(1-\mathsf l^2)\omega z^2
 -\mathsf l(1-\mathsf l^2)\omega^2 z^3$. Substitution in
\eqref{hc:coeffcompose} gives the two increments above.

Fix a real test parameter $\xi_*$ and take the two linear expressions
\[
 J_+(\varphi)=3\Re\mathfrak b_\varphi+12\xi_*\Re\mathfrak a_\varphi,
 \qquad
 J_-(\varphi)=-3\Re\mathfrak b_\varphi+4\xi_*\Im\mathfrak a_\varphi .
\]
Choose $0<\alpha_*<1$ and use only lifts with $\mathsf l>\alpha_*$.
Set $\mathsf K=\alpha_*^{-2}$ and $\mathsf w(t_*)=\max(\mathsf r,t_*)$.
For either sign we claim
\[
 J_\pm(\varphi)-J_\pm(\widetilde\varphi)
 \le\int_{t_0}^{t_1}g_\pm(t_*)\,\dd t_*,
\quad\begin{aligned}
 g_+(t_*)&=12(\mathsf K+\xi_*^2)-6t_*,\\
 g_-(t_*)&=6\mathsf Kt_*+12(\mathsf w(t_*)-t_*)
           +\frac{4\mathsf K\xi_*^2}{3\mathsf w(t_*)}.
\end{aligned}
\]
For the plus sign, write the increment as the integral of
$24\xi_*\mathsf m\mathsf p-6t_*/\mathsf l^2+
 12t_*\mathsf q^2/\mathsf l^2$. Bound its first term by
$12(\xi_*^2+\mathsf K\mathsf p^2)$ and use
$1\le\mathsf l^{-2}\le\mathsf K$ and $0\le t_*\le1$.
For the minus sign the integrand is
$6t_*/\mathsf l^2+8\xi_*\mathsf m\mathsf q-12t_*\mathsf q^2/\mathsf l^2$.
Writing $\mathsf w=\mathsf w(t_*)$, we use
\[
 8\xi_*\mathsf m\mathsf q-12\mathsf w\mathsf q^2
 \le\frac{4\mathsf K\xi_*^2}{3\mathsf w}.
\]
This is the square of $3\mathsf w\mathsf q-\xi_*\mathsf m$
and the inequality $\mathsf m^2\le\mathsf l^{-2}$.
Replacing $t_*$ by $\mathsf w$ costs at most $12(\mathsf w-t_*)$.

Here we can dispense with the construction of an infinite sequence
of lifts. Fix one sign. Among all embeddings for which
\[
 J_\pm(\varphi)+\int_0^{\mathfrak d_\varphi}g_\pm(t_*)\,\dd t_*
\]
is at least its initial value, take the supremum of the radii
$\mathfrak d_\varphi$. If it were less than one we could choose
$s^2$ strictly between the larger of this supremum and $\alpha_*$
and one. Every embedding in the class would then admit a lift in
the class with radius multiplied by the same number $1/\mathsf l>1$.
This contradicts the definition of the supremum.

As $\mathfrak d_\varphi$ tends to one the two coefficients tend to
zero uniformly. To see this, apply Schwarz's lemma to
$\varphi(z)/z$ after sending its value $\varphi'(0)$ to zero by a
disk automorphism. The constant case is immediate. On $|z|=1/2$ we get
$|\varphi(z)/z-\varphi'(0)|\le1-\mathfrak d_\varphi^2$
by moving half of the left side across the inequality. Cauchy's
estimates for $\varphi(z)-\varphi'(0)z$ now suffice. Since the two
integrands are nonnegative, the initial expression is bounded by
$\int_0^1g_\pm(t_*)\,\dd t_*$.

Finally write
$\mathfrak A-\mathfrak a_\varphi=2t_0(\mathsf p_0+\ii\mathsf q_0)$
and $\mathfrak H-3\Re\mathfrak b_\varphi=t_0^2\mathsf g_0$.
Here $\mathsf p_0^2,\mathsf q_0^2\le1/4$ and $-1\le\mathsf g_0\le2$.
The two extra contributions obey the bounds on $[0,t_0]$ below.
\begin{align*}
 \mathsf g_0t_0^2+24\xi_*\mathsf p_0t_0&\le\int_0^{t_0}g_+(t_*)\,\dd t_*,\\
 -\mathsf g_0t_0^2+8\xi_*\mathsf q_0t_0&\le\int_0^{t_0}g_-(t_*)\,\dd t_* .
\end{align*}
The first follows from
$5+24\xi_*\mathsf p_0\le12(\mathsf K+\xi_*^2)$.
For the second use the same square with $\mathsf m=1$ and
$\mathsf q=\mathsf q_0$. The remaining terms satisfy
$2t_*+3\mathsf w\le6\mathsf Kt_*+12(\mathsf w-t_*)$.
The choice of cutoff gives
$\int_0^1\mathsf w^{-1}=1-\log\mathsf r\le3$
and $\int_0^1(\mathsf w-t_*)=\mathsf r^2/2$.
For the logarithmic bound, summing the exponential series for $2$
through degree seven already gives more than $80/11$.
Letting $\alpha_*$ tend to one yields
\[
 \mathfrak H+12\xi_*\Re\mathfrak A\le9+12\xi_*^2,\qquad
 -\mathfrak H+4\xi_*\Im\mathfrak A\le3+6\mathsf r^2+4\xi_*^2 .
\]
Take $\xi_*=\Re\mathfrak A/2$ in the first, and
$\xi_*=\Im\mathfrak A/2$ in the second.

For a general univalent function first replace $\varphi(z)$ by
$\varphi(s z)$ with $0<s<1$. Subtract its value at zero and scale
its bounded image into the disk. The affine change in the range
preserves both coefficients. The dilation multiplies them by $s$
and $s^2$, respectively. Let $s$ tend to one.
\end{proof}

The function $\varphi$ in the next lemma is the original univalent
map of a generator, written in disk coordinates on the source.
For the second family we have to center its target as well.
\begin{lemma}[The profile in the target]\label{hc:profiledisk}
\lean{mapping/Universality/CutTarget,mapping/Universality/CutMetricDerivative,mapping/Universality/CutIntrinsic}
Let $\varphi:\mathbb D\to S_1$ be a holomorphic injection and
$\varrho$ an admissible profile. Denote by $\lambda_1,\lambda_2$
the first and second derivatives of $\log\varrho$ at
$\Re\varphi(0)$, and let $j_1=\varphi'(0)$. Put
\[
 \mathfrak A=\mathfrak a_\varphi+\lambda_1j_1/4,\qquad
 \mathfrak H=3\Re\mathfrak b_\varphi+
       \tfrac14\lambda_2(\Re j_1)^2-\tfrac1{16}\lambda_1^2\Re(j_1^2).
\]
Then $|\mathfrak A|\le2$ and \eqref{hc:bothbounds} holds.
For a generator without a profile take $\lambda_1=\lambda_2=0$.
In this case $\varphi$ may take values anywhere in the plane.
\end{lemma}
\begin{proof}
If $\lambda_1\ne0$, the exponential
$\exp(\lambda_1\varphi/2)$ is injective since $|\lambda_1|\le3$.
Its normalized second coefficient is $\mathfrak A$. The Bieberbach
bound for the second coefficient gives $|\mathfrak A|\le2$.
If $\lambda_1=0$ use $\varphi$ itself. The last assertion now follows
from Proposition~\ref{hc:diskest}.

For the strip put $y_*=\Im\varphi(0)$,
$k_*=\cos(\pi y_*)$ and $\sigma_*=\sin(\pi y_*)/\pi$.
Let $j_*$ map $S_1$ conformally onto $\mathbb D$, sending
$\varphi(0)$ to zero. Composing the exponential of $\pi z$ with the
half-plane map sending $\exp(\pi\varphi(0))$ to zero gives at this point
\[
 |j_*'|=1/(2\sigma_*),\quad
 \mathfrak a_{j_*}=\ii k_* /(2\sigma_*),\quad
 \mathfrak b_{j_*}=-\pi^2/12 .
\]
Write $\varphi_* = j_*\circ\varphi$.
By \eqref{hc:coeffcompose} and $\pi^2\sigma_*^2+k_*^2=1$ we have
\[
 \frac{|\mathfrak A-\mathfrak a_{\varphi_*}|^2}{\mathfrak d_{\varphi_*}^2}
 =\lambda_1^2\sigma_*^2/4+k_*^2\le1 .
\]
Also $4(\mathfrak H-3\Re\mathfrak b_{\varphi_*})$ is
\[
 (\pi^2+\lambda_2-\lambda_1^2/4)(\Re j_1)^2
 +(-\pi^2+\lambda_1^2/4)(\Im j_1)^2 .
\]
Both coefficients belong to $[-\pi^2,2\pi^2]$ because
$|\lambda_2|+\lambda_1^2\le9<\pi^2$.
Since $\pi^2|j_1|^2\le4\mathfrak d_{\varphi_*}^2$, we can apply
Proposition~\ref{hc:diskest} to $\varphi_*$.
\end{proof}

\begin{proposition}[Directional estimates]\label{hc:directional}
\lean{mapping/Universality/CutDirection,mapping/Universality/CutDistortion,mapping/Universality/CutIntrinsic,mapping/Universality/CutLowerFlow,mapping/Universality/CutUpperFlow}
For the density of a single generator, the logarithm $\psi$ of
its density per hyperbolic area satisfies
\[
 |\nabla_{\hyp}\psi|\le4,\qquad
 -4\beta^2+\dot\psi^2/4\le\ddot\psi\le8-\dot\psi^2/2
\]
along every unit speed geodesic. Consequently \eqref{hc:geodesic} and
the square root estimate of Section~\ref{hc:sec:geo} hold.
\end{proposition}
\begin{proof}
Choose a disk coordinate with the point at zero and the given
direction along the real diameter. The density per hyperbolic area
on the disk is
$(1-|z|^2)^2|\varphi'(z)|^2\varrho(\Re\varphi(z))/4$.
At the center the real coordinate has arclength derivative $1/2$
and second derivative zero. Differentiating the logarithm gives
\[
 \dot\psi=2\Re\mathfrak A,\qquad
 \ddot\psi=\mathfrak H-1+\Re(\mathfrak A^2).
\]
In the second formula the derivative of $\mathfrak a_\varphi$
is $3\mathfrak b_\varphi+\mathfrak a_\varphi^2$.
The mixed term from the profile is
$\lambda_1\Re(\varphi''(0))/4$, and the last term in
$\mathfrak H$ cancels the square of the tilt in $\Re(\mathfrak A^2)$.
Now use Lemma~\ref{hc:profiledisk} and $4+6\mathsf r^2\le4\beta^2$.
For the upper bound we can discard the term $-(\Im\mathfrak A)^2$.
Finally $\ddot\Phi/\Phi=\ddot\psi+\dot\psi^2$ and
$\ddot{\sqrt{\Phi}}/\sqrt{\Phi}
=\ddot\psi/2+\dot\psi^2/4$ give the two remaining estimates.
\end{proof}

\begin{remark}[Using straight lines in the formal proof]
Only the vertical and horizontal directions enter the cut.
The proof in \texttt{CutIntrinsic} computes the two expressions on
these lines by \eqref{hc:coeffcompose}, without defining geodesics.
For example put $k=\sin(hx)$ and
$\upsilon=\sigma\p_x\log m[x]-2k$ on one ray. The horizontal and
vertical second derivatives in the proposition become, respectively,
\[
 \sigma^2\p_{tt}\log m[x]+k\upsilon,\qquad
 \sigma^2\p_{xx}\log m[x]-k\upsilon-2.
\]
At the reflected point the sign of $k$ and the vertical direction
both change. This is why the same calculation serves for the two rays.
\end{remark}

\endgroup

\section{The transfer on the half-plane}\label{s:THsec}
\stab{
\isym{w}{w}\isym{c}{c}\isymdef{P ell c}{P_{\ell,c}}\isymdef{T H ell c}{\T^\HH_{\ell,c}}\isymdef{T H ell}{\T^\HH_\ell}%
$w$ & The coordinate of the half-plane $\HH$ in the last three sections of this chapter. The coordinate of a strip is still $z=t+\ii y$.\\
$c,\ P_{\ell,c}$ & A real number and the pullback \eqref{d:Pdef} of fields by the map $x\mapsto|x|^\ell+c$, centered at its critical value $c$.\\
$\T^\HH_{\ell,c},\ \T^\HH_\ell$ & The transfer \eqref{s:TH} on $A^1(\HH)$ for the critical value $c$, and the same for $c=0$.\\
}
Chapter~\ref{ch:conformal} proved five of the seven properties of
the norm which are listed in Section~\ref{sevensec}. The other two
involve the transfer operator, and we prove them in the rest of this
chapter. The fourth property is Theorem~\ref{s:main} itself. The
fifth says that a translation-invariant part of the norm loses a
definite amount at every fold, whatever the critical value. For it
we need the transfer on the half-plane, where the tests live, and we
need the density which the proof of Theorem~\ref{s:main} constructs.

Let $\ell\ge2$ and $c$ be real numbers, and let $f(x)=|x|^\ell+c$.
The critical point of $f$ is $0$, its critical value is $c$, and for
$x\ne0$ its derivative is $f'(x)=\ell\,|x|^\ell/x$. The pullback of a
field $v$ by $f$, centered at the critical value, is the field
\begin{equation}\label{d:Pdef}
 (P_{\ell,c}v)(x)=\frac{v(f(x))-v(c)}{f'(x)}
 =\frac x\ell\,\frac{v(|x|^\ell+c)-v(c)}{|x|^\ell}\quad(x\ne0),
 \qquad(P_{\ell,c}v)(0)=0 .
\end{equation}
Thus $P_{\ell,c}=\Pc_\ell A_{c,1}$ in the notation of
Lemma~\ref{p:basic}\,(v). We first translate the critical value to
the origin and then apply the centered pullback of
Chapter~\ref{ch:pullback}.

On differentials we use the charts of Section~\ref{p:logsec}. At the
source this is $\exp_\ell$. At the target it is $\exp_1$ followed by
the translation by $c$. The map $\exp_1+c$, which takes $z$ to
$c+e^{\pi z}$, is a conformal bijection from $S_1$ onto $\HH$. Let
$\ell\ge4$. By Theorem~\ref{s:main} the operator $\T_\ell$ maps
$A^1(S_\ell)$ into $A^1(S_1)$. For $q\in A^1(\HH)$ we let
$\T^\HH_{\ell,c}\,q$ be the element of $A^1(\HH)$ with
\begin{equation}\label{s:TH}
 (\exp_1+c)^*\big(\T^\HH_{\ell,c}\,q\big)=\T_\ell\big(\exp_\ell^*q\big),
\end{equation}
and we write $\T^\HH_\ell=\T^\HH_{\ell,0}$. Since
$(\exp_1+c)'=\exp_1'$, we have
$(\T^\HH_{\ell,c}\,q)(w)=(\T^\HH_\ell q)(w-c)$.

\begin{normtheorem}[Nonexpansion of the transfer]\label{s:four}
\leancurrent{mapping/Universality/FourTransfer,mapping/Universality/CutColumn}
Let $\ell\ge4$ be real.\index[subject]{transfer operator!on the half-plane}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item For every $\stripQ\in A^1(S_\ell)$ we have
$M_{S_1}(\T_\ell\stripQ)\le M_{S_\ell}(\stripQ)$, with strict
inequality when $\stripQ\ne0$. In particular this
holds for every test differential which is invariant under the
reflection in the middle line of $S_\ell$ with conjugation.
\item For every real $c$ the operator $\T^\HH_{\ell,c}$ is a real
linear map of $A^1(\HH)$ into itself, and
$M_\HH(\T^\HH_{\ell,c}\,q)\le M_\HH(q)$ for every $q\in A^1(\HH)$.
\item For every test $\Theta$ we have
$\T^\HH_{\ell,c}\,q_\Theta=q_{\Theta\circ P_{\ell,c}}$.
\end{enumerate}
\end{normtheorem}
\begin{proof}
(i) is contained in Theorem~\ref{s:main}. The operator $\T_\ell$ is
real linear by Remark~\ref{s:unique}, and so are the bijections
$\exp_\ell^*$ and $(\exp_1+c)^*$. The norm is invariant under the
conformal bijections $\exp_\ell$ and $\exp_1+c$ by
Theorem~\ref{main}. So (ii) follows from (i).

(iii) Let $\Theta$ be a test. Then $\Theta'=\Theta\circ\Pc_\ell$ is a
test by Lemma~\ref{p:transport}\,(ii), and
$\Theta\circ P_{\ell,c}=\Theta'\circ A_{c,1}$. By
Lemma~\ref{p:qtest}\,(iii),
$q_{\Theta\circ P_{\ell,c}}(w)=q_{\Theta'}(w-c)$. Let
$\stripQ=\exp_\ell^*q_\Theta$, which belongs to
$\Qc(S_\ell)\subset A^1(S_\ell)$. By Definition~\ref{p:transfer},
$\exp_1^*q_{\Theta'}=\T_\ell\stripQ$, and by
Proposition~\ref{s:formula} the operator of
Definition~\ref{s:transfer} has the same value at $\stripQ$. Since
$(\exp_1+c)'=\exp_1'$, we get
\[
 (\exp_1+c)^*q_{\Theta\circ P_{\ell,c}}(z)
 =q_{\Theta'}\big(\exp_1(z)\big)\,\exp_1'(z)^2=(\T_\ell\stripQ)(z).
\]
Compare with \eqref{s:TH}.
\end{proof}

Part (i) for symmetric tests is the fourth property of the norm.
Without the strictness it is inequality \eqref{an:hyp} of
Chapter~\ref{ch:return}. The transfer
sees only the symmetric part of a differential
(Definition~\ref{s:transfer}), which is why that property is stated for
symmetric tests. Part (ii) says the same on the half-plane, for
every critical value.

\section{The density which travels with a differential}\label{d:stepsec}
\stab{
\isymdef{h}{\halfstrip}\isym{k}{k}\isym{alpha}{\alpha}\isym{z t i y}{z=t+\ii y}\isym{w}{w}\isym{iota j y}{\iota_j(y)}\isym{h}{h}\isym{K}{K}\isym{lambda}{\lambda}\isymdef{N ell}{\Nt_\ell}\isymdef{N ell c}{\Nt_{\ell,c}}\isym{nu}{\nu}\isymdef{1}{\mathbf1}%
$\halfstrip,\ k,\ \alpha$ & The half-order $\ell/2$, its integer part and the height $\halfstrip-k$ left after the complete layers.\\
$z=t+\ii y,\ w$ & Coordinates in the strip and the half-plane.\\
$\iota_j(y)$ & The height in \eqref{s:zigzag}, equal to $y$ for even $j$ and $1-y$ for odd $j$.\\
$h,\ K,\ \lambda$ & Mass in the two incomplete layers per unit of horizontal length, the averaging kernel and the fraction we average.\\
$\Nt_\ell,\ \Nt_{\ell,c}$ & The transport from $S_\ell$ to $S_1$ and its expression in the two half-plane charts for $P_{\ell,c}$.\\
$\nu,\ \mathbf1$ & A nonnegative function on $\HH$ and the constant function one.\\
}
Fix one real order $\ell=2\halfstrip\ge4$. Write
$k=\lfloor\halfstrip\rfloor$ and $\alpha=\halfstrip-k$, so
$k\ge2$ and $0\le\alpha<1$. We use $\alpha$ for the cut length
called $c$ in Section~\ref{hc:sec:fold}, since $c$ now denotes
the critical value. A nonnegative function here is measurable
with values in $[0,\infty]$. We shall also transport the constant
function one, which has infinite mass and does not belong to the
cone.

The proof of Theorem~\ref{s:main} does more than compare two
infima. For each density on the strip $S_\ell$ it produces an
explicit density on $S_1$, with the same mass, against which the
image differential has no more energy (Proposition~\ref{hc:cut} and
the complete folds of Lemma~\ref{s:fold}). So a density can travel
with a differential through a fold. Here we write this transport
down, on the strips and then on the half-plane.

\subsection*{The transport on the strips}
At order five, two full unit layers and a half layer lie below
the middle line. The full layers are folded onto $S_1$. The
last half layer is spread uniformly in height, in the same column.
For a shorter cut the proof of Proposition~\ref{hc:cut} sometimes
has to move mass horizontally as well. How much can move?
The answer in \eqref{hc:profile} will matter in
Section~\ref{s:fivesec}, when we bound the mass which the transport
of the constant density can put in a set of given area.

\begin{definition}[Transport on the strips]\label{d:transport}
For a nonnegative function $m$ on $S_\ell$ let\index[subject]{transport of densities!on strips|textbf}
$m^{\rm s}(t,y)=(m(t,y)+m(t,\ell-y))/2$. We write
\begin{equation}\label{d:Aa}
 h(t)=2\int_k^{k+\alpha}m^{\rm s}(t,y)\dy,\qquad
 K(v)=\tfrac32 e^{-3|v|},\qquad
 \lambda=\begin{cases}
  11/100&0<\alpha\le4/25,\\
  0&\text{otherwise}.
 \end{cases}
\end{equation}
The factor two accounts for the reflected half. On $S_1$ put
\begin{equation}\label{d:Nt}
 (\Nt_\ell m)(t,y)
 =2\sum_{j=0}^{k-1}m^{\rm s}\big(t,j+\iota_j(y)\big)
       +(1-\lambda)h(t)+\lambda(K*h)(t),
\end{equation}
where $(K*h)(t)=\int_{\R}K(v)h(t-v)\,\dd v$. For $\alpha=0$
the last two terms vanish.
\end{definition}

The first sum reverses the odd layers. The last two terms are
independent of height, so they are unchanged by any of the later
reflections in a fold.
In the formal development the transport is \leanid{cutTransport}.

\begin{lemma}[The transport on the strips]\label{d:strip}
\lean{mapping/Universality/CutTransport,mapping/Universality/PositiveCutRows,mapping/Universality/CutMajorant,mapping/Universality/CutWeight,mapping/Universality/CutOutput,mapping/Universality/TransportEnergy,mapping/Universality/UnitEscapeWeight}
Let $m,m'$ be nonnegative functions on $S_\ell$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item The map $\Nt_\ell$ is additive, positively homogeneous and
monotone. In particular $m\le m'$ implies $\Nt_\ell m\le\Nt_\ell m'$.
\item We have $\int_{S_1}\Nt_\ell m\dA=\int_{S_\ell}m\dA$.
\item Suppose $m(t,y)\le\varphi(t)$ with $\varphi$ nonnegative,
measurable and finite, and $K*\varphi\le\varkappa\varphi$ for
$\varkappa\ge1$. Then
\[
 (\Nt_\ell m)(t,y)\le
 [2k+2\alpha(1-\lambda+\lambda\varkappa)]\,\varphi(t)
 \le \ell[1+\lambda(\varkappa-1)]\,\varphi(t).
\]
The first coefficient is also at most $2k+2((1+\alpha)^\varkappa-1)$.
\item If $m\in\M(S_\ell)$, then $\Nt_\ell m\in\M(S_1)$, and for
every $\stripQ\in A^1(S_\ell)$,
\[
 E_{S_1}(\T_\ell\stripQ,\Nt_\ell m)\le E_{S_\ell}(\stripQ,m).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Every operation in \eqref{d:Nt} is positive and linear on
nonnegative functions. The full layers contribute twice the mass
of $m^{\rm s}$ below height $k$. The integral of $K$ is one, so
Tonelli gives $\int K*h=\int h$. This accounts for the remaining
mass and proves (i) and (ii). For (iii) bound $m^{\rm s}$ by
$\varphi$, hence $h$ by $2\alpha\varphi$. Substitute in
\eqref{d:Nt} and use $2(k+\alpha)=\ell$. For the power bound use
$1-\lambda+\lambda\varkappa\le\varkappa$ and Bernoulli's inequality
$1+\alpha\varkappa\le(1+\alpha)^\varkappa$.

For (iv) first symmetrize both entries by Lemma~\ref{s:sym}.
This can only decrease the energy, and the transfer is unchanged.
Let us fold off one complete pair of outer layers. By
Lemma~\ref{s:fold} the output is the sum of twice the lower
restriction and the reflection of the transfer on the remaining
strip. Add their densities in the same way. The inequality
\[
 \frac{|q_0+q_1|^2}{m_0+m_1}
 \le\frac{|q_0|^2}{m_0}+\frac{|q_1|^2}{m_1}
\]
pays for the addition. The factor two on the lower layer pays
for the upper one by symmetry. Restriction, translation, reflection,
scaling and addition preserve membership in the cone.

If $\alpha=0$, continue down to the strip of height two.
There the transfer doubles the lower restriction of the symmetric
part. This gives exactly the finite sum in \eqref{d:Nt}.
If $\alpha>0$, first make $k-2$ complete folds. The translated
strip now has height $4+2\alpha$. Normalize its density to have
mass one, apply Proposition~\ref{hc:cut} and reassemble the first
fold as in the proof of Theorem~\ref{s:main}. Undo the normalization
by homogeneity. The two remaining complete pairs give the last
two summands in the finite sum. With the notation of
\eqref{hc:profile}, $2\alpha r_0=h$, so the returned profile
$2\alpha D_0$ is precisely $(1-\lambda)h+\lambda K*h$.
The vertical direction of each layer is determined by the parity
of the number of reflections already made. This gives $\iota_j$
and proves (iv), including membership in the cone.
\end{proof}

\subsection*{The transport on the half-plane}
A test lives on the half-plane, and so should its density. We move the
transport there using the charts of Section~\ref{s:THsec}, namely
$\exp_\ell$ at the source, and at the target the chart $\exp_1$
followed by the translation by $c$. The pullback $h^\natural$ of
Definition~\ref{pull} makes sense for nonnegative functions, and
\eqref{change} holds for them.

\begin{definition}[Transport on the half-plane]\label{d:Nc}
Let $c$ be a real number. For a\index[subject]{transport of densities!on the half-plane|textbf}
nonnegative function $\nu$ on $\HH$ we define $\Nt_{\ell,c}\nu$ on
$\HH$ by
\[
 (\exp_1+c)^\natural\big(\Nt_{\ell,c}\nu\big)
 =\Nt_\ell\big(\exp_\ell^\natural\nu\big).
\]
Explicitly, for $z=t+\ii y\in S_1$ and $w=c+e^{\pi z}$,
\begin{equation}\label{d:Ncformula}
 (\Nt_{\ell,c}\nu)(w)=\frac{(\Nt_\ell m)(z)}{\pi^2\,|w-c|^2},
 \qquad m(z)=\Big(\frac\pi\ell\Big)^2e^{2\pi t/\ell}\,
 \nu\big(e^{\pi z/\ell}\big).
\end{equation}
\end{definition}

The two formulas agree because $|\exp_\ell'(z)|^2=(\pi/\ell)^2e^{2\pi
t/\ell}$ and $|(\exp_1+c)'(z)|^2=\pi^2e^{2\pi t}=\pi^2|w-c|^2$.

\begin{proposition}[One step]\label{d:step}
\leancurrent{mapping/Universality/PlaneTransport,mapping/Universality/PlaneStep,mapping/Universality/TransportArea}
Let $\ell\ge4$ and $c$ be real numbers.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item The map $\Nt_{\ell,c}$ is additive, positively homogeneous and
monotone on the nonnegative functions on $\HH$, and it preserves the
mass, so $\mass(\Nt_{\ell,c}\nu)=\mass(\nu)$.
\item If $\nu\in\M(\HH)$, then $\Nt_{\ell,c}\nu\in\M(\HH)$, and for
every $q\in A^1(\HH)$
\[
 E_\HH\big(\T^\HH_{\ell,c}\,q,\,\Nt_{\ell,c}\nu\big)\le E_\HH(q,\nu).
\]
In particular
$E_\HH\big(q_{\Theta\circ P_{\ell,c}},\Nt_{\ell,c}\nu\big)
\le E_\HH(q_\Theta,\nu)$ for every test $\Theta$.
\item For the constant function $\mathbf1$ and every $w\in\HH$,
\[
 (\Nt_{\ell,c}\mathbf1)(w)\le\frac{16}{15\,\ell}\,|w-c|^{-2+2/\ell}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) This follows from Lemma~\ref{d:strip}\,(i) and (ii), because the
pullbacks by the bijections $\exp_\ell$ and $\exp_1+c$ are additive,
homogeneous and monotone and preserve the mass, by \eqref{change}.

(ii) By \eqref{conepull} we have $\exp_\ell^\natural\nu\in\M(S_\ell)$.
Thus $\Nt_\ell(\exp_\ell^\natural\nu)\in\M(S_1)$ by
Lemma~\ref{d:strip}\,(iv), and $\Nt_{\ell,c}\nu\in\M(\HH)$ by
\eqref{conepull} again, applied to the inverse of $\exp_1+c$.
A conformal bijection $h:\Omega'\to\Omega$ preserves the energy,
$E_{\Omega'}(h^*q,h^\natural m)=E_\Omega(q,m)$, because
$|h^*q|^2/h^\natural m=\big((|q|^2/m)\circ h\big)\,|h'|^2$ and by the
change of variables. Let $\stripQ=\exp_\ell^*q$. Applying this to
$\exp_1+c$ and to $\exp_\ell$, with \eqref{s:TH} and
Lemma~\ref{d:strip}\,(iv) in between, we get
\[
 E_\HH\big(\T^\HH_{\ell,c}\,q,\Nt_{\ell,c}\nu\big)
 =E_{S_1}\big(\T_\ell\stripQ,\Nt_\ell(\exp_\ell^\natural\nu)\big)
 \le E_{S_\ell}\big(\stripQ,\exp_\ell^\natural\nu\big)=E_\HH(q,\nu).
\]
The statement for tests follows from Theorem~\ref{s:four}\,(iii).

(iii) Put $a=2\pi/\ell\le\pi/2$. In \eqref{d:Ncformula} the input
$\nu=\mathbf1$ gives $m(t,y)=\varphi(t)$ with
$\varphi(t)=(\pi/\ell)^2e^{at}$. Integrating separately on the two
half-lines we find
\[
 \int_\R K(v)\,e^{-av}\,\dd v
 =\frac32\left(\frac1{3-a}+\frac1{3+a}\right)
 =\frac9{9-a^2}\le\frac32 ,
\]
where $a\le11/7$ by the estimate for $\pi$ in the proof of
Corollary~\ref{s:maincor}. So $K*\varphi\le\tfrac32\varphi$, and
Lemma~\ref{d:strip}\,(iii) with $\varkappa=\tfrac32$ gives
$\Nt_\ell m\le\ell\,(1+\lambda/2)\,\varphi$. Divide by
$\pi^2|w-c|^2$ as in \eqref{d:Ncformula}. Since $|w-c|=e^{\pi t}$,
we have $e^{at}=|w-c|^{2/\ell}$, and
\[
 (\Nt_{\ell,c}\mathbf1)(w)\le\frac{1+\lambda/2}{\ell}\,|w-c|^{-2+2/\ell}.
\]
Finally $1+\lambda/2\le1+\tfrac{11}{200}<\tfrac{16}{15}$.
\end{proof}

\normlead{Where does the radial estimate enter?}
Parts (i) and (ii) of Proposition~\ref{d:step} already recover
nonexpansion. For each $m\in\M(\HH)$ we have
\[
 M_\HH(\T^\HH_{\ell,c}q)
 \le \cost_\HH(\T^\HH_{\ell,c}q,\Nt_{\ell,c}m)
 \le \cost_\HH(q,m).
\]
Take the infimum in \eqref{formulaM}. All we used from (i) was
$\mass(\Nt_{\ell,c}m)\le\mass(m)$. To deduce strictness
from a comparison of energies we need a gain which survives the
infimum. For instance, in Proposition~\ref{hc:cut} the gain at the
incomplete layer depends on the differential and the order but
is independent of the unit density, as in Lemma~\ref{an:unit}.
Part (iii) will enter in Proposition~\ref{s:comparison}, where we
compare the mass we can collect in sets of two different areas.

\section{A cost which decreases at every fold}\label{s:fivesec}\index[subject]{cost of a fold}
\stab{
\isym{B}{B}\isymdef{B}{\vert B\vert }\isymdef{W a m}{W_a(m)}\isym{a}{a}\isym{b}{b}\isym{r a}{r_a}\isymdef{F a}{F_a}\isym{F}{F}\isym{R}{\supprad}\isym{D R}{D_\supprad}\isym{q R}{[q]_\supprad}\isym{eta}{\eta}\isym{m j}{m_j}\isymdef{epsilon j}{\varepsilon_j}\isymdef{kappa R a b}{\kappa_\supprad(a,b)}\isymdef{x 0}{x_0}%
$B,\ |B|,\ W_a(m)$ & A measurable subset of $\HH$, its area, and the largest mass of $m$ on a set of area at most $a$.\\
$a,\ b,\ r_a$ & The output and input areas, with $0<b<a$, and the hyperbolic radius of the disc about $\ii$ of Euclidean area $a$.\\
$F_a,\ F$ & The norm \eqref{s:Fa} obtained by adding $W_a/2$ to the cost, and its normalization $F=F_a/\sqrt2$. We use $a=\pi$ for the folds of this chapter.\\
$\supprad,\ D_\supprad,\ [q]_\supprad$ & A positive number, the rectangle $|x|<\supprad$, $0<y<1$ and the local size \eqref{localsize}.\\
$\eta$ & The generator $4/(\pi|w+\ii|^4)$ on $\HH$, of mass one.\\
$m_j,\ \varepsilon_j$ & A minimizing sequence of densities and its errors.\\
$\kappa_\supprad(a,b),\ x_0$ & The coefficient of the loss at the two areas and a horizontal shift of the observation rectangle.\\
}
Theorem~\ref{s:four} says that the norm does not increase under a
folding map. Suppose we apply a long string of folding maps, with orders and
critical values which change at every step. Can we sum what each
step loses? The transport of Section~\ref{d:stepsec} preserves the
whole mass of a density, and the translation by the critical value
can bring a distant region back to the origin. So the mass does not
decrease. What could? Imagine choosing a set of area $a$ after the
fold, wherever we can collect the most mass. Could we have collected
as much before the fold in a smaller area $b$? We shall see that
any fixed pair $0<b<a$ with this property gives a loss at every
step. For the folds of this chapter we can take $a=\pi$ and
$b=3\pi/4$. The difference $\pi/4$ measures area. The smaller set
can already hold almost all the mass. For example, as $h\downarrow0$
the admissible densities $h^{-2}\eta(w/h)$ have mass one and their
mass in any fixed half-disc about zero tends to one by a change of
variables.

\subsection*{How much mass fits in a set of given area?}
For $a>0$ and a nonnegative function $m$ on $\HH$ put
\[
 W_a(m)=\sup_{|B|\le a}\int_Bm\dA .
\]
Here $B$ ranges over the measurable subsets of $\HH$, and $|B|$ is
the area of $B$. Since $B$ may lie anywhere, $W_a$ is invariant under
horizontal translations. It is subadditive and positively
homogeneous in $m$, and $0\le W_a(m)\le\mass(m)$. We add this
quantity to the cost before minimizing. For $q\in A^1(\HH)$ let
\begin{equation}\label{s:Fa}
 F_a(q)=\frac12\inf_{m\in\M(\HH)}
 \big(\mass(m)+W_a(m)+E_\HH(q,m)\big).
\end{equation}

\begin{lemma}[A second norm]\label{s:Fnorm}
\leancurrent{mapping/Universality/AreaGauge,mapping/Universality/PlaneConcentration}
For every $a>0$ the function $F_a$ is a norm on $A^1(\HH)$, and
$M_\HH\le F_a\le\sqrt2\,M_\HH$. It is invariant under horizontal
translations: if $x_0$ is real and $q_1(w)=q(w+x_0)$, then
$F_a(q_1)=F_a(q)$.
\end{lemma}
\begin{proof}
The lower bound follows from $W_a\ge0$. For the upper bound we use
$W_a(m)\le\mass(m)$ and test \eqref{s:Fa} with $m/\sqrt2$. This gives
$F_a(q)\le\tfrac1{\sqrt2}\big(\mass(m)+E_\HH(q,m)\big)$ for every
$m\in\M(\HH)$. Scaling a density by the modulus of a nonzero complex
number gives homogeneity. For the triangle inequality add the two
densities. The mass is additive, $W_a$ is subadditive, and
Lemma~\ref{addition} takes care of the energy. A horizontal
translation is a conformal bijection of $\HH$. It preserves the cone
by \eqref{conepull}, and it preserves the mass, the energy and
$W_a$.
\end{proof}

The constant function $\mathbf1$ has infinite mass. Testing it
alone will give a comparison for every integrable density.

\begin{lemma}[Truncation]\label{s:truncate}
\leancurrent{mapping/Universality/ConcentratedMass}
Let $\Nt$ be an additive, positively homogeneous and monotone map on
the nonnegative functions on $\HH$ which does not increase the mass
of integrable inputs. Let
$a,b>0$ and suppose $W_a(\Nt\mathbf1)\le b$. Then
$W_a(\Nt m)\le W_b(m)$ for every nonnegative integrable $m$.
\end{lemma}
\begin{proof}
Let $s\ge0$. Apply $\Nt$ to the inequality $m\le(m-s)_++s\mathbf1$.
The excess $(m-s)_+$ is integrable. Its image has total mass at most
$\int_\HH(m-s)_+\dA$. On a set of area at most $a$ the image of
$s\mathbf1$ contributes at most $bs$. So
\[
 W_a(\Nt m)\le\int_\HH(m-s)_+\dA+bs .
\]
The infimum of the right side over $s$ is $W_b(m)$. Indeed every set
of area at most $b$ has mass at most the right side, for every $s$.
For the equality choose $s$ with $|\{m>s\}|\le b\le|\{m\ge s\}|$ and
fill out $\{m>s\}$ to area $b$ with a part of the level set
$\{m=s\}$. Such a threshold is the infimum of the levels $s$ with
$|\{m>s\}|\le b$, and it may be zero.
\end{proof}

We can now test the distribution of mass independently of $q$.

\begin{proposition}[Comparison at two areas]\label{s:comparison}
\leancurrent{mapping/Universality/TwoAreas,mapping/Universality/ConcentratedMass,mapping/Universality/OneStepChoice,mapping/Universality/TransportArea,mapping/Universality/RadialTransport}
Fix $0<b<a$. Let $\T$ map $A^1(\HH)$ into itself and let $\Nt$
satisfy the hypotheses of Lemma~\ref{s:truncate}, including
$W_a(\Nt\mathbf1)\le b$. Suppose that for every $m\in\M(\HH)$ and
$q\in A^1(\HH)$ we have
\[
 \Nt m\in\M(\HH),\qquad E_\HH(\T q,\Nt m)\le E_\HH(q,m).
\]
Then $F_a(\T q)\le F_b(q)$ for every $q\in A^1(\HH)$.
In particular, for every real $\ell\ge4$ and every real $c$,
\[
 F_\pi\big(\T^\HH_{\ell,c}\,q\big)\le F_{3\pi/4}(q).
\]
\end{proposition}
\begin{proof}
Given $q$ and $m$, put $n=\Nt m$. By the mass bound, the energy
inequality and Lemma~\ref{s:truncate}, respectively,
\[
 \mass(n)\le\mass(m),\qquad E_\HH(\T q,n)\le E_\HH(q,m),
 \qquad W_a(n)\le W_b(m).
\]
Use $n$ in \eqref{s:Fa}. Adding the inequalities gives
\[
 2F_a(\T q)\le\mass(n)+E_\HH(\T q,n)+W_a(n)
       \le\mass(m)+E_\HH(q,m)+W_b(m).
\]
Take the infimum over $m$.

For the stated folds, parts (i) and (ii) of Proposition~\ref{d:step}
leave us just the test on $\mathbf1$. Put $r=|w-c|$. By part (iii)
the function
$\Nt_{\ell,c}\mathbf1$ is at most $\tfrac{16}{15\ell}\,r^{-2+2/\ell}$.
This bound decreases with $r$. So its largest integral over a set of
area $\pi$ is attained on the half-disc $r<\sqrt2$. To see this, move
the part of the set outside the half-disc into the unused area
inside. Integration in polar coordinates gives
\[
 W_\pi(\Nt_{\ell,c}\mathbf1)\le\frac{16\pi}{15\ell}
 \int_0^{\sqrt2}r^{-1+2/\ell}\,\dd r=\frac{8\pi}{15}\,2^{1/\ell}
 \le\frac{8\pi}{15}\,2^{1/4}<\frac{3\pi}4 .
\]
Thus $W_\pi(\Nt_{\ell,c}m)\le W_{3\pi/4}(m)$ for every nonnegative
integrable $m$, and the first assertion applies.
\end{proof}

\normlead{How much of the transport did we use?}
Only the last of the three inequalities concerns the distribution
of mass. The same admissible $n$ must work in all three if we are
to add them. We may choose it afresh for each pair $(q,m)$, just as
in Lemma~\ref{an:unit}. We can even work with the sum alone. For
each $\varepsilon>0$, take one $m$ whose cost for $F_b(q)$ is at
most $F_b(q)+\varepsilon$. If we find an $n$ whose cost for
$F_a(\T q)$ exceeds this input cost by at most $\varepsilon$, then
$F_a(\T q)\le F_b(q)+2\varepsilon$. Let $\varepsilon$ tend to zero.
In particular, when we compose folds we need no estimate on an orbit
of densities.

\subsection*{What the difference of the two norms measures}
After Proposition~\ref{s:comparison} we have
\[
 F_a(q)-F_a(\T q)\ge F_a(q)-F_b(q).
\]
On the right we see the same differential twice. The fold has
disappeared. We shall use the extra area $a-b$ near $\ii$ and
then move the observation rectangle by translation.

\begin{lemma}[The extra area]\label{s:dist}
\leancurrent{mapping/Universality/DispersionCriterion,mapping/Universality/VariableDisk,mapping/Universality/PlaneConcentration,mapping/Universality/QuarterDisk}
Let $0<b<a$ and let $r_a>0$ be given by $\sinh r_a=\sqrt{a/\pi}$.
Then every $m\in\M(\HH)$ satisfies
\[
 W_a(m)-W_b(m)\ge (a-b)e^{-6r_a}m(\ii).
\]
In particular $W_\pi(m)-W_{3\pi/4}(m)\ge\tfrac{\pi}{800}\,m(\ii)$.
\end{lemma}
\begin{proof}
The hyperbolic disc about $\ii$ of radius $r_a$ is the Euclidean
disc with centre $\ii\cosh r_a$ and radius $\sinh r_a$. This follows
by writing $|(w-\ii)/(w+\ii)|<\tanh(r_a/2)$. Its area is $a$.
On this disc $y=\Im w\le e^{r_a}$, so \eqref{harnack} and
Lemma~\ref{strip} give
\[
 y^2m(w)\ge e^{-4r_a}m(\ii),\qquad m(w)\ge e^{-6r_a}m(\ii).
\]
Given a measurable set $B$ of area at most $b$, at least $a-b$ of
the disc lies outside $B$. Adjoin to $B$ a piece of that area.
The enlarged set has area at most $a$ and gains at least
$(a-b)e^{-6r_a}m(\ii)$ in mass. Take the supremum over $B$.
For $a=\pi$ the disc has radius one and centre $\sqrt2\,\ii$.
Now $e^{-6r_a}=(1+\sqrt2)^{-6}>1/200$. Taking $b=3\pi/4$
gives the last assertion.
\end{proof}

The two infima defining $F_a(q)$ and $F_b(q)$ may use different
densities. We shall take a nearly minimizing density for the larger
area and use it as a competitor for the smaller one. What matters
is whether its value at $\ii$ still controls the local size of $q$.

\begin{normtheorem}[A bounded correction for translated powers]\label{s:five}
\leancurrent{mapping/Universality/DispersionCriterion,mapping/Universality/BoundedCorrection,mapping/Universality/TwoAreas,mapping/Universality/AreaVariation}
Fix $0<b<a$. Suppose that every transfer $\T$ in a family of maps\index[subject]{translated powers!bounded correction}
of $A^1(\HH)$ into itself satisfies $F_a(\T q)\le F_b(q)$ for every
$q\in A^1(\HH)$. Then $F=F_a/\sqrt2$ is a norm invariant under
horizontal translations and
\[
 \tfrac1{\sqrt2}M_\HH\le F\le M_\HH .
\]
For $\supprad>0$ put
\[
 \kappa_\supprad(a,b)=
 \frac{(a-b)e^{-6r_a}}{2\sqrt\pi\,(\supprad^2+4)\,e^{4\supprad}} .
\]
For every such $\T$, every real $x_0$ and every $q\in A^1(\HH)$,
\begin{equation}\label{s:fiveeq}
 \boxed{\quad F(\T q)+\kappa_\supprad(a,b)\,
             \big[q(\cdot+x_0)\big]_\supprad\le F(q).\quad}
\end{equation}
In particular, for all $\T^\HH_{\ell,c}$ with $\ell\ge4$ and
$c\in\R$, we can use $F=F_\pi/\sqrt2$ and the coefficient
$\kappa_\supprad=\sqrt\pi\,\big(1600\,(\supprad^2+4)\,e^{4\supprad}\big)^{-1}$.
\end{normtheorem}

The same function and coefficient serve at every step of a product.
We can move the observation rectangle by $x_0$ while keeping the
input of the fold fixed. The difference $M_\HH-F$ lies between zero
and $(1-1/\sqrt2)M_\HH$, which explains the name.

\begin{proof}
The norm bounds and invariance follow from Lemma~\ref{s:Fnorm}.
We first prove
\begin{equation}\label{s:save}
 F_a(q)-F_b(q)\ge\sqrt2\,\kappa_\supprad(a,b)\,[q]_\supprad .
\end{equation}
Choose $m_j\in\M(\HH)$ whose cost in \eqref{s:Fa} is at most
$F_a(q)+\varepsilon_j$, with $\varepsilon_j>0$ tending to zero.
Test $F_b(q)$ with the same $m_j$. By Lemma~\ref{s:dist},
\begin{equation}\label{s:save1}
 F_a(q)-F_b(q)+\varepsilon_j
 \ge \tfrac12\big(W_a(m_j)-W_b(m_j)\big)
 \ge \tfrac12(a-b)e^{-6r_a}m_j(\ii).
\end{equation}
To recover the local size we vary $m_j$ in the direction of the
generator $\eta(w)=4/(\pi|w+\ii|^4)$ of mass one, as in the proof of
Theorem~\ref{loss}. For $s>0$ the density $m_j+s\eta$ belongs to the
cone. Adding $s\eta$ increases $\mass+W_a$ by at most $2s$,
independently of $a$. Since the cost of $m_j+s\eta$ is at least
$F_a(q)$,
\[
 \int_\HH\frac{|q|^2\,\eta}{m_j\,(m_j+s\eta)}\dA
 =\frac{E_\HH(q,m_j)-E_\HH(q,m_j+s\eta)}s
 \le2+\frac{2\varepsilon_j}s .
\]
On $D_\supprad$ we have
$4/(\pi(\supprad^2+4)^2)\le\eta\le4/\pi$. By Lemma~\ref{near}
both factors in the denominator are at most
$y^{-6}\big(e^{4\supprad}m_j(\ii)+4s/\pi\big)$ there. Restricting the
integral to $D_\supprad$ we get
\[
 \frac{4\,[q]_\supprad^2}{\pi(\supprad^2+4)^2}
 \le\Big(2+\frac{2\varepsilon_j}s\Big)
 \Big(e^{4\supprad}m_j(\ii)+\frac{4s}\pi\Big)^2 .
\]
Take $s=\sqrt{\varepsilon_j}$. The left side does not depend on $j$.
Taking square roots and the lower limit we obtain
\[
 [q]_\supprad\le\sqrt{\pi/2}\,(\supprad^2+4)\,e^{4\supprad}\,
 \liminf_{j\to\infty}m_j(\ii).
\]
Substituting this bound in \eqref{s:save1} gives \eqref{s:save}.
Apply \eqref{s:save} to $q(\cdot+x_0)$. The left side is unchanged,
since both $F_a$ and $F_b$ are invariant under horizontal translations.
Hence
\[
 F_a(\T q)+\sqrt2\,\kappa_\supprad(a,b)\,[q(\cdot+x_0)]_\supprad
 \le F_b(q)+\sqrt2\,\kappa_\supprad(a,b)\,[q(\cdot+x_0)]_\supprad
 \le F_a(q).
\]
Divide by $\sqrt2$. For the folds of this chapter use
Proposition~\ref{s:comparison} with $a=\pi$ and $b=3\pi/4$.
Replacing $e^{-6r_\pi}$ by $1/200$ gives
\[
 \frac{(\pi/4)(1/200)}{2\sqrt\pi\,(\supprad^2+4)e^{4\supprad}}
 =\frac{\sqrt\pi}{1600\,(\supprad^2+4)e^{4\supprad}} .
\]
\end{proof}

A different rule for the last layer may give a different pair of
areas. The same proof works as long as we can keep $a$ fixed and
bound all the input areas by one $b<a$. This keeps $F$ fixed and
the coefficient positive at each fixed $\supprad$.

\begin{remark}[The other orders]\label{s:otherorders}
At $\ell=2$ the transfer is the sum of the two layers, and the
transport of Definition~\ref{d:transport} with $k=1$ and $\alpha=0$
copies each layer once. The proofs of this section then apply with
$\Nt_{2,c}\mathbf1(w)=1/(2|w-c|)$ and
$W_\pi(\Nt_{2,c}\mathbf1)\le\pi/\sqrt2<3\pi/4$. For $2<\ell<4$ we do
not know whether the transfer is nonexpanding for the norm $M$.
For Theorem~\ref{an:goal} it would suffice to solve the problem of
Lemma~\ref{an:unit} with $\delta=0$ on symmetric tests at the
required orders. A comparison at two areas would give the further
conclusion of Theorem~\ref{s:five} for the corresponding family.
\end{remark}

\leanstep{The half-disk calculation is \leanid{planeTransport_half_disk}.
For the choice of one density for each pair see
\leanid{areaNorm_compare}. The general estimate
\leanid{TwoAreas.decrease} uses only the two costs on the input
and the comparison with the output. The proof at order two
gives the same function and coefficient. Thus
\leanid{seven_properties_with_two} allows order two and every
real order at least four in a single family.}


\chapter{Compositions of pullbacks at critical orders at least four}\label{ch:answer}
\chaptermark{Compositions of pullbacks}
\stab{
\isym{v}{v}\isym{Z R}{Z(\R)}\isym{v Z}{[v]_Z}\isym{A a b}{A_{a,b}}\isym{P ell}{\Pc_\ell}\isym{Theta}{\Theta}\isym{q Theta}{q_\Theta}\isym{M H}{M_\HH}\isym{M}{M^*}\isym{T ell}{\T_\ell}\isym{C 0}{C_0}\isym{C 1}{C_1}%
$v,\ Z(\R),\ [v]_Z$ & A real field on the line, the Zygmund class and the Zygmund seminorm (Definition~\ref{p:zygmund}).\\
$A_{a,b},\ \Pc_\ell$ & The affine pullbacks and the centered pullback of real order $\ell$ (Definitions~\ref{p:affine} and~\ref{p:centered}).\\
$\Theta,\ q_\Theta$ & A test and its differential on the upper half-plane (Definitions~\ref{p:test} and~\ref{p:cauchy}).\\
$M_\HH,\ M^*$ & The norm of Definition~\ref{norm} on $A^1(\HH)$ and its dual size \eqref{p:dual}.\\
$\T_\ell$ & The transfer operator (Definition~\ref{p:transfer}), extended to $A^1(S_\ell)$ in Definition~\ref{s:transfer}.\\
$C_0,\ C_1$ & The constants \eqref{p:constants}.\\
}
\index[subject]{centered pullback!compositions}%
In this chapter we prove that a composition of affine pullbacks and
centered pullbacks with $\ell\ge4$ increases the Zygmund seminorm by
a bounded amount, whatever its length. The bound on the factor of
increase is uniform. It follows from the last three chapters, and it
answers the question of Section~\ref{p:fieldsec}. The table
recalls the ingredients. In
Section~\ref{a:factorsec} the translation which follows the folding map in
the map $x\mapsto|x|^\ell+c$ is replaced by a diffeomorphism $\phi$
whose inverse is a univalent map of the half-plane into itself, and
the same bound is obtained for the maps $\phi\circ|x|^\ell$.

\gtab{Ingredient}{Source}{
The norm $M$ is invariant under conformal changes of coordinates & Theorem~\ref{main} of Chapter~\ref{ch:conformal}.\\
The dual size $M^*$ of $M_\HH$ is comparable with the Zygmund seminorm, and the affine pullbacks are isometries for it & Theorem~\ref{p:boundary} of Chapter~\ref{ch:pullback}.\\
If the transfer operator does not increase $M$ on test differentials, then the centered pullback does not increase $M^*$ & Proposition~\ref{p:remains} of Chapter~\ref{ch:pullback}.\\
The transfer operator decreases $M$ at orders $\ell\ge4$, and its extension by the Fourier formula agrees with Definition~\ref{p:transfer} on test differentials & Theorem~\ref{s:main} and Proposition~\ref{s:formula} of Chapter~\ref{ch:contraction}.\\
}

\section{The bound for compositions}\label{a:mainsec}

\begin{theorem}[Centered pullbacks from order four]\label{a:answer}
\lean{mapping/Universality/FourPullback,mapping/Universality/MFourConcrete,mapping/Universality/DualSteps,mapping/Universality/SquareNorm,mapping/Universality/LargePullback}
Let $M_\HH$ be the norm of Definition~\ref{norm} on $A^1(\HH)$, let\index[subject]{centered pullback!uniform bound}
$M^*$ be its dual size \eqref{p:dual}, and let $C_0$ and $C_1$ be
the constants \eqref{p:constants}. Let $\ell\ge4$ be a real
number.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item For every test $\Theta$ we have
$M_\HH(q_{\Theta\circ\Pc_\ell})\le M_\HH(q_\Theta)$, and the
inequality is strict if $\Theta\ne0$.
\item For every $v\in Z(\R)$ the function $\Pc_\ell v$ belongs to
$Z(\R)$, and $M^*(\Pc_\ell v)\le M^*(v)$.
\item Let $v_0\in Z(\R)$, and let $v_1,\dots,v_n$ be functions such
that, for each $i$, either $v_i=A_{a,b}v_{i-1}$ for some real $a$ and
$b\ne0$, or $v_i=\Pc_{\ell_i}v_{i-1}$ for some real
$\ell_i\ge4$. Then $v_n\in Z(\R)$,
\[
 M^*(v_n)\le M^*(v_0)\qquad\text{and}\qquad
 [v_n]_Z\le\frac{2C_0}{C_1}\,[v_0]_Z .
\]
\end{enumerate}
\end{theorem}

The constant $2C_0/C_1$ is approximately $4.19$. It does not depend on
the number $n$ of steps, on the affine maps, or on the orders, which
may change from one step to the next.

\begin{proof}
(i) Let $\stripQ =\exp_\ell^*q_\Theta\in\Qc(S_\ell)$. By
\eqref{p:intertwine} the function $\exp_1^*q_{\Theta\circ\Pc_\ell}$
is $\T_\ell \stripQ $. In Chapter~\ref{ch:contraction} the transfer operator
is extended to all of $A^1(S_\ell)$ by a Fourier formula,
Definition~\ref{s:transfer}, and Proposition~\ref{s:formula} says that
the extension agrees with $\T_\ell$ on $\Qc(S_\ell)$. So
Theorem~\ref{s:main} applies to $\stripQ $ and
gives
\[
 M_{S_1}(\T_\ell \stripQ )\le M_{S_\ell}(\stripQ ),
\]
with strict inequality if $\stripQ \ne0$, that is, if $\Theta\ne0$. This is
the hypothesis \eqref{p:hyp} of Proposition~\ref{p:remains}. As in the
proof of that proposition, the conformal invariance in
Theorem~\ref{main} shows that the left side is
$M_\HH(q_{\Theta\circ\Pc_\ell})$ and the right side is
$M_\HH(q_\Theta)$.

(ii) By (i) the hypothesis \eqref{p:hyp} holds. So this is the second
assertion of Proposition~\ref{p:remains}.

(iii) By Lemma~\ref{p:zyg}\,(i) and by the invariance of $M^*$ under
affine pullbacks in Theorem~\ref{p:boundary}, an affine step preserves
the class $Z(\R)$ and the value of $M^*$. By (ii) a centered step
preserves $Z(\R)$ and does not increase $M^*$. By induction
$v_n\in Z(\R)$ and $M^*(v_n)\le M^*(v_0)$. The two inequalities of
Theorem~\ref{p:boundary}\,(i) now give
\[
 [v_n]_Z\le\pi C_0\,M^*(v_n)\le\pi C_0\,M^*(v_0)
 \le\pi C_0\cdot\frac{2\,[v_0]_Z}{\pi C_1}. \qedhere
\]
\end{proof}

\begin{remark}[The norm of the transfer operator is one]\label{a:sharp}
In (i) the inequality is strict for each nonzero test, but there is
no constant smaller than one which works for all tests. Indeed,
suppose that $\kappa$ is a number with
$M_\HH(q_{\Theta\circ\Pc_\ell})\le\kappa\,M_\HH(q_\Theta)$ for every
test, and let $v$ be the fixed field of Remark~\ref{p:fixed}. Since
$\Pc_\ell v=v$, we get for every test, as in the proof of
Proposition~\ref{p:reduce},
\[
 |\Theta(v)|=|(\Theta\circ\Pc_\ell)(v)|
 \le M^*(v)\,M_\HH(q_{\Theta\circ\Pc_\ell})
 \le\kappa\,M^*(v)\,M_\HH(q_\Theta),
\]
hence $M^*(v)\le\kappa\,M^*(v)$. By Theorem~\ref{p:boundary} the number
$M^*(v)$ is finite, and it is positive because $[v]_Z>0$. So
$\kappa\ge1$. The same argument applies to any norm with the
properties (a), (b) and (c) of Section~\ref{p:backsec}. This is why Theorem~\ref{s:main} asserts
a strict inequality and no rate.
\end{remark}

\section{Diffeomorphic parts with a univalent inverse}\label{a:factorsec}\index[subject]{diffeomorphic part!univalent inverse}
\stab{
\isym{phi}{\phi}\isym{psi}{\psi}\isym{J}{\realrange}\isymdef{A phi}{A_\phi}\isym{f}{f}\isym{c}{c}\isymdef{P ell phi}{P_{\ell,\phi}}\isym{Gamma v}{\Gamma_v}\isym{T H ell}{\T^\HH_\ell}\isym{V}{V}\isym{W}{W}\isym{chi}{\chi}%
$\phi,\ \psi,\ \realrange $ & The inverse chart $\psi$ is a univalent map of $\HH$ into itself which is real on the open interval $\realrange $, and $\phi$ is its inverse (Definition~\ref{a:factordef}).\\
$A_\phi$ & The pullback \eqref{a:Aphi} of fields by $\phi$.\\
$f,\ c$ & The map $\phi\circ|x|^\ell$ and its critical value $\phi(0)$.\\
$P_{\ell,\phi}$ & The step $\Pc_\ell A_\phi$, which is the pullback by $f$ with the correction \eqref{a:step} at the critical point.\\
$\Gamma_v$ & The continuous real linear functional on $A^1(\HH)$ with $\Gamma_v(q_\Theta)=\Theta(v)$ for every test (Theorem~\ref{p:boundary}\,(iii)).\\
$\T^\HH_\ell$ & The transfer operator of order $\ell$, read on the half-plane by \eqref{a:TH}.\\
$V,\ W,\ \chi$ & Extensions of fields to the closed half-plane, and a cutoff function.\\
}
Theorem~\ref{a:answer} is about the centered pullback and the affine
pullbacks. By Lemma~\ref{p:basic}\,(v), the pullback by
$x\mapsto|x|^\ell+c$ centered at the critical value is the
product $\Pc_\ell A_{c,1}$. So the
map is a pure folding map followed by a translation. In the theory of
renormalization the maps have the form
\[
 f=\phi\circ|x|^\ell ,
\]
where $\phi$ is a diffeomorphism whose inverse extends to a univalent
map of the upper half-plane into itself. \emph{Can the translation be
replaced by such a diffeomorphism?} It can, and nothing has to be
added to the contraction of Chapter~\ref{ch:contraction}. The answer
is already contained in Corollary~\ref{omitted}.

Let us see why. To pull a field back by $f$ we pull it back by $\phi$,
and then by the power map. We estimate the pullback on tests first. A test $\Theta$ is recorded by its differential
$q_\Theta$ on the half-plane, a pullback acts on the differential by
its transpose, and the transpose of $\Pc_\ell$ is the transfer
operator. So the first thing to find out is what the pullback by
$\phi$ does to a differential. The answer is as simple as one could
wish. Let $\psi$ be the inverse of $\phi$, and suppose that $\psi$
maps $\HH$ into $\HH$. Then the transpose of the pullback by $\phi$ is
\[
 q\longmapsto\psi^*q=(q\circ\psi)\,(\psi')^2 :
\]
\emph{we restrict the differential to the smaller domain $\psi(\HH)$,
and we read it in the coordinate of $\HH$.} This is
Proposition~\ref{a:transpose}. Now the norm $M$ was built so that a
change of coordinates costs nothing and a restriction can only help.
For the holomorphic injection $\psi:\HH\to\HH$,
Corollary~\ref{omitted} gives
\begin{equation}\label{a:restrict}
 M_\HH(\psi^*q)+\int_{\HH\setminus\psi(\HH)}|q|\dA\le M_\HH(q)
 \qquad\text{for every }q\in A^1(\HH).
\end{equation}
So the diffeomorphic part does not increase the norm, and the bound for the
Zygmund seminorm follows for $\phi\circ|x|^\ell$ exactly as for
$|x|^\ell+c$.

A translation acts everywhere. The inverse chart may be real only
on an open interval $\realrange$, with the increasing diffeomorphic part $\phi$
defined on $\psi(\realrange)$. We therefore take fields with compact
support in $\realrange$. When we apply this to a tower,
$\realrange$ contains $I$ and $\psi(\realrange)$ contains $J=[0,1]$.

\subsection*{Inverse charts}
\begin{definition}[Inverse chart]\label{a:factordef}
An \dfn{inverse chart} is a pair $(\psi,\realrange)$, where $\realrange \subset\R$ is a nonempty
open interval and $\psi:\HH\to\HH$ is an injective holomorphic map
which extends continuously to $\HH\cup \realrange $ with real values on $\realrange $.
\end{definition}

The first lemma is the reflection principle, together with the fact
that $\psi$ cannot fold the half-plane at a boundary point without
leaving it.

\begin{lemma}[An inverse chart near its interval]\label{a:regular}
\lean{mapping/Universality/RealSeam,mapping/Universality/ChartReflection,mapping/Universality/ChartInjection,mapping/Universality/ChartSlope,mapping/Universality/ChartImage,mapping/Universality/ChartFactor}
Let $(\psi,\realrange )$ be an inverse chart. Then $\psi$ extends to a holomorphic
function on a neighbourhood of $\HH\cup \realrange $ in $\C$, and $\psi'>0$ on
$\realrange $. The set $\psi(\realrange )$ is an open interval, $\psi$ is a homeomorphism
from $\HH\cup \realrange $ onto $\psi(\HH)\cup\psi(\realrange )$, and
$\psi(\HH)\cup\psi(\realrange )$ is an open subset of the closed half-plane
$\HH\cup\R$.
\end{lemma}

\begin{proof}
Since $\psi$ is continuous on $\HH\cup \realrange $ and real on $\realrange $, the Schwarz
reflection principle extends it to a holomorphic function on the
union of $\HH$, of $\realrange $ and of the lower half-plane, with
$\psi(\bar z)=\overline{\psi(z)}$. Let $x_0\in \realrange $. The function $\psi$
is not constant. Let $k\ge1$ be the order of its first derivative
which does not vanish at $x_0$. The number $\psi^{(k)}(x_0)$ is real,
because $\psi$ is real on $\realrange $, and
\[
 \psi(z)-\psi(x_0)=\frac{\psi^{(k)}(x_0)}{k!}\,(z-x_0)^k\,(1+o(1))
 \qquad\text{as }z\to x_0 .
\]
Suppose that $\psi^{(k)}(x_0)<0$, and let $z=x_0+r\,e^{\pi\ii/(2k)}$
with $r>0$. This point lies in $\HH$ and $(z-x_0)^k=\ii\,r^k$. So the
imaginary part of $\psi(z)$ is $\psi^{(k)}(x_0)\,r^k\,(1+o(1))/k!$,
which is negative for small $r$. This contradicts
$\psi(\HH)\subset\HH$. Suppose that $\psi^{(k)}(x_0)>0$ and $k\ge2$,
and let $z=x_0+r\,e^{3\pi\ii/(2k)}$. Again $z\in\HH$, now
$(z-x_0)^k=-\ii\,r^k$, and the imaginary part of $\psi(z)$ is
$-\psi^{(k)}(x_0)\,r^k\,(1+o(1))/k!$, which is negative for small $r$,
a contradiction. Hence $k=1$ and $\psi'(x_0)>0$.

So $\psi$ is increasing on $\realrange $, and $\psi(\realrange )$ is an open interval. The
map $\psi$ is injective on $\HH\cup \realrange $, since it is injective on each
of the two sets and takes real values on one and non-real values on
the other. Let $x_0\in \realrange $ again, and let $D$ be an open disc about
$x_0$, with $D\cap\R\subset \realrange $, on which the extended function is
injective. Then $\psi(D)$ is an open neighbourhood of $\psi(x_0)$. The
extended function takes $D\cap\HH$ into $\HH$, the interval
$D\cap\R$ into $\R$, and the lower half of $D$ into the lower
half-plane. Therefore
\[
 \psi(D)\cap(\HH\cup\R)=\psi\big(D\cap(\HH\cup\R)\big)
 \subset\psi(\HH)\cup\psi(\realrange ).
\]
So $\psi(\HH)\cup\psi(\realrange )$ contains a neighbourhood of $\psi(x_0)$ in
$\HH\cup\R$. The set $\psi(\HH)$ is open. Hence
$\psi(\HH)\cup\psi(\realrange )$ is open in $\HH\cup\R$. To see the
continuity of the inverse at $\psi(x_0)$, observe that a point of
$\psi(\HH)\cup\psi(\realrange )$ which is close to $\psi(x_0)$ lies in
$\psi(D\cap(\HH\cup\R))$, and the inverse of the restriction of $\psi$
to $D$ is continuous. At the points of $\psi(\HH)$ the inverse is
holomorphic.
\end{proof}

By the lemma the inverse map
\[
 \phi:\psi(\HH)\cup\psi(\realrange )\longrightarrow\HH\cup \realrange
\]
is a homeomorphism, it is holomorphic on $\psi(\HH)$, and on the
interval $\psi(\realrange )$ it is an increasing real analytic diffeomorphism
onto $\realrange $. For a real function $v$ on the line with compact support in
$\realrange $, the \emph{pullback of $v$ by $\phi$} is the function
\begin{equation}\label{a:Aphi}
 (A_\phi v)(x)=\frac{v(\phi(x))}{\phi'(x)}
 =v(\phi(x))\,\psi'(\phi(x))\quad(x\in\psi(\realrange )),
 \qquad(A_\phi v)(x)=0\quad(x\notin\psi(\realrange )).
\end{equation}
It has compact support in $\psi(\realrange )$. This is the pullback of a vector
field which was described at the beginning of
Section~\ref{p:fieldsec}, extended by zero. When $\phi(x)=a+bx$ with
$b>0$, we have $\psi(z)=(z-a)/b$ and $\realrange =\R$, and $A_\phi$ is the
affine pullback $A_{a,b}$ of Definition~\ref{p:affine}, on fields
with compact support.

For a real order $\ell\ge2$ the step which belongs to the map
$f=\phi\circ|x|^\ell$ is
\[
 P_{\ell,\phi}=\Pc_\ell A_\phi .
\]
For $\phi(x)=c+x$ it is the pullback $\Pc_\ell A_{c,1}$ by
$|x|^\ell+c$ centered at the critical value. Let us see what it is in
general. Suppose that $0\in\psi(\realrange )$. Then $f$ is defined on the
symmetric open interval of the $x$ with $|x|^\ell\in\psi(\realrange )$, its
critical point is $0$, its critical value is $c=\phi(0)\in \realrange $, and
$f'(x)=\phi'(|x|^\ell)\,\ell\,|x|^\ell/x$ for $x\ne0$. Substituting
\eqref{a:Aphi} in Definition~\ref{p:centered} we get, for $x\ne0$ in
this interval,
\begin{equation}\label{a:step}
 (P_{\ell,\phi}v)(x)=\frac{v(f(x))}{f'(x)}
 -\frac{v(c)}{\phi'(0)}\cdot\frac{x}{\ell\,|x|^\ell} .
\end{equation}
The first term is the pullback of the field $v$ by $f$. It is
unbounded at the critical point unless $v(c)=0$, and the second term
removes the singularity. \emph{If $v$ vanishes at the critical value,
then $P_{\ell,\phi}v$ is the pullback $v\circ f/f'$, extended by
zero.} If $0\notin\psi(\realrange )$, there is no critical point in the domain
of $f$, the second term is absent, and the same conclusion holds. For
a translation the second term is the constant $v(c)$ divided by $f'$.
In general it is not the pullback of a constant field. We return to
this point in Chapter~\ref{ch:decay}, where the fields are corrected
at every step.

Which inverse charts occur? Suppose that $\psi$ is univalent on the
complement of $\R\setminus \realrange $ in the plane, and real and increasing
on $\realrange $. Then $\psi(\HH)\subset\HH$ automatically. Indeed, if $\psi(z)$
were real for some $z\in\HH$, then
$\psi(\bar z)=\overline{\psi(z)}=\psi(z)$ would contradict the
injectivity. So the connected set $\psi(\HH)$ does not meet the real
line, and it lies above it because $\psi'>0$ on $\realrange $. An explicit
example is
\begin{equation}\label{a:example}
 \phi(x)=(a+bx)^2-3,\qquad
 \psi(z)=\frac{\sqrt{z+3}-a}{b},\qquad \realrange =(-3,\infty),
\end{equation}
with $a,b>0$. Here $\psi(\HH)$ is the quarter-plane $\Re w>-a/b$,
$\Im w>0$, and the map is $f(x)=(a+b\,|x|^\ell)^2-3$.

\begin{bookfigure}
\begin{tikzpicture}
\begin{scope}
 \fill[haze] (-2.2,0) rectangle (3.25,3.8);
 \draw[axisline,->] (-2.35,0)--(3.45,0);
 \foreach \a in {18,36,...,162}{\draw[sea!70] (.5,0)--++(\a:2.52);}
 \foreach \r in {.57,1.28,2.28}{\draw[sea] (.5+\r,0) arc(0:180:\r);}
 \node[hot,label=below:{$-3$}] at (.5,0){};
 \node[boxlabel] at (.5,3.23){Input half-plane};
\end{scope}
\draw[orbit] (3.64,1.8)--(5.66,1.8) node[midway,above]{$\psi$};
\begin{scope}[shift={(7.72,0)}]
 \fill[copper!13] (-1.8,0) rectangle (0,3.8);
 \fill[haze] (0,0) rectangle (3.8,3.8);
 \draw[axisline,->] (-1.95,0)--(4,0);
 \draw[second] (0,0)--(0,3.8);
 \foreach \a in {9,18,...,81}{\draw[sea!70] (0,0)--++(\a:3.4);}
 \foreach \r in {1.62,2.43,3.23}{\draw[sea] (\r,0) arc(0:90:\r);}
 \node[hot,label=below:{$-a/b$}] at (0,0){};
 \node[txt,rotate=90,text=copper] at (-.85,1.9){Omitted set};
 \node[boxlabel] at (2.85,3.28){$\psi(\HH)$};
\end{scope}
\end{tikzpicture}
\caption[The loss from a univalent inverse]{The inverse chart
\eqref{a:example} halves the angle about $-3$ and shifts the vertex
to $-a/b$. The two panels use independent length scales. The
unshaded continuation of the quadrant extends to infinity.}
\label{fig:quarter}
\end{bookfigure}

\subsection*{The pairing with an arbitrary differential}
The differential $\psi^*q_\Theta$ need not be the differential of a test.
So we need the pairing of a field with every element of $A^1(\HH)$.
By Theorem~\ref{p:boundary}\,(iii), for every $v\in Z(\R)$ there is a
unique real linear functional $\Gamma_v$ on $A^1(\HH)$ which is
continuous for the norm $M_\HH$ and satisfies
$\Gamma_v(q_\Theta)=\Theta(v)$ for every test. Its norm is the dual
size, so
\begin{equation}\label{a:Gammabound}
 |\Gamma_v(q)|\le M^*(v)\,M_\HH(q)\qquad\text{for every }q\in A^1(\HH).
\end{equation}
By uniqueness, $\Gamma_v$ depends linearly on $v$. The next lemma
expresses its value on every integrable holomorphic differential
as an integral. Recall that $\db=(\p_x+\ii\p_y)/2$.

\begin{lemma}[The pairing]\label{a:pairing}
\lean{mapping/Universality/PlanePairing,mapping/Universality/BoundaryPairing,mapping/Universality/ExtensionGrowth}
For $v\in Z(\R)$ let $V$ be an extension as in
Lemma~\ref{p:stokes}. Thus $V$ is continuous on the closed
half-plane, coincides with $v$ on the real line and is of class
$C^1$ in $\HH$. We require $\db V$ bounded in $\HH$ and $V(z)=o(|z|^2)$ as
$|z|\to\infty$. Then
\[
 \Gamma_v(q)=-\frac2\pi\,\Re\int_\HH q\,\db V\dA
 \qquad\text{for every }q\in A^1(\HH).
\]
Such a function $V$ exists for every $v\in Z(\R)$.
\end{lemma}

\begin{proof}
The right side is a real linear functional of $q$, and its modulus is
at most $(2/\pi)\sup|\db V|\cdot I_\HH(q)\le(2/\pi)\sup|\db V|\cdot
M_\HH(q)$, by Lemma~\ref{p:squaretest}\,(i). So it is continuous for
the norm $M_\HH$. By Lemma~\ref{p:stokes} its value at a test
differential $q_\Theta$ is $\Theta(v)$. By the uniqueness in
Theorem~\ref{p:boundary}\,(iii) it is $\Gamma_v$. The existence of $V$
is Lemma~\ref{p:extension}.
\end{proof}

Next we move the transfer operator to the half-plane. Let
$\ell\ge4$. By Theorem~\ref{s:main} the operator $\T_\ell$ of
Definition~\ref{s:transfer} maps $A^1(S_\ell)$ into $A^1(S_1)$, and by
Section~\ref{p:logsec} the operations $\exp_\ell^*$ and $\exp_1^*$ are
linear bijections from $A^1(\HH)$ onto $A^1(S_\ell)$ and onto
$A^1(S_1)$. Recall from \eqref{s:TH} that for $q\in A^1(\HH)$ we
write $\T^\HH_\ell q$ for the element of $A^1(\HH)$ with
\begin{equation}\label{a:TH}
 \exp_1^*\big(\T^\HH_\ell q\big)=\T_\ell\big(\exp_\ell^*q\big).
\end{equation}

\begin{lemma}[The folding map on the half-plane]\label{a:fold}
\lean{mapping/Universality/PlaneFold,mapping/Universality/PlaneOperator,mapping/Universality/LinearStrip}
Let $\ell\ge4$. The operator $\T^\HH_\ell$ is a real linear map
of $A^1(\HH)$ into itself, and
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item $\T^\HH_\ell q_\Theta=q_{\Theta\circ\Pc_\ell}$ for every test
$\Theta$,
\item $M_\HH(\T^\HH_\ell q)\le M_\HH(q)$ for every $q\in A^1(\HH)$,
\item $\Gamma_{\Pc_\ell v}(q)=\Gamma_v(\T^\HH_\ell q)$ for every
$v\in Z(\R)$ and every $q\in A^1(\HH)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The operator $\T_\ell$ of Definition~\ref{s:transfer} is real linear
(Remark~\ref{s:unique}), and so are the bijections $\exp_\ell^*$ and
$\exp_1^*$. By Theorem~\ref{s:main},
$M_{S_1}(\T_\ell \stripQ )\le M_{S_\ell}(\stripQ )$ for every $\stripQ \in A^1(S_\ell)$,
and the norm is invariant under the conformal bijections $\exp_\ell$
and $\exp_1$ (Theorem~\ref{main}). This gives (ii). By
Proposition~\ref{s:formula} the operator of
Definition~\ref{s:transfer} agrees on test differentials with the one
of Definition~\ref{p:transfer}, for which
$\T_\ell(\exp_\ell^*q_\Theta)=\exp_1^*q_{\Theta\circ\Pc_\ell}$. This
is (i).

For (iii), note that $\Pc_\ell v\in Z(\R)$ by
Theorem~\ref{a:answer}\,(ii). For a test $\Theta$, (i) gives
\[
 \Gamma_{\Pc_\ell v}(q_\Theta)=\Theta(\Pc_\ell v)
 =(\Theta\circ\Pc_\ell)(v)=\Gamma_v(q_{\Theta\circ\Pc_\ell})
 =\Gamma_v(\T^\HH_\ell q_\Theta).
\]
The definition of $\Gamma_{\Pc_\ell v}$ gives continuity of the
left side of (iii) in $q$ for the norm $M_\HH$. For the right side
we have
$|\Gamma_v(\T^\HH_\ell q)|\le M^*(v)\,M_\HH(\T^\HH_\ell q)
\le M^*(v)\,M_\HH(q)$ by \eqref{a:Gammabound} and (ii). The test
differentials are dense in $A^1(\HH)$ for the area
(Lemma~\ref{p:density}), hence for the norm, which is at most three
times the area. So (iii) holds for every $q$.
\end{proof}

\subsection*{A diffeomorphic part acts on differentials by restriction}
Now the main point of this section.

\begin{proposition}[The transpose of the pullback by $\phi$]\label{a:transpose}
\lean{mapping/Universality/ChartExtension,mapping/Universality/FactorField,mapping/Universality/VectorSupport,mapping/Universality/ChartDbar,mapping/Universality/ChartPairing,mapping/Universality/FactorTranspose}
Let $(\psi,\realrange )$ be an inverse chart with diffeomorphic part $\phi$, and let $v\in Z(\R)$\index[subject]{pullback!by the diffeomorphic part}
have compact support in $\realrange $. Then $A_\phi v$ is continuous, has
compact support in $\psi(\realrange )$, belongs to $Z(\R)$, and
\[
 \Gamma_{A_\phi v}(q)=\Gamma_v(\psi^*q)
 \qquad\text{for every }q\in A^1(\HH).
\]
\end{proposition}

The proof is a change of variables. We extend $v$ to the half-plane
by a function $V$ with compact support in $\HH\cup \realrange $, we transport
$V$ by $\phi$ as a vector field, and we extend the result by zero. The
transported field lives on $\psi(\HH)$, so the differential is only
integrated over $\psi(\HH)$. This is the restriction.

\begin{proof}
\emph{An extension with compact support.} By
Lemma~\ref{p:extension} there is an extension $V_0$ of $v$ with the
properties required in Lemma~\ref{p:stokes}. Let $r>0$ be smaller than
the distance from the support of $v$ to $\R\setminus \realrange $, and let
$\chi$ be a smooth real function on $\C$ which is one on a
neighbourhood of the support of $v$ and vanishes at the points whose
distance to the support of $v$ is at least $r$. Put $V=\chi V_0$. Then
$V$ is continuous on the closed half-plane and of class $C^1$ in
$\HH$, it equals $\chi v=v$ on the real line, and
$\db V=\chi\,\db V_0+V_0\,\db\chi$ is bounded, because $V_0$ is
bounded on the support of $\chi$. The support of $V$ is a compact
subset of $\HH\cup \realrange $. So $V$ is another extension with the properties
required in Lemma~\ref{p:stokes}.

\emph{The transported field.} By Lemma~\ref{a:regular}, $\psi$ is
holomorphic near $\HH\cup \realrange $, and $\phi$ is a homeomorphism from
$\psi(\HH)\cup\psi(\realrange )$ onto $\HH\cup \realrange $. Let
\[
 W=(V\,\psi')\circ\phi\quad\text{on }\psi(\HH)\cup\psi(\realrange ),\qquad
 W=0\quad\text{on the rest of }\HH\cup\R .
\]
On $\psi(\realrange )$ this is $A_\phi v$, by \eqref{a:Aphi}, and on the rest of
the real line $W=0=A_\phi v$. The function $W$ vanishes outside the
image under $\psi$ of the support of $V$. This image is compact, and
it is contained in the set $\psi(\HH)\cup\psi(\realrange )$, which is open in
$\HH\cup\R$. Thus $W$ is continuous on $\HH\cup\R$. To check that it
is $C^1$ in $\HH$, use the composition of $C^1$ functions on
$\psi(\HH)$ and the fact that $W$ vanishes near every other
point of $\HH$. In particular $A_\phi v$ is continuous with compact support
in $\psi(\realrange )$. On $\psi(\HH)$ the map $\phi$ is holomorphic, so for
$w=\psi(z)$
\[
 \db W(w)=\db(V\psi')(z)\cdot\overline{\phi'(w)}
 =\frac{\psi'(z)}{\overline{\psi'(z)}}\ \db V(z).
\]
Hence $|\db W|$ is bounded by the supremum of $|\db V|$. The function
$W$ has compact support. So $W$ has all the properties which
Lemma~\ref{p:stokes} requires of an extension of the function
$A_\phi v$.

\emph{The change of variables.} Let $q\in A^1(\HH)$. The Jacobian of
$\psi$ is $|\psi'|^2$, so the last display gives
\[
 \int_\HH q\,\db W\dA=\int_{\psi(\HH)}q\,\db W\dA
 =\int_\HH q(\psi(z))\,\frac{\psi'(z)}{\overline{\psi'(z)}}\,
 \db V(z)\,|\psi'(z)|^2\dA(z)
 =\int_\HH(\psi^*q)\,\db V\dA .
\]
The function $\psi^*q$ belongs to $A^1(\HH)$, with
$I_\HH(\psi^*q)=\int_{\psi(\HH)}|q|\dA\le I_\HH(q)$, by
\eqref{change}. So by Lemma~\ref{a:pairing}, applied to $v$ and $V$,
\begin{equation}\label{a:both}
 -\frac2\pi\,\Re\int_\HH q\,\db W\dA=\Gamma_v(\psi^*q)
 \qquad\text{for every }q\in A^1(\HH).
\end{equation}

\emph{The Zygmund class.} For a test $\Theta$, Lemma~\ref{p:stokes}
applied to $A_\phi v$ and $W$ gives
$\Theta(A_\phi v)=-\tfrac2\pi\Re\int_\HH q_\Theta\,\db W\dA$, hence
$|\Theta(A_\phi v)|\le\tfrac2\pi\sup|\db W|\cdot I_\HH(q_\Theta)$. So
the dual size $I^*(A_\phi v)$ for the area is finite, and a continuous
function with this property belongs to $Z(\R)$, by
Theorem~\ref{p:zygdual}. Now Lemma~\ref{a:pairing} applies to
$A_\phi v$ and $W$, and with \eqref{a:both} it gives
$\Gamma_{A_\phi v}(q)=\Gamma_v(\psi^*q)$.
\end{proof}

\begin{theorem}[A diffeomorphic part does not increase the dual size]\label{a:factor}
\lean{mapping/Universality/FactorSteps,mapping/Universality/FactorTranspose,mapping/Universality/DualSteps}
Let $(\psi,\realrange )$ be an inverse chart with diffeomorphic part $\phi$, and let $v\in Z(\R)$\index[subject]{dual size!composition with a diffeomorphic part}
have compact support in $\realrange $.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item The function $A_\phi v$ belongs to $Z(\R)$, and
$M^*(A_\phi v)\le M^*(v)$.
\item Let $\ell\ge4$. Then $P_{\ell,\phi}v\in Z(\R)$,
\[
 M^*(P_{\ell,\phi}v)\le M^*(v)\qquad\text{and}\qquad
 \Gamma_{P_{\ell,\phi}v}(q)=\Gamma_v\big(\psi^*\,\T^\HH_\ell q\big)
 \quad\text{for every }q\in A^1(\HH).
\]
Moreover
$M_\HH(\psi^*\T^\HH_\ell q)
+\int_{\HH\setminus\psi(\HH)}|\T^\HH_\ell q|\dA\le M_\HH(q)$.
\item Theorem~\ref{a:answer}\,\textup{(iii)} remains true with a third
kind of step. Let $v_0\in Z(\R)$, and let $v_1,\dots,v_n$ be functions
such that, for each $i$, either $v_i=A_{a,b}v_{i-1}$ for some real $a$
and $b\ne0$, or $v_i=\Pc_{\ell_i}v_{i-1}$ for some real
$\ell_i\ge4$, or $v_i=A_{\phi_i}v_{i-1}$ for the inverse $\phi_i$
of an inverse chart $(\psi_i,\realrange _i)$ such that $v_{i-1}$ has compact support in
$\realrange _i$. Then $v_n\in Z(\R)$,
\[
 M^*(v_n)\le M^*(v_0)\qquad\text{and}\qquad
 [v_n]_Z\le\frac{2C_0}{C_1}\,[v_0]_Z .
\]
\end{enumerate}
\end{theorem}

No hypothesis is made on the set $\HH\setminus\psi(\HH)$ which the
image omits. It may be empty, as for a translation. By the second
inequality in (ii) we lose at least the area of the differential
over the omitted set at each step. In Chapter~\ref{ch:decay} this
loss, when it is bounded below, replaces a computation which is
special to the translations.

\begin{proof}
(i) The function belongs to $Z(\R)$ by
Proposition~\ref{a:transpose}. Let $\Theta$ be a nonzero test. By the
same proposition, by \eqref{a:Gammabound} and by \eqref{a:restrict},
\[
 |\Theta(A_\phi v)|=|\Gamma_v(\psi^*q_\Theta)|
 \le M^*(v)\,M_\HH(\psi^*q_\Theta)\le M^*(v)\,M_\HH(q_\Theta).
\]
The supremum over the tests is $M^*(A_\phi v)$, by \eqref{p:dual}.

(ii) By (i), $A_\phi v\in Z(\R)$ and $M^*(A_\phi v)\le M^*(v)$. By
Theorem~\ref{a:answer}\,(ii) the centered pullback keeps the class
$Z(\R)$ and does not increase $M^*$. The formula for the functional is
Lemma~\ref{a:fold}\,(iii) for the field $A_\phi v$, followed by
Proposition~\ref{a:transpose}. The last inequality is
\eqref{a:restrict} for the differential $\T^\HH_\ell q$, followed by
Lemma~\ref{a:fold}\,(ii).

(iii) By the proof of Theorem~\ref{a:answer}\,(iii), an affine step
preserves $Z(\R)$ and the value of $M^*$, and a centered step
preserves $Z(\R)$ and does not increase $M^*$. A step of the third
kind has the same two properties, by (i). By induction
$v_n\in Z(\R)$ and $M^*(v_n)\le M^*(v_0)$, and the two inequalities of
Theorem~\ref{p:boundary}\,(i) give
$[v_n]_Z\le\pi C_0\,M^*(v_n)\le\pi C_0\,M^*(v_0)
\le(2C_0/C_1)\,[v_0]_Z$.
\end{proof}

\begin{remark}[The image must lie in the half-plane]\label{a:halfplane}
Suppose that $\psi$ is univalent on $\HH$ and real on $\realrange $, but that
$\psi(\HH)$ is not contained in $\HH$. Then the transported field of
Proposition~\ref{a:transpose} lives on a domain which is not a part of
$\HH$, and the transpose of $A_\phi$ is no longer a restriction. It
folds, like the power map itself. The simplest example shows that this
is not a technical point. For a real exponent $1<\gamma\le2$ the map
$\psi(z)=z^\gamma$ is univalent on $\HH$ and real on $\realrange =(0,\infty)$,
its image is a sector of opening $\gamma\pi$, and its inverse is
$\phi(x)=x^{1/\gamma}$. Then
\[
 \phi\circ|x|^\ell=|x|^{\ell/\gamma}.
\]
So a diffeomorphic part of this kind changes the order of the critical point, and
it can bring it down to $\ell/2$. A statement for all maps which are
univalent on $\HH$ would therefore contain the contraction for the
orders between $\ell/2$ and $\ell$, and it cannot follow from the
contraction at the order $\ell$ by a restriction. On the other hand,
for $\gamma<1$ the same map is an inverse chart in the sense of
Definition~\ref{a:factordef}, the order increases to $\ell/\gamma$,
and Theorem~\ref{a:factor} applies. As we saw above, the condition
$\psi(\HH)\subset\HH$ is automatic when $\psi$ is univalent on the
complement of $\R\setminus \realrange $ in the plane.
\end{remark}

\begin{remark}[What a formal verification would need]\label{a:formal}
Theorem~\ref{a:answer} only combines statements of the first three
chapters. Section~\ref{a:factorsec} uses, beyond them, the Schwarz
reflection principle, the local form of a holomorphic function at a
point where its derivative does not vanish, the chain rule for $\db$
under a holomorphic change of variables, and the change of variables
in a plane integral. From Chapter~\ref{ch:conformal} it takes
Corollary~\ref{omitted} and formula \eqref{change}. From
Chapter~\ref{ch:pullback} it takes the boundary pairing and the
extension (Lemmas~\ref{p:stokes} and~\ref{p:extension}), the density
of the tests (Lemma~\ref{p:density}), the duality with the area
(Theorem~\ref{p:zygdual}), and Theorem~\ref{p:boundary}, including
its part (iii). From Chapter~\ref{ch:contraction} it takes
Theorem~\ref{s:main},
Proposition~\ref{s:formula} and Remark~\ref{s:unique}.
\end{remark}


\chapter{Seven properties of the norm}\label{ch:seven}
\chaptermark{The seven properties}
\stab{
\isym{M Omega}{M_\Omega}\isym{M}{M}\isym{M}{M^*}\isym{L}{\mathcal L}\isymdef{C eq}{C_{\rm eq}}\isym{Q}{\stripQ}\isymdef{R ell}{\Rf_\ell}\isym{T ell}{\T_\ell}\isym{P ell c}{P_{\ell,c}}\isym{T H ell c}{\T^\HH_{\ell,c}}\isym{R}{\supprad}\isym{D R}{D_\supprad}\isym{q R}{[q]_\supprad}\isym{B R q}{\Bnd_\supprad(q)}\isym{O}{O}\isym{theta O}{\vartheta(O)}\isym{F}{F}\isymdef{kappa R}{\kappa_\supprad}\isymdef{c R}{c_\supprad}\isym{Gamma v}{\Gamma_v}\isymdef{C 7 R}{C^7_\supprad}\isymdef{norm U C 7}{\Vert U\Vert _{C^7}}%
$M_\Omega,\ M,\ M^*$ & Any norm as in Section~\ref{d:sevensec}, its instance $M=M_\HH$ on the half-plane and the dual size of a field.\\
$\mathcal L,\ C_{\rm eq}$ & The set of critical orders at which the properties are assumed and the constant of the comparison with area.\\
$\stripQ,\ \Rf_\ell,\ \T_\ell$ & A test differential on the strip $S_\ell$, the reflection \eqref{p:Rf} in its middle line and the transfer of Definition~\ref{p:transfer}.\\
$P_{\ell,c},\ \T^\HH_{\ell,c}$ & The pullback \eqref{d:Pdef} of fields by $x\mapsto|x|^\ell+c$, centered at $c$, and the operator on $A^1(\HH)$ which takes the differential of a test $\Theta$ to that of $\Theta\circ P_{\ell,c}$.\\
$\supprad,\ D_\supprad,\ [q]_\supprad,\ \Bnd_\supprad(q)$ & A positive number, the rectangle $|x|<\supprad$, $0<y<1$, the local size \eqref{localsize} and the size \eqref{sm:BR} on translated rectangles.\\
$O,\ \vartheta(O)$ & The set omitted by an inverse and its weighted area \eqref{theta}.\\
$F,\ \kappa_\supprad,\ c_\supprad$ & The function of property 5 and the constants of properties 5, 6 and 7.\\
$\Gamma_v$ & For a Zygmund field $v$, the continuous functional on $A^1(\HH)$ with $\Gamma_v(q_\Theta)=\Theta(v)$ for every test $\Theta$.\\
$C^7_\supprad,\ \|U\|_{C^7}$ & The real fields of class $C^7$ supported in $[-\supprad,\supprad]$, and the largest of the supremum norms of the derivatives of $U$ up to order seven.\\
}
\index[subject]{seven properties of the norm}%
In this chapter we list the seven properties of the norm which the
applications use. We know already that a folding map does not
increase the norm. From this chapter on no argument unfolds the
definition of the norm, and each statement says which of the
properties it uses.

There are three reasons to do this. A statement which uses the first
four properties at one order holds for every norm which has them at
that order, and at the order two the area is such a norm. So one
proof serves at the order two and from the order four on. Between two
and four the contraction of the norm of Chapter~\ref{ch:conformal} is
not proved, and the list says exactly what a norm must satisfy there.
Finally, a formal proof can be organized in the same way, with the
norm as a structure which carries the properties.

Section~\ref{d:sevensec} states the properties and proves that the
norm of Chapter~\ref{ch:conformal} has all seven at every real order
from four on. It also moves the transfer to the half-plane, for an
arbitrary critical value (Lemma~\ref{d:nonexp}). The last two
sections do not involve the norm. Section~\ref{d:pairsec} pairs a
regular field with a differential through its local size, and
Section~\ref{d:zygsec} recovers the values of a Zygmund field from
its second differences. We put them here because the two long
applications, Parts~\ref{part:renorm} and~\ref{part:pullback}, both
use them.

\section{The seven properties}\label{d:sevensec}
On each simply connected proper plane domain $\Omega$ consider a norm
$M_\Omega$ on a solid vector space of measurable coefficients. Solid
means that a measurable coefficient dominated in modulus by a member
of the space belongs to the space. The norm depends only on the
modulus and is monotone in the modulus. The space contains
$A^1(\Omega)$, and there is a constant $C_{\rm eq}$, the same for all
domains, with
\begin{equation}\label{d:area}
 I_\Omega(q)\le M_\Omega(q)\le C_{\rm eq}\,I_\Omega(q)
 \qquad(q\in A^1(\Omega)).
\end{equation}
We write $M=M_\HH$. We fix a set of orders
$\mathcal L\subset[2,\infty)$. Here are the seven properties. The
first four are the hypotheses of Section~\ref{an:start}, now for one
norm at all the orders of $\mathcal L$.

\normlead{1. Invariance.}
Conformal bijections act isometrically by $h^*q=(q\circ h)(h')^2$,
and so do reflections in lines with conjugation of the coefficient.

\normlead{2. Disjoint restriction.}
For finitely many pairwise disjoint simply connected subdomains
$\Omega_j$ of $\Omega$ and every coefficient $f$ in the space,
\[
 \sum_jM_{\Omega_j}(f|_{\Omega_j})
 +\int_{\Omega\setminus\bigcup_j\Omega_j}|f|\dA\le M_\Omega(f).
\]

\normlead{3. Scalar concavity.}
For measurable $a,b\ge0$ on $\Omega$ the function
$t\mapsto M_\Omega(\sqrt{a+tb})$ is concave on $[0,\infty)$ whenever
all its values are finite.

\normlead{4. Contraction on symmetric tests.}
For every $\ell\in\mathcal L$ and every test differential
$\stripQ\in\Qc(S_\ell)$ with $\Rf_\ell\stripQ=\stripQ$,
\begin{equation}\label{d:fourth}
 M_{S_1}(\T_\ell\stripQ)\le M_{S_\ell}(\stripQ),
 \qquad\text{and}\qquad
 M_{S_1}(\T_\ell\stripQ)<M_{S_\ell}(\stripQ)
 \quad\text{if $\ell>2$ and $\stripQ\ne0$.}
\end{equation}
Here $\T_\ell$ is the transfer of Definition~\ref{p:transfer} and
$\Rf_\ell$ is the reflection \eqref{p:Rf} in the middle line of the
strip, with conjugation.

Why do we except the order two? There the folding map is the square, and
the transfer adds the two unit layers of the strip. On a symmetric
test differential the two summands are equal, so the area of the
image is the area of the test, by the two-layer identity
\eqref{s:ordertwo}. No norm between the area and a multiple of it
can do better for all tests at once, and at order two we use the area
itself. Above two the strict inequality is a genuine hypothesis. It
says that a folding map reproduces no test, even up to a factor of modulus
at least one (Lemma~\ref{d:nonexp}). The estimates for products of
folding maps in this book use only the inequality with $\le$. The strict
one gives the first proof in Chapter~\ref{ch:entropy}. There a zero
of a polynomial would produce such a test. Its coefficient at zero
also gives us a way to use scalar concavity. A third proof uses just
one rectangle from property 5.

\smallskip
To move the transfer to the half-plane we need only property 1 and
the weak inequality in property 4.
We use the notation $P_{\ell,c}$ of \eqref{d:Pdef} for the pullback
of fields by $x\mapsto|x|^\ell+c$, centered at $c$.

\begin{lemma}[Nonexpansion]\label{d:nonexp}
\leancurrent{mapping/Universality/TransferExtension,mapping/Universality/TransferTests,mapping/Universality/SymmetricTransfer,mapping/Universality/FourTransfer}
Let $\ell\in\mathcal L$ and $c\in\R$. Assume \eqref{d:area}, property 1
and the weak inequality in property 4 at $\ell$. There is a unique real linear
operator $\T^\HH_{\ell,c}$ on $A^1(\HH)$, continuous for the area,
with $\T^\HH_{\ell,c}\,q_\Theta=q_{\Theta\circ P_{\ell,c}}$ for every
test $\Theta$. It satisfies
\[
 M\big(\T^\HH_{\ell,c}\,q\big)\le M(q)\qquad(q\in A^1(\HH)).
\]
For $\ell\ge4$ the operator is \eqref{s:TH}.

If $\ell>2$ and the strict inequality in property 4 holds at $\ell$,
then $M(q_{\Theta\circ P_{\ell,c}})<M(q_\Theta)$ for every nonzero
test $\Theta$. In this case no nonzero test satisfies
$\Theta\circ P_{\ell,c}=\lambda\,\Theta$ with a real number
$|\lambda|\ge1$.
\end{lemma}
\begin{proof}
Let $\Theta$ be a test and $\stripQ=\exp_\ell^*q_\Theta$. By
Lemma~\ref{p:mirror} the function $\Rf_\ell\stripQ$ is a test
differential and $\T_\ell\Rf_\ell\stripQ=\T_\ell\stripQ$. So
$\T_\ell\stripQ=\T_\ell\stripQ^{\rm s}$ with the symmetric test
differential $\stripQ^{\rm s}=\tfrac12(\stripQ+\Rf_\ell\stripQ)$. By
property 1 and the triangle inequality,
$M_{S_\ell}(\stripQ^{\rm s})\le M_{S_\ell}(\stripQ)$. The weak
inequality in property 4 gives
$M_{S_1}(\T_\ell\stripQ)\le M_{S_\ell}(\stripQ^{\rm s})$.
As in the proof of
Theorem~\ref{s:four}\,(iii),
$\T_\ell\stripQ=(\exp_1+c)^*q_{\Theta\circ P_{\ell,c}}$, and that
argument uses only the definition on tests. The charts are conformal
bijections, so property 1 gives
$M(q_{\Theta\circ P_{\ell,c}})\le M(q_\Theta)$. The map
$q_\Theta\mapsto q_{\Theta\circ P_{\ell,c}}$ is real linear on the
test differentials. By \eqref{d:area} it is bounded for the area,
and the test differentials are dense in $A^1(\HH)$ for the area
(Lemma~\ref{p:density}). So it extends uniquely, and the inequality
extends by continuity. For $\ell\ge4$ the operator \eqref{s:TH}
is continuous for the area and has the same values on the test
differentials, by Theorems~\ref{s:main} and~\ref{s:four}.

Now assume the strict inequality in property 4 at $\ell>2$ and let
$\Theta\ne0$. Then $\stripQ\ne0$ by Lemma~\ref{p:qtest}\,(i).
If $\stripQ^{\rm s}\ne0$, we have
$M_{S_1}(\T_\ell\stripQ)<M_{S_\ell}(\stripQ^{\rm s})\le M_{S_\ell}(\stripQ)$.
If $\stripQ^{\rm s}=0$, then $\T_\ell\stripQ=0$ and
$M_{S_\ell}(\stripQ)>0$. In either case the charts give
$M(q_{\Theta\circ P_{\ell,c}})<M(q_\Theta)$. We claim strictness only
on tests, since it need not survive passage to the limit.
If $\Theta\circ P_{\ell,c}=\lambda\,\Theta$, then
$q_{\Theta\circ P_{\ell,c}}=\lambda\,q_\Theta$ and
$M(q_{\Theta\circ P_{\ell,c}})=|\lambda|\,M(q_\Theta)$, which is
impossible for $|\lambda|\ge1$.
\end{proof}

We write $\T^\HH_\ell=\T^\HH_{\ell,0}$. The local size
$[q]_\supprad$ on the rectangle $D_\supprad$ is defined in
\eqref{localsize}, and the weighted area $\vartheta(O)$ of a
measurable set $O\subset\HH$ in \eqref{theta}.

\normlead{5. A bounded correction for translated powers.}
There is a function $F$ on $A^1(\HH)$ with $0\le F\le M$ which is
invariant under horizontal translations. For each $\supprad>0$ there
is $\kappa_\supprad>0$ such that for all $\ell\in\mathcal L$, all
real $c$ and $a$, and all $q\in A^1(\HH)$,
\begin{equation}\label{d:fifth}
 \boxed{\quad F\big(\T^\HH_{\ell,c}\,q\big)
 +\kappa_\supprad\,\big[q(\cdot+a)\big]_\supprad\le F(q).\quad}
\end{equation}
The observation on the rectangle can move while the input of the
folding map stays fixed. The same function and the same constants must
serve at all the orders of a product. We may equivalently write
$F=M-B$ with a correction $0\le B\le M$.

\normlead{6. Quantitative loss under restriction.}
For each $\supprad>0$ there is $c_\supprad>0$ such that for every
holomorphic injection $\psi:\HH\to\HH$, with omitted set
$O=\HH\setminus\psi(\HH)$, and every $q\in A^1(\HH)$,
\begin{equation}\label{d:sixth}
 \boxed{\quad M(q)-M(\psi^*q)\ge c_\supprad\,\vartheta(O)\,[q]_\supprad .\quad}
\end{equation}

\normlead{7. Quantitative smooth restriction.}
For each $\supprad>0$ there is $c_\supprad>0$ with the following
property. Let $g:\HH\to\HH$ be a holomorphic injection whose omitted
set $O$ has $\vartheta(O)>0$, and which continues analytically
through an open real interval $\realrange$, with real values and
positive derivative there. Let $K_1\subset\realrange$ be a compact
interval. Then there are $h_0,\varepsilon_0>0$ such that
\begin{equation}\label{d:seventh}
 \boxed{\quad M\big(\Psi^\natural|q|\big)
 +c_\supprad\,\vartheta(O)\,\Bnd_\supprad(q)\le M(q)\quad}
\end{equation}
for every $q\in A^1(\HH)$ and every $\Psi=g+H$, where the
displacement $H$ is of class $C^2$ on the closed half-plane, real on
the real line, supported in $K_1\times[0,h_0]$, and satisfies
\eqref{sm:Hbounds}. Here $\Psi^\natural|q|=(|q|\circ\Psi)J_\Psi$, and
$\Bnd_\supprad(q)$ is the size \eqref{sm:BR} on translated
rectangles, formed with the norm at hand. The numbers $h_0$ and
$\varepsilon_0$ are so small that $\Psi$ maps $\HH$ diffeomorphically
onto $g(\HH)$. They may depend on $g$, $K_1$ and $\supprad$. The
coefficient $c_\supprad$ does not depend on the model $g$.

\begin{normtheorem}[The norm of Chapter~\ref{ch:conformal}]\label{d:Mseven}
\leancurrent{mapping/Universality/SevenProperties,mapping/Universality/SolidCoefficients,mapping/Universality/MeasurableProperties,mapping/Universality/FourTransfer,mapping/Universality/BoundedCorrection,mapping/Universality/RestrictionSaving,mapping/Universality/QuantitativeSmooth}
The norm $M_\Omega$ of Definition~\ref{measnorm}, on the spaces\index[subject]{norm M@norm $M$!seven properties}
$\mathcal F(\Omega)$, has the seven properties with
$\mathcal L=[4,\infty)$ and $C_{\rm eq}=3$. In property 5 we may
take $F=F_\pi/\sqrt2$ and
$\kappa_\supprad=\sqrt\pi\,(1600\,(\supprad^2+4)e^{4\supprad})^{-1}$.
In property 6 we may take
$c_\supprad=(\sqrt\pi\,(\supprad^2+4)e^{4\supprad})^{-1}$, and in
property 7 the constant $1/(4A_\supprad)$ of Theorem~\ref{smooth}.
\end{normtheorem}
\begin{proof}
The setting is Proposition~\ref{solid}. Properties 1, 2 and 3 are
Theorem~\ref{three}. Property 4 is contained in
Theorem~\ref{s:main}, which gives the strict inequality on every
nonzero element of $A^1(S_\ell)$, and
property 5 is Theorem~\ref{s:five}. Properties 6 and 7 are
Theorems~\ref{loss} and~\ref{smooth}.
\end{proof}

What must we check about the norm for each application? We take
solidity and the comparison \eqref{d:area} for granted throughout.
The table lists sufficient hypotheses in the order of the book.

\gtab{Result}{Properties used}{
Nonexpansion of a folding map and of a product of folding maps, Lemma~\ref{d:nonexp} & 1 and 4\\[3pt]
Positive transversality and monotonicity of entropy, Theorems~\ref{en:trans} and~\ref{en:entropy} & 1 and strict 4 above two, or\newline 1, 3 and weak 4 including two, or\newline 1, weak 4 and 5\\[3pt]
The dichotomy of Chapters~\ref{ch:reflection}, \ref{ch:windows} and~\ref{ch:read} & 1, 2, 3 and 4, at one order at a time\\[3pt]
Summability for one map at an even order, Proposition~\ref{an:even} & 1, 2 and 6\\[3pt]
Translated powers on the line, Theorems~\ref{d:sum} and~\ref{d:decay} & 1, 4 and 5\\[3pt]
Powers and affine maps, Theorem~\ref{d:th:sequence} & 1, 4 and 5\\[3pt]
Smooth diffeomorphic parts near a family of models, Theorems~\ref{d:th:B} and~\ref{d:th:C} & 1, 4 and 7\\[3pt]
Diffeomorphic parts with a holomorphic inverse, Theorems~\ref{d:factorsum} and~\ref{d:corrected} & 1, 4 and 6\\
}

In the second row scalar concavity detects the asymmetry of the
critical orbit test. The third proof takes from property 5 only
the loss on one fixed rectangle at a time (Lemma~\ref{en:rectangle}).
Elsewhere in the table 4 always means the weak inequality.
In the dichotomy the norm may change with the order, and at order
two we use the area. In Chapter~\ref{ch:decay} the estimates for
products use one norm and common constants at all the orders of the
product. Property 6 is used there and in
Propositions~\ref{an:even} and~\ref{rk:discount}. In the last row, property 6 already
bounds the loss needed at each restriction. Property 2 enters
Lemma~\ref{d:factorstep} and the variant using the ordinary loss.
The boundary pairing and the formulas for the transposes
from Chapters~\ref{ch:pullback} and~\ref{ch:answer} are analytic
identities which do not depend on the norm. For
$\mathcal L=[4,\infty)$ all the results in the table hold for
the norm of Chapter~\ref{ch:conformal}. For orders between two and
four they remain conditional on a norm with the properties used.

The dual size of a field $v$ for the norm at hand is
\[
 M^*(v)=\sup_{\Theta}\frac{|\Theta(v)|}{M(q_\Theta)},
\]
the supremum being over the nonzero tests. Let
$\Theta_0=\delta_{-1}-2\delta_0+\delta_1$ be the second difference.
We write
\[
 C_0=M(q_{\Theta_0})/\pi .
\]
For the norm of Chapter~\ref{ch:conformal} this is the first
constant in \eqref{p:constants}, by Theorem~\ref{p:boundary}. In
general it is at most $C_{\rm eq}$ times that constant. By
\eqref{d:area}, property 1 and Corollary~\ref{p:comparable},
\begin{equation}\label{d:dualcomp}
 \frac{[v]_Z}{\pi C_0}\le M^*(v)\le\frac{2\,[v]_Z}{\pi C_1}
 \qquad(v\in Z(\R)),
\end{equation}
where $C_1$ is the second constant in \eqref{p:constants}. By Theorem~\ref{p:fulldual}
the functional $q_\Theta\mapsto\Theta(v)$ extends to a continuous
real linear functional $\Gamma_v$ on $A^1(\HH)$ with
$|\Gamma_v(q)|\le M^*(v)\,M(q)$, and Lemma~\ref{a:pairing} expresses
it by an extension of $v$. Lemma~\ref{d:nonexp} gives, for
$\ell\in\mathcal L$ and $v\in Z(\R)$,
\begin{equation}\label{d:foldtranspose}
 \Pc_\ell v\in Z(\R),\qquad M^*(\Pc_\ell v)\le M^*(v),\qquad
 \Gamma_{\Pc_\ell v}(q)=\Gamma_v\big(\T^\HH_\ell q\big)
 \quad(q\in A^1(\HH)),
\end{equation}
by the proofs of Proposition~\ref{p:remains} and
Lemma~\ref{a:fold}\,(iii).

\section{Testing a regular field}\label{d:pairsec}\index[subject]{test!regular vector field}
The local size $[q]_\supprad$ of \eqref{localsize} weighs $|q|^2$ by
$y^{12}$ on a rectangle. Why this power? A field with seven
derivatives has an extension to the half-plane whose $\db$ derivative
is of size $y^6$ near the real line. The boundary pairing of
Lemma~\ref{a:pairing} then bounds the value of a test on the field by
the local size of its differential. This is how the corrections of
Parts~\ref{part:renorm} and~\ref{part:pullback} are estimated, and it
explains why they are taken with seven derivatives.

For $\supprad>0$ let $C^7_\supprad$ consist of the real fields of
class $C^7$ on $\R$ supported in $[-\supprad,\supprad]$. We write
$\|U\|_{C^7}$ for the largest of the supremum norms of the
derivatives of $U$ of orders zero through seven. Recall the Zygmund
seminorm $[v]_Z=\sup_{x\in\R,\,r>0}|\Delta_r^2v(x)|/r$ and the
functional $\Gamma_v$ of Section~\ref{d:sevensec}.

\begin{lemma}[A regular field against a test]\label{d:pairing}
\leancurrent{mapping/Universality/RegularPairing,mapping/Universality/SevenDerivatives,mapping/Universality/RegularExtension,mapping/Universality/BoxArea}
For $U\in C^7_\supprad $ and every test $\Theta$,
\[
 |\Theta(U)|\le250\sqrt \supprad \,\|U\|_{C^7}\,[q_\Theta]_\supprad .
\]
\end{lemma}
\begin{proof}
The second differences are bounded by
$\min\{r^2\|U''\|_\infty,4\|U\|_\infty\}$, so $U\in Z(\R)$.
Take $\chi=1$ on $[0,1/2]$, $\chi(y)=\cos^2(\pi(y-1/2))$ on
$[1/2,1]$ and $\chi=0$ above one. Set
\[
 V(x+\ii y)=\chi(y)\sum_{j=0}^6\frac{(\ii y)^j}{j!}\,U^{(j)}(x).
\]
In $\bar\partial V=(\partial_x+\ii\partial_y)V/2$ the consecutive
terms cancel through degree five. Where $\chi=1$ the only term is
$(\ii y)^6 U^{(7)}(x)/(2\cdot6!)$. The derivative of $\chi$ costs
at most $\pi e/2$ times the norm of $U$, and occurs only for $y\ge1/2$.
Thus $|\bar\partial V|\le274 y^6\|U\|_{C^7}$ in $D_\supprad $ and vanishes
outside its closure. The boundary pairing of Lemma~\ref{a:pairing} gives
\[
 |\Theta(U)|\le\frac2\pi\int_{D_\supprad }|q_\Theta\bar\partial V|\dA
 \le\frac{548\sqrt{2\supprad }}{\pi}\|U\|_{C^7}[q_\Theta]_\supprad .\qedhere
\]
\end{proof}

The same extension serves for every integrable differential.

\begin{lemma}[A regular field against an arbitrary differential]\label{d:pairingall}
\leancurrent{mapping/Universality/RegularPairing,mapping/Universality/RegularExtension,mapping/Universality/BoxArea}
For $U\in C^7_\supprad $ and $q\in A^1(\HH)$,
\[
 |\Gamma_U(q)|\le 250\sqrt \supprad \,\|U\|_{C^7}[q]_\supprad  .
\]
\end{lemma}
\begin{proof}
Use the extension in Lemma~\ref{d:pairing}. The
pairing formula of Lemma~\ref{a:pairing} holds for every $q$ by density of the tests.
The bound on $\bar\partial V$ and Cauchy--Schwarz apply without change.
\end{proof}

\section{The values of a Zygmund field}\label{d:zygsec}\index[subject]{Zygmund class!pointwise estimates}
The Zygmund seminorm controls the second differences of a field, and
these leave its affine part undetermined. Two values fix it. The
next lemma says how, and it gives the modulus of continuity which
the seminorm allows. We shall use it on an interval whose endpoints
are fixed by the dynamics.

\begin{lemma}[Two estimates for Zygmund fields]\label{d:zyg}
\leancurrent{mapping/Universality/EndpointEstimate,mapping/Universality/IncrementEstimate}
If $v\in Z(\R)$ and $a\le x\le b$, then
\[
 |v(x)|\le\max\{|v(a)|,|v(b)|\}+\tfrac12(b-a)[v]_Z .
\]
If $\|v\|_\infty\le A$, then for $0<r\le1$,
\[
 |v(x+r)-v(x)|\le r\big(2A+\tfrac12[v]_Z\log_2(2/r)\big).
\]
\end{lemma}
\begin{proof}
On each subinterval the value at the midpoint differs from the
average of the two endpoint values by at most $[v]_Z$ times one
quarter of its length. At each dyadic subdivision this bounds the
increase of the maximum absolute value on the grid. Sum the
geometric series and use continuity. For the second assertion the
slopes on $[x,x+r]$ and $[x,x+2r]$ differ by at most $[v]_Z/2$.
Double until the length first reaches one. The last slope has absolute
value at most $2A$, and at most $\log_2(2/r)$ doublings were needed.
\end{proof}


\chapter{Small loss of norm and symmetry of a quadratic differential}\label{ch:reflection}
\chaptermark{Small loss and symmetry}
\stab{
\isymdef{u 2 h}{u=2\halfstrip}\isymdef{N Omega}{\abstractnorm_\Omega}\isym{C eq}{C_{\rm eq}}\isym{Q}{\stripQ}\isymdef{R u Q}{\Rf_u \stripQ}\isym{Q s}{\stripQ^{\rm s}}\isym{loss Q}{\loss(\stripQ )}\isym{asym Q}{\asym_\stripQ}\isym{lambda}{\lambda}\isym{W}{W}\isym{O}{O}\isym{V}{V}\isym{e}{e}\isymdef{L u Q}{L_u(\stripQ)}\isymdef{J out}{J_{\rm out}}\isym{delta}{\delta}\isym{L}{\bigloss}%
$u=2\halfstrip$ & A real order $u\ge2$ and its half.\\
$\abstractnorm_\Omega,\ C_{\rm eq}$ & A norm with the four properties at the order $u$, and the constant of its comparison with the area. At $u=2$ the norm is the area.\\
$\stripQ ,\ \Rf_u \stripQ,\ \stripQ^{\rm s}$ & The differential of a test on the strip $S_u$, its reflection \eqref{p:Rf} in the middle line, and its symmetric part.\\
$\loss(\stripQ )$ & The loss of norm $\abstractnorm_{S_u}(\stripQ )-\abstractnorm_{S_1}(\T_u \stripQ )$ in one application of the transfer operator.\\
$\asym_\stripQ $ & The asymmetry \eqref{r:asymdef} of $\stripQ $, a nonnegative function on $S_u$.\\
$\lambda,\ W$ & The width of an outer layer, one for $u>2$ and $\tfrac12$ for $u=2$, and the interior band $\lambda<y<u-\lambda$.\\
$O,\ V$ & The image $\T_u\stripQ$ and the remainder after subtracting twice the lower layer of the symmetric part.\\
$e,\ L_u(\stripQ)$ & The distance $1/64$ to each edge and the sum of the two trace integrals at that distance.\\
$J_{\rm out},\ \delta,\ \bigloss$ & The cost on the two outer layers, the loss under symmetrization and the input norm less that cost.\\
}
\index[subject]{symmetry estimate}\index[subject]{loss of norm}%
One application of the transfer does not increase the norm of the
differential of a test. By Remark~\ref{a:sharp} no factor smaller
than one works for all of them. In this chapter we show that a differential $\stripQ$ whose norm
hardly decreases under the transfer is almost symmetric, in a
quantitative sense.

Such differentials appear as soon as the operator is applied many times.
Let $\stripQ _0,\stripQ _1,\stripQ _2,\dots$ be a sequence of
differentials in which each term is obtained from the previous one
by a transfer operator followed by an isometry of the norm. Then the
norms decrease, and the losses of the successive steps add up to at
most the norm of $\stripQ _0$. So in a long sequence most steps lose
almost nothing. If a step with a small loss has a special form, then
most of the sequence has this form.

The transfer discards the antisymmetric part of $\stripQ$. We
measure how far $\stripQ$ and its reflection disagree in direction
by a nonnegative function, the asymmetry
$\asym_\stripQ$. Scalar concavity bounds its integral over the whole
strip by $4\sqrt{\abstractnorm_{S_u}(\stripQ)\,\loss(\stripQ)}$
(Remark~\ref{r:whole}). This is sufficient for a sequence
which is bounded in the norm. But when we put a long block
of functionals into a single differential, its norm may grow with the
length of the block. We need a bound which is independent of that
length.

The difficulty comes from the edges of the strip. Take the
differential of a test. The poles on the real line can have large
residues even when the test acts very little on smooth functions.
The transfer retains precisely these residues. We shall subtract the
two outer layers before estimating the image. The remaining
differential can be read from two interior lines, where the tests
act on smooth kernels. The concavity argument lets us make the same
subtraction on the input side. This gives
Theorem~\ref{r:integralbound}, the only result of this chapter which
the later chapters use.

About the norm we use only the four properties of
Section~\ref{an:start}, at one order. In particular we use neither
the definition of the norm of Chapter~\ref{ch:conformal} nor a
strict inequality for the transfer, and the norm may change with
the order.

\section{Four properties at one order}\label{r:statsec}\index[subject]{norm!four hypotheses}
Throughout the chapter $u=2\halfstrip$ is a real order with $u\ge2$.
If $u>2$, on each simply connected proper plane domain $\Omega$ we
have a norm $\abstractnorm_\Omega$ as in Section~\ref{an:start}. Let us
recall what this means. The norm is defined on a solid vector space
of measurable coefficients which contains $A^1(\Omega)$. It depends
only on the modulus and is monotone in the modulus. On holomorphic
coefficients
\[
 I_\Omega(q)\le\abstractnorm_\Omega(q)\le C_{\rm eq}\,I_\Omega(q),
 \qquad I_\Omega(q)=\int_\Omega|q|\dA .
\]
We shall use the upper bound only to estimate errors which are
holomorphic. The four properties are invariance, disjoint
restriction \eqref{an:cut}, scalar concavity, and nonexpansion
\eqref{an:hyp} on symmetric tests. They are properties 1 to 4 of
Section~\ref{d:sevensec} at the single order $u$, and of the fourth
we use only the inequality with $\le$. The norm and the
constant $C_{\rm eq}$ may depend on $u$. For the norm of
Chapter~\ref{ch:conformal} the four properties hold at every
$u\ge4$, by Theorem~\ref{d:Mseven}.

At $u=2$ we take $\abstractnorm_\Omega=I_\Omega$ on the integrable
measurable coefficients. The first two properties are clear for the
area, and $\sqrt{a_*+xb_*}$ is concave in $x$ at each point. The
two-layer identity \eqref{s:ordertwo} gives
$I_{S_1}(\T_2\stripQ)=2\,I_{S_1}(\stripQ^{\rm s})=I_{S_2}(\stripQ^{\rm s})$
for the symmetric part of a test differential. So the fourth
property holds with equality.

\subsection*{The tests}
A test differential on $S_u$ is $\stripQ=\exp_u^*q_\Theta$ for a
test $\Theta$. Its reflection in the middle line is the function
$(\Rf_u\stripQ)(z)=\overline{\stripQ(\bar z+\ii u)}$ of \eqref{p:Rf},
and $\stripQ^{\rm s}=\tfrac12(\stripQ+\Rf_u\stripQ)$ is its
symmetric part. By Lemma~\ref{p:mirror} the reflection and the
symmetric part are again test differentials, and
$\T_u\stripQ=\T_u\stripQ^{\rm s}$. Invariance under reflection and
the triangle inequality give
$\abstractnorm_{S_u}(\stripQ^{\rm s})\le\abstractnorm_{S_u}(\stripQ)$.
So \eqref{an:hyp}, applied to the symmetric part, holds for every
test differential,
\begin{equation}\label{r:alltests}
 \abstractnorm_{S_1}(\T_u\stripQ)
 \le\abstractnorm_{S_u}(\stripQ^{\rm s})
 \le\abstractnorm_{S_u}(\stripQ)\qquad(\stripQ\in\Qc(S_u)).
\end{equation}
No extension of the transfer by density is required.

\subsection*{The loss}
We call
\[
 \loss(\stripQ )=\abstractnorm_{S_u}(\stripQ )-\abstractnorm_{S_1}(\T_u \stripQ )\ \ge0 \] the \dfn[loss of norm]{loss} of the test differential $\stripQ $. It is the amount
by which one fold decreases the norm.

\subsection*{The asymmetry}
Let $\stripQ $ be a holomorphic function on $S_u$. By \eqref{s:phase}
the \dfn{asymmetry} of $\stripQ$ is the function
\begin{equation}\label{r:asymdef}
 \asym_\stripQ=\asym(\stripQ,\Rf_u\stripQ)
 =\Big(2\,|\stripQ|\,|\Rf_u\stripQ|-2\Re\big(\stripQ\,\overline{\Rf_u\stripQ}\big)\Big)^{1/2}
\end{equation}
on $S_u$. It is continuous and nonnegative. To see what it measures,
write $\stripQ (z)=|\stripQ (z)|e^{\ii\alpha}$ and
$(\Rf_u\stripQ )(z)=|(\Rf_u\stripQ )(z)|e^{\ii\alpha'}$ at a point $z$. Then
\[
 \asym_\stripQ (z)=2\,\sqrt{|\stripQ (z)|\,|(\Rf_u\stripQ )(z)|}\;
 \Big|\sin\frac{\alpha-\alpha'}2\Big| .
\]
So the asymmetry is the geometric mean of the sizes of $\stripQ $ and
of its reflection, times a factor which only depends on the angle
between them. It vanishes at $z$ exactly when one of the two numbers
is zero or they have the same argument. It does not see a difference
between the moduli. The definition gives the identities and bounds
\begin{equation}\label{r:asymprop}
\begin{gathered}
 \asym_\stripQ^2=\big(|\stripQ |+|\Rf_u\stripQ |\big)^2-\big|\stripQ+\Rf_u\stripQ\big|^2,\\
 \asym_\stripQ \le|\stripQ |+|\Rf_u\stripQ |,\qquad
 \asym_\stripQ (\bar z+\ii u)=\asym_\stripQ (z).
\end{gathered}
\end{equation}
For the last one, note that $\stripQ (\bar z+\ii u)$ is the conjugate
of $(\Rf_u\stripQ )(z)$ and $(\Rf_u\stripQ )(\bar z+\ii u)$ is the
conjugate of $\stripQ (z)$. If $\stripQ \in A^1(S_u)$, the second
property shows that $\asym_\stripQ $ is integrable, with integral at
most $2\,I_{S_u}(\stripQ )$. If $\stripQ $ is symmetric, then
$\asym_\stripQ =0$. By the first identity,
\begin{equation}\label{r:pythagoras}
 |\stripQ^{\rm s}|^2+\tfrac14\asym_\stripQ^2
 =\Big(\frac{|\stripQ |+|\Rf_u\stripQ |}{2}\Big)^2 .
\end{equation}
The asymmetry is exactly what the triangle inequality loses, at each
point, when we average $\stripQ$ with its reflection.

\section{The area after removing the outer layers}\label{r:integrated}\index[subject]{area!removal of whole layers}
The poles of a test differential lie on the two edges of the strip.
We keep their full contribution to the norm. What is left can be
estimated from two lines strictly inside the strip.

We take each outer layer to have width $\lambda=1$ if $u>2$ and
$\lambda=\tfrac12$ if $u=2$. The interior band
\[
 W=\{t+\ii y:\ \lambda<y<u-\lambda\}
\]
is then open and nonempty at every order. Write $O=\T_u\stripQ$ and
\[
 V=O-2\stripQ^{\rm s}|_{S_1}.
\]
For a test differential the principal parts at the lower edge have
disappeared from $V$. Write $\stripQ_y(t)=\stripQ(t+\ii y)$ for the
trace at height $y$, put $e=1/64$ and set
\[
 L_u(\stripQ)=\rint
       \big(|\stripQ_e(t)|+|\stripQ_{u-e}(t)|\big)\dt .
\]
The two integrals are finite by Lemma~\ref{s:traces}. The same two
lines serve at every order.

\begin{normlemma}[Area after subtracting the outer layers]\label{r:remainder}
\leancurrent{mapping/Universality/TraceLayers,mapping/Universality/InteriorTraces,mapping/Universality/RemainderAtTwo}
For each real $u\ge2$ there is a finite $C_u$ such that for every
test differential $\stripQ\in\Qc(S_u)$,
\[
 I_{S_1}(V)\le C_u L_u(\stripQ),\qquad
 2\int_{1/2}^{1}\!\rint|\stripQ^{\rm s}_y(t)|\dt\,\dd y\le C_2L_2(\stripQ)
 \quad\text{if }u=2 .
\]
\end{normlemma}
\begin{proof}
Let $U_*$ be the middle trace of $\stripQ^{\rm s}$. By
Lemma~\ref{s:traces}\,(ii) the trace of $\stripQ^{\rm s}$ at height
$y$ has Fourier transform $e^{(\halfstrip-y)\xi}\wh U_*(\xi)$. By the
Fourier formula \eqref{s:transfereq}, subtraction gives
\[
 \wh V_y(\xi)=
 2e^{-y\xi}\Big(e^{\xi}\frac{\sinh(\halfstrip\xi)}{\sinh\xi}-e^{\halfstrip\xi}\Big)\wh U_*(\xi)
 =2e^{-y\xi}\frac{\sinh((\halfstrip-1)\xi)}{\sinh\xi}\wh U_*(\xi)
                 \qquad(0<y<1).
\]
Both formulas are independent of the norm. The Fourier transform of
$B=\stripQ^{\rm s}_e+\stripQ^{\rm s}_{u-e}$
is $2\cosh((\halfstrip-e)\xi)\wh U_*(\xi)$. Thus the multiplier
from $B$ to $V_y$ is
\[
 e^{-y\xi}\frac{\sinh((\halfstrip-1)\xi)}
                 {\sinh\xi\,\cosh((\halfstrip-e)\xi)} .
\]
The value at zero is $\halfstrip-1$. For $u=2$ the multiplier
vanishes identically. For $u>2$ take a closed horizontal
strip around the real axis of half-height strictly smaller than
$\min(\pi,\pi/(2(\halfstrip-e)))$. On this strip the multiplier
is holomorphic and is bounded by
$C_u\exp(-(1-e)|\Re\xi|)$, uniformly for $0\le y\le1$.
For $|\Re\xi|\ge1$ this follows by factoring out the largest
exponential from each hyperbolic function. On the remaining
compact rectangle use continuity at the removable singularity.
Moving the inverse Fourier integral to either horizontal edge
now bounds its kernel by $C_u e^{-c_u|t|}$ for some
$c_u>0$. The integrals on the ends tend to zero by the same
exponential bound. Convolution costs at most a fixed multiple of
the integral of $|B|$. Reflection interchanges the two lines, so
symmetrizing cannot increase the sum of the two trace integrals, and
$\rint|B|\dt\le L_u(\stripQ)$. Integrate in $y$ over the unit
interval.

At $u=2$ we have $\halfstrip=1$, and the multiplier from $B$ to
$\stripQ^{\rm s}_y$ is $e^{(1-y)\xi}/(2\cosh((1-e)\xi))$. For
$\tfrac12\le y\le1$ it is bounded by
$C\exp(-(\tfrac12-e)|\Re\xi|)$ on a horizontal strip of half-height
smaller than $\pi/(2(1-e))$. The decay rates on the two tails are
$y-e$ and $2-y-e$. The same contour argument applies. Integrate in
$y$ over $[\tfrac12,1]$.
\end{proof}

By symmetry the norms of $\stripQ^{\rm s}$ on the two outer layers
agree. We denote their sum by
\[
 J_{\rm out}=2\,\abstractnorm_{S_\lambda}\big(\stripQ^{\rm s}|_{S_\lambda}\big).
\]

\begin{normlemma}[Subtracting the layers]\label{r:layers}
\leancurrent{mapping/Universality/TraceLayers,mapping/Universality/LayerComparison,mapping/Universality/NormComparison,mapping/Universality/QuadraticComparison}
For every test differential at an order $u\ge2$,
\[
 \abstractnorm_{S_1}(O)\le J_{\rm out}+C_{\rm eq}C_u\,L_u(\stripQ),
\]
with $C_{\rm eq}=1$ at $u=2$.
\end{normlemma}
\begin{proof}
Let $u>2$. Then $O=2\stripQ^{\rm s}|_{S_1}+V$ and $\lambda=1$. The
remainder $V$ is holomorphic and integrable. The triangle inequality,
the upper comparison with the area and Lemma~\ref{r:remainder} give
$\abstractnorm_{S_1}(O)\le J_{\rm out}+C_{\rm eq}I_{S_1}(V)$ and the
assertion. At $u=2$ the norm is the area and
$O=2\stripQ^{\rm s}|_{S_1}$, by \eqref{s:ordertwo}. Its area on the
layer $S_{1/2}$ is $J_{\rm out}$. Its area on $\tfrac12\le y<1$ is
the left side of the second inequality in Lemma~\ref{r:remainder}.
\end{proof}

\section{One integral of the asymmetry}\label{r:bandsec}
If a test differential and its reflection point in the same
direction, adding them costs nothing in the triangle inequality. The
loss in one fold bounds this cost. We use concavity to compare it
with the cost of increasing the asymmetry inside $W$ while leaving
both outer layers untouched.

The next estimate contains a sum before we square. We can put
a different weight on every window. There is no cost for the
number of windows or for their widths.

\begin{normtheorem}[Reflection on the interior band]\label{r:integralbound}
\leancurrent{mapping/Universality/ComparisonBand,mapping/Universality/ScalarReflection,mapping/Universality/AbstractNorm,mapping/Universality/NormComparison,mapping/Universality/QuadraticComparison,mapping/Universality/TraceLayers}
Assume the four properties at a real order $u\ge2$, with the area at\index[subject]{asymmetry!integral estimate}\index[subject]{reflection!interior band}
$u=2$. There is a constant $K_u$ such that, for every test
differential $\stripQ\in\Qc(S_u)$,
\begin{equation}\label{r:bandestimate}
 \boxed{\quad
 \left(\int_W\asym_\stripQ\dA\right)^2
 \le 16\,\loss(\stripQ)
       \big(\loss(\stripQ)+K_u L_u(\stripQ)\big).\quad}
\end{equation}
For any finite or countable family of disjoint measurable
$V_j\subset W$ and measurable $\psi_j:\R\to[0,1]$, the same
bound holds for
$\big(\sum_j\int_{V_j}\psi_j(t)\asym_\stripQ\dA\big)^2$,
and hence for the sum of the squares. We may take
$K_u=C_{\rm eq}C_u$ with the constant of Lemma~\ref{r:remainder}.
\end{normtheorem}
\begin{proof}
Write
\[
 \delta=\abstractnorm_{S_u}(\stripQ)-\abstractnorm_{S_u}(\stripQ^{\rm s}),\qquad
 \bigloss=\abstractnorm_{S_u}(\stripQ)-J_{\rm out}
\]
for the loss on averaging and for the input norm less the cost on
the two outer layers. By \eqref{r:alltests},
$0\le\delta\le\loss(\stripQ)$. The reflection maps the upper layer
onto the lower one, and $\stripQ^{\rm s}$ is symmetric. So by
invariance $J_{\rm out}$ is the sum of the norms of the restrictions
of $\stripQ^{\rm s}$ to the two outer layers. Disjoint restriction
\eqref{an:cut} gives
$J_{\rm out}\le\abstractnorm_{S_u}(\stripQ^{\rm s})$, that is,
$\delta\le\bigloss$. By Lemma~\ref{r:layers},
\[
 \bigloss=\loss(\stripQ)+\abstractnorm_{S_1}(O)-J_{\rm out}
      \le\loss(\stripQ)+K_u L_u(\stripQ).
\]
To use both differences at once consider the scalar function
\[
 H(x)=\abstractnorm_{S_u}\left(
 \sqrt{|\stripQ^{\rm s}|^2+x\,{\bf1}_W\asym_\stripQ^2/4}\right)
 \qquad(x\ge0).
\]
At $x=1$ the coefficient equals
$(|\stripQ|+|\Rf_u\stripQ|)/2$ on $W$, by \eqref{r:pythagoras}, and
is bounded by it elsewhere. The norm depends only on the modulus and
is monotone, so $H(1)\le\abstractnorm_{S_u}(\stripQ)$ by the triangle
inequality and invariance under reflection. For every $x$ the
coefficient is at most $\max(1,\sqrt x)$ times the same majorant.
Solidity gives finiteness. By scalar concavity $H$ is concave, and
$H(0)=\abstractnorm_{S_u}(\stripQ^{\rm s})$. For $x\ge1$ the chord
from zero to one bounds $H(x)$ from above,
\[
 H(x)\le H(0)+x\big(H(1)-H(0)\big)\le H(0)+x\delta .
\]
On the two outer layers the coefficient is $|\stripQ^{\rm s}|$ for
every $x$. Disjoint restriction \eqref{an:cut} to these layers bounds
$H(x)$ from below. Consequently
\[
 J_{\rm out}+\tfrac12\sqrt x\int_W\asym_\stripQ\dA
 \le H(x)\le H(0)+x\delta ,\qquad
 \tfrac12\sqrt x\int_W\asym_\stripQ\dA\le\bigloss+(x-1)\delta .
\]
Take $x=\bigloss/\delta$ when $\delta>0$ and let $x$ tend to infinity
when $\delta=0$. The square of the integral is at most
$16\bigloss\delta$. The assertions about the windows follow by
positivity and disjointness.
\end{proof}

\begin{remark}[Without the layers]\label{r:whole}
Take the indicator of the whole strip in place of ${\bf1}_W$ and
omit the outer layers. Disjoint restriction with an empty family
gives $\tfrac12\sqrt x\int_{S_u}\asym_\stripQ\dA\le H(x)$, and the
same choice of $x$ yields
\[
 \left(\int_{S_u}\asym_\stripQ\dA\right)^2
 \le16\,\abstractnorm_{S_u}(\stripQ)\,\loss(\stripQ).
\]
The norm of the input appears on the right. For a block
of functionals it can be large. In \eqref{r:bandestimate} it has been
replaced by the loss and two trace integrals.
\end{remark}

\begin{remark}[Why an integral suffices]
For disjoint subsets of $W$ we may add their contributions before
squaring. A family of multiplicity at most $m$ costs a factor $m$
in the integral. In the application this multiplicity comes from
the geometry of successive renormalizations and is independent of the length
of the block.
\end{remark}

\begin{remark}[How the estimate is used]\label{r:use}
In Chapter~\ref{ch:windows} we move the estimate to the half-plane,
where the two lines become two rays and the windows are placed at
the scales of the restrictive intervals. In
Chapter~\ref{ch:observations} we put a whole block of functionals
into one differential and bound its loss. In Chapter~\ref{ch:read}
we sum the contributions to the two trace integrals over the
scales. A differential whose asymmetry vanishes on an open set is
symmetric. We prove this where we use it, in
Lemma~\ref{an:test}. The position of the critical orbit then
excludes a nonzero symmetric limit.
\end{remark}

\begin{remark}[The formal proof]\label{r:formal}
In Lean, \leanid{strip_remainder} gives Lemma~\ref{r:remainder}.
The scalar inequality \leanid{Test.reflection} applied to
\leanid{comparisonGauge} gives \leanid{band_reflection}, which is
Theorem~\ref{r:integralbound}. The formal development also contains
an estimate with a supremum of the image in place of the two trace
integrals, \leanid{weighted_reflection}, for the norm of
Chapter~\ref{ch:conformal}. This text no longer uses it.

Beyond the four properties, this chapter uses Tonelli's theorem, the
convolution inequality for integrable functions and a shift of
contour for a Fourier integral. From Chapter~\ref{ch:pullback} it
takes Lemma~\ref{p:mirror}. From Chapter~\ref{ch:contraction} it
takes Lemma~\ref{s:traces}, the Fourier formula
\eqref{s:transfereq} on test differentials and the two-layer
identity \eqref{s:ordertwo}. It does not use
Chapter~\ref{ch:decay}.
\end{remark}


\roadpart[The second tool]{part:sign}{The starting condition and the convexity of inverse branches}{
\stab{
\isym{S}{S}\isymdef{z i}{z_i}\isym{g}{g}\isymdef{y}{y}\isymdef{D f}{\D(f)}%
$S,\ z_i$&The dynamics $S=Q_\ell\circ\phi$ in the coordinate of the diffeomorphic part and the successive positions $z_i=S^i(z_0)$.\\
$g,\ y$&An inverse of a composition of regular branches and its argument, the last position of the segment.\\
$\D(f)$&The margin of the starting condition, the smallest of the three margins of the full inverse of the diffeomorphic part.\\
}
In this part we construct the second tool, a condition on a single
unimodal map $f=\phi\circ Q_\ell$ which we call the \dfn{starting condition}. It asks that three numbers, computed from the
nonlinearity of the inverse of the diffeomorphic part, be positive.
We write it as $\D(f)>0$.

The main result is Theorem~\ref{sg:th:sign}. Let $S=Q_\ell\circ\phi$.
Under the starting condition the iterate $S^m$ has positive second
derivative at $z_0$, for every segment $z_0,\dots,z_m$ of an orbit of
$S$ with $0\le z_0\le z_m$ which stays above $z_m$ in between. For an
affine diffeomorphic part this is Theorem~5.2 of \cite{ERP}. Here the
diffeomorphic part need not be affine. The starting condition is
inherited by the renormalizations (Corollary~\ref{sg:heredity}). As
a consequence, the variation which raises the critical value grows
under the linearized renormalizations, at least like the product of
the periods (Corollary~\ref{sl:expand}). This is the origin of the
unstable direction of the renormalization operator.

Throughout this part $\ell$ is any fixed order at
least two. We will use the result separately for each order
in \eqref{lin:interval}.}{
\routegraph{Increase the height}{The inverse curvature decreases. Raise the last point until it meets an intermediate position.}
{Look at the cycle}{A negative multiplier reverses a contribution. Compare the part before the cycle with one whole turn.}
{Keep a second orbit}{To move an inverse past zero we retain a second segment ending below the height being tested.}}
\newcommand{\cyc}{\mathsf R}
\newcommand{\leftpre}{Z_{\rm L}}
\newcommand{\wordB}{\mathsf B}
\newcommand{\signsigma}{\varsigma}
\newcommand{\cycscalar}{\mathfrak r}
\newcommand{\signcap}{\mathscr T}
\newcommand{\chordroot}{\upsilon}

\begin{partintro}{The starting condition, at one renormalization and at all the later ones}
\stab{
\isym{f}{f}\isym{phi}{\phi}\isym{psi}{\psi}\isym{S}{S}\isym{z i}{z_i}\isym{m}{m}\isymdef{Npsi}{\N\psi}\isymdef{r}{-r}\isym{mu}{\mu}\isym{alpha}{\alpha}\isym{h 0}{h_0}\isym{D f}{\D(f)}\isym{R}{R}\isym{q n}{q_n}\isym{V}{V}\isymdef{V n}{V_n}\isym{eta}{\eta}%
$f,\ \phi,\ \psi$&A map $f=\phi\circ Q_\ell$ of real order $\ell\ge2$, its increasing diffeomorphic part and the full inverse $\psi=\phi^{-1}$ of the diffeomorphic part, defined on $I$.\\
$S,\ z_i,\ m$&The map $S=Q_\ell\circ\phi$, which is $f$ seen after the folding map, a segment $z_i=S^i(z_0)$ of one of its orbits and the length of the segment.\\
$\N\psi$&The nonlinearity $(\log\psi')'$ of the full inverse.\\
$-r,\ \mu$&The negative fixed point of $f$ and its absolute multiplier $|f'(-r)|$.\\
$\alpha,\ h_0$&The reciprocal $1/\ell$ of the order and the threshold for negative cycles, an explicit number below one.\\
$\D(f)$&The margin, the smallest of the three numbers \eqref{sg:three}.\\
$R,\ q_n$&The first return and the product of the periods of the first $n$ renormalizations.\\
$V,\ V_n,\ \eta$&A variation of the diffeomorphic part with $V(1)=0$, its image under the linearized renormalizations through $n$ levels and a lower bound for its slope $-(V/\phi')'$.\\
}
\section*{A composition of convex maps}
Look at a map after the folding map, through $S=Q_\ell\circ\phi$. For the
family $x\mapsto|x|^\ell+c$ the diffeomorphic part is affine, and $S$ is convex
on each side of its turning point. A renormalization is a composition of many
such steps. Is it convex?

There is no reason why it should be. By the chain rule,
\[
 (h\circ g)''=(h''\circ g)\,(g')^2+(h'\circ g)\,g'' .
\]
When the outer map $h$ decreases, the convexity of the inner map
counts against us. A renormalization has steps of both kinds. Each term may
be positive while the sum is not.

And yet, for the power family, the iterate is convex on the segments
which matter. Take a piece of orbit $z_0,\dots,z_m$ of $S$ which ends
at a height $z_m>0$, stays strictly above this height in between and
starts at or below it (Figure~\ref{fig:introsign}, on the right).
Then $(S^m)''(z_0)>0$. This is Theorem~5.2 of \cite{ERP}. Its proof
is an induction on the length of the segment and on the period of
certain cycles.

Why do we care about a second derivative? Move the diffeomorphic part a little,
in a direction which raises the critical value. The renormalization changes
by a sum over its steps, and the summands carry the signs of the
branches. The second derivative of the iterate is what compares this
sum with the change of scale at the end of the central interval.
With a sign for it we shall see the perturbation grow.

\section*{Diffeomorphic parts which are not affine}
The induction of \cite{ERP} starts from explicit inequalities for
powers. For a diffeomorphic part which is not affine they are not available.
What must we know about the diffeomorphic part in order to start? Three numbers
(Figure~\ref{fig:introsign}, on the left). The first two are
\[
 \ell-1+\N\psi(-1),\qquad \ell-1-\N\psi(1).
\]
They are positive when the full inverse does not bend too much at the
two ends of $I$. Then each single step of $S$ is convex, because
$\N\psi$ is monotone when $\Sch\psi\ge0$ (Lemma~\ref{sg:base}). The
third number looks at the negative fixed point $-r$ of $f$,
\[
 1+\frac{r\,\N\psi(-r)}{\ell-1}
       -\min\Big\{h_0,\frac{1+\alpha}{\mu}\Big\}.
\]
It asks of the shortest negative cycle, the fixed point, the estimate
which the induction will then prove for every cycle with a negative
multiplier. The margin $\D(f)$ is the smallest of the three numbers.
For an affine diffeomorphic part the first two are equal to $\ell-1$ and the
third is at least $1-h_0>0$.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[x=4.3cm,y=1.55cm]
 \fill[copper!11] (-.2056,-1) rectangle (0,1);
 \draw[guide] (-.2056,-1)--(1,-1)--(1,1)--(-.2056,1)--cycle;
 \draw[axisline,->] (-.3,0)--(1.14,0) node[right]{$t$};
 \draw[axisline] (0,-1.08)--(0,1.12);
 \draw[primary,domain=-.2056:1,samples=60] plot(\x,{-.7+1.5*\x+.2*\x*\x});
 \draw[guide] (0,-.424)--(.18,-.424);
 \node[hot] at (-.2056,-1){};\node[dot] at (1,1){};
 \fill[orchid] (.18,-.424) circle[radius=2.2pt];
 \node[left] at (-.2056,-1){$-1$};
 \node[right] at (1,1){$1$};
 \node[left] at (0,-.424){$-r$};
 \node[copper,anchor=west] at (-.17,-1.22){first margin};
 \node[sea,anchor=east] at (.96,1.22){second margin};
 \node[orchid,anchor=west] at (.24,-.5){third margin};
 \node[sea] at (.56,.42){$\phi$};
 \node[above,boxlabel] at (.4,1.5){Where the three margins are read};
\end{scope}
\begin{scope}[shift={(7.6,-1.55)}]
 \draw[axisline,->] (0,0)--(6.1,0);
 \draw[axisline,->] (0,0)--(0,3.5);
 \draw[guide] (0,1.25)--(5.7,1.25);
 \draw[primary] (.5,.7)--(1.5,2.75)--(2.5,1.95)--(3.5,3.05)--(4.5,2.2)--(5.5,1.25);
 \foreach \x/\y in {1.5/2.75,2.5/1.95,3.5/3.05,4.5/2.2}{\node[dot] at (\x,\y){};}
 \node[hot] at (.5,.7){};\node[hot] at (5.5,1.25){};
 \node[below] at (.5,0){$0$};\node[below] at (5.5,0){$m$};
 \node[right] at (5.6,1.25){$z_m$};
 \node[below right] at (.5,.72){$z_0$};
 \node[txt] at (3,3.42){in between, strictly above $z_m$};
 \node[above,boxlabel] at (3,3.87){A segment which returns to its lowest height};
\end{scope}
\end{tikzpicture}
\caption[The three margins and the segments they control]{Left: the graph
of a full diffeomorphic part. The three margins read the nonlinearity of its
inverse $\psi$ at three heights, the two ends $-1$ and $1$ and the
negative fixed point $-r$ of the map. The shaded part is the
extension of the diffeomorphic part below zero. Right: the heights of a segment
of the kind in the sign theorem. It ends at $z_m$, stays above $z_m$
in between and starts at or below $z_m$.}
\label{fig:introsign}
\end{bookfigure}

\section*{The main results}
The \emph{starting condition} is $\D(f)>0$, with two standing
assumptions on the map. The full inverse $\psi$ is of class $C^3$
with $\Sch\psi\ge0$, and every cycle of $S$ of positive minimum
repels. Definition~\ref{sg:assumptions} asks a little less of the
margins. The first two must be positive and the third nonnegative.

\begin{partresult}[The sign of inverse branches, Theorem~\ref{sg:th:sign}]
\resultlinks{inverseSign}
Let $\ell\ge2$ and let $f$ satisfy the starting condition. Let
$m\ge1$ and let $z_i=S^i(z_0)$, $0\le i\le m$, be a segment with
\[
 0\le z_0\le z_m,\qquad z_m>0,\qquad z_i>z_m\quad(0<i<m).
\]
Then $(S^m)''(z_0)>0$. Equivalently, the derivative of the inverse
branch along the segment decreases in modulus when we raise its
endpoint $z_m$.
\end{partresult}

\begin{partresult}[The sign at every later renormalization, Corollary~\ref{sg:heredity}]
\resultlinks{heredity}
Suppose that $f$ satisfies the starting condition and can be
renormalized $n$ times, each time by a full step with critical value
in $(-1,0)$. Then the renormalizations $Rf,\dots,R^nf$ satisfy the hypotheses
of Definition~\ref{sg:assumptions}. So the sign holds for each of
them, for segments of every length.
\end{partresult}

\begin{partresult}[An expanding direction, Corollary~\ref{sl:expand}]
\resultlinks{expandingDirection}
In the same situation let $V$ be a variation of the diffeomorphic part with
$V(1)=0$ whose slope $-(V/\phi')'$ is at least $\eta>0$. For instance
$V(t)=(1-t)\phi'(t)$ has slope one. Then its image $V_n$ under the
linearized renormalizations satisfies
\[
 V_n(0)\ge e^{-2(\ell-1)}\,\eta\,q_n\ge e^{-2(\ell-1)}\,\eta\,2^n .
\]
So the critical value of the $n$th renormalization moves at a rate which grows
at least like the period.
\end{partresult}

\resultlinks{deepLevels}
For the orders and bounded combinatorics of Theorem~\ref{tr:entry},
every sufficiently deep renormalization satisfies the strict starting
condition. The lower bound on the margins is uniform. The first
level at which the bound holds may depend on the initial map.

\emph{If the starting condition holds
for one renormalization, then from that level on we have the
convexity of \cite[Theorem~5.2]{ERP}, and it gives a direction in
which renormalization expands} (Figure~\ref{fig:introreturns}). The
third result is proved in Chapter~\ref{ch:slopes}, inside
Part~\ref{part:renorm}, because it needs the formula for the
derivative of a renormalization. We state it here because it is what the tool
is for.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[mathbox,text width=30mm] (a) at (0,0){$\D(f)>0$\\[1pt]{\footnotesize the starting condition at one level}};
 \node[mathbox,text width=30mm] (b) at (4.6,0){the condition at $Rf$\\[1pt]{\footnotesize Lemma~\ref{tr:pass}}};
 \node[mathbox,text width=30mm] (c) at (9.2,0){the condition at $R^2f$\\[1pt]{\footnotesize and so on}};
 \node (d) at (12.3,0){$\cdots$};
 \draw[move] (a)--(b);\draw[move] (b)--(c);\draw[move] (c)--(d);
 \foreach \x in {0,4.6,9.2}{
   \draw[orbit] (\x,-.66)--(\x,-1.3);
   \node[txt] at (\x,-1.58){convex on every segment};}
 \draw[axisline] (-1.7,-3.9)--(12.6,-3.9);
 \foreach \x/\h/\lab in {0/.3/{$V_0(0)$},4.6/.6/{$V_1(0)\ge C\eta\,q_1$},9.2/1.2/{$V_2(0)\ge C\eta\,q_2$}}{
   \fill[copper!55] (\x-.32,-3.9) rectangle (\x+.32,-3.9+\h);
   \node[below] at (\x,-3.95){\lab};}
 \node[txt,anchor=west] at (-1.7,-2.45){the displacement of the critical value};
\end{tikzpicture}
\caption[From one level to every later one]{The starting condition passes from each
renormalization to the next, and with it the sign. The variation which
raises the critical value then grows at least like the period. Here
$C=e^{-2(\ell-1)}$.}
\label{fig:introreturns}
\end{bookfigure}

Must we assume the starting condition? An affine diffeomorphic part satisfies it
at once (Proposition~\ref{sg:affinecase}). For a general map which
can be renormalized forever with bounded periods, every sufficiently
deep renormalization satisfies it, with a margin bounded below
(Theorem~\ref{tr:entry}). That theorem uses complex bounds at an even
order and the persistence of towers, so its place is in
Part~\ref{part:renorm}.

\section*{How the proof goes}
Raise the endpoint of a segment and follow the inverse branch.
Nothing happens until the endpoint meets one of the intermediate
positions. At that moment the segment is a shorter segment followed
by a cycle. So the induction carries two assertions, the sign for
segments and an estimate at the minimum of a cycle with a negative
multiplier (Theorem~\ref{sg:th:cycle}). The three margins are the two base
cases (Lemma~\ref{sg:base}). The first two give the sign for one
step. The third gives the estimate for the fixed point of the
decreasing branch.

Chapters~\ref{ch:trigger} to~\ref{sg:sec:extended} state the results
and set up the induction. Chapters~\ref{sg:sec:positive}
to~\ref{sg:sec:repeated} treat the minimum of a negative cycle, and
Chapters~\ref{sg:sec:order} to~\ref{sg:sec:end} the last two inverse
branches, where a second orbit, the witness, has to be kept.
Chapter~\ref{sg:sec:heredity} passes the starting condition to the renormalization.

What is inherited and what is new? The induction on length and
period, for pure powers, is in \cite{ERP}. Here it is carried out in
the coordinate of the diffeomorphic part, for a diffeomorphic part which need not be affine. The
starting condition, the comparisons which it requires and
the passage to the renormalization are what this part adds.
\end{partintro}


\chapter{The starting condition and the sign of inverse branches}\label{ch:trigger}
\chaptermark{The starting condition}
\stab{
\isym{ell}{\ell}\isym{alpha}{\alpha}\isym{delta}{\delta}\isym{psi}{\psi}\isym{phi}{\phi}\isym{f}{f}\isym{S}{S}\isym{z i}{z_i}\isym{y}{y}\isym{g}{g}\isymdef{P ij}{P_{ij}}\isymdef{K ij}{K_{ij}}\isymdef{H ij}{H_{ij}}\isym{r}{-r}\isym{mu}{\mu}\isym{h 0}{h_0}\isym{D f}{\D(f)}\isym{lambda}{\lambda}\isym{a}{a}\isym{T}{T}%
$\ell,\ \alpha,\ \delta$&The critical order, its reciprocal and $1-\alpha$.\\
$\psi,\ \phi,\ f,\ S$&The full inverse of the diffeomorphic part on $I$, its inverse, the phase map $\phi\circ Q_\ell$ and the map $Q_\ell\circ\phi$ on the extended interval of the diffeomorphic part.\\
$z_i,\ y,\ g$&The positions of a segment, its last position and the inverse branch ending there.\\
$P_{ij}, K_{ij}, H_{ij}$&The inverse derivative, the negative logarithmic derivative of the inverse divided by $\delta$, and the latter quantity times $z_j$.\\
$-r,\ \mu,\ h_0$&The negative fixed point of $f$, its absolute multiplier and the threshold for negative cycles.\\
$\D(f)$&The minimum of the two endpoint margins and the fixed point margin.\\
$\lambda,\ a,\ T$&In the affine example, the change of length, the turning point in the new units and the translated power.\\
}
\index[subject]{starting condition}\index[subject]{sign of inverse branches}\index[subject]{Schwarzian derivative}%
We will eventually move a diffeomorphic part in a transverse direction.
The change of the renormalization involves all the branches in the cycle.
The difficulty with their signs already occurs with two branches.
For example, suppose the last one reverses orientation. Then the
contribution of the first to the nonlinearity of the inverse
enters with a negative coefficient. Positivity at each step
does not settle positivity of the sum.

The argument in Part~\ref{part:sign}
develops the induction on length and period of Daniel Smania\ia{Smania, D.}
for pure powers. His inverse-branch statement is
\href{https://github.com/SmaniaD/EntropyRealPowers/blob/abc204f2314fe82179ab8472a2cca8eb68d60cce/docs/pdf/entropy-and-hyperbolicity-real-powers.pdf#page=30}{Theorem~5.2 on page~30}
of \cite{ERP}. We give the argument in the coordinate of the diffeomorphic part, including
the comparisons needed for a nonaffine diffeomorphic part. In this coordinate
the individual summands change. The invariant features are the
calculus of signed inverses, the order of visits and three initial
inequalities. We give all the estimates below.

\section{One inverse and a long inverse}\index[subject]{inverse branch!logarithmic derivative}
We shall differentiate compositions all the time. For a map $h$ of
class $C^3$ with nonzero derivative, the nonlinearity
$\N h=(\log|h'|)'$ measures the variation of the logarithm of the
derivative, and $\Sch h=(\N h)'-\tfrac12(\N h)^2$ is the Schwarzian
derivative. Since the logarithms add under composition,
\begin{align}
 \N(h\circ g)&=(\N h\circ g)g'+\N g,\label{real:nonlinearity}\\
 \Sch(h\circ g)&=(\Sch h\circ g)(g')^2+\Sch g.\label{real:schwarz}
\end{align}
For the second identity differentiate the first. The mixed term in
the square cancels $(\N h\circ g)g''$. Thus if $V=|h'|^{-1/2}$,
\begin{equation}\label{real:convexity}
 \frac{V'}V=-\frac12\N h,\qquad V''=-\frac12 V\Sch h.
\end{equation}

Set $\alpha=1/\ell$ and $\delta=1-\alpha$. Assume $\psi$ is a
$C^3$ diffeomorphism from $I$ onto $[\psi(-1),1]$, with
$\psi(-1)<0$, $\psi'>0$, $\psi(1)=1$ and $\Sch\psi\ge0$.
Let $\phi=\psi^{-1}$ and suppose $-1<\phi(0)<0$.
Thus we know what $\phi$ means even at a negative input.
Starting there is allowed. All later inputs lie in $J$.
Keep the normalization \eqref{dyn:normal}. The diagram
\[
\begin{array}{ccc}
 I&\xrightarrow{\ f\ }&I\\[-2pt]
 {\scriptstyle Q_\ell}\downarrow &&\downarrow{\scriptstyle Q_\ell}\\[-2pt]
 J&\xrightarrow{\ S\ }&J
\end{array}
\qquad S(z)=|\phi(z)|^\ell
\]
explains the choice. A small central interval in phase space
becomes an interval starting at zero. A periodic point of $S$
on a cycle of positive minimum corresponds to a periodic point
of $f$ with the same multiplier. In fact if $S(z_i)=z_{i+1}$
on the cycle, the point mapping to $z_{i+1}$ under $Q_\ell$
is chosen to be $\phi(z_i)$. These choices form an $f$-cycle.
The derivatives of $Q_\ell$ are nonzero on it and telescope.
For now assume
\begin{equation}\label{sg:eq:repel}
 \text{every cycle of $S$ of positive minimum repels, including $1$.}
\end{equation}
In Chapter~\ref{ch:exterior} we will allow an attracting orbit
inside a last restrictive interval.

For a segment $z_i=S^i(z_0)$, $0\le i\le m$, whose positions
after the first are positive, let $g_{ij}$ take $z_j$ back to
$z_i$ by the specified branches, for $0\le i<j\le m$.
Set $P_{jj}=1$. The three quantities we need are
\begin{equation}\label{sg:eq:curv}
 P_{ij}=g_{ij}'(z_j)=\frac1{(S^{j-i})'(z_i)},\qquad
 K_{ij}=-\frac{\N g_{ij}(z_j)}{\delta},\qquad
 H_{ij}=z_j K_{ij}.
\end{equation}
A positive $K_{ij}$ means that the absolute value of the
inverse derivative decreases as we increase the terminal
point. The factor $z_j$ in $H_{ij}$ makes the statement
independent of the choice of units.

\begin{lemma}[The weights of the inverse sum]\label{sg:weights}
\lean{mapping/Universality/SegmentWord,mapping/Universality/InverseWeights,mapping/Universality/InverseWord,mapping/Universality/Curvature}
For $y>0$ the one-step inverse of sign $\varepsilon=\pm1$\index[subject]{inverse branch!weights}
is $g_\varepsilon(y)=\psi(\varepsilon y^\alpha)$, and
\begin{equation}\label{sg:single}
       H_\varepsilon(y)=
       1-\frac{\varepsilon y^\alpha}{\ell-1}
                           \N\psi(\varepsilon y^\alpha).
\end{equation}
For $i<k<j$ we have
\begin{equation}\label{sg:eq:split}
 P_{ij}=P_{ik}P_{kj},\qquad
 H_{ij}=H_{kj}+\frac{z_j P_{kj}}{z_k}H_{ik}.
\end{equation}
In particular
\begin{equation}\label{sg:weighted}
 K_{0m}=\sum_{i=1}^m\frac{P_{im}}{z_i}
   \left(1-\frac{\phi(z_{i-1})\N\psi(\phi(z_{i-1}))}{\ell-1}\right).
\end{equation}
\end{lemma}
\begin{proof}
For the map $y\mapsto\varepsilon y^\alpha$ the nonlinearity
is $-\delta/y$ and the derivative is $\varepsilon\alpha
y^{\alpha-1}$. Substitute in \eqref{real:nonlinearity} and
use $\alpha/\delta=1/(\ell-1)$. This gives \eqref{sg:single}.
The same chain rule for $g_{ik}\circ g_{kj}$ gives
$K_{ij}=K_{kj}+P_{kj}K_{ik}$, which proves
\eqref{sg:eq:split}. Split off one step at a time to get
\eqref{sg:weighted}.
\end{proof}

\section{The starting condition and the sign theorem}
The map $f(x)-x$ strictly decreases on $[-1,0]$ and changes
sign. Write $-r$ for its zero and $\mu=|f'(-r)|$ for the
absolute multiplier there. Then $r^\ell$ is the fixed point
of the decreasing branch of $S$ and the derivative of its
inverse at that point is $-1/\mu$. Define
\[
 h_0=\max\left\{\frac{1+\alpha}{2},
                   \frac{36(1+\alpha)}{63+16\alpha^2}\right\}.
\]
For $\ell\ge2$ the second expression gives the maximum.
The inequalities which motivate this particular number will
appear in Chapter~\ref{sg:sec:positive}. Put
\begin{equation}\label{sg:three}
 \D(f)=\min\left\{\begin{array}{l}
       \ell-1+\N\psi(-1),\\
       \ell-1-\N\psi(1),\\
       1+\dfrac{r\N\psi(-r)}{\ell-1}
                  -\min\{h_0,(1+\alpha)/\mu\}
                         \end{array}\right\}.
\end{equation}
For a smooth map the choice of full inverse is understood to
be part of this notation. All three margins depend continuously
on the order and the marked functions in $C^3$. For the fixed
point this follows from strict monotonicity or the implicit
equation, whose derivative in $x$ is $f'(-r)-1<-1$.

\begin{lemma}[The two starting estimates]\label{sg:base}
\lean{mapping/Universality/Curvature,mapping/Universality/FullFactor,mapping/Applications/GeneralizedSign}
If the first two entries of \eqref{sg:three} are positive,
then $H_\varepsilon(y)>0$ for both signs and $0<y\le1$.
The last entry is nonnegative if and only if the fixed point
of the decreasing branch satisfies
\[
             H_{01}\ge\min\{h_0,(1+\alpha)|P_{01}|\}.
\]
\end{lemma}
\begin{proof}
We have $(\N\psi)'=\Sch\psi+(\N\psi)^2/2\ge0$.
Hence $\N\psi$ takes values strictly between $-(\ell-1)$
and $\ell-1$ when the first two entries are positive.
Now use \eqref{sg:single}. At the fixed point substitute
$\varepsilon=-1$, $y=r^\ell$ and $P_{01}=-1/\mu$.
\end{proof}

\begin{definition}[The starting condition]\label{sg:assumptions}
The branch hypotheses in Part~\ref{part:sign}
are the assumptions of the first section of this chapter,
including \eqref{sg:eq:repel}, and
\emph{strict positivity of the first two margins and
nonnegativity of the third} in \eqref{sg:three}.
We say that $f$ satisfies the \dfn{starting condition} if these
hypotheses hold, and that it satisfies it strictly if the three
margins are positive, that is, if $\D(f)>0$.
\end{definition}

Before using these hypotheses, let us check the units in the
original power family. It is worth doing this even for the
second derivative. Its magnitude depends on the units.

\begin{proposition}[The affine diffeomorphic part in the original units]\label{sg:affinecase}
\lean{mapping/Universality/AffineUnits,mapping/Universality/TranslatedPower,mapping/Universality/ScaleConjugacy,mapping/Universality/InitialMargins}
Suppose $\phi(z)=c+(1-c)z$ with $-1<c<0$ and $\ell\ge2$.\index[subject]{starting condition!affine diffeomorphic part}
The three entries in \eqref{sg:three} are strictly positive.
There is a positive linear change of coordinate carrying $S$
on $J$ to the translated power of \cite[Theorem~5.2]{ERP}
on its invariant interval. It preserves the order of the
visits, the repulsion hypothesis and the sign of the second
derivative of every regular iterate.
\end{proposition}
\begin{proof}
The inverse is affine, so $\N\psi=0$. The first two margins
are $\ell-1$ and the last is at least $1-h_0>0$ since
$0<\alpha\le1/2$. To recover the units of the translated
power, let $\lambda=(1-c)^{\ell/(\ell-1)}$ be the new length
of $J$. The turning point in these units is
$a=-\lambda c/(1-c)$. Thus for $T(t)=|t-a|^\ell$,
\[
        T(\lambda z)
        =\left(\frac{\lambda}{1-c}\right)^\ell
                |(1-c)z+c|^\ell
        =\lambda S(z).
\]
The interval $[0,\lambda]$ is invariant and its right
endpoint is fixed. A periodic point must be nonnegative.
For $t>\lambda$ the derivative $T'(t)$ is greater than
$T'(\lambda)=\ell(1-c)>1$, so $T(t)>t$. All cycles
therefore occur in this interval. The change of scale is
increasing. Differentiating the conjugacy for $m$ iterates
once preserves the multiplier, and twice gives
\[
       (T^m)''(\lambda z)=\lambda^{-1}(S^m)''(z).
\]
This proves the assertion.
\end{proof}

For a general diffeomorphic part the calculation stops at the first
line of this proof. The weights in \eqref{sg:weighted}
now contain values of $\N\psi$. We must show that the
starting condition still starts the induction despite the signs
of the coefficients of these weights.

\begin{theorem}[The sign of inverse branches]\label{sg:th:sign}
\lean{mapping/Applications/GeneralizedSign}
Assume Definition~\ref{sg:assumptions}. Let $m\ge1$ and\index[subject]{sign of inverse branches}
$z_i=S^i(z_0)$ satisfy
\begin{equation}\label{sg:eq:goal}
      0\le z_0\le y=z_m,\qquad y>0,\qquad z_i>y\quad(0<i<m).
\end{equation}
For the inverse $g$ of this segment at $y$,
\[
      K_{0m}>0,\qquad
      \frac{\dd}{\dd y}\log|g'(y)|<0,\qquad (S^m)''(z_0)>0 .
\]
\end{theorem}

The three conclusions are equivalent. Differentiate
$S^m\circ g=\id$ twice and use \eqref{sg:eq:curv} to obtain
\begin{equation}\label{sg:equiv}
 -\frac{g''(y)}{g'(y)}
    =\frac{(S^m)''(z_0)}{((S^m)'(z_0))^2}
    =\delta K_{0m}.
\end{equation}
If we continue the inverse, its output can cross zero even
though the itinerary has not changed. The following stronger
statement lets us keep track of this continuation.

\begin{proposition}[The same sign with a witness]\label{sg:pr:witness}
\lean{mapping/Applications/GeneralizedSign}
Under Definition~\ref{sg:assumptions} allow\index[subject]{sign of inverse branches!with a witness}
$\psi(-1)\le z_0\le y=z_m$ in \eqref{sg:eq:goal}, without
a lower bound of zero. Retain $y>0$ and $z_i>y$ for $0<i<m$.
Suppose a second segment $w_i=S^i(w_0)$ satisfies
\begin{equation}\label{sg:eq:witness}
 \begin{gathered}
 0\le w_0\le y,\qquad 0\le w_m\le y,\qquad
                     w_i>y\quad(0<i<m),\\
 \sgn\phi(w_i)=\sgn\phi(z_i)\qquad(0\le i<m-1).
 \end{gathered}
\end{equation}
Then $H_{0m}>0$.
\end{proposition}

We call the second segment a \dfn{witness}. Its last sign
may differ from the last sign of the original segment, and
its last value may be zero. If $z_0\ge0$ the segment itself
is a witness. We will prove both results at the end of
Chapter~\ref{sg:sec:end}.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \draw[axisline,->] (.7,.65)--(13.68,.65);
 \draw[axisline,->] (.7,-.65)--(.7,4.4);
 \draw[guide] (.7,1.71)--(13.3,1.71);
 \node[left] at (.67,1.71){$y$};\node[left] at (.67,.65){$0$};
 \node[anchor=east,sea] at (13.6,2.26){$z_m$};
 \node[anchor=east,copper] at (13.64,.13){$w_m$};
 \draw[primary] (1.65,-.35)--(3.82,3.5)--(5.99,2.55)--(8.16,3.8)--(10.33,2.52)--(12.5,1.71);
 \draw[second,densely dashed] (1.65,1.15)--(3.82,3.94)--(5.99,2.98)--(8.16,3.54)--(10.33,3.03)--(12.5,.97);
 \foreach \x/\y/\v in {1.65/-.35/1.15,3.82/3.5/3.94,5.99/2.55/2.98,8.16/3.8/3.54,10.33/2.52/3.03,12.5/1.71/.97}{
     \node[dot] at (\x,\y){};\node[hot] at (\x,\v){};}
 \node[txt] at (6.9,4.42){Every intermediate position is above $y$};
 \node[below] at (1.65,-.39){$z_0$};\node[above] at (1.65,1.19){$w_0$};
 \draw[<->,slate] (1.65,-1)--(10.33,-1)
 node[midway,below,txt]{The signs of the first $m-1$ steps agree};
\end{tikzpicture}
\caption[Why the witness starts in the interval]{Only the
inequalities of heights are drawn. A negative start is allowed
on the solid segment. The dashed segment starts and finishes
between zero and $y$. The sign comparison is an additional
itinerary condition on the first $m-1$ inputs.}
\label{fig:witness}
\end{bookfigure}

\section{The role of the two endpoint inequalities}
One might hope the Schwarzian inequality already starts the
induction. Even if we prescribe an infinite list of doublings
this is false. The following example also explains why we seek
the sign on a tail.

\begin{proposition}[Failure of the one-step sign]\label{sg:failure}
\lean{mapping/Universality/FailureOfSign,mapping/Universality/OppositeCurvature,mapping/Universality/FullLeftRange,mapping/Universality/SecondImageBound,mapping/Universality/BentFamily,mapping/Universality/RationalShape,mapping/Universality/FoldedClosure}
For each $\ell\ge2$ there is an infinitely renormalizable\index[subject]{starting condition!failure of the sign}
diffeomorphic part with only period doublings, a full inverse and
$\Sch\phi<0$ on the whole extended interval, for which
$S''(0)<0$.
\end{proposition}
\begin{proof}
For $D_*>2$ large put
\[
 M(t)=\frac{t}{D_*-(D_*-1)t},\quad h(t)=2^{M(t)}-1,\quad
 \phi(t)=-a_*+(1+a_*)h(t),\qquad 0<a_*<1.
\]
The Schwarzian of the fractional linear function $M$ is zero,
so $\Sch\phi=-(\log 2)^2(M')^2/2<0$. The endpoint parameters
$a_*=0,1$ give critical orbits $0,0,\ldots$ and $-1,1,1,\ldots$,
on opposite sides of the prescribed itinerary. The comparison
sets of Proposition~\ref{real:symbolic} are open also in this
continuous family. Some interior $a_*$ realizes all doublings.
The critical point is recurrent and nonperiodic. Interior
cycles repel by Lemma~\ref{real:singer} and the multiplier
at one is $\ell(1+a_*)2(\log 2)D_*>1$.

The second critical image is positive, so, by convexity of
$2^v$ for $0\le v\le1$,
\[
     \frac{a_*}{1+a_*}<h(a_*^\ell)\le M(a_*^\ell).
\]
Multiplication by the positive denominators gives
$D_*(1-a_*^\ell)<a_*^{\ell-1}$. Since
$1-a_*^\ell\ge\ell a_*^{\ell-1}(1-a_*)$, we have
$1-a_*<1/(\ell D_*)$. As $t\to-\infty$,
$h(t)\to2^{-1/(D_*-1)}-1$. For all sufficiently large $D_*$,
\[
    \frac{1-a_*}{1+a_*}<\frac{1}{2\ell D_*-1}
                         < 1-2^{-1/(D_*-1)} .
\]
For the last comparison multiply by $D_*$ and use the limits
$1/(2\ell)$ and $\log2$. Hence $\phi$ reaches $-1$ at a
finite negative argument. Finally $S''(0)$ has the sign of
\[
 \ell-1+\frac{\phi(0)\phi''(0)}{\phi'(0)^2}
 =\ell-1-\frac{a_*}{1+a_*}
                   \left(1+\frac{2(D_*-1)}{\log 2}\right).
\]
This tends to $-\infty$ as $D_*\to\infty$. By continuity
the failure persists for small positive starts, since $S(0)>0$.
\end{proof}

\leanstep{The one-step formula and splitting can be proved for a
finite list of regular local inverses. One needs an explicit
domain for each composition. The proposition with a witness
should be the induction predicate. The theorem with a nonnegative
start is its diagonal specialization.}


\chapter{Increasing the terminal point}\label{sg:sec:meeting}
\chaptermark{Increasing the terminal point}
\stab{
\isym{W}{W}\isym{q}{q}\isymdef{epsilon i}{\epsilon_i}\isymdef{g W}{g_W}\isymdef{P W}{P_W}\isymdef{K W}{K_W}\isymdef{H W}{H_W}\isymdef{G W}{G_W}\isymdef{W}{\protect\overline W}\isym{A}{A}\isym{C}{C}\isymdef{j}{j}\isymdef{k G}{k_G}\isym{sigma}{\signsigma}\isym{gamma}{\gamma}%
$W,\ q,\ \epsilon_i$&A word of length $q$ and the sign of $\phi$ at time $i$, starting at $i=0$.\\
$g_W,\ P_W,\ K_W,\ H_W$&The inverse and the three quantities of \eqref{sg:eq:curv} for that inverse.\\
$G_W,\ \overline W$&The inverse with a signed last argument and the word with just the last sign changed.\\
$A,\ C,\ j$&The part before the first meeting, the intervening cycle and the number of turns.\\
$k_G,\ \signsigma,\ \gamma$&Half the nonlinearity of $G$, the constant $\delta/(2\alpha)$ and its reciprocal.\\
}

We will reduce Proposition~\ref{sg:pr:witness} to a comparison
at the minimum of a periodic orbit. The main idea is the following.
On one and the same inverse branch the function $K$ is strictly
decreasing. So, to prove that $K$ is positive at a point, we can
try to prove that it is nonnegative at a larger point. We choose
this point as follows.

Let $y$ be the last point of a segment of length $m\ge2$ as in
Proposition~\ref{sg:pr:witness}. Keep the signs and increase $y$
until an intermediate point coincides with $y$. At this instant
the orbit has the form
\[
 \underbrace{z_0,\ldots,z_i}_{A},
 \quad\underbrace{z_{i+1},\ldots,z_m}_{\text{one or more turns}},
 \qquad z_i=z_m .
\]
Here $i$ is the first intermediate visit to $z_m$. The part up
to $i$ and one turn of the periodic orbit are both shorter than
the original segment. To see why knowing the sign of $H$ on each piece may leave
the question open, suppose there is just one turn, with inverse
derivative $-p<0$. Since the two endpoints of the turn
coincide, \eqref{sg:eq:split} reads
\[
                     H=H_{\rm turn}-pH_A .
\]
Thus we will need a lower bound on $H_{\rm turn}$ and an
upper bound on $H_A$.

For the argument that follows we keep the hypotheses of
Definition~\ref{sg:assumptions}. The order is fixed. We now use
$u$ as a signed argument, and $r$ in a change of units as the
height made equal to one. No parameter is varying.
\section{The two choices of the last sign}\index[subject]{terminal point!choice of sign}

For a segment of length $q\ge1$ ending at a positive point,
with positive intermediate points, write its \emph{word}
\[
 W=(\epsilon_0,\ldots,\epsilon_{q-1}),\qquad
 \epsilon_i=\sgn\phi(z_i),\qquad |W|=q .
\]
We list the signs in forward order. To take the inverse we
read them from right to left. More precisely, given $y>0$ set
$z_q(y)=y$ and $z_i(y)=\psi(\epsilon_i z_{i+1}(y)^\alpha)$ in
decreasing order of $i$. We require $z_i(y)>0$ for $0<i<q$.
On this domain the \dfn{ordinary inverse} is $g_W(y)=z_0(y)$.

If $W=AE$, we call $A$ the \dfn{prefix} and $E$ the \dfn{suffix} of this decomposition. We traverse $A$ first, so $g_{AE}=g_A\circ g_E$.
Write $P_W(y),K_W(y),H_W(y)$ for $P_{0q},K_{0q},H_{0q}$
on the segment just constructed. In particular
\[
 P_W(y)=g_W'(y),\qquad
 K_W(y)=-\frac{g_W''(y)}{\delta g_W'(y)},\qquad H_W(y)=yK_W(y).
\]
We often omit the argument when the terminal value is specified.
The word is positive or negative according to the sign of
$P_W$, equivalently the product of its signs.

A cycle $C$ of positive minimum is read from its minimum over
its least period. We also use $C$ for this word and $C^j$ for
$j$ consecutive copies. Unless an argument is given, the
quantities $P_C,K_C,H_C$ are evaluated at the minimum. In
particular $P_C$ is the reciprocal of the multiplier, so
$|P_C|<1$ by \eqref{sg:eq:repel}.
For a segment ending at the minimum, followed by $j$ turns, we
obtain by splitting at each visit
\begin{equation}\label{sg:eq:turns}
 H_{AC^j}=(1+P_C+\cdots+P_C^{j-1})H_C+P_C^j H_A .
\end{equation}
The formula for $C^j$ alone is the first term on the right.

Often we use a point $r>0$ as unit. A point with original
coordinate $rz$ then has coordinate $z$, the map is
$z\mapsto S(rz)/r$, and the inverse is $y\mapsto g_W(ry)/r$.
We keep the same letters in the new units. The derivative of
this inverse is $g_W'(ry)$ and its second derivative is
$r g_W''(ry)$. Thus $K$ is multiplied by $r$, whereas $P$ and
$H$ are unchanged at corresponding points.
The upper endpoint in the new units is $1/r$.
There is a useful way of joining the two choices at the last
step. Write the terminal point in the new units as $|u|^\ell$.
Keeping the earlier signs fixed, put
\begin{equation}\label{sg:eq:signed}
 \begin{gathered}
 v_{q-1}=\psi(\epsilon_{q-1}r^\alpha u),\qquad
 v_i=\psi(\epsilon_i v_{i+1}^{\alpha})\quad(0\le i<q-1),\\
 G_W(u)=v_0/r.
 \end{gathered}
\end{equation}
Here the $v_i$ are in the original units. Thus
$S^q(rG_W(u))/r=|u|^\ell$. We require $v_i>0$ for
$0<i<q$ and allow $\psi(-1)\le v_0<0$ as well as nonnegative
values. The first requirement is $|r^\alpha u|\le1$. At each
step the new $v_i$ is strictly monotone on the interval left by
the later steps and at most one. Requiring positivity for $i>0$
again cuts out an interval. It may include either end of the
allowed range. Thus the recursion continues in this range as
long as the intermediate positions stay away from zero.
Let $\overline W$ denote $W$ with just its last sign changed.
Then for $y>0$
\[
    g_W(y)=G_W(y^\alpha),\qquad
    g_{\overline W}(y)=G_W(-y^\alpha).
\]
In particular $G_{\overline W}(u)=G_W(-u)$. We call $G_W$ the \dfn{signed inverse}. Whenever the two signs occur in its
domain, $0$ is an interior point and we can differentiate right
through $u=0$. At that argument the input of the last forward
step is $\psi(0)$. For example, in the original units, the
word $(-,-)$ gives
\[
       G(u)=\psi\big(-(\psi(-u))^\alpha\big),\quad
             -1\le u\le1,\quad \psi(-u)>0.
\]
The two values at $u=\pm y^\alpha$ are the inverses for $(-,-)$
and $(-,+)$. Both intermediate positions have to be positive,
whereas the starting position may have either sign.

Write
\[
 \signsigma=\frac{\delta}{2\alpha},\qquad
 \gamma=\frac1{\signsigma},\qquad k_G=\frac{G''}{2G'} .
\]
If $G=G_W$ and $u=\pm y^\alpha$ with $y>0$, then
\begin{equation}\label{sg:eq:jet}
 |P|=\frac{\alpha |G'(u)|}{|u|^{\ell-1}},\qquad
 H=1-\gamma u k_G(u).
\end{equation}
Here $P,H$ are evaluated at $y$ on $W$ for $u>0$ and on
$\overline W$ for $u<0$. Indeed $du/dy=\alpha u/y$, and hence
\[
 P=\frac{\alpha u}{y}G'(u),\qquad
 \frac{d}{dy}\log|P|=-\frac{\delta}{y}
                    +\frac{2\alpha u}{y}k_G(u).
\]
Use $y=|u|^\ell$ in the first equality and multiply the second
one by $-y/\delta$ to get \eqref{sg:eq:jet}.

Each ordinary inverse step has Schwarzian derivative
\[
 \frac{1-\alpha^2}{2y^2}+
      \alpha^2 y^{2\alpha-2}(\Sch\psi)(\epsilon y^\alpha)>0.
\]
In \eqref{sg:eq:signed} the step read first has nonnegative
Schwarzian, even at $u=0$. Thus $\Sch g_W>0$ and $\Sch G_W\ge0$
by \eqref{real:schwarz}. In particular, on each ordinary inverse,
\begin{equation}\label{sg:eq:dec}
 \frac{dK}{dy}
 =-\frac{\Sch g_W+(g_W''/g_W')^2/2}{\delta}<0 .
\end{equation}
Note that this gives the variation of $K$, leaving its sign
to be determined at one end of the interval.

\section{Tangent and chord estimates}\index[subject]{tangent and chord estimates}

\begin{lemma}[Estimates from a tangent and a chord]\label{sg:le:tangent}
\lean{mapping/vendor/EntropyRealPowers/Tangent}
Let $G$ be $C^3$ on an interval with $G'\ne0$ and $\Sch G\ge0$.
If $u,v$ are in the domain of $G$, put $D=1-(v-u)k_G(u)$.
Then $D>0$ and
\begin{align}
 |G'(v)|&\ge |G'(u)|/D^2,\label{sg:eq:der}\\
 \frac{|G'(u)|}{D}&\le
 \frac{|G(v)-G(u)|}{|v-u|}
 \le\sqrt{|G'(u)G'(v)|}\qquad (v\ne u),\label{sg:eq:chord}\\
 k_G(v)&\ge k_G(u)/D\qquad (v>u).\label{sg:eq:k}
\end{align}
\end{lemma}
\begin{proof}
By \eqref{real:convexity}, $U=1/\sqrt{|G'|}$ satisfies $U''=-U\,\Sch G/2\le0$.
Its tangent at $u$ has value $D U(u)$ at $v$, which is at
least $U(v)>0$. This proves $D>0$ and \eqref{sg:eq:der}.
For the chord estimate, the absolute slope is the integral of
$U((1-t)u+tv)^{-2}$ over $0\le t\le1$, since $G'$ has constant
sign. Concavity gives
\[
 (1-t)U(u)+tU(v)\le U((1-t)u+tv)\le (1-t)U(u)+tD U(u).
\]
Taking reciprocal squares reverses both inequalities. Integrate
using $\int_0^1((1-t)A+tB)^{-2}\,dt=1/(AB)$ for $A,B>0$
to obtain \eqref{sg:eq:chord}.
For \eqref{sg:eq:k} use $k_G'=k_G^2+\Sch G/2\ge k_G^2$.
The function $h(v)=k_G(u)/D$ solves $h'=h^2$ with the same
initial value, so $(k_G-h)'\ge(k_G+h)(k_G-h)$ gives the claim
after multiplication by the integrating factor
$\exp(-\int_u^v(k_G+h))$.
\end{proof}

We will refer to the lower bounds in \eqref{sg:eq:der} and
\eqref{sg:eq:chord} as the tangent estimates. When both arguments
are in the same ordinary inverse we can use either that inverse
or its signed inverse. We specify the arguments of the tangent
in each application.

\section{The first meeting}

\begin{lemma}[First meeting]\label{sg:le:meeting}
\lean{mapping/vendor/EntropyRealPowers/Meeting}
Suppose $z_0\le y=z_q$, $y>0$ and $z_i>y$ for $0<i<q$.
Let $W$ be the word of this segment. Continue its ordinary
inverse by increasing the terminal point $v$ from $y$.
For $q\ge2$ there is a \dfn{first meeting}
\[
    t=\min\{v>y:z_i(v)=v\text{ for some }0<i<q\}.
\]
For $q=1$ set
$t=+\infty$ as a convention for the absence of intermediate
indices. For $y<v\le t$ within the allowed height interval we have
$g_W(v)<v$. At a finite $t$ we have $W=AC^j$, where $A$ is
nonempty, $C$ is a cycle of minimum $t$ and $j\ge1$. Every
intermediate point of $A$ is strictly above $t$ at this meeting.
\end{lemma}

\begin{proof}
Before an equality the inverse steps have arguments at least $y$,
and values at most one in original units. If the inverse
continued up to the right boundary without an equality, every
intermediate position there would have to exceed one, which is
impossible. Thus a first meeting exists for $q\ge2$ and its
height in original units is at most one. At any equality $g_W(v)=v$ with the
intermediate points at least $v$ the inverse derivative has
modulus less than one by repulsion, also for several turns.
Thus $g_W(v)-v$ has strictly negative derivative there. This
gives the strict inequality just after an initial equality
and prevents a first zero approached from below. At $t$ take
the first intermediate index $i$ with $z_i(t)=t$. The orbit
starting there returns to $t$ in $q-i$ steps and never goes
below $t$. Its least period divides $q-i$, giving the asserted
decomposition.
\end{proof}

We will often use the following elementary observation. If the
orbit of $t$ stays in $[t,\infty)$, no position in a continued
segment can pass through $t$ while its final value is less than
$t$. Otherwise the final value would be an iterate of $t$.
In particular, let $A$ be the prefix at the first meeting.
At the signed argument $t^\alpha$ its intermediate points are
above $t$ and its initial point is below $t$. As the argument
$u$ decreases through $(-t^\alpha,t^\alpha)$, the terminal value
$|u|^\ell$ is below $t$. Thus all these inequalities persist.
The intermediate points stay away from zero, so the inverse
recursion continues over the whole interval. At the opposite
endpoint we obtain weak inequalities by taking limits. The
same argument works with any lower bound on the first few
iterates of $t$ when only that number of steps is left.

\begin{lemma}[A positive landing needs two steps]\label{sg:landingone}
\lean{mapping/vendor/EntropyRealPowers/Meeting}
A segment from $[0,t)$ to a periodic minimum $t>0$ with
positive inverse derivative cannot have length one.
\end{lemma}
\begin{proof}
On the increasing branch $S(x)<x$ for $x<1$. Otherwise
there would be a last fixed point below $1$ with derivative
at most one, since $S'(1)>1$ makes the graph lie below the
diagonal just to the left of one. To see this without any
finiteness assumption on the zeros, take the maximum of the
closed set where $S(x)\ge x$ outside that final neighborhood.
This contradicts \eqref{sg:eq:repel}. Thus an increasing single
step cannot go from below $t$ to $t$.
\end{proof}

\section{A first meeting in five steps}\index[subject]{first meeting!example}
\begin{example}[An exact quadratic calculation]\label{sg:exfive}
We give the example in units in which the map is
$z\mapsto(z-a)^2$. To recover our normalization take the positive
root $L_*$ of $L_*^2-a=L_*$ and set
$\phi(t)=L_* t-a/L_*$. In the coordinate $z=L_*^2t$ the
map $S$ becomes $(z-a)^2$. Choose $7/4<a<2$
with $a^2-a=\sqrt a$. Such an $a$ exists since $a^2-a-\sqrt a$
changes sign at the endpoints. We have
$0\mapsto a^2\mapsto a\mapsto0$. Any other cycle repels by
Lemma~\ref{real:singer} applied to the normalized phase map,
with $2L_*>1$ at its right endpoint. This gives \eqref{sg:eq:repel}.

Write $a=1+r+r^2$, with $1/2<r<1$. Then the two points
$t=r^2$ and $(1+r)^2=a+r$ form a cycle $C$. To find a
segment arriving at $t$ from below, use the other preimage
$v=a-r=1+r^2$ of $t$ and put
\[
 u=a+\sqrt v,\qquad x=a-\sqrt u.
\]
Since $r<\sqrt v<\sqrt a$, we have
$(1+r)^2<u<a+\sqrt a=a^2$, hence $0<x<t$. The segment at
the meeting is
\[
 \underbrace{x\longmapsto u\longmapsto v\longmapsto t}_{A}
 \ \longmapsto\ (1+r)^2\ \longmapsto\ t .
\]
Indeed $P_C=-1/(4r(1+r))<0$. When the terminal point $y$
is slightly smaller than $t$, its preimage by the inverse of
$C$ is \emph{larger} than $t$. All other intermediate points
remain above $t$ and the initial point stays in $(0,y)$.
Thus as we increase $y$ back to $t$, the first equality occurs
at the third step.

Here the sign at the meeting can be checked directly. By
\eqref{sg:weighted},
\[
 H_C=1+\frac{r}{2(1+r)^2},\qquad
 H_A=1-\frac{r}{2v}-\frac{r}{4u\sqrt v}.
\]
Since $u,v>1$ and $r<1$, we have $0<H_A<1<H_C$. Therefore
$H_{AC}=H_C-|P_C|H_A>0$. In general we must compare
$H_C$ with $|P_C|H_A$ even when $H_A$ is larger than one.

\end{example}

\begin{bookfigure}
\begin{tikzpicture}[x=2.18cm,y=1.67cm]
 \draw[axisline,->] (-.36,0)--(5.42,0);
 \draw[axisline,->] (-.36,0)--(-.36,3.34);
 \draw[guide] (-.36,.25244)--(5.21,.25244);
 \draw[primary] (0,.05959)--(1,2.874)--(2,1.25244)--(3,.25244);
 \draw[second] (3,.25244)--(4,2.25731)--(5,.25244);
 \foreach \x/\y/\l in {0/.05959/x,1/2.874/u,2/1.25244/v,3/.25244/t,4/2.25731/{(1+r)^2},5/.25244/t}{
   \node[fill=white,above=3pt,inner sep=1.5pt] at (\x,\y){$\l$};
   \fill[ink] (\x,\y) circle[radius=.052cm];
   \node[below=2pt] at (\x,0){$\x$};}
 \draw[sea,decorate,decoration={brace,mirror,amplitude=3pt}] (0,-.33)--(3,-.33);
 \draw[copper,decorate,decoration={brace,mirror,amplitude=3pt}] (3,-.33)--(5,-.33);
 \node[sea] at (1.5,-.67){Prefix $A$};
 \node[copper] at (4,-.67){Cycle $C$};
 \node[txt,anchor=east] at (5.35,3.18){Vertical coordinate in the units of the example};
\end{tikzpicture}
\caption[An actual first meeting in five iterates]{The positions
in Example~\ref{sg:exfive}, rounded only for plotting. Here
$a\simeq1.754878$ and $t\simeq0.252442$. The first three
transitions reach the minimum of a two-cycle. As the terminal
point decreases slightly the third position moves up.}
\label{fig:fivesteps}
\end{bookfigure}

\leanstep{For a signed inverse keep a finite array of intermediate
values with a positivity proof for indices $1,\ldots,q-1$.
The domain is an interval relative to the allowed range of
the signed input. In the first meeting lemma separate $q=1$
by an option type. No assertion at an infinite input is needed.}


\chapter{The two assertions in the induction}\label{sg:sec:induction}
\chaptermark{Induction on lengths and periods}
\stab{
\isym{D}{D}\isym{h 0}{h_0}\isym{R}{\cyc}\isym{m}{m}\isym{C}{C}\isym{p}{p}\isym{Z}{Z}\isym{A}{A}\isym{v}{v}%
$D,\ h_0$&The linear coefficient $(1+\alpha)/2$ and the curvature threshold for a negative cycle.\\
$\cyc,\ m$&A negative cycle and the current period in the induction. The sans serif letter distinguishes this cycle from renormalization.\\
$C,\ p,\ Z$&A cycle at a meeting, the modulus of its inverse multiplier and the other starting point over its minimum.\\
$A,\ v$&The prefix reaching that cycle and a second height reached by the same itinerary.\\
}

We give the comparison needed at a first meeting and explain why
we prove a second assertion about negative cycles. We will use
the following numbers, depending only on $\alpha$,
\begin{equation}\label{sg:eq:threshold}
 D=\frac{1+\alpha}2,\qquad
 h_0=\max\left\{D,\frac{36(1+\alpha)}{63+16\alpha^2}\right\}
     =\frac{1+\alpha}{1+\min\{1,3/4+4\alpha^2/9\}} .
\end{equation}
Here $D\le h_0<1$ since $63+16\alpha^2-36(1+\alpha)
=7+(1-\alpha)(20-16\alpha)>0$. We explain the choice of the
second term in Chapter~\ref{sg:sec:positive}. A \emph{landing}
at a periodic minimum $t>0$ will mean a segment of positive
length starting in $[0,t)$ and ending at $t$ with intermediate
points strictly above $t$. Its sign is that of its word.

\begin{theorem}[Estimate at the minimum of a negative cycle]\label{sg:th:cycle}
\lean{mapping/vendor/EntropyRealPowers/Induction}
Under Definition~\ref{sg:assumptions}, every cycle ${\cyc}$ of positive minimum\index[subject]{negative cycle!estimate at the minimum}
with $P_{\cyc}<0$ satisfies
\begin{equation}\label{sg:eq:fullbound}
             H_{\cyc}\ge\min\{h_0,(1+\alpha)|P_{\cyc}|\}.
\end{equation}
\end{theorem}

To understand the factor $1+\alpha$ take a first meeting $AC$
in units of its minimum. If $P_C=-p<0$, then
\[
 H_{AC}=H_C-pH_A .
\]
The natural upper bound for $H_A$ will be $1+\alpha$. This
explains the term $(1+\alpha)p$ in \eqref{sg:eq:fullbound}. When
$p$ is large we will obtain a better estimate on $H_A$ from
the actual positions of the points of $C$.

Here is the order in which we prove the assertions. For an
integer $m\ge1$ suppose that
\begin{enumerate}
 \item[(i)] the sign in Proposition~\ref{sg:pr:witness} holds for
       all segments of length at most $m$ with a witness,
 \item[(ii)] \eqref{sg:eq:fullbound} holds for negative cycles
       of period strictly less than $m$.
\end{enumerate}
For $m=1$ the sign follows from Lemma~\ref{sg:base} and (ii) is empty.
First we prove \eqref{sg:eq:fullbound} at period $m$. Then we
prove the sign at length $m+1$. For the first of these steps
one may use the sign at length $m$, and for the second one may
use the cycle estimate at period $m$. This distinction matters
when we change the last sign of a segment and get a cycle of
the same length.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[mathbox,text width=3.1cm] (a) at (1.92,2.85){Sign through\\ length $m$};
 \node[mathbox,text width=3.1cm] (b) at (1.92,.63){Cycle bound\\ below period $m$};
 \node[mathbox,fill=copper!6,text width=3.52cm] (c) at (7,1.76){Cycle bound\\ at period $m$};
 \node[mathbox,text width=3.23cm] (d) at (12.17,1.76){Sign at\\ length $m+1$};
 \draw[orbit] (a.east)--(c.north west);
 \draw[orbit] (b.east)--(c.south west);
 \draw[move] (c.east)--(d.west);
 \draw[orbit] (a.north) --++(0,.58) -| (d.north);
 \node[txt,fill=white] at (7,3.98){Comparison at the meeting};
 \draw[move] (c.south)--++(0,-.83)-| (d.south);
 \node[txt,fill=white] at (9.7,.22){Possibly a cycle of period $m$};
\end{tikzpicture}
\caption[The order of the two inductions]{At the long step
in the middle we may use the sign for the current length.
At the next length we may use the new cycle bound. Using
the cycle bound at period $m$ before proving it would make
the induction circular.}\label{fig:inductions}
\end{bookfigure}

\section{The comparison used in both steps}

The following proposition uses (i) and the estimate on the
particular cycle being considered. In its statement we take the
minimum of a negative cycle $C$ as unit and put
\[
       G=G_C,\qquad P_C=-p,\qquad Z=G(-1).
\]
Note that $G(1)=1$ and $G$ decreases. Its continuation to $-1$
is possible by the observation after Lemma~\ref{sg:le:meeting},
since every intermediate point of $C$ is above one. Thus $Z>1$.

\begin{proposition}[Comparison at a negative cycle]\label{sg:pr:allcomparison}
\lean{mapping/vendor/EntropyRealPowers/ComparisonBounds,mapping/vendor/EntropyRealPowers/FirstCycle}
Assume (i). Suppose $C$ and $A$ have lengths at most $m$,\index[subject]{negative cycle!comparison}
$C$ is a negative cycle of minimum one satisfying
\eqref{sg:eq:fullbound}, and the word $A$ has the following two
realizations, both with intermediate points above one,
\[
 \begin{array}{rcl}
 g_A(1)&\xrightarrow{\ A\ }&1,\qquad g_A(1)<1,\\
 g_A(v)&\xrightarrow{\ A\ }&v,\qquad 1<v<Z,\quad 0\le g_A(v)<1.
 \end{array}
\]
Then
\begin{equation}\label{sg:eq:comparison}
               H_A(1)\le1+\alpha,\qquad pH_A(1)\le H_C .
\end{equation}
In particular the first realization may start at a negative
point. Only the second is required to start in $[0,1)$.
\end{proposition}

We prove the proposition in Chapters~\ref{sg:sec:partner}--\ref{sg:sec:extended}.
We first give the short deduction of the sign from the comparison,
to explain the condition involving $(1,Z)$.

\begin{lemma}[Passage to the next length]\label{sg:le:signstep}
\lean{mapping/vendor/EntropyRealPowers/SignStep}
Assume (i) and \eqref{sg:eq:fullbound} up to and including period
$m$. Then Proposition~\ref{sg:pr:witness} holds at length $m+1$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{sg:le:meeting} to the given segment, and take the
meeting point as unit. Write $W=AC^j$ there. By (i) the sign
holds on $C$ itself, since a cycle is its own witness. It suffices
to show $H_W(1)\ge0$. Indeed $K$ strictly decreases up to the
meeting by \eqref{sg:eq:dec}, and our original terminal point is
strictly smaller than one.

Write $w_0,\ldots,w_{m+1}$ for the witness in these units.
Its terminal value is strictly less than one. Since its first
$|W|-1$ signs agree with those of $W$, choose $u$ with
$|u|=w_{m+1}^\alpha$ so that $G_W(u)=w_0$. We take $u>0$
for the same last sign, $u<0$ for the other sign and $u=0$
when $w_{m+1}=0$. We can join $u$ to $1$ in the domain of
$G_W$. Along this interval the intermediate points of $A$
stay above one and its initial point stays below one. Indeed
a crossing would give a terminal point on the orbit of one,
whereas each signed argument in $(-1,1)$ gives a terminal
value strictly below one.

If $P_C^j>0$, the signed inverse of the suffix $C^j$ is increasing.
Hence $w_{|A|}=G_{C^j}(u)<G_{C^j}(1)=1$. Together with
$0\le w_0<1$ and the intermediate inequalities just proved,
this makes the prefix of the witness a witness for $A$ at the
meeting. By (i), $H_A(1)>0$. Both terms of \eqref{sg:eq:turns}
are then positive.

If $P_C^j<0$, then $C$ is negative and $j$ is odd. The prefix
of the witness now ends in $(1,Z)$. Indeed for $j=1$ this is
the image of $(-1,1)$ under $G$. For $j>1$ the last $j-1$ turns
have increasing signed inverse, so $v=G_{C^{j-1}}(u)<1$. Also
$v>0$ since this is an intermediate point of the witness. The
first turn still has its original signs. Consequently
$w_{|A|}=G(v^\alpha)\in(1,Z)$. Thus the two segments for $A$
in Proposition~\ref{sg:pr:allcomparison} are available. By
\eqref{sg:eq:turns},
\begin{align}
 H_W(1)
 &=\frac{H_C}{1+p}
       +p^j\left(\frac{H_C}{1+p}-H_A(1)\right)\nonumber\\
 &\ge \min\left\{\frac{H_C}{1+p},H_C-pH_A(1)\right\}\ge0 .
 \label{sg:eq:comp}
\end{align}
The first inequality evaluates an affine function at the two
ends of $[0,p]$, which contains $p^j$. The second follows from
\eqref{sg:eq:comparison}.
\end{proof}

\section{The other induction step}

\begin{proposition}[Passage to the next period]\label{sg:pr:cyclestep}
\lean{mapping/vendor/EntropyRealPowers/Period}
Under (i) and (ii), \eqref{sg:eq:fullbound} holds for negative\index[subject]{negative cycle!induction on the period}
cycles of period $m$.
\end{proposition}

Here is the difficulty in proving Proposition~\ref{sg:pr:cyclestep}.
If ${\cyc}$ has period $m>1$, we can apply Lemma~\ref{sg:le:meeting}
to ${\cyc}$ itself, starting with equal endpoints. Write $\cyc=AC^j$ at
the meeting. If the suffix is positive, the two terms in
\eqref{sg:eq:turns} have the same sign. We will estimate them in
Chapter~\ref{sg:sec:positive}. If the suffix is negative,
\eqref{sg:eq:comp} controls the sign but permits an arbitrarily
small difference. We then have to compare the \emph{positions}
as well as the derivatives of the two inverses. This is the
purpose of Chapters~\ref{sg:sec:positive}--\ref{sg:sec:repeated}. We emphasize that in this
case $C$ is shorter than ${\cyc}$, so its estimate is already available
by (ii).

We retain (i) throughout the comparison. Every time we apply it
at a cycle of period at most $m$, it also gives a positive $H$
for any number of turns around that cycle, since
$(1-P_C^j)/(1-P_C)>0$.


\chapter{Visits above the minimum of a negative cycle}\label{sg:sec:partner}
\chaptermark{Visits above the minimum}
\stab{
\isym{C}{C}\isym{r}{r}\isym{q}{q}\isym{F}{F}\isym{G}{G}\isym{b}{b}\isym{beta}{\beta}\isym{Z}{Z}\isymdef{Z L}{\leftpre}\isym{B}{\wordB}\isymdef{H i}{H_i}%
$C,\ r,\ q,\ F$&A negative cycle, its minimum, its period and the map of one period in units of that minimum.\\
$G,\ b,\ \beta$&The signed inverse, the limiting argument size and the adjacent periodic minimum $\beta=b^\ell$.\\
$Z,\ \leftpre$&The preimage $G(-1)$ of one and the left preimage $G(b)$ of $\beta$.\\
$\wordB,\ H_i$&The prefix before the first visit and the curvature of the prefix ending $iq$ steps before the last point.\\
}

To estimate $H_A$ in Proposition~\ref{sg:pr:allcomparison}
we follow the visits of $A$ to an interval to the right of one.
The first two lemmas construct this interval for \emph{any}
negative cycle $C$ with positive minimum, using the minimum
as unit. We will introduce the prefix $A$ only after we have
described the two inverses of the period on this interval.

\section{The interval and its two endpoints}

Let $r$ be the original minimum of $C$. Put $G=G_C$, $q=|C|$
and $F(x)=S^q(rx)/r$. Thus in these units
$F(G(u))=|u|^\ell$. We will follow the two preimages of a
terminal point $y$, namely $G(y^\alpha)$ and $G(-y^\alpha)$.
Since $C$ is negative, the first decreases with $y$ and the
second increases. By \eqref{sg:eq:jet},
\[
 G(1)=1,\qquad G'(1)=-p/\alpha,\qquad k=k_G(1)=\signsigma(1-H_C).
\]

\begin{lemma}[The adjacent periodic minimum]\label{sg:le:partner}
\lean{mapping/vendor/EntropyRealPowers/Partner,mapping/vendor/EntropyRealPowers/PartnerRecursion}
Starting with $t_0=1$, define $t_{i+1}=G(-t_i)^\alpha$.
This recursion is defined for every $i\ge0$, and $t_i$
increases to a finite limit $b>1$. For $\beta=b^\ell$ we have
\begin{equation}\label{sg:eq:partner}
 G(-b)=\beta,\qquad F(\beta)=\beta,\qquad
 F([G(b),\beta])=[0,\beta].
\end{equation}
For every $x\in[G(b),\beta]$ its images at times
$1,\ldots,q-1$ are at least $\beta$, and strictly above $\beta$
if $F(x)<\beta$.
\end{lemma}

\begin{proof}
It is useful to distinguish the argument $t_i$ of the signed
inverse from the orbit point $u_i=t_i^\ell$. In these
coordinates the recursion reads
\[
 u_0=1,\qquad u_{i+1}=G(-u_i^\alpha),\qquad F(u_{i+1})=u_i.
\]
Each new right endpoint is the preimage of the preceding
one by the increasing branch of $F$. To justify the recursion
we prove at the same time that the images of $[1,u_i]$ at
times $1,\ldots,q-1$ lie above $u_i$.

Indeed the signed inverse extends to $[-1,1]$ with all
intermediate points above one, since an equality would give
a terminal point on the cycle of one after fewer than $q$
steps, contrary to the least period $q$. Thus $u_1=G(-1)>1$
and $F([1,u_1])=[0,1]$. In fact the intermediate images of
$[1,u_1]$ exceed $u_1$. Otherwise some intermediate point would
belong to $[1,u_1]$ and, in fewer than $q$ further steps,
would reach a value at most one. This contradicts the bound
above one just obtained on the whole interval.

Inductively, if
$[1,u_i]$ has all its intermediate images above $u_i$,
continue $G$ up to $|u|\le t_i$. No intermediate point
can enter $[1,u_i]$ since the terminal value is at most
$u_i$, whereas a point in $[1,u_i]$ has its next $q-1$ images
above $u_i$. This also prevents any inverse argument from vanishing.
Then $u_{i+1}>u_i$ by strict increase of $y\mapsto G(-y^\alpha)$.
On $[1,u_{i+1}]$ all intermediate images exceed $u_i$ and the
final image lies in $[0,u_i]$. If an intermediate image met
$[1,u_{i+1}]$, the remaining fewer than $q$ steps would give
a value above $u_i$. This proves the induction.

In the original units all the new positions are values of
inverse steps, at most one, so $u_i\le 1/r$ at every step.
In particular the next signed argument is still in the allowed
range. The increasing sequence $u_i$ has a finite limit
$\beta>1$. Put $b=\beta^\alpha$. For $|u|\le t_i$ the whole
signed branch has intermediate points above $u_i$. They
therefore stay away from zero up to both endpoints $\pm b$.
In the limit they are at least $\beta$ for every $|u|\le b$.
Since $G$ is decreasing and $F(G(u))=|u|^\ell$, we obtain
\eqref{sg:eq:partner}. An intermediate equality puts the final
point on the orbit of $\beta$, whose minimum is $\beta$.
\end{proof}

We call $\beta$ the \dfn{partner} of the minimum of $C$. For the
increasing inverse $y\mapsto G(-y^\alpha)$, the smallest
fixed point larger than one is $\beta$. Indeed if $y>1$
were another such fixed point below $\beta$, all the iterates
of one by this inverse would be less than $y$.
The following observation will give a strict inequality
when we compare the two ends of the signed inverse.

\begin{lemma}[The two possible periods]\label{sg:le:partnerperiod}
\lean{mapping/vendor/EntropyRealPowers/PartnerPeriod}
Let $N$ be the cycle of minimum $\beta$ and least period $n$,
still in the units of $C$. If $N$ is positive then $\overline C=N$. If $N$ is negative
then $\overline C=N^2$. In either case all intermediate
points at the argument $b$ of $G_C$ are strictly above $\beta$.
\end{lemma}

\begin{proof}
The segment at $-b$ starts and ends at $\beta$ and has word
$\overline C$, so $q=jn$ and $\overline C=N^j$ for some $j\ge1$.
The word $\overline C$ is positive. At $b$ only the last sign
changes, so the word is $N^{j-1}\overline N$. Suppose $j\ge2$.
At time $q-n$ the point is $\beta$ for the argument $-b$ and
$G_N(-b)$ for the argument $b$. We use the same units for $N$
and $C$, so $G_N(b)=\beta$. By \eqref{sg:eq:partner}
we have $G_N(-b)\ge\beta$. Since $G_N$ is strictly monotone,
$N$ must be negative and $G_N(-b)>\beta$. Thus $j$ is even.
If $j>2$,
at time $q-2n$ the point for the argument $b$ is
\[
 G_N\big(G_N(-b)^\alpha\big)<G_N(b)=\beta ,
\]
contrary to the intermediate bounds. This proves the two
possibilities for $\overline C$. An intermediate equality
at the argument $b$ requires a positive multiple of $n$
steps still to be taken. The only possibility is $j=2$
with $n$ steps left, which we have just excluded by
$G_N(-b)>\beta$.
\end{proof}

\section{The visits of the prefix}\index[subject]{prefix!visits above the minimum}

Write $Z=G(-1)$ and ${\leftpre}=G(b)$. Thus ${\leftpre}<1<G(0)<Z<\beta$.

To see all five points let us take a negative fixed point in
the quadratic family with $\phi(t)=L_*t-a/L_*$ as in
Example~\ref{sg:exfive}, using the coordinate $z=L_*^2 t$.
Write $r$ for the fixed point of $(z-a)^2$ below $a$. Since
$1<a<2$ we have $1/4<r<1$ by $a=r+\sqrt r$. In units of $r$,
\[
 F(y)=\big(1+\sqrt r(1-y)\big)^2,\qquad
 G(u)=1+\frac{1-u}{\sqrt r}.
\]
Solving $G(-b)=b^2$ gives $b=1+1/\sqrt r$. In this example
${\leftpre}=1-1/r<0$. In particular we must allow the signed inverse
to take negative values.

\begin{bookfigure}
\begin{tikzpicture}[x=1.46cm,y=.69cm]
\fill[haze] (1,0) rectangle (4,1);
\fill[copper!9] (-1.25,0) rectangle (1,1);
\fill[copper!9] (4,0) rectangle (6.25,1);
\draw[axisline,->] (-1.67,0)--(6.9,0);
\draw[axisline,->] (-1.25,-.13)--(-1.25,6.94);
\draw[guide] (-1.25,1)--(6.25,1);
\draw[guide] (-1.25,6.25)--(6.25,6.25)--(6.25,0);
\draw[guide] (1,0)--(1,1) (4,0)--(4,1);
\draw[primary,samples=77,domain=-1.25:2.5] plot (\x,{((5-2*\x)/3)^2});
\draw[second,samples=78,domain=2.5:6.25] plot (\x,{((5-2*\x)/3)^2});
\foreach \x/\y in {-1.25/6.25,1/1,2.5/0}{\node[dot] at (\x,\y){};}
\foreach \x/\y in {4/1,6.25/6.25}{\node[hot] at (\x,\y){};}
\node[above left] at (-1.27,6.25){$\beta$};
\node[left] at (-1.28,1){$1$};\node[left] at (-1.28,0){$0$};
\foreach \x/\t in {-1.25/{\leftpre},1/{1},2.5/{G(0)},4/{Z},6.25/{\beta}}{
  \node[below=3pt] at (\x,0){$\t$};}
\draw[slate,thin,<->] (-.298,3.5)--(5.298,3.5);
\node[txt,fill=white] at (2.5,3.5){Two preimages of $y$};
\node[sea] at (.75,4.45){$G(y^\alpha)$};
\node[copper] at (4.26,4.45){$G(-y^\alpha)$};
\end{tikzpicture}
\caption[The partner of a periodic minimum]{An exact graph
for a quadratic fixed point with $r=4/9$ in the coordinates of
the example. Thus $G(u)=(5-3u)/2$, $Z=4$, $\beta=25/4$ and
$\leftpre=-5/4$. The middle interval maps below one. A point
of $(1,\beta)$ about to visit that same interval again must
be on the increasing branch.}\label{fig:partner}
\end{bookfigure}

We return to an arbitrary period and order. As in
Figure~\ref{fig:partner}, a horizontal line at height
$y\in(1,\beta)$ meets the two branches at points of
$({\leftpre},1)$ and $(Z,\beta)$. The images of the intervals between
them at time $q$ are
\[
\begin{array}{c|c|c|c}
 \text{interval} &[{\leftpre},1]&(1,Z)&[Z,\beta]\\ \hline
 \text{image by }F &[1,\beta]&[0,1)&[1,\beta]\\
 \text{orientation}& - &\text{both}&+
\end{array}
\]
On the middle interval the turning point is $G(0)$. No point
of $[{\leftpre},\beta]$ visits $(1,\beta)$ during the first $q-1$ steps.
Take the word $A$ of Proposition~\ref{sg:pr:allcomparison} and
first use its realization ending at one. Call an intermediate
point in $(1,\beta)$ a \emph{visit}. There are $j\ge0$ visits.
Read backwards from the end of $A$, they are
\[
 \begin{array}{c|cccc}
   \text{steps from the end}&q&2q&\cdots&jq\\ \hline
   \text{point}&t_1^\ell&t_2^\ell&\cdots&t_j^\ell .
 \end{array}
\]
Indeed, after a visit the next $q-1$ points exceed $\beta$
by Lemma~\ref{sg:le:partner}, so the end cannot occur during
those steps. The next point at time $q$ is below $\beta$
and has to be at least one. The table then places the visit
in $[Z,\beta)$, on the increasing branch. Thus a visit is
followed exactly $q$ steps later by another visit or by the
endpoint one. Reading this sequence backwards amounts to
iterating $y\mapsto G(-y^\alpha)$ from one.

Let ${\wordB}$ be the prefix obtained by deleting the final $jq$
steps of $A$. We have $A={\wordB}\overline C^{\,j}$. For $0\le i\le j$
put
\[
           H_i=H_{{\wordB}\overline C^{\,j-i}}(t_i^\ell).
\]
Thus $H_0=H_A(1)$ and $H_j=H_{\wordB}(t_j^\ell)$. If $j=0$ then
${\wordB}=A$ and $t_j^\ell=1$. Every intermediate point of ${\wordB}$ is
above $\beta$. A point equal to $\beta$ could never reach one.

We call the second realization of $A$ in
Proposition~\ref{sg:pr:allcomparison} the corresponding segment.
Its terminal value belongs to $(1,Z)$. As we vary the terminal
value from one to this value, intermediate points cannot cross
$\beta$, since the orbit of $\beta$ never goes below $\beta$.
They cannot cross one either, since the orbit of one avoids
$(1,\beta)$. In particular, the corresponding prefix ${\wordB}$ has
intermediate points above $\beta$. Its terminal point lies in
$(t_j^\ell,t_{j+1}^\ell)$ since the $j$ increasing inverses
take the endpoints $1,Z$ to $t_j^\ell,t_{j+1}^\ell$ respectively.
For $j=2$, for instance, the two
segments are
\[
 \begin{array}{ccccccc}
 g_A(1)&\xrightarrow{{\wordB}}&t_2^\ell&
  \xrightarrow{\overline C}&t_1^\ell&
  \xrightarrow{\overline C}&1\\
 x'&\xrightarrow{{\wordB}}&u_2&
  \xrightarrow{\overline C}&u_1&
  \xrightarrow{\overline C}&u_0 ,
 \end{array}
\]
where $x'\in[0,1)$ and $t_i^\ell<u_i<t_{i+1}^\ell$ for
$i=0,1,2$. In particular the initial point in the second
line is nonnegative, a fact we will use at the next step.

\section{The estimate for the first visit}\index[subject]{negative cycle!first visit}

\begin{lemma}[Estimate at entry]\label{sg:le:entry}
\lean{mapping/vendor/EntropyRealPowers/ComparisonVisits,mapping/vendor/EntropyRealPowers/Entry}
Under (i) and the hypotheses of Proposition~\ref{sg:pr:allcomparison},
the prefix ${\wordB}$ up to the first visit in forward time (up to
the end if $j=0$) satisfies
\begin{equation}\label{sg:eq:entry}
 H_j\le 1+\frac{t_j}{(1+\signsigma)b+\signsigma t_j}.
\end{equation}
\end{lemma}
\begin{proof}
We estimate $H_j$ from above by obtaining a lower bound on
$k_{G_{\wordB}}$ at the opposite end of the signed inverse. Continue
$G_{\wordB}$ from $t_j$ to $-b$. For $-b<u\le t_j$ the terminal
point $|u|^\ell$ is below $\beta$. The intermediate points
stay above $\beta$ and the initial point stays below $\beta$,
since the orbit of $\beta$ never goes below it.

We claim $1+\gamma b k_{G_{\wordB}}(-b)\ge0$. If $G_{\wordB}(-b)<\beta$,
take $u$ just to the right of $-b$. The terminal point
$|u|^\ell$ is then larger than $G_{\wordB}(u)$ and than the terminal
point of the corresponding prefix in $(t_j^\ell,t_{j+1}^\ell)$.
That prefix starts in $[0,1)$, has intermediate points above
$\beta$, and shares all but the last sign with the segment at
$u$. It is therefore a witness in \eqref{sg:eq:witness}. Apply
(i) and \eqref{sg:eq:jet} and let $u$ tend to $-b$. If
$G_{\wordB}(-b)=\beta$, the segment there consists of whole turns
around a cycle of period at most $|{\wordB}|\le m$. Now (i) and
\eqref{sg:eq:turns} give the claim directly.

Thus $k_{G_{\wordB}}(-b)\ge-\signsigma/b$. Apply \eqref{sg:eq:k} from
$-b$ to $t_j$. Since $x/(1-(b+t_j)x)$ increases where its
denominator is positive, we obtain
\[
 k_{G_{\wordB}}(t_j)\ge -\frac{\signsigma}{b+\signsigma(b+t_j)} .
\]
Now \eqref{sg:eq:jet} gives \eqref{sg:eq:entry}.
\end{proof}

Applying the same argument at $-b$ to $G=G_C$ itself, the cycle at
$\beta$ gives
\begin{equation}\label{sg:eq:kmin}
 k_G(-b)\ge-\frac{\signsigma}{b},\qquad
 k\ge-\frac{\signsigma}{(1+\signsigma)b+\signsigma}>-\frac{\delta}{2}.
\end{equation}
Here its period divides $q\le m$ and we again used \eqref{sg:eq:k}.

\section{One more visit}

We now pass from $H_{i+1}$ to $H_i$. A direct substitution
of the derivative at $-t_i$ would leave a different unknown at
every visit. The next inequality uses only its logarithmic
derivative there and the data at one.

For $0\le i<j$, put $t=t_i$, $w=G(-t)=t_{i+1}^{\ell}$ and
\[
 L=1-(1+t)k_G(-t),\qquad z=1+(p/\alpha)(1+t)L .
\]
The number $L$ is the positive tangent factor of
Lemma~\ref{sg:le:tangent} from $-t$ to $1$. By \eqref{sg:eq:k},
$k\ge k_G(-t)/L$, so $1+(1+t)k\ge1/L$. Together with
\eqref{sg:eq:der} and \eqref{sg:eq:chord} this gives
\begin{equation}\label{sg:eq:L}
 L\ge\frac1{1+(1+t)k},\qquad
 |G'(-t)|\le (p/\alpha)L^2,\qquad w\le z .
\end{equation}
For the last estimate use
$w-1\le(1+t)\sqrt{(p/\alpha)|G'(-t)|}$. The lower chord
bound from $-t$ to $1$ gives
\[
 \frac{\alpha |G'(-t)|}{w}\le
 \frac{\alpha L}{1+t}\left(1-\frac1w\right)
 \le\frac{pL^2}{z}.
\]
Consequently, if $H_{i+1}\le J(t_{i+1})$ for a nonnegative
nondecreasing function $J$, then
\begin{align}
 H_i
 &=1+\gamma t k_G(-t)+\frac{\alpha t |G'(-t)|}{w} H_{i+1}
 \nonumber\\
 &\le 1+\frac{\gamma t(1-L)}{1+t}
        +\frac{ptL^2}{z}J(z^\alpha).
 \label{sg:eq:step}
\end{align}
Indeed the last $q$ steps from $w$ to $t^\ell$ use the
increasing inverse. Its $H$ is $1+\gamma t k_G(-t)$ and
its inverse derivative multiplied by $t^\ell/w$ is
$\alpha t|G'(-t)|/w$ by \eqref{sg:eq:jet}. This gives the
equality by \eqref{sg:eq:split}. For the inequality we used
$t_{i+1}=w^\alpha\le z^\alpha$ and $J\ge0$.


\chapter{Space for a landing}\label{sg:sec:space}
\chaptermark{Space for a landing}
\stab{
\isym{G}{G}\isymdef{t 1}{t_1}\isym{Z L}{\leftpre}\isym{p}{p}\isymdef{H C}{H_C}\isym{x}{x}\isymdef{G A}{G_A}%
$G,\ t_1,\ \leftpre$&The signed inverse of one turn, $t_1=G(-1)^\alpha$ and the leftmost point $G(b)$ of the full return.\\
$p,\ H_C$&The absolute inverse multiplier and the curvature at the minimum of $C$.\\
$x,\ G_A$&A point landing from below and the signed inverse of the landing itinerary.\\
}

A lower bound on $H_C$ makes the inverse $G$ cover a certain
distance in going from $1$ to $-1$ and back to $t_1$. In this chapter we
estimate the space which this leaves for the initial point of a
landing. We will need the estimate also for cycles for which we know only
$H_C>0$. Here and below we use (i) for cycles of period at most
$m$. We retain the notation of Chapter~\ref{sg:sec:partner} for
negative cycles, with their minimum as unit.

\section{Two applications of the tangent estimate}

We first note that
\begin{equation}\label{sg:eq:power}
 (1+d)^\alpha\ge1+\frac{\alpha d}{1+\delta d/2}
 \qquad(d\ge0).
\end{equation}
Indeed the concavity bound $(1+s)^{\delta/2}\le1+\delta s/2$
implies $(1+s)^{-\delta}\ge(1+\delta s/2)^{-2}$, and
integration from $0$ to $d$ after multiplication by $\alpha$
gives \eqref{sg:eq:power}. Recall that $k=k_G(1)=\signsigma(1-H_C)$
and $p=|P_C|$. To estimate the next signed argument $G(-t)^\alpha$
by the tangent at $1$, define
\[
 f_k(t)=\left(1+\frac{p}{\alpha}
             \frac{1+t}{1+k(1+t)}\right)^\alpha .
\]

\begin{lemma}[Displacement in two turns]\label{sg:le:gap}
\lean{mapping/vendor/EntropyRealPowers/SpaceModel,mapping/vendor/EntropyRealPowers/SpaceGap}
For $1\le t\le b$ we have
\begin{align}
 G(-t)^\alpha&\ge f_k(t)
 \ge 1+\frac{p(1+t)}{1+\signsigma(1-H_C+p)(1+t)},\label{sg:eq:grow}\\
 1-G(G(-t)^\alpha)&\ge
 \frac{(p/\alpha)(f_k(t)-1)}{1-k(f_k(t)-1)}.
 \label{sg:eq:shrink}
\end{align}
In particular
\begin{equation}\label{sg:eq:gap}
 1-{\leftpre}\ge 1-G(t_1)\ge
 \frac{2p^2}{1-\delta H_C(1-p)}\ge2p^2 .
\end{equation}
If $k\le k_0$, the first inequality of \eqref{sg:eq:grow} and
inequality \eqref{sg:eq:shrink} hold with $k$ replaced by $k_0$
both in $f_k$ and in the denominator of \eqref{sg:eq:shrink}.
\end{lemma}

\begin{proof}
The tangent at one towards $-t$ gives
\[
 G(-t)-1\ge \frac{p}{\alpha}\frac{1+t}{1+k(1+t)}.
\]
Raise to the power $\alpha$ after adding one, and use
\eqref{sg:eq:power}. This proves \eqref{sg:eq:grow}. For
$w=G(-t)$ apply the tangent at one towards $w^\alpha$
to obtain
\[
 1-G(w^\alpha)\ge
 \frac{p/\alpha}{1/(w^\alpha-1)-k}.
\]
Here $1<w^\alpha\le b$, so the denominator is positive.
Using $w^\alpha\ge f_k(t)$ gives \eqref{sg:eq:shrink}.
For $t=1$ the second bound in \eqref{sg:eq:grow} gives
$f_k(1)-1\ge 2\alpha p/(1-\delta H_C+\delta p)$. Inserting
this in \eqref{sg:eq:shrink} and using $2\alpha k=\delta(1-H_C)$
gives
\[
 1-G(t_1)\ge
 \frac{2p^2}{1-\delta H_C+\delta p-2\alpha pk}
 =\frac{2p^2}{1-\delta H_C(1-p)} .
\]
Here $0<p<1$ and $H_C>0$ by (i). Also $b>t_1$ and $G$ is
decreasing, proving \eqref{sg:eq:gap}.

Increasing $k$ decreases $f_k(t)$. To justify changing $k$
also in the denominator, rearrange the first tangent estimate
to get the first of the following inequalities,
\[
 \frac1{w^\alpha-1}-k
 \le \frac1{w^\alpha-1}-\frac{p/\alpha}{w-1}+\frac1{1+t}
 \le \frac1{f_{k_0}(t)-1}-k_0 .
\]
For the last inequality substitute the lower bound
$w\ge f_{k_0}(t)^\ell$ into the decreasing function
$1/(w^\alpha-1)-(p/\alpha)/(w-1)$. At the lower endpoint
$(p/\alpha)/(f_{k_0}(t)^\ell-1)=k_0+1/(1+t)$.
To check the sign of the derivative multiply it by $(w-1)^2$.
Writing $w=e^{2s}$ and using convexity of $\sinh$ gives
\[
 \frac{\alpha w^{\alpha-1}(w-1)^2}{(w^\alpha-1)^2}
 =\alpha\left(\frac{\sinh s}{\sinh(\alpha s)}\right)^2
 \ge 1/\alpha>p/\alpha .
\]
The bound on the last denominator thus keeps it positive.
\end{proof}

\section{The possible starting points of a landing}\index[subject]{landing!possible starting points}

\begin{lemma}[Space for a landing]\label{sg:le:space}
\lean{mapping/vendor/EntropyRealPowers/SpaceLanding,mapping/vendor/EntropyRealPowers/PartnerBranches}
Let $C$ be a cycle of positive minimum and period at most $m$,
assume (i) and use the minimum as unit. If there is a landing
on one, then for a negative cycle we have $G(t_1)\ge0$ and
$p^2\le1/2$. For a positive cycle we have $G_C(-1)\ge0$
and $P_C\le1/2$.

For a negative cycle, suppose that a positive segment $A$
starts at $x\in[0,1)$, ends at $v\in[1,\beta)$ and has
intermediate points above one. They all exceed $v$, and
\begin{equation}\label{sg:eq:space}
 x<{\leftpre},\qquad G_A(b)\le {\leftpre} .
\end{equation}
\end{lemma}

\begin{proof}
For a negative cycle
every point of $(G(t_1),1)$ goes to $(1,Z)$ in one period
and then below one in another period, without any intermediate
visit to one. This follows from the three intervals in
Chapter~\ref{sg:sec:partner}. Thus a landing must start at or
to the left of $G(t_1)$, and \eqref{sg:eq:gap} gives $p^2\le1/2$.
For a positive cycle $C$ admitting a landing on one we have
instead $P_C\le1/2$. To see this, the signed inverse extends
to $[-1,1]$ with intermediate points above one as before,
and starts below one at $-1$. If $G_C(-1)<0$, every point
of $[0,1)$ is $G_C(u)$ for some $-1<u<1$. It goes below one
in one period without a visit to one, excluding a landing.
Thus $G_C(-1)\ge0$. By \eqref{sg:eq:chord} from $1$ to $-1$,
\[
 1\ge1-G_C(-1)\ge\frac{2P_C}{1-\delta H_C}.
\]
The denominator is positive by Lemma~\ref{sg:le:tangent} and
at most one by (i).
Indeed $G_C'(1)=P_C/\alpha$ and
$1+2k_{G_C}(1)=(1-\delta H_C)/\alpha$.

Return to a negative cycle and suppose first that $v>1$.
Any intermediate visits to
$(1,\beta)$, read backwards from $v$, have to use the
increasing inverse $y\mapsto G(-y^\alpha)>y$ on this
interval. This last inequality follows by placing $y$
in $[t_i^\ell,t_{i+1}^\ell)$ for some $i\ge0$.
Indeed the image by the increasing inverse is at least
$t_{i+1}^\ell$. Thus all intermediate points exceed $v$.
Starting in $[{\leftpre},1)$,
the first visit to $[1,\beta]$ is on the decreasing branch
of $F$. All further visits below $\beta$ and at or above
one before dropping below one have to use the increasing
branch, so the orientation to any such visit is negative.
The endpoint ${\leftpre}$ itself leads to $\beta$, whose orbit avoids
$(1,\beta)$. This proves $x<{\leftpre}$. As the terminal value
increases to $\beta$, the intermediate points stay above one
and the initial point stays below one since the orbit of one
avoids $(1,\beta)$. The initial point increases, so it
remains nonnegative. The same argument at every intermediate
terminal value shows that it stays below ${\leftpre}$. Taking the
limit gives \eqref{sg:eq:space}.
If $v=1$, increase the terminal value a little. Since $A$
is positive its initial point increases and remains in
$[0,1)$. We have just proved that the new point is below ${\leftpre}$
and that $G_A(b)\le {\leftpre}$.
\end{proof}


\chapter{Comparison with a negative cycle}\label{sg:sec:extended}
\chaptermark{Comparison with a negative cycle}
\stab{
\isym{A}{A}\isym{C}{C}\isym{p}{p}\isym{j}{j}\isym{H i}{H_i}\isymdef{M 0}{M_0}\isymdef{A 0}{A_0}\isym{P}{P}\isymdef{r}{\cycscalar}%
$A,\ C,\ p$&The prefix, the cycle at the meeting and $p=|P_C|$.\\
$j,\ H_i$&The number of visits and the curvature after removing $i$ final visits from the prefix.\\
$M_0,\ A_0,\ P$&Two numbers fixed by the curvature threshold and the cut $13/23$ separating two estimates.\\
$\cycscalar$&The coefficient $1-\delta h$ when the curvature of a turn is $h$.\\
}

We prove Proposition~\ref{sg:pr:allcomparison} under its two
hypotheses on the word $A$. Recall that $P_C=-p$, $j$ counts
the visits of $A$ to $(1,\beta)$, and $H_i$ is evaluated on
the prefix ending at $t_i^\ell$. We start with the estimate
on $H_j$ in \eqref{sg:eq:entry} and apply \eqref{sg:eq:step} in
decreasing order of $i$ until we reach $H_0=H_A(1)$. The loss at each step depends on $p$.
Define
\begin{equation}\label{sg:eq:cut}
 M_0=\frac{1+\alpha}{h_0},\qquad
 A_0=1-\delta h_0=1-\frac{1-\alpha^2}{M_0},\qquad
 P=\frac{13}{23}.
\end{equation}
The letter $P$ without a subscript in this section is a fixed
number. The first threshold $p=1/M_0$ is where the two terms
of the minimum in \eqref{sg:eq:fullbound} agree. The second,
$p=P$, separates two ways of using the positions of the visits.
\begin{enumerate}
\item If $p\le1/M_0$, we have $H_C\ge (1+\alpha)p$.
A bound depending only on the point of the visit gives
$H_A\le1+\alpha$.
\item If $1/M_0<p\le P$, we have $H_C\ge h_0$ and need
a better bound. We use the position of the first visit in
forward time to get $H_A\le h_0/P$.
\item If $p>1/M_0$ and $p>P$, the point $G(t_2)$ is negative.
This determines the entire word $A$. It consists of two
periods, with the last sign changed in the second one.
\end{enumerate}
We choose $P$ so that the last two estimates overlap.
The middle case can be empty.

\begin{remark}[Which estimates are needed at large order?]\label{sg:fast}
The middle case occurs at order four. It disappears before
order five. To see this, recall that $\alpha=1/\ell$ and
\[
 M_0=\min\{2,7/4+4\alpha^2/9\},\qquad
 \frac{23}{13}-\frac74=\frac1{52}.
\]
Thus $1/M_0\ge P$ exactly when $\alpha^2\le9/208$.
At $\ell=4$ we have $1/M_0=9/16<13/23=P$. For
$\ell\ge\sqrt{208}/3$ the first and third estimates suffice.
For instance, at $\ell=6$ we have $1/M_0=324/571>P$.
\end{remark}

\begin{bookfigure}
\begin{tikzpicture}[x=10.3cm,y=1cm]
  \fill[haze] (0,.05) rectangle (.5,3.55);
  \fill[copper!11] (.5652174,.05) rectangle (1,3.55);
  \draw[axisline,->] (0,0)--(1.085,0) node[right]{$p$};
  \foreach \x in {0,.5,1}{\draw[ink] (\x,.07)--(\x,-.07) node[below]{$\x$};}
  \draw[guide] (.5652174,0)--(.5652174,4.01) node[above]{$13/23$};
  \foreach \rowheightplot/\cutplot/\exampleorder in {2.88/.5674256/6,1.1/.5373134/2}{
    \draw[primary,line width=2.25pt] (0,\rowheightplot)--(\cutplot,\rowheightplot);
    \node[dot] at (\cutplot,\rowheightplot){};
    \node[above left] at (\cutplot-.006,\rowheightplot){$1/M_0$};
    \node[anchor=east] at (-.028,\rowheightplot){$\ell=\exampleorder$};}
  \draw[second,line width=2.25pt] (.5674256,2.88)--(1,2.88);
  \draw[minor,line width=2.25pt] (.5373134,1.1)--(.5652174,1.1);
  \draw[second,line width=2.25pt] (.5652174,1.1)--(1,1.1);
  \node[txt] at (.228,2.12){The entry estimate suffices};
  \node[txt] at (.79,2.12){The word is forced};
  \draw[orchid,<-] (.55,.95)--(.51,.45)--(.38,.45)
                    node[left,text=orchid,font=\sffamily\footnotesize]{Intermediate range};
\end{tikzpicture}
\caption[When one of the three ranges disappears]{The cut
$13/23$ is independent of the order. At order two the
interval from $36/67$ to $13/23$ needs its own argument.
At order six the first estimate already goes beyond the cut.
The horizontal lengths are drawn to scale.}\label{fig:cutnumbers}
\end{bookfigure}

\section{An estimate independent of the number of visits}

\begin{lemma}[Small inverse multiplier]\label{sg:le:smallp}
\lean{mapping/vendor/EntropyRealPowers/ComparisonBounds}
If $p\le1/(1+\alpha)$ and $H_C\ge(1+\alpha)p$, then
$H_A\le1+\alpha$ and $pH_A\le H_C$.
\end{lemma}

\begin{proof}
We claim $H_i\le J(t_i)$, where
\[
 J(t)=1+\frac{t}{1+\signsigma(1+t)} .
\]
This gives $H_A\le J(1)=1+\alpha$, as needed. The estimate
for $i=j$ follows from \eqref{sg:eq:entry} since $b>1$.

To carry out the induction, suppose $H_{i+1}\le J(t_{i+1})$.
In \eqref{sg:eq:step} keep $t=t_i$ fixed. The variable
$z=1+(p/\alpha)(1+t)L$ varies with $L$. We want to use a
lower bound on $L$, so we first show that the right side of
\eqref{sg:eq:step} decreases with $L$. Using
\[
 \frac{d}{dL}\frac{L^2}z=\frac{L(1+z)}{z^2},\qquad
 L\frac{d}{dL}z^\alpha=\alpha z^\alpha(1-z^{-1}),
\]
we obtain for its derivative multiplied by $(1+t)/t$
\begin{equation}\label{sg:eq:dL}
 -\gamma+\alpha(1-z^{-2})J(z^\alpha)
 +\alpha^2(1-z^{-1})^2 z^\alpha J'(z^\alpha).
\end{equation}
Since
\[
 J(u)+uJ'(u)
 =1+\gamma-\frac{\gamma(1+\signsigma)^2}{(1+\signsigma(1+u))^2}
 \le 1+\gamma ,
\]
this derivative has the sign of a number at most
$-\gamma+\alpha(1+\gamma)=-\alpha$.

Write $B=(1+\alpha)p$ and set
\[
 U_0=1+\signsigma(1+t),\qquad
 U=1+\signsigma(1-B)(1+t),\qquad W=1+\frac{p(1+t)}{\alpha U}.
\]
By \eqref{sg:eq:L} and $k\le\signsigma(1-B)$ we have
$L\ge1/(1+(1+t)k)\ge1/U$. Replacing $L$ by $1/U$ in the
upper bound in \eqref{sg:eq:step} replaces $z$ by $W$. Thus
\[
 H_i\le 1+\frac{t(1-B)}{U}
       +\frac{pt}{U(U+p(1+t)/\alpha)}J(W^\alpha).
\]
The difference between $J(t)$ and the first two terms is
$t B/(U_0U)$. Thus it remains to prove
\begin{equation}\label{sg:eq:Jineq}
 J(W^\alpha)\le (1+\alpha)\frac{U+p(1+t)/\alpha}{U_0}.
\end{equation}
Put $X=p(1+t)/U_0$. Then $U/U_0=1-\signsigma(1+\alpha)X$
and $\signsigma X<p\le1/(1+\alpha)$. By concavity of the power,
\[
 W^\alpha-1\le\alpha(W-1)
 =\frac{X}{1-\signsigma(1+\alpha)X}.
\]
Subtracting $J(1)$ and using the increase of
$u\mapsto u/(1+\signsigma(2+u))$ gives
\begin{align*}
 J(W^\alpha)-(1+\alpha)
 &=\frac{1+\alpha}{2}\,
   \frac{W^\alpha-1}{1+\signsigma(1+W^\alpha)}\\
 &\le\frac{1+\alpha}{2}\frac{\alpha X}{1-\signsigma X}
 \le (1+\alpha)\frac{1+\alpha^2}{2\alpha}X .
\end{align*}
The last inequality uses $\signsigma X\le1/(1+\alpha^2)$.
Since $1/\alpha-\signsigma(1+\alpha)=(1+\alpha^2)/(2\alpha)$,
this is \eqref{sg:eq:Jineq}. This proves the claim by induction.
\end{proof}

\section{Checking the constants}
All terminating decimals in the estimates stand for exact
rational numbers. Here is one way to check the bounds on logarithms
and exponentials by hand. Write a positive rational as
$2^k y$, with $1\le y<2$, and use, for $s=(y-1)/(y+1)$,
\begin{equation}\label{sg:eq:logseries}
 0\le\log y-2\sum_{i=0}^5\frac{s^{2i+1}}{2i+1}
 \le \frac{2s^{13}}{13(1-s^2)}
 \le\frac{2}{13(1-1/9)3^{13}} .
\end{equation}
This follows by integrating the geometric series for
$2/(1-s^2)$ from zero to $s$. It also applies to $\log 2$.
For $\log(2^ky)$ add $k\log 2$, interchanging the upper and
lower bounds for $\log 2$ when $k<0$. Bounds on exponentials
can then be checked by taking logarithms. For example, to check
$e^{1.696}<5.48$ take $k=2$, $y=137/100$ and $s=37/237$.
The lower sum for $\log y$ plus twice the lower sum for $\log2$
exceeds $1.696$.

\section{The choice of the cut}

The next arithmetic lemma contains the checks on the single
constant $P$. We use the first inequality if $j=0$ and the
second if $j\ge1$ in the intermediate range of $p$. The third
will exclude two visits when $p\ge P$ and $H_C\ge h_0$.
The last one will be used in Chapter~\ref{sg:sec:order}.

\begin{lemma}[Inequalities at the cut]\label{sg:le:cut}
\lean{mapping/vendor/EntropyRealPowers/CutInequalities}
For $0<\alpha<1$ put $w=\alpha^2$, $J=1+4\alpha/3$, and define
\[
 Q(p,\alpha)=2p^2-1+(1-A_0)(1-p)
  +\frac5{16}(1-w)\frac{p}{A_0+2p}+w\frac{p}{A_0+p}.
\]
Then
\begin{align}
 1+\frac{\alpha}{1+\alpha h_0}
 &\le \frac{h_0}{P},\label{sg:eq:cutentry}\\
 (A_0+2P)\big(A_0-P(M_0-1)\big)
 &\ge wP^2 M_0\frac{J}{1+\alpha},\label{sg:eq:cutmedium}\\
 Q(P,\alpha)&>0,\label{sg:eq:cutlarge}\\
 (1-w)\left(1-\frac1{PM_0}\right)&\le\frac1{18}.
 \label{sg:eq:cutlater}
\end{align}
\end{lemma}

\begin{proof}
We have $M_0=7/4+4w/9$ for $0\le w\le9/16$, and $M_0=2$
for $9/16\le w\le1$. In \eqref{sg:eq:cutentry} the right side
minus the left, divided by $1+\alpha$, equals, respectively,
\[
 \frac{567+324\alpha+w(16848-7488\alpha-3328w)}
 {13(16w+63)(52w+36\alpha+63)},\qquad
 \frac{23w-3\alpha-6}{26(w+\alpha+2)}.
\]
In the first numerator $16848-7488\alpha-3328w>0$. The
second numerator increases with $\alpha$ on $[3/4,1]$ and
is positive at $3/4$. For \eqref{sg:eq:cutlater}, subtracting
the left side from $1/18$ on the two intervals gives
\[
 \frac{3744w^2-3698w+981}{234(16w+63)},\qquad
 \frac{27w-14}{234}.
\]
The first numerator has negative discriminant.

To check \eqref{sg:eq:cutmedium} use
\[
 \frac{J}{1+\alpha}=1+\frac{\alpha}{3(1+\alpha)}
 \le E(w):=\frac87+\frac{\max\{0,w-9/16\}}{12}.
\]
Indeed the left side is increasing and its derivative with
respect to $w$ is $1/(6\alpha(1+\alpha)^2)<1/12$ for
$\alpha\ge3/4$. Put
\[
 L=M_0-1+w+PM_0,\qquad N=L+PM_0 .
\]
These are $M_0(A_0+P)$ and $M_0(A_0+2P)$. In
\eqref{sg:eq:cutmedium} replace $J/(1+\alpha)$ by $E(w)$ and
multiply the difference of the two sides by $M_0^2$ to get
$V$ below. For \eqref{sg:eq:cutlarge} multiply $Q(P,\alpha)$
by $M_0NL$ to get $U$. Thus it suffices to check positivity of
\begin{align*}
 V&=N\big(M_0-1+w-PM_0(M_0-1)\big)-wP^2M_0^3 E(w),\\
 U&=\big((2P^2-1)M_0+(1-w)(1-P)\big)NL\\
 &\hspace{12mm}+\tfrac5{16}(1-w)PM_0^2L+wPM_0^2N .
\end{align*}

For clarity we give lower bounds for the coefficients in
increasing powers of $w$. As $w\ge0$, replacing each coefficient
by a lower bound gives a lower bound for the polynomial, even
when the coefficient is negative. For example on the
first interval $L=3/4+7P/4+(13+4P)w/9$ and
$N=L+P(7/4+4w/9)$. The constant coefficient of $V$ is
$(3/4+7P/2)(3/4-21P/16)>0.022$.
\[
\begin{array}{c|c|rrrrr}
 &w&1&w&w^2&w^3&w^4\\ \hline
 V &[0,9/16]&0.022&0.286&-0.207&-0.596&-0.033\\
 U &[0,9/16]&0.005&0.773&-0.520&-0.417&0\\
 V &[9/16,1]&-0.426&0.329&0.787&0&0\\
 U &[9/16,1]&-0.491&2.004&-1.0771&-0.4348&0
\end{array}
\]
The lower polynomials in the first, second and fourth rows are
concave and positive at both endpoints. The third is increasing
and positive at $9/16$. This proves the two remaining inequalities.
\end{proof}

\section{Using the position of the first visit}

\begin{lemma}[Intermediate inverse multiplier]\label{sg:le:medium}
\lean{mapping/vendor/EntropyRealPowers/ComparisonBounds}
If $1/M_0<p\le P$ and $H_C\ge h_0$, then
\begin{equation}\label{sg:eq:medium}
 H_A\le h_0/P<1+\alpha,\qquad pH_A\le H_C .
\end{equation}
\end{lemma}

\begin{proof}
It suffices to prove the first weak inequality. If $j=0$, use
$H_C\ge h_0\ge 4/7>P$ in \eqref{sg:eq:grow} to get
$b-1\ge t_1-1\ge2\alpha p$. Hence
$(1+\signsigma)(b-1)\ge(1+\alpha)p>h_0$. By \eqref{sg:eq:entry}
at $t_0=1$ and \eqref{sg:eq:cutentry},
\[
 H_A\le1+\frac{\alpha}{1+\alpha(1+\signsigma)(b-1)}
     \le1+\frac{\alpha}{1+\alpha h_0}\le h_0/P .
\]

Suppose $j\ge1$. We will use the position of the last visit
in the list $t_1,\ldots,t_j$ to estimate all the others.
First note that $G(t_j)>0$. This holds if ${\leftpre}\ge0$, since
$t_j<b$. If ${\leftpre}<0$, every point of $[0,1)$ maps to
$(1,\beta)$ by the decreasing branch of $F$, with all
intermediate points above $\beta$. Thus the prefix ${\wordB}$ of
the corresponding segment up to its first visit has length
$q$ and the signs of $C$. If its terminal point is $v$, we
have $v>t_j^\ell$ and $G(v^\alpha)\ge0$. Since $G$ decreases,
$G(t_j)>G(v^\alpha)\ge0$.

We claim that $H_i\le J:=1+4\alpha/3$ for $0\le i\le j$.
At $i=j$ use \eqref{sg:eq:entry} and $t_j<b$ to get $H_j\le1+\alpha$.
Given the bound at $i+1$, put $t=t_i$ and $a'=k_G(-t)$.
Since $G(t_j)>0$, the lower chord estimate from $-t$ to
$t_j$ gives
\[
 G(-t)>G(-t)-G(t_j)\ge
 \frac{(t+t_j)|G'(-t)|}{1-(t+t_j)a'},\qquad
 \frac{|G'(-t)|}{G(-t)}\le\frac{1}{t+t_j}-a'.
\]
Use $H_{i+1}\le J$ in the equality of \eqref{sg:eq:step}.
Since $t/(t+t_j)\le1/2$ and $\alpha=\delta\gamma/2$, we get
\[
 H_i\le 1+\frac{\alpha J}{2}
        +(1-\delta J/2)\gamma t a'.
\]
The last coefficient is positive since $\delta J<2$.
If $H_C\ge1$, then $a'\le k\le0$. Otherwise $k>0$ and
the tangent from one to $t_j$ gives
\[
 1>1-G(t_j)\ge\frac{(p/\alpha)(t_j-1)}{1-k(t_j-1)}
               \ge (p/\alpha)(t_j-1).
\]
Thus $t_j<1+\alpha/p\le1+2\alpha$ since $p>1/M_0\ge1/2$.
From \eqref{sg:eq:k} between $-t$ and $1$ we have
$a'\le k/(1+(1+t)k)$. Using $H_C\ge D$ we get in both cases
\[
 \gamma t a'\le
 \frac{t(1-H_C)}{1+\signsigma(1-H_C)(1+t)}
 \le V:=\frac{\alpha\delta(1+2\alpha)}{1+\alpha-\alpha^2+\alpha^3}.
\]
Here, if $H_C<1$, the fraction increases with $t$ and
with $1-H_C$. Substitute $t=1+2\alpha$ and $1-H_C=\delta/2$
to get $V$. If $H_C\ge1$ the fraction is already nonpositive.
It remains to check $1+\alpha J/2+(1-\delta J/2)V\le J$,
or equivalently
\[
 \frac{2(1+V)}{2-\alpha+\delta V}
 =1+\alpha+\frac{\alpha^2(1+\alpha)^2\delta}
                     {2+\alpha\delta^2(\alpha+2)}
 \le J .
\]
Indeed the maximum of $\alpha(1+\alpha)^2\delta$ occurs at
$(1+\sqrt{17})/8<2/3$, so it is at most
$(5/3)\max_{[0,1]}\alpha(1-\alpha^2)=10/(9\sqrt3)<2/3$.

We now use the estimate on $H_1$ in \eqref{sg:eq:step} at $t=1$.
The derivative \eqref{sg:eq:dL} for the constant $J$ is negative
since $\delta J<2$. By \eqref{sg:eq:L}, $L\ge\alpha/A_0$.
Substitute this lower bound and then use the increase of
$p/(A_0+2p)$ to get
\begin{align*}
 H_A&\le1+\frac{\alpha(1-h_0)}{A_0}
             +\frac{\alpha^2 P J}{A_0(A_0+2P)}\\
    &=1+\alpha-\frac{\alpha^2}{A_0}
               \left(h_0-\frac{P J}{A_0+2P}\right).
\end{align*}
Multiply the inequality between this last expression and
$h_0/P$ by $A_0P(A_0+2P)/h_0$. Using
$A_0M_0-\alpha^2=M_0-1$ gives precisely \eqref{sg:eq:cutmedium}.
\end{proof}

\section{A bound on the number of visits}\index[subject]{negative cycle!number of visits}

The inequalities $G(t_1)\ge0$ and $G(t_2)\ge0$ restrict how
large $p$ can be. In either case \eqref{sg:eq:shrink} gives an
upper bound on a power. To see what we gain when the exponent
is strictly less than one, we first prove a scalar inequality.

\begin{lemma}[A power estimate]\label{sg:le:coth}
\lean{mapping/vendor/EntropyRealPowers/ComparisonCoth}
For $W\ge3/2$, $W\ge2\alpha$, put
$z=\operatorname{arctanh}(\alpha/W)/\alpha$. Then
\[
 W\coth z\ge W^2+\frac5{16}(1-\alpha^2).
\]
\end{lemma}

\begin{proof}
We have $0<z\le 4/(3W)<1$, by integrating the derivative
of $\operatorname{arctanh}$ up to $\alpha/W\le1/2$.
Put $w(t)=t\coth t$, with $w(0)=1$. We claim
\[
 w'(t)\ge\frac{2t}{3+2t^2/5}\qquad(t>0).
\]
In fact this is equivalent to
$(3+2t^2/5)(\sinh(2t)-2t)\ge 2t(\cosh(2t)-1)$.
For degree three the coefficients agree. For degree $2n+1$
with $n\ge2$ the ratio of the coefficients on the left
and right is $3/(2n+1)+n/5\ge1$, since after subtracting
one the numerator over $5(2n+1)$ is $(n-2)(2n-5)$.
The series converge absolutely. Now for $0\le y<z$,
integration with $s=t^2$ and convexity of $s\mapsto1/(3+2s/5)$ give
\[
 \frac{w(z)-w(y)}{z^2-y^2}
 \ge\frac{1}{z^2-y^2}\int_{y^2}^{z^2}\frac{ds}{3+2s/5}
 \ge\frac1{3+(z^2+y^2)/5}.
\]
Applying this bound between $0$ and $y\le1$ gives
$w(y)\ge1+y^2/4$. Take $y=\alpha z$ and use
$\tanh y=\alpha/W$, so that $w(y)=Wz$. Then
\[
 \frac{W\coth z-W^2}{1-\alpha^2}
 =w(y)\frac{w(z)-w(y)}{z^2-y^2}
 \ge\frac{1+y^2/4}{3+(z^2+y^2)/5}\ge\frac5{16}.
\]
\end{proof}

\begin{lemma}[Large inverse multiplier]\label{sg:le:force}
\lean{mapping/vendor/EntropyRealPowers/SpaceModel}
Suppose a negative cycle $C$ has $p\ge P$ and $H_C\ge h_0$.
Then $G(t_2)<0$ and ${\leftpre}<0$. If $G(t_1)\ge0$, we have
\begin{equation}\label{sg:eq:firstexclude}
  2p^2-1+(1-A_0)(1-p)+\frac5{16}(1-\alpha^2)
             \frac{p}{A_0+2p}\le0 .
\end{equation}
Under the additional hypotheses on $A$ of
Proposition~\ref{sg:pr:allcomparison} we have
\[
              j=1,\qquad A=C\overline C,\qquad G(t_1)>0 .
\]
\end{lemma}
\begin{proof}
We will derive a necessary inequality for $G(t_i)\ge0$, first
with $i=1$ and then with $i=2$. Write $k_0=\signsigma(1-h_0)$,
$W=A_0+2p$ and $f=f_{k_0}$ as in Chapter~\ref{sg:sec:space}.
Since $M_0\ge7/4$ and $h_0\le1$, we have
$A_0=1-(1-\alpha^2)/M_0\ge3/7$ and $A_0\ge\alpha$.
Thus $W\ge3/7+2P>3/2$ and $W\ge2\alpha$.
If $G(t_i)\ge0$, use \eqref{sg:eq:shrink} at $t=t_{i-1}$ with
$k\le k_0$. As the left side is at most one, we obtain
$(p/\alpha+k_0)(f(t)-1)\le1$, or
\[
 f(t)\le1+\frac1{p/\alpha+k_0}
       =\frac{W+\alpha}{W-\alpha}.
\]
Put $z=\operatorname{arctanh}(\alpha/W)/\alpha$. Raising the
last display to the power $1/\alpha$ and subtracting one gives
\[
 \frac{p}{\alpha}\frac{1+t}{1+k_0(1+t)}\le e^{2z}-1.
\]
Since $2/(e^{2z}-1)=\coth z-1$, it follows that
\[
 p(\coth z-1)\le
 \delta(1-h_0)+\frac{2\alpha}{1+t}
 = A_0-\alpha\frac{t-1}{t+1}.
\]
By Lemma~\ref{sg:le:coth} we can replace $\coth z$ on the left
by $W+5(1-\alpha^2)/(16W)$. Using
$p(W-1)-A_0=2p^2-1+(1-A_0)(1-p)$, we obtain
\[
 2p^2-1+(1-A_0)(1-p)+
 \frac5{16}(1-\alpha^2)\frac p{A_0+2p}
 +\alpha\frac{t-1}{t+1}\le0 .
\]
For $i=1$ we have $t=1$, which gives \eqref{sg:eq:firstexclude}.
For $i=2$ we have
$t=t_1\ge f(1)=(1+2p/A_0)^\alpha$ by \eqref{sg:eq:grow}.
By the concavity of $\tanh$ on $[0,\infty)$,
\[
 \frac{t-1}{t+1}\ge
 \tanh\left(\frac{\alpha}{2}\log(1+2p/A_0)\right)
 \ge\alpha\frac{p}{A_0+p}.
\]
We would obtain
\begin{equation}\label{sg:eq:twoexclusion}
                       Q(p,\alpha)\le0 .
\end{equation}
But $Q(P,\alpha)>0$ by \eqref{sg:eq:cutlarge} and $Q$ increases
for $p\ge P$, since $4p-(1-A_0)>0$ and both fractions
increase. Thus $G(t_2)<0$ and ${\leftpre}=G(b)<0$.

Now suppose $A$ is given. Every point of $[0,1)$ follows the
decreasing branch of $F$ into $(1,\beta)$ with intermediate
points above $\beta$. This applies to the segment from
$[0,1)$ to $(1,Z)$ in our hypotheses. Its prefix ending
at the first visit to $(1,\beta)$ must have length $q$
and the signs of $C$. By Chapter~\ref{sg:sec:partner} this prefix ends above
$t_j^\ell$ and starts at a nonnegative point. Thus $G(t_j)>0$.
We cannot have $j=0$ since then $A$ would start at $G(1)=1$.
As $G(t_2)<0$, we conclude that $j=1$, so $A=C\overline C$.
\end{proof}

\section{The numerical consequence of the first visit}

When $A=C\overline C$, the estimate on $H_A$ will involve
two fractions. We prove separately the inequality we need
for their sum. This is where it is important to use
\eqref{sg:eq:firstexclude} even though we already know
$p<1/\sqrt2$.

\begin{lemma}[One visit]\label{sg:le:onevisit}
\lean{mapping/vendor/EntropyRealPowers/ComparisonOneVisit,mapping/vendor/EntropyRealPowers/ComparisonBounds}
Suppose $0<p<1$ satisfies \eqref{sg:eq:firstexclude}. For
$h_0\le h\le1$ set ${\cycscalar}=1-\delta h$ and $e_h=(1-h)/h$. Then
\begin{equation}\label{sg:eq:targeth}
 \frac1p+\frac{\alpha^2}2
 \left(\frac{1+\alpha e_h}{{\cycscalar}}+\frac{1-\alpha e_h}{{\cycscalar}+2p}\right)
 -\frac{1+\alpha}h\ge0.
\end{equation}
\end{lemma}

\begin{proof}
The left side increases with $h$. Both numerators are positive since $h\ge D$
and ${\cycscalar}$ decreases. The remaining terms in the derivative give
\[
 \frac1{h^2}\left(1+\alpha-\frac{\alpha^3}2
     \left(\frac1{\cycscalar}-\frac1{{\cycscalar}+2p}\right)\right)>0
\]
since ${\cycscalar}\ge\alpha$. Thus take $h=h_0$ in \eqref{sg:eq:targeth}.

Write $w=\alpha^2$ and $u=1-w$. Multiplying by $pA_0$,
using $A_0 M_0-w=M_0-1$ and collecting the two fractions,
we see that it suffices to prove
\[
 A_0\ge (M_0-1)p+
          \frac{w(1-\alpha e_{h_0})p^2}{A_0+2p}.
\]
The right side increases with $p$. We will bound both terms
at a single rational function $\rho$ which lies above every
$p$ allowed by \eqref{sg:eq:firstexclude}. More precisely we use
\[
        p<\rho:=\frac{8+9w}{14+10w},\qquad
        \alpha e_{h_0}\ge wu/4 .
\]
For the latter inequality, if $\alpha\le3/4$, then $h_0\le7/8$
by differentiation of $(1+\alpha)/(7/4+4\alpha^2/9)$.
Thus $\alpha e_{h_0}\ge\alpha/7\ge wu/4$, since
$\alpha(1-\alpha^2)\le 2/(3\sqrt3)<4/7$.
If $\alpha\ge3/4$, we have
$\alpha e_{h_0}=\alpha u/(1+\alpha)^2\ge wu/4$.

We explain how to check the choice of $\rho$. By
\eqref{sg:eq:firstexclude} it suffices to prove
\begin{align*}
 2\rho^2-(1-A_0)\rho-A_0+\frac{5u\rho}{16(A_0+2\rho)}&>0,\\
 A_0-(M_0-1)\rho-\frac{w(1-wu/4)\rho^2}{A_0+2\rho}&\ge0 .
\end{align*}
Indeed the first expression increases for $\rho\ge1/2$,
so the first inequality gives $p<\rho$. The second then gives
the desired estimate.

Put $B=8+9w$, $E=14+10w$, $L=M_0-1+w=M_0 A_0$ and
$N=LE+2M_0B$. Multiplying by $M_0E^2N$ and $M_0EN$,
respectively, gives the polynomials
\begin{align*}
 F_1&=(2M_0B^2-uBE-LE^2)N+\tfrac5{16}uM_0^2BE^2,\\
 F_2&=(LE-M_0(M_0-1)B)N-w(1-wu/4)M_0^2 B^2.
\end{align*}
For $0<w\le9/16$ substitute $M_0=7/4+4w/9$ and round each
coefficient down to an integer. This gives
\begin{align*}
 F_1&\ge153-238w-49w^2+776w^3+w^4(163-193w-56w^2),\\
 F_2/w&\ge74+84w-120w^2-223w^3-139w^4-35w^5-4w^6 .
\end{align*}
For example the first two coefficients of $F_1$ are $1225/8$
and $-15211/64$. At $9/16$ the two decreasing quadratics
in the first line have values $927/256$ and $1175/32$.
The second line is concave and positive at both endpoints.
For $9/16\le w\le1$ substitute $M_0=2$ to obtain
\begin{align*}
 F_1&=-432+201w+1745w^2+175w^3-1125w^4-100w^5,\\
 F_2&=(2+2w-w^2)(81w^3+125w^2-4w-46).
\end{align*}
Here $F_1''$ is negative and decreasing, and $F_1$ is positive at
both endpoints. The cubic in $F_2$ is increasing and its value
at $9/16$ is $23417/4096$. This proves the two inequalities.
\end{proof}

\section{End of the comparison}

\begin{proof}[Proof of Proposition~\ref{sg:pr:allcomparison}]
If $p\le1/M_0$, then $p\le1/(1+\alpha)$ and we use
Lemma~\ref{sg:le:smallp}. If $1/M_0<p\le P$, apply
Lemma~\ref{sg:le:medium}. We are left with $p>P$, $p>1/M_0$
and $H_C\ge h_0$.
By Lemma~\ref{sg:le:force} there is just one intermediate visit,
$A=C\overline C$, and $G(t_1)>0$. In particular the first
prefix is $C$ evaluated at $t_1^\ell$, so that
$H_1=1-\gamma t_1 k_G(t_1)$.

We first consider $H_C\ge1$. Put $u=t_1$, $w=u^\ell$ and
$a'=k_G(-1)\le k\le0$. Since $G(u)>0$ and $G(-1)=w$,
the lower chord estimate and \eqref{sg:eq:k} from $-1$ to $u$ give
\[
 \frac{|G'(-1)|}{w}\le\frac1{1+u}-a',\qquad
 H_1=1-\gamma u k_G(u)
 \le1-\frac{\gamma u a'}{1-(1+u)a'} .
\]
The second upper bound is positive. Substituting both in
the equality in \eqref{sg:eq:step} gives
\[
 H_A\le1+\frac{\alpha}{1+u}
  +a'\left(\gamma\left(1-\frac{\alpha u}{1+u}\right)-\alpha\right)
 \le1+\frac{\alpha}{1+u}
\]
since $\gamma(1-\alpha)-\alpha=\alpha$. Now $u\ge1+2\alpha p$
by \eqref{sg:eq:grow} and $p<1/\sqrt2$ by $G(u)>0$ and
\eqref{sg:eq:gap}. Thus $H_A<1+\alpha$ and
\[
 pH_A\le p+\frac{p\alpha}{2+2\alpha p}
 \le p+\frac p{2+2p}<1 .
\]

Suppose now $h_0\le h=H_C<1$.
Put ${\cycscalar}=1-\delta h$. By \eqref{sg:eq:grow},
\[
 t_1\ge 1+\frac{2\alpha p}{{\cycscalar}+\delta p}\ge1+\alpha,
\]
since ${\cycscalar}\le (1+\alpha^2)/2\le(1+\alpha)p$.
As the prefix has the signs of $C$, \eqref{sg:eq:k} gives
\[
 H_1\le1-\frac{(1-h)t_1}{1-k(t_1-1)}\le h-\alpha(1-h).
\]
The last bound is positive since $h\ge D$, and is at most one.
Use this constant bound in \eqref{sg:eq:step} at $t=1$,
with $L$ replaced by $1/(1+2k)=\alpha/{\cycscalar}$ by \eqref{sg:eq:dL}.
This gives
\begin{align}
 H_A&\le1+\frac{\alpha(1-h)}{\cycscalar}
      +\frac{\alpha^2 p}{{\cycscalar}({\cycscalar}+2p)}(h-\alpha(1-h))
 \nonumber\\
 &=1+\alpha-\frac{\alpha^2h}{{\cycscalar}}
         \left(1-\frac{p}{{\cycscalar}+2p}\left(1-\frac{\alpha(1-h)}h\right)\right).
 \label{sg:eq:onevisit}
\end{align}
This gives $H_A\le1+\alpha$. To compare with $h/p$,
subtract the last expression from $h/p$ and divide by $h$.
Using
\[
 \frac1{\cycscalar}\left(1-\frac p{{\cycscalar}+2p}(1-\alpha e_h)\right)
 =\frac12\left(\frac{1+\alpha e_h}{{\cycscalar}}
              +\frac{1-\alpha e_h}{{\cycscalar}+2p}\right)
\]
we obtain exactly the left side of \eqref{sg:eq:targeth}.
Lemma~\ref{sg:le:force} gives \eqref{sg:eq:firstexclude} since
$G(t_1)>0$. Hence Lemma~\ref{sg:le:onevisit} gives $pH_A\le h$.
\end{proof}


\roadstage{sg:part:cycles}{At the minimum of a negative cycle}{
\stab{
\isym{R}{\cyc}\isymdef{H R}{H_{\cyc}}\isymdef{P R}{P_{\cyc}}\isym{A}{A}\isym{C}{C}%
$\cyc,\ H_{\cyc},\ P_{\cyc}$&A negative cycle at the current period, its curvature and its inverse multiplier.\\
$A,\ C$&The prefix and the shorter cycle obtained by raising the terminal value.\\
}
The comparison already gives a nonnegative number at the
meeting. It may be zero. To carry the induction to the next
period we need a lower bound back at the original minimum,
in terms of the derivative there.

Our first task is to determine how a counterexample would
have to split. It would end in one negative turn. There could
still be many copies of the same prefix further down the
sequence of splittings. A distortion estimate on adjacent
intervals lets us handle them all together.}{
\routegraph{A positive suffix}{Transfer curvature down from the first meeting and use the order of the preimages.}
{A negative suffix}{Use both realizations of the prefix. Bound the displacement at one, measured in units of the derivative.}
{A repeated prefix}{The successive distortion factors are controlled by a single estimate on the union.}}

\chapter{A positive last part}\label{sg:sec:positive}
\chaptermark{A positive last part}
\stab{
\isym{R}{\cyc}\isym{m}{m}\isym{x}{x}\isym{A}{A}\isym{E}{E}\isym{C}{C}\isymdef{h x}{h(x)}\isym{D}{D}%
$\cyc,\ m,\ x$&The negative cycle under test, its period and its minimum in units of the meeting height.\\
$A,\ E,\ C$&The prefix, the suffix consisting of full turns, and the shorter cycle making those turns.\\
$h(x),\ D$&The curvature transported down from a zero at height one, and the coefficient in its linear lower bound.\\
}

We now prove Proposition~\ref{sg:pr:cyclestep}, the remaining step
in the induction of Chapter~\ref{sg:sec:induction}. Suppose (i)
and (ii) hold. Fix a negative cycle ${\cyc}$ of period $m$. For
$m=1$ this is precisely the third inequality of the starting condition, by Lemma~\ref{sg:base}. Let $m\ge2$ and apply
Lemma~\ref{sg:le:meeting} to the whole cycle ${\cyc}$ starting at
its minimum. In units of the first meeting we write
\[
              \cyc=AE,\qquad E=C^d,\qquad x=\min {\cyc}<1.
\]
Here $\cyc=AE$ is an equality of words. The points on the
original cycle and the points at the meeting need not coincide.
The terminal argument distinguishes them. In these units
$P_{\cyc}=P_{\cyc}(x)$ and $H_{\cyc}=H_{\cyc}(x)$ refer to the cycle, whereas
$P_{\cyc}(1)$ and $H_{\cyc}(1)$ refer to the meeting. For the shorter
cycle $C$ we have $P_C=P_C(1)$ and $H_C=H_C(1)$.

We have $g_A(1)<1$, $g_E(1)=1$ and $g_A(g_E(x))=x$.
The sign of $P_E$ is the same at both arguments. Since
$P_{\cyc}<0$ and $g_E(x)$ is a point of ${\cyc}$ distinct from its
minimum, we have two possibilities,
\[
\begin{array}{c|c|c|c}
 \text{sign of }P_E &\text{sign of }P_A &g_E(x)&
 \operatorname{sgn}(P_E H_A(1))\\ \hline
 +&-&x<g_E(x)<1&+\\
 -&+&1<g_E(x)&-
\end{array}
\]
In both lines we are looking at the same word at two
terminal points,
\[
 \begin{array}{ccccc}
 x &\xrightarrow{\ A\ }&g_E(x)&\xrightarrow{\ E\ }&x\\
 g_A(1)&\xrightarrow{\ A\ }&1&\xrightarrow{\ E\ }&1 .
 \end{array}
\]
All intermediate points of $A$ in the second display are
above one on both lines. This holds at the meeting, and
decreasing the endpoint of ${\cyc}$ from one to $x$ cannot cause
a crossing of one by the observation after Lemma~\ref{sg:le:meeting}.
To see the signs in the last column of the table, if $P_E>0$
use the prefix starting at $x$ as a witness for $A$ at one.
If $P_E<0$, we first apply (i) at $g_E(x)$ and then decrease
the terminal point of $A$ to one, as explained in
Chapter~\ref{sg:sec:record}.
For $P_E>0$ the main point is to compare two preimages of $x$.
For $P_E<0$ both the sign and the size of the difference of two
terms matter. We will first show that, if \eqref{sg:eq:fullbound}
fails, then $P_E<0$ and $d=1$.
We then compare the first meetings of $A$ and $C$. If the
comparison produces another copy of $A$, we repeat it with a
shorter cycle. The main estimate in this repetition will be
independent of the number of copies.

We prove \eqref{sg:eq:fullbound} when $P_E>0$. Put $v=g_E(x)$.
The signed inverse of $A$ is decreasing, and $g_A(v)=x<v$.
We now bound how far this inverse goes when we change the last sign.
We will see that $G_A(-x^\alpha)\le v$. This observation will
give an upper bound on $|P_A(v)|$.

\section{The effect of moving the terminal point down}

Write
\[
 \theta=\frac{1-\alpha}{1+\alpha},
 \qquad h(x)=\frac{1-x^\alpha}{1-\theta x^\alpha}\quad(0<x<1).
\]

\begin{lemma}[Transferring a lower bound]\label{sg:le:transfer}
\lean{mapping/vendor/EntropyRealPowers/PositiveTransfer}
If $H_W(1)\ge0$ on a branch defined between $x$ and $1$, then
\begin{equation}\label{sg:eq:transfer}
              H_W(x)\ge h(x)\ge D(1-x).
\end{equation}
Moreover $h$ decreases, and for $L=\log(1/x)$,
\begin{equation}\label{sg:eq:boundB}
 1-h(x)/D\le x\exp\left(-(1-\alpha^2)L^3/12\right).
\end{equation}
\end{lemma}

\begin{proof}
Put $Y=x^\alpha$ and $k=k_{G_W}$. By \eqref{sg:eq:jet} we have
$k(1)\le\signsigma$. Apply \eqref{sg:eq:k} from $Y$ to $1$ to get
\[
 \frac{k(Y)}{1-(1-Y)k(Y)}\le k(1)\le\signsigma,
 \qquad k(Y)\le\frac{\signsigma}{1+\signsigma(1-Y)}.
\]
Since $\gamma\signsigma=1$ and $\theta=\signsigma/(1+\signsigma)$,
\eqref{sg:eq:jet} gives
\[
 H_W(x)\ge 1-\frac{Y}{1+\signsigma(1-Y)}
           =\frac{1-Y}{1-\theta Y}=h(x).
\]
The decrease of $h$ follows by differentiation. To prove
the remaining bounds put
\[
 \mathfrak b(s)=1-h(e^{-s})/D
     =\frac{e^{-\alpha s}-\theta}{1-\theta e^{-\alpha s}} .
\]
If $\mathfrak b(L)\le0$ there is nothing to prove. Otherwise
$\mathfrak b(s)>0$ on $[0,L]$. Writing $z=e^{-\alpha s}$ we have
\[
 \begin{aligned}
 -\frac{d}{ds}\log \mathfrak b(s)
 &=\frac{\alpha z(1-\theta^2)}{(z-\theta)(1-\theta z)}\\
 &=\frac{1}{1-(\alpha^{-2}-1)\sinh^2(\alpha s/2)}
 \ge 1+(1-\alpha^2)s^2/4 .
 \end{aligned}
\]
Here $1/(1-u)\ge1+u$ for $0\le u<1$, and $\sinh t\ge t$
for $t\ge0$. Integrating from zero to $L$ proves
\eqref{sg:eq:boundB}, hence also the second inequality
in \eqref{sg:eq:transfer}.
\end{proof}

This explains the two terms in $h_0$. We will separate the
cases $L\le8/3$ and $L>8/3$. We want to use $H_{\cyc}<h_0$ to
rule out the second case as often as possible. Put
$h_*=h(e^{-8/3})$.
We have $h_0=D$ for $\alpha\ge3/4$ and $h_0\le h_*$ otherwise.
Indeed
\[
 h(e^{-L})=\frac{1+\alpha}{1+a_L},\qquad
 a_L=\alpha\coth(\alpha L/2)\le 2/L+\alpha^2 L/6 .
\]
The last bound follows from $\coth u\le 1/u+u/3$ for $u>0$.
To see this, differentiate $(1+u^2/3)\sinh u-u\cosh u$.
Its derivative is $u(u\cosh u-\sinh u)/3\ge0$.
Now take $L=8/3$.

\begin{bookfigure}
\begin{tikzpicture}[x=2.45cm,y=5.5cm]
  \fill[haze] (2.66667,.02) rectangle (5.23,.94);
  \draw[axisline,->] (0,0)--(5.49,0) node[right]{$L$};
  \draw[axisline,->] (0,0)--(0,1) node[left]{$1$};
  \foreach \i in {1,2,3,4,5}
    \draw[ink,thin] (\i,.025)--(\i,-.025) node[below] {$\i$};
  \draw[guide] (2.66667,0)--(2.66667,.95) node[above]{$8/3$};
  \draw[orchid,densely dashed] (0,.60654112983)--(5.23,.60654112983);
  \node[left,orchid] at (0,.60654112983){$h_0$};
  \draw[copper,line width=1.05pt,domain=0:5.23,samples=120]
    plot(\x,{.53125*(1-exp(-\x))});
  \draw[primary,domain=0:5.23,samples=120]
    plot(\x,{(1-exp(-\x/16))/(1-(15/17)*exp(-\x/16))});
  \node[hot] at (2.66667,.60654140795){};
  \node[anchor=west,sea] at (3.12,.85){$h(e^{-L})$};
  \node[anchor=west,copper] at (3.12,.4){$D(1-e^{-L})$};
  \node[txt] at (1.13,.83){Order $16$};
\end{tikzpicture}
\caption[Recovering curvature below the meeting]{At order
$16$ the rational estimate $h(e^{-L})$ and its simpler
lower bound have the same slope $D$ at $L=0$.
Only the former reaches the threshold $h_0$.
The value at $8/3$ lies just above it. The difference
is too small to resolve in this graph. Its sign follows
from the inequality for $\coth$.}
\label{fig:transfercurvature}
\end{bookfigure}

\section{The order of the two preimages}

Take $Y=x^\alpha$, $V=v^\alpha$. Suppose $P_E>0$.
Then $x<v<1$ by the least period of ${\cyc}$ and the increase
of $G_E$. All intermediate points of $A$ on the original
cycle exceed one, since they cannot cross one before the
meeting. Thus the original prefix is a witness for $A$
at the meeting, where $H_A(1)>0$ by (i).
Also $H_E(1)>0$ by (i) on $C$ and \eqref{sg:eq:turns}.
Put
\[
 H_1=H_A(v),\qquad H_2=H_E(x),\qquad d_0=P_E(x)x/v .
\]
By \eqref{sg:eq:transfer} and \eqref{sg:eq:split},
\begin{equation}\label{sg:eq:pieces}
 H_1\ge h(v),\qquad H_2\ge h(x),\qquad H_{\cyc}=H_2+d_0 H_1 .
\end{equation}
Here $d_0$ is the derivative of the inverse of $E$ in
logarithmic coordinates at $\log x$. In particular $d_0>0$.

\begin{lemma}[Order of the preimages]\label{sg:le:otherprefix}
\lean{mapping/vendor/EntropyRealPowers/PositiveOrder}
In the above situation $G_A$ extends to $[-1,V]$ and
\[
            G_A(-1)\le1,\qquad G_A(-Y)\le v .
\]
\end{lemma}

\begin{proof}
Note that $G_A$ extends to $-1$ with $G_A(-1)\le1$.
Indeed, for signed arguments of modulus less than one no
intermediate point or initial point can cross one, since
the orbit of one never goes below one.
Suppose $G_A(-Y)>v$. Since $G_A(V)=x<v$, there is a
$u\in(-Y,V)$ with $G_A(u)=v$. The corresponding segment
starts at $v$, ends at $|u|^\ell<v$ and has intermediate
points above one. As $x$ is the minimum of the orbit of $v$,
we have $|u|^\ell\ge x$, so $|u|\ge Y$. Since $u>-Y$, we
must have $u\ge Y$. Thus the segment uses the original last
sign of $A$ and has negative orientation.

This segment is a prefix of $E$ on the original cycle. Indeed,
if $|A|>|E|$, the point $x<1$ reached after $|E|$ steps from
$v$ would be intermediate. But every nonempty prefix of $E$
ending below one there has positive orientation. This holds for
$E$ itself. For a proper prefix write $E={\wordB}U$ temporarily, with
${\wordB}$ the prefix and $U$ the remaining word. Then $g_U(x)<1$ by
hypothesis and $g_U(1)\ge1$ since at the meeting all points
of $E$ are at least one. Thus $g_U$ is increasing. Since $E$
is positive so is ${\wordB}$, a contradiction. This proves $G_A(-Y)\le v$.
\end{proof}

\section{Bounds in terms of the two distances}

Let $s=\log(v/x)$, $t=\log(1/v)$ and $L=s+t=\log(1/x)$.
These are the two distances from $x$ to $v$ and from $v$ to
the meeting in logarithmic coordinates. Apply the lower
chord estimate from $Y$ to $1$ on $G_E$. Since $G_E(Y)=v$
and $G_E(1)=1$, it gives
\[
 G_E'(Y)\le(1-v)\left(\frac1{1-Y}-k_{G_E}(Y)\right).
\]
Substitute $\gamma Y k_{G_E}(Y)=1-H_2$ and
$d_0=\alpha YG_E'(Y)/v$. Using $a_L=\alpha(1+Y)/(1-Y)$ gives
\begin{equation}\label{sg:eq:dm}
 d_0\le \frac{1-v}v\left(
 \frac{\alpha Y}{1-Y}-\frac{\delta}{2}(1-H_2)\right)
 =\frac{e^t-1}2(a_L-1+\delta H_2).
\end{equation}
It will be convenient to write this as
\begin{equation}\label{sg:eq:Wpositive}
 \frac{H_2}{D d_0}\ge\frac{W}{e^t-1},\qquad
 W=\frac{2 H_2}{D(a_L-1+\delta H_2)} .
\end{equation}
In particular $a_L-1+\delta H_2>0$.
For the prefix we have, for $r=1$ and $r=Y$,
\begin{equation}\label{sg:eq:twoends}
 |P_A(v)|\le\frac{G_A(-r)-x}{v}
        \left(\frac{\alpha V}{V+r}+\frac\delta2(1-H_1)\right).
\end{equation}
Indeed apply the same tangent estimate at $V$ towards $-r$,
multiply by $\alpha V/v$ and use \eqref{sg:eq:jet}.

\begin{lemma}[The distance to the meeting]\label{sg:le:longpositive}
\lean{mapping/vendor/EntropyRealPowers/PositiveChord,mapping/vendor/EntropyRealPowers/PositiveLong}
If \eqref{sg:eq:fullbound} fails and $P_E>0$, then $L\le8/3$.
\end{lemma}
\begin{proof}
We only need the range $\ell\ge2$, so $\alpha\le1/2$.
If $L>8/3$, the monotonicity of $h$ and \eqref{sg:eq:pieces}
give
\[
   h_*=h(e^{-8/3})<h(x)\le H_2<H_{\cyc}< h_0\le h_*.
\]
Here the strict inequality between the two curvatures follows
from $d_0>0$ and $H_1>0$. This contradiction proves the bound.
\end{proof}

\begin{proposition}[Positive last part]\label{sg:pr:positive}
\lean{mapping/vendor/EntropyRealPowers/Positive}
Under (i), if $P_E>0$ at the first meeting of the negative\index[subject]{prefix!positive last part}
cycle ${\cyc}$ of period $m\ge2$, then \eqref{sg:eq:fullbound} holds.
\end{proposition}

\begin{proof}
Suppose \eqref{sg:eq:fullbound} fails. We have $L\le8/3$
by Lemma~\ref{sg:le:longpositive}. Take $r=Y$ in
\eqref{sg:eq:twoends} and use $G_A(-Y)\le v$ to get
\begin{align}
 |P_A(v)|
 &\le (1-e^{-s})\left(
 \frac{\alpha}{1+e^{-\alpha s}}+\frac{\delta}{2}(1-H_1)\right)
 \nonumber\\
 &=\frac{1-e^{-s}}2
       \left(1+\alpha\tanh(\alpha s/2)-\delta H_1\right).
 \label{sg:eq:betterA}
\end{align}
We have
$|P_{\cyc}|=e^s d_0|P_A(v)|$ and $H_{\cyc}=H_2+d_0 H_1$.
Divide $H_{\cyc}<(1+\alpha)|P_{\cyc}|$ by $D d_0$ and use
\eqref{sg:eq:betterA} to obtain
\[
 \frac{H_2}{D d_0}
 <(e^s-1)\left(1+\alpha\tanh(\alpha s/2)-\delta H_1\right)
       -H_1/D .
\]
Multiplying by $e^t-1$ and applying \eqref{sg:eq:Wpositive}
we obtain
\begin{equation}\label{sg:eq:mainplus}
 W+t^2<
 (e^s-1)(e^t-1)
 \left(1+\alpha\tanh(\alpha s/2)
             -\frac{1-\alpha^2}{2}(1-e^{-t})\right).
\end{equation}
Here we used $H_1\ge h(v)\ge D(1-e^{-t})$ and
$(e^t-1)(1-e^{-t})=2(\cosh t-1)\ge t^2$.

We finish by proving that this strict inequality cannot hold
on $s+t\le8/3$. First we will reduce it to a single line
$s+t=8/3$, then to an inequality for a quadratic polynomial.

\subsubsection*{Reduction to $L=8/3$}
Put $L_0=8/3$ and $w=\alpha^2$. We replace $W$ by a lower
bound $W_1(L)$ depending only on $L$ and the order. Indeed,
\begin{align*}
 \frac4W&=1-w+\frac{(1+\alpha)(a_L-1)}{H_2}\\
 &\le\frac4{W_1(L)}:=
 \begin{cases}
 a_L^2-w,& a_L\ge1,\\
 1-w+(a_L-1)(1+a_{L_0}),& a_L<1.
 \end{cases}
\end{align*}
For $a_L\ge1$ we used $H_2\ge h(x)$. For $a_L<1$,
$H_{\cyc}>h(x)>D$ implies $h_0>D$, so that $H_2<h_0\le h_*$.
The second expression on the right is
$a_L^2-w+(1-a_L)(a_L-a_{L_0})\ge a_L^2-w>0$. Thus, using
$-a_L'=(a_L^2-w)/2$, we get
\[
 \frac{d}{dL}\log W_1(L)
 \le\begin{cases}a_L,&a_L>1,\\(1+a_{L_0})/2,&a_L<1.\end{cases}
\]

We have now eliminated $H_2$. In the resulting numerical
inequality, exchanging $s$ and $t$ if $s<t$ increases the
right side of \eqref{sg:eq:mainplus} and decreases $W_1(L)+t^2$.
Thus we can take $s\ge t$. Write
\[
       \xi=(s-t)/L,\qquad s=L(1+\xi)/2,\qquad t=L(1-\xi)/2.
\]
Here $0\le \xi<1$ measures the relative difference of the two
lengths.

Fix $\xi$ and increase $L$ to $L_0$. We claim the ratio of
the right side of \eqref{sg:eq:mainplus} to $W_1(L)+t^2$ is
nondecreasing. Indeed, since $ds/dL=s/L$ and $dt/dL=t/L$,
\[
 \frac{d}{dL}\log\big((e^s-1)(e^t-1)\big)
 =\frac12+\frac{s\coth(s/2)+t\coth(t/2)}{2L}
 \ge\frac12+\frac2L .
\]
The factor in parentheses in \eqref{sg:eq:mainplus} is at least
$e^{-t}$ and its derivative is at least $-(1-w)e^{-t}/4$
since $t/L\le1/2$. The logarithmic derivative of the whole
numerator is therefore at least
\[
 \frac12+\frac2L-\frac{1-w}4\ge\max\{1,a_L\},
\]
where we used $a_L\le 2/L+wL/6$ and $L\le8/3$.
This bounds $(\log W_1)'$ from above since $a_{L_0}\le a_L$.
It also bounds $(\log t^2)'=2/L$ from above. The logarithmic
derivative of the sum is a weighted average of these two
derivatives. This proves the claim on each side of $a_L=1$,
and $W_1$ is continuous there.

\subsubsection*{A quadratic inequality on the last line}
At $L=L_0$ we have
$W_1(L_0)=(2\sinh(\alpha L_0/2)/\alpha)^2$ and
\begin{align*}
 \frac{(e^s-1)(e^t-1)}{L^2}
 &=\frac{(e^{L/2}-1)^2-2e^{L/2}(\cosh(L\xi/2)-1)}{L^2}\\
 &\le\frac{(e^{L/2}-1)^2}{L^2}-\frac{e^{L/2}}4 \xi^2 .
\end{align*}
We have $t\ge1-\xi$, hence $1-e^{-t}\ge(5/8)(1-\xi)$ by concavity.
The positive term with $\tanh$ is at most
$\alpha\tanh(2\alpha(1+\xi)/3)$. By the tangent at $2\alpha/3$
this is bounded above by
\[
 \frac{2w}3-\frac{2w^2}{27}
 +\frac{2w}3\left(1-\frac{4w}{13}\right)\xi .
\]
Indeed $\tanh u\le u-u^3/4$ for $0\le u\le2/3$.
To see this, integrate $(\tanh u)'=1-\tanh^2u$ first
using $\tanh u\le u$, then $\tanh u\ge u-u^3/3$. This gives
$\tanh u\le u-u^3/3+2u^5/15$ on this interval.
For the slope use $1/\cosh^2 u\le1/(1+u^2)$.
Thus the parentheses in \eqref{sg:eq:mainplus} are bounded by
\[
 A(w)+\frac{47}{100}\xi,\qquad
 A(w)=\frac{11}{16}+\frac{47}{48}w-\frac{2}{27}w^2 ,
\]
since $5/16+17w/48-8w^2/39<47/100$ by completing the square.

The exponential bounds $3.76<e^{4/3}<3.795$ and
$8/3<e<49/18$ used here follow by summing the exponential
series through degree seven and bounding the tail from
degree eight by a geometric series of ratio $4/27$.
At $L=L_0$ the product of exponentials divided by $L^2$
is therefore at most $1.1-0.94\xi^2$. The series for $\cosh$
gives $W_1(L_0)/L_0^2\ge1+16w/27+0.14w^2$.
The reduction above now gives
\[
 1+\frac{16}{27}w+0.14w^2+\frac{(1-\xi)^2}{4}
 <(1.1-0.94\xi^2)(A(w)+0.47\xi).
\]
Subtract the right side and drop the positive cubic term.
The difference is at least
\[
 \left(1.25+\frac{16}{27}w+0.14w^2-1.1 A(w)\right)
 -1.017\xi+(0.25+0.94 A(w))\xi^2 .
\]
The constant coefficient decreases and the quadratic
coefficient increases on $[0,1]$. On $[0,1/2]$ these
coefficients exceed $0.30$ and $0.89$, respectively.
On $[1/2,1]$ they exceed $0.23$ and $1.30$.
Both lower quadratics have negative discriminant and
positive leading coefficient, a contradiction.
\end{proof}


\chapter{A positive prefix}\label{sg:sec:record}
\chaptermark{A positive prefix}
\stab{
\isym{A}{A}\isym{C}{C}\isym{x}{x}\isym{p}{p}\isym{Z L}{\leftpre}\isym{beta}{\beta}\isym{Y}{Y}\isymdef{G}{\mathcal G}%
$A,\ C,\ x$&The positive prefix, the shorter negative cycle, and the minimum of $\cyc$ in units of its meeting.\\
$p,\ \leftpre,\ \beta$&The modulus of the inverse multiplier of $C$ and the two endpoints of its return interval.\\
$Y,\ \mathcal G$&The signed argument $x^\alpha$ and the signed inverse of $\cyc$.\\
}

Suppose, for the rest of the proof of Proposition~\ref{sg:pr:cyclestep},
that the bound \eqref{sg:eq:fullbound} fails at ${\cyc}$. Thus
\[
            H_{\cyc}<h_0,\qquad H_{\cyc}<(1+\alpha)|P_{\cyc}| .
\]
We will prove that the inverse of its prefix $A$ sends zero
to a negative point. This will allow us to compare the inverse
with the diagonal. We will also estimate how far below one
it starts at the meeting.

\section{What we know about the shorter cycle}

By Proposition~\ref{sg:pr:positive} the decomposition at the meeting
is $\cyc=AE$ with $P_E<0$. Thus $E=C^d$ for a negative cycle
$C$ and an odd $d$, and $A$ is positive. In units of the
meeting, write $Y=x^\alpha$ and $v=G_E(Y)$. For this cycle $C$
we use the notation from Chapter~\ref{sg:sec:partner},
\[
 G=G_C,\quad p=-P_C,\quad Z=G(-1),\quad
 \beta=b^\ell=G(-b),\qquad {\leftpre}=G(b).
\]
Since $d$ is odd, $1<v<Z$ as in Lemma~\ref{sg:le:signstep}.
Indeed for $d=1$ this follows from $0<Y<1$. For $d>1$
the increasing inverse of the last $d-1$ turns takes $x$
to a point in $(0,1)$, to which we apply the decreasing
inverse of the first turn.
The original prefix takes $x$ to $v$ with all intermediate
points above one. Lemma~\ref{sg:le:space} gives
\[
                  0<x<{\leftpre},\qquad G_A(b)\le {\leftpre}.
\]
It also gives that the intermediate points exceed $v$.
So (i) applied with the segment itself as witness gives
$H_A(v)>0$, and by \eqref{sg:eq:dec}, $H_A(1)>0$.

Since $C$ has period less than $m$, (ii) gives
\eqref{sg:eq:fullbound} for $C$. We can apply
Proposition~\ref{sg:pr:allcomparison}, using the original prefix
as the second segment. In addition $p<\max\{1/M_0,P\}$.
Otherwise $H_C\ge h_0$ and Lemma~\ref{sg:le:force} would give
${\leftpre}<0$. As $1/M_0\le4/7$ and $P<4/7\le h_0$, we have
\begin{equation}\label{sg:eq:indhyp}
 p<4/7,\qquad H_C\ge p,\qquad 0<H_A(1)\le1+\alpha,
 \qquad H_C\ge p H_A(1).
\end{equation}

\section{Two bounds on the inverse multiplier}

The first estimate uses the interval available for the whole
inverse. The second uses the derivative of the prefix at the
meeting. Write $\mathcal G=G_{\cyc}$ in the units of $C$.

Since ${\leftpre}>x>0$, the decreasing inverse $y\mapsto G(y^\alpha)$
takes $[{\leftpre},\beta]$ into itself. Indeed its image lies in
$[G(b),G(0)]\subset[{\leftpre},\beta]$. The signed inverse $G_E$ is
obtained by applying $G$ once and this ordinary inverse $d-1$
times. Thus $G_E$ extends to $[-b,b]$. Since $d$ is odd,
$G_E$ is decreasing, so $v=G_E(Y)<G_E(-b)\le\beta$. The
positive prefix has $G_A$ increasing up to $b$ by
Lemma~\ref{sg:le:space}. It follows that
\[
 \mathcal G(-b)=G_A(G_E(-b)^\alpha)\le {\leftpre} .
\]
The tangent of $\mathcal G$ from $Y$ towards $-b$ gives
\begin{equation}\label{sg:eq:whole}
 |P_{\cyc}|\le \frac{{\leftpre}-x}{x}
        \left(\frac{\alpha Y}{b+Y}+\frac\delta2(1-H_{\cyc})\right).
\end{equation}
Indeed $\mathcal G(Y)=x$ and
$|P_{\cyc}|=\alpha Y|\mathcal G'(Y)|/x$.
The tangent from $Y$ towards one gives a different bound.
By \eqref{sg:eq:jet} we have
$k_{\mathcal G}(Y)=\signsigma(1-H_{\cyc})/Y>0$. At the meeting
$g_E(1)=1$, hence $\alpha|\mathcal G'(1)|=p^d P_A(1)$.
Since $\alpha|\mathcal G'(Y)|=x^\delta |P_{\cyc}|$,
\eqref{sg:eq:der} gives
\begin{equation}\label{sg:eq:meetder}
 x^\delta |P_{\cyc}|\le p^d P_A(1) D_Y^2,\qquad
 D_Y=1-\signsigma(1-H_{\cyc})\frac{1-Y}{Y}\in(0,1).
\end{equation}
The derivative on the right is taken at the meeting,
where the prefix can start at a negative point.

By \eqref{sg:eq:indhyp} and \eqref{sg:eq:comp}, the whole word at
the meeting has $H_{\cyc}(1)\ge0$. Thus
\begin{equation}\label{sg:eq:hR}
           H_{\cyc}=H_{\cyc}(x)\ge h(x)\ge D(1-x)
\end{equation}
by Lemma~\ref{sg:le:transfer}, so that
\[
 |P_{\cyc}|>\frac{H_{\cyc}}{1+\alpha}\ge
 \frac{h(x)}{1+\alpha}\ge\frac{1-x}{2}.
\]
Using $H_{\cyc}\ge h(x)$ also on the right of \eqref{sg:eq:whole}
and simplifying yields
\begin{equation}\label{sg:eq:needed}
 {\leftpre}-x> \frac{x(1-Y)}{\alpha Y}
       \frac{b+Y}{(1+\alpha)(1+\theta b)} .
\end{equation}
Indeed the factor in parentheses in \eqref{sg:eq:whole} is
at most $\alpha Y(1+\theta b)/((b+Y)(1-\theta Y))$.
We will combine \eqref{sg:eq:needed} with \eqref{sg:eq:meetder}.

\begin{proposition}[Position and derivative of the prefix]\label{sg:pr:central}
\lean{mapping/vendor/EntropyRealPowers/PrefixPosition}
If the negative cycle ${\cyc}$ of period $m$ fails\index[subject]{prefix!position and derivative}
\eqref{sg:eq:fullbound}, its positive prefix at the first
meeting satisfies
\begin{equation}\label{sg:eq:strong}
 \lambda:=P_A(1)>x,\quad G_A(0)<0,\quad
 1-G_A(1)\ge\frac{2p\lambda}{1-\delta H_C+\delta pH_A(1)}
             \ge2p\lambda .
\end{equation}
\end{proposition}

\begin{proof}
We first bound $p$ from above using the position of ${\leftpre}$.
Put $Y=x^\alpha$ and $L=\log(1/x)$. The function
$(b+Y)/(1+\theta b)$ increases with $b$ since $\theta Y<1$.
Thus the last factor in \eqref{sg:eq:needed} is at least its
value $(1+Y)/2$ at $b=1$. Using
$(1-Y^2)/(2Y)=\sinh(\alpha L)$ and \eqref{sg:eq:gap} gives
\begin{align}
 \frac{2p^2}{1-\delta H_C(1-p)}
 &\le 1-{\leftpre} <1-x-x\,\frac{\sinh(\alpha L)}{\alpha}
 \nonumber\\
 &\le1-(1+L)e^{-L}
 \le \frac{2L^2}{4+2L+L^2}.
 \label{sg:eq:quadratic}
\end{align}
For the last inequality multiply by $(4+2L+L^2)e^L$.
In the series for $(4+2L-L^2)e^L$ the coefficients of
$L^j/j!$ are $4+3j-j^2$. These are nonpositive for $j\ge4$,
and the first four terms are bounded above by
$(1+L)(4+2L+L^2)$.

We prove $\lambda>x$ by comparing two bounds for $1/p$.
If $\lambda\le x$, then \eqref{sg:eq:meetder} gives
$x^\delta |P_{\cyc}|<p x$ since $D_Y<1$ and $p^d\le p$.
Combining this with $|P_{\cyc}|>h(x)/(1+\alpha)$ gives
\[
 p>\frac{1-Y}{Y(1+\alpha-\delta Y)},\qquad
 u:=\frac1p<
 \frac{2\alpha}{e^{\alpha L}-1}+\delta e^{-\alpha L}
 \le \frac2L+\delta .
\]
Put $U=1+2/L$. Take reciprocals in \eqref{sg:eq:quadratic}
and multiply by two. Using $U^2-U+1=1+2/L+4/L^2$ gives
\begin{equation}\label{sg:eq:reciprocal}
 U^2-U+1 < u^2-\delta H_C u(u-1).
\end{equation}
But $U-u\ge\alpha$ and $H_C\ge p=1/u$. Consequently
\[
 u^2-\delta H_C u(u-1)\le u(u-\delta)+\delta
               \le U(U-1)+1,
\]
since $0<u-\delta\le U-1$ and $u<U$. This contradicts
\eqref{sg:eq:reciprocal} and proves $\lambda>x$.

Suppose $G_A(0)\ge0$. Since $G_A(1)<G_A(v^\alpha)=x$,
$H_A(1)>0$ and $\lambda>x$, the tangent from one to zero gives
\[
 x>G_A(1)-G_A(0)\ge
 \frac{\lambda}{\alpha+(\delta/2)(1-H_A(1))}
 \ge \frac{\lambda}{D}>x .
\]

Thus $G_A(0)<0$.

The tangent from $1$ to $b$ on $G_A$ gives a particularly
simple inequality because $pH_A(1)\le H_C$ in
\eqref{sg:eq:indhyp}. Indeed by \eqref{sg:eq:grow},
\[
 \frac{\alpha}{b-1}+\frac\delta2(H_A(1)-1)
 \le \frac{1-\delta H_C+\delta p H_A(1)}{2p}
 \le\frac1{2p}.
\]
By \eqref{sg:eq:chord}, $G_A(b)-G_A(1)$ is at least $\lambda$
divided by the left side. Now $G_A(b)\le {\leftpre}<1$ by
\eqref{sg:eq:space}, which finishes the proof.
\end{proof}


\chapter{The displacement at the first meeting}\label{sg:sec:first}
\chaptermark{Displacement at a first meeting}
\stab{
\isym{xi}{\xi}\isym{lambda}{\lambda}\isymdef{s 0}{s_0}\isym{m 1}{m_1}\isymdef{tau 0}{\tau_0}\isymdef{A u}{A_u}\isymdef{B u}{B_u}\isymdef{W u}{W_u}\isymdef{T}{\signcap}%
$\xi,\ \lambda$&The initial point $g_A(1)$ at the meeting and its derivative $g_A'(1)$.\\
$s_0,\ m_1,\ \tau_0$&The displacement $1-\xi$, the absolute derivative of the whole inverse at the meeting and their ratio.\\
$A_u,\ B_u,\ W_u$&Hyperbolic functions of the half logarithmic length $u$, and their sum.\\
$\signcap$&An order-dependent bound for the ratio of displacement to derivative.\\
}

To compare $A$ and $C$ it is convenient to express the distance
between their inverse images of one in units of the derivative
of the whole inverse. We will show that this quotient is less
than $5.48$. In particular ${\cyc}$ ends with just one turn around
$C$. We keep track of two improvements of this bound, one
depending on the order and one on the logarithmic derivative.
They will be needed when the same prefix occurs several times.

We keep the hypotheses of Chapter~\ref{sg:sec:record}, in particular
$H_{\cyc}<h_0$ and $H_{\cyc}<(1+\alpha)|P_{\cyc}|$. Write $n$ for the odd
number of turns at the meeting, so $\cyc=AC^n$ as words. With
$g=g_A$ define
\[
 \xi=g(1),\quad \lambda=g'(1),\quad s_0=1-\xi,\quad
 m_1=|g_{\cyc}'(1)|=p^n\lambda,\qquad \tau_0=\frac{s_0}{m_1}.
\]
The points $1$ and $\xi$ are the starting points of the cycle
$C$ and the prefix $A$ at the meeting. The number $s_0$ is
their distance in these units. The equality for $m_1$ follows
from the chain rule since each turn fixes one and has inverse
derivative $-p$ there. We allow $\xi$ to be negative. We have
\begin{equation}\label{sg:eq:firstdata}
 G_A(0)<0,\qquad \tau_0\ge 2p^{1-n},\qquad
 a_1:=1-\delta H_A(1)\in[\alpha^2,1).
\end{equation}
Indeed the first two assertions follow from \eqref{sg:eq:strong}.
The bounds on $a_1$ are equivalent to the bounds on $H_A(1)$
in \eqref{sg:eq:indhyp}.

\section{Tangents at two terminal points}\index[subject]{first meeting!displacement}

We express the tangent estimates for a signed inverse in terms
of the ordinary inverse $\mathfrak f$. For $0<y$ in its domain, the quantity
that will enter the estimates is
\[
 \frac{d}{d\log y}\log\big(y|{\mathfrak f}'(y)|\big)
       =1+y\frac{{\mathfrak f}''(y)}{{\mathfrak f}'(y)}=1-\delta H(y).
\]
We compare it at $1$ and $e^{2u}$. The notation below lets us
use addition formulas when we repeat this comparison.

Write
\[
 w=\alpha^2,\qquad A_u=\cosh(\alpha u),\qquad
 B_u=\frac{\sinh(\alpha u)}{\alpha},\qquad W_u=A_u+B_u .
\]
For $u\ge0$ put
\[
 \rho(u)=\frac{W_u'}{W_u}=\frac{A_u+wB_u}{A_u+B_u},
 \qquad E(u)=e^{-u}W_u .
\]
Then $\rho$ decreases from one to $\alpha$ since
$\rho'=w-\rho^2=-(1-w)/W_u^2$. In particular $E(u)\le1$.

We now use $E(u)$ only for this function, writing the last
part of a word explicitly as a power of a cycle. In the next
lemma $c$ and $T$ are scalar quantities local to the estimate.

\begin{lemma}[Tangent estimates in logarithmic coordinates]\label{sg:le:twotan}
\lean{mapping/vendor/EntropyRealPowers/LogTangent}
Let $Y=e^{2u}>1$ and let $\mathfrak f$ be an ordinary inverse on
$[1,Y]$. If $c=1+{\mathfrak f}''(1)/{\mathfrak f}'(1)$ and $T=A_u-c B_u$, then
$T>0$ and
\begin{equation}\label{sg:eq:twotan}
 Y|{\mathfrak f}'(Y)|\ge\frac{|{\mathfrak f}'(1)|}{T^2},\qquad
 \frac{2B_u |{\mathfrak f}'(1)|}{T}\le |\mathfrak f(Y)-\mathfrak f(1)|
 \le 2B_u\sqrt{|{\mathfrak f}'(1)|Y|{\mathfrak f}'(Y)|}.
\end{equation}
\begin{equation}\label{sg:eq:twoc}
 1+Y\frac{{\mathfrak f}''(Y)}{{\mathfrak f}'(Y)}\ge\frac{cA_u-wB_u}{A_u-c B_u}.
\end{equation}
Suppose also that the signed inverse is defined down to
$-Y^\alpha$ and that the word with the last sign changed
has nonnegative $H$ at $Y$. Then
\begin{equation}\label{sg:eq:oppositetan}
 c\ge\alpha\frac{(1+\alpha)Y^\alpha-\delta}
                      {(1+\alpha)Y^\alpha+\delta}
   =w\frac{A_u+B_u}{A_u+wB_u},\qquad T\le\frac1{A_u+wB_u} .
\end{equation}
\end{lemma}

\begin{proof}
Let $G$ be the signed inverse for $\mathfrak f$. The estimates
\eqref{sg:eq:twotan} follow from
\eqref{sg:eq:der} and \eqref{sg:eq:chord} at $1,Y^\alpha$,
since $k_G(1)=(c-\alpha)/(2\alpha)$ and
$1-k_G(1)(Y^\alpha-1)=e^{\alpha u}T$.
Indeed $Y|{\mathfrak f}'(Y)|=\alpha Y^\alpha|G'(Y^\alpha)|$ and
$Y^\alpha-1=2\alpha e^{\alpha u}B_u$. For \eqref{sg:eq:twoc},
use \eqref{sg:eq:k} to obtain
\begin{align*}
 1+Y {\mathfrak f}''(Y)/{\mathfrak f}'(Y)
 &=\alpha+2\alpha Y^\alpha k_G(Y^\alpha)\\
 &\ge\alpha+e^{\alpha u}(c-\alpha)/T
   =(cA_u-wB_u)/T .
\end{align*}
Finally \eqref{sg:eq:jet} gives $k_G(-Y^\alpha)\ge-\signsigma/Y^\alpha$
under the last hypothesis. Thus $k_G(1)\ge
-\signsigma/(Y^\alpha+\signsigma(1+Y^\alpha))$ by \eqref{sg:eq:k}.
Substitute into $c=\alpha+2\alpha k_G(1)$ and use
$A_u^2-wB_u^2=1$ to get \eqref{sg:eq:oppositetan}.
\end{proof}

\section{A factor that is preserved in the comparison}

We next locate the point where the transferred bound $h(x)$
reaches the threshold $h_0$. We use the following constants
throughout the rest of the proof. In particular $d_0$ and $L_0$
will now denote constants depending only on the critical order.
\begin{equation}\label{sg:eq:orderconstants}
 \begin{gathered}
 d_0=\frac{1+\alpha}{h_0}-1=\min\{1,3/4+4w/9\},\\
 L_0=\frac1\alpha\log\frac{d_0+\alpha}{d_0-\alpha},\quad
 \rho_*=1-\delta h_0=\frac{d_0+w}{1+d_0},\quad
 \kappa=\frac1{\rho_*+\sqrt{\rho_*^2-w}} .
 \end{gathered}
\end{equation}
Here $d_0>\alpha$ because $\alpha<1$ and
$3/4+4\alpha^2/9-\alpha>0$. Also
$\rho_*^2-w=(1-w)(d_0^2-w)/(1+d_0)^2>0$.
Solving $\alpha\coth(\alpha L_0/2)=d_0$ gives exactly the
displayed $L_0$. Therefore
\[
 \frac{A_{L_0/2}}{B_{L_0/2}}=d_0,\quad
 \rho(L_0/2)=\frac{d_0+w}{d_0+1}=\rho_*,
 \quad h(e^{-L_0})=\frac{1+\alpha}{1+d_0}=h_0 .
\]
Put
\[
 \mathcal M_0=e^{-L_0}\frac{1+d_0}{d_0^2-w},\qquad
 \Omega=\frac{1-e^{-L_0}}{\mathcal M_0}+\frac{2}{1+d_0}.
\]

The estimate $\tau_0\le\Omega$ would suffice for the first
meeting alone. For the next ones we must retain $E(v_0)^2$,
where $v_0$ also controls the logarithmic derivative of the
whole inverse at the meeting.

\begin{lemma}[First displacement]\label{sg:le:firstdisplacement}
\lean{mapping/vendor/EntropyRealPowers/FirstDisplacement,mapping/vendor/EntropyRealPowers/FirstCycle}
With $\cyc=AC^n$ as above, we have $x>e^{-L_0}$ and there
is $v_0\in[0,L_0/2]$ such that
\begin{equation}\label{sg:eq:commonstart}
 D_*:=1-\delta H_{\cyc}(1)\ge\rho(v_0),\qquad
 \frac{x-\xi}{m_1}\le\kappa,\qquad
 \tau_0\le\Omega E(v_0)^2 .
\end{equation}
\end{lemma}

\begin{proof}
We have $h(x)\le H_{\cyc}(x)<h_0$ by \eqref{sg:eq:hR}, so $x>e^{-L_0}$.
Let $l=\frac12\log(1/x)$ and write
\[
 d=1-\delta H_{\cyc}(x)=\rho(u),\qquad 0<u<L_0/2.
\]
Such a $u$ exists and is unique since $\rho$ decreases from
$1$ to $\rho_*$ on $[0,L_0/2]$ and $0<H_{\cyc}(x)<h_0$.
We apply Lemma~\ref{sg:le:twotan} in units of $x$. In that lemma
take $\mathfrak f(z)=g_{\cyc}(xz)/x$ and $Y=1/x=e^{2l}$. The endpoint data
are
\[
 \begin{array}{c|cc}
 z & 1 & Y\\ \hline
 \mathfrak f(z)&1&\xi/x\\
 z|{\mathfrak f}'(z)|& |P_{\cyc}| &m_1/x\\
 1+z{\mathfrak f}''(z)/{\mathfrak f}'(z)& d & D_* .
 \end{array}
\]
Here $|P_{\cyc}|>H_{\cyc}(x)/(1+\alpha)=(1-d)/(1-w)$ by the assumed
failure of \eqref{sg:eq:fullbound}. With $C_l=A_l-dB_l$ we obtain
\begin{equation}\label{sg:eq:firsttwo}
 \frac{m_1}{x}\ge\frac{1-d}{(1-w)C_l^2},\qquad
 \frac{x-\xi}{m_1}\le2B_l C_l,\qquad
 1\ge D_*\ge\frac{dA_l-wB_l}{C_l}.
\end{equation}
For the middle inequality combine the upper chord and the
derivative bound in \eqref{sg:eq:twotan},
\[
 \frac{x-\xi}{x}\le 2B_l\sqrt{|P_{\cyc}|\,m_1/x}
                  \le 2B_l C_l\,m_1/x.
\]
The upper bound $D_*\le1$ follows
from $H_C\ge pH_A(1)$ and \eqref{sg:eq:comp}.
Also $2B_l C_l\le2B_l(A_l-\rho_* B_l)\le\kappa$.
Indeed, write $b'=B_l/A_l$ and divide the last inequality
by $A_l^2$. Using $A_l^2-wB_l^2=1$ gives the equivalent
inequality
\[
 \kappa-2b'+(2\rho_*-\kappa w)(b')^2
 =(\kappa-b')^2/\kappa\ge0,
\]
since $\kappa(2\rho_*-\kappa w)=1$.

We now choose the number $v_0$ in the statement. By the
addition formulas and $d=W_u'/W_u$,
\[
 C_l=A_l-dB_l=\frac{W_{u-l}}{W_u}>0,\qquad
 dA_l-wB_l=\frac{W_{u-l}'}{W_u}.
\]
Thus, with $v_0=u-l$, the last bound of \eqref{sg:eq:firsttwo}
reads $1\ge D_*\ge W_{v_0}'/W_{v_0}$. Since $W_{v_0}>0$ and
$W_t-W_t'=(1-w)B_t$, we have $B_{v_0}\ge0$. Consequently
$0\le v_0\le u<L_0/2$ and $D_*\ge\rho(v_0)$.
We now estimate $\tau_0=(1-x)/m_1+(x-\xi)/m_1$.
As $(1-d)/(1-w)=B_u/W_u$, \eqref{sg:eq:firsttwo} gives
\[
 \tau_0\le (e^{2l}-1)\frac{W_{v_0}^2}{B_u W_u}
              +2 B_l\frac{W_{v_0}}{W_u} .
\]
Dividing by $E(v_0)^2$ and using $l=u-v_0$ we get
\[
 \frac{\tau_0}{E(v_0)^2}
 \le \frac{e^{2u}+e^{2v_0}(2 B_u B_{u-v_0}/W_{v_0}-1)}{B_u W_u}.
\]

For fixed $u$ the right side is largest at $v_0=0$.
To see this put $b(t)=B_{u-t}/W_t$. Then
$b'(t)=-W_u/W_t^2$ and
\[
 (2b+b')'(t)=2(1-\rho(t))b'(t)\le0 .
\]
The derivative of $e^{2t}(2B_u b(t)-1)$ has the sign of
$B_u(2b(t)+b'(t))-1$. At zero this is
$B_u(B_u-A_u)-1<0$, since
\[
 B_u(B_u-A_u)\le\frac{1-d_0}{d_0^2-w}<1 .
\]
Indeed $A_u/B_u\ge d_0$, $B_u^2\le1/(d_0^2-w)$ and
$d_0^2-w>1-d_0$. For the last inequality the difference
is $(256w^2+144w+405)/1296$ when $w\le9/16$ and $1-w$
otherwise. Consequently
\[
 \frac{\tau_0}{E(v_0)^2}
 \le\frac{e^{2u}-1}{B_u W_u}+\frac{2B_u}{W_u}\le\Omega.
\]
Both terms increase up to $u=L_0/2$, where the sum is
$\Omega$. Indeed $B_u/W_u$ increases and the logarithmic
derivative of $B_u W_u$ is
$\alpha\coth(\alpha u)+\rho(u)\le\coth u+1$, the logarithmic
derivative of $e^{2u}-1$. Here $t\coth t$ increases for
$t>0$ since $\sinh(2t)>2t$.
\end{proof}

\section{Dependence on the critical order}

We give bounds on $\Omega$ and $\kappa$ that we will use
to compare the two branches. Define
\begin{equation}\label{sg:eq:ceiling}
 \signcap=
 \begin{cases}
 \exp(1.696-0.675w),&w\le9/16,\\
 \exp(1.475-0.28w),&w>9/16 .
 \end{cases}
\end{equation}

\begin{lemma}[Bounds depending on the order]\label{sg:le:ordertau}
\lean{mapping/vendor/EntropyRealPowers/OrderBounds}
We have $\kappa\le7/6$ and $3<\signcap<5.48$, with
$\Omega\le\signcap$. For $w\le9/16$ we have
\begin{equation}\label{sg:eq:ceiling2}
 \log\left(\frac{0.931\signcap}{\signcap-\kappa}\right)
 \le0.17+0.14w .
\end{equation}
For $w>9/16$ we have $\kappa=1$ and $\signcap<3.74$.
\end{lemma}

\begin{proof}
The bounds on $\signcap$ follow from its definition.
For instance $e^{1.696}<5.48$ and $e^{1.475-0.28(9/16)}<3.74$,
using \eqref{sg:eq:logseries}.

\subsubsection*{The range $w\le9/16$}
Write $u=16w/27\le1/3$. Then
\[
 \begin{gathered}
 d_0=\frac34(1+u),\quad d_0^2-w=\frac9{16}(1-u+u^2),\\
 \mathcal M_0=\frac{28 e^{-L_0}}9\frac{1+3u/7}{1-u+u^2},\qquad
 \kappa\le\frac{7}{6+3u}.
 \end{gathered}
\]
For the last inequality write $B=(6+3u)/7$. We have
\[
 2\rho_*-B-\frac{w}{B}
 =\frac{3u(1-3u)(16u+11)}{112(u+2)(3u+7)}\ge0 .
\]
Hence $(B-\rho_*)^2\le\rho_*^2-w$ and $B\le1/\kappa$.

To estimate $L_0$, differentiate $\alpha L_0$ with respect
to $\alpha$, recalling $u=16\alpha^2/27$. We get
$(8/3)(1-u)/(1-u+u^2)$. Integrate from $0$ to $\alpha$
and divide by $\alpha$. With the integration variable written
as $\alpha y$, the corresponding value of $u$ is $u y^2$.
Subtracting from $8/3$ gives
\[
 D_0:=\frac83-L_0
 =\frac83\int_0^1\frac{u^2 y^4}{1-u y^2+u^2 y^4}\,dy .
\]
For $0\le v'\le1/3$,
$1+4v'/5\le1/(1-v'+(v')^2)$ by multiplication. Consequently
\[
 D_0\ge D_1:=\tfrac8{15}u^2+\tfrac{32}{105}u^3,\qquad
 \frac{e^{L_0}-1}{e^{8/3}-1}\le1-0.57u^2-0.25u^3.
\]
For the second estimate subtract the ratio from one to get
$(1-e^{-D_0})/(1-e^{-8/3})$. Use $1-e^{-D_0}\ge D_1-D_1^2/2$,
$D_1\le0.635u^2$, $u^4\le u^3/3$ and
$1/(1-e^{-8/3})>1.074$. Here we use $14.39<e^{8/3}<14.395$,
obtained by summing the exponential series through degree
thirteen and bounding the tail starting at degree fourteen
by a geometric series of ratio $8/45$.

It follows that
\begin{align*}
 \Omega
 &\le \frac{4.306(1-u+u^2)(1-0.57u^2-0.25u^3)+8/7}{1+3u/7}\\
 &\le 5.45\exp(-0.675w)\le\signcap .
\end{align*}
In the first inequality we used $(e^{8/3}-1)9/28<4.306$.
To verify the second, put $v=0.675(27/16)u$ and replace
$e^{-v}$ by its lower bound $1-v+v^2/2-v^3/6$.
After multiplication by $1+3u/7$, the right side minus
the left is bounded below by
\[
 0.001+u(0.433-0.977u-1.206u^2+0.802u^3).
\]
Indeed the coefficient of $u^5$ is positive and we rounded
the other coefficients down. The parentheses decrease and
are positive at $1/3$. Finally $\log 5.45<1.696$.

We have $\kappa/\signcap\le0.214 e^{0.41w}$ since
$\kappa\le(7/6)/(1+8w/27)$, $(7/6)e^{-1.696}<0.214$
and $\log(1+s)\ge s-s^2/2$ for $s\ge0$. The function
$\log(0.931/(1-0.214e^{0.41w}))$ is convex and has values
less than $0.17$ and $0.24875$ at $0$ and $9/16$,
respectively. Its chord gives \eqref{sg:eq:ceiling2}.

\subsubsection*{The range $w\ge9/16$}
Here $d_0=\kappa=1$, $\mathcal M_0=2e^{-L_0}/(1-w)$ and
$L_0/2=\operatorname{arctanh}(\sqrt w)/\sqrt w$.
Differentiating the logarithm and expanding $\operatorname{arctanh}$
gives
\[
 \frac{d}{dw}\log \mathcal M_0=\frac{L_0/2-1}{w}
   =\sum_{n\ge0}\frac{w^n}{2n+3}=:B(w).
\]
The series is locally uniformly convergent on $0<w<1$ and
$B(w)=\int_0^1 y^2/(1-wy^2)\,dy$. Differentiating under
the integral, which is allowed by uniform boundedness of the
derivative on every compact subinterval of $0<w<1$, gives
\[
 B'(w)=\int_0^1\left(\frac{y^2}{1-wy^2}\right)^2\,dy
       \ge B(w)^2
\]
by Cauchy--Schwarz. Thus $(B/\mathcal M_0)'=(B'-B^2)/\mathcal M_0
\ge0$. At $w=9/16$ we have
\[
 L_0=\frac43\log 7,\qquad B>0.528,\qquad
 0.34<\mathcal M_0=\frac{32}{7\cdot 7^{4/3}}<0.342.
\]
Here we used $\log7>1.9455$. Consequently
$\Omega=1+1/\mathcal M_0-(1-w)/2$ satisfies
$\Omega'\le1/2-0.528/0.342$ and $\Omega<3.723$.
It follows that $(\log\Omega)'<-0.28$. At $w=9/16$,
$\log\Omega<\log(3.723)<1.316<1.475-0.28(9/16)$.
Integration gives $\log\Omega\le1.475-0.28w$ for $w>9/16$,
as required.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1.57cm,y=.73cm]
  \fill[haze] (0,1.5) rectangle (5.48,4.58);
  \draw[axisline,->] (0,.8)--(8.67,.8) node[right]{$\tau_0$};
  \draw[guide] (5.48,.77)--(5.48,5.24) node[above] {$5.48$};
  \foreach \i in {0,2,4,6,8}{\draw[ink] (\i,1)--(\i,.65) node[below] {$\i$};}
  \draw[primary,->] (2,4.05)--(8.42,4.05);
  \draw[second,->] (6.125,2.24)--(8.42,2.24);
  \node[dot] at (2,4.05){};
  \draw[fill=white,draw=copper,line width=1pt] (6.125,2.24) circle[radius=2pt];
  \node[above] at (6.9,2.46){$49/8$};
  \node[anchor=east] at (1.55,4.05){$n=1$};
  \node[anchor=east] at (1.55,2.24){$n\ge3$};
  \node[txt] at (3.51,2.22){No intersection};
  \node[txt] at (2.81,4.95){Allowed by the upper bound};
\end{tikzpicture}
\caption[Why the last negative turn is single]{For odd
$n\ge3$ the necessary lower bound $2p^{1-n}$ is strictly
greater than $49/8$ since $p<4/7$. It already misses the
whole range permitted by the upper estimate. The dependence
on the order in the upper estimate will matter later.}\label{fig:onecopy}
\end{bookfigure}

\begin{proposition}[Only one negative turn]\label{sg:pr:single}
\lean{mapping/vendor/EntropyRealPowers/SingleTurn}
Under (i) and (ii), a negative cycle ${\cyc}$ of period $m$ failing
\eqref{sg:eq:fullbound} splits at its first meeting as
\begin{equation}\label{sg:eq:single}
 \cyc=A C,\qquad D_*=1-\delta H_C+p(1-a_1),\qquad
 \tau_0\ge 2/D_* ,
\end{equation}
where $A$ is positive and $C$ is a shorter negative cycle.
\end{proposition}
\begin{proof}
By \eqref{sg:eq:firstdata}, \eqref{sg:eq:commonstart} and
Lemma~\ref{sg:le:ordertau} we have
$2p^{1-n}\le\tau_0\le\signcap<5.48$. If $n\ge3$, the
left side is larger than $2(7/4)^2$ by \eqref{sg:eq:indhyp}.
Thus $n=1$ since it is odd. The expression for $D_*$
follows from $H_{\cyc}(1)=H_C-pH_A(1)$, and the lower bound
on $\tau_0$ from \eqref{sg:eq:strong} divided by $p\lambda$.
\end{proof}


\chapter{Repeated copies of the same prefix}\label{sg:sec:repeated}
\chaptermark{Repeated copies of a prefix}
\stab{
\isymdef{C i}{C_i}\isymdef{y i}{y_i}\isymdef{beta i}{\beta_i}\isym{g}{g}\isymdef{f i}{\mathfrak f_i}\isym{Y}{Y}\isymdef{tau k}{\tau_k}\isymdef{d a b}{\mathfrak d(a,b)}%
$C_i,\ y_i,\ \beta_i$&Successively shorter negative cycles, their minima and their partners in the initial units.\\
$g,\ \mathfrak f_i$&The common prefix inverse and the inverse fixing the minimum of $C_i$.\\
$Y,\ \tau_k$&The last minimum $y_k$ and the normalized displacement at that height.\\
$\mathfrak d(a,b)$&The geometric mean of endpoint derivatives in modulus, divided by the absolute chord slope on $[a,b]$.\\
}

Keep $\cyc=A C$ and $g=g_A$ from Chapter~\ref{sg:sec:first}. In this chapter we treat the case in which
the first meeting of $C$ also gives a decomposition with
prefix $A$. We must be able to make the same comparison again.
A bound on the distortion at each step would introduce a
constant for each copy of $A$. We will make one estimate on
the whole interval between the first and last minima.

\section{Changing the last sign of a landing}

\begin{lemma}[A positive landing]\label{sg:le:e}
\lean{mapping/vendor/EntropyRealPowers/LastWindowEstimates}
Assume (i). Let ${\wordB}$ be a positive word of length at most $m$
such that $0<g_{\wordB}(t)<t$ and ${\wordB}$ takes $g_{\wordB}(t)$ to a periodic
minimum $t$ with intermediate points above $t$. The signed inverse
$G_{\wordB}$ is defined on $[-t^\alpha,t^\alpha]$. For $0<y\le t$
we have
\[
 H_{\wordB}(y)\le1+\alpha,\qquad yP_{\wordB}(y)\le tP_{\wordB}(t),\qquad H_{\overline {\wordB}}(t)\ge0.
\]
\end{lemma}

\begin{proof}
The signed inverse extends down to $-t^\alpha$.
The intermediate points are strictly above $t$ except for
possible equalities at that endpoint. We claim that $H$
is nonnegative there. For $y<t$ close to $t$, compare the
two segments at $-y^\alpha$ and $y^\alpha$. All intermediate
points exceed $t$ by the observation after Lemma~\ref{sg:le:meeting}.
Both initial points are below $y$ by continuity, since
$G_{\wordB}(-t^\alpha)<G_{\wordB}(t^\alpha)<t$. Moreover $G_{\wordB}(y^\alpha)>0$
because the original landing starts strictly above zero.
Thus the segment at $y^\alpha$ is a witness for the one at
$-y^\alpha$. Apply (i) and let $y$ tend to $t$.
Applying \eqref{sg:eq:k} from $-t^\alpha$ as in
\eqref{sg:eq:entry} gives
\[
 H_{\wordB}(y)\le1+\frac{y^\alpha}{(1+\signsigma)t^\alpha+\signsigma y^\alpha}
 \le1+\alpha .
\]
Finally
\[
 \frac{d}{dy}\log(yP_{\wordB}(y))
 =\frac{1-\delta H_{\wordB}(y)}y\ge\frac{\alpha^2}{y}>0 .
\]
\end{proof}

\section{A sequence of first meetings}\index[subject]{first meeting!repeated prefixes}

In this section we use the minimum of $C_0=C$ as a fixed unit,
even when we pass to another cycle. A \emph{chain} of length
$k$ consists of negative cycles $C_0,\ldots,C_k$ with minima
$1=y_0,\ldots,y_k$. We write $\beta_i$ for the partner of
$y_i$ expressed in this same unit. Thus if the construction of
Lemma~\ref{sg:le:partner} with $y_i$ as unit gives the number
$\beta$, then $\beta_i=y_i\beta$. We require
\begin{equation}\label{sg:eq:chain}
 C_{i-1}=A C_i,\qquad y_i>\beta_{i-1},\qquad 1\le i\le k .
\end{equation}
Each splitting is the first meeting of $C_{i-1}$, with the
same word $A$. We require $A$ to land at $y_i$ from a strictly
positive point for $1\le i\le k$. When $k=0$ we only require
$C_0=C$. In particular we allow $g_A(1)=\xi<0$. All the
ordinary inverses of $A$ agree on their common domains since
the signs and the unit are fixed.

Write $\mathfrak f_i$ for the ordinary inverse of the period of $C_i$
fixing $y_i$, so $\mathfrak f_{i-1}=g\circ \mathfrak f_i$ on the corresponding
branch. With $Y=y_k$ put
\begin{equation}\label{sg:eq:tauchain}
 \tau_k=\frac{Y-g(Y)}{Y|\mathfrak f_k'(Y)|g'(Y)} .
\end{equation}
This agrees with the definition of $\tau_0$ since $n=1$.
For $k\ge1$ the denominator equals $Y|\mathfrak f_{k-1}'(Y)|$.
The derivative in the denominator thus measures how much
the preceding inverse moves for a unit change of the logarithm
of the terminal point. For $k=0$ use ${\cyc}$ as the preceding word.
For the initial comparison define
\[
 c_*=1-\delta H_C(1)+\frac{2p}{s_0}
     =D_*+p\left(\frac{2}{s_0}-(1-a_1)\right),\qquad
 u=\tfrac12\log Y .
\]
Here $p=|P_{C_0}|$ and $s_0=1-g(1)$.
The term $2p/s_0$ will arise by comparing consecutive
intervals with the same terminal point.

\section{The distortion on adjacent intervals}\index[subject]{distortion on adjacent intervals}

\begin{lemma}[Distortion on adjacent intervals]\label{sg:le:distortion}
\lean{mapping/vendor/EntropyRealPowers/ChainDistortion}
Let $g$ be an increasing ordinary inverse. For $a<b$ in
its domain put
\[
 \mathfrak d(a,b)=
 \frac{(b-a)\sqrt{g'(a)g'(b)}}{g(b)-g(a)} .
\]
For $a<b<c$ in its domain,
\begin{equation}\label{sg:eq:adjacent}
          1\le\mathfrak d(a,b),\qquad
          \mathfrak d(a,b)\mathfrak d(b,c)\le\mathfrak d(a,c).
\end{equation}
\end{lemma}
\begin{proof}
The first assertion is \eqref{sg:eq:chord}. For the second,
\[
 \partial_a\partial_b\log\mathfrak d(a,b)
 =\frac1{(b-a)^2}-\frac{g'(a)g'(b)}{(g(b)-g(a))^2}\le0
\]
by the same estimate. For $b<b'<c$, integrate over
$[a,b]\times[b',c]$ to obtain
\[
 \log\mathfrak d(b,c)-\log\mathfrak d(a,c)
 -\log\mathfrak d(b,b')+\log\mathfrak d(a,b')\le0 .
\]
Let $b'$ decrease to $b$, using $\mathfrak d(b,b')\to1$.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
  \begin{scope}[shift={(.25,.36)}]
    \draw[axisline,->] (-.3,0)--(4.9,0) node[right]{$x$};
    \draw[axisline,->] (0,-.25)--(0,4.67) node[above]{$y$};
    \draw[slate,densely dashed] (0,0)--(4.3,4.3);
    \fill[haze] (.5,2.45) rectangle (2.16,4.05);
    \draw[primary] (.5,2.45) rectangle (2.16,4.05);
    \draw[guide] (0,2.45)--(.5,2.45) (0,4.05)--(.5,4.05)
     (.5,0)--(.5,2.45) (2.16,0)--(2.16,2.45);
    \foreach \x/\v in {.5/a,2.16/b}{\node[below] at (\x,0){$\v$};}
    \foreach \y/\v in {2.45/b',4.05/c}{\node[left] at (0,\y){$\v$};}
    \draw[move] (2.38,2.62)--(2.38,2.16);
    \node[txt] at (3.36,2.06){$b'\downarrow b$};
    \node[sea] at (1.33,3.25){$\le0$};
  \end{scope}
  \begin{scope}[shift={(6.53,0)}]
    \node[txt] at (3.74,5.05){One inverse $g$ acts on the adjacent intervals};
    \foreach \x/\v/\xp/\vp in {1.05/0/-.35/{-1},2.51/1/1.05/0,4.06/2/2.51/1,5.72/3/4.06/2,7.6/4/5.72/3}{
      \node[dot] at (\x,3.86){};
      \node[above] at (\x,3.93){$u_{\v}$};
      \draw[orbit] (\x,3.71)--(\xp,1.97);
      \node[hot] at (\xp,1.79){};
      \node[below] at (\xp,1.68){$u_{\vp}$};}
    \draw[primary] (1.05,3.86)--(7.6,3.86);
    \draw[second] (-.35,1.79)--(5.72,1.79);
    \draw[decorate,decoration={brace,mirror,amplitude=5pt},ink]
      (1.05,.96)--(7.6,.96) node[midway,below=8pt] {$\displaystyle
      \prod_{i=1}^4 \mathfrak d(u_{i-1},u_i)
                \le\mathfrak d(u_0,u_4)$};
  \end{scope}
\end{tikzpicture}
\caption[Integrating the mixed derivative off the diagonal]{The
rectangle $[a,b]\times[b',c]$ stays above $y=x$ until we
pass to a limit. On the right the same increasing inverse
is used on every interval. The inequality can be iterated
without a separate distortion constant for each interval.
Positions in the two rows are schematic.}\label{fig:mixed}
\end{bookfigure}

\section{Comparison with the first displacement}

\begin{lemma}[Comparison along the sequence]\label{sg:le:chain}
\lean{mapping/vendor/EntropyRealPowers/ChainComparison}
For every chain in \eqref{sg:eq:chain} with $k\ge1$,
\begin{equation}\label{sg:eq:chainbound}
 \frac{\tau_k}{\tau_0}
 \le\frac{e^u\sinh u}{B_u(A_u+wB_u)}
     \frac{A_u-c_*B_u}{A_u}.
\end{equation}
\end{lemma}

\begin{proof}
We first keep the terminal point at one and compare the
successive intervals between the $\mathfrak f_i(1)$. We then move the
terminal point to $Y$. Using both choices of the last sign
in this second comparison will allow us to estimate the
distortion over all the intervals by that on $[1,Y]$.
The case $k=1$ involves only the last interval.

\subsubsection*{Keeping the terminal point fixed}
Set $u_{-1}=\xi$, and for $0\le i\le k-1$ put
\[
 \begin{gathered}
 u_i=\mathfrak f_i(1),\quad n_i=|\mathfrak f_i'(1)|,\quad
 c_i=1+\mathfrak f_i''(1)/\mathfrak f_i'(1),\quad \Delta_i=u_i-u_{i-1},\\
 \chordroot=1/\sqrt{g'},\qquad \chordroot_i=\chordroot(u_i),\qquad
 q_i=\frac{\Delta_i \chordroot_i}{n_i}.
 \end{gathered}
\]
The $u_i$ are the starting points of the inverse branches
ending at one. The $\Delta_i$ are the intervening distances, with
$\Delta_0=s_0$. The factors $\chordroot_i$ in $q_i$
are chosen so that successive quotients $q_i/q_{i-1}$ measure
the distortion of $g$ on adjacent intervals.

We have $u_0=1$. For $i>0$ the inverse $\mathfrak f_i$ is decreasing,
fixes $y_i>1$ and takes zero, by continuity, to a point below
$\beta_i$ by Lemma~\ref{sg:le:partner}. Thus $y_i<u_i<\beta_i$.
Since $\beta_i<y_{i+1}$, we obtain $u_0<\cdots<u_{k-1}<Y$
when $k>1$, and $u_0<Y$ also when $k=1$. The equalities
$g(u_i)=u_{i-1}$ follow by reading the inverse of $C_{i-1}$
at one. In fact the decreasing inverse of each period extends
from its minimum down to one by \eqref{sg:eq:partner}, and the
identity holds at the level of the signs.

For $1\le i\le k-1$, differentiating $\mathfrak f_{i-1}=g\circ \mathfrak f_i$ gives
\[
 n_i=n_{i-1}\chordroot_i^2,\qquad
 c_i=c_{i-1}-\frac{2n_i\chordroot'(u_i)}{\chordroot_i}.
\]
Indeed $g''/g'=-2\chordroot'/\chordroot$ and $\mathfrak f_i'(1)=-n_i$.
On the other hand, by \eqref{sg:eq:chord} for the ordinary
inverse $g$, with the tangent taken at $u_i$,
\[
 1\le\frac{q_i}{q_{i-1}}
 =\frac{\Delta_i}{\chordroot_{i-1}\chordroot_i \Delta_{i-1}}
 \le\frac{\chordroot_i-\Delta_i\chordroot'(u_i)}{\chordroot_{i-1}} .
\]
To check this, use $\Delta_{i-1}=g(u_i)-g(u_{i-1})$ in
\eqref{sg:eq:chord} and $k_g(u_i)=-\chordroot'(u_i)/\chordroot_i$.
The upper bound can be written as
\[
 \frac{2\chordroot_i}{q_i}-\frac{2\chordroot_{i-1}}{q_{i-1}}
 \ge \frac{2\Delta_i\chordroot'(u_i)}{q_i}
 =\frac{2n_i\chordroot'(u_i)}{\chordroot_i}.
\]
Consequently
\[
 c_i+\frac{2\chordroot_i}{q_i}\ge c_{i-1}+\frac{2\chordroot_{i-1}}{q_{i-1}} .
\]
Write $h=\chordroot_{k-1}$, $q=q_{k-1}$ and $T=A_u-c_{k-1}B_u$.
Since $c_0+2\chordroot_0/q_0=c_*$, we get
\begin{equation}\label{sg:eq:changingc}
 T-\frac{2B_u h}{q}\le A_u-c_* B_u.
\end{equation}

\subsubsection*{Changing the terminal point from one to $Y$}
Put $s=u_{k-1}$, $z=g(Y)=\mathfrak f_{k-1}(Y)$, $n=n_{k-1}$ and
$N=Y|\mathfrak f_{k-1}'(Y)|$. We have
\[
 g(s)=u_{k-2}<z<s.
\]
Indeed $s<Y$ and $g$ increases, so $g(s)<g(Y)$. Also
$\mathfrak f_{k-1}$ decreases, so $z=\mathfrak f_{k-1}(Y)<\mathfrak f_{k-1}(1)=s$.
For $k=1$ we use $u_{-1}=\xi$.
At the opposite sign we have
\[
 G_{C_{k-1}}(-Y^\alpha)
 =g\big(G_{C_k}(-Y^\alpha)\big)<Y .
\]
Indeed, $G_{C_k}(-Y^\alpha)$ is between $Y$ and $\beta_k$
by \eqref{sg:eq:partner}, and $g(\beta_k)<Y$ by
\eqref{sg:eq:space} for the positive landing $A$ at $Y$.
In the units of $C_k$, this last assertion is
$g(\beta_k)/Y\le {\leftpre}_k<1$, with ${\leftpre}_k$ the left endpoint in
Lemma~\ref{sg:le:space}. All the signed arguments between
$-Y^\alpha$ and $1$ are available. Indeed the signed inverse
of $C_k$ there is positive and runs inside $[Y,\beta_k]$,
and $g$ is defined throughout this interval.
Applying the tangent for $G_{C_{k-1}}$ from one to
$-Y^\alpha$ gives
\[
 Y-s\ge\frac{2n}{c_{k-1}-\alpha\tanh(\alpha u)},\qquad
 T\le\frac1{A_u}-\frac{2B_u n}{Y-s}.
\]
For the first inequality the tangent gives
\[
 Y-s\ge
 \frac{(1+Y^\alpha)n/\alpha}
      {1+(1+Y^\alpha)(c_{k-1}-\alpha)/(2\alpha)}.
\]
Use $(Y^\alpha-1)/(Y^\alpha+1)=\tanh(\alpha u)$.
For the second inequality use $\alpha\tanh(\alpha u)=wB_u/A_u$
and $A_u^2-wB_u^2=1$ to obtain
\[
 T=A_u-c_{k-1}B_u
 =\frac1{A_u}-B_u\big(c_{k-1}-\alpha\tanh(\alpha u)\big).
\]
Now \eqref{sg:eq:twotan} for $\mathfrak f_{k-1}$ gives $N\ge n/T^2$ and
$s-z\le2B_u\sqrt{nN}$. Hence
\begin{equation}\label{sg:eq:oppositeturn}
 \tau_k=\frac{Y-s}{N}+\frac{s-z}{N}
 \le\frac{Y-s}{n}T^2+2B_u T
 \le\frac{Y-s}{n}\frac{T}{A_u}.
\end{equation}
We estimate the last interval by putting
\[
 L=\frac{(Y-s)g'(s)}{g(Y)-g(s)} .
\]
Recall that $g'(s)=1/h^2$ and $\Delta_{k-1}=nq/h$. Thus
$z-g(s)=\Delta_{k-1}-(s-z)=nq/h-(s-z)$. Using the lower chord
bound $s-z\ge2B_u n/T$ from \eqref{sg:eq:twotan} gives
\[
 \frac{Y-s}{n}T
 =L h^2 T\left(\frac qh-\frac{s-z}{n}\right)
 \le L q h\left(T-\frac{2B_u h}q\right)
 \le L q h(A_u-c_* B_u)
\]
by \eqref{sg:eq:changingc}. In particular $A_u-c_*B_u>0$.

\subsubsection*{One cross-ratio estimate for all the intervals}
The point of inserting the factors $\chordroot_i$ in $q_i$
is that every factor $q_i/q_{i-1}$ is exactly
$\mathfrak d(u_{i-1},u_i)$. Therefore
\[
 \frac{q}{q_0}\mathfrak d(s,Y)
  =\left(\prod_{i=1}^{k-1}\mathfrak d(u_{i-1},u_i)\right)
     \mathfrak d(s,Y)\le\mathfrak d(1,Y)
\]
by Lemma~\ref{sg:le:distortion}. For $k=1$ the product is empty.
We have $Lh=\chordroot(Y)\mathfrak d(s,Y)$ by definition. Also
$q_0=s_0\chordroot(1)/p=\tau_0/\chordroot(1)$ since $\chordroot(1)^2=1/\lambda$.
Including the last interval gives
\begin{align*}
 Lqh&\le\tau_0\frac{\chordroot(Y)}{\chordroot(1)}\mathfrak d(1,Y)
 =\tau_0\frac{(Y-1)\lambda}{g(Y)-g(1)}\\
 &\le\tau_0\frac{e^u\sinh u}{B_u(A_u+wB_u)}
\end{align*}
by \eqref{sg:eq:twotan} for $g$. Here $T$ for $g$ is at most
$1/(A_u+wB_u)$ by Lemma~\ref{sg:le:e} applied at $Y$ and
\eqref{sg:eq:oppositetan}. Use the bound on $(Y-s)T/n$
obtained just before this comparison in \eqref{sg:eq:oppositeturn}.
This gives \eqref{sg:eq:chainbound}.
\end{proof}

\section{A bound independent of the number of copies}

The estimate on $\tau_k/\tau_0$ contains the factor
$\sinh u/B_u$, which may be large. Recall the factor $E(v_0)^2$
that we kept in Lemma~\ref{sg:le:firstdisplacement}. We show how
the two estimates compensate each other. Use $E(t)=e^{-t}W_t$
also for negative $t$.

\begin{lemma}[An inequality for two displacements]\label{sg:le:compensation}
\lean{mapping/vendor/EntropyRealPowers/ChainCompensation}
Suppose $u>0$, $v\ge0$ and $W_{v-u}>0$. If $\alpha<1/2$
assume also $v\le4/3$. Then
\[
 \frac{\sinh u}{B_u A_u(A_u+wB_u)}E(v)E(v-u)\le1 .
\]
\end{lemma}
\begin{proof}
On the interval $W_t>0$ the function $E$ has maximum one at
zero since $E'(t)=-(1-w)e^{-t} B_t$.
If $\alpha\ge1/2$, then $B_u A_u=\sinh(2\alpha u)/(2\alpha)
\ge\sinh u$ by convexity, which proves the assertion.

Suppose $\alpha<1/2$. We will compare the logarithms of
$\sinh u/B_u$ and $1/(E(v)E(v-u))$. For $0\le t\le4/3$,
\[
 -\log E(t)=(1-w)\int_0^t\frac{B_y}{W_y}\,dy
 \ge (1-w)\int_0^t\frac{y\,dy}{1+y+wy^2/3}
 \ge\frac{(1-w)t^2}{4}.
\]
For the first inequality we used the upper bound on $\coth$.
For the second use $1/d\ge1-d/4$ for $d>0$, which is
equivalent to $(d-2)^2\ge0$. Indeed
\[
 \int_0^t y\left(1-\frac{1+y+wy^2/3}{4}\right)dy
 =\frac{t^2}{2}\left(1-\frac{1+2t/3+wt^2/6}{4}\right)
 \ge\frac{t^2}{4}
\]
since $t\le4/3$ and $w<1/4$.

For $t<0$ with $W_t>0$ we have
$-(\log E)''(t)=(1-w)/W_t^2\ge1-w$, as $W_t\le1$. Thus
$-\log E(t)\ge(1-w)t^2/2$. We conclude that
\[
 -\log\big(E(v)E(v-u)\big)
 \ge(1-w)\left(\frac{v^2}{4}
               +\frac{\max\{u-v,0\}^2}{2}\right)
 \ge(1-w)\frac{u^2}6
\]
since for $v\le u$ we have
$v^2/4+(u-v)^2/2-u^2/6=(3v-2u)^2/12$ and for $v\ge u$
the first term suffices. On the other hand
\[
 \log\frac{\sinh u}{B_u}
 =\int_{\alpha u}^u\big(\coth t-1/t\big)\,dt
 \le(1-w)\frac{u^2}6 .
\]
The two bounds give $E(v)E(v-u)\sinh u\le B_u$,
which suffices since $A_u(A_u+wB_u)\ge1$.
\end{proof}

\begin{proposition}[Uniform bound along the sequence]\label{sg:pr:chain}
\lean{mapping/vendor/EntropyRealPowers/ChainEnd}
For every chain in \eqref{sg:eq:chain} we have $\tau_k\le\signcap$.\index[subject]{prefix!repeated copies}
\end{proposition}

\begin{proof}
For $k=0$ use \eqref{sg:eq:commonstart}, $E(v_0)\le1$ and
Lemma~\ref{sg:le:ordertau}. Suppose $k\ge1$. To apply
Lemma~\ref{sg:le:compensation} we need the same $v$ in the
estimate on $\tau_0$ and in the estimate on $\tau_k/\tau_0$.

First choose $v\in[0,L_0/2]$ such that
\begin{equation}\label{sg:eq:vchoice}
 c_*\ge\rho(v),\qquad \tau_0\le \signcap E(v)^2 .
\end{equation}
We may take $v=v_0$ if $c_*\ge D_*$. Suppose $c_*<D_*$.
Then $2/s_0<1-a_1\le1-w$. But by \eqref{sg:eq:commonstart}
and \eqref{sg:eq:single},
\[
 \frac1{s_0}\ge1-\frac{\kappa}{\tau_0}\ge1-\frac7{12}D_* .
\]
Indeed $s_0=(1-x)+(x-\xi)\le1+\kappa m_1$ and
$m_1=s_0/\tau_0$. It follows that
$2-7D_*/6\le2/s_0<1-w$, and $1-\kappa/\tau_0<1/2$.
Thus $D_*>6(1+w)/7$, $w<1/6$ and $\tau_0<7/3$.
Since $p<3/5$ we get
\[
 c_*\ge D_*-\frac35\left(\frac76 D_*-1-w\right)>\frac67(1+w).
\]
Take $v=1/4$. Indeed $B_v/A_v\ge1/5$ by
$\alpha\coth(\alpha v)\le1/v+wv/3$, hence
$\rho(v)\le(5+w)/6<c_*$. Also $v<L_0/2$ by $d_0\le1$,
and $\signcap E(v)^2\ge4e^{-1/2}>7/3$ in this range.

Use \eqref{sg:eq:vchoice} in \eqref{sg:eq:chainbound}. The addition
formula gives $A_u-\rho(v)B_u=W_{v-u}/W_v$. Consequently
\[
 E(v)^2 e^u(A_u-\rho(v)B_u)
      =e^{-2v+u}W_vW_{v-u}=E(v)E(v-u).
\]
This is the reason for retaining the factor $E(v)^2$.
We obtain
\begin{equation}\label{sg:eq:Epair}
 \frac{\tau_k}{\signcap}\le
 \frac{\sinh u}{B_u A_u(A_u+wB_u)}E(v)E(v-u).
\end{equation}
We have $W_{v-u}>0$ since $A_u-c_*B_u>0$ by \eqref{sg:eq:chainbound}.
If $\alpha<1/2$ then $v\le L_0/2\le4/3$ by the estimate
on $L_0$ in Lemma~\ref{sg:le:ordertau}. Thus
Lemma~\ref{sg:le:compensation} gives the result.
\end{proof}


\roadstage{sg:part:last}{The last two inverse branches}{
\stab{
\isym{A}{A}\isym{C}{C}\isymdef{t A}{t_A}\isymdef{t C}{t_C}\isym{beta}{\beta}%
$A,\ C$&The repeated prefix and the last, shortest cycle in the chosen chain.\\
$t_A,\ t_C,\ \beta$&The first meeting heights of the two inverse branches and the adjacent minimum for $C$.\\
}
If the cycle estimate fails, take a longest possible sequence
of splittings with the same prefix. Its last two inverses move
in opposite directions. Which one meets an intermediate point
first?

We are left with a single possible arrangement of the visits.
At the adjacent periodic minimum we have estimates at both
signs of the last argument. Using both keeps the last scalar
inequality strict.}{
\routegraph{Order of meetings}{A further splitting with the same prefix would contradict the choice of a longest chain.}
{Three intervals}{The two sides of the last turn give estimates with a common derivative.}
{End of the induction}{Combine lengths and displacements. Eliminate the two derivatives and then check a scalar inequality.}}

\chapter{The order of the two first meetings}\label{sg:sec:order}
\chaptermark{The order of the two first meetings}
\stab{
\isym{C}{C}\isym{A}{A}\isym{x}{x}\isym{lambda}{\lambda}\isym{s}{s}\isym{m 1}{m_1}\isym{t A}{t_A}\isym{t C}{t_C}\isymdef{t}{t}\isym{beta}{\beta}\isym{U}{U}%
$C,\ A$&The last negative cycle of a longest chain, now with minimum one, and its positive prefix in the preceding word.\\
$x,\ \lambda,\ s,\ m_1$&The value and derivative of $g_A$ at one, the displacement $1-x$, and $p\lambda$.\\
$t_A,\ t_C,\ t$&The first meetings of $A$ and $C$ and the earlier of the two heights.\\
$\beta,\ U$&The partner of $C$ and the logarithm of the common comparison height $t$.\\
}

We continue under the assumption that the negative cycle ${\cyc}$
of period $m$ fails \eqref{sg:eq:fullbound}. By
Proposition~\ref{sg:pr:single} we can start a chain with $C_0=C$
from the splitting $\cyc=AC$. Choose one of largest length $k$.
Such a chain exists since each new splitting decreases the
period by $|A|\ge1$.

We compare the increasing inverse $g_A$ and the decreasing
inverse $\mathfrak f_k$ of the last cycle. At its minimum $Y=y_k$ we
have two estimates. Proposition~\ref{sg:pr:chain} and
\eqref{sg:eq:tauchain} give
\[
       Y-g_A(Y)\le\signcap\,Y\,|\mathfrak f_k'(Y)|g_A'(Y).
\]
Also $C_k$ satisfies \eqref{sg:eq:fullbound} by (ii), since its
period is strictly less than $m$. We will use these estimates
to prove that $g_A$ meets first, allowing a simultaneous meeting,
and that its last part at the meeting is positive. Otherwise we
either contradict the bound on $\tau_k$ or extend the chain.

\section{Normalization at the last minimum}

Take $y_k$ as unit and write $C$ for $C_k$. Thus if an inverse
in the preceding units was $\mathfrak f$, we now use $y\mapsto\mathfrak f(y_ky)/y_k$.
In particular, in the notation of Chapter~\ref{sg:sec:partner},
\[
 p=|P_C|,\qquad G_C(-b)=\beta=b^\ell,\qquad
 {\leftpre}=G_C(b)<1<Z=G_C(-1)<\beta .
\]
Here $w=\alpha^2$. We need a realization of $A$ going from
a point in $(0,1)$ to a terminal value $v\in[1,Z)$ with all
intermediate points above one. There are two cases.
\begin{itemize}
 \item If $k=0$, let $x_{\cyc}$ be the minimum of ${\cyc}$ in the units
 of $C_0$. Take $v=g_C(x_{\cyc})$, so $1<v<Z$ and $g_A(v)=x_{\cyc}$
 by Chapter~\ref{sg:sec:record} and \eqref{sg:eq:single}.
 \item If $k>0$, take $v=1$. The last splitting in
 \eqref{sg:eq:chain} gives a positive landing from $g_A(1)>0$.
 Increasing $v$ slightly preserves the strict inequalities
 and gives the second realization in
 Proposition~\ref{sg:pr:allcomparison}.
\end{itemize}
In both cases Lemma~\ref{sg:le:space} and
Proposition~\ref{sg:pr:allcomparison} apply. Since ${\leftpre}>0$ excludes
the conclusion of Lemma~\ref{sg:le:force}, we obtain as in
Chapter~\ref{sg:sec:record}
\[
 \begin{gathered}
 0<g_A(v)<{\leftpre},\qquad H_C\ge pH_A(1),\\
 0<H_A(1)\le1+\alpha,\qquad p<\max\{P,1/M_0\}\le4/7 .
 \end{gathered}
\]
Here $P=13/23$, $M_0=(1+\alpha)/h_0$ and $C$ satisfies
\eqref{sg:eq:fullbound} by (ii).
From now on $x$ denotes the value of the inverse of $A$
at one in these units. Thus $x$ may be negative when $k=0$.
We have
\begin{equation}\label{sg:eq:newstart}
 \begin{gathered}
 x=g_A(1),\quad \lambda=P_A(1),\qquad
 a_1=1-\delta H_A(1)\in[w,1),\\
 s=1-x,\quad m_1=p\lambda,\qquad
 2\le \tau=\frac{s}{m_1}=\tau_k\le\signcap .
 \end{gathered}
\end{equation}
Indeed, if $\widetilde g$ is the inverse of $A$ in the
preceding units, then $g_A(y)=\widetilde g(y_k y)/y_k$.
Thus $1-x=(y_k-\widetilde g(y_k))/y_k$ and
$p\lambda=|\mathfrak f_k'(y_k)|\widetilde g'(y_k)$, giving
$\tau=\tau_k$ by \eqref{sg:eq:tauchain}. The upper bound follows
from Proposition~\ref{sg:pr:chain}. For the lower bound use the tangent
from $1$ to $b$ as in the last paragraph of the proof of
Proposition~\ref{sg:pr:central}. It uses only $G_A(b)\le {\leftpre}<1$
and $H_C\ge pH_A(1)$ and gives $1-x\ge2p\lambda$.
Also
\begin{equation}\label{sg:eq:subdiag}
 g_A(y)<y\quad(0<y\le1),\qquad
 y g_A'(y)\le\lambda\quad(0<y\le1,\ x>0).
\end{equation}
In fact $G_A(0)<0$ by \eqref{sg:eq:firstdata}, a property
unchanged by rescaling. When we decrease the terminal point
from one, all intermediate points stay above one by the
observation after Lemma~\ref{sg:le:meeting}. If $g_A(y)-y$ had
a first zero as $y$ increases from zero, the point $y$ would
be periodic with positive minimum. Repulsion gives
$g_A'(y)-1<0$, impossible at a first zero approached from
below. For the derivative estimate when $x>0$ apply
Lemma~\ref{sg:le:e} with $t=1$.

We record the bounds
\begin{equation}\label{sg:eq:disps}
 \begin{gathered}
 s\le1+7m_1/6,\qquad s\tau\le6.5,\\
 \log(\tau s^{1/5})\le\log\signcap+(0.17+0.14w)/5
 \quad(w\le9/16).
 \end{gathered}
\end{equation}
For $k>0$ these follow from $s<1$. For $k=0$ we have by
\eqref{sg:eq:commonstart}
\begin{equation}\label{sg:eq:sextra}
 s\le X+\kappa m_1,\qquad
 X=1-e^{-L_0}\le
 \begin{cases}0.931,& w\le9/16,\\1,&w>9/16.\end{cases}
\end{equation}
Here $L_0\le8/3$ in the first case, and $e^{8/3}<14.395$
gives $1-e^{-L_0}<0.931$. Substituting $m_1=s/\tau$ gives
\[
 s\le\frac{X\tau}{\tau-\kappa},\qquad
 s\tau\le X\left(\tau+\kappa+\frac{\kappa^2}{\tau-\kappa}\right).
\]
The second bound is convex in $\tau$ and increases in $\kappa$.
Use the endpoints $2$ and $5.48$ with $\kappa=7/6$ in the first
case, $2$ and $3.74$ with $\kappa=1$ in the second. Finally,
the first bound gives
\[
 \tau s^{1/5}\le X^{1/5}\frac{\tau^{6/5}}{(\tau-\kappa)^{1/5}} .
\]
The right side increases for $\tau>6\kappa/5$. Use
$\tau=\signcap$ for an upper bound and apply \eqref{sg:eq:ceiling2}.

We now specify the two meetings to be compared. Increase the
terminal point of $A$ from $v$ and that of $C$ from one. Write
$t_A,t_C$ for the respective first meetings of
Lemma~\ref{sg:le:meeting}, with value $+\infty$ for length one.
At a finite meeting the \emph{last part} consists of all turns
after the first intermediate visit to the terminal point.
Its sign is the product of the signs of these turns. The table
describes what remains to be proved.
\[
 \begin{array}{c|c|l}
 \text{order}&\text{last part}&\text{consequence}\\ \hline
 t_C\le t_A& C\text{ ends positively}
                      &\text{Lemma~\ref{sg:le:excludepositive} excludes this}\\
 t_A\le t_C& A\text{ ends negatively}
                      &\text{Lemmas~\ref{sg:le:excludenegative}, \ref{sg:le:double} exclude this}\\
 t_C<t_A& C\text{ ends negatively}
                      &\text{the sequence extends by one step}\\
 t_A\le t_C& A\text{ ends positively}
                      &\text{treated in Chapter~\ref{sg:sec:joint}}
 \end{array}
\]
In the third line, the extension contradicts maximality. For
simultaneous meetings both applicable restrictions must hold.

\section{Bounds on a common interval}

Write $t=\min\{t_A,t_C\}$. The realization of $A$ from
$g_A(v)>0$ to $v\ge1$ goes upward and has positive orientation.
If $|A|=1$ this would contradict the increasing-branch inequality
in the proof of Lemma~\ref{sg:landingone}, in original units.
This argument still works when $g_A(1)<0$. Thus $t_A$ is
finite. Even if $|C|=1$, the common range up to $t$ lies in
the allowed height interval.
On the inverse of $C$ all intermediate points are above
$\beta$ up to terminal values strictly below $\beta$ by
Lemma~\ref{sg:le:partner}. At $\beta$ itself the strict inequality
on this branch is Lemma~\ref{sg:le:partnerperiod}. Thus $t_C>\beta$.
For $A$ the proof of \eqref{sg:eq:space} gives $t_A\ge\beta$.
For $1\le y<t$ we have
\[
 g_A(y)<g_C(y).
\]
Indeed this holds up to $v$ by monotonicity and
$g_A(v)<{\leftpre}\le g_C(v)$.
For $v<y<t$ an equality would give two segments from the
same point to $y$ with intermediate points above $y$. Their
lengths must agree, since otherwise the end of the shorter
one would be intermediate in the longer one. They would
therefore have the same signs, contrary to their opposite
orientations. At a finite $t$ we have $g_A(t)\le g_C(t)$ by
continuity.

For $y\ge1$ define
\[
 I(y)=\frac{y^\alpha-1}{\alpha(1+\delta(y^\alpha-1)/2)},\qquad
 D(J)=1+\alpha^2 J-\alpha^2(1-\alpha^2)J^2/4 .
\]
The function $I$ gives the smallest displacement from the
tangent estimate when $H(1)\le1+\alpha$. In this section
$D(J)$ denotes the indicated polynomial, with its argument
always displayed.

\begin{lemma}[The common interval]\label{sg:le:logspace}
\lean{mapping/vendor/EntropyRealPowers/LastFirst,mapping/vendor/EntropyRealPowers/LastWindowEstimates}
The common endpoint $t$ is finite. For $U=\log t$ and
$1\le y\le t$ we have
\begin{align}
 U&\le I(t)\le\frac{s}{p+\lambda}
 \le\min\left\{\frac{1.27p}{p^2+0.23},\,5.48p,\,\frac{\sqrt{6.5}}2\right\}<1.28,
 \label{sg:eq:smallt}\\
 g_A'(y)&\ge\lambda I'(y),\qquad
 |g_C'(y)|\ge p I'(y),\qquad yI'(y)=D(I(y))\ge1 .
 \label{sg:eq:scaledder}
\end{align}
Moreover
\begin{equation}\label{sg:eq:betap}
 \beta\ge\frac{1+p}{1-p}\quad(p\le1/2),\qquad
 \beta\ge3\quad(p\ge1/2).
\end{equation}
\end{lemma}

\begin{proof}
We first prove the derivative inequalities up to $\min\{t,e^4\}$.
For $C$ we have $k_G(1)\ge-\delta/2$ by \eqref{sg:eq:kmin}
and for $A$ the same estimate follows from $H_A(1)\le1+\alpha$.
Thus for either ordinary inverse $g$, \eqref{sg:eq:der} gives,
with $u=\alpha\log(y)/2$,
\begin{align*}
 \frac{y|g'(y)|}{|g'(1)|}&\ge yI'(y)=D(I(y))\\
 &=\frac{y^\alpha}{(1+\delta(y^\alpha-1)/2)^2}
 =\frac1{(\cosh u-\alpha\sinh u)^2}.
\end{align*}
For $y\le e^4$ we have $\tanh(u/2)\le u/2\le\alpha$.
Thus $\cosh u-1=\sinh u\tanh(u/2)\le\alpha\sinh u$ and the
positive denominator is at most one.

Since $I(1)=0$, integration gives $I(y)\ge\log y$ and
\[
 (p+\lambda)I(y)
 \le g_A(y)-x+1-g_C(y)
 =s-\big(g_C(y)-g_A(y)\big)\le s.
\]
Now $s/(p+\lambda)\le s/(2\sqrt{m_1})=\sqrt{s\tau}/2$.
Moreover $s\le1+(7/6)s/\tau$ by \eqref{sg:eq:disps}, so
\[
 \frac{s}{p+\lambda}
 =\frac{\tau p}{1+\tau p^2/s}
 \le\frac{\tau p}{1+(\tau-7/6)p^2}
 \le\frac{5.48p}{1+(5.48-7/6)p^2}
 \le\frac{1.27p}{p^2+0.23},
\]
where the fraction $\tau p/(1+(\tau-7/6)p^2)$ increases in
$\tau$ since $1-7p^2/6>0$. For the last inequality, cross
multiplication leaves $0.0096-(31/15000)p^2>0$.
If $t\ge e^4$, the preceding estimates at $y=e^4$ give
$4\le\sqrt{6.5}/2$, which is impossible. Hence they hold all
the way to the finite endpoint $t$. This proves \eqref{sg:eq:smallt}.

Finally, write $r=(\beta-1)/(\beta+1)$ and $p_0=\min\{p,1/2\}$.
The tangent of $G$ at one towards $-b$ gives
\[
 \frac{2p}{\beta-1}\le
 \frac{2\alpha}{1+b}+\delta(1-H_C).
\]
Since $p_0\le1/2$ and $h_0\ge D$, \eqref{sg:eq:fullbound}
implies $H_C\ge(1+\alpha)p_0$. Substitute this and
$p\ge p_0$ in the tangent inequality. Using
$2/(\beta-1)=1/r-1$ gives
\[
 p_0/r\le1+\alpha^2 p_0
           -\alpha\tanh(\alpha\log(\beta)/2)
 \le1+\alpha^2(p_0-r)
\]
by concavity of $\tanh$. Thus $(p_0-r)(1-\alpha^2r)\le0$,
as required.
\end{proof}

\begin{lemma}[Distance to the partner]\label{sg:le:logbeta}
\lean{mapping/vendor/EntropyRealPowers/LastPair,mapping/vendor/EntropyRealPowers/LastBeta}
We have
\begin{equation}\label{sg:eq:hcestimate}
              \frac{\delta H_C}{p}\ge1-w-\frac1{18}
\end{equation}
and
\begin{equation}\label{sg:eq:logbeta}
                         \log\beta\ge 2p .
\end{equation}
\end{lemma}
\begin{proof}
If $p\le1/M_0$, we have $H_C\ge(1+\alpha)p$ and the first
bound holds even without the last term. Otherwise $p<P$
and $H_C\ge h_0=(1+\alpha)/M_0$, so that
\[
       \frac{\delta H_C}{p}\ge\frac{1-w}{P M_0}
                 \ge1-w-\frac1{18}
\]
by \eqref{sg:eq:cutlater}.

For $p\le1/2$, \eqref{sg:eq:betap} gives $\log\beta\ge
2\operatorname{arctanh}p\ge2p$.
For $p>1/2$, put $r=(\beta-1)/(\beta+1)$.
Retaining the actual values of $p$ and $H_C$ in the
tangent estimate for \eqref{sg:eq:betap} gives
\[
 (p-r)(1-\alpha^2 r)
 \le r((1-\alpha^2)p-\delta H_C)\le rp/18
\]
by the estimate for $\delta H_C/p$ in \eqref{sg:eq:hcestimate}.
If $\log\beta<2p$, then $r<\tanh p\le p-p^3/4<0.55$
by $p<3/5$ and the estimate for $\tanh$ in Chapter~\ref{sg:sec:positive}. The left side
would exceed $0.45p^3/4>p^2/18$, a contradiction.
\end{proof}

In what follows $c$ will denote a value of $1-\delta H$ on a branch.
For any real $c$ put
\[
 I_c(y)=\frac{2}{\alpha\coth(\alpha\log(y)/2)-c}
\]
for $y>1$ with positive denominator, and set $I_c(1)=0$.
Thus $I=I_w$. To see where $I_c$ comes from, take an
ordinary inverse $g$ and its signed inverse $G$, with
$c=1-\delta H(1)$. By \eqref{sg:eq:jet} we have
$k_G(1)=(c-\alpha)/(2\alpha)$. The tangent at one gives
\[
 \frac{|g(y)-g(1)|}{|g'(1)|}
 \ge \frac{y^\alpha-1}{\alpha(1-k_G(1)(y^\alpha-1))}
 =\frac{2}{\alpha (y^\alpha+1)/(y^\alpha-1)-c}=I_c(y).
\]
In particular $I_{a_1}$ is defined up to $t$ for the branch
of $A$. Using the corresponding derivative estimate
\eqref{sg:eq:der} with $u=\alpha\log(y)/2$ gives
\begin{equation}\label{sg:eq:actual}
 g_A'(y)\ge\lambda I_{a_1}'(y),\qquad
 y I_{a_1}'(y)=\frac1{(\cosh u-(a_1/\alpha)\sinh u)^2}\ge1 .
\end{equation}
Indeed $a_1\ge w$ and the positive expression in parentheses
is at most $\cosh u-\alpha\sinh u\le1$, as in
Lemma~\ref{sg:le:logspace}.

\section{An exclusion for the decreasing inverse}

\begin{lemma}[The last part of the decreasing inverse]\label{sg:le:excludepositive}
\lean{mapping/vendor/EntropyRealPowers/LastPositiveTail}
If $t_C\le t_A$, the last part at the meeting of $C$ has
negative orientation.
\end{lemma}

\begin{proof}
Suppose $C={\wordB}E$ at $t=t_C$, with $E$ positive. Write
$z_E=G_E(1)$. We have $z_E<t$ by monotonicity and $G_E(t^\alpha)=t$.
At the partner of $C$, the point $G_E(-b)$ is an intermediate
point and hence at least $\beta$. Thus $\beta\le G_E(-b)<z_E<t$.
The prefix ${\wordB}$ takes one to $z_E$ with intermediate points
above $t$. At the meeting these points exceed $t$, and they
cannot cross $t$ when the terminal value of the whole word
decreases to one. As in Lemma~\ref{sg:le:otherprefix}, the signed
inverse of ${\wordB}$ extends to $-t^\alpha$ with value at most $t$.
Since $H_{\wordB}(z_E)>0$ and $H_E(1)>0$, the tangents from $(z_E)^\alpha$
to $-t^\alpha$ and from $1$ to $-b$ give respectively
\[
 z_E|P_{\wordB}(z_E)|\le(t-1)/2,\qquad P_E(1)\le(z_E-\beta)/2 .
\]
For example, for ${\wordB}$ the factor multiplying $t-1$
in the tangent estimate is
\[
 \frac{\alpha(z_E)^\alpha}{t^\alpha+(z_E)^\alpha}
     +\frac{\delta}{2}(1-H_{\wordB}(z_E))\le\frac12 .
\]
For $E$ use $\alpha/(1+b)+\delta(1-H_E(1))/2\le1/2$.
Here $H_{\wordB}(z_E)>0$ follows from (i), and the sign for $E$
follows from (i) on the cycle of $t$, \eqref{sg:eq:turns}
and \eqref{sg:eq:dec}. Since $p=|P_{\wordB}(z_E)|P_E(1)$, multiplying
the estimates gives $4p\le(t-1)(1-\beta/z_E)$. Using $z_E<t$
we obtain
\begin{equation}\label{sg:eq:fourp}
 4p\le(t-1)(1-\beta/t).
\end{equation}
If $p\ge1/2$ then $\beta\ge3$ and $t<e^{4/3}<4$.
This contradicts \eqref{sg:eq:fourp}.

For $p<1/2$, substitute \eqref{sg:eq:betap} into
\eqref{sg:eq:fourp} and multiply by $1-p$. This gives
\[
 4p(1-p)\le2(\cosh U-1)-2p\sinh U,\qquad U=\log t .
\]
For $0\le U\le4/3$ we have
$2(\cosh U-1)\le U^2+0.09U^4$. Indeed after the term
$U^4/12$ the ratio of successive terms is at most
$(4/3)^2/30$. Also $U< (1.27/0.23)p<5.6p$. Hence
\begin{align*}
 4p(1-p)&\le U^2-2pU+0.09U^4-pU^3/3\\
 &\le1.06U^2-2pU .
\end{align*}
Use \eqref{sg:eq:smallt} to replace $U$ by $1.27p/(p^2+0.23)$
on the right, since the quadratic is increasing where it is
positive and $U>0$. We obtain
\[
 0\ge4(1-p)(p^2+0.23)^2+2(1.27)p(p^2+0.23)-1.06(1.27)^2p .
\]
But the right side is at least
\[
 0.2116-1.338p+1.84p^2+0.70p^3+2p^4 .
\]
Replacing the last two terms by their tangent at $p=1/4$
gives a lower bound $0.166-1.082p+1.84p^2>0$ by its
negative discriminant. This contradiction proves the lemma.
\end{proof}

\section{An exclusion for the increasing inverse}

We use a consequence of the order of two landings on the same
periodic minimum $t$. Suppose the landings have length at most
$m$ and start at $z<z'$. If the first landing ${\wordB}$ is negative,
then
\begin{equation}\label{sg:eq:distinct}
 G_{\wordB}(-t^\alpha)\le z',\qquad t|P_{\wordB}(t)|\le (z'-z)/2 .
\end{equation}
Indeed the interior of the interval from $z$ to
$G_{\wordB}(-t^\alpha)$ goes strictly below $t$ at time $|{\wordB}|$
with all earlier images at positive times above $t$. This
follows by continuing the signed inverse, since the orbit
of $t$ avoids $[0,t)$. No point of that open interval can
start the second landing. By the tangent from $t^\alpha$
to $-t^\alpha$,
\[
 G_{\wordB}(-t^\alpha)-z\ge
       \frac{2t|P_{\wordB}(t)|}{1-\delta H_{\wordB}(t)}\ge 2t|P_{\wordB}(t)|.
\]
The denominator is positive by Lemma~\ref{sg:le:tangent} and
at most one since (i) applied to ${\wordB}$ itself gives $H_{\wordB}(t)>0$.
When the second landing is positive the same argument
gives $G_{{\wordB}'}(-t^\alpha)\ge z$ and
$t P_{{\wordB}'}(t)\le(z'-z)/2$ for that landing ${\wordB}'$.

\begin{lemma}[A negative last part for the increasing inverse]\label{sg:le:excludenegative}
\lean{mapping/vendor/EntropyRealPowers/LastNegativeTail,mapping/vendor/EntropyRealPowers/LastExtend}
If $t_A\le t_C$ and the last part at the meeting of $A$ is
negative, then $t_A=\beta<t_C$. More precisely, for a
negative cycle $N$ of minimum $\beta$ and an odd $d\ge1$,
\[
 C=N\overline N,\qquad A=CN^d ,
\]
where $\overline N$ is obtained by changing the last sign of $N$.
\end{lemma}

\begin{proof}
Suppose $A={\wordB}E$ at $t=t_A$, with $E$ negative. Thus $E$
consists of an odd number of turns around a negative cycle $N$
of minimum $t$ and ${\wordB}$ is negative. Put $r=|P_E(t)|$
and $z_A=g_A(t)$, $z_C=g_C(t)$. We have
$0<g_A(v)\le z_A\le z_C<t$. There is a landing from $z_C$
at $t$, namely $C$ when $t_A<t_C$, or the prefix of $C$ at
its meeting when $t_A=t_C$. If $z_A<z_C$, apply
\eqref{sg:eq:distinct} to the negative landing ${\wordB}$ from $z_A$.
We have $P_A(t)=r|P_{\wordB}(t)|$ and, by integration of
\eqref{sg:eq:scaledder}, $z_C-z_A\le s-(p+\lambda)U$. Thus
\[
 \lambda\le t P_A(t)
 \le r(z_C-z_A)/2\le r(s-(p+\lambda)U)/2
 \le r(s-2p\lambda)/2 ,
\]
since $U\ge\log\beta\ge2p$. As $N$ admits a landing, we have
$r\le |P_N(t)|\le1/\sqrt2$ by Lemma~\ref{sg:le:space} in its units.
Dividing by $p\lambda$ gives
$\tau\ge 2+2/(rp)>5.48$ since $p<4/7$, a contradiction.

Suppose $z_A=z_C$. The two landings agree since the first
time the common starting point reaches $t$ determines the
length and all the signs. In particular $t_A<t_C$,
as the prefix of $C$ in the case of simultaneous meetings
would be positive by Lemma~\ref{sg:le:excludepositive}.
Hence ${\wordB}=C$. If $\beta<t$ we claim
\begin{equation}\label{sg:eq:rbelow}
 r\le\sqrt{(1-\beta/t)/2}.
\end{equation}
At terminal point $t$ the intermediate points of $C$ exceed
$t$. Thus they stay above $t$ as we vary its signed argument
in $(-t^\alpha,t^\alpha)$, with weak inequality at the
endpoints. If $\beta=t$, then $\overline C=N^2$ by
Lemma~\ref{sg:le:partnerperiod}, so $C=N\overline N$ as asserted.

It remains to rule out $\beta<t$. The increasing inverse
$y\mapsto G_C(-y^\alpha)$ fixes $\beta$ and has derivative
less than one there by repulsion. It stays below the diagonal
up to $t$. Indeed a new fixed point would be a periodic
minimum with positive multiplier, and the derivative of the
inverse would again be less than one. This excludes a first
crossing from below. Thus $G_C(-t^\alpha)$ belongs to
$(\beta,t)$ and starts a
landing at $t$, by stopping at the first visit to $t$. As
in the proof of \eqref{sg:eq:gap}, a landing at $t$ for $N$
starts at most at $t(1-2|P_N|^2)$. This gives
\eqref{sg:eq:rbelow}.

Since $g_C$ is convex on $[1,t]$, we have
$1-z_C\ge(t-1)|g_C'(t)|$. Indeed $H_C(t)>0$ by (i)
and then \eqref{sg:eq:dec} applies. Now ${\wordB}=C$, so
$t|g_C'(t)|=tP_A(t)/r\ge\lambda/r$. By \eqref{sg:eq:scaledder}
we get
\[
 s=(1-z_C)+(z_A-x)
 \ge\lambda\left(\frac{1-1/t}{r}+U\right).
\]
Write $b'=\log\beta\ge2p$. Since $s/\lambda\le5.48p$,
\eqref{sg:eq:rbelow} implies
\[
 \sqrt2(1-e^{-U})
 \le 3.48p\sqrt{1-\beta/t}
 \le1.74 b'\sqrt{U-b'}
 \le\frac{3.48}{3\sqrt3}U^{3/2}.
\]
Here $1-\beta/t=1-e^{-(U-b')}\le U-b'$ and the maximum
of $b'\sqrt{U-b'}$ occurs at $b'=2U/3$.
But $\sqrt2(1-e^{-U})/U^{3/2}$ decreases by concavity of
$1-e^{-U}$, and is larger than $0.70$ at $U=1.28$ since
$e^{1.28}>25/7$. This contradicts $3.48/(3\sqrt3)<0.70$.
\end{proof}

\section{A double turn at the common endpoint}

\begin{lemma}[Excluding a double turn]\label{sg:le:double}
\lean{mapping/vendor/EntropyRealPowers/LastDouble}
The case $C=N\overline N$, $A=CN^d$ in
Lemma~\ref{sg:le:excludenegative} is impossible.
Consequently, if $t_A\le t_C$, the last part at the meeting
of $A$ is positive.
\end{lemma}

\begin{proof}
Suppose this case occurs. We will get a lower bound on
$\tau=(1-x)/(p\lambda)$ larger than $5.48$. To estimate
$1/p$ and $1-x$ we use the two ends of the same signed inverse.
Here $t=\beta$. At $t^\alpha$ the word of $C$ is
$N\overline N$, and at $-t^\alpha$ it is $N^2$. Write
$z=g_C(t)=g_A(t)$ and put
\[
 r=|P_N(t)|,\quad r_0=\min\{r,1/2\},\quad
 J=I(t),\quad U=\log t,\quad w=\alpha^2.
\]
By \eqref{sg:eq:smallt}, $0<U\le J<1.28$.

\subsubsection*{The derivative of the two turns}
The increasing inverse $\bar g_C(y)=G_C(-y^\alpha)$
fixes $t=\beta$ and $\bar g_C'(t)=r^2$.
We have $H_{N^2}(t)=(1-r)H_N(t)>0$ by (i). Therefore
$K_{\overline C}(t)>0$, and by \eqref{sg:eq:dec} the same is
true throughout $[1,t]$. Since $\bar g_C$ is increasing,
\eqref{sg:eq:curv} gives $\bar g_C''<0$. Thus its derivative
is at least $r^2$ on $[1,t]$, and integration gives the first
of the two bounds
\[
 t-\bar g_C(1)\ge r^2(t-1),\qquad
 \bar g_C(1)-1\ge\frac{2p}{1-\delta H_C}.
\]
The second inequality is the tangent from $1$ to $-1$.
Adding the two gives
\begin{equation}\label{sg:eq:doublep}
 \frac1p\ge\frac{2}{(t-1)(1-r^2)}+\frac{\delta H_C}p
 \ge\frac{2}{(t-1)(1-r^2)}+1-w-\frac1{18}.
\end{equation}
For the last bound use \eqref{sg:eq:hcestimate}.

We now estimate $1-z$. Let $t\beta_N$ be the partner of $N$.
By \eqref{sg:eq:betap} applied to $N$ in its units,
$\beta_N\ge(1+r_0)/(1-r_0)$. That estimate uses only
$H_N(t)\ge(1+\alpha)r_0$, which holds by (ii) and $h_0\ge D$.
We make explicit the two segments of the word $C=N\overline N$.
At terminal point $t$, the prefix $N$ of $C$ takes $z$ to
$G_N(-t^\alpha)\in(t,t\beta_N)$, with intermediate points
above $t\beta_N$ by Lemma~\ref{sg:le:partner}. Its $H$ is
positive by (i), since $0<z<t<G_N(-t^\alpha)$.
The last part $\overline N$ has positive $H$ at $t\beta_N$,
since it consists there of turns around a cycle of period at most
$|N|$, to which we apply (i) and \eqref{sg:eq:turns}.
In \eqref{sg:eq:split} the factor multiplying the $H$ of the
prefix is positive, since $\overline N$ is positive.
Apply \eqref{sg:eq:transfer} to $\overline N$ with $t\beta_N$
as unit. This gives
\[
 H_C(t)\ge H_{\overline N}(t)\ge h(1/\beta_N)
 =\frac{1+\alpha}{1+\alpha\coth(\alpha\log(\beta_N)/2)}
 \ge (1+\alpha)\frac{r_0}{1+r_0}.
\]
For the last inequality use $\alpha\coth(\alpha u)\le\coth u$
for $u>0$ and
\[
 \coth(\log(\beta_N)/2)=(\beta_N+1)/(\beta_N-1)\le1/r_0 .
\]

The tangent from $t^\alpha$ to $1$ and $A=CN^d$ give
\begin{align*}
 1-z&\ge
 \frac{2t|g_C'(t)|}{\alpha\coth(\alpha U/2)+1-\delta H_C(t)},\\
 t|g_C'(t)|&=tP_A(t)/r^d\ge\lambda D(J)/r .
\end{align*}
As $2/J=\alpha\coth(\alpha U/2)-w$, we obtain
\begin{align}
 1-z
 &\ge\frac{\lambda J}r
 \frac{D(J)}{1+(1+w-(1-w)r_0/(1+r_0))J/2}
 \ge\frac{\lambda J}r\frac1{1+J/(2(1+r_0))}.
 \label{sg:eq:doublez}
\end{align}
Indeed the denominator of the middle fraction is
$1+J/(2(1+r_0))+wJ(1+2r_0)/(2(1+r_0))$. Since
$D(J)\ge1+2wJ/3$ by $J<4/3$ and
$(1+2r_0)/(2(1+r_0))\le2/3$, it is at most
$D(J)(1+J/(2(1+r_0)))$.

Adding $z-x\ge\lambda J$ to \eqref{sg:eq:doublez} and dividing
by $m_1$ gives
\begin{equation}\label{sg:eq:doubleneed}
 5.48\ge\tau\ge
 \frac Jp\left(1+\frac1{r(1+J/(2(1+r_0)))}\right).
\end{equation}

\subsubsection*{A lower bound for the same expression}
Use $\coth u\le1/u+u/3$, proved in Chapter~\ref{sg:sec:positive},
and $U<4/3$ to get
\[
 \frac{2}{J}\le\frac2U-w(1-U/6)\le\frac2U-\frac79w.
\]
Also $2/U\le 2/J+w$, so $U\ge3J/5$ by $J\le4/3$.
By the proof of Lemma~\ref{sg:le:coth},
with $y=0$ and $z=U/2<1$ in the integral estimate, we have
$\coth(U/2)\ge 2/U+5U/32$ since $U/2<1$. Hence
\[
 \frac{2J}{t-1}=J(\coth(U/2)-1)
 \ge 2-J+\frac79wJ+\frac3{32}J^2 .
\]
Multiply \eqref{sg:eq:doublep} by $(1-r^2)J$ and substitute
this lower bound. Collecting the coefficients of $J$ gives
\begin{equation}\label{sg:eq:doublelower}
 \frac{(1-r^2)J}{p}\ge
 2-\left(\frac1{18}+\frac{17}{18}r^2+w(2/9-r^2)\right)J
 +\frac3{32}J^2 .
\end{equation}

If $r^2\le2/9$, the coefficient in parentheses is at most
$5/18$. Completing the square yields a lower bound of
$2-(5/18)^2(8/3)>1.79$. We also have
\[
 \frac1{1-r^2}\left(1+\frac1{r(1+J/(2(1+r_0)))}\right)
 \ge3.09 .
\]
For $r\le1/3$ the numerator is at least $1+0.6/r$ and
$3.09r^3-2.09r+0.6$ is decreasing and positive on
$[0,1/3]$. For $r\ge1/3$ the numerator is at least
$1+2/(3r)$. Applying the arithmetic-geometric mean inequality
to $1/(3r),1/(3r)$ and $3.09r^2$ gives
$2/(3r)+3.09r^2\ge3(3.09/9)^{1/3}>2.09$.
This contradicts \eqref{sg:eq:doubleneed}, since $1.79(3.09)>5.48$.

If $r^2\ge2/9$, drop the term involving $w$ in
\eqref{sg:eq:doublelower}. The resulting quadratic decreases
for $0\le J\le1.28$, so its value is at least
$2.08-1.21r^2$. Also $r_0\ge\sqrt2/3$ and $J\le1.28$ give
\[
 \frac{1}{1+J/(2(1+r_0))}\ge0.69 .
\]
Thus \eqref{sg:eq:doubleneed} requires
$(2.08-1.21r^2)(r+0.69)\le5.48r(1-r^2)$ or
\[
 F(r):=4.27r^3-0.8349r^2-3.40r+1.4352\le0 .
\]
But $F''>10$ for $r\ge\sqrt2/3$, $F(0.58)>0.015$
and $|F'(0.58)|<0.06$. Taylor's formula gives
$F(r)\ge F(0.58)-F'(0.58)^2/20>0$, a contradiction.
\end{proof}

\section{When the shorter cycle meets first}

The two increasing branches obtained at the next meeting
cannot start in disjoint intervals. Here it is important to
continue one of them up to the partner of the new cycle.

\begin{lemma}[Identification of the prefix]\label{sg:le:prefix}
\lean{mapping/vendor/EntropyRealPowers/LastExtend}
If $t_C<t_A$, there is a negative cycle $N$ of minimum $t=t_C$
and integers $j\ge0$ and $d\ge1$, with $d$ odd, such that
\[
 C=A\overline N^{\,j} N^d .
\]
In particular $A$ is a proper prefix of $C$.
\end{lemma}

\begin{proof}
By Lemma~\ref{sg:le:excludepositive} we have $C={\wordB}N^d$
with ${\wordB}$ positive and $d$ odd. Put $r=|P_N(t)|$ and
let $t\beta_N$ be the partner of $N$ in our units.
Both $A$ and ${\wordB}$ give positive landings at $t$ from
$z_A=g_A(t)$ and $z_C=g_C(t)$, respectively. Indeed
$t_C<t_A$ gives the intermediate inequalities for $A$,
and ${\wordB}$ stops at the first intermediate visit to $t$ in $C$.
Also $0<g_A(v)\le z_A\le z_C<t$.
If $z_A=z_C$, the landings agree, giving the result with
$j=0$. Suppose $z_A<z_C$.

By \eqref{sg:eq:space} the ordinary inverse of $A$ continues to
$t\beta_N$. Its intermediate points stay above $t$ for terminal
values in $(t,t\beta_N)$. Since $0<z_A<t$, we can choose $y$
slightly larger than $t$ so that
\[
        t<y<G_N(-t^\alpha),\qquad 0<g_A(y)<t.
\]
Taking $t$ as unit, the segments ending at $t$ and $y$ are the
two realizations in Proposition~\ref{sg:pr:allcomparison} for $N$.
The estimate on $N$ holds by (ii) since $|N|<|C|<m$.
Thus $H_N(t)\ge rH_A(t)$.
As in the proof of Proposition~\ref{sg:pr:central}, use the tangent
for $A$ from $t^\alpha$ towards $(t\beta_N)^\alpha$ and
multiply the resulting displacement in units of $t$ by $t$.
We obtain
\[
 g_A(t\beta_N)-z_A\ge2r t P_A(t)\ge2r\lambda.
\]
On the other hand by \eqref{sg:eq:scaledder},
\[
 z_C-G_{\wordB}(-t^\alpha)\ge2t P_{\wordB}(t)
 = 2t|g_C'(t)|/r^d\ge 2p/r .
\]
Here the first inequality follows by the tangent for ${\wordB}$
towards $-t^\alpha$ and $H_{\wordB}(t)>0$.
If $g_A(t\beta_N)\le G_{\wordB}(-t^\alpha)$, addition gives
\[
 s\ge z_C-z_A\ge2r\lambda+2p/r\ge4\sqrt{p\lambda},
\]
contrary to $s\tau=s^2/m_1\le6.5$.

By \eqref{sg:eq:distinct} we have
$z_A\le G_{\wordB}(-t^\alpha)<g_A(t\beta_N)$. Choose
$y\in[t,t\beta_N)$ such that $g_A(y)=G_{\wordB}(-t^\alpha)$.
Starting at this point the orbit reaches $t$ after $|{\wordB}|$
steps and reaches $y$ after $|A|$ steps, with intermediate
points of the latter segment above $t$. Thus $|A|\le|{\wordB}|$.
If the lengths were equal, we would have $y=t$ and the same
segment would have both the positive word $A$ and the negative
word $\overline {\wordB}$. Thus $|A|<|{\wordB}|$. Its first $|A|$ signs
are the same in $\overline {\wordB}$ and ${\wordB}$, so $A$ is a proper
prefix of ${\wordB}$. When we move the signed argument of ${\wordB}$ from
$-t^\alpha$ to $t^\alpha$, the point at time $|A|$ stays below
$t\beta_N$, since a visit to $t\beta_N$ would give a final
image at least $t\beta_N$. At the positive argument this point
is strictly above $t$. The description of visits in Chapter~\ref{sg:sec:partner}
applied to $N$ now gives ${\wordB}=A\overline N^{\,j}$ with $j\ge1$.
\end{proof}

\begin{proposition}[Order of the two meetings]\label{sg:pr:AN}
\lean{mapping/vendor/EntropyRealPowers/LastExtend}
For a longest sequence \eqref{sg:eq:chain} we have $t_A\le t_C$.\index[subject]{first meeting!order of two meetings}
The last part of $A$ at this meeting is positive.
\end{proposition}

\begin{proof}
Suppose $t_C<t_A$. We will show $C=A N$ with $N$ negative
and $A$ landing at $t_C>\beta$ from a strictly positive
point. This will extend \eqref{sg:eq:chain} by one more splitting.

Write $C={\wordB} N^d$ with ${\wordB}=A\overline N^{\,j}$ as in
Lemma~\ref{sg:le:prefix}. Let ${\leftpre}_N$ and $\beta_N$ be the two
endpoints of \eqref{sg:eq:partner} for $N$ in the units of $t$.
Put
\[
 r=|P_N(t)|,\quad z_A=g_A(t),\quad z_C=g_C(t),\quad
 n=t|P_C(t)|,\quad m_1=p\lambda .
\]
By \eqref{sg:eq:scaledder}, $n\ge p$. In all cases $A$ is a
positive landing at $t$. As in the proof of Lemma~\ref{sg:le:prefix}
it follows that
\begin{equation}\label{sg:eq:nextroom}
 z_A+2r tP_A(t)\le g_A(t\beta_N)\le t {\leftpre}_N,\qquad
 1-{\leftpre}_N\ge2r^2.
\end{equation}

Suppose $j\ge1$. Then $z_C>z_A$ and as in the proof of
Lemma~\ref{sg:le:prefix} we have $z_C-z_A\ge2tP_{\wordB}(t)\ge2p/r$.
Also $z_C\ge g_A(G_N(-t^\alpha))$. Indeed, to compute $z_C$
we apply the increasing inverse of $\overline N$ to $t$
exactly $j$ times and then apply $g_A$. The successive values
increase, starting with $G_N(-t^\alpha)>t$.
The tangent for $A$ from $t^\alpha$ to $G_N(-t^\alpha)^\alpha$
gives $z_C-z_A\ge2r tP_A(t)\ge2r\lambda$.
Indeed in \eqref{sg:eq:grow} one can use $t_1$ in place of $b$
in the proof of \eqref{sg:eq:nextroom}, since
$H_N(t)\ge rH_A(t)$. Taking the geometric mean of $2r\lambda$
and $2p/r$ gives $z_C-z_A\ge2\sqrt{m_1}$. As $g_C$ decreases,
$z_C\le1$. Also $z_A-x\ge\lambda U\ge2m_1$, so
$s\ge2\sqrt{m_1}+2m_1$. Subtract $2m_1$, square and divide by
$m_1$, using $m_1=s/\tau$. We get
\[
 4\le s\tau(1-2/\tau)^2\le6.5(1-2/5.48)^2<4 .
\]
Thus $j=0$ and $z_A=z_C=z$.

If $d\ge3$, then $tP_A(t)=n/r^d$. By \eqref{sg:eq:nextroom},
$t-z\ge t(1-{\leftpre}_N)+2n/r^{d-1}$. Since $n\ge p$ and $r<1$,
\[
 t-z\ge 2tr^2+2p/r^2\ge4\sqrt{pt}.
\]
At the meeting $H_C(t)\ge0$ by \eqref{sg:eq:comp} applied to
the splitting formula, since $H_N(t)\ge rH_A(t)$ and
$d$ is odd. By \eqref{sg:eq:dec} the decreasing inverse of
$C$ is convex on $[1,t]$, so $1-z\le p(t-1)$. Hence
$4\sqrt{pt}\le t-z\le(1+p)(t-1)$. Divide by
$2\sqrt t(1+p)$ to get, with $U=\log t$,
\[
 \sinh(U/2)\ge\frac{2\sqrt p}{1+p}.
\]
But $U<1.28$ and $U<5.48p$ by \eqref{sg:eq:smallt}.
Since $\sqrt p/(1+p)$ increases for $0<p<1$, this requires
\[
 \frac{\sinh(U/2)}{\sqrt U}\ge
 \frac{2\sqrt{5.48}}{5.48+U}.
\]
The left side increases and the right side decreases.
At $1.28$ the left side is below $0.61$ and the right side
exceeds $0.69$, a contradiction. The former bound follows
from the series for $\sinh(0.64)$ by bounding the tail
starting at degree three by a geometric series of ratio
$0.64^2/20$.

Hence $d=1$. As $z>0$ and $t_C>\beta$, the resulting
splitting $C=A N$ contradicts the maximality of $k$.
This proves $t_A\le t_C$. Lemmas~\ref{sg:le:excludenegative}
and~\ref{sg:le:double} give the last assertion.
\end{proof}


\chapter{A positive last part and the partner of the cycle}\label{sg:sec:joint}
\chaptermark{The positive last part of the prefix}
\stab{
\isym{A}{A}\isym{beta}{\beta}\isym{B}{\wordB}\isym{E}{E}\isym{g}{g}\isym{q}{q}\isym{e}{e}%
$A,\ \beta$&The prefix under test and the partner of the last negative cycle.\\
$\wordB,\ E$&The initial part and the turns in a splitting of $A$ at its own first meeting.\\
$g,\ q$&A positive landing inverse in units of its terminal point and its next meeting height in these units.\\
$e$&The number $\exp(1)$, a bound for the inverse derivative of a positive landing from a strictly positive point.\\
}

We prove that the meeting of $A$ occurs at the partner
$\beta$ of $C$. This determines the end of the word $A$.
We start with two estimates for positive landings.

The reason for studying positive landings is that at the
meeting of $A$ we can write $A={\wordB}E$ with $E$ positive by
Proposition~\ref{sg:pr:AN}. The prefix ${\wordB}$ is a positive landing.
Since $g_A'(t)=P_{\wordB}(t)P_E(t)$ and the inverse derivative of
the last part has modulus less than one, a lower bound on
$g_A'(t)$ forces the derivative of the prefix to be large.
We will prove an upper bound on this derivative. In this part
$e=\exp(1)$.

\section{A bound on the derivative of a landing}\index[subject]{landing!derivative}

\begin{lemma}[Derivative at a positive landing]\label{sg:le:eupper}
\lean{mapping/vendor/EntropyRealPowers/LastLandingScale,mapping/vendor/EntropyRealPowers/LastLandingMeet}
For a positive landing ${\wordB}$ from a strictly positive point
as in Lemma~\ref{sg:le:e} we have $P_{\wordB}(t)<e$. More precisely, let
$t$ be its terminal point, $g(y)=g_{\wordB}(ty)/t$ its inverse in
units of $t$ and $q$ its first meeting value in those units.
For finite $q$ we have
\begin{equation}\label{sg:eq:landingmeet}
                 q g'(q)\le e(q-g(q))/2 .
\end{equation}
\end{lemma}

\begin{proof}
We prove both assertions by induction on $|{\wordB}|$. There is no case of
length one by Lemma~\ref{sg:landingone}. At a finite meeting write
${\wordB}={\wordB}_1V$, where ${\wordB}_1$ is the prefix and $V$ consists of complete
turns. Put $z=g(q)$, so $0<z<q$. In these units ${\wordB}_1$ lands
at $q$ from $z$ and $g'(q)=P_{{\wordB}_1}(q)P_V(q)$. We show that
one factor has modulus at most $(1-z/q)/2$ and the other
has modulus less than $e$.

If the last part is negative, the prefix is negative.
Its inverse derivative has modulus at most $(1-z/q)/2$
by the tangent towards the opposite sign. Indeed its signed
inverse takes $-q^\alpha$ to a point at most $q$ and $H>0$
by (i) at the original landing on $q$. The last part has
inverse derivative of modulus less than one.

If the last part is positive, its inverse derivative is
at most $(1-z/q)/2$. Indeed, for a positive cycle $N$ at $q$
the opposite inverse of one period at $q$ starts at or above
$z$. Every point strictly between $G_N(-q^\alpha)$ and $q$
goes below $q$ without a visit to $q$, which excludes the
starting point of the landing. Thus the tangent as in
Lemma~\ref{sg:le:space} gives
$2qP_N(q)\le q-G_N(-q^\alpha)\le q-z$.
Additional turns decrease the derivative by repulsion.
For an even number of turns around a negative cycle $N$, the
same lemma and \eqref{sg:eq:gap} give $z\le q(1-2|P_N(q)|^2)$.
The prefix in these two cases is a shorter positive landing,
so its derivative is less than $e$ by induction. This proves
\eqref{sg:eq:landingmeet}.

We now bound $g'(1)=P_{\wordB}(t)$. If $g'(1)\ge e$,
Lemma~\ref{sg:le:e} gives $H_{\wordB}(1)\le1+\alpha$ in the new units.
Thus the proof of \eqref{sg:eq:scaledder} applies for
$1\le y\le\min\{e,q\}$ and yields $g'(y)\ge e/y$.
If $q\ge e$, integration gives $g(e)\ge g(1)+e>e$,
contrary to Lemma~\ref{sg:le:meeting}. If $q<e$, the same integration gives
$z\ge g(1)+e\log q>e\log q$, so
\[
 e\le qg'(q)\le\frac e2(q-z)
 <\frac e2(q-e\log q)\le e/2 ,
\]
where the last inequality uses $1\le q\le e$. This is a
contradiction.
\end{proof}

\section{Continuing a positive landing in the opposite direction}

We give a refinement of Lemma~\ref{sg:le:eupper}. If a positive inverse
has a large derivative, we can use the opposite sign on an interval
larger than the one given by the landing. To see this we use a
point on the original branch as an endpoint for the opposite one.

\begin{lemma}[A positive landing with large derivative]\label{sg:le:longlanding}
\lean{mapping/vendor/EntropyRealPowers/LastLandingScale}
Let ${\wordB}$ be a positive landing as in Lemma~\ref{sg:le:e}, using
the minimum of its target cycle as unit. Write $g$ for its
ordinary inverse, $z=g(1)>0$ and $\mu=g'(1)$. Put $w=\alpha^2$.
If $\mu\ge1.85$ and $w\le9/16$, then for $0<y\le1$ we have
\begin{equation}\label{sg:eq:longa}
 1-\delta H_{\wordB}(y)\ge w+(0.45+0.025w)w(1-w).
\end{equation}
Take $b_0=w$ or, if $\mu\ge1.85$, any
$b_0\in[w,1)$ with $1-\delta H_{\wordB}(1)\ge b_0$. Then
\begin{equation}\label{sg:eq:longdiag}
 \mu\le (e-z)\frac{\alpha\coth(\alpha/2)-b_0}{2}.
\end{equation}
\end{lemma}

\begin{proof}
Let $q$ be the finite first meeting of $g$.
We use \eqref{sg:eq:landingmeet} when $q$ is finite.

Suppose $\mu\ge1.85$. We claim that
\[
 q>e^{v_*},\qquad v_*=\frac43+\frac12\min\{w,9/16\}.
\]
Otherwise write $q=e^v$, so $0<v\le v_*<4$. As in the
proof of \eqref{sg:eq:scaledder}, $qg'(q)\ge\mu$ and
$g(q)\ge z+\mu I(q)>\mu I(q)$. Thus \eqref{sg:eq:landingmeet}
requires $e^v=g(q)+(q-g(q))>\mu(I(q)+2/e)$. By
$\alpha\coth(\alpha v/2)\le 2/v+wv/6$ we have
\[
 I(e^v)\ge\frac{v}{1-wv(1-v/6)/2}
 \ge v+wv^2(1-v/6)/2 .
\]
Consequently $e^v>1.85(v+2/e+wv^2(1-v/6)/2)$. We show
the reverse inequality. On $[0,4/3]$ the convex function
$e^v-1.85(v+2/e)$ is negative at both endpoints. On
$[4/3,v_*]$ use $v^2(1-v/6)/2\ge56/81$. With
$b'=\min\{w,9/16\}$ it suffices to check
\[
 e^v\le1.85(v+2/e+56b'/81).
\]
The difference of the left and right sides is convex in $v$.
At $4/3$ we are done, and at $v_*=4/3+b'/2$ it is convex in
$b'$. Thus the only new endpoint is $b'=9/16$, $v_*=155/96$.
The bounds $e^{4/3}<3.795$, $e^{155/96}<5.05$ and $e<49/18$
give the claim.

For $w\le9/16$ put $s=g(e^{v_*})$. Since
$s>\mu I(e^{v_*})$ and $1.85v_*=(37/15)(1+3w/8)$, taking
logarithms in the first lower bound for $I$ and using
$-\log(1-z)\ge z$ for $0\le z<1$ gives
\[
 \log s>\log(37/15)+\log(1+3w/8)+14w/27>0.9+0.85w.
\]
Here we used $v_*(1-v_*/6)/2\ge14/27$ and
$\log(1+d)\ge d/(1+d/2)$ for $d\ge0$, obtained by differentiation.
In fact $(3/8)/(1+3w/16)+14/27>0.85$ on this interval.
Note that $1<s<e^{v_*}$ by Lemma~\ref{sg:le:meeting}.
Continue from the signed argument $e^{\alpha v_*}$ down to
$-s^\alpha$. All intermediate points stay above $s$. Indeed,
an equality would give a terminal point at most $e^{v_*}$
after fewer than $|{\wordB}|$ steps starting at $s$, whereas all
intermediate points of the segment from $s$ to $e^{v_*}$
are greater than $e^{v_*}$. At $-s^\alpha$ the initial point
is below $s$ and the original landing is a witness since it
ends at one and all its intermediate points are above $s$.
The latter assertion follows from the same continuation
at signed argument $1$. Thus (i) gives $H>0$ at the opposite
end. Write $G=G_{\wordB}$. Then $k_G(-s^\alpha)\ge-\signsigma/s^\alpha$.
Applying \eqref{sg:eq:k} from $-s^\alpha$ to $y^\alpha$ as in
Lemma~\ref{sg:le:e}, we get
\[
 k_G(y^\alpha)\ge-\frac{\signsigma}
             {(1+\signsigma)s^\alpha+\signsigma y^\alpha}.
\]
In $1-\delta H_{\wordB}(y)=\alpha+2\alpha y^\alpha k_G(y^\alpha)$,
the resulting lower bound is smallest at $y=1$. Thus for
$0<y\le1$ and $L=0.9+0.85w$ we obtain
\begin{align*}
 1-\delta H_{\wordB}(y)
 &\ge\alpha\,\frac{(1+\alpha)s^\alpha-\delta}
                      {(1+\alpha)s^\alpha+\delta}\\
 &=w+\frac{\alpha(1-w)}{\coth(\alpha\log(s)/2)+\alpha}
 \ge w+w(1-w)\frac L{2+wL(1+L/6)} .
\end{align*}
Here we used the decrease of $\coth$ and its upper bound
at $\alpha L/2$. To get \eqref{sg:eq:longa} multiply by the
positive denominator. Since $L-2(0.45+0.025w)=0.8w$, it
suffices that $(0.45+0.025w)L(1+L/6)\le0.8$, which follows
by taking $w=9/16$.

We now prove \eqref{sg:eq:longdiag} for arbitrary $\mu$. Take
$J=I_{b_0}$ as defined before \eqref{sg:eq:actual}. Its denominator
is positive for $1<y\le e$, since
$\alpha\coth(\alpha\log(y)/2)\ge2$.
We have $b_0\le1-\delta H_{\wordB}(1)$, by Lemma~\ref{sg:le:e} when
$b_0=w$. Thus for $1\le y\le\min\{q,e\}$ the tangent bound
gives $g(y)\ge z+\mu J(y)$ since $I_c(y)$ increases with $c$.
The desired bound is exactly $\mu J(e)\le e-z$. If $q>e$
this follows from $g(e)<e$. If $q\le e$, the estimate
$q>e^{v_*}$ proved for $\mu\ge1.85$ implies $\mu<1.85$, so
$b_0=w$. Here $J=I$ is concave, since
$I'(y)=y^{-\delta}/(1+\delta(y^\alpha-1)/2)^2$ decreases.
As $qg'(q)\ge\mu$, \eqref{sg:eq:landingmeet} gives
$2\mu/e\le q-g(q)$. By convexity of $y-z-\mu I(y)$ on
$[1,e]$ we obtain
\[
 2\mu/e\le q-z-\mu I(q)\le\max\{1-z,e-z-\mu I(e)\}.
\]
If $\mu I(e)>e-z$, we would have $\mu\le e(1-z)/2$
and consequently $\mu I(e)\le e(1-z)(e-1)/2<e-z$,
since $I(e)\le e-1$ and $e<3$. This proves the claim.
\end{proof}

In particular, for every positive landing in this lemma,
taking $b_0=w$ and using the upper bound on $\coth$ gives
\begin{equation}\label{sg:eq:landingbound}
                \mu\le(1-5w/12)(e-z).
\end{equation}
When $P_{\wordB}(t)$ is large we will use \eqref{sg:eq:longa} to improve
this bound in Chapter~\ref{sg:sec:end}.

\section{The positive turns at the meeting}

\begin{lemma}[Separation of two minima]\label{sg:le:separate}
\lean{mapping/vendor/EntropyRealPowers/LastSeparation,mapping/vendor/EntropyRealPowers/LastWindowEstimates}
Let $E$ consist of one or more turns around a cycle of minimum
$t$, with $P_E(t)>0$. If $\beta<t$ is the minimum of a
periodic orbit, then
\[
 \beta\le G_E(-\beta^\alpha)<G_E(y^\alpha)<t
 \qquad (0<y<t).
\]
If $\beta=0$ we use the continuous extension of $G_E$ at zero.
\end{lemma}

\begin{proof}
First let $E$ be the shortest word of positive orientation
consisting of complete turns. It is one turn for a positive
cycle and two for a negative cycle. Its signed inverse exists
on $[-t^\alpha,t^\alpha]$. For one turn this follows from the
observation after Lemma~\ref{sg:le:meeting}. For two turns, first
apply the signed inverse of the last period. Its values lie
between $t$ and its partner, where the ordinary inverse of
the preceding period is defined by Lemma~\ref{sg:le:partner}.

The increasing ordinary inverse fixes $t$ with derivative in
$(0,1)$, so it lies above the diagonal just to the left of $t$.
If it met the diagonal again in $(0,t)$, at the last such
intersection its derivative would be at least one, violating
repulsion. Thus $G_E(y^\alpha)>y$ for $0<y<t$.
For $0<\beta<t$ start at $G_E(\beta^\alpha)>\beta$ and
decrease the signed argument to $-\beta^\alpha$. In the interior
of this interval the terminal value is below $\beta$, so the
initial point cannot cross $\beta$. Thus $G_E(-\beta^\alpha)
\ge\beta$. If $\beta=0$ this last bound follows by continuity
as $y\downarrow0$. Strict monotonicity gives the other two
inequalities in the statement. For additional turns compose
with copies of the increasing ordinary inverse just considered,
which maps $[\beta,t)$ into itself, with its continuous value
at zero understood.
\end{proof}

\begin{proposition}[Meeting at the partner]\label{sg:pr:partnerfirst}
\lean{mapping/vendor/EntropyRealPowers/LastExtend}
We have $t=t_A=\beta<t_C$ and $A={\wordB}\overline C^{\,j}$,\index[subject]{first meeting!at the partner}
where ${\wordB}$ is a nonempty positive landing at $t$ and $j\ge1$.
\end{proposition}

\begin{proof}
By Proposition~\ref{sg:pr:AN} we
can write $A={\wordB}E$ at $t=t_A$ with $P_E(t)>0$. As $A$
is positive, ${\wordB}$ is a positive landing at $t$ from $g_A(t)>0$.
Suppose $\beta<t$. Put
\[
 z_E=G_E(1),\quad h_1=\log(z_E/\beta),\quad
 E_0=et-g_A(t),\quad L=\lambda/E_0 .
\]
Here $z_E$ is the point at the junction of ${\wordB}$ and $E$ when
the word $A$ ends at one.
By \eqref{sg:eq:landingbound} applied with $t$ as unit,
$tP_{\wordB}(t)\le et-g_A(t)=E_0$. Also $\beta<z_E<t$ by
Lemma~\ref{sg:le:separate}. The estimate on $H_A(1)$ will use
both the position $z_E$ and the derivative $P_E(1)$ of this
point with respect to the terminal value.

\subsubsection*{The length of the interval from $\beta$ to $t$}
The tangent for $G_E$ from $1$ to $-\beta^\alpha$ gives
\[
 2P_E(1)\le(z_E-\beta)
 \left(1-\alpha\tanh(\alpha\log(\beta)/2)-\delta H_E(1)\right).
\]
Since $H_A(1)=H_E(1)+P_E(1)H_{\wordB}(z_E)/z_E$, we obtain
\begin{align*}
 a_1&\ge\alpha\tanh(\alpha\log(\beta)/2)
     +\frac{P_E(1)}{z_E}\left(\frac{2z_E}{z_E-\beta}-\delta H_{\wordB}(z_E)\right)\\
 &\ge \alpha^2\min\{p,1/2\}+ L\frac{z_E+\beta}{z_E-\beta}
 \ge\frac{\alpha^2U}6+\frac{2L}{h_1}.
\end{align*}
Here we used $\lambda=P_{\wordB}(z_E)P_E(1)$ and
$z_EP_{\wordB}(z_E)\le tP_{\wordB}(t)\le E_0$ by Lemma~\ref{sg:le:e}.
This gives $P_E(1)/z_E\ge L$, while $\delta H_{\wordB}(z_E)\le1$.
Also $\tanh(\log(\beta)/2)\ge\min\{p,1/2\}$ by
\eqref{sg:eq:betap}. For the last line use concavity of
$\tanh$, $U\le\min\{6p,3\}$ by \eqref{sg:eq:smallt}, and
$(z_E+\beta)/(z_E-\beta)=\coth(h_1/2)\ge2/h_1$.
Subtracting this lower bound on $a_1$ from
$\alpha\coth(\alpha U/2)\le2/U+wU/6$ gives
\[
 0<\frac2{I_{a_1}(t)}\le\frac2U-\frac{2L}{h_1},
 \qquad I_{a_1}(t)\ge U+\frac{U^2L}{h_1-UL}.
\]

We also have $t-z_E\ge(t-1)P_E(t)$, by concavity of the
ordinary inverse of $E$. Its $H$ at $t$ is positive, so
\eqref{sg:eq:dec} applies. Since $P_E(t)=P_A(t)/P_{\wordB}(t)\ge L$
by \eqref{sg:eq:actual} and $tP_{\wordB}(t)\le E_0$, we have
$\log(t/z_E)\ge(t-z_E)/t\ge (1-e^{-U})L$. Consequently
\[
 h_1=U-\log\beta-\log(t/z_E)\le U-2p-(1-e^{-U})L
\]
by \eqref{sg:eq:logbeta}. In particular $U>2p$. Integrating
\eqref{sg:eq:actual} and \eqref{sg:eq:scaledder} from $1$ to
$t$ and using $g_A(t)\le g_C(t)$ gives
\[
 s\ge pU+\lambda I_{a_1}(t).
\]
Divide by $p\lambda$ and put $z=U/p>2$ and $d=1+(1-e^{-U})/U$.
In the lower bound for $I_{a_1}(t)$ the denominator satisfies
\[
 0<h_1-UL\le U(1-2/z-dL).
\]
Using this upper bound and $L=\lambda/E_0$ gives
\begin{equation}\label{sg:eq:three}
 5.48\ge\tau\ge\frac U\lambda + z +
  \frac{z\lambda}{E_0(1-2/z)-d\lambda}.
\end{equation}
The denominator is positive by $h_1-UL>0$.

\subsubsection*{Using the displacement of the prefix}
We will show that \eqref{sg:eq:three} is impossible. The term
$E_0=et-g_A(t)$ contains the unknown $g_A(t)$. To remove it
use
\[
 g_A(t)\ge 1-s+\lambda U
          \ge 1-\lambda U(5.48/z-1),
\]
where $s=\tau p\lambda$ and $z=U/p$. Put $M'=e^{1+U}$ and
\[
 d'=d-U\,\frac{(5.48-z)(z-2)}{z^2}.
\]
Then $E_0(1-2/z)-d\lambda\le (M'-1)(1-2/z)-d'\lambda$.
The maximum of $(5.48-z)(z-2)/z^2$ on $[2,5.48]$ is
$(5.48-2)^2/(8\cdot5.48)<0.277$, by completing the square
in $1/z$. Thus
\begin{equation}\label{sg:eq:threeprime}
 5.48\ge \frac{U}{\lambda}+z+
       \frac{z\lambda}{(M'-1)(1-2/z)-d'\lambda},
 \qquad d'\ge 1+\frac{1-e^{-U}}{U}-0.277U.
\end{equation}

For $0.30\le U\le1.28$ take lower bounds $a$ for $U/(M'-1)$
and $b$ for $d'$ as follows,
\[
\begin{array}{c|cc}
 U&a&b\\\hline
 [0.30,0.50]&0.112&1.6\\
 {[0.50,1.28]}&0.14&1.2
\end{array}
\]
To check the first column it suffices to compare $U$ and
$a(e^{1+U}-1)$ at both endpoints, by convexity. For the second
use the decrease of $(1-e^{-U})/U$. Put
\[
 q=\frac{U}{(M'-1)(1-2/z)},\qquad u=\sqrt{(z-2)/a}.
\]
The last fraction of \eqref{sg:eq:threeprime} is
$zq/(U/\lambda-d'q)$ with positive denominator, and
$q\ge az/(z-2)=z/u^2$. Split $U/\lambda$ as
$d'q+(U/\lambda-d'q)$ and apply the arithmetic-geometric mean
inequality to the second term and the fraction. We get
\begin{align*}
 5.48&\ge z+d'q+2\sqrt{zq}\\
 &\ge(2+a u^2)(1+2/u+b/u^2)\\
 &\ge 2+ab+3(4a)^{1/3}+3(2ba^2)^{1/3}.
\end{align*}
In the last line group $au^2+2/u+2/u$ and
$au+au+2b/u^2$. The lower bounds in the two rows exceed
$5.50$ and $5.72$, respectively.

For $0<U\le0.30$ we have $d'\ge1.7$. Drop $U/\lambda$
in \eqref{sg:eq:threeprime} and solve for $\lambda$ to get
\[
 \frac{\lambda}{M'-1}
 \le\frac{(5.48-z)(z-2)}{z(1.7\cdot5.48-0.7z)}<\frac18 .
\]
For the strict inequality cross multiply. The quadratic
$(8-0.7)z^2-(8(5.48+2)-1.7\cdot5.48)z+16\cdot5.48$
has negative discriminant and positive leading coefficient.
As $e^{1.30}<3.68$ we obtain $\lambda<0.34$.

Now $x<\lambda-\lambda\log\lambda$. Indeed for $x>0$ integrate
$g_A'(y)\le\lambda/y$ from $\lambda$ to one and use
$g_A(\lambda)<\lambda$ by \eqref{sg:eq:subdiag}. For $x\le0$
the right side is positive. Thus
\[
 0.86<1/\lambda+\log\lambda-1
      <s/\lambda=p\tau<2.74 U\le0.822,
\]
where the first inequality follows by evaluating the decreasing
function at $0.34$. This proves that $\beta<t$ is impossible.

Thus $t_A=\beta<t_C$. By Lemma~\ref{sg:le:partnerperiod},
$\overline C$ is the shortest positive word of full turns
around the cycle of $\beta$. As $E$ is positive, it is a
repetition of $\overline C$.
\end{proof}


\chapter{Using both sides of the signed inverse at the partner}\label{sg:sec:both}
\chaptermark{Both sides of the signed inverse}
\stab{
\isym{t}{t}\isym{U}{U}\isymdef{B 0}{{\wordB}_0}\isym{Z}{Z}\isym{L}{L}\isymdef{lambda}{\protect\bar\lambda}\isym{E}{E}\isym{F}{F}%
$t,\ U$&The common value $t_A=\beta$ and its logarithm.\\
$ {\wordB}_0,\ Z$&The word obtained by deleting the last full turn and the point $G_C(-1)$ joining it to this turn at height one.\\
$L,\ \bar\lambda$&The derivative of the prefix in logarithmic input and that of the last inverse in logarithmic input and output.\\
$E,\ F$&Lower bounds for displacements of the two inverse branches, the second in units of $m_1$.\\
}

We will prove that the meeting at the partner described in
Proposition~\ref{sg:pr:partnerfirst} requires $\log t>0.48$.
We first estimate the lengths of three intervals and the
displacements of the two inverse branches on $[1,t]$. We
use these estimates directly for small $\log t$. In
Chapter~\ref{sg:sec:end} we combine them by the arithmetic-geometric
mean inequality to exclude the remaining values of $\log t$.

\section{Three intervals}\index[subject]{signed inverse!at the partner}

Here $t=t_A=\beta$, and $A={\wordB}\overline C^{\,j}$, $j\ge1$.
We estimate the product $p\lambda$ from above. The idea is
to divide the interval $[1,t]$ at $G_C(0)$ and $Z=G_C(-1)$,
as in Figure~\ref{fig:partner}. We use the tangent at $1$
on the first interval and the tangent
at $-1$ on the other two. The same derivative at $-1$ occurs in
the two estimates, which is useful when we add the logarithms
of the three length ratios.

We single out the last copy of $\overline C$ in $A$.
When the terminal point is one this copy starts at $Z$,
so the preceding prefix ends at $Z$. We now use $L$ for
the derivative of this prefix with respect to $\log y$ at
$y=Z$. Put
\[
 {\wordB}_0={\wordB}\overline C^{\,j-1},\quad
 \bar g(y)=G_C(-y^\alpha),\quad
 L=Z P_{{\wordB}_0}(Z),\quad \bar\lambda=\frac{\bar g'(1)}{Z}.
\]
Both derivatives can be written using $u=\log y$,
\[
 L=\left.\frac{d}{du}g_{{\wordB}_0}(e^u)\right|_{u=\log Z},
 \qquad \bar\lambda=\left.\frac{d}{du}\log\bar g(e^u)\right|_{u=0}.
\]
Thus $\bar\lambda$ measures the change in the logarithm of
the point joining ${\wordB}_0$ to $\overline C$ when we vary the
logarithm of the endpoint of $A$. The factor $L$ converts
this change into the displacement of the initial point.
By the chain rule
\[
 g_A(y)=g_{{\wordB}_0}(\bar g(y)),\qquad \bar g(1)=Z,\qquad
                         \lambda=L\bar\lambda.
\]

\begin{lemma}[The derivative of the prefix]\label{sg:le:prefixder}
\lean{mapping/vendor/EntropyRealPowers/LastExtend,mapping/vendor/EntropyRealPowers/LastTurnPrefix}
For $1\le y\le t$ we have
\begin{equation}\label{sg:eq:prefixder}
 0<1-\delta H_{{\wordB}_0}(y)<1,\qquad
 L\le tP_{\wordB}(t)\bar g'(t)^{j-1}<et .
\end{equation}
\end{lemma}
\begin{proof}
For $j=1$ we have ${\wordB}_0={\wordB}$, a positive landing from a strictly
positive point. Lemma~\ref{sg:le:e} gives
$1-\delta H_{\wordB}(y)\ge w>0$, and $H_{\wordB}(y)>0$ follows from
(i) at $t$ and \eqref{sg:eq:dec}. We also have
$H_{\overline C}(y)>0$ for $1\le y\le t$. Indeed
$\overline C$ consists at $t$ of one or two turns about
a cycle of period at most $|C|$, so use (i),
\eqref{sg:eq:turns} and \eqref{sg:eq:dec} again.

Suppose now $0<\delta H_V<1$ on $[1,t]$ for a prefix $V$
already obtained. Since $\bar g$ maps $[1,t]$ into itself,
\eqref{sg:eq:split} gives
\[
 0<\delta H_{V\overline C}(y)
   =\delta H_{\overline C}(y)
       +\frac{y\bar g'(y)}{\bar g(y)}\delta H_V(\bar g(y))
   <\delta H_{\overline C}(y)+\frac{y\bar g'(y)}{\bar g(y)} .
\]
The last expression is less than one. Indeed the tangent at
$-y^\alpha$ towards $y^\alpha$ gives
\[
 1-\delta H_{\overline C}(y)
 \ge\frac{2y\bar g'(y)}{\bar g(y)-g_C(y)}
 >\frac{y\bar g'(y)}{\bar g(y)}
\]
since $g_C(y)\ge {\leftpre}>0$. This proves the first assertion by
induction. By \eqref{sg:eq:curv},
\[
 \frac{d}{dy}\big(yP_{{\wordB}_0}(y)\big)
           =(1-\delta H_{{\wordB}_0}(y))P_{{\wordB}_0}(y)>0 .
\]
Thus $L\le tP_{{\wordB}_0}(t)=tP_{\wordB}(t)\bar g'(t)^{j-1}$ since
$\bar g(t)=t$. Now $\bar g'(t)<1$ by repulsion and
$P_{\wordB}(t)<e$ by Lemma~\ref{sg:le:eupper}.
\end{proof}

We use $U=\log t$ and write the three logarithmic derivatives
$1-\delta H$ at the indicated terminal points as $c,c_-,\nu$.
The other constants depend only on $U$ and the order. Put
\[
 \begin{gathered}
 U=\log t,\quad d=\alpha\coth(\alpha U/2),\quad
 R_0=\frac{U}{6\tanh(U/6)},\qquad
 Q=\frac{U(d+\alpha)}2,\\
 c=1-\delta H_C,\qquad c_-=1-\delta H_{\overline C}(1),\qquad
 \nu=1-\delta H_{{\wordB}_0}(Z).
 \end{gathered}
\]
Thus $Q=\alpha U/(1-e^{-\alpha U})$. Applying
\eqref{sg:eq:split} to $A={\wordB}_0\overline C$ gives
\[
 H_A(1)=H_{\overline C}(1)+\bar\lambda H_{{\wordB}_0}(Z),\qquad
 a_1=c_--(1-\nu)\bar\lambda .
\]
The tangents for $G_C$, $G_{\overline C}$ and $G_A$ give
positive denominators for $I_c(t)$, $I_{c_-}(t)$ and
$I_{a_1}(t)$, respectively.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \x/\lab in {0/{1},4.88/{G_C(0)},9.42/{Z},13.78/{t}}{
   \node[above] at (\x,3.65){$\lab$};
   \draw[guide] (\x,3.25)--(\x,.68);
   \node[dot] at (\x,3.45){};
 }
 \draw[primary,line width=2pt] (0,3.45)--(4.88,3.45);
 \draw[second,line width=2pt] (4.88,3.45)--(9.42,3.45);
 \draw[minor,line width=2pt] (9.42,3.45)--(13.78,3.45);
 \node[sea] at (2.44,2.62){$\log G_C(0)$};
 \node[copper] at (7.15,2.62){$\log(Z/G_C(0))$};
 \node[orchid] at (11.6,2.62){$\log(t/Z)$};
 \node[sea] at (2.44,1.38){$\dfrac{p}{c+p+\alpha}$};
 \node[copper] at (7.15,1.38){$\dfrac{\bar\lambda}{c_-+\alpha-\bar\lambda}$};
 \node[orchid] at (11.6,1.38){$\dfrac{\bar\lambda}{d-c_-+\bar\lambda}$};
 \draw[decorate,decoration={brace,amplitude=4pt,mirror},ink] (0,.46)--(13.78,.46)
   node[midway,below=7pt] {Sum at most $3\tanh(U/6)$};
\end{tikzpicture}
\caption[Three intervals and one derivative at the joining point]{The
top line gives the endpoints in the $y$ coordinate. The middle
line measures lengths in $\log y$. Under each length we show
a lower bound on the hyperbolic tangent of half that length.
The adjacent estimates on the right use the same
$\bar\lambda$. The drawing shows the order of the points.}\label{fig:tanhlogs}
\end{bookfigure}

\begin{lemma}[The three lengths]\label{sg:le:threelogs}
\lean{mapping/vendor/EntropyRealPowers/LastExtend}
Put $h=(c_-+\alpha-\bar\lambda)/(d+\alpha)$. Then $0<h<1$ and
\begin{equation}\label{sg:eq:widths}
 \frac{2p}{U(c+p+\alpha)}
    +\frac{\bar\lambda}{Qh(1-h)}
 \le\frac{1}{R_0},\qquad
 I_{a_1}(t)=\frac{U}{Q(1-h)-\nu \bar\lambda U/2}.
\end{equation}
In particular,
\begin{equation}\label{sg:eq:widthproduct}
 p\lambda\le \frac{L(c+p+\alpha)UQ}{32 R_0^2}.
\end{equation}
\end{lemma}

\begin{proof}
The two tangents towards zero and the tangent from $-1$
towards $-t^\alpha$ give
\[
 G_C(0)\ge1+\frac{2p}{c+\alpha},\quad
 \frac{G_C(0)}Z\le 1-\frac{2\bar\lambda}{c_-+\alpha},\quad
 \frac tZ\ge1+\frac{2\bar\lambda}{d-c_-}.
\]
For example $G_C'(-1)=-Z\bar\lambda/\alpha$ and
$k_{G_C}(-1)=(\alpha-c_-)/(2\alpha)$. The lower chord
estimate from $-1$ to zero gives
\[
 Z-G_C(0)\ge\frac{Z\bar\lambda/\alpha}{1-k_{G_C}(-1)}
            =\frac{2Z\bar\lambda}{c_-+\alpha}.
\]
For the tangent from $-1$ to $-t^\alpha$ use
$2\alpha/(t^\alpha-1)=d-\alpha$.
Thus $c_-+\alpha>2\bar\lambda$ and $d>c_-$, so $0<h<1$.

The points $1<G_C(0)<Z<t$ divide $[1,t]$ into three intervals.
In the coordinate $\log y$ their lengths add up to $U$. Apply
$\tanh$ to half of each length. On the middle interval, for
example, we get
\[
 \tanh\left(\frac12\log\frac{Z}{G_C(0)}\right)
 =\frac{1-G_C(0)/Z}{1+G_C(0)/Z}
 \ge\frac{\bar\lambda}{c_-+\alpha-\bar\lambda}.
\]
Using the other two bounds in the same way and the concavity
of $\tanh$ on the positive half-line gives
\[
 \frac{p}{c+p+\alpha}+\frac{\bar\lambda}{c_-+\alpha-\bar\lambda}
     +\frac{\bar\lambda}{d-c_-+\bar\lambda}\le 3\tanh(U/6).
\]
The last two denominators are $(d+\alpha)h$ and
$(d+\alpha)(1-h)$. This is the reason for the choice of $h$.
Add the two fractions and divide the inequality by $U/2$,
using $Q=U(d+\alpha)/2$ and $R_0=U/(6\tanh(U/6))$.
For the second equality of \eqref{sg:eq:widths} use
$d-a_1=(d+\alpha)(1-h)-\nu \bar\lambda$ in $I_{a_1}(t)=2/(d-a_1)$.
Finally the product of the two terms on the left of the
first inequality is at most $1/(4R_0^2)$, so
\[
 p\lambda=pL\bar\lambda\le
 \frac{L(c+p+\alpha)UQ}{8R_0^2}\,h(1-h).
\]
Use $h(1-h)\le1/4$ to conclude.
\end{proof}

We will also use $\log(t/Z)\ge \bar\lambda U$. Indeed
$\log(t/Z)\ge 2\bar\lambda/(d-c_-+\bar\lambda)$ by the last tangent in the proof of
Lemma~\ref{sg:le:threelogs} and $\log r\ge2(r-1)/(r+1)$ for $r\ge1$.
To bound the denominator, the tangent from $-1$ to $1$ gives
$Z-1\ge2Z\bar\lambda/c_-$, so $c_->2\bar\lambda$. Also, writing $G=G_C$, we have
\[
 c=\alpha(1+2k_G(1)),\qquad c_-=\alpha(1-2k_G(-1)).
\]
By \eqref{sg:eq:k}, $1+2k_G(1)\ge1/(1-2k_G(-1))$. Thus
$cc_-\ge w$ and $c_-\ge w$ since $0<c\le1$. Consequently
\[
 d-c_-+\bar\lambda\le 2/U+wU/6-w/2\le 2/U
\]
since $U<1.28$. This proves the claim.

\section{The two displacements}

Put $z=g_{\wordB}(t)=g_A(t)$. Recall that $g_C$ decreases from one
and $g_A$ increases from $x$. We will use $E$ for a lower
bound on the first displacement and $F$ for a lower bound
on the second displacement divided by $m_1=p\lambda$. Put
\[
                E=p I_c(t),\qquad F=I_{a_1}(t)/p .
\]
The tangents at one give
\begin{equation}\label{sg:eq:twoareas}
 1-g_C(t)\ge E,\qquad z-x\ge\lambda I_{a_1}(t),
 \qquad \tau\ge F+E/m_1 ,
\end{equation}
where the last inequality follows by addition since
$z\le g_C(t)$ and $s=1-x=m_1\tau$. In particular
\begin{equation}\label{sg:eq:zlast}
 z\ge 1-s+\lambda I_{a_1}(t)\ge1-s+2m_1
\end{equation}
since $I_{a_1}(t)\ge U\ge2p$.

\section{A lower bound on the length of the interval}

\begin{lemma}[A lower bound for the length]\label{sg:le:lastsmall}
\lean{mapping/vendor/EntropyRealPowers/LastCase}
We have $U>0.48$.
\end{lemma}

\begin{proof}
Suppose $U\le0.48$. We use $G_A(0)<0$ to estimate the part
of the interval occupied by the first branch. We then show
that there is too little room for the second branch.

Write
\[
 C_*=c+p+\alpha,\quad r=\frac{2p}{U C_*},\quad
 K=\frac{\signcap Q C_*}2,\quad D_1=1-\frac{5w}{12},
 \quad M'=et .
\]
Here $r$ is the first term of \eqref{sg:eq:widths} and
$0<r<1$ since $R_0\ge1$. Thus $rU$ is a lower bound for
the first logarithmic length. In fact the proof of
Lemma~\ref{sg:le:threelogs}, using $\tanh v\le v$ for $v\ge0$,
gives
\[
 \log G_C(0)\ge rU,\qquad
 \log(t/Z)\ge\frac{\bar\lambda U}{Q(1-h)} .
\]
Since $A={\wordB}_0\overline C$, we have $g_{{\wordB}_0}(Z)=x$ and
$g_{{\wordB}_0}(G_C(0))=G_A(0)<0$. By \eqref{sg:eq:prefixder} the
derivative of $g_{{\wordB}_0}(y)$ with respect to $\log y$ increases
up to its value $L$ at $Z$. Hence
\begin{align*}
 x&<x-G_A(0)=\int_{G_C(0)}^Z yP_{{\wordB}_0}(y)\frac{dy}{y}\\
  &\le L\log\frac Z{G_C(0)}
   \le L\left(U(1-r)-\frac{\bar\lambda U}{Q(1-h)}\right).
\end{align*}
In the last step we subtracted the two preceding lower bounds
from $U$.
On $[Z,t]$ the same increase gives $z-x\ge L\log(t/Z)$.
As $1-x=\tau p L \bar\lambda$, it follows that
\begin{equation}\label{sg:eq:smallroom}
 \frac1L<U(1-r)+f,\qquad
 pU\le E\le 1-z\le Lf,\qquad
 f=\signcap p \bar\lambda-\frac{\bar\lambda U}{Q(1-h)} .
\end{equation}
To see the two upper bounds, add $1-x$ to the estimate of $x$
for the first one and subtract $z-x$ from $1-x$ for the
second one. Here $I_c(t)\ge U$ since $c\ge w$ by \eqref{sg:eq:kmin}.
By \eqref{sg:eq:prefixder} and \eqref{sg:eq:landingbound},
$L\le D_1(M'-z)$. Since $M'-z=(M'-1)+(1-z)$ and
$(1-z)/L\le f$, we obtain the first of the following
inequalities. For the second use $1-z\ge pU$ and the
increase of $u/(M'-1+u)$ for $u\ge0$.
\[
 \frac1{D_1}\le\frac{M'-1}{L}+f,\qquad
 f\ge\frac{1-z}{D_1(M'-z)}
 \ge\frac{pU}{D_1(M'-1+pU)}.
\]
On the other hand we can use \eqref{sg:eq:widths} to eliminate $\bar\lambda$,
since $Kr=\signcap pQ/U$ and
\[
 f=\frac{\bar\lambda U}{Q(1-h)}\big(Kr(1-h)-1\big)>0,\qquad
 \bar\lambda\le Qh(1-h)(1-r).
\]
Thus $Kr>1$ and
\[
 f\le U(1-r)h\big(Kr(1-h)-1\big)
 \le U(1-r)\varrho(Kr),\qquad \varrho(v)=\frac{(v-1)^2}{4v},
\]
where the quadratic in $h$ is maximal at
$h=(Kr-1)/(2Kr)$. In particular
\[
 \frac1{D_1}\le \frac{M'-1}{L}+f
       <(M'-1)U(1-r)+M'f
\]
by \eqref{sg:eq:smallroom}. Use the upper bound on $f$ here
and compare it also with $pU/(D_1(M'-1+pU))$. This gives
\begin{align}
 1&<D_1 U(1-r)\big(M'-1+M'\varrho(Kr)\big),\label{sg:eq:roomone}\\
 (1-r)(1-1/(Kr))^2
 &\ge \frac{4U}{D_1\signcap Q(M'-1+U^2/2)}.\label{sg:eq:roomtwo}
\end{align}
For the second inequality write
$\varrho(Kr)=(Kr/4)(1-1/(Kr))^2$, substitute $Kr=\signcap pQ/U$
and use $p\le U/2$. In the first inequality we need $r$
small, since $1-r$ occurs on the right. The second prevents
$Kr$ from being too close to one.

We give the elementary estimates needed to compare these two
inequalities. Since $p\le0.24$, we have $H_C\ge(1+\alpha)p$.
Therefore
\[
 K\le K_0:=\frac{\signcap}2
 (1+\alpha+0.24w)(1+0.24\alpha+0.0192w),
\]
since $c+p\le1+wp$ and $Q\le1+\alpha U/2+wU^2/12$
by the upper bound on $\coth$. As $Kr>1$, both $\varrho(Kr)$
and $(1-1/(Kr))^2$ increase with $K$. Thus replacing $K$ by
$K_0$ preserves \eqref{sg:eq:roomone} and \eqref{sg:eq:roomtwo}.
We claim
\begin{equation}\label{sg:eq:Kbounds}
 \begin{gathered}
 2.1<K_0<4.7,\qquad D_1\signcap Q<5.56,\\
 D_1(1-1/K_0)<0.75,\qquad D_1(1-1.6/K_0)<0.57.
 \end{gathered}
\end{equation}
For the lower bound use $\signcap>4.5$ if $\alpha\le1/2$
and $\signcap>3$ otherwise. For $\alpha\le3/4$ use
\[
 \log(1+\alpha+0.24w)\le2\log(1+\alpha/2)
 \le\alpha-\frac{w}{4+2\alpha}\le\alpha-0.18w .
\]
The middle inequality follows by integrating
$1/(1+u)\le1-u/(1+\alpha/2)$ for $0\le u\le\alpha/2$.
Also $1+0.24\alpha+0.0192w\le e^{0.24\alpha}$ by the first
three terms of the exponential series. Then
\[
 K_0\le 2.74 e^{1.24\alpha-0.854w}<4.7,\qquad
 D_1\signcap Q\le 5.48 e^{0.24\alpha-1.09w}<5.56
\]
by completing squares. For $(v,a)=(1,0.75),(1.6,0.57)$,
use $1/D_1\ge1+5w/12$ and $1-u\le e^{-u}$ to get
\[
 K_0(1-a/D_1)
 \le 2.74(1-a)\exp\left(1.24\alpha-
 \left(0.854+\frac{5a}{12(1-a)}\right)w\right)<v
\]
by the same argument. For $\alpha>3/4$, the product of
$1+\alpha+0.24w$ and $e^{1.475-0.28w}$ increases with
$\alpha$ and is at most $2.24 e^{1.195}<7.41$.
Now $D_1\le49/64$, $\signcap<3.74$ and
$1+0.24\alpha+0.0192w<1.26$ give \eqref{sg:eq:Kbounds}.

For fixed $U$, the right side of \eqref{sg:eq:roomone} with
$K_0$ in place of $K$ decreases with $r$. Indeed, writing
$v=K_0 r$, its derivative divided by $D_1 U M'$ is
\[
 \frac1{M'}-\frac{2v+K_0/v^2-K_0+2}4<0,
\]
since $2v+K_0/v^2\ge 3K_0^{1/3}>K_0$.
For $U\le0.42$ put $r=1/K_0$ for an upper bound. Then
\eqref{sg:eq:roomone} gives $1<0.42(0.75)(e^{1.42}-1)<1$.

For $0.42\le U\le0.48$ the right side of \eqref{sg:eq:roomtwo}
exceeds $0.093$, since $U/(e^{1+U}-1+U^2/2)$ increases on
this interval and $e^{1.42}<4.14$. Indeed its derivative has
the sign of $(1-U)e^{1+U}-1-U^2/2$, which is positive for
$0.42\le U\le0.48$. If $1\le K_0 r\le1.6$
the left side with $K_0$ increases with $r$, since
$(K_0 r)^2+K_0r<2K_0$. Its value at $r=1.6/K_0$ is
at most $(1-1.6/4.7)(1-1/1.6)^2<0.093$. Thus
$K_0 r>1.6$. Taking $r=1.6/K_0$ for an upper bound in
\eqref{sg:eq:roomone} now gives
\[
 1<0.48(0.57)(3.394+4.394\varrho(1.6))<1,
\]
since $e^{1.48}<4.394$. This proves the lemma.
\end{proof}


\chapter{Excluding the meeting at the partner}\label{sg:sec:end}
\chaptermark{Excluding the meeting at the partner}
\stab{
\isym{U}{U}\isym{s}{s}\isym{m 1}{m_1}\isym{tau}{\tau}\isym{E}{E}\isym{F}{F}\isym{X}{X}\isym{r}{r}\isym{eta}{\eta}\isym{w}{w}%
$U,\ s,\ m_1,\ \tau$&The logarithm of the partner, the initial displacement, the inverse derivative in modulus and their ratio $s/m_1$.\\
$E,\ F,\ X$&The two displacement bounds and the proportion $m_1 F/s$.\\
$r,\ \eta$&Weights in the elimination of the two inverse derivatives.\\
$w$&The square $\alpha^2$ of the inverse critical order.\\
}

We prove that $\log t>0.48$ is also impossible. We eliminate
the derivatives of the two inverse branches from
\eqref{sg:eq:widths} and \eqref{sg:eq:twoareas} to obtain a lower
bound on a product involving the displacement $s$ and
the quotient $\tau$. We compare this bound with
\eqref{sg:eq:disps}.

\section{Combining the estimates}

Recall the two displacement bounds $1-g_C(t)\ge E$ and
$g_A(t)-x\ge m_1 F$. Their sum is at most $s=m_1\tau$.
Thus the proportion $X=m_1F/s=F/\tau$ lies in $(0,1)$ and
$E\le s(1-X)$. We want to estimate $s$ and $\tau$ without
knowing $p$ and $\lambda$ separately.

We have two lower bounds for $pQ$. One comes from
$F=I_{a_1}(t)/p$, the other from $m_1=pL\bar\lambda$ and the three
lengths in \eqref{sg:eq:widths}. We use a geometric mean with
exponents $1-r,r$ to keep both bounds. Here $r$ is a free
weight which determines the power of $L$ in the resulting
inequality. The ratio denoted by $r$ in the proof of
Lemma~\ref{sg:le:lastsmall} will no longer be used. We use $\eta$
for a second weight.

\begin{lemma}[Elimination of the inverse derivatives]\label{sg:le:bothweights}
\lean{mapping/vendor/EntropyRealPowers/LastElimination}
Let $a_0,b_0,c_0>0$, $\eta\ge0$, $a_0+b_0+c_0=1-\eta$
and $b_0<r\le1/2$. Write $e_0=c_0-r$ and
\[
 X=\frac F\tau,\qquad X_0=\frac{1-r}{1+e_0},\qquad
 L_1=L\left(1+\frac{\nu m_1 F}{2L}\right)^{-(1-r)/r}.
\]
Then $0<X<1$ and
\begin{equation}\label{sg:eq:bothweights}
 \begin{aligned}
 &Q^{2-\eta}(c+p+\alpha)^\eta m_1^{e_0}\tau^{1+e_0}\\
 &\qquad\ge C_0\left(R_0-\frac U2\right)^{a_0}
       R_0^{b_0+r+\eta}\frac{U^{1+e_0-\eta}}{L_1^r}\,e^{2(1+e_0)(X-X_0)^2},
 \end{aligned}
\end{equation}
where
\[
 C_0=
 \frac{2^\eta(1-\eta)^{1-\eta}(1+r)^{1+r}(1+e_0)^{1+e_0}}
 {a_0^{a_0}b_0^{b_0}c_0^{2c_0}r^r(1-r)^{1-r}}
 \frac{(r+\eta)^{r+\eta}}{(b_0+\eta)^{b_0+\eta}(r-b_0)^{r-b_0}} .
\]
\end{lemma}

\begin{proof}
We first use the two terms on the left of \eqref{sg:eq:widths}
to eliminate $p$ and $\bar\lambda$. Write
\[
 J=\frac{U(c+p+\alpha)}{2pR_0}.
\]
The first term equals $1/(R_0J)$, and the second is positive,
so $J>1$. Since $2Q=U(d+\alpha)$ and $d-c=2p/E$,
we have two expressions for $Q/p$,
\[
 \frac Qp=R_0-\frac U2+R_0(J-1)+\frac UE
 =\frac{2QR_0 J}{U(c+p+\alpha)}.
\]
The first expression is a sum of three positive terms since
$U<4/3$. By \eqref{sg:eq:widths} and $\nu>0$,
\[
 F=\frac{U(1+\nu m_1 F/(2L))}{pQ(1-h)},\qquad
 m_1\le\frac{LpQ}{R_0}\frac{J-1}{J}h(1-h).
\]
For the first equality, multiply $pF=I_{a_1}(t)$ by the
denominator $Q(1-h)-\nu \bar\lambda U/2$ in \eqref{sg:eq:widths} and
use $p\bar\lambda=m_1/L$. For the second bound, subtract $1/(R_0J)$
from $1/R_0$ and multiply by $pLQh(1-h)$. Hence $pQ$ is
at least each of the two quantities
\[
 \frac{U}{F(1-h)}\left(1+\frac{\nu m_1 F}{2L}\right),
 \qquad \frac{m_1 R_0}{Lh(1-h)}\frac{J}{J-1}.
\]
Take their geometric mean with weights $1-r,r$ and multiply
by $Q/p$ to remove $p$ on the left. The two factors involving
$L$ give $L^{-r}(1+\nu m_1F/(2L))^{1-r}=L_1^{-r}$.
We obtain
\begin{align*}
 Q^2
 &\ge\frac{(U/F)^{1-r}(m_1 R_0/L_1)^r}{h^r(1-h)}
   \left(\frac{J}{J-1}\right)^r\frac Qp .
\end{align*}
Here and below we use the weighted arithmetic-geometric mean
inequality. It follows by applying the tangent inequality for
$\log$ at the weighted arithmetic mean and adding with the
prescribed weights. Write $Q/p=(Q/p)^{1-\eta}(Q/p)^\eta$.
For the first factor use the sum of three positive terms
above, with weights $a_0,b_0,c_0$ divided by $1-\eta$.
For the second use the expression containing $J$. This gives
\[
 \frac Qp\ge
 \frac{(1-\eta)^{1-\eta}(R_0-U/2)^{a_0}
 (R_0(J-1))^{b_0}(U/E)^{c_0}}{a_0^{a_0}b_0^{b_0}c_0^{c_0}}
 \left(\frac{2QR_0J}{U(c+p+\alpha)}\right)^\eta .
\]
We can now remove $h$ and $J$. Indeed the logarithmic
derivatives of $h^r(1-h)$ and $(J-1)^{r-b_0}/J^{r+\eta}$ are
\[
 \frac{r-(1+r)h}{h(1-h)},\qquad
 \frac{r+\eta-(b_0+\eta)J}{J(J-1)},
\]
respectively. Thus the maxima on $0<h<1$ and $J>1$ occur
at $h=r/(1+r)$ and $J=(r+\eta)/(b_0+\eta)$, respectively.
Substitution gives
\[
 \begin{aligned}
 \frac1{h^r(1-h)}&\ge\frac{(1+r)^{1+r}}{r^r},\\
 \frac{J^{r+\eta}}{(J-1)^{r-b_0}}&\ge
 \frac{(r+\eta)^{r+\eta}}{(b_0+\eta)^{b_0+\eta}(r-b_0)^{r-b_0}} .
 \end{aligned}
\]
We still have to eliminate the two displacements.
Since $E>0$ and $F>0$, \eqref{sg:eq:twoareas} gives
$0<X<1$ and
\[
 F^{1-r}(E/m_1)^{c_0}\le \tau^{1+e_0}X^{1-r}(1-X)^{c_0}.
\]
We retain the loss when $X$ differs from the maximizing
value $X_0$. The logarithm of $X^{1-r}(1-X)^{c_0}$ has
derivative $(1+e_0)(X_0-X)/(X(1-X))$. On either side of
$X_0$ the absolute value of this derivative is at least
$4(1+e_0)|X-X_0|$, with sign pointing towards the maximum.
Integration between $X_0$ and $X$ gives the upper bound
\[
 (1-r)^{1-r}c_0^{c_0}
 \left(\frac{\tau}{1+e_0}\right)^{1+e_0}
 e^{-2(1+e_0)(X-X_0)^2}
\]
for the preceding display. To see the powers in
\eqref{sg:eq:bothweights}, note that
\[
 \frac{F^{1-r} E^{c_0}}{m_1^r}
   =m_1^{e_0}F^{1-r}(E/m_1)^{c_0},\qquad
 1-r+c_0-\eta=1+e_0-\eta .
\]
The powers of $R_0$ are $r$ from the first geometric mean
and $b_0+\eta$ from the estimate on $Q/p$. Substituting the
two maxima and the bound for the displacements gives
\eqref{sg:eq:bothweights}.
\end{proof}

\section{The displacement and the change in the derivative}

We use just two choices of the weights. In the first row
$c_0=r$ cancels $m_1$ from the left side. In the second
$\eta=0$ removes $c+p+\alpha$, at the cost of a small power
of $s=m_1\tau$. The last column is a lower bound, computed
from the displayed formula for $C_0$ using \eqref{sg:eq:logseries}.
\begin{equation}\label{sg:eq:weights}
\begin{array}{c|ccccc|cc|c}
 & a_0&b_0&c_0&r&\eta&e_0&X_0&\log C_0\ge\\ \hline
 1&0.11&0.11&0.43&0.43&0.35&0&0.57&2.8968\\
 2&0.19&0.23&0.58&0.38&0&0.20&31/60&2.8676
\end{array}
\end{equation}
Use the first row for $0.48\le U\le0.93$ and the second for
$0.93\le U\le1.28$. When $w>9/16$ only the first row occurs.
Indeed $s\tau\le5.11$ by the proof of \eqref{sg:eq:disps} and
\[
 I(e^{0.89})\ge \frac{0.89}{1-0.89(1-0.89/6)w/2}
                         >\frac{\sqrt{5.11}}2
\]
by the upper bound on $\coth$. Hence $U<0.89$ by
$I(t)\le s/(p+\lambda)\le\sqrt{s\tau}/2$.

We now collect the terms of \eqref{sg:eq:bothweights} that still
depend on the particular orbit. The factor $L_1^{-r}$ gives
a better lower bound if the derivative is small, and the
exponential gives a better one if $X$ is far from $X_0$.
To measure both effects in the same inequality, put $M'=et$
and define the scalar
\begin{equation}\label{sg:eq:gain}
 G=\log\frac{M'}{L_1}+\frac{2(1+e_0)}r(X-X_0)^2
   +\frac1r\left(\log\frac{\signcap}{\tau}
                    +e_0(0.17+0.14w-\log s)\right).
\end{equation}
The last term is nonnegative. In the first row use
$\tau\le\signcap$, and in the second use \eqref{sg:eq:disps}
with $e_0=1/5$. This is where we use the bound on the product
$m_1^{e_0}\tau^{1+e_0}=s^{e_0}\tau$.

\begin{lemma}[Displacement and change of the derivative]\label{sg:le:logL}
\lean{mapping/vendor/EntropyRealPowers/LastGain}
If $w>9/16$, then $G\ge0.46w+1/M'$. If $w\le9/16$, then
\begin{equation}\label{sg:eq:logL}
 \begin{aligned}
 G&\ge\min\{0.384,\,0.61w+P_0\},\\
 P_0&=\frac1{M'}-0.26U\max\{0,1-(1+2.4w)X_0\}-0.012U^2 .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Recall that $A={\wordB}\overline C^{\,j}$, $j\ge1$, and that
$L_1\le L$ because $\nu>0$. If $j\ge2$, the tangent from
$-t^\alpha$ to $t^\alpha$ gives
$\bar g'(t)\le(t-{\leftpre})/(2t)<1/2$. By \eqref{sg:eq:prefixder}
and \eqref{sg:eq:landingbound}, $L_1\le (1-5w/12)M'/2$.
Thus $G\ge\log 2-\log(1-5w/12)$, which suffices since
$1/M'\le e^{-1.48}$.
We now take $j=1$, so ${\wordB}_0={\wordB}$. Use $b_*=w$ for $w>9/16$.
For $w\le9/16$ we may assume $P_{\wordB}(t)\ge1.85$, since otherwise
$G\ge1-\log(1.85)>0.384$. In this range take
$b_*=w+(0.45+0.025w)w(1-w)$ as in \eqref{sg:eq:longa}.
Set $D_1=1-b_*/2+w/12$.

The point is that $z-x$ and $tP_{\wordB}(t)-L$ are integrals on
the same interval. Indeed $x=g_{\wordB}(Z)$, $z=g_{\wordB}(t)$ and
$L=ZP_{\wordB}(Z)$. By \eqref{sg:eq:curv},
\[
 \begin{aligned}
 tP_{\wordB}(t)-L
   &=\int_Z^t(1-\delta H_{\wordB}(y))P_{\wordB}(y)\,dy\\
   &\ge b_*\int_Z^t P_{\wordB}(y)\,dy=b_*(z-x).
 \end{aligned}
\]
Here the bound by $b_*$ holds on $[Z,t]$ by Lemma~\ref{sg:le:e}
or \eqref{sg:eq:longa} in units of $t$. Combining \eqref{sg:eq:twoareas}
with \eqref{sg:eq:longdiag} and
$\alpha\coth(\alpha/2)\le2+w/6$ gives
\[
 L+b_*m_1 F\le L+b_*(z-x)\le tP_{\wordB}(t)\le D_1(M'-z).
\]
Also
$\nu\ge b_*$. Thus $\log u\le u-1$ and
$\log(1+u)\ge u/(1+u)$ for $u>0$ give
\begin{align*}
 \log\frac{D_1 M'}{L_1}
 &\ge\frac{D_1 z+b_* m_1 F}{D_1 M'}
      +\frac{1-r}r\frac{b_* m_1 F}{2L+b_* m_1 F}\\
 &\ge \frac{1-s+\chi s X}{M'},\qquad
 1\le\chi\le1+\frac{1+r}{2r}\frac{b_*}{D_1}.
\end{align*}
To obtain the last line use $2L+b_*m_1F\le2D_1 M'$,
$z\ge1-s+m_1F$ and $m_1F=sX$. This yields the upper endpoint
of the indicated range of $\chi$, and we can decrease $\chi$
since $sX>0$. For $w>9/16$ we have $b_*/D_1\ge36/49$ and
$X=I_{a_1}(t)/(p\tau)\ge U/(p\signcap)\ge2/\signcap>1/2$.
We may therefore take $\chi=2$, which gives $1-s+\chi sX\ge1$. Now
$-\log(1-5w/12)\ge 5w/12+25w^2/288\ge0.46w$, as required.

Suppose $w\le9/16$. We have
\[
 b_*/D_1\ge1.45w,\qquad -\log D_1\ge0.61w .
\]
Indeed $1-D_1=w(77/120-0.2125w-0.0125w^2)>0.51w$.
The first bound follows by multiplication. For the second,
\[
 \frac{e^{-0.61w}-D_1}{w}
 \ge 0.0315-0.0265w-0.0504w^2>0
\]
by the Taylor polynomial of degree three for the exponential.
We can therefore take $\chi=\min\{1/X_0,1+2.4w\}$ in both
rows, since $1.45(1+r)/(2r)>2.4$. Split $X=X_0+(X-X_0)$.
To remove the remaining dependence on $X$ we use
\[
 \frac{2(1+e_0)}{r}(X-X_0)^2+\frac{\chi s}{M'}(X-X_0)
 \ge-\frac{r}{8(1+e_0)}\left(\frac{\chi s}{M'}\right)^2.
\]
Thus \eqref{sg:eq:gain} gives
\begin{equation}\label{sg:eq:linG}
 \begin{aligned}
 G+\log D_1&\ge \frac1{M'}
 -(1-\chi X_0)\frac{s}{M'}
 -\frac{r\chi^2}{8(1+e_0)}\left(\frac{s}{M'}\right)^2\\
 &\quad +\frac1r\left(\log\frac{\signcap}{\tau}
                 + e_0(0.17+0.14w-\log s)\right).
 \end{aligned}
\end{equation}

We claim that in both rows
\begin{equation}\label{sg:eq:uniforms}
                        \frac{s}{M'}\le0.26U .
\end{equation}
By \eqref{sg:eq:widthproduct}, $R_0\ge1$ and $L\le M'D_1$,
\[
          \frac{s}{M'}\le\frac{U}{32}\tau Q(c+p+\alpha)D_1 .
\]
In the first row $p\le U/2\le0.465$. Hence
$c+p\le1+wp$ by \eqref{sg:eq:fullbound}. We obtain
\[
 \tau Q(c+p+\alpha)D_1
 \le 5.48\exp(1.465\alpha-1.32w)<32(0.26).
\]
Indeed $Q\le e^{\alpha U/2}$ since $\sinh u\ge u$,
$\log(1+\alpha+0.465w)\le\alpha-0.035w$ by differentiation,
$\tau\le e^{1.696-0.675w}$ and $D_1\le e^{-0.61w}$.
Complete the square in $\alpha$ for the last inequality.

In the second row, if $\tau\le 2.75$, use $Q\le e^{0.48}<1.62$
and \eqref{sg:eq:hcestimate} to get
\[
 (c+p+\alpha)D_1
 \le (1+\alpha+p/18+wp)e^{-0.61w}
 \le 1+\alpha+p/18<1.8
\]
since $p<4/7$. Thus $2.75(1.62)(1.8)<32(0.26)$ suffices.
If $\tau\ge2.75$, use $s<1$ for $k>0$ and \eqref{sg:eq:sextra}
for $k=0$. In both cases
\[
 s\le\frac{0.931(2.75)}{2.75-7/6}<1.62
       <0.26(0.93)e^{1.93}\le0.26UM'.
\]
This proves \eqref{sg:eq:uniforms}.

Finally $1-\chi X_0=\max\{0,1-(1+2.4w)X_0\}$ and
$r(0.26)^2/(8(1+e_0)X_0^2)<0.012$ in both rows.
Substitute \eqref{sg:eq:uniforms} in \eqref{sg:eq:linG}, use
$\chi\le1/X_0$ and drop the last nonnegative term.
This proves \eqref{sg:eq:logL}.
\end{proof}

\section{A scalar inequality}

We isolate the last calculation. It only involves the critical
order through $\alpha$, the length $U$ in logarithmic coordinates
and the two rows of \eqref{sg:eq:weights}. We will then see how the
terms in the calculation arise when we take logarithms in
\eqref{sg:eq:bothweights}.

The terms containing $\log C_0$, $\log(R_0-U/2)$, $\log R_0$,
$\log U$ and $-\log M'$ will be bounded together. Denote the
lower bound on $\log C_0$ in \eqref{sg:eq:weights} by $C_1$ and set
\[
 \begin{aligned}
 {\wordB}(U)={}& C_1+a_0\log(1-U/2+0.009U^2)
        +0.0089(b_0+r+\eta)U^2\\
        &+(1+e_0-\eta)\log U-r(1+U).
 \end{aligned}
\]
Write $D_0+D_1 w=\log\signcap+e_0(0.17+0.14w)$, so
\[
 \begin{array}{c|cc}
     &D_0&D_1\\\hline
 w\le9/16 &1.696+0.17e_0&-0.675+0.14e_0\\
 w>9/16 &1.475&-0.28 .
 \end{array}
\]
Here $D_1$ is the coefficient of $w$ in this affine function.
For the next lemma define
\[
 G_0=
 \begin{cases}
 \min\{0.384,\,0.61w+P_0\},&w\le9/16,\\
 0.46w+e^{-1-U},&w>9/16,
 \end{cases}
\]
where $P_0$ is given by \eqref{sg:eq:logL} with $1/M'=e^{-1-U}$.
Thus $G_0$ depends only on $\alpha$, $U$ and the chosen row.

\begin{lemma}[The final inequality in two variables]\label{sg:le:arith}
\lean{mapping/vendor/EntropyRealPowers/ScalarConcavity}
Let $0<\alpha<1$, $w=\alpha^2$. If $w\le9/16$, choose the
first row of \eqref{sg:eq:weights} for $0.48\le U\le0.93$ and
the second row for $0.93\le U\le1.28$. At $U=0.93$ either
row can be used. If $w>9/16$, choose the first row and let
$0.48\le U\le0.89$. With $\epsilon=\min\{1/8,(1-U)/2\}$
in the first row and $\epsilon=0$ in the second, we have
\begin{equation}\label{sg:eq:endU}
 {\wordB}(U)-D_0+rG_0-\big(\eta+(1-\eta/2)U\big)\alpha
       +\big(0.041(2-\eta)U^2+\epsilon\eta-D_1\big)w>0 .
\end{equation}
\end{lemma}

\begin{proof}
We first fix $\alpha$ and minimize over the indicated interval
of $U$. We will then be left with a quadratic polynomial in
$\alpha$ for each endpoint and each choice of the minimum
in $G_0$.

For fixed $\alpha$ the expression is concave in $U$ on each
of the indicated intervals. To check this, replace each
minimum by its separate entries, writing the negative of
the maximum in $P_0$ as a minimum. The pointwise minimum of
concave functions is concave. This also takes care of the
change of formula for $\epsilon$ in the first row.
The term $\log(1-U/2+0.009U^2)$ is concave since, for
$q=1-U/2+0.009U^2$, we have $q''q\le0.018<(q')^2$ on these
intervals. For each choice of entries the second derivative
of the remaining terms is at most
\[
 0.0178+0.164+0.43e^{-1.48}-0.65/1.28^2<0 .
\]
Indeed the coefficient of $e^{-1-U}$ in $G_0$ is at most one,
the remaining terms in $G_0$ have nonpositive second derivative,
and $1+e_0-\eta\ge0.65$. This reduces the comparison to the
endpoints.

Here are lower bounds at the endpoints. For ${\wordB}(U)$ use
\eqref{sg:eq:logseries}. For the last column compare the
logarithm of the entry with $-1-U$.
\[
 \begin{array}{c|c|c|c}
 \text{row}&U&{\wordB}(U)&e^{-1-U}\\ \hline
 1&0.48&1.7552&0.2276\\
 1&0.89&1.9512&0.1510\\
 1&0.93&1.9593&0.1451\\
 2&0.93&1.9357&0.1451\\
 2&1.28&2.1198&0.1022
 \end{array}
\]
For $w\le9/16$ write \eqref{sg:eq:endU} as the minimum of three
quadratics in $\alpha$ by using the three entries
\[
 \begin{gathered}
 0.384,\qquad
 0.61w+e^{-1-U}-0.012U^2-0.26U\big(1-(1+2.4w)X_0\big),\\
 0.61w+e^{-1-U}-0.012U^2
 \end{gathered}
\]
for $G_0$. Each pair $(a,b)$ in the corresponding column
below gives a lower bound
\[
                a-\big(\eta+(1-\eta/2)U\big)\alpha+b\alpha^2 .
\]
\[
\begin{array}{cc|ccc}
 \text{row}& U &\text{first}&\text{second}&\text{third}\\\hline
 1&0.48&(0.224,0.734)&(0.132,1.070)&(0.155,0.996)\\
 1&0.93&(0.428,0.745)&(0.276,1.150)&(0.321,1.008)\\
 2&0.93&(0.351,0.717)&(0.212,1.063)&(0.256,0.949)\\
 2&1.28&(0.535,0.781)&(0.360,1.169)&(0.421,1.013)
\end{array}
\]
For instance in the first line with the second choice of $G_0$
the constant and quadratic coefficients are bounded below by
\begin{align*}
 &1.7552-1.696+0.43\big(0.2276-0.012(0.48)^2
                            -0.26(0.48)(0.43)\big)>0.132,\\
 &0.041(1.65)(0.48)^2+0.35/8+0.675\\
 &\hspace{16mm}+0.43\big(0.61+0.26(0.48)(2.4)(0.57)\big)>1.070 .
\end{align*}
In each column $4ab$ exceeds the square of
$\eta+(1-\eta/2)U$, whose values in the four lines are
$0.746,1.11725,0.93,1.28$, respectively. For $w>9/16$
the bound $G_0=0.46w+e^{-1-U}$ gives
$(0.378,0.537)$ and $(0.541,0.550)$ at $U=0.48$ and
$U=0.89$. Again $4ab$ exceeds $0.746^2$ and $1.08425^2$,
respectively. In fact the smallest of the fourteen differences
$4ab-(\eta+(1-\eta/2)U)^2$ using the displayed lower bounds
is $2111/250000$, as can be checked by rational arithmetic. Since $b>0$, completing the square gives a
strictly positive lower bound in every case. This proves
\eqref{sg:eq:endU}.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}
\begin{scope}[x=8cm,y=13.5cm]
  \draw[axisline,->] (0,0)--(.81,0) node[right]{$\alpha$};
  \draw[axisline,->] (0,0)--(0,.264);
  \foreach \x in {0,.25,.5,.75}
    \draw[ink,thin] (\x,.003)--(\x,-.004) node[below] {$\x$};
  \foreach \y in {.1,.2}
    \draw[ink,thin] (.008,\y)--(-.008,\y) node[left] {$\y$};
  \draw[minor,domain=0:.75,samples=74] plot (\x,{.224-.746*\x+.734*\x*\x});
  \draw[primary,domain=0:.75,samples=74] plot (\x,{.155-.746*\x+.996*\x*\x});
  \draw[second,domain=0:.75,samples=74] plot (\x,{.132-.746*\x+1.07*\x*\x});
  \draw[copper,thin] (.288,0) rectangle (.41,.013);
  \node[txt] at (.38,.277){The three choices at $U=0.48$};
\end{scope}
\begin{scope}[shift={(8.8,0)},x=38cm,y=375cm]
  \draw[axisline,->] (0,0)--(.14,0) node[right]{$\alpha$};
  \draw[axisline,->] (0,0)--(0,.00925);
  \draw[guide] (0,.0019729)--(.058598,.0019729)--(.058598,0);
  \draw[second,domain=0:.12,samples=65]
   plot (\x,{.0019728972+1.07*(\x-.05859813)^2});
  \node[hot] at (.058598,.0019729){};
  \node[left] at (0,.0019729){\scriptsize $0.00197$};
  \node[below] at (0,0){$0.29$};
  \node[below] at (.12,0){$0.41$};
  \node[txt] at (.067,.00997){Second choice near its minimum};
  \node[anchor=south] at (.063,.00697){$\dfrac{2111}{1070000}$};
\end{scope}
\end{tikzpicture}
\caption[The smallest discriminant margin]{The three curves
are the lower quadratics in the first line of the table.
Near the vertex of the orange curve the scale on the left
almost conceals the difference from zero. Its exact minimum
is $(2111/250000)/(4\cdot1.070)$. The drawing on the right
uses the completed square.}\label{fig:quadraticmargin}
\end{bookfigure}

\section{Exclusion of the meeting at the partner}

\begin{proposition}[Exclusion of the last meeting]\label{sg:pr:remaining}
\lean{mapping/vendor/EntropyRealPowers/LastCase,mapping/vendor/EntropyRealPowers/LastExtend}
In the setting of Chapter~\ref{sg:sec:order} the alternative\index[subject]{partner!exclusion of the meeting}
$t=t_A=\beta$, $A={\wordB}\overline C^{\,j}$ of
Proposition~\ref{sg:pr:partnerfirst} is impossible.
\end{proposition}

\begin{proof}
By Lemmas~\ref{sg:le:lastsmall} and~\ref{sg:le:logspace}, $0.48<U<1.28$.
We use Lemma~\ref{sg:le:arith} to contradict \eqref{sg:eq:bothweights}
after taking logarithms. First we show that
\begin{equation}\label{sg:eq:QR}
 R_0\ge1+0.009U^2,\quad
 \log R_0\ge0.0089U^2,\quad
 \log Q\le\alpha U/2-0.041wU^2.
\end{equation}
For $u>0$ we have $\coth u\ge1/u+u/3-u^3/45$. Indeed,
multiplying the difference by $u\sinh u$, the coefficient of
$u^{2n+1}/(2n+1)!$ for $n\ge0$ is $2n$ times
\[
 1-\frac{2n+1}3+\frac{(2n+1)(2n-1)(2n-2)}{45}
 =\frac{8(n-1)(n-2)(n+2)}{45}\ge0.
\]
At $u=U/6$ this gives
\[
 R_0\ge1+\frac{U^2}{108}-\frac{U^4}{45\cdot6^4}
      \ge1+0.009U^2.
\]
Use $\log(1+s)\ge s-s^2/2$ at $s=0.009U^2$ and $U<1.28$
for the second inequality in \eqref{sg:eq:QR}. For the third
write $v=\alpha U/2\le0.64$. Since $Q=e^v v/\sinh v$,
\[
 \log Q=v-\int_0^v(\coth u-1/u)\,du
 \le v-\frac{v^2}6+\frac{v^4}{180}
 \le \frac{\alpha U}{2}-0.041wU^2 .
\]

In the first row $p\le U/2\le0.465<h_0/(1+\alpha)$.
Thus \eqref{sg:eq:fullbound} gives $H_C\ge(1+\alpha)p$,
so $c+p=1-\delta H_C+p\le1+wp$. We claim that
\begin{equation}\label{sg:eq:logC}
 \log(c+p+\alpha)\le\alpha-\epsilon w,\qquad
 \epsilon=\min\{1/8,(1-U)/2\}.
\end{equation}
Indeed $1+\alpha+wp\le 1+\alpha+(1/2-\epsilon)\alpha^2$.
For $0\le\epsilon\le1/8$ the derivative of
\[
 \alpha-\epsilon\alpha^2-
 \log\big(1+\alpha+(1/2-\epsilon)\alpha^2\big)
\]
has the sign of $1/2-3\epsilon-2\epsilon(1/2-\epsilon)\alpha$,
which is positive on $[0,1]$. The expression is zero at zero.
In the second row take $\epsilon=0$ since $\eta=0$ and no
estimate on $c+p+\alpha$ is needed.

Take the logarithm of the right side of \eqref{sg:eq:bothweights}
minus that of the left. Since $m_1^{e_0}\tau^{1+e_0}=s^{e_0}\tau$
and $\log M'=1+U$, the terms involving $L_1,X,\tau,s$ are
\[
 \begin{aligned}
 &-r\log L_1+2(1+e_0)(X-X_0)^2-\log\tau-e_0\log s\\
 &\quad=-r(1+U)-D_0-D_1w+rG
 \end{aligned}
\]
by \eqref{sg:eq:gain} and the definition of $D_0,D_1$.
By Lemma~\ref{sg:le:logL} we have $G\ge G_0$.
Using \eqref{sg:eq:QR} and \eqref{sg:eq:logC}, we see that the
difference of the logarithms is at least the left side of
\eqref{sg:eq:endU}. Indeed the two terms involving $R_0$ give
\[
 \begin{aligned}
 &a_0\log(R_0-U/2)+(b_0+r+\eta)\log R_0\\
 &\qquad\ge a_0\log(1-U/2+0.009U^2)+0.0089(b_0+r+\eta)U^2 ,
 \end{aligned}
\]
while $-(2-\eta)\log Q-\eta\log(c+p+\alpha)$ gives the
linear term and the first two summands in the coefficient
of $w$ in \eqref{sg:eq:endU}. The ranges of $U$ were checked
after \eqref{sg:eq:weights}. Thus Lemma~\ref{sg:le:arith} gives
a strictly positive difference, contrary to \eqref{sg:eq:bothweights}.
\end{proof}

\section{Conclusion of the induction}

\begin{proof}[Proof of Proposition~\ref{sg:pr:cyclestep}]
Assume (i) and (ii) of Chapter~\ref{sg:sec:induction}. If a
negative cycle of period $m$ violates \eqref{sg:eq:fullbound},
then $m\ge2$. By Propositions~\ref{sg:pr:positive},
\ref{sg:pr:central} and~\ref{sg:pr:single}, its first meeting gives
$\cyc=A C_0$ with $A$ positive and $C_0$ a shorter negative cycle.
Choose a longest sequence \eqref{sg:eq:chain}, allowing $k=0$.
Proposition~\ref{sg:pr:chain} gives $\tau_k\le\signcap$.
Taking the last minimum as unit gives the estimates
\eqref{sg:eq:newstart}--\eqref{sg:eq:disps}. Proposition~\ref{sg:pr:AN}
says the inverse of $A$ meets no later than the inverse of
$C_k$ and has a positive last part. By
Proposition~\ref{sg:pr:partnerfirst} its meeting occurs at the
partner of $C_k$ and $A={\wordB}\overline{C_k}^{\,j}$ with $j\ge1$.
Proposition~\ref{sg:pr:remaining} excludes precisely this case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sg:th:cycle} and Proposition~\ref{sg:pr:witness}]
For $m=1$ assertion (i) holds by Lemma~\ref{sg:base}, and (ii)
is empty. Assume both assertions at $m$.
Proposition~\ref{sg:pr:cyclestep} gives the cycle bound at
period $m$, which together with (ii) gives (ii) for $m+1$.
We now have the hypotheses of Lemma~\ref{sg:le:signstep}.
It gives (i) for $m+1$. Induction proves both assertions
for every length.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sg:th:sign}]
Under \eqref{sg:eq:goal} the segment is its own witness.\index[subject]{sign of inverse branches!proof by induction}
Proposition~\ref{sg:pr:witness} and \eqref{sg:eq:curv} give
\[
  -\frac{g''(y)}{g'(y)}=\delta K_{0m}
               =\frac{\delta H_{0m}}{y}>0.
\]
Use \eqref{sg:equiv} to conclude that $(S^m)''(z_0)>0$.
\end{proof}

\roadstage{sg:part:next}{The starting condition is inherited by the renormalizations}{
\stab{
\isym{R}{R}\isym{a}{a}\isym{b}{b}\isymdef{phi}{\protect\wh\phi}\isymdef{psi}{\protect\wh\psi}%
$R,\ a,\ b$&The first return, the signed endpoint of its central interval and $b=|a|^\ell$, the same endpoint after the folding map.\\
$\wh\phi,\ \wh\psi$&The diffeomorphic part of $Rf$ and its full inverse.\\
}
The starting condition concerns one map. The applications follow a map
through many renormalizations. In this stage we show that the
condition is inherited: if $f$ satisfies it, so does $Rf$.

Each margin of the renormalization is a quantity of the map before
the renormalization, and the sign we have just proved bounds it. So
the starting condition passes from each level to the next, and the
sign with it.}{
\routegraph{Two endpoints}{An endpoint margin of the renormalization is read on a segment of the old map which ends at the old endpoint.}
{One fixed point}{The new negative fixed point lifts to a cycle whose minimum lies below that endpoint.}
{Every later renormalization}{The hypotheses pass to the renormalization. The sign holds at each further level.}}


\chapter{The starting condition at the next renormalization}\label{sg:sec:heredity}
\chaptermark{The next renormalization}
\stab{
\isym{a}{a}\isym{q}{q}\isym{b}{b}\isym{L}{L}\isym{phi}{\protect\wh\phi}\isym{psi}{\protect\wh\psi}\isymdef{S}{\protect\wh S}\isym{x}{x}\isym{P}{P}%
$a,\ q,\ b$&The signed endpoint of the central interval of a full cycle, the period of the cycle and $b=|a|^\ell$, the endpoint in the coordinate of the diffeomorphic part.\\
$L$&The diffeomorphism from the first lateral interval onto the central one.\\
$\wh\phi,\ \wh\psi,\ \wh S$&The diffeomorphic part of $Rf$, its full inverse and the map $Q_\ell\circ\wh\phi$.\\
$x,\ P$&The lifted minimum of the new negative fixed point and the inverse multiplier of its cycle.\\
}
\index[subject]{starting condition!inherited by the renormalization}%
We have a sign for every inverse branch of a map which satisfies the
starting condition. The renormalization $Rf$ is another map, with
another diffeomorphic part. In this chapter we show that $Rf$
satisfies the starting condition as well.

One step of $Rf$ is $q$ steps of $f$, read in new units. An endpoint
margin at the next level is therefore a statement about a return to
$b$ at the present level. The margin at the new fixed point is a
statement about a cycle \emph{below} $b$. The sign of
Theorem~\ref{sg:th:sign}, in the version with a witness, gives the
first statement. The bound at a negative cycle,
Theorem~\ref{sg:th:cycle}, gives the second. This is why we proved
two assertions by induction.

The result is Lemma~\ref{tr:pass}. The starting condition passes from a map to its
renormalization with one loss. The third margin of the renormalization is only known
to be nonnegative. This is exactly what
Definition~\ref{sg:assumptions} asks, so the argument can be
repeated. Corollary~\ref{sg:heredity} gives the sign at every later
renormalization.

Throughout the chapter $f=\phi\circ Q_\ell$ satisfies the assumptions
of the first section of Chapter~\ref{ch:trigger} and has a full cycle
$I_0,\dots,I_{q-1}$ in the sense of Definition~\ref{def:full}. Recall
that the central interval is $I_0=[-|a|,|a|]$ with $f^q(a)=a$, that
$f$ maps $I_0$ into $I_1$ and each lateral interval diffeomorphically
onto the next, and that the renormalization is $Rf(x)=f^q(ax)/a$ as in
\eqref{dyn:R}. We call the passage from $f$ to $Rf$ a \dfn{full step}. The
folding map takes $I_0$ onto $[0,b]$.

\section{The starting condition of the renormalization}\label{sg:newtestssec}
A hat will indicate one renormalization. On the ordinary domain
$0\le t\le1$, the identity $S\circ Q_\ell=Q_\ell\circ f$ gives
\begin{equation}\label{tr:block}
       \wh S(t)=\frac{S^q(bt)}b,\qquad
       \wh S(t)=|\wh\phi(t)|^\ell .
\end{equation}
This also holds down to $t=\wh\psi(-1)$ on the full branch.
Indeed, let $L$ denote the diffeomorphism from the first lateral
interval $I_1$ onto the central one given by the $q-1$ lateral
steps. Then
\[
 \wh\psi(y)=b^{-1}\psi(L^{-1}(ay)),\qquad
 \wh\phi(t)=a^{-1}L(\phi(bt)).
\]
For $0\le t\le1$ the second formula is \eqref{dyn:R}, since
$f^q(ax)=L(f(ax))$ and $f(ax)=\phi(b\,Q_\ell(x))$. The first formula
gives its inverse, and it makes sense on all of $I$. We shall meet it
again as \eqref{real:psistep}. So the second formula holds on
the indicated extended interval by inversion and yields
\eqref{tr:block}. In particular
$\Sch\wh\psi\ge0$ if $\Sch\psi\ge0$. Every inverse lateral
step has the form $y\mapsto\pm\psi(y)^{1/\ell}$ at positive
values of $\psi(y)$. Use \eqref{real:schwarz} and the positive
Schwarzian of the root, then the two affine changes. There is
at least one lateral step.

\begin{lemma}[Reading a new endpoint]\label{tr:pass}
\leancurrent{mapping/Applications/PassMargins,mapping/Applications/FiniteHeredity}
Suppose $f$ has a full step with $-1<(Rf)(0)<0$ and satisfies
Definition~\ref{sg:assumptions}. Suppose the endpoint cycle
in the old coordinates is repelling. Then the first two
margins of $Rf$ are positive and the third is nonnegative.
In particular all successive renormalizations of an infinitely
renormalizable pure map $p_c(x)=c+(1-c)|x|^\ell$ satisfy
$\D(R^np_c)\ge0$.
\end{lemma}
\begin{proof}
At the next level \eqref{sg:single} at $1$ has the values
\[
       1+\frac{\N\wh\psi(-1)}{\ell-1},\qquad
       1-\frac{\N\wh\psi(1)}{\ell-1}.
\]
They are the first two new margins divided by $\ell-1$.
By the rescaling rule of Chapter~\ref{sg:sec:meeting} these
are the $H$ values for two old segments of length $q$, both
ending at $b$. Their initial points are $b\wh\psi(-1)<0$
and $b$, respectively.

First follow the segment from $b$ to $b$. The intermediate
positions are at least $b$, since they are the folded positions
on the lateral intervals. Use the least period of $b$, which
may divide $q$ properly. Its cycle has minimum $b$ and its
own segment is a witness. Thus $H>0$ by
Theorem~\ref{sg:th:sign}. If there are $j$ turns with inverse
multiplier $P$ per turn, \eqref{sg:eq:turns} multiplies the
curvature by $(1-P^j)/(1-P)>0$, because $|P|<1$.

For the other preimage the intermediate positions are
\emph{strictly} above $b$. An equality would put the rest
of the orbit on the same periodic cycle ending at $b$. The
last input on that cycle is unique, so its last sign would
be the same as for the segment from $b$. The two choices
of $\wh\phi$ at the preimages are $-1$ and $1$ and hence
have opposite last signs in the old units. This contradiction
proves strictness. The segment starting at zero has its
intermediate positions above $b$ as well. An equality would
again force the terminal point onto the cycle of minimum $b$,
whereas it ends at $b|(Rf)(0)|^\ell<b$. Its first $q-1$ signs
agree with those of the negative start, since the corresponding
phase images lie in the same lateral intervals. This is the
witness of Proposition~\ref{sg:pr:witness}. It gives the
other strict endpoint inequality.

Let $-\wh r$ be the negative fixed point of $Rf$. The decreasing
fixed point of $\wh S$ is $\wh r^\ell$, so $x=b\wh r^\ell$ is periodic
for $S$ with least period $q$. In fact $0<x<b$ and all
intermediate positions are at least $b$. Its inverse multiplier
$P$ is negative, of modulus $1/|(Rf)'(-\wh r)|$. The curvature
at $x$ equals that at the decreasing fixed point in the new
units. The third inequality follows from Theorem~\ref{sg:th:cycle}.

For the last assertion the initial full inverse is
$y\mapsto(y-c)/(1-c)$, so the first two margins are $\ell-1$,
and the last is at least $1-h_0>0$. The interior cycles
repel by recurrence, nonperiodicity and Lemma~\ref{real:singer}.
At $1$ we have derivative $\ell(1-c)>1$. At each further step
the cycles are lifted cycles of the preceding map with the
multiplier of the corresponding iterate, and the inverse
Schwarzian sign passes as above. Induction proves the assertion.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=.98cm,y=.96cm]
 \fill[haze] (1.7,-.2) rectangle (12.7,1.23);
 \draw[guide] (1.7,1.23)--(12.7,1.23);
 \draw[axisline] (1.7,.42)--(12.7,.42);
 \node[anchor=east] at (1.51,1.23){$b$};
 \node[anchor=east] at (1.51,.42){$0$};
 \draw[primary] (2.2,1.23)--(4.65,3.32)--(7.1,2.4)--(9.55,3.91)--(12,1.23);
 \draw[second] (2.2,-.48)--(4.65,3.95)--(7.1,2.18)--(9.55,3.11)--(12,1.23);
 \draw[minor,densely dashed] (2.2,.8)--(4.65,3.51)--(7.1,2.33)--(9.55,3.49)--(12,.8);
 \foreach \x/\y/\v/\w in {2.2/1.23/-.48/.8,4.65/3.32/3.95/3.51,7.1/2.4/2.18/2.33,9.55/3.91/3.11/3.49,12/1.23/1.23/.8}{
 \node[dot] at (\x,\y){};\node[hot] at (\x,\v){};\fill[orchid] (\x,\w) circle[radius=.056];}
 \node[anchor=east,copper] at (2,-.48){$b\wh\psi(-1)$};
 \node[anchor=west,orchid] at (12.15,.8){$x$};
 \node[anchor=west,sea] at (12.15,1.33){$b$};
 \node[orchid] at (2.04,.82){$x$};
 \node[txt] at (7.15,4.48){The old heights at intermediate times are at least $b$};
 \draw[axisline,->] (2.13,-1.02)--(12.34,-1.02);
 \node[below] at (2.2,-1.09){$0$};\node[below] at (12,-1.09){$q$};
\end{tikzpicture}
\caption[The three margins lifted one level]{A schematic comparison
of heights. The two solid segments give the margins at the two new
inverse endpoints over $b$. The dashed segment is the cycle which
gives the margin at the negative fixed point. Its minimum $x$ lies strictly below $b$.}
\label{fig:liftedtests}
\end{bookfigure}

\section{All the later renormalizations}
The lemma gives the three inequalities at $Rf$ from those at $f$.
Definition~\ref{sg:assumptions} also asks that the full inverse of
$Rf$ be as in Chapter~\ref{ch:trigger}, and that its cycles of
positive minimum repel. Both properties are inherited, so we may
repeat the step.

\begin{corollary}[The sign at every later renormalization]\label{sg:heredity}
\leancurrent{mapping/Applications/FiniteHeredity}
Suppose $f$ satisfies Definition~\ref{sg:assumptions}. Suppose\index[subject]{sign of inverse branches!later renormalizations}
each of the maps $f,Rf,\dots,R^{n-1}f$ has a full step, and
$-1<(R^kf)(0)<0$ for $1\le k\le n$. Then $R^kf$ satisfies
Definition~\ref{sg:assumptions} for $0\le k\le n$. In particular the
sign of Theorem~\ref{sg:th:sign}, its version with a witness in
Proposition~\ref{sg:pr:witness} and the bound of
Theorem~\ref{sg:th:cycle} hold for each of these maps, for segments
and cycles of every length.
\end{corollary}
\begin{proof}
It suffices to show that $Rf$ satisfies the definition when $f$ does
and $-1<(Rf)(0)<0$. The corollary follows by induction on $k$. We use
the notation of Section~\ref{sg:newtestssec}.

\emph{The full inverse.}
Since $f(I_0)\subset I_1$ and $L$ maps $I_1$ diffeomorphically onto
$I_0$, we have $Rf(x)=a^{-1}L(f(ax))$. This is the formula for
$\wh\phi$ at $t=Q_\ell(x)$. Its inverse
$\wh\psi(y)=b^{-1}\psi(L^{-1}(ay))$ is defined for all $y\in I$ and
is of class $C^3$. It is increasing, because the orientation of $L$
is the sign of $a$, as we saw after \eqref{dyn:R}. We have
$L^{-1}(a)=f(a)$ because $f^q(a)=a$, and $\psi(f(a))=Q_\ell(a)=b$.
So $\wh\psi(1)=1$. The function $\wh\psi$ vanishes at $(Rf)(0)$,
which is the value of $\wh\phi$ at zero. Since $-1<(Rf)(0)<0$ and
$\wh\psi$ increases, $\wh\psi(-1)<0$. We saw before
Lemma~\ref{tr:pass} that $\Sch\wh\psi\ge0$.

\emph{The cycles.}
Let $t$ be a periodic point of $\wh S$, of period $k$, on a cycle of
positive minimum. The cycle lies in $J$, where \eqref{tr:block}
holds. So $S^{qk}(bt)=bt$, and the chain rule gives
$(S^{qk})'(bt)=(\wh S^k)'(t)$. Which positions does the orbit of $bt$
under $S$ visit? The points $bt'$ with $t'$ on the cycle of $t$, and
between $bt'$ and $b\wh S(t')$ the $q-1$ folded positions on the
lateral intervals. The latter are at least $b$. Hence the cycle of
$bt$ under $S$ has positive minimum, and it repels by
\eqref{sg:eq:repel} for $f$. Its least period divides $qk$. So
$(S^{qk})'(bt)$ is a power of its multiplier and has modulus greater
than one. This includes the fixed point $1$ of $\wh S$, which lifts
to the cycle of $b$.

\emph{The margins.}
The cycle of $b$ under $S$ is the image by the folding map of the cycle of
$a$. Its minimum is $b$, so it repels by \eqref{sg:eq:repel}.
Lemma~\ref{tr:pass} applies. The first two margins of $Rf$ are
positive and the third is nonnegative.
\end{proof}

\begin{remark}[What the applications add]\label{sg:after}
The corollary assumes the starting condition at one level.
Part~\ref{part:renorm} verifies this hypothesis and uses the sign, in
four steps. On a tower a weak success becomes strict after one
renormalization, that is, $\D(f)\ge0$ implies $\D(Rf)>0$
(Proposition~\ref{tr:strict}). Every sufficiently deep renormalization of an
infinitely renormalizable map with bounded periods satisfies the starting condition,
with a margin bounded below (Theorem~\ref{tr:entry}). So the
hypothesis of the corollary costs nothing there.
Proposition~\ref{sl:finite} repeats the induction of the corollary
when the last map of the list has an attracting cycle inside its
restrictive interval. Finally the sign bounds from below the growth
of a variation of the diffeomorphic part under the linearized renormalizations
(Corollary~\ref{sl:expand}). This is the expanding direction of
renormalization.
\end{remark}


\roadpart[The first application]{part:entropy}{Monotonicity of entropy and the real Thurston map}{
\stab{
\isymdef{f c}{f_c}\isym{ell}{\ell}\isymdef{Q t}{Q(t)}\isym{M}{M}%
$f_c,\ \ell$&The map $x\mapsto|x|^\ell+c$ on the real line and its critical order, a real number.\\
$Q(t)$&The polynomial $\sum_{j<n}t^j/(f_c^j)'(c)$ at a parameter where the critical point has period $n$.\\
$M$&Any norm with the first and the fourth of the seven properties at the order $\ell$.\\
}
In this part we prove that the topological entropy of
$f_c(x)=|x|^\ell+c$ is a monotone function of the parameter $c$, for
every real critical order $\ell\ge4$. For the quadratic family this
is the theorem of Milnor and Thurston\ia{Milnor, J.}\ia{Thurston, W.}, and the known proofs go
through the complex plane. For a real order there is no polynomial
to extend.

The proof uses the first tool, and it is short. Take a parameter at
which the critical point is periodic. There the critical value meets
a preimage of the critical point, and we must show that it always
overtakes the preimage as the parameter increases. This is positive
transversality. If it failed, a certain polynomial $Q$ would vanish
somewhere in $(0,1]$. A zero would give a nonzero test on the
critical orbit which the centered pullback multiplies by a number at
least one. The norm does not allow this, because it decreases
strictly on every nonzero test.

This first proof uses properties 1 and 4 of the norm. We also give
two other ways to rule out the same test. None requires an estimate
on the expansion along the critical orbit.}{
\routegraph{A zero gives a test}{If $Q$ vanishes at a point of $(0,1]$, a combination of evaluations on the critical orbit is an eigenvector of the pullback.}
{The norm forbids it}{Above order two the norm of a nonzero test decreases strictly under the folding map. So $Q(1)>0$.}
{Counting}{Every preimage of the critical point persists when the parameter decreases. The number of laps can only grow.}}
\newcommand{\htop}{h_{\rm top}}

\begin{partintro}{Positive transversality at the superattracting parameters}
\stab{
\isym{f c}{f_c}\isym{ell}{\ell}\isymdef{K c}{K_c}\isymdef{h top}{\htop}\isym{n}{n}\isymdef{Q}{Q}\isymdef{y c}{y(c)}%
$f_c,\ \ell$&The map $x\mapsto|x|^\ell+c$ on the real line, with a real parameter $c$, and its critical order.\\
$K_c,\ \htop$&The set of points whose orbit under $f_c$ is bounded, and the topological entropy of $f_c$ on this set.\\
$n,\ Q$&The least period of the critical point $0$, at a parameter where it is periodic, and the polynomial $Q(t)=\sum_{j<n}t^j/(f_c^j)'(c)$.\\
$y(c)$&A preimage of the critical point, followed continuously as the parameter moves.\\
}
\section*{Periodic orbits do not disappear}
Consider the maps $f_c(x)=|x|^\ell+c$. When $c$ is large every orbit
escapes to infinity. Lower the graph. Periodic orbits appear, and the
dynamics on the bounded orbits becomes richer. The topological
entropy counts the orbits which we can tell apart. \emph{Can it only
grow as $c$ decreases?}

For $\ell=2$ it can only grow. This is the theorem of Milnor and
Thurston \cite{MT}, and the known proofs for the quadratic family go
through the complex plane. When the order is not an even integer
there is no polynomial and nothing to extend near the critical
point.

Where could the entropy go down? Follow a preimage $y(c)$ of the
critical point. As long as it lies above the critical value $c$ it
has two preimages of its own, and these give turning points of higher
iterates. If $y(c)$ fell below the critical value, they would be
lost. The two can only change order at a parameter where they
coincide, and there the critical point is periodic. So everything is
decided at such parameters, by the sign of one number. It is
positive exactly when the critical value moves faster than the
preimage. Then, as $c$ decreases, $y(c)$ can enter the region above
the critical value, and it can never leave it
(Figure~\ref{fig:introcollision}).

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[x=4.7cm,y=3.1cm]
 \fill[haze] (0,0)--(1.3,1.3)--(0,1.3)--cycle;
 \draw[axisline] (0,0) rectangle (1.3,1.3);
 \draw[primary] (0,0)--(1.3,1.3);
 \draw[second,domain=0:1.3,samples=60] plot(\x,{1.7-pow(1.7-\x,.25)});
 \node[hot] at (.7,.7){};
 \draw[guide] (.7,0)--(.7,.7);
 \node[below] at (.7,0){$c_0$};
 \node[sea,anchor=west,rotate=33.4] at (.93,1.02){$x=c$};
 \node[copper,anchor=west] at (.03,.47){$x=y(c)$};
 \node[txt,anchor=west] at (.05,1.16){above the critical value};
 \node[txt,anchor=east] at (1.27,.2){below it};
 \draw[move] (1.2,-.2)--(.2,-.2) node[midway,below]{$c$ decreases};
 \node[above,boxlabel] at (.65,1.4){A preimage meets the critical value};
\end{scope}
\begin{scope}[shift={(8.3,.3)},x=4.4cm,y=2.6cm]
 \draw[axisline,->] (0,0)--(1.2,0) node[right]{$t$};
 \draw[axisline,->] (0,0)--(0,1.32);
 \draw[guide] (1,0)--(1,1.2);
 \draw[primary,domain=0:1,samples=40] plot(\x,{1-.9*\x+.5*\x*\x});
 \draw[slate,densely dashed,line width=.9pt,domain=0:1,samples=40] plot(\x,{1-2.5*\x+1.5*\x*\x});
 \node[hot] at (0,1){};
 \draw[copper,line width=1.1pt] (.637,-.045)--(.697,.045) (.637,.045)--(.697,-.045);
 \node[left] at (0,1){$1$};\node[below] at (1,0){$1$};\node[below] at (0,0){$0$};
 \node[sea,anchor=west] at (1.02,.62){$Q$};
 \node[txt,anchor=west] at (.4,.31){a zero is excluded};
 \node[above,boxlabel] at (.6,1.555){The polynomial of the critical orbit};
\end{scope}
\end{tikzpicture}
\caption[A collision and the polynomial which decides it]{Left: the
plane of the parameter $c$ and the point $x$. The line is the
critical value, the lowest point of the image of $f_c$. The curve is
a preimage $y(c)$ of the critical point, drawn for the period two
and the order four. At $c_0$ the two meet and the critical point is
periodic. Positive transversality says that at every meeting the
curve passes above the line as $c$ decreases. Right: the polynomial
$Q$ starts at $Q(0)=1$. A zero in $(0,1]$ would give a test which the
folding map reproduces, and the norm excludes it. So $Q(1)>0$.}
\label{fig:introcollision}
\end{bookfigure}

\section*{One number, and a polynomial around it}
Let $0$ have least period $n$ under $f_c$. The number is
\[
 \frac{\partial_cf_c^n(0)}{(f_c^{n-1})'(c)}
   =\sum_{j=0}^{n-1}\frac1{(f_c^j)'(c)} ,
\]
and its positivity is called positive transversality. The terms of
the sum have both signs, and they can be large, since nothing
prevents the critical orbit from passing close to zero.

The first tool sees the sum as the value at $t=1$ of the polynomial
$Q(t)=\sum_{j<n}t^j/(f_c^j)'(c)$. We have $Q(0)=1$. Suppose that $Q$
vanishes at some $t$ in $(0,1]$. Put the coefficients of $Q$ as
weights on the points of the critical orbit. A short computation
shows that this is a test, and that the centered pullback by $f_c$
multiplies it by $1/t\ge1$. But a norm with the first and the fourth
property decreases strictly on every nonzero test, above order two.
So there is no zero, and $Q(1)>0$.

\section*{The main results}
\begin{partresult}[Positive transversality, Theorem~\ref{en:trans}]
\resultlinks{positive}
Let $\ell\ge4$ be a real number and let $c$ be a parameter at which
the critical point $0$ has least period $n$ under $f_c$. Then
$Q(t)>0$ for $0\le t\le1$. In particular
\[
 \frac{\partial_cf_c^n(0)}{(f_c^{n-1})'(c)}=Q(1)>0 .
\]
The same holds at an order $\ell>2$ whenever some norm has the first
and the fourth of the seven properties at that order.
\end{partresult}

\begin{partresult}[Monotonicity of entropy, Theorem~\ref{en:entropy}]
\resultlinks{entropy}
Let $\ell=2$ or let $\ell\ge4$ be real. If $c_1<c_2$, then
\[
 \htop\big(f_{c_1}|_{K_{c_1}}\big)\ge\htop\big(f_{c_2}|_{K_{c_2}}\big).
\]
\end{partresult}

\begin{partresult}[The real Thurston map, Theorem~\ref{thur:th:main}]
\resultlinks{thurston}
Fix an admissible periodic or preperiodic combinatorics with at
least three marked points. Let $\ell=2$ or $\ell\ge4$.
On the space of configurations modulo affine maps there is a
complete Finsler distance for which the pullback $\sigma$ is a
strict contraction. On each bounded set one contraction factor
less than one works for all pairs of points.

The map $\sigma$ has a unique fixed point. The iterates of every
initial configuration converge to it, and there is exactly one
parameter realizing the prescribed combinatorics. In the periodic
case $Q$ has no zero in the closed complex unit disk.
\end{partresult}

\section*{How to read this part}
The part has one chapter. Its first section turns a zero into a
test. We first use strict decrease, then examine the quadratic
case where symmetric tests preserve area (Proposition~\ref{en:two}).
This leads to the proof by reflection. Lemma~\ref{en:rectangle}
gives another proof from a single local estimate.
The second section is the passage from
the sign to the entropy. It counts the points which reach the
critical point at a given time and quotes the theorem of Misiurewicz
and Szlenk \cite{MSz}. The norm plays no role in it.

In Section~\ref{thur:sec:intro} we return to the polynomial $Q$.
The derivative of the real Thurston map gives the same centered
pullback on a moving configuration. The rest of the chapter uses
this observation to recover a critical orbit from its finite
combinatorics. The compact sets of Proposition~\ref{thur:pr:compact}
also give an existence proof at every real order greater than one.

What is inherited and what is new? That monotonicity follows from
positive transversality is classical, and Tsujii \cite{Ts} obtained
the sign for the quadratic family from a spectral property of a
transfer operator. Levin, Shen and van Strien
\cite[Theorem~1.2]{LSvS} proved it for large orders, how large
depending on the critical orbit. Benedicks and Rodrigues \cite[Theorems~4.2 and~4.3]{BR} state that entropy
is monotone in the parameter for every real critical order greater
than one, but the proof seems to be incomplete.
The manuscript \cite{ERP} treats
every real order $\ell>1$ by the induction over inverse branches
which Part~\ref{part:sign} develops. What the norm adds, from order
four on, is a proof which does not look at the combinatorics of the
critical orbit, and which asks for no expansion along it.
\end{partintro}


\chapter{Positive transversality, entropy and the real Thurston map}\label{ch:entropy}
\chaptermark{Positive transversality}
\stab{
\isym{ell}{\ell}\isym{c}{c}\isym{f c}{f_c}\isym{n}{n}\isym{x j}{x_j}\isymdef{d j}{d_j}\isym{Q t}{Q(t)}\isymdef{Theta t}{\Theta_t}\isym{P ell c}{P_{\ell,c}}\isym{M}{M}\isym{L}{L}\isym{kappa}{\kappa}\isym{R}{\supprad}\isymdef{xi k}{\xi_k}\isym{K c}{K_c}\isym{h top}{\htop}\isym{beta}{\beta}\isym{c}{c_+}\isym{c}{c_-}\isym{sigma}{\sigma}\isymdef{y i c}{y_i(c)}\isymdef{N m c}{N_m(c)}%
$\ell,\ c,\ f_c$ & A real critical order, a real parameter and the map $f_c(x)=|x|^\ell+c$.\\
$n,\ x_j,\ d_j$ & The least period of $0$ under $f_c$, the points $x_j=f_c^j(c)$ and the derivatives $d_j=(f_c^j)'(c)$, for $0\le j<n$.\\
$Q(t),\ \Theta_t$ & The polynomial $\sum_{j<n}t^j/d_j$ and the functional $v\mapsto\sum_{j<n}(t^j/d_j)\,v(x_j)$.\\
$P_{\ell,c}$ & The pullback \eqref{d:Pdef} of fields by $f_c$, centered at the critical value.\\
$M$ & A norm as in Section~\ref{d:sevensec}. We specify which properties each proof uses.\\
$L,\ \kappa,\ \supprad$ & A nonnegative function on tests, the coefficient of its loss and the half-width of the observation rectangle in Lemma~\ref{en:rectangle}.\\
$\xi_k$ & The derivative of $f_c^k(0)$ with respect to the parameter.\\
$K_c,\ \htop$ & The set of points whose orbit under $f_c$ is bounded, and the topological entropy.\\
$\beta,\ c_+,\ c_-$ & The largest fixed point of $f_c$, the largest parameter which has a fixed point and the parameter $-2^{1/(\ell-1)}$.\\
$\sigma,\ y_i(c)$ & A finite list of signs and the points of the inverse orbit of $0$ which it selects.\\
$N_m(c)$ & The number of points which reach $0$ for the first time at time $m$.\\
}
\index[subject]{monotonicity of entropy}\index[subject]{topological entropy}%
Consider the maps $f_c(x)=|x|^\ell+c$, with a real order $\ell>1$.
In this chapter we prove that, from order four on, their topological
entropy can only grow as $c$ decreases. When $c$ is large every orbit
escapes to infinity. As $c$ decreases periodic orbits appear, and the
dynamics on the set of bounded orbits becomes richer. The topological
entropy counts the orbits which can be distinguished.

For $\ell=2$ it can only grow. This is the theorem of Milnor and
Thurston \cite{MT}, and the proofs for the quadratic family go
through the complex plane. Tsujii \cite{Ts} gave a simple one, which
rests on a spectral property of a transfer operator. In this approach
monotonicity follows from one inequality at each parameter for which
the critical point is periodic. If $0$ has least period $n$ under $f_c$, the
inequality is
\[
 \frac{\partial_cf_c^n(0)}{(f_c^{n-1})'(c)}
 =\sum_{j=0}^{n-1}\frac1{(f_c^j)'(c)}>0 .
\]
It compares two speeds. At such a parameter the critical value meets
a preimage of the critical point, and the inequality says that the
critical value is always the one which overtakes. This is called \dfn{positive transversality}. When the order is not an even integer the map is not
a polynomial, and it has no holomorphic extension near the critical
point. Levin, Shen and van Strien \cite[Theorem~1.2]{LSvS} proved the
inequality when the order is large, how large depending on the number
of points of the critical orbit on the decreasing branch.
Benedicks and Rodrigues \cite[Theorems~4.2 and~4.3]{BR} state that entropy
is monotone in the parameter for every real critical order greater
than one, but the proof seems to be incomplete.
The manuscript \cite{ERP} treats every real order $\ell>1$ by a real
induction over inverse branches, the one which
Part~\ref{part:sign} develops for maps with a diffeomorphic part.

Here we prove the inequality from order four on with the first tool
alone. The sum is the value at $t=1$ of the polynomial
$Q(t)=\sum_jt^j/(f_c^j)'(c)$, and $Q(0)=1$. Suppose that $Q$ vanishes
at some $t$ in $(0,1]$. Then the points of the critical orbit, with
the coefficients of $Q$ as weights, form a test $\Theta$ with
$\Theta\circ P_{\ell,c}=t^{-1}\Theta$. So the folding map reproduces the
test, multiplied by a number at least one. A norm with the first and
the fourth property does not allow it, because above order two it
decreases strictly on every nonzero test (Lemma~\ref{d:nonexp}). We
assume no expansion along the critical orbit, and the order need not
be rational.

The passage from the inequality to the entropy is a known counting
argument which does not involve the norm. We give it in
Section~\ref{en:countsec}, so that the chapter proves what its title
says.

\section{The polynomial of a periodic critical point}\label{en:polysec}\index[subject]{periodic critical point!associated polynomial}
Let $\ell>1$ and $c$ be real numbers and write $f=f_c$. Suppose that
$0$ is periodic, with least period $n\ge1$. We follow the critical
value and put $x_j=f^j(c)$ for $0\le j<n$. Thus $x_0=c$ and
$x_{n-1}=f^n(0)=0$. These $n$ points are distinct, and $x_j\ne0$ for
$j<n-1$. The derivative of $f$ vanishes only at zero. So the numbers
\[
 d_j=(f^j)'(c)=\prod_{i<j}f'(x_i)\qquad(0\le j<n)
\]
are not zero, and $d_0=1$. We collect their inverses in a polynomial,
\[
 Q(t)=\sum_{j=0}^{n-1}\frac{t^j}{d_j}\,.
\]
Why this polynomial? Its value at one is the speed at which the
critical point leaves its orbit when the parameter moves, measured
in the scale of the orbit.

\begin{lemma}[The derivative in the parameter]\label{en:derivative}
\leancurrent{mapping/Universality/CriticalPolynomial}
Let $0$ have least period $n$ under $f_c$. The function
$s\mapsto f_s^n(0)$ is of class $C^1$, and its derivative at $s=c$ is
$d_{n-1}\,Q(1)$.
\end{lemma}
\begin{proof}
The map $(s,x)\mapsto|x|^\ell+s$ is of class $C^1$ on the plane, so
every $s\mapsto f_s^k(0)$ is of class $C^1$. Let $\xi_k$ be its
derivative at $s=c$. Then $\xi_1=1$. Since $f^k(0)=x_{k-1}$, the
chain rule gives
\[
 \xi_{k+1}=1+f'(x_{k-1})\,\xi_k\qquad(1\le k<n).
\]
Divide by $d_k=d_{k-1}f'(x_{k-1})$. We get
$\xi_{k+1}/d_k-\xi_k/d_{k-1}=1/d_k$. The sum over $1\le k<n$
telescopes to $\xi_n/d_{n-1}-1=Q(1)-1$.
\end{proof}

\begin{theorem}[Positive transversality]\label{en:trans}
\leancurrent{mapping/Universality/PositiveTransversality,mapping/Universality/OrbitShift,mapping/Universality/FourTransfer,mapping/Universality/SymmetricTransfer,mapping/Universality/WeakTransversality,mapping/Universality/ReflectionEquality,mapping/Universality/LossTransversality}
Let $\ell>2$ be a real number, and suppose that some norm as in\index[subject]{positive transversality!polynomial criterion}
Section~\ref{d:sevensec} has properties 1 and 4 at the order $\ell$.
Let $c$ be a real parameter at which $0$ has least period $n$ under
$f_c$. Then
\[
 Q(t)>0\quad\text{for }0\le t\le1,\qquad\text{and in particular}\qquad
 \frac{\partial_cf_c^n(0)}{(f_c^{n-1})'(c)}=Q(1)>0 .
\]
For every real $\ell\ge4$ the hypothesis holds, with the norm of
Chapter~\ref{ch:conformal}.
\end{theorem}
\begin{proof}
If $n=1$, then $Q=1$. Let $n\ge2$ and write $P=P_{\ell,c}$. Recall
from \eqref{d:Pdef} that
\[
 (Pv)(x)=\frac{v(f(x))-v(c)}{f'(x)}\quad(x\ne0),\qquad(Pv)(0)=0 ,
\]
for a real function $v$ on the line. For real $t$ we weigh the
values of $v$ on the critical orbit with the coefficients of $Q$,
\[
 \Theta_t(v)=\sum_{j=0}^{n-1}\frac{t^j}{d_j}\,v(x_j),
 \qquad\text{so that}\qquad\Theta_t(1)=Q(t).
\]

\emph{The pullback shifts the weights.}
The last term of $\Theta_t(Pv)$ vanishes, because $x_{n-1}=0$. For
$j\le n-2$ we have $f(x_j)=x_{j+1}$ and $d_jf'(x_j)=d_{j+1}$. Hence
\begin{equation}\label{en:shift}
 t\,\Theta_t(Pv)
 =\sum_{j=0}^{n-2}\frac{t^{j+1}}{d_{j+1}}\big(v(x_{j+1})-v(c)\big)
 =\sum_{j=0}^{n-1}\frac{t^j}{d_j}\big(v(x_j)-v(c)\big)
 =\Theta_t(v)-Q(t)\,v(c).
\end{equation}
In the second step we added the term $j=0$, which is zero since
$x_0=c$.

\emph{A zero gives a test.}
Suppose that $Q(t)=0$ for some $t$ in $(0,1]$. By \eqref{en:shift},
$\Theta_t\circ P=t^{-1}\Theta_t$, and $\Theta_t(1)=0$. The identity
function satisfies $P\,\id=\id/\ell$. So
$\Theta_t(\id)=(t/\ell)\,\Theta_t(\id)$, and $\Theta_t(\id)=0$ because
$t/\ell<1$. Thus $\Theta_t$ vanishes on the affine functions. Its
points are distinct and its weights $t^j/d_j$ are not zero. So
$\Theta_t$ is a nonzero test.

\emph{The norm forbids it.}
By Lemma~\ref{d:nonexp} no nonzero test $\Theta$ satisfies
$\Theta\circ P=\lambda\,\Theta$ with $|\lambda|\ge1$. Here
$\lambda=t^{-1}\ge1$. So $Q$ has no zero in $(0,1]$. Since $Q(0)=1$,
it is positive on $[0,1]$. The formula for $Q(1)$ is
Lemma~\ref{en:derivative}, and the last assertion is
Theorem~\ref{d:Mseven}.
\end{proof}

\begin{remark}[What the strict inequality buys]\label{en:strict}
At a zero $t\in(0,1]$ of $Q$, the shift \eqref{en:shift} gives
\[
 \Theta_t\circ P_{\ell,c}=t^{-1}\Theta_t,\qquad
 \T^\HH_{\ell,c}q_{\Theta_t}=t^{-1}q_{\Theta_t}.
\]
Nonexpansion excludes $t<1$ because $q_{\Theta_t}\ne0$ and $t^{-1}>1$.
Thus $Q>0$ on $[0,1)$ and $Q(1)\ge0$. At $t=1$ the only remaining
obstruction is that the particular test
$\Theta_1=\sum_{j=0}^{n-1}d_j^{-1}\delta_{x_j}$ might be fixed.
Strict decrease on this test suffices. We need no uniform
contraction factor (Remark~\ref{a:sharp}).
\end{remark}

At the order two the fourth property has no strict part, and the
area is preserved on symmetric tests. The test which a zero of $Q$
would produce is not symmetric. This is enough.

\begin{proposition}[The order two]\label{en:two}
\leancurrent{mapping/Universality/QuadraticTransversality,mapping/Universality/PositiveTransversality}
Let $\ell=2$ and let $0$ have least period $n$ under $f_c$. Then
$Q(t)>0$ for $0\le t\le1$.
\end{proposition}
\begin{proof}
The area has properties 1 and 4 at the order two, so the first part
of Lemma~\ref{d:nonexp} applies with $M=I$. As in
Remark~\ref{en:strict} it remains to exclude a zero at $t=1$.
Suppose $Q(1)=0$ and let $\Theta=\Theta_1$, a nonzero test with
$\Theta\circ P=\Theta$. Put $\stripQ=\exp_2^*q_\Theta$ and let
$\stripQ^{\rm s}=\tfrac12(\stripQ+\Rf_2\stripQ)$ be its symmetric
part. By \eqref{s:ordertwo}, $\T_2\stripQ=2\,\stripQ^{\rm s}|_{S_1}$.
The reflection $\Rf_2$ exchanges the two unit layers of $S_2$ and
preserves $|\stripQ^{\rm s}|$. Hence
\[
 I_{S_1}(\T_2\stripQ)=I_{S_2}(\stripQ^{\rm s})
 \le\tfrac12\big(I_{S_2}(\stripQ)+I_{S_2}(\Rf_2\stripQ)\big)
 =I_{S_2}(\stripQ).
\]
As in the proof of Lemma~\ref{d:nonexp}, the two charts carry the
ends of this chain to $I_\HH(q_{\Theta\circ P})$ and
$I_\HH(q_\Theta)$. These are equal, so the triangle inequality in the
middle is an equality. Then the quotient $\Rf_2\stripQ/\stripQ$ of
two holomorphic functions is nonnegative wherever it is defined, so
it is constant. Applying $\Rf_2$ twice shows that the square of this
constant is one. Thus $\Rf_2\stripQ=\stripQ$. By Lemma~\ref{p:mirror} and
the injectivity in Lemma~\ref{p:qtest}\,(i) the test is equal to its
mirror image,
\[
 \sum_{j=0}^{n-1}\frac1{d_j}\,\delta_{x_j}
 =-\sum_{j=0}^{n-1}\frac1{d_j}\,\delta_{-x_j}.
\]
Compare the weights at the point zero. On the left it is
$1/d_{n-1}$, since $x_{n-1}=0$, and on the right it is $-1/d_{n-1}$.
This is a contradiction.
\end{proof}

Compare \cite{Ts}. What survives of this argument at another order?
We can replace strictness in Theorem~\ref{en:trans} by scalar
concavity. More precisely, the conclusion holds at every $\ell\ge2$
for which a norm as in Section~\ref{d:sevensec} has properties 1, 3
and the weak inequality in property 4.

\begin{proof}[Proof using reflection]
By Remark~\ref{en:strict} we need only rule out $Q(1)=0$.
Otherwise $q=q_{\Theta_1}$ is fixed by $\T^\HH_{\ell,c}$.
Put $q^\#(z)=\overline{q(-\bar z)}$ and $s=(q+q^\#)/2$.
The fold takes the same value on $q$ and $s$. Hence
\[
 M(q)=M(\T^\HH_{\ell,c}s)\le M(s)\le M(q).
\]
Why does equality imply symmetry for this norm? Put
$g^2=((|q|+|q^\#|)/2)^2-|s|^2$, with $g\ge0$. The function
$H(x)=M(\sqrt{|s|^2+xg^2})$ is finite by solidity and concave for
$x\ge0$ by property 3. We have $H(0)=M(q)$ and $H(1)\le M(q)$.
For $t\ge1$ the chord through zero and one gives
\[
 tM(g)\le H(t^2)\le H(0)+t^2\big(H(1)-H(0)\big)\le M(q).
\]
Thus $M(g)=0$. Since $g$ is continuous in $\HH$, it vanishes there.
As in Proposition~\ref{en:two}, equality in the triangle inequality
at each point gives $q^\#=q$. The coefficient of $\Theta_1$ at zero
must then vanish, contradicting $1/d_{n-1}\ne0$.
\end{proof}

This is the equality case of the estimate we use again in
Lemma~\ref{d:squares}.

\subsection*{A loss on one rectangle}
There is a third way to exclude the test. If it were fixed, we
would see the same nonzero differential on the same rectangle
after every fold. How could a nonnegative quantity keep decreasing
by its local size? The argument also covers a multiplier of
modulus greater than one.

\begin{normlemma}[One rectangle suffices]\label{en:rectangle}
\leancurrent{mapping/Universality/LossTransversality,mapping/Universality/LocalDetection}
Fix $\ell\ge2$ and $c\in\R$. Suppose that for some $\supprad>0$
and $\kappa>0$ a function $L$ from tests to $[0,\infty)$ satisfies
\[
 L(\Theta\circ P_{\ell,c})+\kappa[q_\Theta]_\supprad\le L(\Theta)
 \qquad\text{for every test }\Theta .
\]
Then no nonzero test satisfies $\Theta\circ P_{\ell,c}=\lambda\Theta$
with a real $\lambda$ of modulus at least one. In particular, if
$0$ is periodic under $f_c$, then $Q(t)>0$ on $[0,1]$.
\end{normlemma}
\begin{proof}
For a nonzero test, $q_\Theta\ne0$ by Lemma~\ref{p:qtest}\,(i).
Hence $[q_\Theta]_\supprad>0$. Otherwise \eqref{localsize} and
continuity would give $q_\Theta=0$ on the open rectangle
$D_\supprad$, and the identity theorem would give zero throughout
$\HH$.

Suppose such a multiplier exists. After $j$ steps the test is
$\lambda^j\Theta$ and its local size is
$|\lambda|^j[q_\Theta]_\supprad$. Summing the assumed inequality
for $j=0,\ldots,k-1$ gives
\[
 k\kappa[q_\Theta]_\supprad
 \le \kappa\sum_{j=0}^{k-1}|\lambda|^j[q_\Theta]_\supprad
 \le L(\Theta)-L(\lambda^k\Theta)\le L(\Theta).
\]
Letting $k$ tend to infinity gives a contradiction. At a zero $t$ of
$Q$ in $(0,1]$, the test constructed in Theorem~\ref{en:trans}
would have multiplier $1/t$. Since $Q(0)=1$, this proves the sign.
\end{proof}

With properties 1 and weak 4 we can identify the image differential
by Lemma~\ref{d:nonexp}. Property 5 now gives the hypothesis of
Lemma~\ref{en:rectangle} with $L(\Theta)=F(q_\Theta)$, the shift
zero in \eqref{d:fifth} and any one $\supprad>0$. Only the local
size was scaled in the proof. We need no homogeneity of $L$, and
we may choose the rectangle and the coefficient separately at each
periodic parameter. For orders strictly between two and four each
of these arguments remains conditional on its stated estimates.

\section{Lap numbers and the preimages of the critical point}\label{en:countsec}\index[subject]{lap numbers}\index[subject]{preimages of the critical point}
How does a sign at the periodic parameters control the entropy? In
this section $\ell>1$ is a real order with the following property.
\begin{equation}\label{en:sign}
 \text{At every real parameter for which $0$ is periodic under $f_c$
 we have $Q(1)>0$.}
\end{equation}
By Theorem~\ref{en:trans} and Proposition~\ref{en:two} this holds for
$\ell=2$ and for every real $\ell\ge4$. The norm plays no further
role.

A parameter with periodic critical point is one at which the
critical value $c$ meets a preimage of the critical point. The sign
says which of the two is moving faster.

\begin{lemma}[Which way does a collision go?]\label{en:collision}
\leancurrent{mapping/Universality/PreimageCollision,mapping/Universality/PrecriticalWords}
Let $0$ have least period $n$ under $f_{c_0}$. Near $c_0$ there is a
unique continuous function $y$ with
\[
 f_c^{n-1}(y(c))=0,\qquad y(c_0)=c_0 .
\]
It is of class $C^1$, and the derivative of $y(c)-c$ at $c_0$ is
$-Q(1)$.
\end{lemma}
\begin{proof}
The function $F(c,x)=f_c^{n-1}(x)$ is of class $C^1$ on the plane,
and $\partial_xF(c_0,c_0)=d_{n-1}\ne0$. The implicit function theorem
gives $y$ and its uniqueness. Now $f_c^n(0)=F(c,c)$, while
$F(c,y(c))=0$. Differentiate both at $c_0$ and subtract. The terms
with $\partial_cF$ cancel, and
\[
 \xi_n=d_{n-1}\big(1-y'(c_0)\big).
\]
By Lemma~\ref{en:derivative}, $\xi_n=d_{n-1}Q(1)$.
\end{proof}

Under \eqref{en:sign} the difference $y(c)-c$ is therefore decreasing
at $c_0$. The preimage of the critical point is above the critical
value just before the collision and below it just after. Below the
critical value there are no points of the image of $f_c$. So the
collision destroys preimages as $c$ increases, and never creates
them. Let us make this precise.

A point $x$ \emph{reaches $0$ for the first time at time $m\ge0$} if
$f_c^m(x)=0$ and $f_c^i(x)\ne0$ for $i<m$. Read its orbit backwards
from zero, $y_i=f_c^{m-i}(x)$. Then $y_0=0$ and
$|y_{i+1}|^\ell=y_i-c>0$. So the point is determined by the signs
$\sigma_i$ of $y_i$, for $1\le i\le m$. Conversely, let
$\sigma=(\sigma_1,\dots,\sigma_m)$ be a list of signs $\pm1$. We say
that $\sigma$ is \emph{realized at $c$} if the recursion
\begin{equation}\label{en:recursion}
 y_0=0,\qquad y_{i+1}=\sigma_{i+1}\,(y_i-c)^{1/\ell},
 \qquad y_i>c\quad(0\le i<m)
\end{equation}
can be carried out. Then $y_m$ reaches $0$ for the first time at
time $m$. So the number $N_m(c)$ of points which reach $0$ for the
first time at time $m$ is the number of lists of length $m$ which
are realized at $c$. The empty list gives $N_0(c)=1$.

\begin{proposition}[Preimages persist]\label{en:persist}
\leancurrent{mapping/Universality/PreimagesPersist,mapping/Universality/PrecriticalWords}
Assume \eqref{en:sign}. A list of signs which is realized at a
parameter $c_2$ is realized at every $c_1<c_2$. Consequently each
$N_m$ is a nonincreasing function of $c$.
\end{proposition}
\begin{proof}
Fix a list $\sigma$ of length $m$. Each $y_i$ is defined and
continuous on the open set of parameters where the inequalities
before it in \eqref{en:recursion} hold. So the set $D$ of parameters
at which $\sigma$ is realized is open. Suppose that $c_2\in D$ and
that some $c_1<c_2$ is not in $D$. Let $c_0\ge c_1$ be the left
endpoint of the component of $D$ which contains $c_2$. Then
$c_0\notin D$. Let $j<m$ be the first index with $y_j(c_0)\le c_0$.
The functions $y_0,\dots,y_j$ are defined and continuous near $c_0$,
and $y_j(c)>c$ for $c_0<c\le c_2$. Letting $c$ decrease to $c_0$ we
get $y_j(c_0)=c_0$.

At the parameter $c_0$ we have $f_{c_0}^i(c_0)=y_{j-i}(c_0)$ for
$0\le i\le j$. This is zero for $i=j$ and not for $i<j$. So $0$ has
least period $j+1$ under $f_{c_0}$. Near $c_0$ the function $y_j$ is
continuous, $f_c^{\,j}(y_j(c))=0$ and $y_j(c_0)=c_0$. So $y_j$ is the
function of Lemma~\ref{en:collision}, and the derivative of
$y_j(c)-c$ at $c_0$ is $-Q(1)<0$. Then $y_j(c)<c$ for $c>c_0$ close
to $c_0$. This contradicts $y_j(c)>c$ on $(c_0,c_2]$.
\end{proof}

It remains to pass from these numbers to the entropy. We need to
know where the bounded orbits are. The fixed points of $f_c$ on the
positive half-line are the solutions of $x-x^\ell=c$. The function
$x-x^\ell$ increases on $[0,\ell^{-1/(\ell-1)}]$ and then decreases
to $-\infty$. Let $c_+$ be its maximum. For $c\le c_+$ let $\beta$
be the largest solution of $\beta-\beta^\ell=c$. Let
$c_-=-2^{1/(\ell-1)}$.

\begin{lemma}[The invariant interval]\label{en:interval}
\leancurrent{mapping/Universality/TrappingInterval}
Let $K_c$ be the set of points whose orbit under $f_c$ is bounded.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item If $c>c_+$, then $K_c$ is empty.
\item If $c\le c_+$, then every $x$ with $|x|>\beta$ has an
unbounded orbit, and $f_c([-\beta,\beta])=[c,\beta]$.
\item We have $c\ge-\beta$ if and only if $c\ge c_-$. So
$K_c=[-\beta,\beta]$ for $c_-\le c\le c_+$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For every $x$ we have $f_c(x)-|x|=c-(|x|-|x|^\ell)\ge c-c_+>0$.
So $f_c^k(x)\ge|x|+k\,(c-c_+)$.

(ii) If $|x|>\beta$, then $|x|-|x|^\ell<c$, that is, $f_c(x)>|x|$.
So the orbit increases. If it were bounded it would converge to a
fixed point larger than $\beta$. The image of $[-\beta,\beta]$ is
$[f_c(0),f_c(\beta)]=[c,\beta]$.

(iii) Since $c=\beta-\beta^\ell$, the inequality $c\ge-\beta$ says
$\beta^{\ell-1}\le2$, that is, $\beta\le-c_-$. The function
$x-x^\ell$ decreases from $\ell^{-1/(\ell-1)}$ on. Both $\beta$ and
$-c_-$ lie in this range, and the value of the function at $-c_-$ is
$c_-$. So $\beta\le-c_-$ if and only if $c\ge c_-$. In this case
$[-\beta,\beta]$ is invariant and contains $K_c$, by (ii). So it is
$K_c$.
\end{proof}

\begin{theorem}[Monotonicity of entropy]\label{en:entropy}
\leancurrent{mapping/Universality/EntropyOrders,mapping/Universality/PowerEntropy,mapping/Universality/WeakTransversality,mapping/Universality/LapFormula,mapping/Universality/LapNet,mapping/Universality/LapCover,mapping/Universality/LapGrowth,mapping/Universality/PrecriticalCuts,mapping/Universality/LossTransversality}
Let $\ell>1$ be a real order with the property \eqref{en:sign}. Then\index[subject]{monotonicity of entropy}\index[subject]{topological entropy}\index[subject]{entropy!monotonicity}
\[
 c_1<c_2\quad\Longrightarrow\quad
 \htop\big(f_{c_1}|_{K_{c_1}}\big)\ge\htop\big(f_{c_2}|_{K_{c_2}}\big),
\]
where the entropy on the empty set is zero. In particular this holds
for $\ell=2$ and for every real $\ell\ge4$.
\end{theorem}
\begin{proof}
Write $h(c)$ for the entropy of $f_c$ on $K_c$.

\emph{Between $c_-$ and $c_+$.}
Here $K_c=[-\beta,\beta]$. Where are the turning points of $f_c^k$
on this interval? Let $x$ be an interior point. If no $f_c^i(x)$
with $i<k$ is zero, then $f_c^k$ is a local homeomorphism at $x$.
Otherwise let $i<k$ be the first time with $f_c^i(x)=0$. Then
$f_c^{i+1}$ has a strict local minimum at $x$, with value $c$. The
remaining iterate $f_c^{k-i-1}$ is strictly monotone on a small
interval $[c,c+\varepsilon)$, because it has finitely many turning
points. So $f_c^k$ has a strict local extremum at $x$. The endpoints
$\pm\beta$ are mapped to the fixed point $\beta>0$ and never reach
zero. Hence the turning points of $f_c^k$ are the points which reach
$0$ for the first time before time $k$, and the number of maximal
intervals on which $f_c^k$ is monotone is
\[
 1+\sum_{m=0}^{k-1}N_m(c)\ \le\ 2^k .
\]
By the theorem of Misiurewicz and Szlenk \cite{MSz} the entropy
$h(c)$ is the exponential growth rate of this number as
$k\to\infty$. By Proposition~\ref{en:persist} the number is
nonincreasing in $c$ for each $k$. So $h$ is nonincreasing on
$[c_-,c_+]$, and $h\le\log2$ there.

\emph{Above $c_+$.}
Here $K_c$ is empty and $h(c)=0$.

\emph{Below $c_-$.}
We show that $h(c)=\log2$. This finishes the proof, because $h$ is
at most $\log2$ everywhere else. By Lemma~\ref{en:interval} we have
$c<-\beta$. Put $e=(-\beta-c)^{1/\ell}>0$. The two inverses
$y\mapsto\pm(y-c)^{1/\ell}$ map $[-\beta,\beta]$ onto the intervals
$[e,\beta]$ and $[-\beta,-e]$. A point of $[-\beta,\beta]$ outside
these two intervals is mapped below $-\beta$ and escapes. So $K_c$
is the set of points whose orbit stays in the two intervals. For
each word of $k$ signs the set of points whose first $k$ iterates,
starting with the point itself, lie in the intervals with these
signs is a compact interval. Each iterate $f_c^i$ with $i\le k$ is
monotone on it, and $f_c^k$ maps it onto $[-\beta,\beta]$. So it
contains a point of $K_c$. Choose one for each word. Two of these
$2^k$ points are at distance at least $2e$ at the first time at
which their words differ. So $h(c)\ge\log2$.

Conversely, let $\varepsilon>0$ and take points of $K_c$ any two of
which are at distance at least $\varepsilon$ at some time before
$k$. Order those which follow the same word,
$z_1<\dots<z_r$. Each pair $z_s,z_{s+1}$ is separated at some time
$i<k$. For a fixed $i$ the intervals between $f_c^i(z_s)$ and
$f_c^i(z_{s+1})$ do not overlap, by monotonicity, and they lie in
$[-\beta,\beta]$. So at most $2\beta/\varepsilon$ pairs are
separated at time $i$, and $r\le1+2\beta k/\varepsilon$. The number
of points is at most $2^k(1+2\beta k/\varepsilon)$, and
$h(c)\le\log2$.
\end{proof}

\begin{remark}[What the counting uses]\label{en:scope}
The second section uses the sign \eqref{en:sign} and nothing else. So
it gives the monotonicity of entropy at any order $\ell>1$ for which
the sign is known, whatever its proof. Another source is the
manuscript \cite{ERP}, which obtains the sign at every real order
$\ell>1$ from an induction over inverse branches.
Part~\ref{part:sign} develops that induction for maps with a diffeomorphic part.
What the norm adds, from order four on, is a proof of the sign which
does not look at the combinatorics of the critical orbit at all.
\end{remark}

\paragraph{The formal proof.}
In \leanid{positive_of_four} we obtain definiteness on continuous
coefficients from property 2 with the empty family. The argument on
one rectangle is \leanid{TestLoss.excludes}. All three proofs of the
sign lead to \leanid{entropy_monotone} via the lap numbers.


\section{The real Thurston map}\label{thur:sec:intro}
\chaptermark{The real Thurston map}
\index[subject]{Thurston map, real}\index[subject]{spider algorithm}%
\stab{
\isym{ell}{\ell}\isym{c}{c}\isym{f c}{f_c}\isym{n}{n}\isym{k}{k}\isym{nu}{\nu}\isymdef{epsilon i}{\varepsilon_i}\isymdef{prec}{\prec}\isym{X}{X}\isymdef{Delta}{\Delta}\isymdef{x}{[x]}\isymdef{sigma}{\protect\widetilde\sigma}\isym{sigma}{\sigma}\isymdef{A x}{\mathcal A_x}\isymdef{T x}{\mathcal T_x}\isym{P ell c}{P_{\ell,c}}\isym{A a b}{A_{a,b}}\isym{M}{M}\isym{I}{I}\isym{C eq}{C_{\rm eq}}\isymdef{N x}{N_x}\isymdef{norm cdot x}{\Vert \cdot\Vert _x}\isymdef{dist}{\dist}\isymdef{kappa xi}{\kappa(\xi)}\isymdef{g ij}{g_{ij}}\isymdef{alpha i j}{\alpha(i,j)}\isymdef{K h}{K_h}\isym{d j}{d_j}\isym{Q t}{Q(t)}%
$\ell,\ c,\ f_c$&A real order $\ell>1$, a real parameter and the map $f_c(x)=|x|^\ell+c$.\\
$n,\ k,\ \nu,\ \varepsilon_i,\ \prec$&The number of marked points $x_i=f_c^i(0)$, the index $k$ with $f_c(x_n)=x_{k+1}$, the map $\nu$ of indices induced by $f_c$, the sign of $x_i$ and the order of the points.\\
$X,\ \Delta,\ [x]$&The configurations $x\in\R^n$ with the order $\prec$, their space modulo increasing affine maps, and the class of $x$.\\
$\widetilde\sigma,\ \sigma$&The pullback map on $X$ and the map which it induces on $\Delta$.\\
$\mathcal A_x,\ \mathcal T_x$&The restrictions to $x$ of the affine vector fields, and the tests supported on the points of $x$.\\
$P_{\ell,c},\ A_{a,b}$&The pullback of fields by $f_c$ centered at the critical value, and the pullback by $t\mapsto a+bt$, as in \eqref{d:Pdef} and Lemma~\ref{p:transport}.\\
$M,\ I,\ C_{\rm eq}$&A norm on $A^1(\HH)$ as in Section~\ref{d:sevensec}, the area $I(q)=\int_\HH|q|\dA$, and the constant in $I\le M\le C_{\rm eq}I$.\\
$N_x,\ \|\cdot\|_x,\ \dist$&The norm $N_x(\Theta)=M(q_\Theta)$ on $\mathcal T_x$, its dual norm on vectors, and the distance on $\Delta$ which it defines.\\
$\kappa(\xi)$&The norm of the derivative of $\sigma$ at the point $\xi\in\Delta$.\\
$g_{ij},\ \alpha(i,j),\ K_h$&The gap between two points of the normalized configuration, the separation time of two indices, and the invariant compact sets of Proposition~\ref{thur:pr:compact}.\\
$d_j,\ Q(t)$&The derivative $(f_c^j)'(c)$ and the polynomial $\sum_{j<n}t^j/d_j$ of Section~\ref{en:polysec}.\\
}
In the \hyperref[history:realpullback]{example of period three}
we pulled back all the marked points at once. We now do this for
an arbitrary admissible configuration.

What else does the polynomial $Q$ tell us? Until now we have
looked for zeros on a real interval. To understand its complex
zeros we shall let all the points of the critical orbit move at
once. We keep their order and pull them back, choosing at each
point the branch prescribed by its sign. Can we recover the
parameter from an arbitrary initial configuration?

There is one change of indices. In Section~\ref{en:polysec} we
started at the critical value and counted iterates from there.
For the rest of this chapter we count from the critical point,
so $x_1=c$ on a critical orbit. The derivative $d_j$ still counts
$j$ iterates starting at $c$.

Let $0$ be periodic of period $n$ under $f_c$, and put $x_i=f_c^i(0)$.
The $n$ points satisfy
\[
 x_{i+1}=|x_i|^\ell+x_1\quad(1\le i<n),\qquad x_n=0 .
\]
Read this as a fixed point equation. Given any $n$ points $x_i$ with
the same order and the same signs, solve the equation backwards:
\[
 y_i=\varepsilon_i\,(x_{i+1}-x_1)^{1/\ell}\quad(1\le i<n),\qquad y_n=0,
\]
where $\varepsilon_i$ is the sign of $x_i$. The signs choose the branch
of the root, which is what the legs of a spider do in the complex
plane \cite{HS}. The map $x\mapsto y$ is the real Thurston map of the
combinatorics. Its fixed points are exactly the critical orbits with
this combinatorics. The same definition works when the critical point
is strictly preperiodic.

For $\ell=2$ this is Thurston's pullback map of a postcritically
finite quadratic polynomial, restricted to real configurations.
Thurston's\ia{Thurston, W.} theorem \cite{DHThurston} says that it does not increase the
Teichm\"uller metric and that an iterate decreases it strictly. The
proof is dual: the pushforward of an integrable quadratic differential
by a holomorphic map does not increase its area. This is the same
statement as the one that starts the infinitesimal pullback argument
of renormalization theory, and it is lost for the same reason when
$\ell$ is not an even integer. In Part~\ref{part:analytic} we replaced the area by a norm
$M$, comparable with the area and invariant under conformal maps,
which the transfer of the folding map $x\mapsto|x|^\ell$ decreases strictly
when $\ell\ge4$. We only have to observe that the transfer \emph{is}
the transpose of the derivative of the Thurston map.

\begin{theorem}[The real Thurston map]\label{thur:th:main}
\leancurrent{mapping/Universality/ThurstonMain,mapping/Universality/ThurstonCoordinates}
Let $\ell$ be real. Suppose that $\ell\ge4$, or that $\ell=2$, or\index[subject]{Thurston map, real!fixed point}
that $2<\ell<4$ and some norm as in Section~\ref{d:sevensec}, comparable with
the area as in \eqref{d:area}, has properties 1 and 4 at the order $\ell$. Fix a combinatorics with $n\ge3$ marked
points, periodic or preperiodic (Definition~\ref{thur:def:comb}), and let
$\sigma:\Delta\to\Delta$ be its pullback map on the
$(n-2)$-dimensional space $\Delta$ of configurations modulo affine
maps. There is a distance $\dist$ on $\Delta$, defined by a continuous
Finsler norm and with compact closed balls, such that the following
holds.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=3pt]
\item For every bounded set $B\subset\Delta$ there is $\kappa_B<1$
with $\dist(\sigma\xi,\sigma\eta)\le\kappa_B\,\dist(\xi,\eta)$ for all
$\xi,\eta\in B$. In particular $\dist(\sigma\xi,\sigma\eta)<\dist(\xi,\eta)$
whenever $\xi\ne\eta$.
\item The map $\sigma$ has exactly one fixed point $\xi_*$, and
$\dist(\sigma^m\xi,\xi_*)\le\kappa^m\,\dist(\xi,\xi_*)$ for every
$\xi\in\Delta$ and $m\ge0$, where $\kappa=\kappa_B$ for the closed
ball $B$ of center $\xi_*$ and radius $\dist(\xi,\xi_*)$. The fixed
point lies in an explicit compact convex set which $\sigma$ maps into
itself, which every orbit approaches, and which depends only on the
combinatorics and on $\ell$.
\item There is exactly one real $c$ such that the critical orbit of
$f_c$ has the given combinatorics. From every initial configuration
the iterates of the unnormalized pullback map $\widetilde\sigma$ converge to this
orbit.
\item The eigenvalues of the derivative of $\sigma$ at $\xi_*$ have
modulus at most $\kappa(\xi_*)<1$. In the periodic case
\[
 Q(t)=\sum_{j=0}^{n-1}\frac{t^j}{(f_c^j)'(c)}
 =\Big(1-\frac t\ell\Big)\det\big(1-t\,D\sigma_{\xi_*}\big),
\]
so $Q$ has no zero in the closed unit disk of the complex plane.
\end{enumerate}
\end{theorem}

The parts are proved in Proposition~\ref{thur:pr:compact},
Theorem~\ref{thur:th:contraction}, Corollary~\ref{thur:co:algorithm} and
Corollary~\ref{thur:co:spectrum}. For
$\ell=2$ the norm is the area and the distance is Teichm\"uller's, up
to a constant factor (Proposition~\ref{thur:pr:two} and
Remark~\ref{thur:re:teich}).

\smallskip
\emph{What is used and what is not.}
The step from a norm to strict contraction at $\ell>2$ uses
Lemma~\ref{d:nonexp}. A folding map strictly decreases $M$ on every
nonzero test. No rate enters. The existence of the fixed point needs one
more fact, which has nothing to do with the norm: the pullback map
preserves a compact convex set, which every orbit enters
(Proposition~\ref{thur:pr:compact}). This is elementary and holds at every
order $\ell>1$. The mechanism is that of the proof of the theorem on
full families in \cite[Chapter~II, Section~4]{dMvS}: points which are
about to collide are pushed apart by the root. It is where the
admissibility of the combinatorics is used. A contraction of a
compact set has a fixed point, so we do not have to quote the
realization of kneading data in full families. With Brouwer's theorem
the same compact set gives that realization at every order
(Corollary~\ref{thur:co:existence}).

\emph{In which sense a contraction.}
The contraction is strict at every point and uniform on bounded
sets, hence along every orbit, and every orbit enters a compact set
which depends only on the combinatorics and on $\ell$. It is
\emph{not} uniform on $\Delta$.
The norm of the derivative has supremum one whenever $n\ge3$.
We first see this for three points on one branch
(Proposition~\ref{thur:pr:notuniform}). A second argument, using the
collision of two points, covers every combinatorics
(Proposition~\ref{thur:pr:all}). The rate at the fixed point also
depends on the combinatorics. For a family of period $2p$ the
spectral radius tends to one, while its $p$-th power tends to
$1/\ell$ (Theorem~\ref{thur:th:turns}).

\emph{What was known.}
For an even integer $\ell$ everything above is classical \cite{DHThurston},
and the real algorithm is described in \cite[Chapter~II,
Section~4]{dMvS} and \cite{BMS}. The existence of $c$ in (iii) is
classical at every order $\ell>1$. It is the theorem on full
families of \cite[Chapter~II, Section~4]{dMvS}, which goes back to
\cite{MT}, and Corollary~\ref{thur:co:existence} is one more proof of it.
For periodic combinatorics the
uniqueness of $c$ in (iii) is known at every real order $\ell>1$, by
the real induction of \cite{ERP}, and for $\ell\ge4$ it also follows
from Theorem~\ref{en:trans} and the counting argument of
Section~\ref{en:countsec}.
Levin, Shen and van Strien \cite{LSvS} proved the positivity of $Q(1)$
when $\ell$ is large, how large depending on the combinatorics, and
they show that $Q$ is the characteristic polynomial of an operator
which is our derivative at the fixed point. Van Strien \cite{vS} recently proved existence,
uniqueness and convergence for the real Thurston map of entire maps
with real singular values, in the Teichm\"uller metric. Benedicks and
Rodrigues \cite{BR} consider the same operator for $a-|x|^r$. They
relate its derivative to the parameter derivative of the critical
orbit, state a contraction in the Teichm\"uller metric for
$r=2^\nu/k$ with $k$ odd, and deduce monotonicity of the kneading
sequence for all $r>1$ by approximation. We have only
skimmed the last two preprints and have not checked their proofs. What is new here, as far as we know, is the contraction
itself at orders which are not even integers: the global convergence
of the algorithm and the bound on the spectrum, for every real
$\ell\ge4$ and every combinatorics, with a metric which is not
Teichm\"uller's.

\section{Combinatorics and the pullback map}\label{thur:sec:map}

We describe the critical orbit by the signs and the order of its
points.

\begin{definition}[Combinatorics]\label{thur:def:comb}
A \emph{combinatorics} consists of integers $n\ge2$ and $0\le k<n$,\index[subject]{combinatorics!of a finite critical orbit|textbf}
of signs $\varepsilon_1,\dots,\varepsilon_n\in\{-1,0,1\}$ and of a
linear order $\prec$ on $\{1,\dots,n\}$. Put $\nu(i)=i+1$ for $i<n$
and $\nu(n)=k+1$. We ask the following.
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=3pt]
\item $\varepsilon_i=0$ if and only if $k=0$ and $i=n$.
\item $1\prec i$ for every $i\ne1$.
\item If $\varepsilon_i<\varepsilon_j$, then $i\prec j$.
\item Let $i\prec j$. If $\varepsilon_i=\varepsilon_j=1$, then
$\nu(i)\prec\nu(j)$. If $\varepsilon_i=\varepsilon_j=-1$, then
$\nu(j)\prec\nu(i)$.
\item If $k\ge1$, then $\varepsilon_n=-\varepsilon_k$.
\item For $i\ne j$ there is $p\ge0$ with
$\varepsilon_{\nu^p(i)}\ne\varepsilon_{\nu^p(j)}$.
\end{enumerate}
The combinatorics is \emph{periodic} if $k=0$ and \emph{preperiodic}
if $k\ge1$.
\end{definition}

Think of $x_i=f_c^i(0)$. The index $\nu(i)$ is that of $f_c(x_i)$. If
$k=0$ the last point is the critical point and the orbit has period
$n$. If $k\ge1$ the points $x_k$ and $x_n$ are distinct and have the
same image $x_{k+1}$, so $x_n=-x_k$, which is (e). Condition (b) says
that the critical value is the smallest point, (c) that negative
points are to the left of positive ones, and (d) that $f_c$ decreases
on the left and increases on the right. The two indices with the same
image have opposite signs, so (d) never compares equal indices. Note
that $\nu(i)=1$ only for $i=n$ and $k=0$. Condition (f) says that
different points have different itineraries. If $k=0$ it follows from
(a), because the orbit of every index under $\nu$ passes through $n$,
the only index whose sign is zero. If $k\ge1$ it is a condition on
the cycle $\{k+1,\dots,n\}$ of $\nu$, on which the critical orbit
lands. Two indices which never separate never meet, because the two
indices with the same image have opposite signs. So they end as two
different points of the cycle, and (f) says that the word of the
signs along the cycle is not a repetition of a shorter word. It
excludes, for instance, a cycle of period two on the decreasing
branch, and it cannot be omitted (Remark~\ref{thur:re:without}).

The \emph{configurations} are the points of\index[subject]{configuration space|textbf}
\[
 X=\{x\in\R^n:\ x_i<x_j\ \text{whenever}\ i\prec j\},
\]
an open convex cone which is invariant under the increasing affine
maps $x\mapsto a+bx$, $b>0$, acting on all coordinates. We write
$\Delta$ for the quotient and $[x]$ for the class of $x$. Sending the
smallest point to $0$ and the largest to $1$ identifies $\Delta$ with
an open convex subset of $\R^{n-2}$, in fact an open simplex in the
coordinates given by the $n-1$ gaps between consecutive points.

\begin{definition}[The pullback map]\label{thur:def:sigma}
For $x\in X$ let\index[subject]{Thurston map, real!definition|textbf}
\[
 \widetilde\sigma(x)_i=\varepsilon_i\,\big(x_{\nu(i)}-x_1\big)^{1/\ell}
 \qquad(1\le i\le n).
\]
\end{definition}

By (b) the number under the root is positive, except when
$\nu(i)=1$, and then $\varepsilon_i=0$. The points $y_i=\widetilde\sigma(x)_i$ are
the preimages of the points of $x$ under $f_{x_1}$,
\begin{equation}\label{thur:eq:preimage}
 f_{x_1}(y_i)=x_{\nu(i)},\qquad \operatorname{sign}y_i=\varepsilon_i .
\end{equation}

\begin{lemma}[The pullback map on configurations]\label{thur:le:map}
\leancurrent{mapping/Universality/ThurstonConfig,mapping/Universality/ThurstonSimplex,mapping/Universality/ThurstonFixed,mapping/Universality/ThurstonItinerary}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=3pt]
\item $\widetilde\sigma$ maps $X$ into $X$ and is real analytic.
\item $\widetilde\sigma(a+bx)=b^{1/\ell}\,\widetilde\sigma(x)$ for real $a$ and $b>0$. So $\widetilde\sigma$
induces a map $\sigma:\Delta\to\Delta$.
\item Let $x\in X$ and $c=x_1$. Then $x$ is fixed by $\widetilde\sigma$ if and
only if $x_i=f_c^i(0)$ for $1\le i\le n$, the sign of $x_i$ is
$\varepsilon_i$ for every $i$, and $f_c(x_n)=x_{k+1}$. So the fixed
points of $\widetilde\sigma$ are exactly the critical orbits with the given
combinatorics.
\item Every fixed point of $\sigma$ is the class of exactly one fixed
point of $\widetilde\sigma$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $i\prec j$ and $y=\widetilde\sigma(x)$. By (c) we cannot have
$\varepsilon_i>\varepsilon_j$. If $\varepsilon_i<\varepsilon_j$, then
$y_i\le0\le y_j$ and one of the two is not zero. If both signs are
$1$, then $x_{\nu(i)}<x_{\nu(j)}$ by (d), so $y_i<y_j$. If both are
$-1$, then $x_{\nu(j)}<x_{\nu(i)}$, so $|y_j|<|y_i|$ and again
$y_i<y_j$. The root is analytic on the positive numbers.

(ii) is clear. (iii) By \eqref{thur:eq:preimage} the equation $\widetilde\sigma(x)=x$
says that $x_i$ has the sign $\varepsilon_i$ and that
$f_c(x_i)=x_{\nu(i)}$, for every $i$. Since $x_1=c=f_c(0)$, the second
condition for $i<n$ says that $x_i=f_c^i(0)$ for all $i\le n$, and for
$i=n$ it says that $f_c(x_n)=x_{k+1}$. If $k=0$ the last condition
follows from the others, because then $x_n=0$.

(iv) Let $\widetilde\sigma(x)=a+bx$ with $b>0$. By (ii) the configuration
$x'=a'+b'x$, $b'>0$, satisfies $\widetilde\sigma(x')=b'^{1/\ell}(a+bx)$, which is
$x'$ exactly when $b'=b^{\ell/(\ell-1)}$ and $a'=b'^{1/\ell}a$.
\end{proof}

When $\ell$ is an even integer, $\Delta$ is the set of real points,
with a given order, of the Teichm\"uller space of the sphere marked at
the $n$ points and at infinity, and $\sigma$ is the restriction of
Thurston's map of the polynomial $z^\ell+c$.

\subsection*{The derivative is the centered pullback}\index[subject]{Thurston map, real!derivative}\index[subject]{centered pullback}
A tangent vector to $X$ at $x$ is a vector $v\in\R^n$. We think of
$v_i$ as the value at $x_i$ of a vector field on the line. The
vectors tangent to the affine maps form the plane
\[
 \mathcal A_x=\{(a+bx_i)_i:\ a,b\in\R\},
\]
and the tangent space of $\Delta$ at $[x]$ is $\R^n/\mathcal A_x$. Its dual
is the space of the functionals $v\mapsto\sum_i\beta_iv_i$ with
$\sum_i\beta_i=0$ and $\sum_i\beta_ix_i=0$. In the language of
Definition~\ref{p:test}, these are the \emph{tests} supported on the points of $x$,
\[
 \mathcal T_x=\Big\{\Theta=\sum_{i=1}^n\beta_i\delta_{x_i}:\
 \sum_i\beta_i=0,\ \sum_i\beta_ix_i=0\Big\},\qquad\dim\mathcal T_x=n-2 .
\]
Recall from \eqref{d:Pdef} the pullback of a field by
$f=f_c$, centered at the critical value,
\[
 (P_{\ell,c}v)(t)=\frac{v(f(t))-v(c)}{f'(t)}\quad(t\ne0),\qquad
 (P_{\ell,c}v)(0)=0 .
\]

\begin{lemma}[Derivative and transpose]\label{thur:le:derivative}
\leancurrent{mapping/Universality/ThurstonDerivative,mapping/Universality/ThurstonTranspose}
Let $x\in X$, $y=\widetilde\sigma(x)$ and $c=x_1$. Let $v\in\R^n$, and let $\hat v$
be any function on the line with $\hat v(x_i)=v_i$ for all $i$. Then
\begin{equation}\label{thur:eq:derivative}
 (D\widetilde\sigma_x\,v)_i=(P_{\ell,c}\hat v)(y_i)\qquad(1\le i\le n).
\end{equation}
Moreover $D\widetilde\sigma_x$ maps the constant vector to zero and the vector $x$
to $y/\ell$, so it maps $\mathcal A_x$ into $\mathcal A_y$. For a test
$\Theta\in\mathcal T_y$ the functional $v\mapsto\Theta(D\widetilde\sigma_x v)$ is the
test $\Theta\circ P_{\ell,c}$, and it belongs to $\mathcal T_x$.
\end{lemma}
\begin{proof}
If $\varepsilon_i\ne0$, differentiate
$|y_i|^\ell=x_{\nu(i)}-x_1$. This gives
$f'(y_i)\,\dd y_i=v_{\nu(i)}-v_1$, which is \eqref{thur:eq:derivative},
because $f(y_i)=x_{\nu(i)}$ and $c=x_1$. If $\varepsilon_i=0$, then
$y_i=0$ identically and both sides vanish. For the vector $x$ we get
$(x_{\nu(i)}-x_1)/f'(y_i)=|y_i|^\ell/f'(y_i)=y_i/\ell$. The last
assertion is the definition of the transpose. The functional
$\Theta\circ P_{\ell,c}$ is supported on the points
$f(y_i)=x_{\nu(i)}$ and $c=x_1$, and it vanishes on $\mathcal A_x$ because
$D\widetilde\sigma_x(\mathcal A_x)\subset\mathcal A_y$.
\end{proof}

So the derivative of the Thurston map is the operator of the
infinitesimal pullback argument, seen on $n$ points, and its transpose
is the operator $\Theta\mapsto\Theta\circ P_{\ell,c}$ whose action on
the differentials $q_\Theta$ is the transfer of Lemma~\ref{d:nonexp}. Note that
$y\ne x$ in general: the folding map carries a test on the configuration $y$
to a test on the configuration $x$.

\section{A Finsler metric from the norm}\label{thur:sec:metric}\index[subject]{Finsler metric}\index[subject]{Thurston map, real!metric on configurations}

For a test $\Theta=\sum_j\beta_j\delta_{x_j}$ let
$q_\Theta(z)=\sum_j\beta_j/(z-x_j)$ be its differential on the upper
half-plane $\HH$, and let $I(q)=\int_\HH|q|\dA$ be the area. Until
Proposition~\ref{thur:pr:two} we assume the following.

\smallskip
\noindent\textbf{Hypothesis $(H_\ell)$.}
\emph{The order satisfies $\ell>2$, and $M_\Omega$ is a norm as in
Section~\ref{d:sevensec}, which satisfies the comparison
$I\le M\le C_{\rm eq}I$ on $A^1(\HH)$ and has properties 1 and 4 at
the order $\ell$. We write $M=M_\HH$.}

\smallskip
By Theorem~\ref{d:Mseven}, the norm of Chapter~\ref{ch:conformal} has
these properties at every real order $\ell\ge4$, with $C_{\rm eq}=3$.
We use three facts.

\begin{lemma}[Three facts about tests]\label{thur:le:book}
\leancurrent{mapping/Universality/ThurstonGauge}
Assume $(H_\ell)$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=3pt]
\item The map $\Theta\mapsto q_\Theta$ is linear and injective from
the tests into $A^1(\HH)$.
\item $M(q_{\Theta\circ A_{a,b}})=M(q_\Theta)$ for every test and all
real $a$ and $b\ne0$, where $(A_{a,b}v)(t)=v(a+bt)/b$.
\item $M(q_{\Theta\circ P_{\ell,c}})<M(q_\Theta)$ for every nonzero
test $\Theta$ and every real $c$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) is Lemma~\ref{p:qtest}. For (ii), the same lemma
gives $q_{\Theta\circ A_{a,b}}(w)=b^{-2}q_\Theta((w-a)/b)$. If $b>0$
this is the pullback of $q_\Theta$ by a conformal bijection of $\HH$.
If $b<0$ it is the pullback by the reflection $w\mapsto(\bar w-a)/b$
with conjugation of the coefficient, because the weights and the
points are real. Property 1 covers both. (iii) is Lemma~\ref{d:nonexp}.
\end{proof}

\begin{definition}[The norms]\label{thur:def:norms}
For $x\in X$ let $N_x(\Theta)=M(q_\Theta)$ for $\Theta\in\mathcal T_x$, and
\[
 \|v\|_x=\max\{\Theta(v):\ \Theta\in\mathcal T_x,\ N_x(\Theta)\le1\}
 \qquad(v\in\R^n).
\]
\end{definition}

By Lemma~\ref{thur:le:book}\,(i), $N_x$ is a norm on $\mathcal T_x$. So
$\|\cdot\|_x$ is a seminorm on $\R^n$ which vanishes exactly on
$\mathcal A_x$, that is, a norm on the tangent space of $\Delta$ at $[x]$.

\begin{lemma}[A continuous Finsler norm on $\Delta$]\label{thur:le:finsler}
\leancurrent{mapping/Universality/ThurstonEvaluation,mapping/Universality/ThurstonFrame,mapping/Universality/ThurstonNorming,mapping/Universality/ThurstonContinuous,mapping/Universality/ThurstonBall,mapping/Universality/ThurstonSpeed,mapping/Universality/ThurstonFinsler}
Assume $(H_\ell)$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=3pt]
\item Let $x'=a+bx$ with $b>0$. The tests on $x'$ are the tests
$\Theta\circ A_{a,b}$ with $\Theta\in\mathcal T_x$, and
$\|bv\|_{x'}=\|v\|_x$ for every $v\in\R^n$. So the norms define a norm
on each tangent space of $\Delta$.
\item The function $(x,\beta)\mapsto M(q_{\sum_i\beta_i\delta_{x_i}})$
is continuous on the set of pairs with $x\in X$ and
$\sum_i\beta_i\delta_{x_i}\in\mathcal T_x$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The affine map moves the point $x_i$ to $a+bx_i$ and multiplies
velocities by $b$, so the vector $v$ at $x$ corresponds to $bv$ at
$x'$. For $\Theta=\sum_i\beta_i\delta_{x_i}$ in $\mathcal T_x$ put
$\Theta'=\sum_i(\beta_i/b)\,\delta_{a+bx_i}$. By Lemma~\ref{p:transport}, $\Theta'=\Theta\circ A_{a,b}$. The map
$\Theta\mapsto\Theta'$ is a bijection from $\mathcal T_x$ onto $\mathcal T_{x'}$,
with $\Theta'(bv)=\Theta(v)$, and $N_{x'}(\Theta')=N_x(\Theta)$ by
Lemma~\ref{thur:le:book}\,(ii).

(ii) Let $q$ and $q'$ be the differentials of two such pairs
$(x,\beta)$ and $(x',\beta')$, with all $|x_i|,|x_i'|\le r$, and put
$r_0=2r+1$. Since $|M(q)-M(q')|\le M(q-q')\le C_{\rm eq}I(q-q')$ it
suffices to show that $I(q-q')$ tends to zero as
$(x',\beta')\to(x,\beta)$. For $|z|\ge r_0$ we use the identity
$q(z)=\sum_i\beta_ix_i^2/(z^2(z-x_i))$ from the proof of Lemma~\ref{p:qtest}. It shows that $|z|^3\,|q(z)-q'(z)|$ tends to zero uniformly
there. For $|z|<r_0$ we write
\[
 |q-q'|\le\sum_i\frac{|\beta_i-\beta_i'|}{|z-x_i|}
 +\sum_i|\beta_i'|\,\frac{|x_i-x_i'|}{|z-x_i|\,|z-x_i'|}.
\]
The integral of $|z-x_i|^{-1}$ over the disc is at most $4\pi r_0$.
For two points at distance $h$ the integral of
$h\,|z-x_i|^{-1}|z-x_i'|^{-1}$ over the disc is at most
$20\pi h+4\pi h\log(r_0/h)$: split at $|z-x_i|=2h$, rescale the inner
part by $h$, and use $|z-x_i'|\ge|z-x_i|/2$ outside.
\end{proof}

The tests of the second divided differences at consecutive points of
$x$ form a basis of $\mathcal T_x$ whose weights depend continuously on
$x$. By (ii), in this frame $N_x$ is a continuous function of $x$ and
of the coordinates, and so is the dual norm. So the norms
$\|\cdot\|_x$ form a continuous Finsler norm on $\Delta$. The
\emph{length} of a piecewise $C^1$ path is the integral of the norm
of its velocity, and $\dist(\xi,\eta)$ is the infimum of the lengths
of the paths from $\xi$ to $\eta$. Since the norm is continuous,
$\dist$ is a distance which defines the topology of $\Delta$.

\subsection*{Collisions are at infinite distance}\index[subject]{collision of marked points}
A configuration leaves the compact subsets of $\Delta$ when some of
its points collide, relatively to others. We must show that this
costs infinite length. Three points are enough to see it. For three
indices $i\prec i'\prec i''$ let
\[
 \lambda(x)=\frac{x_{i'}-x_i}{x_{i''}-x_i}\in(0,1)
\]
be the position of the middle point relative to the other two. It is
a function on $\Delta$. Its size will be compared with the area of the
differential with poles at the three points, which after an affine
change of variable is
\[
 J(\lambda)=\int_\HH\frac{\dd A(w)}{|w|\,|w-\lambda|\,|w-1|}
 \qquad(0<\lambda<1).
\]

\begin{lemma}[Three points]\label{thur:le:three}
\leancurrent{mapping/Universality/ThurstonArea,mapping/Universality/ThurstonLogBound,mapping/Universality/ThurstonPrimitive,mapping/Universality/ThurstonEnds,mapping/Universality/ThurstonTriple,mapping/Universality/ThurstonArc,mapping/Universality/ThurstonSegment,mapping/Universality/ThurstonRoute,mapping/Universality/ThurstonDistance,mapping/Universality/ThurstonTopology,mapping/Universality/ThurstonProper}
Assume $(H_\ell)$. We have $J\ge2\pi/9$, and there is a constant $C_J$
with
\[
 J(\lambda)\le C_J\,\Big(1+\log\frac1{\min\{\lambda,1-\lambda\}}\Big)
 \qquad(0<\lambda<1).
\]
Let $G$ be the increasing bijection from $(0,1)$ onto $\R$ given by
\[
 G(\lambda)=\int_{1/2}^\lambda
 \frac{\dd s}{s\,(1-s)\,\big(1+\log(1/\min\{s,1-s\})\big)} .
\]
Then for every triple $i\prec i'\prec i''$ and all
$\xi,\eta\in\Delta$,
\[
 |G(\lambda(\xi))-G(\lambda(\eta))|
 \le C_{\rm eq}\,C_J\,\dist(\xi,\eta).
\]
Consequently the closed balls of $\dist$ are compact, and
$(\Delta,\dist)$ is complete.
\end{lemma}
\begin{proof}
\emph{The bounds on $J$.} The reflection $w\mapsto1-\bar w$ shows that
$J(\lambda)=J(1-\lambda)$. Let $\lambda\le1/4$. On $|w|\le2\lambda$ we
have $|w-1|\ge1/2$, and the substitution $w=\lambda w'$ bounds this
part by twice the integral of $|w'|^{-1}|w'-1|^{-1}$ over the half
disc $|w'|\le2$, which is at most $20\pi$. On
$2\lambda<|w|\le1/2$ the integrand is at most $4|w|^{-2}$, which
contributes $4\pi\log(1/(4\lambda))$. On $|w|>1/2$ it is at most
$2|w|^{-2}|w-1|^{-1}$, which contributes at most $26\pi$. For
$1/4\le\lambda\le1/2$ the same splitting around the three poles gives
a bound independent of $\lambda$. For the lower bound, on $|w|\ge2$
the last two factors are at most $3|w|/2$, hence
$J\ge\tfrac49\int_{|w|\ge2}|w|^{-3}\dA=2\pi/9$. The function $G$ is
onto because $\int_0\dd s/(s(1+\log(1/s)))$ diverges, like
$\log\log(1/s)$.

\emph{The derivative of $\lambda$.} Let $\Theta\in\mathcal T_x$ be the test
of the second divided difference at the three points,
\[
 \Theta(v)=\frac{v_i}{(x_i-x_{i'})(x_i-x_{i''})}
 +\frac{v_{i'}}{(x_{i'}-x_i)(x_{i'}-x_{i''})}
 +\frac{v_{i''}}{(x_{i''}-x_i)(x_{i''}-x_{i'})} .
\]
Its differential is
$q_\Theta(z)=1/((z-x_i)(z-x_{i'})(z-x_{i''}))$, and the substitution
$z=x_i+(x_{i''}-x_i)w$ gives
$I(q_\Theta)=J(\lambda)/(x_{i''}-x_i)$. A direct computation gives,
for $v\in\R^n$,
\[
 \dd\lambda_x(v)=-(x_{i''}-x_i)\,\lambda(1-\lambda)\,\Theta(v).
\]
By the definition of the dual norm and by the comparison with the
area,
$|\Theta(v)|\le M(q_\Theta)\,\|v\|_x
\le C_{\rm eq}\,J(\lambda)\,\|v\|_x/(x_{i''}-x_i)$.
Hence
\[
 |\dd(G\circ\lambda)_x(v)|
 =\frac{|\dd\lambda_x(v)|}{\lambda(1-\lambda)\big(1+\log(1/\min\{\lambda,1-\lambda\})\big)}
 \le C_{\rm eq}\,C_J\,\|v\|_x .
\]
Integrating along paths gives the Lipschitz bound.

\emph{Compactness.} On a ball of radius $r$ every function
$G\circ\lambda$ is bounded, so there is $\lambda_r>0$ such that every
ratio $\lambda$ stays in $[\lambda_r,1-\lambda_r]$. Applied to
three consecutive points this bounds the quotient of two consecutive
gaps between $\lambda_r/(1-\lambda_r)$ and its inverse. After the
normalization which puts the smallest point at $0$ and the largest
at $1$ the gaps add up to one, so each gap is bounded from below. The
set of such configurations is compact in $\Delta$, and a closed ball
is a closed subset of it.
\end{proof}

\begin{remark}[Teichm\"uller's metric]\label{thur:re:teich}
The dual of area gives, up to normalization, the Teichm\"uller norm on real configurations
of the sphere marked at $x$ and infinity. The test differentials have at most simple poles
at the marks. For $\Theta,\Xi\in\mathcal T_x$ measure $q_\Theta+iq_\Xi$ by half its area on
the plane. For $\Xi=0$ this gives $I(q_\Theta)$. Why do real tests suffice? Given a real
velocity $v$, multiply the complex test by a unit scalar to make its value on $v$ real and
nonnegative. Averaging the resulting differential $q$ with $z\mapsto\overline{q(\bar z)}$
keeps this value and cannot increase the area. See
\currentsource{mapping/Universality/ThurstonRealSlice.lean}{\leanid{Sphere.real_slice}}. Since $I\le M\le C_{\rm eq}I$, our
distance lies between the area distance divided by $C_{\rm eq}$ and the area distance itself.
Lemma~\ref{thur:le:three} is the elementary form of two classical facts:
the forgetful map to the sphere with four marked points does not
increase the Teichm\"uller distance, and the hyperbolic metric of the
thrice punctured sphere is complete. Near a puncture this metric is
comparable with $|\dd\lambda|/(|\lambda|\log(1/|\lambda|))$, which is
the density of $G$.
\end{remark}

\section{Contraction and convergence of the pullback}\label{thur:sec:contraction}

\begin{proposition}[Strict contraction at every point]\label{thur:pr:pointwise}
\leancurrent{mapping/Universality/ThurstonTransposeNorm,mapping/Universality/ThurstonPointwise,mapping/Universality/ThurstonSphere,mapping/Universality/ThurstonDifferential}
Assume $(H_\ell)$. For $x\in X$ let $y=\widetilde\sigma(x)$ and\index[subject]{Thurston map, real!strict contraction}
\[
 \kappa(x)=\max\big\{N_x(\Theta\circ P_{\ell,x_1}):\
 \Theta\in\mathcal T_y,\ N_y(\Theta)=1\big\}.
\]
Then $\kappa(x)<1$, and
\[
 \|D\widetilde\sigma_x\,v\|_y\le\kappa(x)\,\|v\|_x\qquad(v\in\R^n).
\]
The number $\kappa(x)$ is the norm of the derivative of $\sigma$ at
$[x]$, from the tangent space at $[x]$ to the tangent space at
$\sigma[x]$. So it depends only on $[x]$, and it is a continuous
function on $\Delta$.
\end{proposition}
\begin{proof}
By Lemma~\ref{thur:le:derivative} the functional $\Theta\circ P_{\ell,x_1}$
belongs to $\mathcal T_x$ when $\Theta\in\mathcal T_y$. By
Lemma~\ref{thur:le:book}\,(iii) its norm is smaller than $N_y(\Theta)$ when
$\Theta\ne0$. The unit sphere of $N_y$ is compact and $N_x$ is
continuous on the finite dimensional space $\mathcal T_x$, so the maximum is
attained and $\kappa(x)<1$. For $v\in\R^n$ and $\Theta\in\mathcal T_y$ with
$N_y(\Theta)\le1$,
\[
 \Theta(D\widetilde\sigma_x v)=(\Theta\circ P_{\ell,x_1})(v)
 \le N_x(\Theta\circ P_{\ell,x_1})\,\|v\|_x\le\kappa(x)\,\|v\|_x .
\]
The maximum over $\Theta$ is $\|D\widetilde\sigma_xv\|_y$. A linear map between
finite dimensional normed spaces and its transpose have the same
norm, and $\kappa(x)$ is the norm of the transpose. For the
continuity we use again the frame of the second divided differences
at consecutive points, now on $y$. The weights of its tests depend
continuously on $y$, and the weights of their images under
$\Theta\mapsto\Theta\circ P_{\ell,x_1}$ depend continuously on $x$. By
Lemma~\ref{thur:le:finsler}\,(ii) the two norms in the definition of
$\kappa$ are continuous functions of $x$ and of the coordinates in
this frame. So $\kappa$ is the maximum over a sphere of a continuous
function, and it is continuous.
\end{proof}

No rate can be read off this proof. The strict inequality of
Lemma~\ref{thur:le:book}\,(iii) holds on one test at a time, and the
compactness which turns it into a number $\kappa(x)<1$ is that of the
unit sphere of an $(n-2)$-dimensional space, at one configuration.

\subsection*{An invariant compact set}
A strict contraction of a complete space need not have a fixed point:
the orbits could run to the boundary of $\Delta$, where points
collide. The pullback map itself prevents this, for a reason which
has nothing to do with the norm. The mechanism is the one behind the
proof of the theorem on full families in \cite[Chapter~II,
Section~4]{dMvS}. As recalled in \cite[Section~5]{vS}, that proof
rests on a fixed point criterion: a continuous map of a bounded open
convex set into itself has a fixed point as soon as, near the
boundary, it moves every point by much more than the distance from
the point to the boundary. For the pullback map the same mechanism
gives more, namely explicit compact convex sets which the map
preserves and which every orbit enters. A lower bound for the
smallest gap between marked points is also the heart of the
existence proof for entire maps in \cite{vS}. We have not compared
the details. Here is how it works. Two points of
$\widetilde\sigma(x)$ on the same side of the critical point are close only if
their images, which are points of $x$, are close, and the root loses
at most a bounded factor. Two points on different sides are at a
distance which is the root of a distance in $x$, and a root makes
small numbers much larger. By (f) every pair of points is separated
by the critical point after finitely many steps.

For $i\ne j$ let $\alpha(i,j)$ be the least $p\ge0$ with
$\varepsilon_{\nu^p(i)}\ne\varepsilon_{\nu^p(j)}$, the
\emph{separation time} of the two indices, and let $\alpha_{\max}$ be
the largest separation time. For $\xi\in\Delta$ let
$\chi(\xi)\in X$ be the representative with smallest point $0$ and
largest point $1$, and let
$g_{ij}(\xi)=|\chi(\xi)_i-\chi(\xi)_j|$ be the \emph{gap} between two
of its points. For $h>0$ let
\[
 K_h=\big\{\xi\in\Delta:\ g_{ij}(\xi)\ge h\,(2\ell)^{-\alpha(i,j)}
 \ \text{for all}\ i\ne j\big\}.
\]
The coordinates $\chi$ identify $\Delta$ with an open convex polytope
on which the gaps are affine functions. So $K_h$ is convex, and it is
compact, because all gaps are bounded from below on it. The sets
$K_h$ increase as $h$ decreases, and their union is $\Delta$.

\begin{proposition}[Invariant compact sets]\label{thur:pr:compact}
\leancurrent{mapping/Universality/ThurstonGap,mapping/Universality/ThurstonCore,mapping/Universality/ThurstonThreshold,mapping/Universality/ThurstonInvariant}
Let $\ell>1$ and $n\ge3$, and put\index[subject]{Thurston map, real!invariant compact sets}
\[
 h_0=\big(2\,(2\ell)^{\alpha_{\max}/\ell}\big)^{-\ell/(\ell-1)} .
\]
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=3pt]
\item $\sigma(K_h)\subset K_h$ for $0<h\le h_0$.
\item For every $\xi\in\Delta$ and every $h<h_0$ there is $m_0$ such
that $\sigma^m\xi\in K_h$ for all $m\ge m_0$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $\xi\in\Delta$, $x=\chi(\xi)$ and $y=\widetilde\sigma(x)$. Since $x_1=0$ by
(b), we have $y_i=\varepsilon_i\,x_{\nu(i)}^{1/\ell}$. So
$|y_i|\le1$, the diameter of $y$ is at most $2$, and
$g_{ij}(\sigma\xi)\ge|y_i-y_j|/2$ for all $i\ne j$.

Let $i\ne j$. If $\varepsilon_i=\varepsilon_j$, the common sign is not
zero, $\nu(i)\ne\nu(j)$ by (e), and
$\alpha(\nu(i),\nu(j))=\alpha(i,j)-1$. The derivative of
$t\mapsto t^{1/\ell}$ is at least $1/\ell$ on $(0,1]$, so
$|y_i-y_j|\ge|x_{\nu(i)}-x_{\nu(j)}|/\ell$ and
\begin{equation}\label{thur:eq:same}
 g_{ij}(\sigma\xi)\ge\frac{g_{\nu(i)\nu(j)}(\xi)}{2\ell} .
\end{equation}
If $\varepsilon_i\ne\varepsilon_j$, the points $y_i$ and $y_j$ are on
different sides of $0$, or one of them is $0$. So
$|y_i-y_j|=x_{\nu(i)}^{1/\ell}+x_{\nu(j)}^{1/\ell}$. One of the
indices $\nu(i)$, $\nu(j)$ is not $1$. Call it $j'$. Then
$x_{j'}=g_{1j'}(\xi)$ and
\begin{equation}\label{thur:eq:different}
 g_{ij}(\sigma\xi)\ge\tfrac12\,g_{1j'}(\xi)^{1/\ell} .
\end{equation}
Let $h(\xi)$ be the largest $h$ with $\xi\in K_h$, that is, the
minimum of the numbers $g_{ij}(\xi)\,(2\ell)^{\alpha(i,j)}$, and let
\[
 \Phi(h)=\tfrac12\,\big(h\,(2\ell)^{-\alpha_{\max}}\big)^{1/\ell} .
\]
The function $\Phi$ is increasing, $h_0$ is its fixed point,
$\Phi(h)>h$ for $h<h_0$, and its iterates $\Phi^p(h)$ converge to
$h_0$ for every $h>0$. By \eqref{thur:eq:same}, a pair with
$\alpha(i,j)\ge1$ has
$g_{ij}(\sigma\xi)\,(2\ell)^{\alpha(i,j)}\ge h(\xi)$. By
\eqref{thur:eq:different}, a pair with $\alpha(i,j)=0$ has
$g_{ij}(\sigma\xi)\ge\Phi(h(\xi))$. Hence
\[
 h(\sigma\xi)\ge\min\{h(\xi),\Phi(h(\xi))\},
\]
which is at least $h$ when $h(\xi)\ge h$ and $h\le h_0$. This is (i).

(ii) Let $h'=\min\{h(\xi),h_0\}$. By (i), $h(\sigma^m\xi)\ge h'$ for
all $m\ge0$. So \eqref{thur:eq:different}, applied to
$\sigma^{m-1}\xi$, gives $g_{ij}(\sigma^m\xi)\ge\Phi(h')$ for
$m\ge1$ and every pair with $\alpha(i,j)=0$. A pair with
$\alpha(i,j)=p\ge1$ becomes such a pair after $p$ applications of
\eqref{thur:eq:same}, so
$g_{ij}(\sigma^m\xi)\,(2\ell)^{p}\ge\Phi(h')$ for $m\ge p+1$. Thus
$h(\sigma^m\xi)\ge\Phi(h')$ for $m\ge\alpha_{\max}+1$. Repeating the
argument, $h(\sigma^m\xi)\ge\Phi^p(h')$ for
$m\ge p\,(\alpha_{\max}+1)$, and $\Phi^p(h')$ tends to $h_0$ as
$p\to\infty$.
\end{proof}

So the points of the critical orbit cannot be too close: at a fixed
point all gaps satisfy $g_{ij}\ge h_0\,(2\ell)^{-\alpha(i,j)}$, a
bound which depends only on $\ell$ and on the separation times.

\begin{example}[Period four]
Take $n=4$, $k=0$, the signs $(-,+,+,0)$ and the order
$1\prec4\prec3\prec2$. For $\ell=2$ this is the critical orbit of
$x^2+c$ with $c\approx-1.9408$. A normalized configuration is
$(0,1,\chi_3,\chi_4)$ with $0<\chi_4<\chi_3<1$, where we write
$\chi_i$ for $\chi(\xi)_i$. So $\Delta$ is an open triangle, and each
of its sides is a collision of two points: $x_4=x_1$, $x_3=x_4$ or
$x_3=x_2$. In these coordinates
\[
 \sigma(\chi_4,\chi_3)=\Big(\frac{1}{1+\chi_3^{1/\ell}},\
 \frac{1+\chi_4^{1/\ell}}{1+\chi_3^{1/\ell}}\Big).
\]
All separation times are $0$, except $\alpha(2,3)=1$. So
$h_0=\big(2\,(2\ell)^{1/\ell}\big)^{-\ell/(\ell-1)}$, which is $1/16$
for $\ell=2$ and about $0.198$ for $\ell=4$, and $K_h$ is the
triangle
\[
 \chi_4\ge h,\qquad \chi_3-\chi_4\ge h,\qquad
 1-\chi_3\ge\frac{h}{2\ell},
\]
because the other three inequalities follow from these.
Figure~\ref{thur:fig:compact} shows $K_{h_0}$ and its images. For $\ell=2$
the image almost touches the third side of $K_{h_0}$: at the corner
where $x_4$, $x_3$ and $x_2$ are close to each other, \eqref{thur:eq:same}
is almost an equality.

The map $\sigma$ extends continuously to the closed triangle and maps
it onto the closed triangle with vertices $(\frac12,\frac12)$,
$(\frac12,1)$ and $(1,1)$. A collision passes from a pair of points to
the pair of their preimages. The side $x_4=x_1$ goes into the side
$x_3=x_4$, this side into the side $x_3=x_2$, and this one into the
segment $\chi_4=\frac12$, inside $\Delta$, because $x_1$ and $x_2$ are
on different sides of the critical point. So $\sigma(\Delta)$ and
$\sigma^2(\Delta)$ still touch the boundary of $\Delta$, and
$\sigma^3(\Delta)$ does not. Here the two estimates of the proof can
be followed step by step. After one step $\chi_4\ge\frac12$, by
\eqref{thur:eq:different} for the pair $(1,4)$, because $x_2-x_1$ is the
diameter. After two steps $\chi_3-\chi_4\ge2^{-1-1/\ell}$, by
\eqref{thur:eq:different} for the pair $(3,4)$. After three steps
$1-\chi_3\ge2^{-1-1/\ell}/(2\ell)$, by \eqref{thur:eq:same} for the pair
$(2,3)$. Each of the three inequalities persists once it holds. So
they define a smaller invariant triangle, contained in $K_{h_0}$,
which contains $\sigma^3(\Delta)$.
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=37mm,y=37mm,scale=.98]
\begin{scope}[shift={(0.0mm,0)}]
\fill[sea!13] (0.0625,0.1250)--(0.0625,0.9844)--(0.9219,0.9844)--cycle;
\fill[sea!38] (0.7388,0.9235)--(0.7178,0.8972)--(0.6997,0.8746)--(0.6838,0.8547)
  --(0.6696,0.8370)--(0.6567,0.8209)--(0.6450,0.8063)--(0.6343,0.7929)
  --(0.6243,0.7804)--(0.6151,0.7688)--(0.6064,0.7580)--(0.5982,0.7478)
  --(0.5906,0.7382)--(0.5833,0.7292)--(0.5764,0.7206)--(0.5699,0.7124)
  --(0.5637,0.7046)--(0.5577,0.6972)--(0.5521,0.6901)--(0.5466,0.6833)
  --(0.5414,0.6767)--(0.5363,0.6704)--(0.5315,0.6644)--(0.5268,0.6586)
  --(0.5223,0.6529)--(0.5180,0.6475)--(0.5138,0.6422)--(0.5097,0.6372)
  --(0.5058,0.6322)--(0.5020,0.6275)--(0.5020,0.6543)--(0.5020,0.6771)
  --(0.5020,0.6973)--(0.5020,0.7155)--(0.5020,0.7324)--(0.5020,0.7480)
  --(0.5020,0.7628)--(0.5020,0.7767)--(0.5020,0.7900)--(0.5020,0.8027)
  --(0.5020,0.8148)--(0.5020,0.8265)--(0.5020,0.8379)--(0.5020,0.8488)
  --(0.5020,0.8594)--(0.5020,0.8697)--(0.5020,0.8797)--(0.5020,0.8895)
  --(0.5020,0.8990)--(0.5020,0.9083)--(0.5020,0.9174)--(0.5020,0.9263)
  --(0.5020,0.9350)--(0.5020,0.9435)--(0.5020,0.9519)--(0.5020,0.9601)
  --(0.5020,0.9682)--(0.5020,0.9761)--(0.5020,0.9839)--(0.5058,0.9836)
  --(0.5097,0.9831)--(0.5138,0.9827)--(0.5180,0.9823)--(0.5223,0.9818)
  --(0.5268,0.9813)--(0.5315,0.9808)--(0.5363,0.9802)--(0.5414,0.9796)
  --(0.5466,0.9789)--(0.5521,0.9782)--(0.5577,0.9774)--(0.5637,0.9766)
  --(0.5699,0.9757)--(0.5764,0.9747)--(0.5833,0.9736)--(0.5906,0.9725)
  --(0.5982,0.9711)--(0.6064,0.9696)--(0.6151,0.9680)--(0.6243,0.9660)
  --(0.6343,0.9638)--(0.6450,0.9613)--(0.6567,0.9582)--(0.6696,0.9545)
  --(0.6838,0.9498)--(0.6997,0.9438)--(0.7178,0.9356)--cycle;
\fill[sea!80!ink] (0.5099,0.9483)--(0.5136,0.9486)--(0.5167,0.9490)--(0.5196,0.9493)
  --(0.5222,0.9496)--(0.5246,0.9498)--(0.5269,0.9501)--(0.5290,0.9503)
  --(0.5310,0.9505)--(0.5328,0.9507)--(0.5346,0.9509)--(0.5363,0.9510)
  --(0.5379,0.9512)--(0.5394,0.9514)--(0.5409,0.9515)--(0.5423,0.9517)
  --(0.5437,0.9518)--(0.5450,0.9520)--(0.5462,0.9521)--(0.5475,0.9522)
  --(0.5487,0.9524)--(0.5498,0.9525)--(0.5509,0.9526)--(0.5520,0.9527)
  --(0.5531,0.9528)--(0.5541,0.9529)--(0.5551,0.9530)--(0.5561,0.9531)
  --(0.5571,0.9532)--(0.5580,0.9533)--(0.5528,0.9445)--(0.5486,0.9373)
  --(0.5449,0.9310)--(0.5417,0.9256)--(0.5389,0.9206)--(0.5362,0.9161)
  --(0.5338,0.9120)--(0.5315,0.9081)--(0.5294,0.9045)--(0.5275,0.9011)
  --(0.5256,0.8979)--(0.5238,0.8949)--(0.5221,0.8920)--(0.5205,0.8892)
  --(0.5189,0.8866)--(0.5174,0.8841)--(0.5160,0.8816)--(0.5146,0.8793)
  --(0.5133,0.8770)--(0.5120,0.8748)--(0.5108,0.8727)--(0.5096,0.8706)
  --(0.5084,0.8686)--(0.5073,0.8667)--(0.5062,0.8648)--(0.5051,0.8629)
  --(0.5040,0.8612)--(0.5030,0.8594)--(0.5020,0.8577)--(0.5021,0.8591)
  --(0.5021,0.8606)--(0.5022,0.8621)--(0.5022,0.8637)--(0.5023,0.8653)
  --(0.5024,0.8670)--(0.5024,0.8687)--(0.5025,0.8705)--(0.5026,0.8724)
  --(0.5027,0.8743)--(0.5028,0.8763)--(0.5029,0.8784)--(0.5030,0.8806)
  --(0.5031,0.8829)--(0.5032,0.8852)--(0.5033,0.8878)--(0.5035,0.8904)
  --(0.5037,0.8932)--(0.5039,0.8962)--(0.5041,0.8994)--(0.5043,0.9028)
  --(0.5046,0.9065)--(0.5049,0.9105)--(0.5053,0.9149)--(0.5058,0.9197)
  --(0.5064,0.9252)--(0.5072,0.9315)--(0.5083,0.9390)--cycle;
\draw[sea!80!ink,line width=.4pt] (0.0625,0.1250)--(0.0625,0.9844)--(0.9219,0.9844)--cycle;
\draw[densely dotted,ink,line width=.4pt] (1,1)--(.5,.5)--(.5,1);
\fill[copper] (0.5153,0.8851) circle (1.1pt);
\draw[copper,line width=.55pt] (0.500,0.850) rectangle (0.650,1.000);
\draw[densely dashed,ink!80,line width=.4pt] (0,0)--(0,1)--(1,1)--cycle;
\node[font=\scriptsize,rotate=90,above] at (-.01,.5) {$x_4=x_1$};
\draw[ink!80,line width=.3pt] (0,-.05)--(1,-.05);
\draw[ink!80,line width=.3pt] (0,-.05)--(0,-.075) node[below,font=\scriptsize] {$0$};
\draw[ink!80,line width=.3pt] (1,-.05)--(1,-.075) node[below,font=\scriptsize] {$1$};
\node[below,font=\scriptsize] at (.5,-.065) {$\chi_4$};
\draw[ink!80,line width=.3pt] (-.17,0)--(-.17,1);
\draw[ink!80,line width=.3pt] (-.17,0)--(-.195,0) node[left,font=\scriptsize] {$0$};
\draw[ink!80,line width=.3pt] (-.17,1)--(-.195,1) node[left,font=\scriptsize] {$1$};
\node[left,font=\scriptsize] at (-.18,.5) {$\chi_3$};
\node[font=\scriptsize,above] at (.5,1) {$x_3=x_2$};
\node[font=\scriptsize,rotate=45,below] at (.56,.5) {$x_3=x_4$};
\node[font=\footnotesize] at (.5,-.3) {(a) $\ell=2$};
\end{scope}
\begin{scope}[shift={(51.5mm,0)}]
\fill[sea!13] (0.1984,0.3969)--(0.1984,0.9752)--(0.7768,0.9752)--cycle;
\fill[sea!38] (0.5575,0.9296)--(0.5545,0.9246)--(0.5516,0.9197)--(0.5488,0.9151)
  --(0.5462,0.9107)--(0.5436,0.9065)--(0.5412,0.9024)--(0.5388,0.8985)
  --(0.5366,0.8947)--(0.5344,0.8910)--(0.5323,0.8875)--(0.5302,0.8841)
  --(0.5282,0.8808)--(0.5263,0.8776)--(0.5244,0.8745)--(0.5226,0.8715)
  --(0.5209,0.8685)--(0.5192,0.8657)--(0.5175,0.8629)--(0.5159,0.8602)
  --(0.5143,0.8575)--(0.5127,0.8549)--(0.5112,0.8524)--(0.5098,0.8500)
  --(0.5083,0.8476)--(0.5069,0.8452)--(0.5055,0.8429)--(0.5042,0.8407)
  --(0.5029,0.8385)--(0.5016,0.8363)--(0.5016,0.8444)--(0.5016,0.8520)
  --(0.5016,0.8591)--(0.5016,0.8658)--(0.5016,0.8722)--(0.5016,0.8782)
  --(0.5016,0.8840)--(0.5016,0.8895)--(0.5016,0.8948)--(0.5016,0.8999)
  --(0.5016,0.9048)--(0.5016,0.9095)--(0.5016,0.9141)--(0.5016,0.9185)
  --(0.5016,0.9228)--(0.5016,0.9270)--(0.5016,0.9310)--(0.5016,0.9350)
  --(0.5016,0.9388)--(0.5016,0.9425)--(0.5016,0.9461)--(0.5016,0.9497)
  --(0.5016,0.9532)--(0.5016,0.9565)--(0.5016,0.9599)--(0.5016,0.9631)
  --(0.5016,0.9663)--(0.5016,0.9694)--(0.5016,0.9724)--(0.5029,0.9719)
  --(0.5042,0.9713)--(0.5055,0.9707)--(0.5069,0.9701)--(0.5083,0.9694)
  --(0.5098,0.9687)--(0.5112,0.9680)--(0.5127,0.9672)--(0.5143,0.9664)
  --(0.5159,0.9655)--(0.5175,0.9646)--(0.5192,0.9637)--(0.5209,0.9627)
  --(0.5226,0.9616)--(0.5244,0.9604)--(0.5263,0.9592)--(0.5282,0.9579)
  --(0.5302,0.9565)--(0.5323,0.9550)--(0.5344,0.9534)--(0.5366,0.9516)
  --(0.5388,0.9497)--(0.5412,0.9476)--(0.5436,0.9454)--(0.5462,0.9428)
  --(0.5488,0.9401)--(0.5516,0.9370)--(0.5545,0.9335)--cycle;
\fill[sea!80!ink] (0.5046,0.9406)--(0.5049,0.9406)--(0.5052,0.9406)--(0.5055,0.9407)
  --(0.5058,0.9407)--(0.5061,0.9407)--(0.5064,0.9408)--(0.5067,0.9408)
  --(0.5070,0.9408)--(0.5072,0.9409)--(0.5075,0.9409)--(0.5077,0.9409)
  --(0.5079,0.9410)--(0.5082,0.9410)--(0.5084,0.9410)--(0.5086,0.9410)
  --(0.5088,0.9411)--(0.5090,0.9411)--(0.5092,0.9411)--(0.5094,0.9411)
  --(0.5096,0.9412)--(0.5098,0.9412)--(0.5100,0.9412)--(0.5102,0.9412)
  --(0.5103,0.9412)--(0.5105,0.9413)--(0.5107,0.9413)--(0.5108,0.9413)
  --(0.5110,0.9413)--(0.5112,0.9413)--(0.5106,0.9402)--(0.5100,0.9392)
  --(0.5095,0.9383)--(0.5090,0.9374)--(0.5085,0.9365)--(0.5081,0.9357)
  --(0.5077,0.9350)--(0.5073,0.9342)--(0.5069,0.9336)--(0.5066,0.9329)
  --(0.5063,0.9323)--(0.5059,0.9317)--(0.5056,0.9311)--(0.5053,0.9306)
  --(0.5050,0.9300)--(0.5047,0.9295)--(0.5045,0.9290)--(0.5042,0.9285)
  --(0.5039,0.9280)--(0.5037,0.9276)--(0.5035,0.9271)--(0.5032,0.9267)
  --(0.5030,0.9263)--(0.5028,0.9259)--(0.5026,0.9255)--(0.5023,0.9251)
  --(0.5021,0.9247)--(0.5019,0.9244)--(0.5017,0.9240)--(0.5018,0.9243)
  --(0.5018,0.9247)--(0.5019,0.9250)--(0.5019,0.9254)--(0.5019,0.9258)
  --(0.5020,0.9261)--(0.5020,0.9265)--(0.5021,0.9269)--(0.5021,0.9274)
  --(0.5022,0.9278)--(0.5023,0.9282)--(0.5023,0.9287)--(0.5024,0.9292)
  --(0.5024,0.9297)--(0.5025,0.9302)--(0.5026,0.9307)--(0.5027,0.9312)
  --(0.5028,0.9318)--(0.5029,0.9324)--(0.5030,0.9330)--(0.5031,0.9337)
  --(0.5032,0.9344)--(0.5034,0.9351)--(0.5035,0.9359)--(0.5037,0.9367)
  --(0.5039,0.9375)--(0.5041,0.9385)--(0.5043,0.9395)--cycle;
\draw[sea!80!ink,line width=.4pt] (0.1984,0.3969)--(0.1984,0.9752)--(0.7768,0.9752)--cycle;
\draw[densely dotted,ink,line width=.4pt] (1,1)--(.5,.5)--(.5,1);
\fill[copper] (0.5045,0.9298) circle (1.1pt);
\draw[densely dashed,ink!80,line width=.4pt] (0,0)--(0,1)--(1,1)--cycle;
\node[font=\scriptsize,rotate=90,above] at (-.01,.5) {$x_4=x_1$};
\draw[ink!80,line width=.3pt] (0,-.05)--(1,-.05);
\draw[ink!80,line width=.3pt] (0,-.05)--(0,-.075) node[below,font=\scriptsize] {$0$};
\draw[ink!80,line width=.3pt] (1,-.05)--(1,-.075) node[below,font=\scriptsize] {$1$};
\node[below,font=\scriptsize] at (.5,-.065) {$\chi_4$};
\draw[ink!80,line width=.3pt] (-.17,0)--(-.17,1);
\draw[ink!80,line width=.3pt] (-.17,0)--(-.195,0) node[left,font=\scriptsize] {$0$};
\draw[ink!80,line width=.3pt] (-.17,1)--(-.195,1) node[left,font=\scriptsize] {$1$};
\node[left,font=\scriptsize] at (-.18,.5) {$\chi_3$};
\node[font=\scriptsize,above] at (.5,1) {$x_3=x_2$};
\node[font=\scriptsize,rotate=45,below] at (.56,.5) {$x_3=x_4$};
\node[font=\footnotesize] at (.5,-.3) {(b) $\ell=4$};
\end{scope}
\begin{scope}[shift={(104.0mm,0)}]
\begin{scope}
\clip (0,0) rectangle (1,1);
\fill[sea!13] (0.5719,1.0000)--(0.5583,0.9768)--(0.5449,0.9539)--(0.5317,0.9314)
  --(0.5187,0.9092)--(0.5059,0.8873)--(0.4933,0.8657)--(0.4808,0.8445)
  --(0.4685,0.8235)--(0.4564,0.8029)--(0.4445,0.7825)--(0.4327,0.7624)
  --(0.4211,0.7425)--(0.4096,0.7229)--(0.3983,0.7036)--(0.3871,0.6845)
  --(0.3761,0.6657)--(0.3652,0.6470)--(0.3544,0.6287)--(0.3438,0.6105)
  --(0.3332,0.5926)--(0.3229,0.5749)--(0.3126,0.5573)--(0.3025,0.5400)
  --(0.2924,0.5229)--(0.2825,0.5060)--(0.2727,0.4893)--(0.2631,0.4728)
  --(0.2535,0.4564)--(0.2440,0.4403)--(0.2347,0.4243)--(0.2254,0.4084)
  --(0.2162,0.3928)--(0.2071,0.3773)--(0.1982,0.3620)--(0.1893,0.3468)
  --(0.1805,0.3318)--(0.1718,0.3170)--(0.1632,0.3023)--(0.1547,0.2877)
  --(0.1462,0.2733)--(0.1379,0.2590)--(0.1296,0.2449)--(0.1214,0.2309)
  --(0.1133,0.2170)--(0.1052,0.2033)--(0.0972,0.1897)--(0.0893,0.1762)
  --(0.0815,0.1629)--(0.0738,0.1496)--(0.0661,0.1365)--(0.0585,0.1236)
  --(0.0510,0.1107)--(0.0435,0.0979)--(0.0361,0.0853)--(0.0287,0.0727)
  --(0.0215,0.0603)--(0.0142,0.0480)--(0.0071,0.0358)--(0.0000,0.0237)
  --(0.0000,0.0436)--(0.0000,0.0633)--(0.0000,0.0829)--(0.0000,0.1023)
  --(0.0000,0.1215)--(0.0000,0.1406)--(0.0000,0.1596)--(0.0000,0.1784)
  --(0.0000,0.1971)--(0.0000,0.2156)--(0.0000,0.2340)--(0.0000,0.2523)
  --(0.0000,0.2704)--(0.0000,0.2885)--(0.0000,0.3064)--(0.0000,0.3241)
  --(0.0000,0.3418)--(0.0000,0.3593)--(0.0000,0.3768)--(0.0000,0.3941)
  --(0.0000,0.4113)--(0.0000,0.4284)--(0.0000,0.4454)--(0.0000,0.4623)
  --(0.0000,0.4791)--(0.0000,0.4958)--(0.0000,0.5124)--(0.0000,0.5288)
  --(0.0000,0.5453)--(0.0000,0.5616)--(0.0000,0.5778)--(0.0000,0.5939)
  --(0.0000,0.6099)--(0.0000,0.6259)--(0.0000,0.6418)--(0.0000,0.6576)
  --(0.0000,0.6733)--(0.0000,0.6889)--(0.0000,0.7044)--(0.0000,0.7199)
  --(0.0000,0.7352)--(0.0000,0.7506)--(0.0000,0.7658)--(0.0000,0.7809)
  --(0.0000,0.7960)--(0.0000,0.8110)--(0.0000,0.8260)--(0.0000,0.8408)
  --(0.0000,0.8556)--(0.0000,0.8704)--(0.0000,0.8850)--(0.0000,0.8996)
  --(0.0000,0.9141)--(0.0000,0.9286)--(0.0000,0.9430)--(0.0000,0.9574)
  --(0.0000,0.9716)--(0.0000,0.9858)--(0.0000,1.0000)--(0.0071,1.0000)
  --(0.0142,1.0000)--(0.0215,1.0000)--(0.0287,1.0000)--(0.0361,1.0000)
  --(0.0435,1.0000)--(0.0510,1.0000)--(0.0585,1.0000)--(0.0661,1.0000)
  --(0.0738,1.0000)--(0.0815,1.0000)--(0.0893,1.0000)--(0.0972,1.0000)
  --(0.1052,1.0000)--(0.1133,1.0000)--(0.1214,1.0000)--(0.1296,1.0000)
  --(0.1379,1.0000)--(0.1462,1.0000)--(0.1547,1.0000)--(0.1632,1.0000)
  --(0.1718,1.0000)--(0.1805,1.0000)--(0.1893,1.0000)--(0.1982,1.0000)
  --(0.2071,1.0000)--(0.2162,1.0000)--(0.2254,1.0000)--(0.2347,1.0000)
  --(0.2440,1.0000)--(0.2535,1.0000)--(0.2631,1.0000)--(0.2727,1.0000)
  --(0.2825,1.0000)--(0.2924,1.0000)--(0.3025,1.0000)--(0.3126,1.0000)
  --(0.3229,1.0000)--(0.3332,1.0000)--(0.3438,1.0000)--(0.3544,1.0000)
  --(0.3652,1.0000)--(0.3761,1.0000)--(0.3871,1.0000)--(0.3983,1.0000)
  --(0.4096,1.0000)--(0.4211,1.0000)--(0.4327,1.0000)--(0.4445,1.0000)
  --(0.4564,1.0000)--(0.4685,1.0000)--(0.4808,1.0000)--(0.4933,1.0000)
  --(0.5059,1.0000)--(0.5187,1.0000)--(0.5317,1.0000)--(0.5449,1.0000)
  --(0.5583,1.0000)--cycle;
\fill[sea!38] (0.0000,0.2179)--(0.0029,0.2186)--(0.0058,0.2192)--(0.0086,0.2199)
  --(0.0114,0.2206)--(0.0142,0.2212)--(0.0170,0.2219)--(0.0197,0.2225)
  --(0.0224,0.2231)--(0.0250,0.2238)--(0.0276,0.2244)--(0.0302,0.2250)
  --(0.0328,0.2256)--(0.0354,0.2262)--(0.0379,0.2268)--(0.0404,0.2274)
  --(0.0429,0.2279)--(0.0453,0.2285)--(0.0478,0.2291)--(0.0502,0.2297)
  --(0.0525,0.2302)--(0.0549,0.2308)--(0.0572,0.2313)--(0.0596,0.2319)
  --(0.0619,0.2324)--(0.0641,0.2329)--(0.0664,0.2335)--(0.0686,0.2340)
  --(0.0709,0.2345)--(0.0731,0.2350)--(0.0753,0.2355)--(0.0774,0.2361)
  --(0.0796,0.2366)--(0.0817,0.2371)--(0.0838,0.2376)--(0.0859,0.2380)
  --(0.0880,0.2385)--(0.0901,0.2390)--(0.0921,0.2395)--(0.0941,0.2400)
  --(0.0962,0.2405)--(0.0982,0.2409)--(0.1001,0.2414)--(0.1021,0.2419)
  --(0.1041,0.2423)--(0.1060,0.2428)--(0.1080,0.2432)--(0.1099,0.2437)
  --(0.1118,0.2441)--(0.1137,0.2446)--(0.1155,0.2450)--(0.1174,0.2454)
  --(0.1193,0.2459)--(0.1211,0.2463)--(0.1229,0.2467)--(0.1247,0.2472)
  --(0.1265,0.2476)--(0.1283,0.2480)--(0.1301,0.2484)--(0.1319,0.2488)
  --(0.1290,0.2439)--(0.1261,0.2390)--(0.1233,0.2341)--(0.1205,0.2293)
  --(0.1177,0.2246)--(0.1150,0.2199)--(0.1122,0.2153)--(0.1096,0.2107)
  --(0.1069,0.2062)--(0.1043,0.2017)--(0.1017,0.1973)--(0.0991,0.1929)
  --(0.0966,0.1885)--(0.0940,0.1842)--(0.0915,0.1799)--(0.0891,0.1757)
  --(0.0866,0.1715)--(0.0842,0.1674)--(0.0818,0.1633)--(0.0794,0.1592)
  --(0.0770,0.1552)--(0.0747,0.1512)--(0.0724,0.1472)--(0.0701,0.1433)
  --(0.0678,0.1394)--(0.0655,0.1356)--(0.0633,0.1317)--(0.0611,0.1279)
  --(0.0589,0.1242)--(0.0567,0.1205)--(0.0545,0.1168)--(0.0524,0.1131)
  --(0.0502,0.1094)--(0.0481,0.1058)--(0.0460,0.1023)--(0.0439,0.0987)
  --(0.0419,0.0952)--(0.0398,0.0917)--(0.0378,0.0882)--(0.0358,0.0848)
  --(0.0338,0.0813)--(0.0318,0.0779)--(0.0298,0.0746)--(0.0278,0.0712)
  --(0.0259,0.0679)--(0.0240,0.0646)--(0.0220,0.0613)--(0.0201,0.0581)
  --(0.0182,0.0548)--(0.0164,0.0516)--(0.0145,0.0484)--(0.0126,0.0453)
  --(0.0108,0.0421)--(0.0090,0.0390)--(0.0072,0.0359)--(0.0053,0.0328)
  --(0.0036,0.0298)--(0.0018,0.0267)--(0.0000,0.0237)--(0.0000,0.0262)
  --(0.0000,0.0287)--(0.0000,0.0313)--(0.0000,0.0338)--(0.0000,0.0364)
  --(0.0000,0.0390)--(0.0000,0.0416)--(0.0000,0.0443)--(0.0000,0.0469)
  --(0.0000,0.0496)--(0.0000,0.0523)--(0.0000,0.0551)--(0.0000,0.0578)
  --(0.0000,0.0606)--(0.0000,0.0634)--(0.0000,0.0662)--(0.0000,0.0691)
  --(0.0000,0.0719)--(0.0000,0.0748)--(0.0000,0.0777)--(0.0000,0.0807)
  --(0.0000,0.0837)--(0.0000,0.0867)--(0.0000,0.0897)--(0.0000,0.0927)
  --(0.0000,0.0958)--(0.0000,0.0989)--(0.0000,0.1021)--(0.0000,0.1052)
  --(0.0000,0.1084)--(0.0000,0.1117)--(0.0000,0.1149)--(0.0000,0.1182)
  --(0.0000,0.1216)--(0.0000,0.1249)--(0.0000,0.1283)--(0.0000,0.1317)
  --(0.0000,0.1352)--(0.0000,0.1387)--(0.0000,0.1422)--(0.0000,0.1458)
  --(0.0000,0.1494)--(0.0000,0.1531)--(0.0000,0.1568)--(0.0000,0.1605)
  --(0.0000,0.1643)--(0.0000,0.1681)--(0.0000,0.1720)--(0.0000,0.1759)
  --(0.0000,0.1799)--(0.0000,0.1839)--(0.0000,0.1880)--(0.0000,0.1921)
  --(0.0000,0.1962)--(0.0000,0.2005)--(0.0000,0.2047)--(0.0000,0.2091)
  --(0.0000,0.2134)--cycle;
\fill[sea!80!ink] (0.1040,0.2012)--(0.1039,0.2020)--(0.1038,0.2029)--(0.1037,0.2038)
  --(0.1036,0.2047)--(0.1035,0.2055)--(0.1034,0.2064)--(0.1033,0.2072)
  --(0.1032,0.2080)--(0.1031,0.2088)--(0.1030,0.2096)--(0.1030,0.2104)
  --(0.1029,0.2112)--(0.1028,0.2120)--(0.1027,0.2128)--(0.1026,0.2135)
  --(0.1025,0.2143)--(0.1025,0.2151)--(0.1024,0.2158)--(0.1023,0.2165)
  --(0.1022,0.2173)--(0.1021,0.2180)--(0.1021,0.2187)--(0.1020,0.2194)
  --(0.1019,0.2201)--(0.1018,0.2208)--(0.1018,0.2215)--(0.1017,0.2222)
  --(0.1016,0.2228)--(0.1015,0.2235)--(0.1015,0.2242)--(0.1014,0.2248)
  --(0.1013,0.2255)--(0.1012,0.2261)--(0.1012,0.2268)--(0.1011,0.2274)
  --(0.1010,0.2280)--(0.1010,0.2286)--(0.1009,0.2293)--(0.1008,0.2299)
  --(0.1008,0.2305)--(0.1007,0.2311)--(0.1006,0.2317)--(0.1006,0.2323)
  --(0.1005,0.2329)--(0.1004,0.2335)--(0.1004,0.2341)--(0.1003,0.2346)
  --(0.1003,0.2352)--(0.1002,0.2358)--(0.1001,0.2363)--(0.1001,0.2369)
  --(0.1000,0.2375)--(0.0999,0.2380)--(0.0999,0.2386)--(0.0998,0.2391)
  --(0.0998,0.2397)--(0.0997,0.2402)--(0.0996,0.2407)--(0.0996,0.2413)
  --(0.1003,0.2414)--(0.1010,0.2416)--(0.1017,0.2417)--(0.1023,0.2419)
  --(0.1030,0.2421)--(0.1037,0.2422)--(0.1043,0.2424)--(0.1050,0.2425)
  --(0.1056,0.2427)--(0.1063,0.2428)--(0.1069,0.2430)--(0.1075,0.2431)
  --(0.1081,0.2433)--(0.1087,0.2434)--(0.1093,0.2435)--(0.1099,0.2437)
  --(0.1105,0.2438)--(0.1111,0.2440)--(0.1117,0.2441)--(0.1123,0.2442)
  --(0.1129,0.2444)--(0.1134,0.2445)--(0.1140,0.2446)--(0.1146,0.2448)
  --(0.1151,0.2449)--(0.1157,0.2450)--(0.1162,0.2452)--(0.1168,0.2453)
  --(0.1173,0.2454)--(0.1179,0.2455)--(0.1184,0.2457)--(0.1189,0.2458)
  --(0.1194,0.2459)--(0.1200,0.2460)--(0.1205,0.2462)--(0.1210,0.2463)
  --(0.1215,0.2464)--(0.1220,0.2465)--(0.1225,0.2466)--(0.1230,0.2468)
  --(0.1235,0.2469)--(0.1240,0.2470)--(0.1245,0.2471)--(0.1250,0.2472)
  --(0.1254,0.2473)--(0.1259,0.2474)--(0.1264,0.2475)--(0.1269,0.2477)
  --(0.1273,0.2478)--(0.1278,0.2479)--(0.1283,0.2480)--(0.1287,0.2481)
  --(0.1292,0.2482)--(0.1297,0.2483)--(0.1301,0.2484)--(0.1306,0.2485)
  --(0.1310,0.2486)--(0.1314,0.2487)--(0.1319,0.2488)--(0.1315,0.2482)
  --(0.1312,0.2476)--(0.1308,0.2469)--(0.1304,0.2463)--(0.1300,0.2457)
  --(0.1296,0.2450)--(0.1293,0.2444)--(0.1289,0.2437)--(0.1285,0.2430)
  --(0.1281,0.2424)--(0.1277,0.2417)--(0.1273,0.2410)--(0.1269,0.2403)
  --(0.1265,0.2397)--(0.1261,0.2390)--(0.1257,0.2383)--(0.1253,0.2376)
  --(0.1249,0.2368)--(0.1244,0.2361)--(0.1240,0.2354)--(0.1236,0.2347)
  --(0.1232,0.2339)--(0.1227,0.2332)--(0.1223,0.2325)--(0.1219,0.2317)
  --(0.1214,0.2309)--(0.1210,0.2302)--(0.1205,0.2294)--(0.1200,0.2286)
  --(0.1196,0.2278)--(0.1191,0.2270)--(0.1186,0.2262)--(0.1182,0.2254)
  --(0.1177,0.2246)--(0.1172,0.2238)--(0.1167,0.2230)--(0.1162,0.2221)
  --(0.1157,0.2213)--(0.1152,0.2204)--(0.1147,0.2195)--(0.1142,0.2187)
  --(0.1137,0.2178)--(0.1132,0.2169)--(0.1126,0.2160)--(0.1121,0.2151)
  --(0.1116,0.2142)--(0.1110,0.2132)--(0.1105,0.2123)--(0.1099,0.2113)
  --(0.1094,0.2104)--(0.1088,0.2094)--(0.1082,0.2084)--(0.1076,0.2074)
  --(0.1070,0.2064)--(0.1064,0.2054)--(0.1058,0.2043)--(0.1052,0.2033)
  --(0.1046,0.2022)--cycle;
\draw[ink,line width=.4pt] (0.0000,0.0237)--(0.0000,0.4107)--(0.3871,0.4107)--cycle;
\end{scope}
\fill[copper] (0.1017,0.2340) circle (1.1pt);
\draw[copper,line width=.55pt] (0,0)--(1,0)--(1,1);
\draw[densely dashed,ink!80,line width=.4pt] (0,1)--(1,1);
\draw[densely dotted,ink,line width=.4pt] (0,0)--(0,1);
\draw[ink!80,line width=.3pt] (0,-.05)--(1,-.05);
\draw[ink!80,line width=.3pt] (0,-.05)--(0,-.075) node[below,font=\scriptsize] {$\frac12$};
\draw[ink!80,line width=.3pt] (1,-.05)--(1,-.075) node[below,font=\scriptsize] {$0.65$};
\node[below,font=\scriptsize] at (.5,-.065) {$\chi_4$};
\draw[ink!80,line width=.3pt] (-.17,0)--(-.17,1);
\draw[ink!80,line width=.3pt] (-.17,0)--(-.195,0) node[left,font=\scriptsize] {$0.85$};
\draw[ink!80,line width=.3pt] (-.17,1)--(-.195,1) node[left,font=\scriptsize] {$1$};
\node[left,font=\scriptsize] at (-.18,.5) {$\chi_3$};
\node[font=\scriptsize,above] at (.5,1) {$x_3=x_2$};
\node[font=\footnotesize] at (.5,-.3) {(c) $\ell=2$, the small square of (a)};
\end{scope}
\end{tikzpicture}
\caption{Period four, signs $(-,+,+,0)$. The space $\Delta$ is the
triangle $0<\chi_4<\chi_3<1$ (dashed), and each side is a collision of
two points of the configuration. (a), (b) The invariant triangle
$K_{h_0}$ of Proposition~\ref{thur:pr:compact} (light), its first and
second images under $\sigma$ (darker) and the fixed point (dot), at
the orders $2$ and $4$. The dotted lines bound $\sigma(\Delta)$.
(c) The small square of (a), enlarged: $\sigma^2(\Delta)$,
$\sigma^3(\Delta)$ and $\sigma^4(\Delta)$, from light to dark, and the
smaller invariant triangle of the example, which contains
$\sigma^3(\Delta)$.}
\label{thur:fig:compact}
\end{figure}

\begin{theorem}[Contraction and fixed point]\label{thur:th:contraction}
\leancurrent{mapping/Universality/ThurstonMapArc,mapping/Universality/ThurstonContraction,mapping/Universality/ThurstonAttraction}
Assume $(H_\ell)$ and let $n\ge3$.\index[subject]{Thurston map, real!convergence}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=3pt]
\item For every bounded set $B\subset\Delta$ there is $\kappa_B<1$
such that
$\dist(\sigma\xi,\sigma\eta)\le\kappa_B\,\dist(\xi,\eta)$ for all
$\xi,\eta\in B$. In particular
$\dist(\sigma\xi,\sigma\eta)<\dist(\xi,\eta)$ when $\xi\ne\eta$.
\item The map $\sigma$ has exactly one fixed point $\xi_*$. It
belongs to $K_{h_0}$, and
$\dist(\sigma^m\xi,\xi_*)\le\kappa^m\dist(\xi,\xi_*)$ for every
$\xi$ and $m\ge0$, with $\kappa=\kappa_B$ for the closed ball $B$ of
center $\xi_*$ and radius $\dist(\xi,\xi_*)$.
\item Let $h<h_0$. Every orbit of $\sigma$ enters $K_h$, and from
then on each iterate multiplies its distance to $\xi_*$ by at most
$\kappa_{K_h}<1$, a number which depends only on the combinatorics,
on $\ell$ and on $h$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Let $B$ be contained in the ball of center $\xi_0$ and radius
$r$. The closed ball $K$ of center $\xi_0$ and radius $3r+1$ is
compact by Lemma~\ref{thur:le:three}, so $\kappa_B=\max_K\kappa$ is less
than one by Proposition~\ref{thur:pr:pointwise}. Let $\xi,\eta\in B$. Since
$\dist(\xi,\eta)\le2r$, there are paths $\gamma$ from $\xi$ to $\eta$
whose length is less than $2r+1$ and as close to $\dist(\xi,\eta)$ as
we wish. Every point of such a path is within $2r+1$ of $\xi$, so the
path lies in $K$. The path $\sigma\circ\gamma$ joins $\sigma\xi$ to
$\sigma\eta$, and its velocity is the image of the velocity of
$\gamma$ under the derivative of $\sigma$. By
Proposition~\ref{thur:pr:pointwise} its length is at most $\kappa_B$ times
that of $\gamma$.

(ii) Let $h<h_0$. By Proposition~\ref{thur:pr:compact} the compact set
$K_h$ is not empty and $\sigma$ maps it into itself. By (i), applied
to $B=K_h$, the map $\sigma$ contracts the distance on $K_h$ by the
factor $\kappa_{K_h}<1$. By the contraction principle it has a fixed
point $\xi_*$ in $K_h$. By the strict inequality in (i) this is the
only fixed point in $\Delta$. So it belongs to $K_h$ for every
$h<h_0$, hence to $K_{h_0}$. The distance
$\dist(\sigma^m\xi,\xi_*)$ does not increase, so the orbit stays in
the ball $B$, and (i) applies at each step.

(iii) follows from Proposition~\ref{thur:pr:compact}\,(ii) and from (i)
for $B=K_h$, which contains $\xi_*$.
\end{proof}

So the fixed point comes from two facts of different nature. The
norm gives the contraction, and the combinatorics, through (f), keeps
the orbits away from the boundary.

\begin{remark}[Without condition (f)]\label{thur:re:without}
Part (i) of the theorem does not use (f), and without (f) the fixed
point may be missing. Take $n=4$, $k=2$, the signs $(-,+,-,-)$ and
the order $1\prec3\prec4\prec2$. Conditions (a) to (e) hold, but
$\nu$ exchanges $3$ and $4$, which have the same sign. A fixed point
of $\widetilde\sigma$ would be a map $f=f_c$ for which $x_3<x_4<0$ is a cycle of
period two and $f(c)=x_2>0$. This is impossible. Since
$f(c)>0>f(x_3)$ there is $z\in(c,x_3)$ with $f(z)=0$, so
$f^2(z)=c<z$. On $(z,0)$ the map $f^2$ is an increasing
diffeomorphism onto its image, with negative Schwarzian derivative.
It fixes $x_3$ and $x_4$, and it has the same derivative $\mu$ at
these two points. By the minimum principle
\cite[Chapter~II, Section~6]{dMvS}, on a compact interval in $(z,0)$
the derivative of $f^2$ is larger in the interior than the smaller of
its values at the two endpoints. If $\mu\ge1$ this gives $(f^2)'>1$
between $x_3$ and $x_4$, which is impossible because $f^2$ fixes both
points. If $\mu<1$, then $f^2(x)-x$ is positive just to the left of
$x_3$ and of $x_4$ and negative just to the right of $x_3$. So $f^2$
has a fixed point with derivative at least one on each side of
$x_3$: in $(z,x_3)$ because $f^2(z)<z$, and in $(x_3,x_4)$. The
principle fails on the interval between these two points. So here,
under $(H_\ell)$, the map $\sigma$ is a strict contraction of a
complete distance without fixed point, and every orbit leaves every
compact set: if a subsequence $\sigma^{m_j}\xi$ converged to a point
$\zeta\in\Delta$, the limit of the nonincreasing sequence
$\dist(\sigma^m\xi,\sigma^{m+1}\xi)$ would be both
$\dist(\zeta,\sigma\zeta)$ and $\dist(\sigma\zeta,\sigma^2\zeta)$,
which forces $\sigma\zeta=\zeta$. In the program the points $x_3$
and $x_4$ collide.
\end{remark}

At the orders where no norm is available the compact sets still give
the fixed point, without its uniqueness.

\begin{corollary}[Existence at every order]\label{thur:co:existence}
\leancurrent{mapping/Universality/ThurstonCochain,mapping/Universality/ThurstonBox,mapping/Universality/ThurstonParity,mapping/Universality/ThurstonCube,mapping/Universality/ThurstonProjection,mapping/Universality/ThurstonExistence}
Let $\ell>1$. For every combinatorics there is a real $c$ such that
$x_i=f_c^i(0)$, $1\le i\le n$, is a configuration in $X$ which is
fixed by $\widetilde\sigma$.
\end{corollary}
\begin{proof}
If $n=2$ the space $\Delta$ is a point. If $n\ge3$ take $h\le h_0$ so
small that $K_h$ is not empty. This set is compact and convex, and
the continuous map $\sigma$ maps it into itself, by
Proposition~\ref{thur:pr:compact}. By Brouwer's theorem $\sigma$ has a
fixed point. By Lemma~\ref{thur:le:map}\,(iv) and (iii) it is the class of
a critical orbit with the given combinatorics.
\end{proof}

This is the classical realization of finite kneading data in a full
family \cite[Chapter~II, Section~4]{dMvS}, which for unimodal maps
goes back to the intermediate value theorem for kneading invariants
of \cite{MT}. Under $(H_\ell)$ we need neither that theorem nor
Brouwer's: the contraction gives the fixed point and its uniqueness.

\begin{corollary}[The algorithm converges]\label{thur:co:algorithm}
\leancurrent{mapping/Universality/ThurstonScale,mapping/Universality/ThurstonAlgorithm}
Assume $(H_\ell)$, for instance $\ell\ge4$. For every combinatorics
there is exactly one real $c$ whose critical orbit has it, and for
every $x\in X$ the configurations $\widetilde\sigma^m(x)$ converge, as
$m\to\infty$, to the critical orbit $(f_c^i(0))_{1\le i\le n}$.
\end{corollary}
\begin{proof}
If $n=2$ the space $\Delta$ is a point. If $n\ge3$ the map $\sigma$
has exactly one fixed point $\xi_*$, which attracts every orbit, by
Theorem~\ref{thur:th:contraction}. In both cases $\widetilde\sigma$ has exactly one
fixed point in $X$, by Lemma~\ref{thur:le:map}\,(iv), and $c$ is unique by
Lemma~\ref{thur:le:map}\,(iii). It remains to follow the scale. Write
$\widetilde\sigma(\chi(\xi))=a(\xi)+b(\xi)\,\chi(\sigma\xi)$, with continuous
functions $a$ and $b>0$ on $\Delta$. If
$\widetilde\sigma^m(x)=a_m+b_m\chi(\xi_m)$, then $\xi_m=\sigma^m\xi_0$ and, by
Lemma~\ref{thur:le:map}\,(ii),
\[
 b_{m+1}=b_m^{1/\ell}\,b(\xi_m),\qquad
 a_{m+1}=b_m^{1/\ell}\,a(\xi_m).
\]
Since $\xi_m\to\xi_*$ and $1/\ell<1$, the numbers $\log b_m$ converge,
and so do the $a_m$. The limit of $\widetilde\sigma^m(x)$ is a fixed point of
$\widetilde\sigma$ in $X$.
\end{proof}

The scale is a coordinate which the pullback contracts for free, by
the factor $1/\ell$ in the logarithm. We shall meet this factor
again.

\begin{proposition}[The order two]\label{thur:pr:two}
\leancurrent{mapping/Universality/ThurstonMirror,mapping/Universality/ThurstonQuadratic}
Let $\ell=2$ and take the area in the place of $M$. Then
Lemma~\ref{thur:le:book} holds, with the strict inequality (iii) for the
tests supported on a configuration $y=\widetilde\sigma(x)$, $x\in X$.
Consequently Lemmas~\ref{thur:le:finsler}
and~\ref{thur:le:three}, Proposition~\ref{thur:pr:pointwise},
Theorem~\ref{thur:th:contraction} and Corollary~\ref{thur:co:algorithm} hold
for $\ell=2$ with $M=I$ and $C_{\rm eq}=1$.
\end{proposition}
\begin{proof}
Only the strict inequality (iii) is in question, and in the results
which follow it is applied only to tests on $\widetilde\sigma(x)$. The area has
properties 1 and 4 at the order two, without the strict part, so
$I(q_{\Theta\circ P_{2,c}})\le I(q_\Theta)$ for every test, by the
first part of Lemma~\ref{d:nonexp}. The proof of Proposition~\ref{en:two}, shows that equality forces a nonzero test to be
equal to its mirror image,
$\Theta=\Theta\circ A_{0,-1}=-\sum_i\beta_i\delta_{-y_i}$.
Let $\Theta\in\mathcal T_y$ have this property. Two points of $y$ are
opposite only if they have the same image under $f_{x_1}$, that is,
only for the pair $y_k,y_n$ in the preperiodic case. So $\beta_i=0$
for every other index with $y_i\ne0$, and the weight at $y_i=0$
satisfies $\beta_i=-\beta_i$. In the periodic case $\Theta=0$. In the
preperiodic case $\Theta=\beta_k(\delta_{y_k}-\delta_{-y_k})$, and a
test vanishes on the identity function, so $2\beta_ky_k=0$ and again
$\Theta=0$.
\end{proof}

At the order two this is Thurston's\ia{Thurston, W.} contraction on the real slice,
and the argument is the usual one: a pushforward preserves the area
only of a differential which is symmetric under the folding map. For these
marked sets the first iterate is already strictly contracting.

\section{The polynomial of the pullback at the fixed point}\label{thur:sec:spectrum}

At the fixed point the transpose of the derivative acts on one space
of tests. In the periodic case its determinant polynomial is
$Q(t)/(1-t/\ell)$. We recover the polynomial of Section~\ref{en:polysec}
by including the scale direction. Let $x=\widetilde\sigma(x)$ be the fixed configuration,
$c=x_1$, $f=f_c$, and
\[
 L=D\widetilde\sigma_x,\qquad d_j=(f^j)'(c)=\prod_{i=1}^jf'(x_i).
\]
In the periodic case $d_j\ne0$ for $j<n$. In the preperiodic case all
$d_j$ are nonzero, and $\mu=d_n/d_k$ is the multiplier of the cycle on
which the critical orbit lands.

\begin{proposition}[The characteristic polynomial]\label{thur:pr:charpoly}
\leancurrent{mapping/Universality/ThurstonProducts,mapping/Universality/ThurstonShift,mapping/Universality/ThurstonClosing,mapping/Universality/ThurstonMatrix,mapping/Universality/ThurstonSection,mapping/Universality/ThurstonScaleDirection,mapping/Universality/ThurstonQuotient,mapping/Universality/ThurstonOrbitData,mapping/Universality/ThurstonWeights,mapping/Universality/ThurstonCharacteristic,mapping/Universality/ThurstonSeries}
Let $\ell>1$ and let $x$ be a fixed point of $\widetilde\sigma$. In the periodic\index[subject]{characteristic polynomial}\index[subject]{Thurston map, real!spectrum}
case
\[
 \det(1-tL)=\sum_{j=0}^{n-1}\frac{t^j}{d_j}=Q(t).
\]
In the preperiodic case
\[
 \det(1-tL)=\Big(1-\frac{t^{n-k}}{\mu}\Big)\sum_{j=0}^{k}\frac{t^j}{d_j}
 +\sum_{j=k+1}^{n}\frac{t^j}{d_j},
\]
which equals $(1-t^{n-k}/\mu)\sum_{j\ge0}t^j/d_j$ when
$|t|^{n-k}<|\mu|$. In both cases
\[
 \det(1-tL)=\Big(1-\frac t\ell\Big)\,\det\big(1-t\,D\sigma_{[x]}\big).
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{thur:le:derivative},
$(Lv)_i=(v_{\nu(i)}-v_1)/f'(x_i)$ when $\varepsilon_i\ne0$, and
$(Lv)_n=0$ when $k=0$. We look for a row vector
$\psi=(\psi_1,\dots,\psi_n)$ with $\psi_1=1$ such that $\psi(1-tL)$
is a multiple of the first coordinate functional $e_1$. The
coefficient of $v_j$, $j\ge2$, in $\psi(1-tL)v$ is
$\psi_j-t\sum_{\nu(i)=j}\psi_i/f'(x_i)$. In the periodic case the
only such $i$ is $j-1$, so these coefficients vanish for
$\psi_j=t^{j-1}/d_{j-1}$, and then the coefficient of $v_1$ is
$\psi_1+t\sum_{i<n}\psi_i/f'(x_i)=Q(t)$. Thus
$\psi(1-tL)=Q(t)\,e_1$. Multiply on the right by the adjugate of
$1-tL$ and read the first coordinate:
\[
 \det(1-tL)=Q(t)\,\det(1-tL'),
\]
where $1-tL'$ is the matrix $1-tL$ with the first row and the first
column removed. Here $(L'v)_i=v_{i+1}/f'(x_i)$ for $2\le i<n$ and
$(L'v)_n=0$, so $L'$ is nilpotent and the last determinant is one.

In the preperiodic case the index $k+1$ has the two preimages $k$
and $n$ under $\nu$. Put $\omega(t)=1-t^{n-k}/\mu$. The same
recursion now gives $\psi_j=t^{j-1}/d_{j-1}$ for $j\le k$ and
$\psi_j=t^{j-1}/(d_{j-1}\,\omega(t))$ for $j>k$, and
$\psi(1-tL)=R(t)\,e_1/\omega(t)$, with the polynomial $R$ on the
right of the statement. Here $L'$ is the weighted shift along
$2\to3\to\dots\to n\to k+1$. Its graph has one cycle, of length
$n-k$ and weight $1/\mu$, so $\det(1-tL')=\omega(t)$. Hence
$\det(1-tL)=R(t)$ wherever $\omega(t)\ne0$, and then everywhere. The
series form follows from $d_{j+n-k}=\mu\,d_j$ for $j\ge k$.

Finally $L$ preserves the plane $\mathcal A_x$, with $L1=0$ and
$Lx=x/\ell$ by Lemma~\ref{thur:le:derivative}, and $D\sigma_{[x]}$ is the
map induced on the quotient.
\end{proof}

In the periodic case this is the determinant formula of
\cite[Section~3]{LSvS}, and at $t=1$ it corresponds to Lemma 2.5 of
\cite{BR}. The factor $1-t/\ell$ is the scale. It shows that every
polynomial $Q$ of a superstable parameter has the zero $t=\ell$,
\[
 \sum_{j=0}^{n-1}\frac{\ell^{\,j}}{(f_c^j)'(c)}=0 .
\]

\begin{corollary}[The spectrum]\label{thur:co:spectrum}
\leancurrent{mapping/Universality/ThurstonEigenvector,mapping/Universality/ThurstonSpectrum,mapping/Universality/ThurstonTransversality}
Assume $(H_\ell)$, or let $\ell=2$. At the fixed point $\xi_*$ every
eigenvalue of $D\sigma_{\xi_*}$ has modulus at most
$\kappa(\xi_*)<1$. Hence every zero of $\det(1-tL)$ other than
$t=\ell$ satisfies $|t|\ge1/\kappa(\xi_*)>1$. In particular, in the
periodic case
\[
 Q(t)\ne0\quad\text{for complex }|t|\le1,\qquad Q(1)>0,
\]
and in the preperiodic case
\[
 \det(1-L)=\frac{\partial_c\big(f_c^n(c)-f_c^k(c)\big)}{(f_c^n)'(c)}>0 .
\]
\end{corollary}
\begin{proof}
The first assertion is Proposition~\ref{thur:pr:pointwise} at $x=y$: the
spectral radius is at most the norm. The polynomial $\det(1-tL)$ is
real, equal to one at $t=0$ and without zeros on $[0,1]$, so it is
positive at $t=1$. For the last formula let $\dot x_j$ be the
derivative of $x_j=f_c^{j-1}(c)$ with respect to $c$. Then
$\dot x_1=1$ and $\dot x_{j+1}=1+f'(x_j)\,\dot x_j$, so
$\dot x_{j+1}/d_j=\sum_{i\le j}1/d_i$, and
$(\dot x_{n+1}-\dot x_{k+1})/d_n$ is the value at $t=1$ of the
polynomial of Proposition~\ref{thur:pr:charpoly}.
\end{proof}

The positivity of $Q(1)$ is Theorem~\ref{en:trans}, proved there for real
$t$ in $[0,1]$. The corollary extends it to the closed unit disc and
to the preperiodic relation, and it says what the zeros of $Q$ are:
the scale $\ell$, and the inverses of the eigenvalues of the Thurston
map.

\section{How uniform is the contraction?}\label{thur:sec:uniform}

A map which strictly decreases a complete distance need not have a
fixed point (Remark~\ref{thur:re:without}), and when it has one it need
not be a uniform contraction. Ours is not, and the mechanism is the familiar one. A
tight cluster of three points far from the critical value is pulled
back by a branch which is almost affine, and affine maps are
isometries.

\begin{proposition}[No uniform constant]\label{thur:pr:notuniform}
\leancurrent{mapping/Universality/ThurstonCluster,mapping/Universality/ThurstonSharp,mapping/Universality/ThurstonLocal,mapping/Universality/ThurstonMetricSpeed,mapping/Universality/ThurstonUniform}
Assume $(H_\ell)$, or let $\ell=2$. Suppose that three of the signs\index[subject]{Thurston map, real!failure of uniform contraction}
$\varepsilon_i$ are equal and not zero, which is always the case if
$n\ge6$. Then
\[
 \sup_{\xi\in\Delta}\kappa(\xi)=1 .
\]
So there is no constant $\kappa_0<1$ with
$\dist(\sigma\xi,\sigma\eta)\le\kappa_0\,\dist(\xi,\eta)$ on all of
$\Delta$.
\end{proposition}
\begin{proof}
Let $i_1,i_2,i_3$ have the same sign $\varepsilon=\pm1$. Their images
$j_m=\nu(i_m)$ are distinct and different from $1$. Number them so
that $j_1\prec j_2\prec j_3$, and let $S$ be the set of the indices
between $j_1$ and $j_3$ for the order $\prec$, ends included. Fix
$x^0\in X$ with $x^0_1=0$, put $u=x^0_{j_1}>0$, and squeeze the points
of $S$ towards $u$: for $0<h\le1$ let
\[
 x^h_j=u+h\,(x^0_j-u)\quad(j\in S),\qquad
 x^h_j=x^0_j\quad(j\notin S).
\]
Then $x^h\in X$ and $x^h_1=0$. Let $y=\widetilde\sigma(x^h)$ and $f=f_0$. With
$\tau_m=x^0_{j_m}-u$ we have $0=\tau_1<\tau_2<\tau_3$ and
$f(y_{i_m})=u+h\tau_m$. So the three points $y_{i_m}$ lie within $Ch$
of $y_*=\varepsilon\,u^{1/\ell}$, at mutual distances comparable with
$h$. Here and below $C$ denotes constants which depend only on $x^0$
and $\ell$.

Let $\Theta\in\mathcal T_y$ be the second divided difference at these three
points multiplied by $|y_{i_3}-y_{i_1}|$. Its weights are at most
$C/h$. By the proof of Lemma~\ref{thur:le:three} its area is $J(\lambda)$
for the ratio $\lambda$ of the three points, so
$M(q_\Theta)\ge2\pi/9$.

Let $\Lambda(t)=u+f'(y_*)(t-y_*)$ be the affine map tangent to $f$ at
$y_*$, and let $A$ be the pullback by $\Lambda$, that is,
$A=A_{a,b}$ with $b=f'(y_*)$ and $a=u-by_*$. By
Lemma~\ref{thur:le:book}\,(ii), $M(q_{\Theta\circ A})=M(q_\Theta)$. We
claim that the test $\Xi=\Theta\circ P_{\ell,0}-\Theta\circ A$ has
$I(q_\Xi)\le C\,h\log(1/h)$ for small $h$. Then, since
$\Theta\circ P_{\ell,0}$ is the image of $\Theta$ under the transpose
of $D\widetilde\sigma_{x^h}$,
\[
 \kappa(x^h)\ge\frac{M(q_{\Theta\circ P_{\ell,0}})}{M(q_\Theta)}
 \ge1-\frac{C_{\rm eq}\,I(q_\Xi)}{M(q_\Theta)}\longrightarrow1
 \qquad(h\to0).
\]

\emph{Proof of the claim.} By Theorem~\ref{p:fulldual},
applied to the area, the continuous linear functionals on $A^1(\HH)$
are the functionals $\Gamma_v$, $v\in Z(\R)$, with
$\Gamma_v(q_\Xi)=\Xi(v)$, and by Theorem~\ref{p:zygdual}\,(i), a functional of norm one has
$[v]_Z\le\pi C_0$. So, by the Hahn--Banach theorem, it suffices to
show that $|\Xi(v)|\le Ch\log(1/h)$ for every Zygmund field with
$[v]_Z\le1$. Since $\Xi$ vanishes on affine functions we
may assume $v(0)=v(2u)=0$. Then $|v|\le u$ on $[0,2u]$ by Lemma~\ref{d:zyg}, and the doubling argument in the proof of that
lemma, stopped when the step exceeds $u/4$, gives
\[
 |v(t)-v(t')|\le|t-t'|\,\big(8+\tfrac12\log_2(u/|t-t'|)\big)
 \qquad(u/2\le t<t'\le3u/2,\ t'-t\le u/4).
\]
Write $\beta_m$ and $y_m$ for the weights and the points of $\Theta$.
Since $v(0)=0$,
\[
 \Xi(v)=\sum_m\beta_m\,\frac{v(f(y_m))-v(\Lambda(y_m))}{f'(y_m)}
 +\sum_m\beta_m\,v(\Lambda(y_m))\Big(\frac1{f'(y_m)}-\frac1{f'(y_*)}\Big).
\]
In the first sum $|f(y_m)-\Lambda(y_m)|\le Ch^2$, so each term
is at most $Ch\log(1/h)$. In the second sum write
$v(\Lambda(y_m))=v(u)+(v(\Lambda(y_m))-v(u))$. The increments are at
most $Ch\log(1/h)$ and the brackets at most $Ch$, which
gives $Ch\log(1/h)$ again. The remaining part is
$v(u)\sum_m\beta_m/f'(y_m)$, because $\sum_m\beta_m=0$. This is $v(u)$
times the value of $\Theta$ on the smooth function $1/f'$, which is at
most $Ch$, and $|v(u)|\le u$.
\end{proof}

\begin{remark}[Cusps]\label{thur:re:cusps}
What can we do with only three marks? Take the periodic combinatorics
$x_1<x_3=0<x_2$. Here $\Delta$ is the interval $(0,1)$ with coordinate
$\lambda=(x_3-x_1)/(x_2-x_1)$, and
\[
 \sigma(\lambda)=\frac{1}{1+\lambda^{1/\ell}}.
\]
As the critical value and the critical point collide, the gap at the
left end becomes a gap at the right end. Since
$1-\sigma(\lambda)\sim\lambda^{1/\ell}$,
\[
 \log\log\frac1{1-\sigma(\lambda)}
 -\log\log\frac1\lambda\longrightarrow-\log\ell
 \qquad(\lambda\to0^+).
\]
Thus in the double logarithm of the reciprocal gap the map looks like
a translation towards the interior. We saw the same change of scale
in Proposition~\ref{thur:pr:compact}. One round of $\alpha_{\max}+1$
iterations replaces $h$ by $\Phi(h)$, a constant times $h^{1/\ell}$.
The scalar bound takes about $\log\log(1/h)/\log\ell$ rounds to reach
a fixed fraction of $h_0$.
\end{remark}

Can this translation tell us the norm of the derivative? For the
area norm it can. We first need the coefficient of the logarithm in
Lemma~\ref{thur:le:three}. The annulus between the two scales of the
configuration gives the entire leading term.

\begin{lemma}[Area at a collision]\label{thur:le:cuspArea}
\leancurrent{mapping/Universality/ThurstonAnnulus,mapping/Universality/ThurstonPoleError,mapping/Universality/ThurstonCuspArea}
For $0<\lambda<1/4$,
\[
 \left|J(\lambda)-\pi\log\frac1{4\lambda}\right|\le78\pi.
\]
In particular $J(\lambda)=\pi\log(1/\lambda)+O(1)$ as
$\lambda\to0^+$, and $J(1-\lambda)=J(\lambda)$.
\end{lemma}
\begin{proof}
Write $r=|w|$, $d=|w-\lambda|$ and $s=|w-1|$ for the three distances
in the integrand $1/(rsd)$. On $2\lambda<r\le1/2$ we have $s\ge1/2$
and $d\ge r/2$. First replace $s$ by $1$, then $d$ by $r$. The error is
at most
\[
 \frac{|1-s|}{rsd}+\frac{|r-d|}{r^2d}
 \le\frac4r+\frac{2\lambda}{r^3}.
\]
The integral of $1/r^2$ on the upper half of this annulus is
$\pi\log(1/(4\lambda))$. Integrating the two error terms on the full
disk $r\le1/2$ and on the full exterior $r>2\lambda$, respectively,
costs at most $4\pi+2\pi$.

On $r\le2\lambda$ use $\lambda\le r+d$ to bound the integrand by
$(2/\lambda)(1/r+1/d)$. The two disks $r\le2\lambda$ and
$d\le3\lambda$ give a bound of $20\pi$. On $1/2<r\le2$ we have
$d\ge r/2$ and $s\le3$, so the bound $8/s$ costs at most $48\pi$.
Finally $4/r^3$ suffices on $r>2$ and costs at most $4\pi$.
This gives the stated error. Reflection in the line
$\operatorname{Re} w=1/2$ gives the last assertion.
\end{proof}

For $0<\lambda<1$ let $\Theta_\lambda$ measure the deviation of a
field $v$ at $\lambda$ from the affine interpolant of its endpoint
values,
\[
 \Theta_\lambda(v)=v(\lambda)-(1-\lambda)v(0)-\lambda v(1).
\]
By the calculation in Lemma~\ref{thur:le:three},
$I(q_{\Theta_\lambda})=\lambda(1-\lambda)J(\lambda)$.

\begin{corollary}[The cusp at period three]\label{thur:co:threeCusp}
\leancurrent{mapping/Universality/ThurstonCuspScale,mapping/Universality/ThurstonCuspSpeed,mapping/Universality/ThurstonCuspDerivative,mapping/Universality/ThurstonCuspLimit}
For the periodic combinatorics of Remark~\ref{thur:re:cusps}, use the
area to define the norm. At every real order $\ell>1$,
\[
 \|\dd\lambda\|_\lambda=
 \frac{|\dd\lambda|}{\lambda(1-\lambda)J(\lambda)},\qquad
 \kappa(\lambda)=\frac{1-\lambda}{\ell}\,
        \frac{J(\lambda)}{J(\sigma(\lambda))}
 \longrightarrow 1\qquad(\lambda\to0^+).
\]
At order two $\kappa$ has supremum one on $\Delta$.
\end{corollary}
\begin{proof}
There are two moment conditions on three weights. The test space is
therefore generated by $\Theta_\lambda$, which evaluates the middle
velocity on the normalized section. This gives the first formula.
For the second, differentiate the formula for $\sigma$ and use
$|\sigma'(\lambda)|=\sigma(\lambda)(1-\sigma(\lambda))/(\ell\lambda)$.
By Lemma~\ref{thur:le:cuspArea} the quotient
$J(\sigma(\lambda))/J(\lambda)$ tends to $1/\ell$.
At order two Proposition~\ref{thur:pr:two} gives the upper bound.
\end{proof}

For $M$ we only know that the ratio of the two sizes of the test
stays between $1$ and $C_{\rm eq}$. This does not give a limit for
the norm of the derivative. It does give the supremum. The following
argument arose in the formalization of the three-point example.
The idea is to ask what a uniform contraction would do to the ratio
of the two sizes each time we change the scale.

\begin{lemma}[Repeating a change of scale]\label{thur:le:repeat}
\leancurrent{mapping/Universality/ThurstonRatio,mapping/Universality/ThurstonAsymptotic}
Suppose $I\le M\le C_{\rm eq}I$. Let $\psi(s)$ be a new gap in
$(0,1)$ and let $\gamma(s)>0$ be a coefficient, both defined for
small $s>0$. Suppose that for some $p,b>0$,
\[
 \frac{\psi(s)}{s^p}\longrightarrow b,\qquad
 \frac{s\gamma(s)}{s^p}\longrightarrow pb
 \qquad(s\to0^+).
\]
There is no $\kappa_0<1$ such that, for all sufficiently small $s>0$,
\[
 \gamma(s)M(q_{\Theta_s})
 \le\kappa_0 M(q_{\Theta_{\psi(s)}}).
\]
\end{lemma}
\begin{proof}
Divide $\gamma(s)I(q_{\Theta_s})$ and $I(q_{\Theta_{\psi(s)}})$ by
$s^p\log(1/s)$. Both quotients tend to $\pi pb$, by
Lemma~\ref{thur:le:cuspArea} and
$\log(1/\psi(s))/\log(1/s)\to p$. Let
$W(s)=M(q_{\Theta_s})/I(q_{\Theta_s})$. The proposed inequality
would give $W(s)\le\kappa_1 W(\psi(s))$ for all small $s$, with
$\kappa_0<\kappa_1<1$ and $\kappa_1>0$. Choose $m$ so that
$\kappa_1^m C_{\rm eq}<1$. Since $\psi(s)\to0$, we can now take $s$
small enough for the inequality to hold at the first $m$ arguments.
This gives $1\le W(s)\le\kappa_1^m C_{\rm eq}<1$.
We have repeated a scalar inequality. The gaps need not occur along
one orbit of $\sigma$.
\end{proof}

The three-point test also works in a configuration with many marks.
The choice of the triple matters. We want the transpose to see just
three input marks, one of which must be the critical value because
the pullback is centered there.

\begin{proposition}[The cusp obstruction for all combinatorics]\label{thur:pr:all}
\leancurrent{mapping/Universality/ThurstonAllPeriods,mapping/Universality/ThurstonSelect,mapping/Universality/ThurstonPatterns,mapping/Universality/ThurstonResponse,mapping/Universality/ThurstonFourScales,mapping/Universality/ThurstonFourTests}
Let $n\ge3$ and $\ell>1$. Suppose that $M$ is comparable with area\index[subject]{collision of marked points!cusp obstruction}
as in \eqref{d:area} and has the affine invariance of
Lemma~\ref{thur:le:book}\,(ii). For every periodic or preperiodic
combinatorics and every $\kappa_0<1$ there is $\xi\in\Delta$ with
$\kappa(\xi)>\kappa_0$. No such $\kappa_0$ is a Lipschitz constant
for $\sigma$ on $\Delta$. Under $(H_\ell)$, or at order two with
ordinary area,
\[
                  \sup_{\xi\in\Delta}\kappa(\xi)=1 .
\]
\end{proposition}
\begin{proof}
Put the critical value at $0$. We shall choose two other input marks,
in their spatial order, and put them at $t$ and $1$, with $0<t<1$.
Every such choice extends to a configuration by placing the remaining
marks in order in the intervening intervals and to the right of $1$.
Write $a=t^{1/\ell}$ and $a'=a/(\ell t)$.

In the periodic case $0$ has a marked preimage. Take the lifts of
$t$ and $1$ and reverse the output axis, if necessary, to make the
lift of $t$ positive. In the preperiodic case the marks with time
indices $k$ and $n$ have the same image. Choose this image and any
other mark different from it and $0$. These are our two input marks.
Keep both lifts of the repeated image and make the remaining lift
positive. The reflection is allowed in the calculation of a test
norm by affine invariance.

The table gives the three output marks in the order used for the
test. We denote the small input gap by $s$, the relative position of
the middle output mark by $\psi(s)$, and the absolute value of the
coefficient of the pushed test by $\gamma(s)$.
\[
\begin{array}{lcccc}
\toprule
 &\text{Output triple}&s&\psi(s)&\gamma(s)\\
\midrule
\text{Periodic, like signs}&(0,a,1)&t&a&a'\\
\text{Periodic, unlike signs}&(a,0,-1)&t&a/(1+a)&a'/(1+a)^2\\
\text{Two lifts of }1&(1,a,-1)&1-t&(1-a)/2&a'/2\\
\text{Two lifts of }t&(1,a,-a)&1-t&(1-a)/(1+a)&2a'/(1+a)^2\\
\bottomrule
\end{array}
\]
To check the last column, write the triple as $(y_-,y_*,y_+)$ and
use the test $\Theta_{\psi(s)}\circ A_{y_-,y_+-y_-}$. Its size is
$M(q_{\Theta_{\psi(s)}})$. Subtract the affine interpolant of the
input field $v$ at $0$ and $1$. This leaves both the input test and
the pushed test unchanged, by Lemma~\ref{thur:le:derivative}.
Now $P_{\ell,0}v$ vanishes at $0$ and $\pm1$, and its values at
$\pm a$ are $\pm a'v(t)$. In the last row, for instance, the middle
value minus the interpolated value is $(1+\psi(s))a'v(t)$.
Division by $-a-1$ gives $-2a'v(t)/(1+a)^2$. In the first three rows
the corresponding quotients are $a'v(t)$, $a'v(t)/(1+a)^2$ and
$-a'v(t)/2$. Reversing the axis changes the sign of both numerator
and denominator. Thus the input test is a multiple of $\Theta_t$,
with the indicated absolute coefficient. Reflection about $1/2$
gives $M(q_{\Theta_t})=M(q_{\Theta_{1-t}})$.

If $\kappa\le\kappa_0<1$ everywhere, the transpose estimate on these
tests gives the inequality excluded by Lemma~\ref{thur:le:repeat}.
In the first two rows take $p=1/\ell$ and $b=1$. In the last two
take $p=1$ and $b=1/(2\ell)$, since
$1-(1-s)^{1/\ell}\sim s/\ell$. This proves the assertion about
$\kappa$. A Lipschitz bound would give the same bound on the
derivative by taking the metric speed of a line in the section.
Finally Propositions~\ref{thur:pr:pointwise} and~\ref{thur:pr:two}
give the upper bound in the stated cases.
\end{proof}

\section{Tuning and the rate per turn}\label{thur:sec:renorm}\index[subject]{tuning}\index[subject]{Thurston map, real!tuning}

The rate at the fixed point is the spectral radius $\rho$ of
$D\sigma_{\xi_*}$. Corollary~\ref{thur:co:spectrum} says that $\rho<1$, and
nothing more. Can it be bounded away from one, uniformly in the
combinatorics? Theorem~\ref{thur:th:turns} below gives a negative
answer. We first explain the calculation that suggests the example.

Let the combinatorics be periodic of period $n=n_1n_2$ and
renormalizable: at the fixed point there is a restrictive interval
around $0$ of period $n_1$, and the first return has a critical orbit
of period $n_2$. Let $W$ be the image of the restrictive interval,
which contains $c$. Suppose for a moment that the branches $f^j$,
$j<n_1$, were affine on $W$. Then the first return to $W$ would be
affinely conjugate to a pure power, and the derivatives along the
critical orbit would factor, $d_{in_1+j}=d'_i\,d_j$ for $j<n_1$,
where $d'_i$ are the derivatives along the critical orbit of the
first return. Hence
\begin{equation}\label{thur:eq:factor}
 Q(t)\ \approx\ \Big(\sum_{j<n_1}\frac{t^j}{d_j}\Big)\cdot Q'(t^{n_1}),
 \qquad Q'(t)=\sum_{i<n_2}\frac{t^i}{d'_i},
\end{equation}
and $Q'$ is the polynomial of the small combinatorics. By
Proposition~\ref{thur:pr:charpoly} the zeros of $Q'$ are $\ell$ and
the inverses of the eigenvalues of the small Thurston map. So the
large Thurston map should have, besides eigenvalues close to those of
the outer combinatorics,
\[
 \text{the roots of order $n_1$ of $1/\ell$ and of the eigenvalues of
 the small Thurston map.}
\]
The first family has a transparent meaning. The size of the small
configuration relative to the large one is a coordinate of $\Delta$.
It is the scale of the small map, and by Lemma~\ref{thur:le:map}\,(ii)
the pullback through the critical point multiplies the logarithm of a
scale by $1/\ell$. This happens once in $n_1$ steps. So
\[
 \rho\ \gtrsim\ \ell^{-1/n_1}\longrightarrow1\qquad(n_1\to\infty).
\]
What does it take to turn this calculation into a proof? At a
minimum we should estimate the error in the product. We can do
this without choosing a model for the return.

\begin{lemma}[The error in the product]\label{thur:le:product}
\leancurrent{mapping/Universality/ThurstonTuning}
Let the critical orbit have period $n_1n_2$, where $n_1,n_2\ge1$.
Take any nonzero real numbers $d'_i$, $0\le i<n_2$, to define $Q'$
in \eqref{thur:eq:factor}. For $|t|\le R$,
\[
 \left|Q(t)-\Big(\sum_{j<n_1}\frac{t^j}{d_j}\Big)Q'(t^{n_1})\right|
 \le \sum_{i<n_2}\sum_{j<n_1} R^{in_1+j}
 \left|\frac{1}{d_{in_1+j}}-\frac{1}{d'_i d_j}\right|.
\]
In particular the product is exact if the derivatives factor.
\end{lemma}
\begin{proof}
Group the terms of $Q$ into consecutive blocks of length $n_1$.
The coefficient of $t^{in_1+j}$ in the product is $1/(d'_i d_j)$.
Subtract before taking absolute values.
\end{proof}

\subsection*{Two long turns}
The estimate at a proposed zero gives a small value of $Q$. We
still have to find an actual zero, and if we want the spectral
radius we must also rule out zeros closer to the origin. We can do
both when there are two turns and each spends a long time on the
increasing branch. The following argument arose in formalizing
the calculation above.

Fix $p\ge3$. Take two negative marks $x_1<x_{p+1}$, followed by
$x_{2p}=0$, and then $x_p>0$. To their right put the pairs
$(x_{p+j+1},x_{j+1})$ in order of decreasing $j$ from $p-2$ to $1$,
the left entry first in each pair. For instance, at $p=3$ the order is
\[
                 x_1<x_4<x_6=0<x_3<x_5<x_2 .
\]
The two negative marks map in reverse order to the rightmost
pair. Each positive pair moves one place to the left, ending at
$(0,x_p)$, and $x_p$ goes to $x_{p+1}$. Thus we have the
combinatorics of Definition~\ref{thur:def:comb}. The single zero
separates all itineraries.

\begin{theorem}[The rate for two long turns]\label{thur:th:turns}
\leancurrent{mapping/Universality/ThurstonTurnLimit,mapping/Universality/ThurstonTurnEigenvalue,mapping/Universality/ThurstonLongRoot,mapping/Universality/ThurstonRadius,mapping/Universality/ThurstonTwoTurns,mapping/Universality/ThurstonPairs}
Fix a real $\ell\ge2$. For each $p\ge3$ the combinatorics above\index[subject]{spectral radius!two long turns}
has a realization by $f_c$. For any choice of these realizations
let $\rho_p$ be the spectral radius of $D\sigma$ at the corresponding
normalized fixed point. Then
\[
 \rho_p\longrightarrow1,\qquad
 \rho_p^{\,p}\longrightarrow\frac1\ell,\qquad
 \rho_p^{\,2p}\longrightarrow\frac1{\ell^2}
 \qquad(p\to\infty).
\]
In particular $\rho_p<1$ for all sufficiently large $p$, and no
constant less than one bounds the spectral radii for all periodic
combinatorics.
\end{theorem}

We need only existence, which follows from
Corollary~\ref{thur:co:existence}. At the chosen realization write
$a_j=|x_{j+1}|$ and $b_j=|x_{p+j+1}|$ for the distances from zero
at the same time $j$ on the two turns, $0\le j<p$. We have
$b_j<a_j$. Let $\delta_j=a_j-b_j$ be the gap and put $z=a_{p-1}=x_p$.
At the last pair the gap is $z$. At the first pair it is $z^\ell$,
since $x_{p+1}=z^\ell+c$. For $j<p-1$ we have
\[
          a_{j+1}=a_j^\ell+c,\qquad b_{j+1}=b_j^\ell+c.
\]

We want to compare the two products of derivatives before the
last pair. Write $U_j$ and $V_j$ for their absolute values over
the first $j$ steps starting respectively at $x_1$ and $x_{p+1}$.
In particular $U_0=V_0=1$ and $U_p=|d_p|$. We shall see that the
distortion factor $E_p=\exp((\ell-1)z)$ tends to one.

\begin{lemma}[Distortion over one turn]\label{thur:le:turnPairs}
\leancurrent{mapping/Universality/ThurstonPairs,mapping/Universality/ThurstonPairBounds,mapping/Universality/ThurstonPairDistortion,mapping/Universality/ThurstonTurnWeight,mapping/Universality/ThurstonTurnLimit,mapping/Universality/ThurstonTurnError}
Under the hypotheses of Theorem~\ref{thur:th:turns}, for $0\le j<p$
we have
\[
 (21/10)^j\le V_j\le U_j\le E_p V_j,\qquad
                 V_j \delta_0\le \delta_j\le U_j \delta_0 .
\]
Moreover $2^{p-1}z^\ell\le z<2$ and
$\ell\le U_p\le\ell E_p$.
\end{lemma}
\begin{proof}
Put $A=-c$. Since $a_1=A^\ell-A>0$, we have $A>1$. If $A\ge2$,
then $a_1\ge A$ and hence $a_2\ge a_1$, contrary to the order.
Thus $A<2$, and $z^\ell=\delta_0<A$ gives $z<2$.

For $j<p-1$ we have $b_j^\ell\ge A$, so $b_j>1$. We need a
derivative a little larger than two on $[b_j,a_j]$. For $\ell\ge3$
we have it already. If $2\le\ell\le3$, then $a_1>b_1>1$ gives
$A^\ell>2$. Since $(5/4)^3<2$, this implies $A>5/4$.
Now $(21/20)^3<5/4$ gives $b_j>21/20$. In either case
\[
 \frac{21}{10}\le\ell b_j^{\ell-1}\le
       \frac{\delta_{j+1}}{\delta_j}\le\ell a_j^{\ell-1}.
\]
Multiply to get the bounds on $\delta_j$ and the lower bound on $V_j$.
In particular the gaps at least double. Therefore $2^{p-1}z^\ell\le z$
and $\sum_{i<j}\delta_i\le \delta_j\le z$. We obtain
\[
 0\le\log\frac{U_j}{V_j}
   =(\ell-1)\sum_{i<j}\log\frac{a_i}{b_i}
   \le(\ell-1)\sum_{i<j}\frac{\delta_i}{b_i}\le(\ell-1)z .
\]
Finally $V_{p-1}z^\ell\le z\le U_{p-1}z^\ell$. Multiplying
$U_{p-1}$ by the last derivative $\ell z^{\ell-1}$ gives both
bounds on $U_p$.
\end{proof}

The two products give the coefficients of the two blocks. Remove
the initial term in each and put
\[
 S_p(t)=\sum_{j=1}^{p-1}\frac{t^j}{U_j},\qquad
 T_p(t)=\sum_{j=1}^{p-1}\frac{t^j}{V_j}.
\]
We need the blocks to stay away from zero on a disk a little
larger than the unit disk.

\begin{lemma}[The two blocks]\label{thur:le:turnBlocks}
\leancurrent{mapping/Universality/ThurstonTurnWeight,mapping/Universality/ThurstonTurnSeries,mapping/Universality/ThurstonTurnError}
For the same realizations,
\[
 Q(t)=1-S_p(t)-\frac{t^p}{U_p}\big(1-T_p(t)\big).
\]
For $|t|\le41/40$ both sums have modulus at most $41/43$ and
\[
           |T_p(t)-S_p(t)|\le(41/43)(E_p-1).
\]
For real $t\ge0$ we have $0\le S_p(t)\le T_p(t)$.
\end{lemma}
\begin{proof}
Each turn starts with a negative derivative, followed by positive
ones up to the last pair. Thus $d_j=-U_j$ for $1\le j\le p$ and
$d_{p+j}=U_p V_j$ for $1\le j<p$. This gives the formula. By
Lemma~\ref{thur:le:turnPairs} the geometric series with ratio
$(41/40)/(21/10)=41/84$, starting at the first power, bounds
both sums. Its sum is $41/43$. For the difference use
\[
 0\le\frac1{V_j}-\frac1{U_j}=\frac{U_j/V_j-1}{U_j}
             \le\frac{E_p-1}{U_j}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thur:th:turns}]
By Lemma~\ref{thur:le:turnPairs}, $z\to0$, so $E_p\to1$ and
$U_p\to\ell$. By Lemma~\ref{thur:le:turnBlocks},
$1-S_p(1)\ge1-T_p(1)>0$. Since $U_p>1$, we have $Q(1)>0$.
Fix $1<t\le41/40$. As soon as $t^p\ge22\ell\exp(2(\ell-1))$,
\[
          Q(t)\le1-\frac{t^p}{U_p}\frac{2}{43}<0.
\]
The intervening zero lies below $\ell$. Its reciprocal is an
eigenvalue by Proposition~\ref{thur:pr:charpoly}. Thus for every
such $t$ we have $\rho_p>1/t$ for all sufficiently large $p$.

Take now any eigenvalue $\mu$ with $|\mu|\ge40/41$. Evaluating
$Q$ at $t=1/\mu$ gives
\[
    (U_p\mu^p-1)(1-S_p(t))=S_p(t)-T_p(t).
\]
Since $|1-S_p(t)|\ge2/43$, we obtain
\[
                 |U_p\mu^p-1|\le(41/2)(E_p-1).
\]
For large $p$ we may take an eigenvalue of largest modulus.
It follows that $U_p\rho_p^p\to1$. This gives the limits for one
and two turns, and $\rho_p<1$ eventually. The lower bound for
every $t$ above then gives $\rho_p\to1$.
\end{proof}

\subsection*{Keeping the base fixed}
In Theorem~\ref{thur:th:turns} the outer period tends to infinity.
What happens if we keep the outer combinatorics fixed and increase
the depth of tuning? In this regime we have no estimate making the
error in Lemma~\ref{thur:le:product} small. The prediction from
\eqref{thur:eq:factor} remains heuristic.
Table~\ref{thur:tab:tuning} lists
$\rho^{\,n}$ for the $m$-fold tuning of a combinatorics of period
$n_1$ by itself, which has period $n=n_1^m$, against the prediction
$\max\{1/\ell,\rho_1\}^{n_1}$, where $\rho_1$ is the spectral radius
at $m=1$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llllll@{}}
\toprule
signs of the base&$\ell$&$m=2$&$m=3$&largest period computed&prediction\\
\midrule
$-\,0$ (doubling)&$2$&$0.24232$&$0.25388$&$0.25284$ ($n=128$)&$0.25000$\\
&$4$&$0.05553$&$0.06653$&$0.06666$ ($n=128$)&$0.06250$\\
&$6$&$0.02317$&$0.03126$&$0.03235$ ($n=128$)&$0.02778$\\
$-+0$&$2$&$0.12202$&$0.12261$&$0.12257$ ($n=81$)&$0.12500$\\
&$4$&$0.01475$&$0.01543$&$0.01533$ ($n=81$)&$0.01562$\\
$-++\,0$&$2$&$0.06217$&$0.06218$&&$0.06250$\\
&$4$&$0.00386$&$0.00389$&&$0.00391$\\
$-+--\,0$&$2$&$0.06690$&$0.06691$&&$0.06703$\\
&$4$&$0.01552$&$0.01555$&&$0.01518$\\
\bottomrule
\end{tabular}
\caption{The spectral radius $\rho$ of the Thurston map at its fixed
point for tuned combinatorics, to the power of the period $n$.
Floating point, program
\href{\repositoryurl/blob/\repositorybranch/checks/thurston-map/thurston_real.py}{\texttt{thurston\_real.py}}. For the last base
$\rho_1>1/\ell$ at both orders, and the prediction is
$\rho_1^{\,5}$.}\label{thur:tab:tuning}
\end{table}

In these computations the spectral radius behaves like $\rho\approx\theta^{1/n}$ with a
number $\theta<1$ which depends on the base and on $\ell$: \emph{a
definite contraction for each turn around the cycle, not for each
iterate.} The number of iterations which the algorithm needs grows
like the period, which the program also shows. For period doubling
$\theta$ exceeds $\ell^{-2}$ by one percent at $\ell=2$, by seven
percent at $\ell=4$ and by sixteen percent at $\ell=6$. The
correction comes from the nonlinearity of the branches, and we expect
it to be a constant of the fixed point of renormalization.

\begin{remark}[What renormalization suggests]\label{thur:re:renorm}
The picture is the one of renormalization. One turn of the cycle of a
tuned combinatorics is one application of a renormalization operator
to the small configuration, and a rate per turn which is independent
of the depth $m$ is a finite form of the exponential convergence of
renormalization, Theorem~\ref{th:univ}. In the limit
$m\to\infty$ the configuration becomes the postcritical set of the
infinitely renormalizable map of the family, which is unique by Theorem~\ref{pu:pure}. On such infinite configurations the
derivative of the pullback map is again the centered pullback, now on
fields on a Cantor set, and Lemma~\ref{d:nonexp} still says that it does
not increase the dual size. What the finite dimensional argument of
Proposition~\ref{thur:pr:pointwise} loses there is the compactness of the
unit sphere, and with it the strict contraction. A rate must come
from the exponential dichotomy of Theorem~\ref{lin:dynamics}, which is where the
properties 2 and 3 of the norm are used. We have not carried this
out.
\end{remark}

\begin{remark}[An open question about one turn]\label{thur:qu:turn}
Fix $\ell\ge4$ and a finite set of periodic combinatorics. Is there
$\theta<1$ such that $\rho^{\,n}\le\theta$ for every combinatorics
obtained by successive tunings of combinatorics of this set, where $n$
is its period? Is there a corresponding statement for the distance
on $\Delta$, away from the fixed point?
\end{remark}

\section{Numerical checks for the real Thurston map}\label{thur:sec:numerics}\index[subject]{Thurston map, real!numerical checks}

The program \href{\repositoryurl/blob/\repositorybranch/checks/thurston-map/thurston_real.py}{\texttt{thurston\_real.py}} iterates
$\widetilde\sigma$ in double precision. Its output is in
\href{\repositoryurl/blob/\repositorybranch/checks/thurston-map/output.txt}{\texttt{output.txt}}. It enumerates the
combinatorics through their signs, keeping the words which are
admissible for the twisted lexicographic order. Nothing in this
section is a proof, and the program does not compute the norm $M$,
so it does not test Proposition~\ref{thur:pr:pointwise} itself.

\begin{itemize}[itemsep=2pt,topsep=3pt]
\item \emph{Periodic combinatorics of periods $3$ to $9$} (64 of
them) and \emph{preperiodic combinatorics with $3$ to $7$ points}
(48), at the orders $\ell=1.2$, $1.6$, $2$, $2.5$, $3$, $4$, $5.5$,
$10$. From three random initial configurations each, with gaps spread
over six decades, the iteration converged every time to the same
limit (differences below $10^{-13}$), the limit has the prescribed
order, and it is the critical orbit of $f_c$ with $c=x_1$.
\item \emph{The spectrum.} The spectral radius of the derivative on
$\R^n/\mathcal A_x$ was below one in all cases. The largest values were
$0.956$ and $0.967$ at $\ell=1.2$, $0.843$ and $0.881$ at $\ell=2$,
$0.713$ and $0.776$ at $\ell=4$, for the periodic and the preperiodic
lists respectively.
\item \emph{The identities} of Proposition~\ref{thur:pr:charpoly} and the
last formula of Corollary~\ref{thur:co:spectrum} hold to a relative error
below $10^{-8}$.
\item \emph{The invariant compact sets.} For the $57$ combinatorics
of these lists with period at most $8$ or with at most $6$ points, at
the orders $1.2$, $2$, $3$, $4$ and $10$, the inequality
$h(\sigma\xi)\ge\min\{h(\xi),\Phi(h(\xi))\}$ of the proof of
Proposition~\ref{thur:pr:compact} held along all orbits, and
$h(\xi_*)\ge h_0$ at the fixed points, with $h(\xi_*)/h_0$ between
$1.04$ and $6$ at $\ell=10$ and larger at the smaller orders. For
the data of Remark~\ref{thur:re:without} the relative gap between $x_3$
and $x_4$ falls below $10^{-9}$ in forty iterations.
\item \emph{Tuning.} Table~\ref{thur:tab:tuning}, also at $\ell=3$. For
period doubling at $\ell=2$ the fixed points are the superstable
parameters $-1$, $-1.3107$, $-1.3815$, $-1.3969$, $-1.4003,\dots$ of
the cascade.
\end{itemize}

The same behavior occurred at the tested orders below four other
than two, where the unconditional contraction theorem does not apply.
The periods are
kept below $130$, because the derivative has entries $1/f'(x_i)$
which are huge at deep levels, and beyond that size the eigenvalues
computed in double precision are not reliable.

\section{Results and open questions for the real Thurston map}\label{thur:sec:status}

\noindent
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{52mm}X@{}}
\toprule
\textsf{\small Statement}&\textsf{\small Status}\\
\midrule
The pullback map, its derivative and its transpose (Lemmas
\ref{thur:le:map}, \ref{thur:le:derivative})&Proved here, every real $\ell>1$.
Elementary.\\[3pt]
The Finsler norm is continuous and the distance has compact balls
(Lemmas \ref{thur:le:finsler}, \ref{thur:le:three})&Proved here for every norm
comparable with the area and invariant as in property 1.\\[3pt]
Strict contraction at each point, uniform on bounded sets; uniqueness
of the fixed point; convergence of every orbit; spectrum in the open
unit disc (Proposition \ref{thur:pr:pointwise}, Theorem
\ref{thur:th:contraction}, Corollaries \ref{thur:co:algorithm},
\ref{thur:co:spectrum})&Proved here from Lemma~\ref{d:nonexp}. Unconditional
for real $\ell\ge4$, by Theorem~\ref{d:Mseven}, and
for $\ell=2$ with the area. For $2<\ell<4$ conditional on a norm with
properties 1 and 4, strict inequality included.\\[3pt]
Invariant compact convex sets and existence of the fixed point
(Proposition \ref{thur:pr:compact}, Corollary \ref{thur:co:existence})&Proved
here, every real $\ell>1$. Elementary. With the contraction the fixed
point follows from the contraction principle, and at the other
orders from Brouwer's theorem. The existence statement is classical
(full families).\\[3pt]
A contraction without fixed point when condition (f) fails (Remark
\ref{thur:re:without})&Proved here for one example.\\[3pt]
The characteristic polynomial (Proposition \ref{thur:pr:charpoly})&Proved
here, every $\ell>1$. Known in the periodic case \cite{LSvS,BR}.\\[3pt]
No uniform constant on $\Delta$ (Propositions
\ref{thur:pr:notuniform} and~\ref{thur:pr:all})&Proved for $n\ge3$.
The first argument uses three points on one branch and
Theorems~\ref{p:zygdual} and~\ref{p:fulldual}. The cusp argument
uses the area asymptotic and affine invariance.\\[3pt]
Rate at the fixed point (Theorem~\ref{thur:th:turns})&For two long
turns the limit of $\rho_p^p$ is $1/\ell$ for every real $\ell\ge2$.
For successive tunings of a fixed base the evidence is numerical.
See Remark~\ref{thur:qu:turn}.\\[3pt]
The orders $1<\ell<4$, $\ell\ne2$&For periodic combinatorics the
uniqueness of $c$ is known \cite{ERP}. The contraction is open. The
program finds the same behaviour.\\[3pt]
Infinite combinatorics&Not treated. See Remark \ref{thur:re:renorm}.\\
\bottomrule
\end{tabularx}


\roadpart[The second application]{part:renorm}{Renormalization: hyperbolicity and universality}{
\stab{
\isym{R}{R}\isym{B}{B}\isym{M}{M}\isym{D}{\D}\isym{ell}{\ell}\isym{d}{d}%
$R,\ B$&Renormalization by first return and the bound on the successive periods.\\
$M,\ \D$&The norm of Part~\ref{part:analytic} and the margin of Part~\ref{part:sign}.\\
$\ell,\ d$&The critical order and the even integer $d=2\lceil\ell/2\rceil$.\\
}
In this part we study the renormalization operator $R$ on the
infinitely renormalizable unimodal maps with combinatorics bounded by
$B$, at every real critical order $\ell\ge4$. The main result is
Theorem~\ref{th:univ}. The renormalizations of two maps with the same
combinatorics approach each other exponentially fast. This is the
second application of the two tools, and the longest.

The tools enter as follows. The norm bounds the centered pullbacks
of a field through any number of folds, and the norm lost in a
reflection measures the asymmetry of a functional. From this we get
an exponential dichotomy for the derivative of a renormalization of
long period, with contraction away from finitely many functionals.
The starting condition decides what happens in the remaining
directions. It holds strictly at every deep renormalization, and the
sign which it gives shows that exactly one direction is expanded.

The argument has nine stages. Each begins with a page like this one.}{
\routegraph{A splitting}{The norm gives a dichotomy for a renormalization of long period, at each order between $\ell$ and $d$.}
{One direction}{At a deep renormalization the margin is positive. The sign it gives leaves one expanding direction.}
{Comparison}{Two maps with the same combinatorics approach a common tower. Transverse families cross the topological classes.}}

\begin{partintro}{Convergence of renormalization, the unstable direction and the topological classes}
\stab{
\isym{f}{f}\isym{phi}{\phi}\isym{R}{R}\isym{phi n f}{\phi_n(f)}\isym{B}{B}\isym{q n}{q_n}\isym{norm cdot s}{\norm{\cdot}_s}\isymdef{rho s}{\rho_s}\isym{C kappa}{\klass_\kappa}\isym{D}{\D}%
$f,\ \phi$&A map $f=\phi\circ Q_\ell$ normalized as in \eqref{dyn:normal} and its diffeomorphic part.\\
$R,\ \phi_n(f)$&Renormalization by first return and the diffeomorphic part of the $n$th renormalization.\\
$B,\ q_n$&A bound on the periods of the successive renormalizations and the product of the first $n$ periods.\\
$\norm{\cdot}_s,\ \rho_s$&The $C^s$ norm of a function on $J$ and the rate of convergence in this norm.\\
$\klass_\kappa$&The topological class of the maps whose renormalizations have the sequence of types $\kappa$.\\
$\D$&The margin of Part~\ref{part:sign}.\\
}
\section*{Convergence of the renormalizations}
Take a map $f$ with one critical point, of order $\ell$. Suppose that
an interval around the critical point comes back into itself after
$q$ steps. Enlarge it to unit size. The first return to it is again a
map with one critical point of order $\ell$, the renormalization
$Rf$, and it has a diffeomorphic part of its own (Figure~\ref{fig:return}).
Suppose that $f$ is infinitely renormalizable, with all step periods
at most $B$. We obtain a sequence of diffeomorphic parts $\phi_n(f)$.

Now take a second infinitely renormalizable map $g$ of the same critical
order and with the same combinatorics. At each level the intervals
of the two cycles lie in the same order on the line.
At the beginning the two sequences of diffeomorphic parts have no reason to be
close. \emph{Do they approach each other?} If they do, the geometry
at small scales forgets the map and remembers only the types.

For even integer orders this is the theory of Sullivan \cite{Su},
McMullen \cite{McM}, Lyubich \cite{Ly} and Avila and Lyubich
\cite{AL}, which works with holomorphic extensions of the renormalizations.
At an order which is not an even integer the folding map has no holomorphic
extension through the critical point. The two tools take the place
of the extension, and they give the answer at every real order from
four on.

\section*{A picture of the answer}
Think of the space of all diffeomorphic parts, and let renormalization act on
it (Figure~\ref{fig:introrenorm}). The maps with a given sequence of
types form a hypersurface, their topological class. Renormalization
takes a class to another class. Along a class it contracts, and two
maps of the same class approach each other. Across the classes it
expands, in exactly one direction. So a family of maps which is
transverse to the classes is stretched over them, and the parameters
with a given behaviour are spaced in a universal way.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
 \fill[haze] (-.3,-.2) rectangle (4.9,4.3);
 \draw[primary,domain=0:4.1,samples=40,variable=\y] plot({1.9+.22*sin(70*\y)},\y);
 \draw[slate,line width=.9pt,domain=0:4.1,samples=40,variable=\y] plot({2.55+.22*sin(70*\y+12)},\y);
 \draw[second] (.5,1.05)--(4.3,1.5);
 \node[dot] (f) at (1.695,3.55){};\node[dot] (g) at (2.008,2.15){};
 \node[left] at (1.63,3.55){$f$};\node[left] at (1.94,2.15){$g$};
 \node[sea,above] at (1.8,4.25){$\klass_\kappa$};
 \node[copper,anchor=west] at (3.25,1.1){a family};
 \draw[<->,slate] (1.98,.55)--(2.62,.55);
 \node[above,boxlabel] at (2.3,4.85){Before};
\end{scope}
\draw[move,thick] (5.25,2.05)--(6.75,2.05) node[midway,above=2pt]{$R$};
\begin{scope}[shift={(7.4,0)}]
 \fill[haze] (-.3,-.2) rectangle (6.4,4.3);
 \draw[primary,domain=0:4.1,samples=40,variable=\y] plot({1.3+.2*sin(60*\y+40)},\y);
 \draw[slate,line width=.9pt,domain=0:4.1,samples=40,variable=\y] plot({5+.2*sin(60*\y+65)},\y);
 \draw[second] (.2,1.25)--(6.1,1.75);
 \node[dot] at (1.188,2.9){};\node[dot] at (1.297,2.35){};
 \node[left] at (1.12,2.92){$Rf$};\node[left] at (1.23,2.33){$Rg$};
 \node[sea,above] at (1.3,4.25){$\klass_{\shift\kappa}$};
 \draw[<->,slate] (1.5,.55)--(5,.55);
 \node[txt] at (3.25,.28){one direction expands};
 \node[txt,anchor=west] at (1.65,2.62){closer than before};
 \node[above,boxlabel] at (3.05,4.85){After one renormalization};
\end{scope}
\end{tikzpicture}
\caption[Renormalization on the space of diffeomorphic parts]{A schematic
picture of the space of diffeomorphic parts. The curves are two topological
classes, which are hypersurfaces of codimension one. Renormalization
takes the class of the types $\kappa$ to the class of the shifted
sequence $\shift\kappa$. It brings two maps of the same class closer
together, it moves different classes apart, and it stretches a
transverse family.}
\label{fig:introrenorm}
\end{bookfigure}

\section*{The main results}
\begin{partresult}[Exponential universality, Theorem~\ref{th:univ}]
\resultlinks{A}\hypertarget{summary.marked}{}
Fix a real order $\ell\ge4$, a bound $B\ge2$ and an integer $s\ge3$.
There is a number $\rho_s<1$ with the following property. Let $f$ and
$g$ have $C^s$ diffeomorphic parts and be infinitely renormalizable with the same
sequence of types and with periods at most $B$. Then
\[
 \norm{\phi_n(f)-\phi_n(g)}_s\le C(f,g,s)\,\rho_s^{\,n}\qquad(n\ge0).
\]
\end{partresult}

\begin{partresult}[Analytic hyperbolicity, Theorem~\ref{th:omegaK}]
\resultlinks{K}\hypertarget{summary.smooth}{}\hypertarget{summary.analytic}{}
The union of all omega-limit sets at fixed order and period bound
is the omega-limit set of a single power map. Renormalization on it
is conjugate to the full two-sided shift. In analytic coordinates\index[subject]{symbolic coding}
the derivative is compact, with uniform contraction on a hyperplane
and expansion on a complementary line.
\end{partresult}

\begin{partresult}[The classes, Theorems~\ref{th:smoothclass}, \ref{th:connected} and~\ref{th:lamination}]
\resultlinks{F}
The maps with a given sequence of types form a connected $C^{1,1}$
hypersurface of codimension one in the space of diffeomorphic parts. It has
exactly two sides. Together the classes are the leaves of a
lamination.
\end{partresult}

In Theorems~\ref{th:univ}, \ref{th:globalstable}, \ref{th:qs} and~\ref{th:post}
both maps are infinitely renormalizable with combinatorics bounded by $B$.
Only Theorem~\ref{th:globalstable} allows the two sequences of types to differ.

\gtab[.34\linewidth]{Theorem}{Conclusion}{
\ref{th:univ}, \resulttitle{A}{exponential universality} & The factors of two maps with the same types approach each other at the rate $\rho_s^n$.\\[2pt]
\ref{th:unique}, \resultrow{B}{uniqueness of the tower} & Each two-sided sequence of types occurs on exactly one limit of renormalization.\\[2pt]
\ref{th:local}, \resultrow{C}{local class} & At a limit of renormalization the class is locally a Lipschitz graph of codimension one.\\[2pt]
\ref{th:smoothclass}, \resultrow{D}{regularity of a class} & The class of a map is a $C^{1,1}$ submanifold. Its tangent vectors are the variations whose linearized renormalizations stay bounded.\\[2pt]
\ref{th:connected}, \resultrow{E}{the two sides} & Each class is closed and path connected, and its complement has two components.\\[2pt]
\ref{th:lamination}, \resulttitle{F}{the family of classes} & The classes form a lamination. The tangent spaces are H\"older of exponent $1/2$ in the transverse direction.\\[2pt]
\ref{th:globalstable}, \resultrow{G}{global stable sets} & Two maps are asymptotic under renormalization exactly when their sequences of types agree from some level on.\\[2pt]
\ref{th:qs}, \resultrow{H}{quasisymmetry} & If all cycles of both maps repel, the conjugacy is quasisymmetric. Its constant tends to one exponentially under renormalization.\\[2pt]
\ref{th:post}, \resultrow{I}{the postcritical set} & On the closure of the critical orbit the conjugacy is differentiable, of class $C^{1+\zeta}$ in the sense of Whitney.\\[2pt]
\ref{th:cascade}, \resultrow{J}{parameter universality} & In a transverse family the period-doubling parameters converge like $\delta^{-n}$, where $\delta$ is the expanding eigenvalue.\\[2pt]
\ref{th:omegaK}, \resulttitle{K}{hyperbolicity} & The full shift acts on the set of limit maps. This set is hyperbolic in analytic coordinates.\\[2pt]
}

Theorem~\ref{th:pure} gives a further application. The normalized
power family crosses each class of Theorem~\ref{th:smoothclass}
once and transversely.

\section*{Where the two tools enter}
The norm comes first. A renormalization of long period contains many folding maps, and the
norm of a test does not increase along them. So the losses of the
individual steps add up to at most the norm we started with, and
most steps lose almost nothing. By the reflection estimate of
Chapter~\ref{ch:reflection} a step with a small loss sees a test
which is nearly symmetric. Reading this at every scale of the
renormalization, we exclude a functional which the renormalizations never contract.
This gives the splitting of Theorem~\ref{lin:dynamics}, with
contraction away from finitely many directions.

The sign decides what happens in these directions. Every
sufficiently deep renormalization satisfies the starting condition of
Part~\ref{part:sign} (Theorem~\ref{tr:entry}). Then the variation
which raises the critical value grows like the period
(Corollary~\ref{sl:expand}), and a transverse family crosses every
class (Chapter~\ref{ch:crossing}). The norm returns once more, to
show that no second direction expands. Apart from one constraint at
the critical value, a variation is the infinitesimal effect of a
change of coordinates (Theorem~\ref{rk:one}).

\section*{How to read this part}
The part has nine stages, and each begins with a page like that of a
part.

\gtab{Stage}{What it does}{
Combinatorics, real bounds and towers, Chapters~\ref{ch:words}--\ref{ch:towers} & Real bounds and the compact space of marked towers, the limits of renormalization.\\[2pt]
The derivative of renormalization and its exponential dichotomy, Chapters~\ref{ch:variation}--\ref{ch:read} & The derivative of a renormalization and its dichotomy. This is where the norm is used.\\[2pt]
Continuation of towers in the critical order, Chapters~\ref{ch:persistence}--\ref{ch:tail} & A tower is followed when the order moves from $\ell$ to the even integer $d$.\\[2pt]
Complex bounds and the starting condition at deep levels, Chapters~\ref{ch:strict}--\ref{ch:parameter} & Every deep renormalization satisfies the starting condition.\\[2pt]
Transversality to the topological classes, Chapters~\ref{ch:exterior}--\ref{ch:crossing} & The sign gives the growth of a slope and the crossing of a class by a family, and with it Theorem~\ref{th:local}.\\[2pt]
The unstable direction and the local stable sets, Chapters~\ref{ch:rank}--\ref{ch:compare} & The expanding space is a line. Local stable sets.\\[2pt]
Convergence of renormalization for arbitrary bounded combinatorics, Chapters~\ref{ch:finite}--\ref{ch:closing} & Theorems~\ref{th:univ}, \ref{th:unique} and~\ref{th:omegaK}.\\[2pt]
Topological classes as Banach manifolds and the stable lamination, Chapters~\ref{ch:smoothclass}--\ref{ch:stablefuture} & Theorems~\ref{th:smoothclass} to~\ref{th:globalstable}.\\[2pt]
Universality in phase and parameter space, Chapters~\ref{ch:phase}--\ref{ch:otherwindows} & Theorems~\ref{th:qs}, \ref{th:post}, \ref{th:cascade} and~\ref{th:pure}.\\
}

To see how the two tools work together, read the second, fifth and
sixth stages, taking the towers of the first stage for granted.
\end{partintro}

\roadstage{part:real}{Combinatorics, real bounds and towers}{
\stab{
\isym{q}{q}\isym{a}{a}\isymdef{f q}{f^q}\isymdef{Rf}{Rf}%
$q,\ a$&The least restrictive period and the endpoint fixed by the renormalization of that period.\\
$f^q,\ Rf$&The iterate in the old coordinate and its expression in the new coordinate.\\
}
A renormalization has to remember more than its period. Even for period two,
the affine change of scale can reverse orientation. When we invert
the renormalization, the interval on which we need the inverse can be strictly
larger than the actual image.

We start with the renormalization of one interval. Then we follow the critical
orbit for all time and recover the marked intervals from its order.
Finally we let the depth tend to infinity, retaining both the past
and the future of the chosen observation.}{
\routegraph{Time order}{A critical sign tells us whether to reverse the order on pulling back a comparison.}
{Lengths}{One gap in every parent makes the sum of the lengths shrink.}
{Shapes}{In a long composition the smooth pieces can be deleted. The power pieces retain the geometry.}}


\chapter{Combinatorics of infinitely renormalizable maps}\label{ch:words}
\chaptermark{Combinatorics}
\stab{
\isym{f}{f}\isym{q}{q}\isym{a}{a}\isym{r}{r}\isym{I j}{I_j}\isym{Theta B}{\Theta_B}\isym{q n}{q_n}\isym{a n}{a_n}\isymdef{I n j}{I_{n,j}}\isym{D}{D}\isymdef{omega j}{\omega_j}\isym{epsilon i}{\epsilon_i}\isymdef{chi i}{\chi_i}\isymdef{p c}{p_c}%
$f,\ q,\ a$&The map, a prime period in the sense of Definition~\ref{def:mark} and its signed endpoint.\\
$r,\ I_j$&The positive radius $|a|$ and the full interval with time label $j$.\\
$\Theta_B$&All prime orders of the labels with period at most $B$.\\
$q_n,\ a_n,\ I_{n,j}$&The product of the first $n$ return periods, the signed endpoint and the interval of time label $j$ in the original coordinate. We start with $q_0=a_0=1$.\\
$D$&A bound on the derivative during one turn, with lengths measured relative to the intervals visited.\\

$\omega_j,\ \epsilon_i,\ \chi_i$&The side of $f^j(0)$, the side of label $i$ and the product of the sides of the preceding noncentral labels. Left is negative.\\
$p_c$&The pure power $x\mapsto c+(1-c)Q(x)$. The subscript is the critical value.\\
}
\index[subject]{combinatorics}\index[subject]{itinerary}%
In this chapter we record, for each orbit, only the side of zero
which it visits, and we show what this itinerary determines. Suppose
two orbit points lie to the left. We know which is further to the
left as soon as we can compare their images, and one step reverses
the comparison. To repeat this rule we first have to show that the
process stops. We also have to recover
an interval, including the part missed by the critical branch in
Figure~\ref{fig:return}.

\section{From a restrictive interval to a cycle of intervals}\index[subject]{restrictive interval!cycle of intervals}

Which periodic points do we have to control? The general results
of de Melo and van Strien \cite[Chapter~IV, Theorems A and B]{dMvS}
give one route to the answer. Here we only have to follow the
endpoints of the successive restrictive intervals. Before asking
whether they repel, let us see how far one turn of a cycle can
stretch a subinterval. We measure lengths in units of the interval
we are visiting. Throughout this section we allow the successive
step periods to be unbounded.

\begin{lemma}[One turn of a full cycle]\label{real:oneturn}
\lean{mapping/Universality/CycleSpace,mapping/Universality/ShortestSpace,mapping/Universality/CycleDerivative,mapping/Universality/UnboundedCentral,mapping/Universality/OneTurnEstimate}
Let $f$ satisfy \eqref{dyn:normal}. Suppose we have full cycles in
the original coordinate, with periodic endpoints $a_n$ and periods
$q_n$, starting with $I_{0,0}=I$ and $q_0=1$. Suppose $q_{n+1}$ is
a proper multiple of $q_n$ and $|a_{n+1}|<|a_n|$. We do not assume
repulsion. Write $I_{n,j}$ for the interval with time label $j$ at
depth $n$, reading the label modulo $q_n$. There is a constant
$D\ge1$ such that at every sufficiently large depth
\[
 |(f^m)'(x)|\,|I_{n,j}|\le D\,|I_{n,j+m}|
 \qquad (0\le j<q_n,\quad 0\le m\le q_n,\quad x\in I_{n,j}).
\]
\end{lemma}
\begin{proof}
At the initial level take $a_0=1$. Each interval of a finer cycle lies strictly
inside the interval with the same time label in the coarser cycle.
They both contain the corresponding iterate of zero. Every endpoint
of a coarser interval maps to an endpoint of its successor. For
the central interval this follows by pulling its periodic endpoint
back along the lateral branches and using evenness. If the finer
interval met a coarser endpoint, completing the finer turn would
put a coarser central endpoint in the strictly smaller central
interval. Thus from depth one on we work in a fixed compact subset
of $(-1,1)$.

Fix a depth and omit $n$ from $I_{n,j}$ and $q_n$. For an interval
$K$ write $K[d]$ for the closed interval obtained by adding $d|K|$
at each end. Suppose for the moment that $A_m=I_{j+m}[d]$ lies
in $(-1,1)$ and meets at most three intervals of the cycle, where
$d>0$. Going backwards, let $A_i$ be the component of
$f^{-1}(A_{i+1})$ containing $I_{j+i}$. Each $A_i$ lies in $(-1,1)$
since $f(\pm1)=1$, and its endpoints map to endpoints of $A_{i+1}$.
Each meets at most three intervals of the cycle. Their distinct
labels remain distinct on advancing to time $m$.

How many times can we cover a point with $A_0,\ldots,A_{m-1}$?
Mark in each $A_i$ the left endpoint of $I_{j+i}$. These marks
are distinct since $m\le q$. Among the intervals covering the
point, take the one whose mark is farthest to the left of it,
if there is one. This interval contains all the intervening marks,
so there are at most three on that side. The same count on the
right gives multiplicity at most six. In particular
\[
                 \sum_{i=0}^{m-1}|A_i|\le12.
\]
There are at most six steps with $0\in A_i$ and at most seven
stretches of regular branches between and around them.

Consider one such stretch, or a single step through zero. Write
$g$ for its composition, $A$ and $A'$ for the first and last
pullback intervals, and $U\subset A$, $V\subset A'$ for the
corresponding intervals of the cycle. We have $g(U)\subset V$.
Given $V[d]\subset A'$ we will find $e>0$ and $C_d\ge1$, depending
only on $d$ and $f$, such that
\[
 U[e]\subset A,\qquad g(U[e])\subset V[d],\qquad
 \sup_{U[e]}|g'|\le C_d\,\frac{|V|}{|U|}.
\]

On a regular stretch $g$ maps $A$ diffeomorphically onto $A'$.
For distinct $x,y\in A$ we have
\[
 |g'(x)g'(y)|\le C\left|\frac{g(y)-g(x)}{y-x}\right|^2,
 \qquad C=\exp(24L),
\]
where $L$ is a Lipschitz constant of $\log\phi'\circ Q$ on $I$.
To see this, the inequality with constant one holds on either
branch of $Q$. More generally, for a branch $h$ with nonpositive
Schwarzian, $|h'|^{-1/2}$ is convex by \eqref{real:convexity}.
Bound it above by its chord and integrate the inverse square.
The average of $|h'|$ is at least the geometric mean of the two
endpoint derivatives in absolute value. For the diffeomorphic part $\phi$ on
$Q(A_i)$, the mean value theorem bounds the cost by
$\exp(2L|A_i|)$. Multiply along the stretch. The intermediate
secant slopes cancel, and the sum of lengths gives the stated $C$.

Take $g(x),g(y)\in V[d/2]$. Keeping $x$ fixed, divide the estimate
by $|g(y)-g(x)|^2$ and integrate in the second variable from $y$
to the endpoint $t$ of $A$ away from $x$. We obtain
\[
 |g'(x)|\left(\frac1{|g(y)-g(x)|}-\frac1{|g(t)-g(x)|}\right)
 \le C\left(\frac1{|y-x|}-\frac1{|t-x|}\right).
\]
Since $|g(t)-g(y)|\ge d|V|/2$, this bounds $|g'(x)|$ by
$C(1+2(1+d)/d)$ times the absolute secant slope. Choose as $y$
the farther endpoint of $U$. Then $|x-y|\ge |U|/2$, giving the
desired derivative bound throughout $g^{-1}(V[d/2])$.

For a single step with $0\in A$, put $R=\max_{z\in U}|z|$.
On the quarter of $U$ next to a farthest endpoint we have
$|z|\ge R/2$, since $|U|\le2R$. Consequently
\[
 |V|\ge \min_J\phi'\,\ell(R/2)^{\ell-1}|U|/4,\qquad
 \sup_{U[1]\cap A}|f'|\le \max_J\phi'\,\ell(3R)^{\ell-1}.
\]
This gives the same form of derivative bound. In either case,
to leave $V[d/2]$ from $V$ the image must travel at least
$d|V|/2$. The endpoints of $A$ map to the boundary of $A'$.
The mean value theorem therefore gives the three claims with
$e=\min\{1,d/(4C_d)\}$.

Apply this argument backwards over at most thirteen pieces.
The available relative space stays bounded below by a positive
number depending only on $d$ and $f$. In the derivative estimate
the intermediate lengths cancel. This proves the assertion for
any terminal interval having the space we assumed.

Finally take a shortest interval of the cycle. Its length is at
most $2/q$, so for large $q$ we can enlarge it with $d=1/2$
inside $(-1,1)$. It meets at most one other interval on either
side, since the added length cannot cover a whole neighbor.
Pull back to each label in less than one turn. The space just
obtained there lies in $A_0$, hence still meets at most three
intervals. We may now use any label as the terminal one and
apply the argument once more, this time for up to a full turn.
\end{proof}

\begin{proposition}[Completion of a cycle]\label{real:usual}
\lean{mapping/Universality/CentralAvoidance,mapping/Universality/CentralRadius,mapping/Universality/SymmetricRestriction,mapping/Universality/GreatestRadius,mapping/Universality/ReturnContact,mapping/Universality/MaximalEndpoint,mapping/Universality/ChooseSide,mapping/Universality/ReturningInterval,mapping/Universality/LateralChain,mapping/Universality/FullLateralCycle,mapping/Universality/CycleRadii,mapping/Universality/RescaledBranch,mapping/Universality/RadiusTransfer,mapping/Universality/RestrictivePeriods,mapping/Universality/OriginalTower,mapping/Universality/MarkedPeriodBound,mapping/Universality/UniqueEndpoint,mapping/Universality/NormalizedLevels,mapping/Universality/StepCompletion,mapping/Universality/CompleteRestrictive,mapping/Universality/UnboundedCentral,mapping/Universality/OneTurnGap,mapping/Universality/TowerMesh,mapping/Universality/MeshRecurrence,mapping/Universality/UpperSchwarzian,mapping/Universality/ReturnPole,mapping/Universality/TurnSquares,mapping/Universality/DeepReturns,mapping/Universality/UnrestrictedTower,examples/ReadUnrestrictedTower}
Suppose the successive least restrictive periods exist indefinitely
in the sense of Definition~\ref{def:mark}. At each step the maximal
symmetric interval has an endpoint $a$ with $f^q(a)=a$ and admits
full lateral branches. At all sufficiently deep steps its endpoint
is repelling. If all cycles are repelling, the least steps and
endpoints of the two conventions agree from the start.
\end{proposition}
\begin{proof}
We give the details, since the inverse at the left endpoint
uses the full lateral intervals. First, a restrictive interval
containing zero can be made symmetric using the larger modulus
of its endpoints. Its first image does not change. A lateral
image meeting the interior of the part added would have its
next image overlapping the first image in its interior, by
evenness. This is impossible, also if the next image is back
in the central interval. At any fixed period, a limit of an
increasing sequence of admissible radii is admissible. Inclusion
of the returning image and the inequalities between consecutive
images are closed conditions on the endpoints by continuity.
The limiting radius cannot be one since then even the first image
would meet the central interior. This proves maximality.

We will need just one consequence of indefinite renormalization
before constructing the branches. The orbit of zero has no
repetitions. The successive restrictive intervals give arbitrarily
large restrictive periods in the original coordinate. To see
this, lift a restrictive interval of a return to its central
interval. Images with different residues lie in different
intervals of the old cycle. For a fixed residue the disjointness
at return times persists under the intervening iterates, since
an overlap of interiors would give an overlap on completing the
turn. Every nondegenerate interval has a nondegenerate image by
strict increase in the absolute value. Now if times $i<j$ gave
the same critical image, time $j+(j-i)$ would give it again.
Taking a longer restrictive period would put one point in three
nondegenerate intervals with disjoint interiors, which is impossible.
This also applies at every successive renormalization.

At a maximal symmetric interval $[-r,r]$ of period $q$ we have
$f^q(r)=a$ with $|a|=r$. To see this, no earlier image of zero
can be on the boundary. From $f^i(0)=\pm r$, $0<i<q$, it
would follow that $f^q(0)=f^{q-i}(r)$ is on the boundary as
well. Indeed this point belongs both to the central interval and
to its image at time $q-i$. Its next image would then equal
$f^{i+1}(0)$ by evenness, contradicting distinctness.
If an earlier image
of the central interval touches its boundary, the contact
must therefore come from $r$ or $-r$. But $f^i(r)=\pm r$
implies that $f^q(r)=f^{q-i}(r)$ is on the boundary.
Without a contact, if the returning image of $r$ were interior
we could increase $r$ a little. In fact $f^q(0)$ stays fixed,
and as long as the lateral images avoid the central interior
they cannot overlap one another in their interiors. Applying
the remaining iterates of the later image to an overlap would
give an earlier return. This proves the endpoint assertion.
In particular $f^q(a)=a$, and division by $a$ is precisely
the normalization in the minimum convention.

Invert the $q-1$ lateral steps over the entire central interval.
We proceed backwards, using at time $j$ the side of $f^j(0)$.
At every stage the target interval contains the actual image of
the original central interval, of positive length. If the target
reaches the critical value, applying the already constructed
remaining branches puts $f^i(0)$ in the central interval for some
$0<i<q$. This was just excluded, including at its endpoints.
If the target reaches $1$, the fixed point $1$ belongs to
the central interval, also impossible. Hence the entire target
is in $(c,1)$ and the indicated inverse is a diffeomorphism. The full lateral intervals
so obtained are disjoint in their interiors from the central
interval, since a point of its interior there would return
too soon. The same overlap argument proves disjointness from
one another. This construction applies also to each successive
renormalization.

For clarity, the renormalization at each step still satisfies
\eqref{dyn:normal}. Its increasing diffeomorphic part follows from
Lemma~\ref{dyn:factor} and the sign of the endpoint. The value
at zero cannot be $-1$ or $0$, since either value would give
a repetition. If it were positive, the orbit of zero would
increase strictly from its first image onwards. That image is
already outside the interior of the next restrictive interval,
so the orbit could never return to it.

Put the cycles back in the original coordinate. In the central
parent we just scale the full intervals of the next step by
$a_n$. In every lateral parent $I_{n,j}$ we pull this list back
by the diffeomorphism $f^{q_n-j}$ onto $I_{n,0}$. These give the
full cycle of period $q_{n+1}$. On leaving the central parent,
the inclusion for its central child and the equalities for the
others follow by composing with the remaining lateral branches,
which are one-to-one. This construction uses only periodicity
of the marked endpoints.

Let us see what Lemma~\ref{real:oneturn} gives for
$f_n(x)=f^{q_n}(a_nx)/a_n$. At every sufficiently large depth
its Lipschitz constant is at most $D$. Write
$r_n=|a_{n+1}/a_n|$ for the radius of the next restrictive
interval in this coordinate. Its first image lies on the
negative side, since it contains $f_n(0)<0$ and misses the
central interior. As $f_n(1)=1$, we have
\[
             1\le D(1-r_n).
\]
Take any child of $I_{n,j}$ and follow its parent just to
$I_{n,0}$, using zero steps if $j=0$. The child goes into one
child there. If this is the central child, either end of
$I_{n,0}$ is at distance at least $|a_n|/D$ from it. Otherwise
choose the end on the opposite side of zero. The parent maps
onto $I_{n,0}$ with derivative bounded in absolute value by
$2D|a_n|/|I_{n,j}|$. Thus at one end of the parent the child
leaves a length of at least $|I_{n,j}|/(2D^2)$. It follows that
the largest length $\max_j |I_{n,j}|$ tends to zero geometrically.
In particular zero is recurrent for $f$ and for each $f_n$, by
taking the returns to the deeper central intervals.

We can now check repulsion. Formula~\eqref{real:xf} gives a
constant $M\ge0$ with $\Sch f(t)\le M-1/t^2$ for $0<|t|<1$,
since $\ell\ge2$ and $\Sch\phi$ is bounded. For $0<|x|<1$ the
lateral iterates avoid zero. Keeping the negative term of the
first step in \eqref{real:schwarz} gives
\begin{align*}
 \Sch f_n(x)
 &\le -\frac1{x^2}
       +M\sum_{i=0}^{q_n-1}\bigl(a_n(f^i)'(a_nx)\bigr)^2\\
 &\le -1+\frac{MD^2}{4}\sum_{i=0}^{q_n-1}|I_{n,i}|^2
 \le -1+\frac{MD^2}{2}\max_i |I_{n,i}|.
\end{align*}
Here we used Lemma~\ref{real:oneturn} from the central interval
of length $2|a_n|$, then disjointness of interiors. The last
bound is strictly negative for all large $n$. The basin argument
in Lemma~\ref{real:singer} uses only this sign, recurrence and
nonperiodicity to give repulsion of all interior cycles of $f_n$.
In particular the next marked endpoint repels. Rescaling preserves
its multiplier, and a multiplier at a multiple of the least period
is the corresponding power of the least-period multiplier.

A full cycle gives a restrictive interval, so the least restrictive
period is also the least full period as soon as the mark repels.
If all cycles of $f$ repel, this holds from the start. In that case
two distinct radii of the same period with periodic endpoints would
give two repelling fixed points of the increasing signed return
between them. The sign is the same since the lateral sides are
determined by the critical orbit. The return minus the identity
is positive just to the right of the smaller fixed point and
negative just to the left of the larger one. Its first intervening
zero has derivative at most zero, contradicting repulsion.

\end{proof}

\section{Combinatorial types and orientation}\label{real:types}\index[subject]{unimodal permutation}\index[subject]{combinatorics!orientation}
At a step of period $q$ the type is the left-to-right order of
the time labels $0,\ldots,q-1$ of the intervals. Label $0$ is
central, $1$ is leftmost, and addition of one modulo $q$ reverses
order on the left of $0$ and preserves it on the right. We call such an order \dfn[prime type]{prime} if there is no divisor $e$ of $q$ with
$1<e<q$ for which the residues modulo $e$ are consecutive blocks
in this order. Write $\Theta_B$ for the finite set of prime orders
of periods $2\le q\le B$.

\subsection{The four times that decide divisibility}

Before constructing a map from the labels, let us ask how
much of its geometry could be recovered from the order of a
single orbit. We can put aside expansion, smoothness and even
the choice of a symmetric interval. In the next few arguments
we only use a continuous map $f:I\to I$ satisfying
\begin{equation}\label{real:increasingabs}
           |x|<|y|\quad\Longrightarrow\quad f(x)<f(y).
\end{equation}
Write $f^i(0)$ even when $i=0$. We say that the
\emph{residues modulo $p$ are ordered} when, for $i,j$ in
distinct classes, the sign of $f^i(0)-f^j(0)$ depends only
on those classes. Thus we ask about all nonnegative times,
including those far beyond the first $p$ visits.

\begin{lemma}[Four comparisons]\label{real:rectangle}
\lean{mapping/Universality/PrimeBlocks}
Suppose the critical images, starting with zero, are distinct.
If the residues are ordered modulo $p$ and modulo $q$,
where $p,q>0$, then $p\mid q$ or $q\mid p$.
\end{lemma}
\begin{proof}
Otherwise compare times $0$ and $p+q$. Modulo $p$ we may
replace the first by $p$ and the second by $q$. Modulo $q$
we may replace the first by $q$ and the second by $p$.
This gives opposite signs for the same difference.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \u/\labeltext in {0/{Compare rows modulo $p$},7.15/{Compare columns modulo $q$}}{
 \begin{scope}[xshift=\u cm]
 \node[boxlabel] at (2.82,3.58) {\labeltext};
 \ifdim\u pt=0pt
  \foreach \v in {0,1.62}
   \draw[draw=sea!68,fill=sea!6,rounded corners=3pt]
    (.06,.35+\v) rectangle (5.58,1.63+\v);
  \draw[orbit,shorten >=16pt,shorten <=8pt] (1.10,2.61)--(4.52,.99);
  \draw[move,shorten >=9pt,shorten <=9pt] (4.52,2.61)--(1.10,.99);
 \else
  \foreach \v in {0,3.42}
   \draw[draw=copper!75,fill=copper!7,rounded corners=3pt]
    (.06+\v,.35) rectangle (2.16+\v,3.25);
  \draw[orbit,shorten >=16pt,shorten <=8pt] (1.10,2.61)--(4.52,.99);
  \draw[move,shorten >=9pt,shorten <=9pt] (1.10,.99)--(4.52,2.61);
 \fi
 \foreach \x/\y/\t in {1.10/2.61/0,4.52/2.61/p,1.10/.99/q,4.52/.99/{p+q}}
  \node[fill=white,rounded corners=2pt,inner sep=3.3pt] at (\x,\y){$\t$};
 \end{scope}}
\end{tikzpicture}
\caption[The two comparisons at four times]{The shaded groups
are residue classes. The positions in the diagram are labels,
with no assumption on their spatial order. The two arrows in
each panel would have to give the same comparison. The green
arrow stays fixed and the other arrow reverses.}
\label{fig:residuefour}
\end{bookfigure}

\begin{lemma}[A closed interval from each residue]\label{real:residuehull}
\lean{mapping/Universality/IntervalResidues,mapping/Universality/ResidueHull,mapping/Universality/RestrictiveTime,mapping/Universality/BandImages}
Suppose \eqref{real:increasingabs} holds and the critical
images are distinct. A restrictive interval of period $p>1$
gives ordered residues modulo $p$. Conversely, assume these
residues are ordered and the visits at multiples of $p$ take
both signs. The closed interval hull of the central visits is
restrictive of period $p$. It is contained in every restrictive
interval of that period.
\end{lemma}
\begin{proof}
Take a restrictive interval. Its $i$th image contains every
visit at times congruent to $i$ modulo $p$, for $0\le i<p$.
Each image is an interval containing at least two different
visits. Two such intervals with disjoint interiors have a
weak order. Any two of our visits in the different intervals
are distinct, so their comparison is strict. Closedness
also gives the last assertion for the central interval.

Conversely, write $H_i$ for the closed interval with endpoints
the infimum and supremum of
\[
             \{f^j(0): j\ge0,\ j\equiv i\bmod p\}.
\]
These intervals are nondegenerate. If one residue lies to the
left of another, the supremum of its visits is at most the
infimum for the other. This proves disjointness of interiors.
By the two signs, $0$ is interior to $H_0$. The nonempty
interior of $H_1$ shows that $H_0$ is proper.

Both ends of $H_i$ are limits of visits. By continuity their
images are in $H_{i+1}$, where the subscript is taken modulo
$p$. On either side of zero the map is monotone. The only
possible interior extremum is at zero, and the interval in
which we have to check it is $H_0$. Its image $f(0)$
belongs to $H_1$. Thus $f(H_i)\subset H_{i+1}$ for every
$i$. In particular $f^i(H_0)\subset H_i$ for $0\le i\le p$.
\end{proof}

\begin{remark}[The role of a boundary point]\label{real:threeimages}
For a map with unbounded restrictive periods, distinctness of
the critical images follows already from \eqref{real:increasingabs}.
Every nondegenerate interval has a nondegenerate image, since
it contains two points with different absolute values. A point
can lie in at most two intervals of a finite collection with
pairwise disjoint interiors and positive lengths. Otherwise
two of them would extend from the point in the same direction.
If times $i<j$ gave the same critical image, the image at
$j+(j-i)$ would be the same again. Taking a restrictive period
larger than this last time gives three such intervals.
\end{remark}

\subsection{Which way does the return turn?}

How can we check the two signs required in
Lemma~\ref{real:residuehull} before finding an interval?
Take a much larger ordered partition and compare just
two of its visits. The calculation will also tell us how
to normalize the order of the returning orbit.

\begin{lemma}[A comparison at a later period]\label{real:laterperiod}
\lean{mapping/Universality/SignAtReturn,mapping/Universality/LongOrders}
Suppose \eqref{real:increasingabs} holds, the critical
images are distinct and there are ordered residues for
arbitrarily large periods. For every $p\ge1$ with ordered
residues we have
\begin{equation}\label{real:physicalorientation}
                    -\omega_p=\prod_{i=1}^{p-1}\omega_i .
\end{equation}
Here $\omega_i=\sgn f^i(0)$ for $i>0$. Both signs occur
arbitrarily late at multiples of $p$.
\end{lemma}
\begin{proof}
Choose a period $q>2p$ with ordered residues. By
Lemma~\ref{real:rectangle}, $p$ divides $q$. For each positive
multiple $t$ of $p$,
\begin{equation}\label{real:pblock}
 \sgn\big(f^{t+p}(0)-f^p(0)\big)
                  =\prod_{i=1}^{p-1}\omega_i.
\end{equation}
At time one we compare the image of $f^t(0)\ne0$ with the
minimum $f(0)$. At times $i=1,\ldots,p-1$ our two visits
belong to the same noncentral residue. They are on the same
side of zero, so the next step multiplies the comparison by
$\omega_i$. This proves \eqref{real:pblock}. Take $t=q-p$.
For the comparison with time $p$ we may replace $q$ by
zero, proving \eqref{real:physicalorientation}.

If all positive multiples of $p$ had sign $\omega_p$,
compare times $q-p$ and $p$. By \eqref{real:pblock} with
$t=q-2p$ their difference has sign $-\omega_p$. Advancing
both times by $p$ multiplies this by
\[
                      \omega_p\prod_{i=1}^{p-1}\omega_i=-1.
\]
At the first step both points have sign $\omega_p$. At each
of the remaining steps they occupy the same lateral residue.
Thus the comparison of $q$ with $2p$ has sign $\omega_p$.
Modulo $q$ this is the comparison of zero with $2p$, of sign
$-\omega_{2p}=-\omega_p$. We have a contradiction. To get both
signs beyond any prescribed time, apply the argument to a larger
ordered period beyond that time. It is again a multiple of $p$.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\node[boxlabel] at (1.75,3.18){Before the return};
\node[boxlabel] at (8.22,3.18){After $p$ steps};
\foreach \y/\s/\t in {2.25/{q-p}/q,.92/p/{2p}}{
 \node[mathbox,minimum width=1.76cm] (a) at (1.75,\y){$\s$};
 \node[mathbox,minimum width=1.76cm] (b) at (8.22,\y){$\t$};
 \draw[orbit] (a)--node[above,txt]{$+p$}(b);}
\draw[move] (2.91,2.23)--node[right,txt]{$-\omega_p$}(2.91,.94);
\draw[move] (9.39,2.23)--node[right,txt]{$\omega_p$}(9.39,.94);
\draw[guide] (9.16,2.25)--(11.40,2.25);
\node[mathbox,fill=paper,minimum width=1.02cm] at (12.09,2.25){$0$};
\node[txt] at (11.89,2.83){modulo $q$};
\draw[minor,->] (12.09,1.87)--(12.09,.92)--(9.95,.92);
\node[txt,below] at (11.18,.82){$-\omega_{2p}$};
\end{tikzpicture}
\caption[Two readings of the same comparison]{The boxes
contain times. Read the sign of the position in the top row
minus the position below it. If the three visits at $p,2p,q-p$
had the same sign, moving across the diagram would give
$\omega_p$ and reduction modulo $q$ would give $-\omega_p$.}
\label{fig:twosignreturn}
\end{bookfigure}

\begin{proposition}[Periods detected by the word]\label{real:wordperiods}
\lean{mapping/Universality/PersistentOrder,mapping/Universality/UnboundedPeriods,mapping/Universality/LeastStep}
Suppose $f$ satisfies \eqref{real:increasingabs} and has\index[subject]{itinerary!detection of periods}
unbounded restrictive periods. Then its signs determine the
order of all the critical images and all the restrictive
periods among maps satisfying \eqref{real:increasingabs}.
The smallest restrictive period has a prime order of labels.
\end{proposition}
\begin{proof}
We have ordered residues for every restrictive period by
Remark~\ref{real:threeimages} and Lemma~\ref{real:residuehull}.
Fix a shift $t>0$ and choose one such period $p>t$.
At multiples of $p$ we see both signs arbitrarily late by
Lemma~\ref{real:laterperiod}. Shifting those times by $t$
puts all the visits in one lateral residue. Its sign is
constant, so $t$ cannot be an eventual period of the signs.

To compare the positions at two positive times, advance until
the first pair of different signs. We have just proved that
this happens in finite time. Pull the comparison back, reversing
it at every common negative sign. A comparison involving zero is
immediate. This algorithm works for every map with the same word
and also excludes coincidences on its critical orbit. Hence the
ordered partitions are exactly the same. By
Lemmas~\ref{real:laterperiod} and~\ref{real:residuehull} each
of them of period greater than one gives a restrictive interval
for either map.

Let $q$ now be the least such period. A proper grouping modulo
a divisor $p$ of $q$ on the first $q$ labels would group the
entire orbit in the same way. In fact we can first replace any
time by its residue modulo $q$ when comparing two different
$p$-classes. The new representatives still belong to those
different classes. Thus the residues modulo $p$ are ordered,
which would give a shorter period if $1<p<q$.

Finally label $1$ is leftmost since the critical value is
the minimum. On labels to the left of $0$, adding one
reverses order. On those to the right it preserves order.
For the last label first take the actual image at time $q$,
then replace it by its representative zero in any comparison
with another residue. These are the claimed rules.
\end{proof}

\subsection{Sampling the original orbit}

For a one-sided list $\kappa=(\kappa_n)_{n\ge0}$ of prime types
let $q_n$ be the product of the periods of its first $n$
entries, with $q_0=1$. At depth $n$ sample the original orbit
at times $i q_n$. Give this sample the orientation
$-\omega_{q_n}$, so that its first image is on the left.
In other words, compare positions at times $i q_n$ and
$j q_n$ by the sign of
\[
        -\omega_{q_n}\big(f^{i q_n}(0)-f^{j q_n}(0)\big).
\]
For signed returns this is the usual order in renormalized
coordinates. The first image of zero in those coordinates is
negative, so the sign of the dilation back to physical
coordinates is exactly $-\omega_{q_n}$.

We say the orbit displays the list if $q_n$ is restrictive for
each $n>0$ and the first $q_{n+1}/q_n$ labels of the $n$th sample,
starting at label zero, have order $\kappa_n$.

\begin{proposition}[Reading the next period]\label{real:readperiods}
\lean{mapping/Universality/SuccessiveTimes,mapping/Universality/DisplayTransfer}
Suppose \eqref{real:increasingabs} holds and the orbit displays
$\kappa$. The first restrictive period strictly larger than
$q_n$ is $q_{n+1}$. Two maps displaying infinite lists of prime
types have the same signs exactly when the lists agree. Any
map satisfying \eqref{real:increasingabs} with the same signs as
the first map displays $\kappa$, even if we were given no
intervals for it.
\end{proposition}
\begin{proof}
An intervening period $p$ would satisfy
$q_n\mid p\mid q_{n+1}$ by Lemma~\ref{real:rectangle}.
Consecutive classes modulo $p$ on the original orbit give
consecutive classes modulo $p/q_n$ on the sample. Reversing
the entire order preserves this property. This contradicts
primality of $\kappa_n$. The $q_n$ tend to infinity, so the
positive depths account for every restrictive period. Thus
the periods and the ordered comparisons from
Proposition~\ref{real:wordperiods} recover the full list.

Conversely, suppose we know the first $n$ types. We prove
inductively that we know all signs at positive times less
than $q_n$. There is nothing to prove at $n=0$. At the
next step first find $\omega_{q_n}$ from
\eqref{real:physicalorientation}, using only earlier signs.
For $0<t<q_{n+1}$ reduce $t$ modulo $q_n$. If its residue
is nonzero, read the sign at that earlier representative.
If $t=i q_n$, read the sign of label $i$ in $\kappa_n$ and
multiply it by $-\omega_{q_n}$. These two cases prove the
induction. Every sign is eventually included.
\end{proof}

The remaining question is existence. We shall define an order
of the times before we have a map. The arguments above tell
us how to recognize the types once that order is realized.

\begin{proposition}[Realization of the types]\label{real:symbolic}
\lean{mapping/Universality/LeastStep,mapping/Universality/FutureLabels,mapping/Universality/PowerRealization,mapping/Universality/OpenItineraries}
The steps of smallest restrictive period have prime types.\index[subject]{prime type!realization}
Every one-sided sequence in $\Theta_B$ is realized by a map
$p_c=c+(1-c)Q$ with $-1<c<0$. The sequence determines the signs
$\omega_j$ of the critical images at times $j\ge1$. Conversely
these signs determine the types among maps as in \eqref{dyn:normal}
without any prior assumption of renormalizability.

For this target word, compare another orbit at its first
different sign, allowing zero at that time. Multiply the new
sign minus the target sign by the product of the preceding
target signs. The sets with positive and negative comparison
are both open, also at parameters where the critical point
is periodic.
\end{proposition}
\begin{proof}
Here is how to put the nonnegative times in the order of their
critical images. At the first type let $\epsilon_i$ be the side
of label $i$ relative to $0$, for $1\le i<q$, with the left
side negative. Put
\[
 \chi_i=\prod_{j=1}^{i-1}\epsilon_j,\qquad \chi_q=\prod_{j=1}^{q-1}\epsilon_j .
\]
In an actual cycle $\chi_q$ is the sign of $a$. Order the times
$qk+i$ first by their residues $i$ in the prescribed type.
Within residue zero compare the times $k$ at the next level
with orientation $\chi_q$. Within residue $i>0$ compare $k+1$ at
the next level with orientation $\chi_i$. In fact the remaining
$q-i$ lateral steps have orientation $\chi_q/\chi_i$, and division by
$a$ gives the stated rule.

These rules define a strict total order even before we have a
map. For pairs or triples in one residue the span of the times
decreases on passing to the next level. This proves termination
and transitivity by induction. Time $1$ is the minimum, by the
same induction inside residue $1$. The shift by one reverses
order below time $0$ in the new order and preserves it above.
For different residues this follows from the type, using the
minimality of label $1$ when a time is in residue zero.
Within a nonzero residue use $\chi_{i+1}=\epsilon_i\chi_i$, also at
$i=q-1$. Within residue zero use the same assertion at the next
level, reversing the input order and the sides together if
$\chi_q<0$.

Take $\omega_j$ to be the side of time $j$ relative to time
$0$. Both signs occur arbitrarily far out at every level.
For $q>2$, if all nonzero residues were on the left, the
successor of the leftmost label would have to be the rightmost
label $0$, which forces $q=2$. For $q=2$, odd times have
negative sign. Let $q'$ be the period of the \emph{next} type.
Times $2(1+kq')$ have positive sign, since their next-level
label is $1$ and $\chi_2=-1$. We need this qualification when
the two periods differ. Write
$q_n$ for the product of the first $n$ periods, $q_0=1$.
Given a proposed eventual period $p$, take the largest $n$
with $q_n\mid p$. The times $kq_{n+1}+p$ have constant sign,
whereas the times $kq_{n+1}$, $k\ge1$, take both signs
arbitrarily far out. Thus the word is not eventually periodic.
For $u,v>0$, $u\ne v$, let $h\ge0$ be the first index with
$\omega_{u+h}\ne\omega_{v+h}$. If no such index existed,
the word would be periodic from $\min(u,v)$ on, with period
$|v-u|$. On pulling the comparison back $h$ times we obtain
\begin{equation}\label{real:order}
 \sgn\big(f^v(0)-f^u(0)\big)
  =\left(\prod_{i=0}^{h-1}\omega_{u+i}\right)
          \sgn(\omega_{v+h}-\omega_{u+h}).
\end{equation}
Before realization the same formula holds for the abstract
order by its shift rule. A comparison with time zero uses the
side alone. Thus every map with these signs realizes the whole
order, without coincidences.

The comparison with another orbit is open at a first difference
between nonzero signs by continuity. Suppose instead that the
first difference is a return to zero at time $p$. On a small
interval about zero the $p$th iterate is a contraction with
constant less than $1/3$ because its derivative at zero vanishes.
Choose the interval so that its image is strictly inside it and
each intermediate image is separated from zero. These conditions
and the strict derivative bound persist on a $C^1$ neighborhood. The intervening signs repeat those before
time $p$. If the new critical image at time $p$ is nonzero,
all its subsequent images at multiples of $p$ have its sign,
since the sum of the subsequent displacements is at most half
its modulus. More explicitly, if the perturbed $p$th iterate
is $H$ and $y=H(0)$, then
\[
  |H^k(0)-y|\le |y|\sum_{i=1}^{k-1}3^{-i}\le |y|/2 .
\]
We need only check what happens if this sign is
$\omega_p$. Let $i\ge1$ be the first index with
$\omega_{p+i}\ne\omega_i$. The minimality of time $1$ gives
\[
       \Big(\prod_{j=1}^{i-1}\omega_j\Big)
                        (\omega_{p+i}-\omega_i)>0 .
\]
Thus the sign of the new comparison at $p+i$ is
$-\prod_{j=1}^{p}\omega_j$. In fact the new word repeats the
prefix of length $p$, so its first discrepancy after $p$
is exactly at $p+i$ and has sign difference $\omega_i-\omega_{p+i}$.
This is the same comparison as with a zero at time $p$. This
proves openness even across critically periodic parameters.

At $c=-1$ the orbit of $p_c$ after the first image stays at
$1$. Its comparison is negative, at the next negative sign of
the target. At $c=0$ the comparison is positive. Connectedness
gives a parameter with the entire target word.

It remains to check the marks. For every map realizing
the word we have obtained the prescribed order of all the
critical images by \eqref{real:order}. At depth $n$ the
classes of times modulo $q_n$ are consecutive in that
order, by applying the recursive rule $n$ times. At multiples
of $q_n$ we see both signs. Lemma~\ref{real:residuehull}
therefore gives the required restrictive interval for each
$n>0$. The orientation accumulated in the recursive rule is
$-\omega_{q_n}$, since the next-level first sign is negative.
Thus the samples display the given types. By
Proposition~\ref{real:readperiods} these are exactly the
successive steps. For an actual endlessly returning map,
Proposition~\ref{real:wordperiods} already gives primality
at each least step. Proposition~\ref{real:usual} applies,
and for the pure map all cycles are repelling by recurrence,
negative Schwarzian off zero and the repelling fixed endpoint
(see Lemma~\ref{real:singer} below).
\end{proof}

\subsection{How many signs determine the first types?}

Can we stop reading the orbit as soon as we have identified
the first few renormalizations? Compactness gives some finite bound.
We would like a bound we can use on the orbit, without
knowing its future. The first observation is that two visits
to one residue suffice to compare the positions in a whole
block.

\begin{lemma}[Two tests for a comparison]\label{real:twotests}
\lean{mapping/Universality/EarlyDiscrepancy,mapping/Universality/EarlyOrder}
Consider an infinite list of prime types with first period
$q$ and its prescribed order on the times. If $0<i<j\le q$,
then for some $t\ge0$ we have
\[
          j+t<3q,\qquad \omega_{i+t}\ne\omega_{j+t}.
\]
Consequently the signs at positive times less than $3q$
determine all comparisons of times from $0$ through $q$.
\end{lemma}
\begin{proof}
The first two signs at every depth are negative and positive,
in that order. We know the first by minimality. If the second
were negative, every time on the left would have its successor
at or to the left of time two. In fact time one is the minimum
and the shift reverses order on the left. Induction would put
every positive time on the left, contrary to the occurrence
of both signs in Proposition~\ref{real:symbolic}.

We test the pair when the first time reaches $q$ and again
when it reaches $2q$. The signs at $q$ and $2q$ are the first
two signs one level down multiplied by the same $\chi_q$, so
they are opposite. The other time is in the same noncentral
residue $j-i$ at both tests. Its sign stays fixed. At least
one test separates the signs. The second test ends at
$2q+j-i<3q$.

For a comparison with time zero the sign suffices. For a
pair of positive times read up to its first discrepancy,
which the tests have shown to exist, and use
\eqref{real:order}. In particular any other list agreeing
on these signs gives the same comparisons, even if its first
period is different.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\t in {1/{i},6.25/{q},11.5/{2q}}
  \node[fill=haze,minimum width=19mm,rounded corners=2pt,inner sep=4pt]
    at (\x,2.05) {$\t$};
\foreach \x/\t in {1/{j},6.25/{q+j-i},11.5/{2q+j-i}}
  \node[fill=orange!11,minimum width=19mm,rounded corners=2pt,inner sep=4pt]
    at (\x,.78) {$\t$};
\foreach \y in {2.05,.78}{
  \draw[orbit] (2.08,\y) -- (5.12,\y) node[midway,above,txt] {$+(q-i)$};
  \draw[orbit] (7.33,\y) -- (10.37,\y) node[midway,above,txt] {$+q$};}
\node[txt] at (1,2.8) {Initial pair};
\node[txt] at (6.25,2.8) {First test};
\node[txt] at (11.5,2.8) {Second test};
\draw[guide] (6.25,.35) -- (6.25,.1) -- (11.5,.1) -- (11.5,.35);
\node[txt,below] at (8.875,.1) {One lateral sign};
\end{tikzpicture}
\caption[Two opportunities to separate a pair]{The entries
are times. The two central visits in the upper row have
opposite signs. The two lower visits have the same residue
and hence the same sign. An earlier discrepancy is harmless.}
\label{fig:twotests}
\end{bookfigure}

\begin{proposition}[Finite recognition and the first free sign]\label{real:finite}
\lean{mapping/Universality/FiniteDecoding,mapping/Universality/ReadFiniteSigns,mapping/Universality/SharpCylinder}
Let $f$ and $g$ be continuous maps satisfying\index[subject]{combinatorics!finite recognition}
\eqref{real:increasingabs} and displaying two infinite
lists of prime types of periods at most $B$. Let $q_n(f)$
and $q_n(g)$ be the products of their first $n$ periods,
with empty product one. The first $n$ types agree if and
only if
\[
  \omega_j(f)=\omega_j(g)\qquad
  \bigl(1\le j<3\max\{q_n(f),q_n(g)\}\bigr).
\]
In particular the signs up to and including time $3B^n-1$
suffice to recover the first $n$ types.

Conversely fix the first $n$ types, with period product $q_n$.
If $B\ge3$, there are two pure powers of any one prescribed
order greater than one with these types whose first different
sign occurs at time $3q_n$. We can choose their types to agree
at all depths except $n$.
\end{proposition}
\begin{proof}
First suppose we know the initial types. At depth $n$ we know
the first two signs by Lemma~\ref{real:twotests}. At a common
step of period $q$, knowledge of the next signs at all positive
times less than an integer $m$ determines the current signs
at all positive times less than $qm$. For a multiple of $q$
use the sign at the quotient with multiplier $\chi_q$. At every
other time read the lateral residue. Start with $m=3$ and work
upwards. This proves the forward implication.

For the converse we first recover just one type. Write $p$
and $q$ for the two periods, with $p\le q$. We have agreement
of the signs through time $3q-1$ and therefore agreement of the
orders through time $q$, by Lemma~\ref{real:twotests} applied
to the second list. Suppose $p<q$. If $p$ does not divide $q$,
use the four times of Figure~\ref{fig:residuefour}. One of them,
$p+q$, lies beyond $q$, but its comparison in that argument is
only with zero. We know this sign since $p+q<3q$. Thus the two
lists give the same comparisons both for $0,p+q$ and for $p,q$.
The two residue rules would give opposite answers, as in
Lemma~\ref{real:rectangle}. Hence $p$ divides $q$. On the first
$q$ labels, the residues modulo $p$ would then give consecutive
blocks for the order of period $q$, contradicting primality.
So $p=q$, and agreement of the orders also identifies the type.

There is nothing to recover for $n=0$. For $n\ge1$ divide
both products by the common first period. The signs at multiples
of that period agree, and the two orientations used in reading
them agree. We therefore have the same hypothesis one level
down with $n-1$ in place of $n$. Induction finishes the converse.
The uniform assertion follows from $q_n(f),q_n(g)\le B^n$.

Finally, after the prescribed prefix choose respectively
$(1,0)$ and $(1,0,2)$, and continue with the same arbitrary
list. These two label orders satisfy the side rules and have
no proper divisors larger than one. At the new level, time
three is in residue one in the first case, hence on the left.
In the second it is a central visit. Its sign is the product
of $\chi_3=-1$ and the next negative first sign, hence positive.
At time $3q_n$ the two signs have been multiplied by the same
product of orientations. Proposition~\ref{real:symbolic}
realizes each list at the chosen order. The forward implication
shows that no earlier sign can differ.
\end{proof}

\begin{remark}
When $B=2$ there is only one type. The last assertion about
a first free sign would be false. For $B\ge3$ it concerns the
signs forced by a \emph{fixed} prefix. We have made no claim of
optimality for the uniform observation length $3B^n-1$ in the
reverse direction.
\end{remark}

\section{Two scales in one picture}
\begin{example}[Period two followed by period three]\label{ex:23}
Suppose the first two types have orders $(1,0)$ and $(1,0,2)$.
The orientation of the renormalization at the first level is negative.
Consequently $2k$ occurs in the central block in the order of
$k$ \emph{reversed}. The odd times $2k+1$ occur on the left
in the order of $k+1$. Applying the period-three order to the two
lists gives the order
\[
                (1,5,3\,\mid\,4,0,2)\pmod 6 .
\]
We can read off $\omega_2=+1$ and $\omega_{10}=-1$.
Can we compare times $6$ and $12$ before choosing the
third type? The first two dilations are both negative.
Thus the two times have the signs of the first two images
at the next level, negative then positive. In fact the
first two types decide all signs up to time $17$ by
Proposition~\ref{real:finite}. At time $18$ the third type
matters. Period two gives a negative sign and the type
$(1,0,2)$ gives a positive one.
\end{example}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[txt,anchor=west] at (0,3.85){Residues modulo $2$};
 \foreach \s/\lab/\col in {0/1/copper,7.25/0/sea}{
   \draw[draw=\col,fill=\col!9,rounded corners=1pt] (\s,2.45) rectangle ++(6.35,.96);
   \node[\col] at (\s+3.175,2.93){$\lab$};
   \draw[guide] (\s,2.45)--(\s,.98);
   \draw[guide] (\s+6.35,2.45)--(\s+6.35,.98);}
 \foreach \s/\i/\lab/\col in {0/0/1/copper,0/1/5/copper,0/2/3/copper,7.25/0/4/sea,7.25/1/0/sea,7.25/2/2/sea}{
   \draw[draw=\col,fill=\col!9,rounded corners=1pt] (\s+2.25*\i,.1) rectangle ++(1.85,.88);
   \node[\col] at (\s+2.25*\i+.925,.54){$\lab$};}
 \node[align=center] at (3.175,1.84){$k+1\bmod3\quad (1,0,2)$};
 \node[align=center] at (10.425,1.84){$k\bmod3\quad (2,0,1)$};
 \draw[move] (1,1.36)--(5.3,1.36);
 \draw[orbit] (12.6,1.36)--(8.25,1.36);
 \node[txt,anchor=west] at (0,-.42){Residues modulo $6$};
 \draw[axisline,->] (10.425,-.84)--(10.425,.03);
 \node[txt] at (10.425,-1.12){The critical point lies here};
\end{tikzpicture}
\caption[One reversed block in a six-cycle]{The two uses of the order
$(1,0,2)$ in Example~\ref{ex:23}. All rectangles represent ordered
blocks. Their lengths are arbitrary. The label in a lower rectangle
is an original time, reduced modulo six.}\label{fig:residue}
\end{bookfigure}

For later use let us spell out the continuity we get. A sign with
index $j$ is decided after finitely many divisions of $j$ by
successive periods. At the first nonzero residue the sign is fixed
up to the accumulated orientations. In particular the first $n$
types determine all signs of indices $0<j<q_n$.

\begin{corollary}[Limits of marked words]\label{real:words}
\lean{mapping/Universality/LimitWords,mapping/Universality/ClosedItinerary}
If the types of a sequence of infinitely renormalizable maps
converge coordinate by coordinate and the maps converge uniformly
to a normalized map with no critical return to zero, the limit has
the prescribed types. For a fixed infinite target the set of maps
with its itinerary is closed in the $C^1$ topology. Its complement
is the union of the two disjoint open comparison sets.
\end{corollary}
\begin{proof}
Uniform convergence gives convergence of each finite iterate
at zero by induction and uniform continuity of the limit map.
At a nonzero limit the sign is eventually constant. The preceding
division rule identifies this constant. Apply
Proposition~\ref{real:symbolic}. For the second assertion the open
comparison sets cover every discrepancy, including a critical
return to zero, by that same proposition.
\end{proof}

\begin{remark}[A connected interval of parameters suffices]\label{real:nounique}
The intermediate-value argument provides at least one pure power
for each admissible combinatorics. No monotonicity theorem for the pure
family has been used. Later the polynomial given by straightening
will be used only to start an inequality on a connected set.
\end{remark}

\leanstep{Order pairs of times by well-founded recursion on
their absolute difference, and prove transitivity by induction
on the span of a triple. The two induction statements are uniform
over the stream of types. Keep the side of time zero as a third
value when comparing with another map. Treating it as either
of the two ordinary signs would lose the openness argument.}


\chapter{Expansion away from the critical point}\label{ch:expansion}
\chaptermark{Expansion away from the critical point}
\stab{
\isym{h}{h}\isymdef{N h}{\N h}\isymdef{S h}{\Sch h}\isym{V}{V}\isym{f}{f}\isym{z}{z}\isym{m}{m}\isym{U}{U}\isym{K}{K}\isym{L}{L}%
$h,\ \N h,\ \Sch h$&A regular $C^3$ branch, its logarithmic derivative $h''/h'$ and its Schwarzian derivative.\\
$V$&The reciprocal square root $|h'|^{-1/2}$, used to detect a small derivative on a whole subinterval.\\
$f,\ z,\ m$&The normalized map, a periodic point in the interior of $I$ and its least period.\\
$U,\ K,\ L$&An open set of regularity and two compact subsets. We take $L$ a little larger than the set $K$ of inputs.\\
}
\index[subject]{expansion away from the critical point}%
In this chapter we prove expansion along the pieces of orbit which
stay away from the critical point. Suppose we know that a point will
miss a neighborhood of the critical point for the next hundred iterates. A proof of expansion
only for points which miss that neighborhood forever would leave
a gap here. Our estimates will have to include precisely the step
on which a point leaves the regular region.

\section{Convexity on one side}
We start by differentiating a composition. Recall from
Chapter~\ref{ch:trigger} the nonlinearity $\N h=(\log|h'|)'$, the
composition rules \eqref{real:nonlinearity} and \eqref{real:schwarz},
and the identity \eqref{real:convexity} for $V=|h'|^{-1/2}$, namely
$V''=-\tfrac12V\,\Sch h$.
A negative Schwarzian makes $V$ strictly convex. A nonpositive
Schwarzian makes it convex and still gives the tangent-line
estimate used below. In particular, for a diffeomorphism $h$,
\[
 \Sch(h^{-1})=-\big((\Sch h)\circ h^{-1}\big)((h^{-1})')^2 .
\]
For our maps $\N Q(x)=(\ell-1)/x$ on either open half.
Formula~\eqref{real:schwarz} gives a test that extends across zero,
\begin{equation}\label{real:xf}
 x^2\Sch f(x)=-\frac{\ell^2-1}{2}
       +\ell^2|x|^{2\ell}(\Sch\phi)(|x|^\ell).
\end{equation}
We use only the regular branches to take three derivatives of $f$.
The right side of \eqref{real:xf} is continuous at zero even for
an order between two and three. Its value there is strictly negative.
Compactness of $I$ now shows that the inequalities in
\eqref{eq:ambient} define an open subset of the affine space of
normalized diffeomorphic parts.

\section{Cycles which are not repelling}\index[subject]{nonrepelling cycles}
Here is the form of Singer's argument we need
\cite{Singer,dMvS}. It will also apply to perturbations supported
away from the entire critical orbit.
\begin{lemma}[The basin of an interior cycle]\label{real:singer}
\lean{mapping/Universality/SchwarzianSide,mapping/Universality/AttractingInterval,mapping/Universality/CriticalCuts,mapping/Universality/SingerEndpoint,mapping/Universality/CycleDistance,mapping/Universality/SingerBasin}
Suppose $f(\pm1)=1$ and $f$ has just one critical point, zero,
is $C^1$ on $I$ and has negative Schwarzian on its $C^3$ regular
branches. If an interior cycle is nonrepelling, the distance from
$f^j(0)$ to this cycle tends to zero. In particular, if zero is
recurrent and nonperiodic all interior cycles repel. If zero is
periodic, all other interior cycles repel.
\end{lemma}
\begin{proof}
Choose a point $z$ of least period $m$ on the cycle and set
$H=f^{2m}$. If the cycle passes through zero there is nothing to
prove. Otherwise $0<H'(z)\le1$ and $\Sch H(z)<0$. When $H'(z)<1$,
points on both sides sufficiently close to $z$ move strictly
towards it without crossing it. In the neutral case write
\[
 H(z+t)-z-t=\tfrac12 H''(z)t^2+\tfrac16 H'''(z)t^3+o(|t|^3).
\]
Take $t$ of sign opposite to $H''(z)$ if this derivative is nonzero.
If it vanishes then $H'''(z)=\Sch H(z)<0$ and both sides work.
We have found at least one side with the same strict property.

On each such side take the largest adjacent open interval on which
$H'>0$ and $H(x)$ lies strictly between $x$ and $z$.
Every point there tends to $z$ under $H$, by monotonicity and
continuity. At the far endpoint $e$ we have $H(e)\ne z$ by
strict monotonicity. If $H(e)\ne e$, its image belongs to this
interval. The boundary of $I$ cannot give this exception, since
$H(\pm1)=1$. Maximality then forces $H'(e)=0$. Some iterate
$f^i(e)$ with $0\le i<2m$ equals zero, so the convergence of
$H^k(e)$ to $z$ proves the assertion for the critical orbit by
considering each of the $2m$ residues.

If this has not happened, every far endpoint is fixed by $H$
and its one-sided derivative is at least one. In the attracting
case use both adjacent intervals together with $z$. In the
neutral case use just one with $z$ as the other endpoint.
At both ends of the resulting interval $|H'|^{-1/2}\le1$.
Strict convexity forces $H'>1$ in the interior. This contradicts
the mean value theorem between the two fixed endpoints. Finally,
if the distance of a recurrent zero to a finite cycle tends to
zero, then zero itself belongs to that cycle.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
 \draw[axisline,->] (0,0)--(6.45,0) node[right]{$x$};
 \draw[axisline,->] (0,0)--(0,3.74);
 \draw[guide] (0,2.1) node[left]{$1$}--(6,2.1);
 \draw[guide] (.55,0)--(.55,2.1) (5.7,0)--(5.7,2.1);
 \draw[primary,domain=.55:5.7,samples=60] plot (\x,{.7+.20*(\x-3.125)^2});
 \draw[move] (3.125,2.55)--(3.125,1.03);
 \node[orchid,above] at (3.125,2.58){$|H'|^{-1/2}$};
 \node[below] at (.55,0){$e$};
 \node[below] at (5.7,0){$z$};
 \node[txt] at (3.125,-.84){Between fixed endpoints};
\end{scope}
\begin{scope}[shift={(7.4,0)}]
 \fill[haze] (3.35,0) rectangle (5.9,3.55);
 \draw[axisline,->] (0,0)--(6.45,0) node[right]{$t$};
 \draw[axisline,->] (0,0)--(0,3.74);
 \draw[guide] (0,1.38)--(5.9,1.38);
 \draw[primary,domain=.3:5.9,samples=60] plot (\x,{1.18+.14*(\x-2.15)^2});
 \draw[second,domain=1.45:5.9] plot (\x,{1.3816+.336*(\x-3.35)});
 \node[dot] at (3.35,1.3816){};
 \node[below] at (3.35,0){$x$};
 \node[below] at (5.9,0){$y$};
 \node[above,text=sea] at (3.9,2.79){$V(t)\ge V(x)$};
 \node[txt] at (3.125,-.84){On the side of increasing tangent};
\end{scope}
\end{tikzpicture}
\caption[Two uses of the same convexity]{On the left the endpoint
bounds would force a derivative greater than one between fixed
points. On the right the tangent at a single point bounds the
derivative of a long iterate on the shaded side. The vertical coordinate in both panels is $V$.}\label{fig:convexity}
\end{bookfigure}

\section{Every input but the last image}
For a $C^2$ interval map, Ma\~n\'e's theorem \cite{Mane}
gives uniform expansion on a compact forward invariant set which
contains no critical point and whose periodic points are all
repelling. For maps with negative Schwarzian derivative this
conclusion goes back to Misiurewicz \cite{Mis}. See also
\cite[Theorems~III.3.2 and~III.5.1]{dMvS}. We give the argument
in the latter setting with smoothness assumed only on an open
set containing the inputs of the orbit segment. We will apply this both in the phase coordinate and in the coordinate of the diffeomorphic part.

For the next two results fix a branch system as follows.
Let $h\colon\mathbb R\to\mathbb R$ be continuous and $U$ open.
Assume that $h$ is $C^2$ on $U$, that $h'$ never vanishes there,
and that every periodic orbit entirely contained in $U$ is repelling.
Thus if $h^p(x)=x$, $p\ge1$, and $h^j(x)\in U$ for $0\le j<p$,
then $|(h^p)'(x)|>1$, also when $p$ is a multiple of the least period.

\begin{lemma}[Lengths of intervals]\label{real:le:small}
\lean{mapping/Universality/RegularSegments,mapping/Universality/RepellingLimit,mapping/Universality/TrappedComponents,mapping/Universality/ComponentLengths,mapping/Universality/LogDistortion,mapping/Universality/DoubleInterval,mapping/Universality/EnlargeComponent,mapping/Universality/IntervalLengths}
Under the preceding $C^2$ and repulsion assumptions, let $L$ be a compact subset of $U$. Given $\tau>0$, there is an
integer $N\ge1$ such that every closed interval $J_{*}$ with
$h^i(J_{*})\subset L$ for $0\le i<N$ has length less than $\tau$.
\end{lemma}
\begin{proof}
We first rule out a nondegenerate closed interval $J_{*}$ which
stays in $L$ for all forward times. We need some room to enlarge
an image of $J_{*}$ without leaving $U$, so we take a compact neighborhood
$\mathcal U$ with
$L\subset\operatorname{int} \mathcal U\subset \mathcal U\subset U$. Choose $\rho>0$
so that every point at distance at most $\rho$ from $L$ belongs
to $\mathcal U$. Consider the compact forward invariant set
\[
 Y=\bigcap_{j\ge0} h^{-j}(\mathcal U).
\]
For $i\ge0$ let $C_i$ be the connected component of $Y$ containing
$h^i(J_{*})$. These components are nondegenerate compact intervals,
since the derivative never vanishes along the iterates of $J_{*}$.
By connectedness $h(C_i)\subset C_{i+1}$.

If $C_i=C_{i+p}$ for some $p\ge1$, then $h^p$ maps $C_i$ into
itself and is strictly monotone there. Hence $F=h^{2p}$ is an
increasing self-map of $C_i$. Each of its fixed points has
derivative greater than one. In particular $F$ cannot fix the
whole interval. Choose a point that is not fixed. Its iterates
increase strictly or decrease strictly to a fixed point $z$.
But $F'(z)>1$ implies $|F(y)-z|>|y-z|$ for $y\ne z$ sufficiently
close to $z$, a contradiction.

The intervals $C_i$ are therefore pairwise disjoint. Since $\mathcal U$
is bounded, $\sum_{i\ge0}|C_i|<\infty$. We will use a short tail
of this series to enlarge a component, contradicting its maximality.
Put
\[
 D_*=\max_{x\in \mathcal U}|h''(x)/h'(x)|,\qquad
 \Lambda_n=\sum_{i\ge n}|C_i|.
\]
Fix $n$ so large that $4\Lambda_n<\rho$ and $\exp(4D_*\Lambda_n)<2$.
Let $W$ be the interval with the same midpoint as $C_n$ and twice
its length. We claim that for every $k\ge0$,
\begin{equation}\label{real:eq:enlarge}
 h^k(W)\subset \mathcal U,\qquad |h^k(W)|\le4|C_{n+k}|.
\end{equation}
The length bound implies containment, since $h^k(W)$ contains
$h^{n+k}(J_{*})\subset L$ and has length less than $\rho$. At $k=0$
the length bound holds by construction.

Suppose the claim holds through time $k-1$. For $x,y\in W$,
the chain rule and the derivative bound for $\log|h'|$ give
\[
 \left|\log\frac{|(h^k)'(x)|}{|(h^k)'(y)|}\right|
 \le D_*\sum_{i=0}^{k-1}|h^i(W)|\le4D_*\Lambda_n.
\]
All earlier image intervals lie in $\mathcal U$, so $h^k$ is strictly
monotone on $W$. By the mean value theorem on $W$ and $C_n$,
\[
 \frac{|h^k(W)|}{|h^k(C_n)|}
 \le \exp(4D_*\Lambda_n)\frac{|W|}{|C_n|}<4 .
\]
Since $h^k(C_n)\subset C_{n+k}$, this proves \eqref{real:eq:enlarge}.
It follows that $W\subset Y$, which contradicts the definition
of $C_n$ as a component of $Y$.

Finally, if the conclusion for finite times failed, there would
be intervals $[u_j,v_j]$ of lengths at least $\tau$ staying in $L$
for their first $j$ positions. By compactness take a subsequence
with $u_j\to u$ and $v_j\to v$. We have $v-u\ge\tau$. Every
point of $(u,v)$ belongs to all sufficiently late intervals and
thus stays in $L$ forever. Taking a nondegenerate closed subinterval
of $(u,v)$ contradicts the first part of the proof.
\end{proof}

\subsection{A lower bound on the derivative}
The following proof uses the convexity argument for maps with
negative Schwarzian derivative in de Melo and van Strien
\cite[proof of Theorem~III.3.3]{dMvS}. We keep the assumptions of
this section and suppose in addition that $h$ is $C^3$ on $U$
and $\Sch h<0$ there.

\begin{proposition}[Expansion on finite orbit segments]\label{real:pr:expansion}
\lean{mapping/Universality/SegmentBoundary,mapping/Universality/SegmentLower,mapping/Universality/BoundaryImages,mapping/Universality/ExpandingBlock,mapping/Universality/FiniteExpansion}
Under the preceding assumptions, including $\Sch h<0$ on $U$, for every compact set $K\subset U$ there are $A>0$ and $\lambda>1$\index[subject]{expansion away from the critical point!finite segments}
such that for $n\ge1$,
\begin{equation}\label{real:eq:expansion}
 |(h^n)'(x)|\ge A\lambda^n
 \quad\text{whenever}\quad h^i(x)\in K\quad(0\le i<n).
\end{equation}
No condition is imposed on $h^n(x)$.
\end{proposition}
\begin{proof}
We will find $m$ such that $|(h^m)'(x)|>2$ if the first $m$
inputs lie in $K$. Otherwise convexity gives an interval on
one side of $x$ where $|(h^m)'|\le2$. We will estimate the
length of its image in two ways.

For empty $K$ there is nothing to prove. For nonempty $K$ choose $r>0$ so that its closed $r$-neighborhood
$L$ lies in $U$. Put $b=\min\{1,\min_{y\in L}|h'(y)|\}>0$.
Apply Lemma~\ref{real:le:small} with $\tau=r$ to get $N$, then with
$\tau=rb^N/2$ to get $m$, increasing $m$ if necessary so that
$m\ge N$.

Suppose $h^i(x)\in K$ for $0\le i<m$ and $|(h^m)'(x)|\le2$.
Let $I_*$ be the component of $\bigcap_{i=0}^{m-1} h^{-i}(L)$
containing $x$.
It contains $x$ in its interior since all $m$ inputs lie in
$\operatorname{int} L$. The function $V=|(h^m)'|^{-1/2}$ is
convex on $I_*$. Indeed, by \eqref{real:schwarz} and \eqref{real:convexity},
\[
 \Sch(h^m)=\sum_{i=0}^{m-1}(\Sch h\circ h^i)((h^i)')^2<0,
 \qquad V''=-\tfrac12 V \Sch(h^m)>0 .
\]
If $V'(x)\ge0$ take the part of $I_*$ from $x$ to the right endpoint.
Otherwise take the part from the left endpoint to $x$. Denote
this interval by $J_{*}$ and its endpoint other than $x$ by $y$.
The tangent at $x$ gives $V\ge V(x)$ on $J_{*}$, so that
$|(h^m)'|\le |(h^m)'(x)|\le2$ there. All $m$ input intervals
of $I_*$ lie in $L$. Thus $|J_{*}|\le|I_*|<rb^N/2$ by our choice of $m$,
and the mean value theorem gives
\[
 |h^m(J_{*})|\le 2|J_{*}|<rb^N .
\]

For some $0\le k<m$ we have $h^k(y)\in\partial L$, since otherwise
continuity would let us extend $I_*$ past $y$. As $h^k(x)\in K$,
this gives $|h^k(J_{*})|\ge r$. If $m-k\ge N$, the first $N$ inputs
from the interval $h^k(J_{*})$ lie in $L$, contrary to the choice of
$N$. Thus $m-k<N$. Each remaining step
multiplies lengths by a factor at least $b$. Thus
\[
 |h^m(J_{*})|\ge b^{m-k}|h^k(J_{*})|\ge b^N r ,
\]
a contradiction.

Write $n=jm+i$ with $0\le i<m$. Applying the claim to each full
block gives $|(h^n)'(x)|\ge 2^j b^i$. Taking $\lambda=2^{1/m}$
and $A=(b/\lambda)^{m-1}$ proves \eqref{real:eq:expansion}.
\end{proof}

\begin{corollary}[The two coordinates]\label{real:twoexp}
\lean{mapping/Universality/LocalExpansion,mapping/Universality/OutsideBranches,mapping/Universality/PhaseExpansion,mapping/Universality/ExpansionCoordinate,mapping/Universality/NormalFactor,mapping/Universality/TwoCoordinates}
Let $\Sch f<0$ off zero, $f'(1)>1$ and all interior cycles
except possibly the critical cycle be repelling. For each
neighborhood of zero, the estimate \eqref{real:eq:expansion}
holds for the segments of $f$ whose inputs avoid this neighborhood.
If in addition $\Sch\phi\le0$, the same conclusion holds for
$S=Q\circ\phi$ on any compact set of regularity that contains
no entire nonrepelling orbit and is separated from zero.
\end{corollary}
\begin{proof}
Extend the branch at $1$ a little with derivative greater than
one and negative Schwarzian by continuity of its third jet.
Reflect to extend the branch at $-1$. Points just outside $I$
go to the right of $1$, and satisfy $f(x)>x$ there as long as
they stay on the extended branch. Continue the function
continuously on the rest of the line. No new cycle is entirely
in the chosen regular region. Take a slightly smaller open
neighborhood of zero to remove from its closure and apply
Proposition~\ref{real:pr:expansion}.

For $S$ use \eqref{real:schwarz}. A positive periodic orbit
of $S$ maps by $\phi$ to an orbit of $f$, with the same
multiplier because $f\circ\phi=\phi\circ S$ and $\phi'>0$.
In particular there are only finitely many nonrepelling orbits
to exclude, by Lemma~\ref{real:singer}. From each one choose
a point outside the given compact set and leave it out of the
open regular region. Extend at $1$ as before, since
$S'(1)=f'(1)$. This proves the second assertion.
\end{proof}
\leanstep{First implement \eqref{real:schwarz} with derivatives
on open sets. For the compactness step use the closed set of
points staying in $\mathcal U$ for all times and take its
connected component at an orbit point. The final estimate uses
only a finite minimum of derivatives and Euclidean division by
the expanding block length.}


\chapter{Real bounds}\label{ch:geometry}
\chaptermark{Real bounds}
\stab{
\isym{B}{B}\isym{u}{u}\isymdef{Q u}{Q_u}\isym{q n}{q_n}\isym{a n}{a_n}\isym{I n j}{I_{n,j}}\isym{eta}{\eta}\isymdef{d n j}{d_{n,j}}\isymdef{phi n}{\phi_n}\isymdef{psi n}{\psi_n}%
$B,\ u,\ Q_u$&A period bound, a critical order allowed to vary in a compact interval in $[2,\infty)$, and the folding map of that order. We still use $\ell$ for the order in Theorem~\ref{th:univ}.\\
$q_n,\ a_n,\ I_{n,j}$&The period at depth $n$, the signed periodic endpoint there and the interval with time label $j$ in that cycle, in the original coordinate.\\
$\eta$&A lower bound for a child or a nonempty gap divided by the length of its parent.\\
$d_{n,j}$&For $0<j<q_n$, the length of $I_{n,j}$ divided by its distance from the critical point.\\
$\phi_n,\ \psi_n$&The diffeomorphic part of $R^nf$ and the continuation of its inverse to the entire phase interval.\\
}
\index[subject]{real bounds}%
In this chapter we prove the real bounds. They control how much of
an initial smooth change of coordinates survives a renormalization
of long period. On each small interval we can normalize the smooth
map by affine changes at both ends. The normalized map is then
close to the identity. There are at least $2^n$ such pieces. We
need a bound on the \emph{sum} of the errors, and when taking
derivatives we need to be careful about the order of deletion.

\section{Real bounds for the cycles of intervals}
We now allow the real order to vary and denote its current value
by $u$. All estimates in this chapter that are uniform in $u$
are taken on a fixed compact interval in $[2,\infty)$.
We fix the bound $B$ throughout. The first interval at depth
zero is $I_{0,0}=I$. At depth $n$ put
\[
 I_{n,0}=[-|a_n|,|a_n|],\qquad
 f^{q_n-j}\colon I_{n,j}\longrightarrow I_{n,0},
 \quad 0<j<q_n.
\]
Here the arrow is the diffeomorphism obtained by completing
the lateral branches. We temporarily allow the finitely many
initial endpoints for which repulsion has yet to be established.

\begin{lemma}[Nesting of the full cycles]\label{real:nesting}
\lean{mapping/Universality/FullCycle,mapping/Universality/CycleBoundary,mapping/Universality/CycleRefinement,mapping/Universality/FullNesting,mapping/Universality/FullTower}
Inside each parent $I_{n,j}$ there is one child $I_{n+1,k}$ for
each time $0\le k<q_{n+1}$ congruent to $j$ modulo $q_n$.
These are all the children of that parent. In each parent the
complement of the children contains a nondegenerate interval.
\end{lemma}
\begin{proof}
Work first in the central parent. In the coordinate $x\mapsto a_nx$
its children are just the full intervals of the next step.
If $j>0$, pull this list back by $f^{q_n-j}$ on $I_{n,j}$.
The child with label $j+kq_n$ is the preimage of the central
parent's child with label $(k+1)q_n$, read modulo $q_{n+1}$.
These give all the required branches. On passing out of the
central parent the inclusion for its central child follows
from the first inclusion of the next step. For its other
children the passage is onto, since the whole next return
on each such child is onto and the remaining branch is a
diffeomorphism. This verifies the full-cycle definition and,
by the prescribed sides, agrees with the backwards construction
in Proposition~\ref{real:usual}.

The fixed endpoint $1$ in the normalized central parent cannot
belong to any child. A point of a lateral child must eventually
enter the central child and this one misses $1$. The complement
of finitely many closed intervals is relatively open. It contains
a nontrivial end gap, which pulls back to each of the other parents.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \y/\k in {0/0,3/1} {
   \draw[axisline] (0,\y)--(13.9,\y);
   \draw[axisline] (0,\y-.14)--(0,\y+.14) (13.9,\y-.14)--(13.9,\y+.14);}
 \fill[haze] (11.6,2.68) rectangle (13.9,3.32);
 \fill[haze] (0,-.32) rectangle (2.8,.32);
 \foreach \l/\r/\i/\col in {1.3/4.1/1/copper,5.3/8.6/0/sea,9.8/11.6/2/orchid}{
  \draw[\col,line width=4.3pt] (\l,3)--(\r,3);
  \node[\col,above=4pt] at ({.5*(\l+\r)},3){$\i$};}
 \foreach \l/\r/\i/\col in {2.8/4.1/2/orchid,5.1/8.2/0/sea,9.3/12.4/1/copper}{
  \draw[\col,line width=4.3pt] (\l,0)--(\r,0);
  \node[\col,below=4pt] at ({.5*(\l+\r)},0){$\i$};}
 \draw[orbit] (6.65,.21)--(6.95,2.79);
 \draw[move] (10.85,.21)--(2.7,2.79);
 \draw[orchid,->] (3.45,.21)--(10.7,2.79);
 \draw[slate,->,dashed] (1.4,.21)--(12.75,2.79);
 \node[txt,anchor=west] at (0,4.05){Central parent $I_{n,0}$};
 \node[txt,anchor=west] at (0,-1.05){Lateral parent $I_{n,j}$};
 \node[txt,anchor=east] at (13.9,4.05){A gap at the fixed end};
 \node[fill=white,inner sep=3pt] at (6.86,1.45){$f^{q_n-j}$};
\end{tikzpicture}
\caption[Transporting one gap]{The numbers at the top are next-level
labels. The numbers below indicate their pullbacks through a decreasing
branch. The dashed arrow tracks a gap. The lengths may change
substantially from one parent to another.}\label{fig:gap}
\end{bookfigure}

We isolate the metric input from real renormalization theory.
It gives the size of the children after the initial transient.
Everything we use about complex extensions of limits will be deduced
from this real statement.

\begin{theorem}[Real bounds, Cruz and Smania]\label{real:bounds}
\lean{mapping/Universality/RealBounds,mapping/Universality/RealConsequences,mapping/Universality/PowerComparison,mapping/Universality/AncestorPath,mapping/Universality/CycleDerivative,mapping/Universality/UniformMargins,mapping/Universality/LargerRadius,mapping/Universality/EndpointDistance,mapping/Universality/FullGapLength,mapping/Universality/CruzSmaniaInput}
For fixed $B$ and a compact interval of orders as above there\index[subject]{real bounds!cycles of intervals}
is $0<\eta<1/2$ with the following property. For each infinitely
renormalizable $f=\phi\circ Q_u$ with $C^3$ diffeomorphic part as in
\eqref{dyn:normal} and successive periods bounded by $B$,
there is a depth $n_0(f)$ such that for $n\ge n_0(f)$ every
child and every gap of positive length in each full parent
$I_{n,j}$ has length at least $\eta |I_{n,j}|$.
\end{theorem}
This is the real-bounds input of Cruz and Smania
\cite[Lemma 4.1 and Remark 4.2]{CS}. We use the real geometry
in that result. Our argument below does not use a hyperbolicity
conclusion at any order. Here are the normalization details so
that the precise use of the input is explicit.

\begin{proof}[Translation of the real-bounds hypotheses]
Reflect the phase variable by $x\mapsto-x$. The map becomes
$-\phi(|x|^u)$, which is $z\mapsto-\phi(-z)$ after the
folding map $-|x|^u$. The latter is the maximum convention with
parameter $1/2$ in the pair of \cite[Definition 2.1]{CS}.
The increasing diffeomorphism of $[-1,0]$ fixes $-1$ and
its value at zero is $-c<1$. Extend it to an increasing
$C^3$ diffeomorphism of $I$ fixing $1$. To do this let $P$
be the Taylor polynomial of degree two at zero of its derivative.
Choose a short interval $[0,\epsilon]$ on which $P>0$ and
$\int_0^\epsilon P<1+c$. Choose a smooth cutoff $\chi$ equal
to one near zero, valued in $[0,1]$ and zero beyond this interval.
Set the extended derivative equal to
\[
       \chi P+(1-\chi)\frac{1+c-\int_0^1\chi P}
                                 {\int_0^1(1-\chi)}.
\]
It has precisely the required integral and is strictly positive.
The same choice with degree $s-1$ works for a $C^s$ diffeomorphic part.
Reflection and the affine normalizations preserve length ratios.
The onto lateral intervals in the real-bounds statement are
exactly the ones in Lemma~\ref{real:nesting}. Take the initial
depth large enough also for Proposition~\ref{real:usual}.
\end{proof}

\begin{remark}[The order of quantifiers]\label{real:quantifiers}
The constant $\eta$ will be the same for all maps under
consideration. The depth $n_0(f)$ can change with the map.
We always take limits along a \emph{single} map first. Only
after this limit will we take a closure over maps and orders.
This distinction prevents any appeal to a uniform time of entry
for an unbounded set of initial diffeomorphic parts.
\end{remark}

\section{Sum first, then differentiate}
A central child has relative length $|a_{n+1}/a_n|$.
By Lemma~\ref{real:nesting} and Theorem~\ref{real:bounds},
\begin{equation}\label{real:radii}
 \eta\le |a_{n+1}/a_n|\le 1-\eta
 \qquad (n\ge n_0(f)).
\end{equation}
In fact all children together cover at most a fraction $1-\eta$
of their parent. The sum of the lengths in a depth $n$ cycle
is bounded by $2(1-\eta)^{n-n_0(f)}$. This already controls
the smooth pieces. For the power pieces the cost is amplified
by the reciprocal of the distance to zero.

\begin{lemma}[Summing the relative lengths]\label{real:distance}
\lean{mapping/Universality/RealGeometry,mapping/Universality/ChildLengths,mapping/Universality/RelativeLengths,mapping/Universality/RelativeSum}
With the hypotheses of Theorem~\ref{real:bounds} put
\[
 d_{n,j}=\frac{|I_{n,j}|}{\dist(0,I_{n,j})}
 \qquad (0<j<q_n).
\]
Then
\begin{equation}\label{real:dsum}
 \limsup_{n\to\infty}\sum_{0<j<q_n}d_{n,j}\le\frac{2}{\eta^2}.
\end{equation}
If the geometry bound holds starting at level zero,
the same upper bound holds at every depth.
\end{lemma}
\begin{proof}
Each lateral interval has a last central ancestor $I_{v,0}$,
where $0\le v<n$. It lies in a lateral child of that parent.
For $v\ge n_0(f)$ its distance from zero is at least
$\eta |I_{v,0}|/2$. The sum of all the lengths having this last
ancestor is at most $(1-\eta)^{n-v-1}|I_{v,0}|$. Divide the
second estimate by the first and sum over $v$. For each of the
finitely many earlier $v$ the distance is bounded below by
$|a_{v+1}|>0$ and the sum of the lengths tends to zero.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \i/\l/\r in {0/.2/9.6,1/2.25/7.55,2/3.46/6.34,3/4.12/5.68,4/4.59/5.21}{
   \draw[axisline] (\l,4-\i)--(\r,4-\i);
   \draw[primary] (\l,4.12-\i)--(\l,3.88-\i) (\r,4.12-\i)--(\r,3.88-\i);
   \node[txt,anchor=west] at (10.12,4-\i){Central depth $\i$};}
 \draw[guide] (4.9,-.55)--(4.9,4.4) node[above]{$0$};
 \foreach \l/\r/\i/\col in {.52/1.98/1/sea,2.43/3.35/2/copper,6.6/7.33/2/copper,3.61/4.07/3/orchid,5.73/6.19/3/orchid,4.2/4.5/4/sea}{
    \draw[\col,line width=3pt] (\l,4-\i)--(\r,4-\i);
    \draw[\col!60,densely dotted] (\l,4-\i)--(\l,-.1) (\r,4-\i)--(\r,-.1);}
 \foreach \l/\r/\col in {.57/.81/sea,.91/1.14/sea,1.28/1.54/sea,1.77/1.94/sea,2.5/2.72/copper,2.94/3.31/copper,6.67/6.88/copper,7.01/7.3/copper,3.65/3.79/orchid,3.9/4.02/orchid,5.74/5.94/orchid,6/6.13/orchid}{
  \draw[\col,line width=2.7pt] (\l,0)--(\r,0);}
 \draw[<->,copper] (3.35,1.56)--(4.9,1.56);
 \node[txt,anchor=east] at (3.23,1.56){Distance to zero};
\end{tikzpicture}
\caption[Charging a lateral interval to one ancestor]{The central
interval is drawn on each row. The colored pieces leave the
central chain at different depths. Only a few descendants are
drawn. Inside each descending column the sum of lengths decreases
geometrically, while the same distance bound continues to work.}
\label{fig:lastancestor}
\end{bookfigure}

\section{The inverse on a larger interval}
An inverse of the diffeomorphic part on $[f_n(0),1]$ cannot yet be evaluated at $-1$.
The missing input to the forward diffeomorphic part is negative. The folding map will only be evaluated on its ordinary real domain.

\begin{definition}[Full inverse]\label{def:inverse}
Extend the initial $\phi$ across zero, preserving the $C^s$
regularity and the positive derivative. Write
$L_n=f^{q_n-1}|_{I_{n,1}}$ for the lateral branch onto $I_{n,0}$.
For large $n$ set
\begin{equation}\label{real:full}
 \psi_n(y)=|a_n|^{-u}\,\phi^{-1}\big(L_n^{-1}(a_n y)\big),
 \qquad -1\le y\le1 .
\end{equation}
We call this the \dfn{full inverse} of the diffeomorphic part. Its inverse on
$[\psi_n(-1),1]$ is the \dfn{full diffeomorphic part}. We use $\phi_n$ on this
larger interval as well when the extension has been specified.
\end{definition}
In fact $I_{n,1}$ contains $c$ and has length tending to zero. It
is therefore in the image of the extended initial diffeomorphic part for all
large $n$. The orientation of $L_n$ is $\sgn a_n$, so $\psi_n$
is increasing. At $y=f_n(0)$ it takes the value zero and at $1$
it takes the value $1$. Since $-1<f_n(0)<0$, we have
$\psi_n(-1)<0$. These inequalities follow from recurrence and
nonperiodicity. A value $-1$ would go straight to $1$, and a
nonnegative critical value would leave the critical orbit
monotone on the increasing branch. Substitution in
\eqref{real:full} proves $\psi_n\circ\phi_n=\id_J$.

The inverses are consistent when grouped in blocks. For example,
if $a$ is the signed endpoint of a step at level $n$, with
lateral branch $L$ in that level's coordinates, then
\begin{equation}\label{real:psistep}
 \psi_{n+1}(y)=|a|^{-u}\psi_n\big(L^{-1}(ay)\big).
\end{equation}
To see this, follow the preimage of $a_na y$ until it has
crossed all but the first block of length $q_n$, and divide by
$a_n$. The resulting point is $L^{-1}(ay)$. The remaining
inverse is exactly \eqref{real:full} at depth $n$. The two
normalizations multiply to $|a_na|^{-u}$. This computation holds
on the entire interval $I$, including the part below the
critical value.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \draw[axisline,->] (0,.6)--(13.9,.6);
 \draw[axisline,->] (0,3.3)--(13.9,3.3);
 \draw[second,line width=2.85pt] (.35,.6)--(4.9,.6);
 \draw[primary,line width=2.85pt] (4.9,.6)--(13.3,.6);
 \draw[second,line width=2.85pt] (.35,3.3)--(2.75,3.3);
 \draw[primary,line width=2.85pt] (2.75,3.3)--(13.3,3.3);
 \foreach \x/\l in {.35/-1,2.75/{f_n(0)},13.3/1}{
    \node[above=4pt] at (\x,3.3){$\l$};}
 \foreach \x/\l in {.35/{\psi_n(-1)},4.9/0,13.3/1}{
    \node[below=4pt] at (\x,.6){$\l$};}
 \draw[move] (.35,3.17)--(.35,.75);
 \draw[move] (2.75,3.17)--(4.9,.75);
 \draw[orbit] (13.3,3.17)--(13.3,.75);
 \node[align=center] at (8.75,2.15){$\psi_n$\\[3pt]$\displaystyle y\mapsto
 |a_n|^{-u}\phi^{-1}(L_n^{-1}(a_n y))$};
 \node[txt,anchor=west] at (6.5,3.8){Phase interval};
 \node[txt,anchor=west] at (7.3,.1){Coordinate of the diffeomorphic part};
\end{tikzpicture}
\caption[Completing the inverse]{The green restriction is the
ordinary inverse of the diffeomorphic part. The orange part uses the lateral branch
over the rest of the phase interval and a short extension of the
initial smooth diffeomorphic part. The normalized extension has positive
length in the limit.}\label{fig:full}
\end{bookfigure}

\section{Deleting the smooth pieces}
We normalize an interval and its image to $[0,1]$ by affine
maps. Choose their orientations so that each piece of the
product is increasing. Derivatives in the next statement are
taken after this normalization.

\begin{lemma}[One short piece]\label{real:piece}
\lean{mapping/Universality/ZoomChart,mapping/Universality/ZoomMean,mapping/Universality/ZoomSlope,mapping/Universality/ZoomBound,mapping/Universality/ZoomFamily,mapping/Universality/ZoomInverse,mapping/Universality/ZoomPowers,mapping/Universality/ZoomPair,mapping/Universality/ZoomReflection,mapping/Universality/ZoomDistance,mapping/Universality/ZoomLateral,mapping/Universality/ZoomDisk,mapping/Universality/ZoomComplexSlope,mapping/Universality/ZoomComplex,mapping/Universality/ZoomExtension,mapping/Universality/ZoomEstimate}
Let $s\ge3$ be an integer.
\begin{enumerate}
\item If $g$ is a fixed $C^s$ diffeomorphism on a compact interval,
its restriction to an input of length $l$, after normalization,
is within $C_g l$ of the identity in $C^s$. The same holds for
the inverse. The absolute value of the logarithm of either
normalized derivative is at most $C_g l$.
\item On an interval of positive distance from zero the corresponding
normalized power and inverse power are, up to simultaneous
reflections,
\begin{equation}\label{real:powers}
 P_{u,d}(t)=\frac{(1+dt)^u-1}{(1+d)^u-1},\qquad
 P_{u,d}^{-1}(t)=\frac{\big(1+((1+d)^u-1)t\big)^{1/u}-1}{d},
\end{equation}
where $d$ is the input length of the forward power divided by
the distance from zero. For $d$ in a fixed bounded interval
of nonnegative numbers the two maps are within $C_s d$ of the
identity in $C^{s+1}$, and their log derivatives have absolute
value at most $C_s d$. On a fixed complex neighborhood of $J$
their $C^1$ distances from the identity are at most $C_s d$.
\end{enumerate}
\end{lemma}
\begin{proof}
For an increasing restriction $[x,x+l]$ write the normalized map as
\[
 \frac{g(x+lt)-g(x)}{g(x+l)-g(x)} .
\]
The denominator is at least $l\min |g'|$ in modulus. The
derivative is the ratio of $g'(x+lt)$ to the mean derivative,
and this differs from one by at most $l\sup|g''|/\min|g'|$.
The log estimate follows by integrating $g''/g'$ on the
input. Derivatives of order $j\ge2$ are bounded by
$l^{j-1}\sup|g^{(j)}|/\min|g'|$. Integrating the first
derivative error bounds the value error. Apply the same
argument to the inverse, whose input length is at most
$l\sup|g'|$. Simultaneous reflections preserve the bounds.

For the powers divide the input coordinate by its least
modulus. Both apparent singularities at $d=0$ are removable
with limiting map the identity. For example
\[
 P_{u,d}(t)=t\,
  \frac{\int_0^1(1+dtr)^{u-1}\,\dd r}
       {\int_0^1(1+dr)^{u-1}\,\dd r}.
\]
For the inverse replace $d$ by $(1+d)^u-1$ and $u$ by $1/u$
in this integral formula. On a sufficiently small complex
tube about $J$ the arguments of all powers lie in the right
half-plane, uniformly on the compact parameter set. Real
derivatives are positive. Differentiate once in $d$ and use
compactness on a smaller closed tube to get all asserted
bounds by integration in $d$.
\end{proof}

\begin{lemma}[Products with summable errors]\label{real:products}
\lean{mapping/Universality/PieceJets,mapping/Universality/PieceProducts,mapping/Universality/PieceChain,mapping/Universality/PieceDifference,mapping/Universality/PieceList,mapping/Universality/PieceGrowth,mapping/Universality/PieceDeletion}
Let $g_1,\ldots,g_m$ be increasing diffeomorphisms of $J$ onto
itself, with
\[
 \norm{g_i-\id}_s+\sup_J|\log g_i'|\le e_i,\qquad
 \sum_i e_i\le E_*.
\]
All partial compositions have $C^s$ norms bounded in terms of
$s,E_*$ alone, and derivatives between $e^{-E_*}$ and $e^{E_*}$.
Suppose a sublist, called the retained pieces, satisfies the same
hypotheses through order $s+1$. If $G$ is the full composition
and $\widetilde G$ the composition of the retained pieces in
their original order, then
\begin{equation}\label{real:delete}
 \norm{G-\widetilde G}_s\le C(s,E_*)
                    \sum_{\text{deleted }i}e_i.
\end{equation}
\end{lemma}
\begin{proof}
The log derivatives add along the orbit. For the induction
from $j-1$ to $j$, write $H$ for the product obtained so far.
The term of order $j$ involving $H^{(j)}$ in $(g_i\circ H)^{(j)}$
is $(g_i'\circ H)H^{(j)}$. Each other term involves a derivative
of $g_i$ of order at least two multiplying a product of lower
derivatives of $H$. This follows inductively by the product
rule. Consequently
\[
 \norm{(g_i\circ H)^{(j)}}_0
       \le e^{e_i}\norm{H^{(j)}}_0+C(j,E_*) e_i.
\]
Iteration bounds the sum of the errors by $C(j,E_*)e^{E_*} E_*$.
This applies also to sublists. Now delete in order from the
outside, so that the outer product $H_+$ for each deletion
contains only retained pieces. For the inner product $H_-$ put
$w=(g_i-\id)\circ H_-$. We have $\norm{w}_s\le C e_i$.
The difference at this deletion equals
\[
   w\int_0^1 H_+'\big(H_-+t w\big)\,\dd t .
\]
The segment stays in $J$ by convexity, and the integrand has
bounded $C^s$ norm by the $C^{s+1}$ estimate for $H_+$.
The product rule and the triangle inequality prove
\eqref{real:delete}. No bound on the $(s+1)$st derivative of
a deleted piece has been used.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \row in {0,...,3}{
  \draw[axisline,->] (0,3.6-1.13*\row)--(12.5,3.6-1.13*\row);
  \foreach \j in {1,...,3}{
    \node[mathbox,minimum width=13mm,inner sep=4pt] at (4*\j-1,3.6-1.13*\row){$P_{\j}$};
    \pgfmathtruncatemacro{\endpos}{3-\row}
    \ifnum\j>\endpos
       \node[draw=slate!35,fill=white,minimum width=13mm,text=slate] at (4*\j-3,3.6-1.13*\row){$\id$};
    \else
       \node[draw=copper,fill=paper,minimum width=13mm,inner sep=4pt] at (4*\j-3,3.6-1.13*\row){$g_{\j}$};
    \fi}
  \node[txt,anchor=west] at (12.7,3.6-1.13*\row){Step \row};}
 \foreach \i in {0,1,2}{
   \draw[move] (9-4*\i,3.23-1.13*\i)--(9-4*\i,2.84-1.13*\i);}
 \node[txt,anchor=west] at (0,-.65){Input};
 \node[txt,anchor=east] at (12.5,-.65){Output};
\end{tikzpicture}
\caption[Delete from the outside]{Composition runs to the right.
When a smooth piece $g_j$ is removed, only powers and identities
remain to its right. The one extra derivative in the integral
formula is available precisely there.}\label{fig:delete}
\end{bookfigure}

\begin{proposition}[Asymptotic removal of the initial diffeomorphic part]\label{real:removal}
\lean{mapping/Universality/BranchSlices,mapping/Universality/BranchWeight,mapping/Universality/BranchControl,mapping/Universality/BranchRemoval,mapping/Universality/InitialSlices,mapping/Universality/LateralSlices,mapping/Universality/PullbackEndpoints,mapping/Universality/LateralProduct,mapping/Universality/ReturnEndpoints,mapping/Universality/FullProduct,mapping/Universality/FullCoordinates,mapping/Universality/FullInverseFormula,mapping/Universality/ReturnSign,mapping/Universality/FullLength,mapping/Universality/RestoredJets,mapping/Universality/RemovalAtLevel,mapping/Universality/TowerRemoval}
On the full normalized domain of the diffeomorphic part and on the normalized inverse\index[subject]{diffeomorphic part!asymptotic removal}
domain, deleting the smooth pieces changes the maps by $o(1)$
in $C^s$ for an initial $C^s$ diffeomorphic part. The lengths
$1-\psi_n(-1)$ are bounded above and bounded away from zero.
On the resulting products of powers all fixed real $C^k$ norms
are bounded uniformly at large depths.
\end{proposition}
\begin{proof}
The forward product starts with the restriction of the
extended $\phi$ onto $I_{n,1}$. Its subsequent pieces alternate
powers on $I_{n,j}$ with restrictions of $\phi$ whose images
are $I_{n,j+1}$, taking the final subscript modulo $q_n$.
Since the minimum derivative of the extended $\phi$ on the
interval used is positive, the sum of the smooth input lengths
is at most a constant depending on $\phi$ times the sum of
the cycle lengths. It tends to zero. Use Lemma~\ref{real:piece}
and \eqref{real:dsum}. The hypotheses of Lemma~\ref{real:products}
now hold with $E_*$ depending only on the order interval, $B$
and $s$ once the initial contribution is below one. This works
for either order of traversal, using the inverse pieces in the
backward direction.

Write $l_n=1-\psi_n(-1)$. The actual domain of the diffeomorphic part $[0,1]$
has relative length $1/l_n$ in the full domain and its image has
relative length $(1-f_n(0))/2>1/2$ in $I$. The upper derivative
bound in normalized coordinates gives $1/2< e^{E_*}/l_n$,
while $l_n>1$. Restoring the final affine changes therefore
preserves the bounds and the convergence on the actual intervals.
For higher derivatives of the retained products apply
Lemma~\ref{real:piece} with the higher index and then
Lemma~\ref{real:products} again.
\end{proof}

\leanstep{Use an ordered list of normalized restrictions and
a Boolean flag selecting the powers. Prove the uniform estimates
for every sublist. In the deletion proof use induction beginning
at the output. The bound on the sum of relative lengths is a
partition by a \emph{unique} last central ancestor, so no bounded
overlap assertion needs to be formalized.}


\chapter{Towers and their limits}\label{ch:towers}
\chaptermark{Towers and their limits}
\stab{
\isym{u}{u}\isym{phi n}{\phi_n}\isym{psi n}{\psi_n}\isym{H}{\HH}\isymdef{T epsilon J}{T_\epsilon(J)}\isym{Y}{Y}\isymdef{Y i}{Y_i}\isym{sigma}{\sigma}\isymdef{Omega f}{\Omega(f)}\isymdef{K u}{\K_u}\isymdef{O f}{\mathcal O_f}%
$u,\ \phi_n,\ \psi_n$&The current order, the diffeomorphic part and its full inverse at depth $n$.\\
$\HH,\ T_\epsilon(J)$&The upper half-plane and the open complex $\epsilon$-neighborhood of $J$.\\
$Y,\ Y_i,\ \sigma$&A two-sided tower, its marked level at index $i\in\Z$, and the shift $(\sigma Y)_i=Y_{i+1}$.\\
$\Omega(f),\ \K_u$&Limits obtained from one map and the order-$u$ fiber of the closure over all maps and orders.\\
$\mathcal O_f$&The closure of $\{f^j(0):j\ge0\}$ in $I$.\\
}
\index[subject]{tower}\index[subject]{tower!limit of renormalizations}%
In this chapter we define the towers and obtain them as limits of
renormalizations. If we look only at a single deep renormalization,
we keep its future and forget how we arrived there. This costs us two pieces of information.
One is a sign estimate at the previous level. The other is a space
of vectors which can be continued backwards. We therefore keep as many
preceding levels as we wish, and take a limit only after marking them.

\section{Compactness at a single level}
The initial diffeomorphic part may have just three derivatives. To see analytic
functions in its limit, we first look at the products from which
the smooth pieces have been removed.

\begin{lemma}[Control of a complex neighborhood]\label{real:tube}
\lean{mapping/Universality/ShortRoots,mapping/Universality/NormalizedRoots,mapping/Universality/TubeTracking,mapping/Universality/TubeProducts,mapping/Universality/PowerNeighborhood}
For normalized power products as in Proposition~\ref{real:removal}
with $\sum d_{n,j}\le E$ there is a common $\epsilon>0$ such
that each product, forward or inverse, is holomorphic and uniformly
bounded on $T_\epsilon(J)=\{z:\dist(z,J)<\epsilon\}$. Each inverse
product extends to a univalent map of $\HH$ into $\HH$.
\end{lemma}
\begin{proof}
Take a tube of width $\epsilon_0$ on which the complex bounds
of Lemma~\ref{real:piece} hold for all $0\le d\le E$.
If $z$ is in this tube and $t$ is a nearest point of $J$, the
segment $[t,z]$ is in the tube. For one normalized piece $P$
the derivative bound gives
\[
  \dist(P(z),J)\le |P(z)-P(t)|\le (1+Cd)\dist(z,J).
\]
Consequently all partial products starting in
$T_\epsilon(J)$, $\epsilon=\epsilon_0e^{-CE}/2$, remain in
$T_{\epsilon_0}(J)$. This gives both holomorphy and a uniform
bound in the smaller tube.

In the formula for $P_{u,d}^{-1}$ in \eqref{real:powers} the
inner affine map preserves the upper half-plane for $d>0$.
The principal $u$th root is injective there and has argument
between zero and $\pi/u$. The outer affine map again preserves
the half-plane. With both orientations reversed the first
reflection goes to the lower half-plane, the root stays in
it and the second reflection returns to the upper one. The
limit at $d=0$ is the identity. Composition proves the assertion.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\r/\t/\s in {0/.30/0/{$\epsilon$},5/.49/1/{$(1+Cd_1)\epsilon$},10/.91/2/{$e^{CE}\epsilon$}}{
 \begin{scope}[shift={(\x,0)}]
  \draw[fill=haze,sea] (1,\r)--(3.45,\r) arc[start angle=90,end angle=-90,radius=\r]--(1,-\r) arc[start angle=-90,end angle=-270,radius=\r]--cycle;
  \draw[axisline] (.14,0)--(4.36,0);
  \draw[primary] (1,0)--(3.45,0);
  \node[dot] at (1,0){};\node[dot] at (3.45,0){};
  \draw[second] (2.2,0)--(2.2,\r);
  \draw[guide] (2.2,\r)--(2.2,1.05);
  \node[above] at (2.2,1.08){\s};
  \node[txt] at (2.2,-1.43){\ifcase\t Input\or One piece\or Entire product\fi};
 \end{scope}}
 \draw[move] (4.2,.1)--(5.24,.1);
 \draw[move] (9.25,.1)--(10.01,.1);
\end{tikzpicture}
\caption[A tube that survives the whole product]{After every change
of coordinates the real interval is again $[0,1]$. The orange
segments record upper bounds on the distance to that interval.
The last bound depends on the sum of the relative lengths.}
\label{fig:tube}
\end{bookfigure}

\begin{proposition}[Compactness at a single level]\label{real:single}
\lean{mapping/Universality/NormalSelection,mapping/Universality/PlaneSelection,mapping/Universality/NormalInjectivity,mapping/Universality/RestoredTube,mapping/Universality/TubeJets,mapping/Universality/TubeIdentity,mapping/Universality/AnalyticPair,mapping/Universality/PairSelection,mapping/Universality/SequentialClosure,mapping/Universality/PairCoordinates,mapping/Universality/DeepPairs,mapping/Universality/SingleLevel}
Let $f$ be as in Theorem~\ref{real:bounds} with diffeomorphic part of class\index[subject]{renormalization operator!precompactness}
$C^s$, $s\ge3$. The pairs $(\phi_n,\psi_n)$ on the tail have
compact closure in $C^s(J)\times C^s(I)$. All their limits are
real analytic with holomorphic extensions bounded on common
complex neighborhoods of $J$ and $I$ respectively. The derivatives
on the real intervals are bounded below by a positive constant
independent of $f$ at the limit. Each limiting inverse is
univalent from $\HH$ into $\HH$ and is determined by the actual
limiting diffeomorphic part on $J$.
\end{proposition}
\begin{proof}
Use Proposition~\ref{real:removal}, passing to a subsequence
along which $1-\psi_n(-1)$ converges. The last affine
normalizations have lengths bounded above and below. Thus
Lemma~\ref{real:tube} supplies common tubes after restoring
the scales. On compact sub-tubes the power products have
a subsequence converging with all derivatives. For clarity,
Cauchy's formula gives equicontinuity on a smaller closed
tube, so Arzel\`a--Ascoli and a diagonal argument give local
uniform convergence. The same formula for the derivatives
gives convergence in $C^s$ on the real intervals and proves
holomorphy of the limit. The real error in
\eqref{real:delete} tends to zero, hence this is the limit
of the original diffeomorphic parts and inverses as well. The positive
lower bound on derivatives follows from the product estimates
and the bounded affine rescalings.

For the inverse products conjugate the range half-plane to
the disk by $\zeta\mapsto(\zeta-\ii)/(\zeta+\ii)$ and use
the same compactness argument on $\HH$. On the overlap with
the tube the limit is already known and nonconstant, since
the derivative on $I$ is positive. By the maximum principle the
disk limit stays in the open disk. Undo the conjugacy. If two
distinct interior points had the same limiting value, take a
small disk around the first omitting the second and with no
zero of the difference on its circle. Rouch\'e's theorem
applied after subtracting each approximant's value at the
second point would give a zero inside, contradicting
injectivity. The relation $\psi_n\circ\phi_n=\id_J$ passes
to the limit. It determines the limiting inverse on an
interval of positive length, hence throughout the tube and
the upper half-plane by the identity theorem. In particular
the choice of extension of the initial smooth diffeomorphic part has
disappeared.
\end{proof}

\begin{remark}[Which functions are holomorphic?]\label{real:analyticwhere}
The assertion about tubes concerns the approximants made of
powers and the limiting functions. For the actual diffeomorphic parts
before taking the limit we have $C^s$ compactness. Also, an
analytic limiting diffeomorphic part at a nonintegral order need not make
the phase map analytic at zero. At even orders it does.
\end{remark}

\section{A strict Schwarzian bound}\index[subject]{Schwarzian derivative!strict bound}
Deleting all the powers would lose a sign. One of them has
a size independent of the number of factors.
\begin{lemma}[One power survives]\label{real:Sch}
\lean{mapping/Universality/LargeChild,mapping/Universality/AffineCurvature,mapping/Universality/PowerCurvature,mapping/Universality/SmoothCurvature,mapping/Universality/SliceCurvature,mapping/Universality/ProductCurvature,mapping/Universality/DeepCurvature,mapping/Universality/LimitCurvature,mapping/Universality/DeepDerivatives,mapping/Universality/SurvivingPower}
There is $\gamma>0$, uniform for the order and period ranges
under consideration, such that on every sufficiently deep
full inverse of a single map
\[
                  \inf_I \Sch\psi_n\ge\gamma .
\]
In particular the limiting full diffeomorphic parts have strictly negative
Schwarzian throughout their full real domains.
\end{lemma}
\begin{proof}
Take any lateral child in the last central parent $I_{n-1,0}$.
Its length is at least $\eta|I_{n-1,0}|$.
It is a lateral interval of the depth $n$ cycle, so there is
a power restriction on the whole of it in the full forward
product. Write $l$ for this child's length, and $x$ for the
original input in it. In normalized input coordinates its
Schwarzian is
\[
                  -\frac{u^2-1}{2}\frac{l^2}{x^2}
           \le -2(u^2-1)\eta^2,
\]
since $|x|\le |I_{n-1,0}|/2$. Affine output changes do not
affect the Schwarzian. All other power terms are negative.
By \eqref{real:schwarz} each appears multiplied by the square
of the derivative of the preceding product, bounded below by
Lemma~\ref{real:products}. Equivalently, invert the retained
product, whose derivative and inverse derivative are bounded,
and use \eqref{real:schwarz} again. The change from $J$ to $I$
in the inverse input contributes a fixed factor $1/4$.
We obtain a uniform strictly positive lower bound for the
retained inverse. The $C^3$ error from deletion is $o(1)$ and
the real first derivatives stay away from zero. The Schwarzian
is continuous under these conditions. Halve the lower bound.
\end{proof}

\section{Limits of towers}
For the next definition the order $u$ is part of the data.
At a level with a full inverse, record the increasing diffeomorphic part
on $J$, the inverse on $I$, the prime type, the signed endpoint
and the two ends of each full interval in its first step.
Use the $C^3$ norms, the discrete metric on the types and the
usual topology on all numerical coordinates. Put distance one
between different types and otherwise use the minimum of one
and the sum of these distances, including the distance between
orders. Call the resulting distance $d_{\rm lev}$. Each marked
level is measured in its own coordinates on $I$.

\begin{definition}[Limit towers]\label{def:tower}
A marked tower $Y=(Y_i)_{i\in\Z}$ of order $u$ obtained from\index[subject]{tower|textbf}
a single map $f$ is a coordinatewise limit of the levels at
depths $n_k+i$, with the \emph{same} $n_k\to\infty$ for every
fixed $i$. The set of these limits is $\Omega(f)$. On two-sided
sequences we use the metric
\begin{equation}\label{real:metric}
        d_{\rm seq}(Y,Z)=
        \frac13\sum_{i\in\Z}2^{-|i|}d_{\rm lev}(Y_i,Z_i).
\end{equation}
Take the closure of the union of the sets $\Omega(f)$,
over all initial maps as in Theorem~\ref{real:bounds} and orders
$u\ge2$, at the fixed period bound $B$. Denote its fiber at
order $u$ by $\K_u$. Its members will also be called marked
limit towers. Write $\sigma$ for the left shift. When starting
from $Y$, write $f_i,\phi_i,\psi_i$ for the map, diffeomorphic part and
full inverse in $Y_i$. Thus $i$ may now be negative.
\end{definition}
The sum in \eqref{real:metric} is at most one. On either tail
$|i|>m$ the total contribution is at most $2^{1-m}/3$, so
convergence is precisely convergence on each fixed finite
window. The shift and its inverse are both $2$-Lipschitz.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \y/\s/\nn in {3.6/3/1,2.55/5/2,1.5/7/3}{
   \draw[axisline,->] (0,\y)--(9.7,\y);
   \fill[haze] (\s-1.22,\y-.32) rectangle (\s+1.22,\y+.32);
   \foreach \x in {0,...,18}{\fill[ink!46] (.5*\x,\y) circle[radius=.04];}
   \foreach \i in {-2,...,2}{\fill[sea] (\s+.5*\i,\y) circle[radius=.065];}
   \node[hot] at (\s,\y){};
   \node[txt,anchor=west] at (10,\y){Depth $n_{\nn}$};
   \draw[move] (\s,\y-.14)--(\s,\y-.42);}
 \draw[axisline,<->] (1,0)--(9,0);
 \foreach \i in {-3,...,3}{
   \node[draw=sea,fill=haze,inner sep=3pt] at (5+1.05*\i,0){$Y_{\i}$};}
 \draw[move] (7,1.06) to[out=-95,in=45] (5.25,.36);
 \node[txt,anchor=west] at (10,0){Limit, recentered};
 \node[txt,anchor=west] at (0,4.23){One orbit, three observation times};
\end{tikzpicture}
\caption[One subsequence for the entire tower]{The orange point is
reindexed as zero. A radius-two window is shown on the three
rows. Take a diagonal subsequence over all window radii. An
unrelated extraction at each time would lose the return equations.}
\label{fig:markedwindows}
\end{bookfigure}

\begin{theorem}[Compactness of the space of towers]\label{real:compact}
\lean{mapping/Universality/CompactMarkedFamily,mapping/Universality/FamilyRepresentatives,mapping/Universality/MarkedSteps,mapping/Universality/MarkedConvergence,mapping/Universality/WindowGeometry,mapping/Universality/LimitTowerGeometry,mapping/Universality/HigherMarks,mapping/Universality/RealConsequences}
The union of the $\K_u$ over a compact interval of orders is\index[subject]{tower!compactness}
compact and invariant under both shifts. Every level in it has
the following properties.
\begin{enumerate}
\item All full return identities, including \eqref{real:psistep},
hold. The types are prime. At every finite depth the geometry
bound of Theorem~\ref{real:bounds} holds.
\item The diffeomorphic parts and full inverses have the analytic extensions
and univalence of Proposition~\ref{real:single}, with the uniform
lower derivative bounds and the strict sign of Lemma~\ref{real:Sch}.
Convergence on the family implies convergence on smaller complex
neighborhoods and in every fixed finite $C^k$ norm.
\item Zero is recurrent and nonperiodic. Every periodic orbit is
repelling, including the endpoint $1$. The set $\mathcal O_{f_i}$
lies in $(-1,1)$, contains no periodic point and contains no
pair $x,-x$ with $x\ne0$.
\end{enumerate}
The same recurrence and orbit exclusions hold for each initial
map. The Schwarzian sign and repulsion of all cycles hold on
its tail. If its diffeomorphic part is $C^s$, its marked levels are precompact
in $C^s$ on that tail.
\end{theorem}
\begin{proof}
Start with a single map. At each index the pairs of functions
are precompact by Proposition~\ref{real:single}. There are
finitely many possible types and a bounded number of interval
endpoints in $I$. Extract a diagonal subsequence. The lengths
in each fixed depth $h$ of a window are at least $2\eta^h$.
For a fixed index the bound holds after passing to the tail
of the subsequence. Thus intervals cannot collapse. Their
relative order and their disjoint interiors persist. Every
strictly positive gap in the limit is the limit of positive
gaps, so it obeys the same bound. The lateral positions are
separated from zero by the central radius. The return identities
pass to the limit by continuity of composition, the positive
lower derivative bounds on regular branches and
\eqref{real:radii}. In particular one can pass to inverse
branches either by monotone inversion or by passing to both
identities defining the inverse.

At any fixed positive time take a depth with larger period.
The corresponding image of zero is in a lateral interval, at
positive distance from zero. At the period itself zero returns
within the central radius, tending to zero with the depth.
Thus the critical orbit is recurrent and nonperiodic. As in
Chapter~\ref{ch:geometry} the critical value is strictly between
$-1$ and zero. Each time has a nonzero sign, and the limit
word is the one prescribed by the recorded types by the
finite division rule of Chapter~\ref{ch:words}. Those types
are prime, since they are eventually constant at any fixed
index. Proposition~\ref{real:symbolic} now excludes any
additional shorter period.

For any of the maps just considered the forward closure of zero
is contained in each closed union of cycle intervals. Every
point in that union visits the central interval in at most
one turn. This remains true at a shared endpoint, since the
forward inclusions hold for both labels. A finite orbit in
the critical closure would therefore meet arbitrarily small
central intervals and contain zero. This rules out periodic
points. It also excludes the two endpoints of $I$ and all
points eventually mapping to periodic points, since the
closure is forward invariant. In particular it avoids the
endpoints of each full interval. A lateral endpoint eventually
maps to a central endpoint, and the latter maps to the marked
periodic orbit.

Suppose two different points of this closure had the same
image. Take the cycle mesh smaller than their separation.
They lie in the interiors of different intervals. Their
images lie in the successors of these intervals, which are
distinct. A common point of the successors must be a shared
endpoint, already excluded. Thus $f$ is one-to-one on this
closure, which proves the assertion about opposite pairs by
evenness. The same reasoning works for the original map, using
the shrinking mesh on its tail.

By Lemma~\ref{real:Sch} and \eqref{real:xf} the phase map has
negative Schwarzian on both regular branches. By
Lemma~\ref{real:singer} every interior cycle repels. At the
next level the derivative at the fixed endpoint $1$ is the
multiplier of the preceding renormalization at its interior marked
endpoint. This is greater than one, also when the return
period is a multiple of the point's least period. For a tower
we can always use this preceding level. For a single map start
one step later. Repulsion also identifies the limiting endpoint
with the maximal one by Proposition~\ref{real:usual}.

Finally vary the initial map and order after taking the indicated
limits. The analytic functions have common bounds on common
neighborhoods, using a slightly larger compact interval of orders
at the ends. The half-plane argument of
Proposition~\ref{real:single} applies again. Diagonal compactness
and the same verification of each finite window prove all the
assertions on the closure. Analytic uniqueness ensures that,
when the marked data converge, all convergent subsequences on
a smaller tube have the very same limit. This proves convergence
there and in every real $C^k$ norm. Moving the centers one
place in either direction proves shift invariance before taking
the closure and hence afterwards.
\end{proof}

\begin{remark}[Uniform finite marks]\label{real:uniform}
Fix any finite list of times. On a compact range of orders
the signed endpoints for one step, the distances of the lateral
branches from zero, the distances of all critical images in
the list from zero and the excess of every marked multiplier
over one have positive lower bounds, using absolute values for
signed quantities and taking positive times for critical images.
Each assertion is the minimum of a continuous positive function
on finitely many compact pieces. In particular the marked
endpoint equation is uniformly simple for a \emph{fixed} return
block. We have made no such claim for all individual periodic
orbits at once.
\end{remark}

\section{Recurrence of towers}
There is a modest recurrence statement we can prove before
knowing whether the coding is one-to-one. We will use it to
solve a linear equation without choosing a preferred orbit.

\begin{definition}[Chains]
An $\epsilon$-chain in $\K_u$ is a list $Y^0,\ldots,Y^m$ with\index[subject]{chain recurrence!in a fiber}
$d_{\rm seq}(\sigma Y^j,Y^{j+1})<\epsilon$ for $0\le j<m$.
It is cyclic if $m>0$ and $Y^m=Y^0$. Chain recurrence means
that each point belongs to a cyclic chain for every $\epsilon>0$.
\end{definition}

\begin{lemma}[A return with small jumps]\label{real:omega}
\lean{mapping/Universality/Accumulation,mapping/Universality/LongChains}
Let $H$ be a continuous self-map of a metric space. Suppose
the forward orbit of $z$ has compact closure. Denote its set
of accumulation points along times tending to infinity by
$\Omega$. Then $\dist(H^nz,\Omega)\to0$, and for any two
points of $\Omega$ there is an $\epsilon$-chain in $\Omega$
from the first to the second, of arbitrarily large length,
for every $\epsilon>0$.
\end{lemma}
\begin{proof}
The closed tails of the orbit are nested compact sets with
intersection $\Omega$. If the distances failed to go to zero,
a convergent subsequence outside a fixed neighborhood would
have its limit in that intersection. Now take
$0<\delta<\epsilon/2$ so that points of the compact orbit
closure at distance less than $\delta$ have images within
$\epsilon/2$. Take a late visit within $\delta$ of the first
point and an arbitrarily later one within $\delta$ of the
second, with the whole intervening string within $\delta$
of $\Omega$. Replace its endpoints by the two given points
and the intervening ones by points of $\Omega$ at distance
less than $\delta$. Each jump is smaller than
$\epsilon/2+\delta$. This proof controls the largest error
independently of the number of jumps.
\end{proof}

\begin{proposition}[Recurrence in a fixed fiber]\label{real:chains}
\lean{mapping/Universality/CompactOrbit,mapping/Universality/CompactFamily,mapping/Universality/FiberRecurrence,mapping/Universality/RealConsequences}
For every $u\ge2$ the restriction of $\sigma$ to $\K_u$ is
chain recurrent.
\end{proposition}
\begin{proof}
For a single map delete the initial levels without full inverses
and fill the past by repetitions of the first remaining mark.
The resulting two-sided sequence has precompact forward shift
orbit by Theorem~\ref{real:compact} and diagonal extraction. Its
limit set is exactly $\Omega(f)$, independently of the filling.
Lemma~\ref{real:omega} supplies cyclic chains in $\Omega(f)$.

For the closure let $Y^j\in\Omega(f^{[j]})$ tend to $Y\in\K_u$,
where $f^{[j]}$ denotes the $j$th initial map, of order $u_j\to u$.
We claim
\[
   \sup_{Z\in\Omega(f^{[j]})}\dist(Z,\K_u)\longrightarrow0 .
\]
Otherwise a sequence of witnesses has by compactness a subsequence
converging to a marked tower of order $u$ still at a positive
distance from $\K_u$. The definition of the joint closure
puts that tower in $\K_u$. In a cyclic $1/j$-chain through
$Y^j$ replace the common first and last point by $Y$ and
every other point by a nearest point in $\K_u$. The maximal
displacement tends to zero by the claim. Since the shift is
$2$-Lipschitz the maximal jump tends to zero as well.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \draw[sea,fill=haze] (.1,.42) to[out=12,in=199] (4.8,.55) to[out=10,in=185] (9.8,1.1) to[out=-10,in=170] (13.45,.48)
 -- (13.45,-.24) to[out=170,in=-10] (9.8,.38) to[out=185,in=10] (4.8,-.17) to[out=199,in=12] (.1,-.3)--cycle;
 \foreach \x/\y/\h in {.7/.14/2.86,3.51/.03/2.37,6.67/.52/3.1,9.62/.7/2.61,12.61/.24/2.93}{
   \node[hot] at (\x,\h){};
   \draw[guide,->] (\x,\h-.18)--(\x,\y+.2);
   \node[dot] at (\x,\y){};}
 \draw[move] (.89,2.83)--(3.32,2.405);
 \draw[move] (3.7,2.41)--(6.48,3.06);
 \draw[move] (6.86,3.07)--(9.43,2.64);
 \draw[move] (9.81,2.63)--(12.42,2.91);
 \draw[orbit] (.89,.14)--(3.32,.03);
 \draw[orbit] (3.7,.06)--(6.48,.49);
 \draw[orbit] (6.86,.53)--(9.43,.69);
 \draw[orbit] (9.81,.67)--(12.42,.28);
 \node[txt,anchor=west] at (0,3.7){A long segment of the orbit};
 \node[txt,anchor=west] at (0,-.88){A chain in the limit set};
 \node[txt,anchor=east] at (13.45,-.88){One jump costs less than $\epsilon$};
\end{tikzpicture}
\caption[Replacing a long orbit by a chain]{Move each point separately.
Only two displacements enter any one jump. The drawing displays
successive times horizontally and exaggerates the displacements.
The replacement need not be a continuous projection.}\label{fig:chain}
\end{bookfigure}

\begin{proposition}[Every past occurs]\label{real:everypast}
\lean{mapping/Universality/MarkedLevels,mapping/Universality/MarkedFamilyClosure,mapping/Universality/TypeReadout,mapping/Universality/RealConsequences}
The map which reads the types is a continuous surjection\index[subject]{tower!realization of the past}
$\K_u\to\Theta_B^{\Z}$ intertwining the shifts.
\end{proposition}
\begin{proof}
Fix a two-sided list $\tau=(\tau_i)_{i\in\Z}$. Concatenate the
finite words $\tau_{-k},\ldots,\tau_k$ for $k=1,2,\ldots$,
in this order. Proposition~\ref{real:symbolic} realizes the
concatenation by a single pure power of order $u$. Take the
centers of these words as observation times and a converging
subsequence of marked windows. Each fixed index has eventually
the required symbol. The limit belongs to the single-map
limit set and realizes $\tau$. Continuity follows from the
discrete type coordinate and equivariance from the definition
of $\sigma$.
\end{proof}

May we choose the map before prescribing the past? There
are uncountably many two-sided lists as soon as there are
two types. Still, there are only finitely many tests of any
given length. We can arrange to pass all these tests along
one orbit.

\begin{proposition}[One map displays every list]\label{real:oneorbit}
\lean{mapping/Universality/AllPasts,mapping/Universality/PowerRealization,mapping/Universality/CompactOrbit,mapping/Universality/TypeReadout,mapping/Universality/RealConsequences}
Fix the order $u$ and the bound $B$ as in\index[subject]{tower!realization by one orbit}
Proposition~\ref{real:symbolic}. There is a pure power $p_c$
of this order for which the type map carries $\Omega(p_c)$
onto $\Theta_B^{\Z}$.
\end{proposition}
\begin{proof}
For each integer $n\ge0$, enumerate the words on
$[-n,n]\cap\Z$ by $j\ge0$, allowing repetitions. Assign to
each pair $(n,j)$ a different integer $k\ge n$. For example,
order the pairs by increasing $n+j$ and then by increasing
$j$, starting the count at zero. Before the first pair of
sum $n+j$ we have seen at least $n+j$ pairs.

At the successive positions
\[
              k^2,\ k^2+1,\ \ldots,\ (k+1)^2-1
\]
we have room for $2k+1$ symbols. Place the chosen word
symmetrically about $k^2+k$, and fill the remaining positions
with any one type. These intervals partition the nonnegative
integers. Apply Proposition~\ref{real:symbolic} to the resulting
combinatorics and fix a realizing $p_c$.

Given a two-sided list $\tau$, for each $n$ take one occurrence
of its restriction to $[-n,n]\cap\Z$ in this construction.
The corresponding centers tend to infinity since $k\ge n$.
At every fixed integer position the type seen from the center
eventually equals the corresponding type of $\tau$.
Theorem~\ref{real:compact} gives a converging subsequence
of the marked windows. Its limit lies in $\Omega(p_c)$ and
has the required types.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=.52cm,y=1cm]
\foreach \k in {0,1,2,3,4}{
  \pgfmathtruncatemacro{\leftedge}{\k*\k}
  \pgfmathtruncatemacro{\rightedge}{(\k+1)*(\k+1)}
  \pgfmathtruncatemacro{\centerpos}{\k*\k+\k}
  \fill[haze] (\leftedge-.46,-.35) rectangle (\rightedge-.54,.35);
  \foreach \i in {0,...,\k}{
    \fill[sea] (\centerpos+\i,0) circle[radius=1.6pt];
    \fill[sea] (\centerpos-\i,0) circle[radius=1.6pt];}
  \node[hot] at (\centerpos,0){};
  \node[txt,above] at (\centerpos,.47) {$\centerpos$};
  \draw[guide] (\leftedge-.5,-.62)--(\leftedge-.5,.48);}
\draw[guide] (24.5,-.62)--(24.5,.48);
\foreach \i in {18,...,22}{
  \draw[sea,thick] (\i,-.37)--(\i,-.51);}
\draw[sea,thick] (18,-.51)--(22,-.51);
\draw[move] (20,-.55)--(20,-1.15);
\foreach \i in {-2,-1,0,1,2}{
  \node[draw=sea,fill=haze,inner sep=3pt] at (20+2.1*\i,-1.58){$\tau_{\i}$};}
\node[txt,anchor=west] at (-.4,-1.58){A radius-two test in a block of radius four};
\end{tikzpicture}
\caption[One future for every past]{The centers of the first
five blocks are marked in orange. In the last block we have
specified only the five central symbols. We can satisfy a
larger test farther along the same orbit.}\label{fig:allpasts}
\end{bookfigure}

\begin{remark}[What is left of the coding problem]
The concatenation argument does not compare two limits with the
same symbols. The chain argument does not supply periodic towers
either. We next need a quantitative estimate to correct small
errors in the return equations. After that correction we shall follow an entire tail of a
single map by a single tower, even for an aperiodic itinerary.
\end{remark}

\leanstep{Work on a product of marked levels, including a coordinate
for the order. Define the joint closure once and the fiber by
intersection with a closed level set. First prove the compact
tail and chain lemmas for an arbitrary metric space. Projection
to a nearest point can be replaced by a choice within twice
the distance plus $1/j$, which avoids making any selection
continuous.}

\section{Recovering the past from a single map}\label{om:past}
\index[subject]{renormalization operator!injectivity}%
\stab{
\isymdef{omega R f}{\omega_R(f)}\isym{Omega f}{\Omega(f)}\isymdef{Omega ell B}{\Omega_{\ell,B}}\isymdef{pi}{\pi}\isym{sigma}{\sigma}\isym{U}{U}\isym{V}{V}\isym{h}{h}\isym{F}{F}\isym{G}{G}\isymdef{L f}{L_f}\isymdef{L g}{L_g}%
$\omega_R(f),\ \Omega(f)$&Limits of the maps and limits of the marked windows of the same orbit.\\
$\Omega_{\ell,B}$&Union of the ordinary limit sets at order $\ell$ and step periods at most $B$.\\
$\pi,\ \sigma$&Projection to the central map and shift of the marked levels.\\
$U,V,\ h$&Two inverse branches in the upper half-plane and the local change of argument $V^{-1}\circ U$.\\
$F,G,\ L_f,L_g$&Rescaled maps and the radii of their original intervals in return coordinates.\\
}
Knowing all the levels of a tower gives us its predecessor by a shift.
If we know just one accumulation point of the renormalizations, can
we recover the preceding map? Recall the definition of $\omega_R(f)$
in Section~\ref{om:main} and the signed normalization in \eqref{dyn:R}.

\begin{theorem}[The preceding map]\label{om:omega}
\leancurrent{mapping/Universality/OmegaIntervalK,mapping/Universality/OmegaHomeomorphism,mapping/Universality/OmegaReading,mapping/Universality/OmegaGraph,mapping/Universality/OmegaIndependence,mapping/Universality/OmegaJet,mapping/Universality/OmegaForward,mapping/Universality/OmegaPredecessor}
Fix a real order $\ell\ge2$ and an integer $B\ge2$. Suppose $f$ satisfies\index[subject]{preceding map}\index[subject]{omega-limit set!invertibility of renormalization}
\eqref{dyn:normal}, is infinitely renormalizable,
its step periods are bounded by $B$, and $\phi\in C^s(J)$ for an
integer $s\ge3$. Write $\omega_R(f)$ for the set of limits of $R^{n_k}f$
as $n_k\to\infty$, using $C^s$ convergence of the diffeomorphic parts.
Then $R$ restricts to a homeomorphism of $\omega_R(f)$ onto itself.
In fact, if two points of such limit sets, even for different initial
maps of the same order, have equal renormalizations, they coincide.
\end{theorem}

The analytic argument of de Melo and van Strien \cite[Ch.~VI,
Prop.~1.1]{dMvS}, also used for extended maps by Smania
\cite[Lemma~2.1 and Prop.~2.2]{SmSol}, compares the two return iterates
on a larger interval and recovers the original germ at a repelling
endpoint. At a real critical order we can still take the root of the
iterate at that endpoint. The difficulty comes earlier. The larger
interval contains points that visit zero before the return. At any
such point an identity on one side need not extend by the real
analytic identity theorem.

The extra information we use is available at an accumulation point.
By Proposition~\ref{real:single} and Theorem~\ref{real:compact} its diffeomorphic
part is real analytic, and the inverse of that part extends to a
univalent self-map of the upper half-plane $\HH$. All periodic points
repel, including the endpoint, and the critical orbit has no repetitions.
We first isolate the consequence of univalence that lets us cross a fold.
In Section~\ref{om:analytic} we use the recovered history to obtain
hyperbolicity in analytic coordinates, with stable codimension one.

\subsection{A germ with a rotational symmetry}\index[subject]{rotational symmetry}

Suppose two inverse branches have the same value at zero. We compare
their arguments close to zero. If this change of argument respects
one nonreal rotation, we can follow it out along an entire real ray.
The ray after rotation stays inside the
half-plane, where we still have both inverse branches.

\begin{lemma}[A change of argument]\label{om:rotation}
\leancurrent{mapping/Universality/OmegaRotation,mapping/Universality/OmegaComparison,mapping/Universality/OmegaMaximum,mapping/Universality/OmegaBoundary,mapping/Universality/OmegaRayLimit,mapping/Universality/OmegaRayDomain,mapping/Universality/OmegaRay,mapping/Universality/OmegaSeam}
Let $U,V:\HH\to\HH$ be holomorphic and univalent. Suppose they extend
holomorphically across zero, are real on a real neighborhood of zero,
and satisfy $U(0)=V(0)$ and $U'(0),V'(0)>0$.
Let $h=V^{-1}\circ U$ be the local germ fixing zero. If, for some
nonreal $\lambda$ of modulus one,
\[
                         h(\lambda z)=\lambda h(z)
\]
as germs, then $h(z)=h'(0)z$.
\end{lemma}

\begin{proof}
Conjugating the identity if necessary, take $\Im\lambda>0$. The two
identities available near the positive real axis are
\begin{equation}\label{om:pair}
 U(t)=V(h(t)),\qquad U(\lambda t)=V(\lambda h(t)).
\end{equation}
We shall use the second to continue $h$ and the first to exclude a
finite endpoint of continuation.

\smallskip\noindent\emph{Continuation along a ray.}
Continue the increasing real germ along its maximal positive interval
$(0,T)$ using the second identity. As long as both arguments are
positive and finite, the formula
\[
              h(t)=\lambda^{-1}V^{-1}(U(\lambda t))
\]
gives a holomorphic germ with nonzero derivative. Its real values
persist by reflection. Let $(0,S)$ be its range. If both $T$ and $S$
were finite, then $U(\lambda T)=V(\lambda S)$ would continue the
germ past $T$ with positive derivative.

Write $k$ for the inverse of this real continuation. The first identity
in \eqref{om:pair} gives
\begin{equation}\label{om:ordinary}
                         U(k(w))=V(w)
\end{equation}
on the upper side of $(0,S)$. Indeed, around each point of this interval
the holomorphic germ $k$ takes a small upper half-disk into $\HH$,
since its real derivative is positive. These half-disks overlap along
each compact subinterval. Analytic continuation from zero proves
\eqref{om:ordinary} throughout their union. We have made no assumption
that $U$ or $V$ extends across the entire real axis.

\smallskip\noindent\emph{Can a finite argument correspond to infinity?}
Suppose $T<\infty$ and $S=\infty$. Then
\[
              V(\lambda r)=U(\lambda k(r))\longrightarrow
              b:=U(\lambda T)\in U(\HH)\qquad(r\to+\infty).
\]
In fact $V(rz)\to b$ locally uniformly for $z\in\HH$. To see this,
compose with a Cayley map onto the disk and use normality. Every
subsequential limit is constant on the ray $\lambda(0,\infty)$,
so the identity theorem gives the same constant everywhere.

Choose $\delta>0$ so small that $\lambda e^{i\theta}\in\HH$ for
$|\theta|\le\delta$. For some $M>0$ we can consequently define
\[
 k_*(w)=\lambda^{-1}U^{-1}(V(\lambda w)),\qquad
         |w|>M,\quad |\arg w|<\delta .
\]
Indeed $V(\lambda w)$ now lies in a disk about $b$ contained in
$U(\HH)$. This univalent map agrees with $k$ on the real ray, and
tends to $T$ uniformly as $|w|\to\infty$ in the sector.
It maps the upper half of the sector into $\HH$. Reflection gives
$k_*(\overline w)=\overline{k_*(w)}$, so by injectivity it cannot
take a nonreal point to the real axis. The positive derivative on
the ray selects the upper side.

Thus \eqref{om:ordinary} holds with $k_*$ on the entire upper half
of the sector by the identity theorem. Taking $w=r e^{i\delta/2}$
gives a second limit,
\[
           k_*(w)=U^{-1}(V(w))\longrightarrow U^{-1}(b)=\lambda T .
\]
This contradicts $T>0$ and $\lambda\ne1$. Interchanging $U,V$ and
using the inverse germ rules out $T=\infty$, $S<\infty$ as well.
For the negative ray apply the positive-ray argument to
$-\overline{U(-\overline z)}$ and $-\overline{V(-\overline z)}$.
The new transition is $-h(-z)$. The conjugated transition has the same rotational symmetry,
since the original germ has real coefficients. We have obtained
mutually inverse real analytic diffeomorphisms $h,k$ of $\R$ and
\eqref{om:ordinary} on the upper side of every finite real point.

\smallskip\noindent\emph{The two images coincide.}
Let $D=\{z\in\HH:U(z)\in V(\HH)\}$ and let
$H=V^{-1}\circ U$ on $D$. At every boundary point of $D$ inside
$\HH$ we have $|H(z)|\to\infty$ from $D$. Otherwise, along a sequence
$z_j\to z_*\in\partial D\cap\HH$ a subsequence of $H(z_j)$ would
converge to a finite $t$ in the closed half-plane. An interior limit
would give $U(z_*)=V(t)$ and hence $z_*\in D$. At a real limit,
\eqref{om:ordinary} and injectivity of $U$ give
$z_j=k(H(z_j))\to k(t)\in\R$, also impossible.

Extend $-1/(H+i)$ by zero on $\HH\setminus D$. The result is continuous
and holomorphic wherever nonzero, hence holomorphic by Rad\'o's theorem.
Its imaginary part is positive on $D$ and zero off $D$. The minimum
principle now gives $D=\HH$. The same argument with $U,V$ reversed
gives the opposite inclusion of their images. Thus $H$ is an automorphism
of $\HH$. Its boundary germ on every finite real interval is $h$,
so it has no finite pole. It fixes zero and is therefore a positive
dilation.
\end{proof}

\begin{remark}[The removable set in this proof]
There is also a short direct proof of the use of Rad\'o's theorem here.
Call the extended function $W$. On $D$ it is univalent and bounded by
one, so $\int_D |W'|^2\,dA\le\pi$. Take a smooth cutoff $\chi$ on the
nonnegative half-line, zero up to one and one from two onwards.
Then $W\chi(|W|/\epsilon)$ is smooth on $\HH$ and converges uniformly
to $W$. Its $\overline\partial$ derivative is bounded by a constant
times $|W'|$ on $0<|W|<2\epsilon$ and vanishes elsewhere. It tends
to zero in local $L^1$ by Cauchy--Schwarz. Thus
$\overline\partial W=0$ distributionally, as desired.
\end{remark}

\subsection{Crossing a precritical point}\index[subject]{precritical point}
The next lemma explains why a rational order with odd numerator
deserves attention. In this case equality on one side alone does
not force a change of argument to be odd by a power series comparison.

\begin{lemma}[Crossing a fold]\label{om:fold}
\leancurrent{mapping/Universality/OmegaReal,mapping/Universality/OmegaCrossing,mapping/Universality/OmegaGerm,mapping/Universality/OmegaMonodromy,mapping/Universality/OmegaBranch,mapping/Universality/OmegaRotation}
Let $u,v$ be real analytic local diffeomorphisms taking $x_*$ to zero
with positive derivatives. Suppose their local inverses $U,V$ extend
to univalent self-maps of $\HH$. Let $P_1,P_2$ be real analytic local
diffeomorphisms near zero. For real $\ell>1$, if
\begin{equation}\label{om:foldidentity}
                    P_1(|u(x)|^\ell)=P_2(|v(x)|^\ell)
\end{equation}
holds on one side of $x_*$ near $x_*$, it holds on both sides.
\end{lemma}
\begin{proof}
Put $h=v\circ U$, so $U=V\circ h$ as germs. The map
$D_0=P_2^{-1}\circ P_1$ fixes zero and has derivative $h'(0)^\ell>0$
there, by taking the ratio of the two powers on the given side.
Write $\varepsilon=1$ for the right side and $-1$ for the left.
For $t>0$ small we have
\begin{equation}\label{om:powers}
       \frac{h(\varepsilon t)}{\varepsilon t}
           =\chi_0(t^\ell),\qquad
       \chi_0(y)=\left(\frac{D_0(y)}{y}\right)^{1/\ell},
\end{equation}
where $\chi_0$ is real analytic at zero by the positive choice of root.
It suffices that $h$ be odd.

If $\ell$ is irrational, a first nonconstant Taylor term of $\chi_0$
would give a nonintegral leading exponent on the right in
\eqref{om:powers}, impossible on the left. Thus $h$ is linear.
For $\ell=m/n$ in lowest terms put $t=r^n$. The two analytic series in
$r$ have only powers divisible by $n$ on the left and by $m$ on the
right. Consequently only multiples of $m$ occur in $h(z)/z$.
For even $m$ this proves oddness. For odd $m$ we have $m\ge3$,
and the germ commutes with rotation by $2\pi/m$. Lemma~\ref{om:rotation}
makes $h$ linear in this case too. Substituting $-u(x)$ for $u(x)$
in the identity in the local coordinate proves the assertion.

\smallskip\noindent\emph{One calculation for all real orders.}
In the formal proof we can read the symmetry directly from
\eqref{om:powers}. Set $t=\exp w$. For $\operatorname{Re}w$ sufficiently
negative, both sides are holomorphic in $w$ and agree on the real
axis, hence on this left half-plane. Replacing $w$ by
$w+2\pi i/\ell$ leaves $\chi_0(\exp(\ell w))$ unchanged. Thus
$h(\lambda z)=\lambda h(z)$ near zero for
$\lambda=\exp(2\pi i/\ell)$. This rotation acts on the local complex
coordinate of the change of argument. At $\ell=2$ it gives oddness
directly. At every other real order $\ell>1$ it is nonreal, so
Lemma~\ref{om:rotation} applies. No irrationality assumption enters.
\end{proof}

\begin{remark}[The obstruction in a germ]
At order three take $u(x)=x$, $v(x)=x(1+x^3)$,
$P_1(y)=y(1+y)^3$ and $P_2(y)=y$ near zero. The identity holds
for positive $x$ and fails for negative $x$. This example explains
the role of the inverse branches in the argument.
\end{remark}

\subsection{The interval, the period and the original map}
We prove the required injectivity under the precise properties of
the limits that enter the proof.

\begin{theorem}[Injectivity at a prime return]\label{om:inject}
\leancurrent{mapping/Universality/OmegaReal,mapping/Universality/OmegaPhaseBranch,mapping/Universality/OmegaPhase,mapping/Universality/OmegaRepulsion,mapping/Universality/OmegaInterval,mapping/Universality/OmegaContinuation,mapping/Universality/OmegaScale,mapping/Universality/OmegaCritical,mapping/Universality/OmegaReturn}
Let $f,g$ have the form and endpoint normalization in\index[subject]{renormalization operator!injectivity at a prime return}
\eqref{dyn:normal}, here allowing the same real order $\ell>1$
for both maps. Suppose each has a first restrictive interval with the
marked endpoint of \eqref{dyn:R}. For each map suppose that
\begin{enumerate}
\item its diffeomorphic part is real analytic on a neighborhood of
$J$ with positive derivative on $J$, and the inverse germ on the
interior of its range extends to a univalent self-map of $\HH$,
\item the critical orbit has no repetitions and all periodic points,
including the fixed endpoint, are repelling.
\end{enumerate}
Then $Rf=Rg$ implies $f=g$.
\end{theorem}

\begin{proof}
Let $p,q$ be the first restrictive periods of $f,g$, respectively.
Move both central intervals to $I$ and retain the entire original
domains in the new units. Put
\[
 F(x)=\frac{f(a_f x)}{a_f},\quad L_f=|a_f|^{-1},
 \qquad
 G(x)=\frac{g(a_g x)}{a_g},\quad L_g=|a_g|^{-1}.
\]
The two maps act on $[-L_f,L_f]$ and $[-L_g,L_g]$. They are even
and strictly monotone on each side of zero, though either one
may now have a maximum. Our hypothesis says $F^p=G^q$ on $I$.

\smallskip\noindent\emph{Continuing the identity.}
Both iterates are real analytic away from the finitely many points
that visit zero before the last image. Those points are exactly the
zeros of their derivatives. If equality does not persist, take the supremum of the radii
on which equality holds. At this first obstruction to continuation
in the interior of the common interval the two derivatives must
both vanish, by equality from one side and continuity. Let $x_*>0$
be that point. For some $1\le j<p$ and $1\le k<q$,
\[
                       F^j(x_*)=G^k(x_*)=0.
\]
There is just one visit to zero in each segment. Thus the maps
$u=\pm F^j$ and $v=\pm G^k$ are local diffeomorphisms there,
with the signs chosen for positive derivatives. After the visit
to zero the only fold is the first one. The remaining iterates
are analytic diffeomorphisms locally, since zero never returns
to itself. Hence the identity has precisely the form
\eqref{om:foldidentity}. All points used here are interior points of the
respective domains, since both original maps carry the interior
of $I$ into itself.

To see why Lemma~\ref{om:fold} applies, write $\psi_f$ for the
inverse of the diffeomorphic part of $f$. Each regular inverse
branch of $F$ has the form
\[
             y\longmapsto
       \frac{\pm1}{|a_f|}\big(\psi_f(a_f y)\big)^{1/\ell}.
\]
Use reflection of $\psi_f$ on the lower half-plane and the root
positive on the positive real axis. Each factor is univalent
on the incoming half-plane and takes it into one of the two
half-planes. The real inverse germ selects the sign at every
step. Composing these branches, including the initial sign
change if needed, gives a univalent extension of $u^{-1}$
to $\HH$. Its positive derivative at zero selects $\HH$ as
the outgoing half-plane. The same argument applies to $v^{-1}$.
Lemma~\ref{om:fold} continues the identity past $x_*$. We can
therefore continue up to the smaller positive endpoint. Evenness
and continuity give
\begin{equation}\label{om:common}
            F^p=G^q\quad\text{on}\quad
            [-\min(L_f,L_g),\min(L_f,L_g)] .
\end{equation}

\smallskip\noindent\emph{Recovering the scale.}
Suppose $L_f>L_g$ and put $I_g^*=[-L_g,L_g]$. By
\eqref{om:common}, $F^p(I_g^*)\subset I_g^*$ and $F^p$ fixes
$b_g=1/a_g$, an endpoint of $I_g^*$. Let $r\ge1$ be the first
time $F^r(I_g^*)\subset I_g^*$. Thus $r\le p$.

If $r=1$, the interior of $I_g^*$ maps into itself. Otherwise an
interior extremum would take a boundary value, putting the critical
orbit on the periodic orbit of $b_g$ by evenness. Hence $F(b_g)$ is
an endpoint, and evenness gives $F(b_g)=F^p(b_g)=b_g$.
Since $F$ maps $I_g^*$ into itself and fixes this endpoint, its
derivative there is nonnegative. Repulsion makes it strictly positive,
so $a_f b_g$ is a positive
fixed point of $f$ strictly below $1$. This is impossible. Every
positive fixed point is an upward crossing of the diagonal, since
it repels and $f$ is increasing there. There cannot be two such
crossings, including the one at $1$.

Suppose now $r>1$. No $F^i(I_g^*)$ with $0<i<r$ contains zero.
Otherwise it contains both zero and a point outside $I_g^*$, by
minimality of $r$. Evenness then gives
\[
 F^{i+1}(I_g^*)\supset F(I_g^*),\qquad
 F^{r-i}(I_g^*)\subset F^r(I_g^*)\subset I_g^*,
\]
where the second inclusion follows by applying $F^{r-i-1}$ to
the first one. This contradicts minimality. In particular $F^r$ has no critical point
in $I_g^*$ except zero.

We claim that $I_g^*$ is restrictive of period $r$. If
$I_g^*\cap F^i(I_g^*)$ were a nondegenerate interval for $0<i<r$,
it would be invariant into itself under $F^r$, since both
intervals are. It avoids zero, so $F^r$ is strictly monotone there.
The increasing self-map $F^{2r}$ of this interval must have a fixed
point of derivative at most one. Indeed its difference from the
identity is nonnegative at the left end and nonpositive at the
right, and all zeros cannot be upward crossings. This contradicts
repulsion. Any overlap of interiors between two later images would
give one of these overlaps by iterating until the later image
returns into $I_g^*$. Images of nondegenerate intervals are
nondegenerate. This proves the claim.

Since $p$ is the first restrictive period, $r=p$. But $G^q$ has a
nonzero critical point inside $I_g^*$, namely a preimage of zero under
$G$, since $q\ge2$. This contradicts \eqref{om:common}. Interchanging
the maps rules out $L_g>L_f$. At the common right endpoint the
iterates take the values $1/a_f$ and $1/a_g$. Thus the signed
scales agree too.

\smallskip\noindent\emph{Recovering the period.}
In the original coordinates we have $f^p=g^q$ on $I$.
The distinct critical values of $f^p$ are exactly
$f(0),\ldots,f^p(0)$. Indeed, every critical point hits zero
at some time before $p$, and zero has preimages of every depth
on the increasing branch, whose image contains $[0,1]$.
The values are distinct by the critical orbit hypothesis.
The same count for $g$ gives $p=q$.

\smallskip\noindent\emph{Recovering the germ.}
We can finish the endpoint argument of \cite[Lemma~2.1]{SmSol}
by an order comparison. If the analytic germs at $1$ differ,
their difference has an isolated zero there. Say $f(x)<g(x)$ for
$1-\delta<x<1$, with $\delta<1$. Both maps are strictly increasing
there and fix $1$. By continuity at $1$ of the finitely many iterates,
choose $x<1$ so close to $1$ that both orbit segments through time
$p$ stay in this interval. Then $f(x)<g(x)$ and, inductively,
\[
 f^{j+1}(x)=f(f^j(x))<g(f^j(x))<g(g^j(x))=g^{j+1}(x)
                     \qquad (1\le j<p).
\]
This contradicts $f^p=g^p$. Interchange the maps for the other sign.
Equality near $1$ extends through $(0,1)$ by real analyticity,
and then to $I$ by continuity and evenness.
\end{proof}

\begin{remark}[A second way to recognize the interval]
In the formal proof of the scale comparison we work in the original
coordinates. With $\gamma=a_f/a_g$, the continued identity is
$f^p(\gamma x)=\gamma\,g^q(x)$ when $x,\gamma x\in I$. Suppose $0<|\gamma|<1$.
Then $f^p$ takes $[-|\gamma|,|\gamma|]$ into itself and fixes $\gamma$.
We need just one point eventually reaching zero in each nondegenerate
overlap. Such an overlap is compact and invariant under the return.
If it avoided every preimage of zero, each of its forward images
would lie on one side of zero. The square of the return would be
increasing on the overlap, contradicting repulsion as above. For
a limit map of order $\ell\ge2$, Lemma~\ref{sc:dense} also gives the
stronger conclusion that the preimages of zero are dense.

Let $r$ again be the first positive time at which this interval maps
into itself. If $r=1$, the point $\gamma$ has to be a positive fixed
point as above. Then the increasing map of $[\gamma,1]$ into itself
contradicts repulsion. For $r>1$, reduce any hitting time of zero from our
interval modulo $r$. Since the intermediate images avoid zero, the
remainder must be zero. If the interiors of images $i$ and $j$ overlap,
choose a point of their intersection reaching zero after $k$ steps.
Then $r$ divides both $k+i$ and $k+j$. For $0\le i,j<r$ this forces
$i=j$. This proves the disjointness required for the least period
argument.
\end{remark}

\subsection{Returning to the omega-limit set}\index[subject]{omega-limit set!return to the set}

\begin{proof}[Proof of Theorem~\ref{om:omega}]
Theorem~\ref{real:compact} supplies the
hypotheses of Theorem~\ref{om:inject} at every accumulation point.
Indeed, any converging sequence of renormalizations has a subsequence
along which all fixed finite windows converge with their marks.
The central map of the limit is the given accumulation point.
The prime period and the endpoint agree with the ordinary convention
by Proposition~\ref{real:usual}. Theorem~\ref{om:inject} therefore
gives injectivity directly on the set of maps.

For completeness, let $\Omega(f)$ denote the marked limits of the
windows of this one orbit, as in Definition~\ref{def:tower}.
Projection $\pi$ to the map at level zero is continuous and onto
$\omega_R(f)$. Write $\sigma$ for the left shift. We have
$\pi\sigma=R\pi$ by the return identities. If the central maps of
two windows in $\Omega(f)$ agree, their future maps agree. Their
immediate predecessors agree by Theorem~\ref{om:inject}, and we
can repeat the argument at every negative level. Each map determines
its prime cycle, and its inverse diffeomorphic part on the actual
range determines the full inverse by analytic continuation.
Thus $\pi$ is a continuous bijection from a compact space to a
Hausdorff space and is a homeomorphism. Shifting the depths by one
in either direction preserves $\Omega(f)$. Conjugating this shift
by $\pi$ proves the claim. Notice that we did not have to assume
continuity of a choice of restrictive intervals on an open set of
smooth maps.
\end{proof}


\roadstage{part:linear}{The derivative of renormalization and its exponential dichotomy}{
\stab{
\isymdef{T i}{T_i}\isymdef{Lambda i}{\Lambda_i}\isym{Delta}{\Delta}%
$T_i$&The linearized marked renormalization at level $i$ of a tower.\\
$\Lambda_i$&A linear functional on variations of the diffeomorphic part at that level.\\
$\Delta$&The difference operator $(\Delta v)_{i+1}=v_{i+1}-T_iv_i$.\\
}
Put an error into one equation of a tower. Can it be corrected
by changing the diffeomorphic parts, with the effect decreasing exponentially
as we move in either direction from that equation?

First we differentiate a renormalization, including both occurrences of
the moving endpoint. Then we reverse the question and try to
observe an error by taking linear combinations of point values.
All the functionals on a finite stretch will be represented by
a single quadratic differential. This is where the estimates of
Part~\ref{part:analytic} meet the geometry of the critical orbit.}{
\routegraph{A renormalization of long period}{The highest derivative is multiplied by small coefficients whose sum is small.}
{The dual equation}{The loss of one differential controls many observation scales. Reflection and the orbit rule out a persistent functional.}
{The inverse}{An input at one site has an exponentially small effect far away. At the input itself it gives a projection.}}
\newcommand{\obslist}{\mathscr F}
\newcommand{\obscost}{\mathsf c_{\rm obs}}
\newcommand{\state}{\Phi}
\newcommand{\tube}{\mathcal U}
\newcommand{\Thh}{\T_u^{\HH}}


\chapter{The derivative of the renormalization operator}\label{ch:variation}
\chaptermark{The derivative of renormalization}
\stab{
\isym{u}{u}\isym{s}{s}\isymdef{phi i}{\phi_i}\isymdef{f i}{f_i}\isymdef{X s}{X^s}\isymdef{B s}{\Bsp^s}\isym{T i}{T_i}\isymdef{T j i}{T_{j:i}}\isymdef{a j i}{a_{j:i}}\isymdef{theta l}{\theta_l}%
$u,\ s$&The fixed order for a derivative calculation and an integer at least two.\\
$\phi_i,\ f_i$&The increasing diffeomorphic part at level $i$ of a marked tower and $f_i=\phi_i\circ Q_u$.\\
$X^s,\ \Bsp^s$&The space $C^s(J,\R)$ and the closed subspace of variations vanishing at $1$.\\
$T_i,\ T_{j:i}$&The linearized renormalization of the diffeomorphic part from $i$ to $i+1$ and its composition from level $i$ up to level $j$.\\
$a_{j:i},\ \theta_l$&The signed endpoint for that block in level $i$ coordinates and the input to the diffeomorphic part at time $l$ within the block.\\
}
\index[subject]{renormalization operator!derivative}%
In this chapter we compute the derivative of the renormalization
operator. Consider a perturbation of the critical value which leaves
the rest of the diffeomorphic part unchanged outside a small
neighborhood of zero. At
the first return the perturbation is carried along all the
lateral branches. If it also moves the periodic endpoint,
both the input interval and the scale at which we observe the
output change. We begin with this correction.

\section{Continuing the marks}
All statements about finitely many renormalizations concern the indicated
branches. A nearby map may have no next renormalization after these.
Here and below one follows a mark by solving for its endpoint and
continuing the inverse branches on the same sides of zero.

\begin{lemma}[Persistence of a finite list]\label{lin:marks}
\lean{mapping/Universality/PersistentCycle,mapping/Universality/TransportCycle,mapping/Universality/VaryingReturn,mapping/Universality/UniformLists,mapping/Universality/FamilyPersistence,mapping/Universality/ContinuedPrimes}
Suppose a finite list of full renormalizations has repelling marked
endpoints and all the normalized critical values, up to and
including the last, belong to $(-1,0)$. The marks, including
any contacts between full intervals, persist uniquely nearby
on the same branches under small $C^1$ changes of the diffeomorphic part and
small changes of order. The continued diffeomorphic parts depend
continuously in $C^s$ on $C^s$ data. On a compact set of
towers the neighborhoods for lists of fixed length can be
chosen uniformly. If the list of types is prime and repeated
continuation gives an infinite list, these are the actual
prime renormalizations whenever the endpoints are uniquely marked.
\end{lemma}
\begin{proof}
First consider one step of period $q$ and signed endpoint
$a$. The derivative in $a$ of $f^q(a)-a$ is
$(f^q)'(a)-1>0$. Its orbit avoids zero. The scalar implicit
function theorem continues this root. If $a$ has smaller
least period, the root continued at that period still solves
the longer equation and hence is the same root. Pull the
central interval back on the prescribed sides. Each lateral
interval was away from zero, so these inverse branches have
nonzero derivative and persist. More explicitly, the target
of each inverse has endpoints in $(c,1)$, as a critical-value
contact at an earlier time would put the renormalized critical
value at a central endpoint. A contact at $1$ is impossible
since $1$ is fixed.

When two endpoints coincide, each is eventually on the orbit
of $a$, and all the intervening derivatives are nonzero.
Take enough iterates for both to reach $a$, adding turns of
its least period as needed. The common endpoint is then
the unique nearby solution of that regular inverse equation.
This preserves equality. All strict separations persist by
continuity. For the central image, $f(a)$ continues as the
same lateral endpoint, and $c$ is strictly inside the first
lateral interval since $f^q(0)$ is strictly inside the
central one. These facts give the inclusions and preserve
the type. The same proof works for an ambient $C^s$ diffeomorphic part
whose endpoint value can vary slightly, since all evaluated
points in this finite cycle stay away from $\pm1$.

Iterate the argument using \eqref{dyn:charts}. At every later
power input the prescribed branch is separated from zero,
so composition is continuous in $C^s$. A finite cover of
the compact set of marked windows gives uniform neighborhoods
for any fixed length. Finally the argument with ordered blocks
in Proposition~\ref{real:symbolic} excludes a smaller
restrictive period on realization of the infinite list.
When every cycle repels the endpoint is unique by
Proposition~\ref{real:usual}.
\end{proof}

\begin{remark}[The endpoint contacts]\label{lin:contact}
The preservation of a common endpoint uses the marked
repelling orbit. Disjoint interiors alone are a closed condition,
and taken by themselves would give no reason why a contact
could not turn into an overlap.
\end{remark}

\section{The two occurrences of the scaling factor}\index[subject]{scaling factor!variation}
Use the spaces $X^s=C^s(J,\R)$ and
$\Bsp^s=\{v\in X^s:v(1)=0\}$, with the norm in
Chapter~\ref{ch:return}. Write $X^0=C(J,\R)$. The inclusion
$\jmath:X^s\longrightarrow X^0$ is compact. We keep the full
space $X^s$ for the dual argument because a test on the
values of the diffeomorphic part should be able to act on constants. The output will
automatically lie in $\Bsp^s$.

Fix a tower of order $u$. At a smooth diffeomorphic part of this tower
let $T_i$ act on a smooth variation $v$ by differentiating
the diffeomorphic part of the marked renormalization, keeping $u$ fixed. For
$j>i$ let $T_{j:i}=T_{j-1}\cdots T_i$ and $T_{i:i}=\id$.
The next calculation extends the operators to $X^s$. It uses
only differentiation of finite formulas at smooth base points.
We will treat the regularity of nonlinear composition separately
in Chapter~\ref{ch:plaque}.

\begin{lemma}[Variation of the diffeomorphic part and endpoint correction]\label{lin:variation}
\lean{mapping/Universality/FrozenVariation,mapping/Universality/MarkVelocity,mapping/Universality/ListDerivative,mapping/Universality/IntermediateBlock,mapping/Universality/ProductOperator,mapping/Universality/MultiplierGap}
For $j>i$ let $q$ be the product of the periods in the block
and write $a=a_{j:i}$ for the product of its signed endpoints.
For $0\le l<q$ and $t\in J$ set
\[
 \theta_l(t)=Q_u(f_i^l(a t^{1/u})),\qquad
 \theta_0(t)=|a|^u t,\qquad
 \phi_j(t)=\frac{\phi_i(\theta_{q-1}(t))}{a}.
\]
For $v\in X^s$ define the variation $V$ with $a$ frozen by
\begin{equation}\label{lin:return}
 V(t)=\phi_j'(t)\sum_{l=0}^{q-1}
            \frac{v(\theta_l(t))}
                 {\phi_i'(\theta_l(t))\theta_l'(t)} .
\end{equation}
Then the linearized block and the relative endpoint velocity
are given by
\begin{equation}\label{lin:endpoint}
 T_{j:i}v(t)=V(t)+\big(u t\phi_j'(t)-\phi_j(t)\big)\frac{\dot a}{a},
 \qquad
 \frac{\dot a}{a}=-\frac{V(1)}{f_j'(1)-1}.
\end{equation}
These formulas define bounded linear operators $X^s\to\Bsp^s$.
\end{lemma}
\begin{proof}
For a smooth variation, replacing just the copy of the diffeomorphic part
at $\theta_l$ gives its value times the product of derivatives
of all subsequent branches, including division by $a$.
The derivative of the whole diffeomorphic part in $t$ is the product of
that multiplier with $\phi_i'(\theta_l(t))\theta_l'(t)$.
All these derivatives are nonzero by Lemma~\ref{dyn:factor}.
Adding the contributions gives \eqref{lin:return}.

Replace $a$ by $a+\dot a\,\epsilon$ without changing its sign.
To first order its $u$th absolute power changes by the
relative amount $u\,\dot a\,\epsilon/a$. Thus the input
contributes $u t\phi_j'(t)\dot a/a$. Differentiating the
output division subtracts $\phi_j(t)\dot a/a$. Evaluate
the result at one, where the varied normalized diffeomorphic part
constantly equals one. Since $u\phi_j'(1)=f_j'(1)$, this
gives \eqref{lin:endpoint}. Here $f_j'(1)$ is the spatial
derivative of the renormalized \emph{map}. The map $T_{j:i}$ acts
on variations of the \emph{diffeomorphic part}.

The denominator is bounded away from zero by
Remark~\ref{real:uniform}. Following the successive endpoints
or the final product endpoint gives the same return by uniqueness
of the continued marked roots. Thus its derivative agrees with
the displayed product of operators. The formulas involve
only smooth fixed coefficients and compositions with smooth
charts, and are bounded in $X^s$ for each fixed block length.
Smooth functions are dense by uniform polynomial approximation
of the last derivative followed by integration with the prescribed
initial jet. This extends the identity to $X^s$ and proves the
endpoint assertion.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \k/\x/\lab in {0/.86/{|a|^u t},1/4.05/{\theta_1},2/7.23/{\theta_l},3/10.4/{\theta_{q-1}}}{
   \node[mathbox,minimum width=17mm] (n\k) at (\x,1.72){$\lab$};
   \node[above,text=copper] at (\x,2.9){$v$};
   \draw[move] (\x,2.85)--(n\k.north);}
 \draw[orbit] (n0)--node[above]{$S_i$}(n1);
 \draw[orbit,dashed] (n1)--(n2);
 \draw[orbit,dashed] (n2)--(n3);
 \node[draw=ink!40,fill=paper,inner sep=5pt] (out) at (13.55,1.72){$\phi_j(t)$};
 \draw[orbit] (n3)--node[above]{$\phi_i/a$}(out);
 \draw[minor,->] (.86,.12)--(n0.south);
 \draw[minor,->] (13.55,.12)--(out.south);
 \node[txt,anchor=west] at (1.05,.37){Vary the input};
 \node[txt,anchor=east] at (13.34,.37){Vary the output};
 \node[orchid] at (7.1,.37){$\dot a/a$};
\end{tikzpicture}
\caption[What the derivative of a renormalization contains]{Here
$S_i=Q_u\circ\phi_i$. Each orange arrow varies one evaluation
of the diffeomorphic part. The first part of the renormalization is absorbed in
$|a|^u t$. The two purple arrows come from a single scalar
chosen so that the total variation vanishes at $t=1$.}
\label{fig:topder}
\end{bookfigure}

\section{A sum of short images}
Only one term can carry the full oscillation of $v^{(s)}$.
Its coefficient is small at each passage. Since the number of
passages grows with the length of the block we need to add
their sizes.

\begin{proposition}[The highest derivative]\label{lin:smooth}
\lean{mapping/Universality/WindowOperators,mapping/Universality/ShortImages,mapping/Universality/LeadingWeights,mapping/Universality/CompactRemainder,mapping/Universality/HighestDerivative,mapping/Universality/FamilyDerivative,mapping/Universality/RealConsequences}
On a compact order interval and the marked family of\index[subject]{renormalization operator!highest derivative}
Theorem~\ref{real:compact}, the operators are strongly continuous
on $X^s$ for $s\ge2$. There exist numbers $\eta_h\to0$ and
finite $C_h$ for which
\begin{equation}\label{lin:strong}
    \norm{T_{i+h:i}v}_s\le\eta_h\norm v_s+C_h\norm v_0 .
\end{equation}
For a fixed sufficiently large $h$ the block is a sum of an
operator of norm less than $1/2$ in a common equivalent norm
and an operator belonging to a collectively compact family.
Here collective compactness means that the union of the images
of the unit ball has compact closure.
\end{proposition}
\begin{proof}
First bound the variation of $\log|\theta_l'|$ uniformly over
all block lengths. Each lateral power on a cycle interval $H$
contributes at most $(u-1)|H|/\dist(H,0)$ by integration of
its nonlinearity. Their sum is uniformly bounded by
Lemma~\ref{real:distance} applied at the initial level of the
block. For the smooth pieces multiply the uniform bound on
$|\phi_i''/\phi_i'|$ by the sum of the lengths of the folded
intervals. This sum is at most $2u(1-\eta)^h$ by the Lipschitz
constant of $Q_u$ and the total length estimate. This proves
bounded distortion and, by integration of the derivative of
fixed sign,
\begin{equation}\label{lin:charts}
 \sup_J|\theta_l'|\le C|\theta_l(J)|,\qquad
 \sum_{l=0}^{q-1}|\theta_l(J)|\le 2u(1-\eta)^h .
\end{equation}

In the $s$th derivative of \eqref{lin:return} the coefficient
of $v^{(s)}\circ\theta_l$ is
\begin{equation}\label{lin:top}
                 \frac{\phi_j'(\theta_l')^{s-1}}
                      {\phi_i'\circ\theta_l}.
\end{equation}
In the numerator we multiply the two functions at the same
$t$. The sum of the sup norms of \eqref{lin:top} is bounded
by $C\sum_l|\theta_l(J)|^{s-1}\le C' (1-\eta)^h$, since
$|\theta_l(J)|\le1$ and $s\ge2$. This explains why the argument
still works at $s=2$. Every other term, including the entire
endpoint correction, is bounded by $C_h\norm v_{s-1}$, because
there are only finitely many charts for fixed $h$ and their
derivatives are bounded on the compact family.

For each $\epsilon>0$ we have
$\norm v_{s-1}\le\epsilon\norm v_s+C_\epsilon\norm v_0$.
Otherwise a sequence normalized by $\norm v_{s-1}=1$ has
bounded $C^s$ norm and converges to zero in $C^0$, contradicting
precompactness in $C^{s-1}$. Choose $\epsilon$ separately
for each $h$ to obtain \eqref{lin:strong}. For any fixed $v$
continuity of the charts and uniform continuity of $v^{(s)}$
prove strong continuity.

Finally identify $X^s$ with $\R^s\times C(J)$ by the derivatives
of orders $0,\ldots,s-1$ at zero and the last derivative on
$J$. This is a bounded isomorphism by repeated integration.
Use the maximum norm on these coordinates. For a large fixed
$h$ put just the terms \eqref{lin:top} times
$v^{(s)}\circ\theta_l$ in the last component, setting the other
components to zero. The resulting operator has norm less
than $1/2$. The rest acts continuously on the compact set of
blocks times the compact closure of the unit ball in $C^{s-1}$.
Its image is compact. This proves the decomposition.
\end{proof}

\begin{remark}[Strong continuity and a displacement]\label{lin:warning}
If $v$ ranges in a bounded $C^s$ ball, $v^{(s)}$ can oscillate
arbitrarily fast. Replacing its argument by a nearby one need
not cost little in operator norm. For instance the unit ball
of $C(J)$ separates two distinct evaluation points with norm
difference two. We shall use the small \emph{sum} in
\eqref{lin:top} twice when comparing two nearby top-order terms,
bounding each term by itself. Lower derivatives admit the
ordinary displacement estimate.
\end{remark}

\leanstep{Separate the algebraic formulas \eqref{lin:return}
and \eqref{lin:endpoint} from their regularity. The first
identity is proved by a recursion on the number of evaluations,
the second by scalar implicit differentiation. For compactness
use the explicit isomorphism with a finite jet and a continuous
function. Make strong continuity a statement with a fixed
vector quantified before the limit.}


\chapter{Exponential dichotomies for sequences of operators}\label{ch:inverse}
\chaptermark{Exponential dichotomies}
\stab{
\isym{X}{X}\isymdef{X}{\mathfrak X}\isym{sigma}{\sigma}\isym{T i}{T_i}\isym{T j i}{T_{j:i}}\isym{Delta}{\Delta}\isym{Lambda i}{\Lambda_i}\isymdef{P i}{P_i}\isymdef{U i}{U_i}\isymdef{G j i}{\G_{j,i}}%
$X,\ \mathfrak X,\ \sigma$&A separable Banach space, a compact metric space of orbits and the homeomorphism advancing one step.\\
$T_i,\ T_{j:i}$&The operator at time $i$ and its product up to time $j$, acting on $X$.\\
$\Delta,\ \Lambda_i$&The difference operator on sequences and a functional on the space at time $i$.\\
$P_i,\ U_i$&The stable and unstable projections. They will be constructed from the response to a single input.\\
$\G_{j,i}$&The value at $j$ of that response to an input at $i$, as an operator on $X$.\\
}
\index[subject]{exponential dichotomy}%

In this chapter we give a criterion for the exponential dichotomy
of a sequence of operators. If we can correct a bounded sequence of
errors uniquely, we can put a single error at the origin and follow
its effect. Its
future and its past will give the two spaces of the splitting.
The point is to get this inverse from a calculation on
the dual space. We state the argument for general operators.
A second version at the end of the chapter will be used on
holomorphic functions.

\section{A criterion on the dual equation}\label{lin:abstractsection}

Let $X$ be a separable Banach space, real or complex, and
$\sigma$ a homeomorphism of a compact metric space $\mathfrak X$.
Let $T:\mathfrak X\to\op(X)$ be strongly continuous. Thus for each
fixed $v\in X$ the vector $T(x)v$ depends continuously on $x$.
Write $M_*=\sup_{x\in\mathfrak X}\norm{T(x)}$, finite by uniform
boundedness. On the orbit of $x$ set
\[
  T_i=T(\sigma^i x),\qquad T_{j:i}=T_{j-1}\cdots T_i
        \quad(j>i),\qquad T_{i:i}=\id .
\]
A cyclic $\eps$-chain is a list $x_0,\ldots,x_{N-1}$ in
$\mathfrak X$ with $\dist(\sigma x_i,x_{i+1})<\eps$, including the
jump back to $x_N=x_0$. We call the base \dfn[chain recurrence]{chain recurrent} if every point belongs to such a cycle for every $\eps>0$.
A family of linear operators is collectively compact when
the union of their images of the unit ball has compact closure.

\begin{theorem}[Dual criterion for an exponential dichotomy]\label{lin:abstract}
\lean{mapping/Universality/DualCriterion,mapping/Universality/DualLine,mapping/Universality/ProjectionField,mapping/Universality/CompactPast,mapping/Universality/UnstableRank,mapping/Universality/DichotomyEstimates}
Suppose the base is chain recurrent. Assume that for one\index[subject]{exponential dichotomy!dual equation}
integer $h\ge1$ the products over $h$ consecutive steps
admit a decomposition
\begin{equation}\label{lin:compact}
  T_{h:0}(x)=S_x+C_x,\qquad
  \sup_{x\in\mathfrak X}\norm{S_x}\le\theta<1,\qquad
  \{C_x:x\in\mathfrak X\}\ \text{collectively compact}.
\end{equation}
An equivalent norm on $X$ may be used in \eqref{lin:compact}.
Suppose on every exact orbit
\begin{equation}\label{lin:dual}
 \Lambda_i=T_i^*\Lambda_{i+1}\ (i\in\Z),\qquad
 \sup_i\norm{\Lambda_i}_{X^*}<\infty
                   \quad\Longrightarrow\quad \Lambda_i=0\ (i\in\Z).
\end{equation}
Then the operator defined by
\begin{equation}\label{lin:difference}
     (\Delta v)_{i+1}=v_{i+1}-T_iv_i
\end{equation}
on $\ell^\infty(\Z,X)$ is invertible with a uniform inverse bound.
There are complementary invariant projections $P_i,U_i$
and constants $C<\infty$, $\tau>0$ independent of the orbit
such that for $j\ge i$,
\begin{equation}\label{lin:dichotomy}
 \norm{T_{j:i}P_i}\le C e^{-\tau(j-i)},\qquad
 \norm{(T_{j:i}|_{\ran U_i})^{-1}}\le C e^{-\tau(j-i)} .
\end{equation}
The restriction in the second estimate is an isomorphism onto
$\ran U_j$. These unstable spaces are finite dimensional.
The projections are strongly continuous in the base, and
the unstable dimension is locally constant.
\end{theorem}

\begin{remark}[Why recurrence matters]
Take the shift orbit closure of the scalar sequence equal
to $2$ before time zero and $1/2$ from time zero on. It
consists of the shifts of this sequence and the two constant
limits. All satisfy \eqref{lin:dual}, and \eqref{lin:compact} is
automatic in dimension one. Yet $v_i=2^{-|i|}$ solves the
original homogeneous equation at the transition. The
transition cannot return to itself by arbitrarily accurate
chains.
\end{remark}

\section{A finite cycle}

First group $h$ steps. The base $\sigma^h$ is chain recurrent.
In fact, repeat a sufficiently accurate cycle $h$ times
and keep every $h$th point. Uniform continuity for the first
$h$ steps makes the errors as small as we please. A bounded
dual trajectory for the grouped products fills in backwards
across each gap by multiplying by the intervening adjoints.
This gives a bounded solution in \eqref{lin:dual} since $h$ is
fixed. Thus we can first prove invertibility for $h=1$.
For this part of the proof the letters $\sigma,T$ denote
the grouped system.

We work on cyclic chains with $T_i=T(x_i)$ and periodic
indices. On such a chain the difference in \eqref{lin:difference}
acts on $X^N$. The finiteness of the cycle will let us
use the Fredholm alternative even when $X$ is infinite dimensional.

We recall the exact alternative we use on a finite product.
It does not require a Hilbert space.

\begin{lemma}[A compact perturbation]\label{lin:Fredholm}
\lean{mapping/Universality/CompactPerturbation,mapping/Universality/CompactLowerBound,mapping/Universality/CompactTranspose}
Let $A$ be a bounded linear isomorphism on a Banach space
and $C$ a compact operator. If either $A-C$ or its adjoint is
injective, $A-C$ is an isomorphism.
\end{lemma}
\begin{proof}
Multiply on the left by $A^{-1}$ and write $H=\id-K$ with
$K$ compact. The range is closed. In fact
$\dist(x,\ker H)\le C_0\norm{Hx}$ for some $C_0$, since otherwise
one could take points at distance one from the kernel, of norm
at most two after subtracting elements of the kernel, with
$Hx_n\to0$. Then $x_n=Kx_n+Hx_n$ has a convergent subsequence
with limit in the kernel, a contradiction. The estimate gives
a bounded inverse from the range to the Banach quotient by
the kernel, so the range is complete. The same proof gives
closed range for each $H^j$, since $\id-H^j$ is compact by
the binomial formula.

If $H$ is injective and fails to be onto, the ranges $H^j X$
strictly decrease. Equality at any step would give surjectivity
by cancelling $H^j$. Choose unit $x_j\in H^j X$ at distance
greater than $1/2$ from $H^{j+1}X$. Such a choice in a proper
closed subspace inclusion is obtained by subtracting an
approximate nearest point and normalizing. For $m>j$ the
difference $Kx_j-Kx_m$ is $x_j$ plus an element of $H^{j+1}X$,
contradicting compactness.

If the adjoint is injective the range is dense by Hahn--Banach,
hence it is all of $X$. If the kernel were nonzero, surjectivity
would make the subspaces $\ker H^j$ strictly increase by taking
successive preimages of a nonzero element of the kernel.
Choose unit $x_j\in\ker H^{j+1}$ at distance greater than
$1/2$ from $\ker H^j$. For $m<j$ the difference $Kx_j-Kx_m$
is $x_j$ plus an element of $\ker H^j$. Again we contradict
compactness. In either case the inverse is bounded by the
first estimate.
\end{proof}

\begin{lemma}[A bound independent of the period]\label{lin:cycle}
\lean{mapping/Universality/CycleBounds,mapping/Universality/CycleFredholm,mapping/Universality/DualChain,mapping/Universality/CycleWindows}
For all sufficiently small chain errors the cyclic
difference is invertible with a bound independent of the
period, first in the sum norm $\sum_i\norm{v_i}$ and then
in the maximum norm.
\end{lemma}
\begin{proof}
In the dual of the sum norm we claim that for some $K_0$
\begin{equation}\label{lin:adjoint}
  \max_i\norm{\Lambda_i}
       \le K_0\max_i\norm{\Lambda_i-T_i^*\Lambda_{i+1}} .
\end{equation}
Otherwise take chains with errors tending to zero and
periodic lists of functionals with residual tending uniformly
to zero, normalized by $\norm{\Lambda_0}=\max_i\norm{\Lambda_i}=1$.
Extend each list periodically to the whole line. By compactness
and a diagonal subsequence the base points converge at
every fixed index to an exact orbit. Take weak-star limits
of the functionals at every index, using separability.
For example, take a countable dense set of vectors, extract
so the scalar pairings converge simultaneously at all times
and extend by the common unit bound. Since $T(x_i)v$ converges
in norm for each fixed $v$, the
limiting functionals satisfy \eqref{lin:dual}. All of them vanish.

There is a possible loss of norm in this weak-star limit.
For the component at index one we have uniform convergence
to zero on the compact closure of the union of $C_x$ applied
to the unit ball, by a finite net and the unit bound.
Consequently
\[
      1=\norm{\Lambda_0}\le
       \theta+\norm{C_{x_0}^*\Lambda_1}+o(1)=\theta+o(1).
\]
This contradiction proves \eqref{lin:adjoint}.

Replacing
$T_i$ by $S_{x_i}$ gives an invertible operator by a Neumann
series. The discarded operator is compact on the finite
product. By \eqref{lin:adjoint} the adjoint is injective.
Lemma~\ref{lin:Fredholm} now gives invertibility. By duality the inverse has norm at
most $K_0$ in the sum norm.

To pass to the maximum norm we put one input $b$ at index
$i$ and call the solution $v$. Write $\delta_N(j,i)$ for distance
on the cycle and $c_j=\exp(\tau \delta_N(j,i))$. Then
\[
  (\Delta(cv))_{j+1}=(\Delta v)_{j+1}
                         +(c_{j+1}-c_j)T_jv_j ,
\]
since $c_i=1$. The second term has sum norm at most
$(e^\tau-1)M_*$ times the sum norm of $cv$, with $M_*$ now
a bound on the grouped operators. Take $\tau>0$ with
$K_0(e^\tau-1)M_*<1/2$. Absorption gives
\[
                  \norm{v_j}\le 2K_0 e^{-\tau \delta_N(j,i)}\norm b .
\]
For fixed $j$ there are at most two sites $i$ at each
positive distance. Summing over input sites gives the
required bound in the maximum norm.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(2.35,2.28)}]
 \draw[axisline] (0,0) circle[radius=1.87];
 \foreach \i in {0,...,11}{
   \pgfmathtruncatemacro{\a}{90-30*\i}
   \pgfmathtruncatemacro{\n}{min(\i,12-\i)}
   \pgfmathtruncatemacro{\opacity}{100-11*\n}
   \fill[sea!\opacity!white] (\a:1.87) circle[radius=.1];}
 \node[hot] at (90:1.87){};
 \node[above] at (90:2.04){$i$};
 \node[below] at (-90:2.04){$i+6$};
 \node[align=center] at (0,0){$\delta_{12}(j,i)$\\[3pt]\footnotesize cyclic distance};
\end{scope}
\begin{scope}[shift={(6.1,.6)},x=.63cm,y=3.1cm]
 \draw[axisline,->] (-.5,0)--(12.8,0);
 \draw[guide] (6,0)--(6,1);
 \foreach \i in {0,...,12}{
   \pgfmathsetmacro{\y}{exp(-.49*abs(\i-6))}
   \draw[sea,line width=2pt] (\i,0)--(\i,\y);}
 \draw[second,domain=0:6,samples=65] plot (\x,{exp(-.49*(6-\x))});
 \draw[second,domain=6:12,samples=65] plot (\x,{exp(-.49*(\x-6))});
 \node[below] at (0,0){$i-6$};\node[below] at (6,0){$i$};
 \node[below] at (12,0){$i+6$};
 \node[above] at (6,1.07){$e^{-\tau\delta_{12}(j,i)}$};
\end{scope}
\end{tikzpicture}
\caption[One input on a finite cycle]{Cut the cycle at the point
opposite the input. At each positive distance there are at most
two sites. The two outer bars represent the same site, counted
once on the cycle. The sum of the upper bounds stays bounded
as the period grows.}\label{fig:green}
\end{bookfigure}

\section{Extending the inverse to all times}

\begin{lemma}[Exhausting the line]\label{lin:line}
\lean{mapping/Universality/BanachLine,mapping/Universality/ExhaustLine,mapping/Universality/TentCutoff,mapping/Universality/ExactWindow}
A common inverse bound $K$ in maximum norm on sufficiently
accurate cyclic chains gives the same bound on bounded
two-sided sequences along each exact orbit.
\end{lemma}
\begin{proof}
Any given finite piece of the orbit can be included unchanged
in such a chain. Start a much more accurate cycle at its first
point and repeat it to make it longer than the piece. For
the prescribed finite length its initial part is as close
to the exact orbit as we please by uniform continuity. Replace
it by the exact piece. The jump at the far end remains small.

Given finitely supported $v$, close a piece extending past
the support on both sides and use zero on the rest of the
cycle. We obtain
\begin{equation}\label{lin:lower}
                   \norm v_\infty\le K\norm{\Delta v}_\infty .
\end{equation}
For bounded $v$ and a fixed $k$ multiply by
$\chi_j=\max\{0,1-|j-k|/n\}$. We have
\[
    (\Delta(\chi v))_{j+1}=
        \chi_j(\Delta v)_{j+1}+(\chi_{j+1}-\chi_j)v_{j+1}.
\]
Applying \eqref{lin:lower} at $k$ and letting $n$ increase proves
the bound for every bounded sequence.

For bounded data $w$ take cyclic solutions on cycles containing
$[-n,n]$ unchanged. Use $w$ on the internal equations and
zero data elsewhere. The solutions have norms bounded by
$K\norm w_\infty$. On their common interior the difference of
two solutions is homogeneous. Applying the same cutoff there
bounds the difference at $k$ by $2K^2\norm w_\infty$ divided
by the distance to the nearer end. The solutions are therefore
Cauchy in $X$ at each fixed index. The limit is a bounded
solution, unique by \eqref{lin:lower}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{lin:abstract}]
Return to the individual steps. An input at every step
gives an input for the grouped equation from $i$ to $i+h$
equal to $\sum_{j=i+1}^{i+h}T_{i+h:j}w_j$. Its norm is
uniformly bounded by a fixed multiple of $\norm w_\infty$.
Solve at multiples of $h$ by Lemmas~\ref{lin:cycle} and~\ref{lin:line}
and fill in the intervening indices. Uniqueness follows by
restriction. We again write $K$ for the inverse bound, now
for the original equation.

Let $\G_{j,i}$ send data placed only at index $i$ to the
value of the solution at $j$. The weighted argument of
Lemma~\ref{lin:cycle}, now in maximum norm with
$c_j=\exp(\tau\min\{|j-i|,n\})$, gives
\begin{equation}\label{lin:green}
                     \norm{\G_{j,i}}\le 2K e^{-\tau |j-i|}
\end{equation}
after choosing $\tau$ small and letting $n$ increase.
Set $P_i=\G_{i,i}$ and $U_i=\id-P_i$. For an input $b$ at $i$
we have
\[
              b=\underbrace{v_i}_{P_i b}
                         +\underbrace{(-T_{i-1}v_{i-1})}_{U_i b}.
\]
The forward trajectory of $P_ib$ is bounded. Conversely a
bounded forward trajectory extended by zero to earlier times
solves the equation with its initial value as its only input.
This proves that $P_i$ projects onto the vectors with bounded
future. The negative of the solution before $i$, completed
at $i$ by $U_ib$, is a bounded past. Conversely any bounded
past, negated before $i$ and replaced by zero from $i$ on,
gives a solution with its terminal value as input at $i$.
Thus $U_i$ projects onto the vectors admitting a bounded
past. Such a past is unique by \eqref{lin:lower}.

The two descriptions give invariance, and $T_i$ is bijective
between successive unstable spaces. Formula \eqref{lin:green}
applied to the future of an input and to the negative past
of an unstable input gives \eqref{lin:dichotomy}.

To see the finite dimensionality, we record a uniform
compactness fact. For fixed $n$, a product of $n$ grouped
operators is the product of the $S_x$ terms plus a collectively
compact family. Expand by the position of the first $C_x$
acting on the input. Before this position the operators
are uniformly bounded. Afterwards the remaining exact
products take a compact set into a common compact set, by
strong continuity on the compact base. The product of the
$S_x$ terms has norm at most $\theta^n$. Each unstable unit
vector is such an image of a uniformly bounded past vector
by \eqref{lin:dichotomy}. Choosing $n$ first and then a finite net
for the compact part proves that the union of the unstable
unit balls is precompact. In particular the rank is finite.

For a fixed single input, insert the solution at one orbit
into the equations at converging orbits. The residuals tend
to zero uniformly by strong continuity on finite windows and
\eqref{lin:green} outside them. The inverse bound gives strong
continuity of the projections. The bound on the projections and a finite net make this
continuity uniform on the compact closure of the unstable unit balls. For two sufficiently
close base points each unstable projection is therefore
injective on the other unstable space. Their dimensions agree.
\end{proof}

\begin{remark}
The dual condition is also necessary. If \eqref{lin:dichotomy}
holds, pair a bounded dual trajectory with any stable vector
and transport the pairing far into the future. The pairing
is unchanged and tends to zero. Use the unique decaying past
for an unstable vector. The two spaces span $X$.
\end{remark}

\begin{proposition}[A uniform gap on periodic orbits]\label{lin:period}
\lean{mapping/Universality/PeriodicSpectrum,mapping/Universality/PeriodicReturn,mapping/Universality/ResolventFactors,mapping/Universality/ComplexExtension}
Under the hypotheses of Theorem~\ref{lin:abstract}, if $\sigma^N x=x$\index[subject]{exponential dichotomy!periodic orbits}
for $N\ge1$, then the spectrum of $\mathsf T=T_{N:0}(x)$
on the complexified space satisfies
\[
     \operatorname{spec}(\mathsf T)\ \subset\
         \{|z|\le e^{-\tau N}\}\ \cup\ \{|z|\ge e^{\tau N}\}.
\]
\end{proposition}
\begin{proof}
The projections repeat after $N$ steps by their characterization
in terms of bounded trajectories. On the stable space apply
\eqref{lin:dichotomy} to $\mathsf T^n$ and take $n$th roots. On the
unstable space do the same for $\mathsf T^{-n}$. The spectral radius
formula gives the two bounds. Complexification changes at
most the prefactor of the exponential estimates.
\end{proof}

\section{A second criterion for compact derivatives}
On a smaller space of holomorphic diffeomorphic parts the derivative of
a renormalization of long period is compact. There we can work directly with the
kernel of the original equation. This observation will save us
from having to extend arbitrary elements of a dual space from
one regularity to another.

\begin{theorem}[Compact operators and the bounded kernel]\label{lin:primal}
\lean{mapping/Universality/CyclicDifference,mapping/Universality/LineOperator,mapping/Universality/Dichotomy}
Let $X$ be a Banach space, $\sigma$ a homeomorphism of a\index[subject]{compact operators!bounded kernel}
compact metric space and $T$ a strongly continuous, collectively
compact family on $X$. Suppose on every exact orbit
\begin{equation}\label{lin:kernel}
      v_{i+1}=T_i v_i\quad(i\in\Z),\qquad
      \sup_i\norm{v_i}<\infty\quad\Longrightarrow\quad v=0.
\end{equation}
On all sufficiently accurate cyclic chains, $\Delta$ is invertible
in the maximum norm, with a bound independent of the period.
If the base is chain recurrent, the bounded inverse and
dichotomy conclusions of Theorem~\ref{lin:abstract} hold
on exact orbits. No separability is needed here.
\end{theorem}
\begin{proof}
If the cyclic differences had no common lower bound, take
chains of accuracy tending to zero and periodic vectors of
maximum norm one, attained at time zero, with
$\norm{\Delta v}_\infty\to0$. Extend periodically over all
integers and use diagonal compactness for the chain points.
The limit is an exact orbit by continuity. At each fixed
index $i$ the vector $v_i$ differs by a term tending to zero
from $T_{i-1}v_{i-1}$. The latter lies in a common precompact
set by collective compactness. Use a further diagonal extraction
to get convergence of the vectors in norm at every fixed time.
Strong continuity and the common operator bound permit passage
to the limit. A bounded solution of \eqref{lin:kernel} of norm
one at zero is impossible. This proves the lower bound. On a
finite product each difference is the identity minus a compact
operator, so Lemma~\ref{lin:Fredholm} gives invertibility.

For a chain recurrent base apply Lemma~\ref{lin:line}.
The construction using \eqref{lin:green} now works word for
word, taking the small component of the operator to be zero
in the argument for finite dimension. The cyclic estimate
itself used no chain recurrence.
\end{proof}

\begin{corollary}[Restriction of a kernel]\label{lin:transferkernel}
\lean{mapping/Universality/KernelRestriction,mapping/Universality/LineKernel,mapping/Universality/GroupedOrbits}
Suppose a Banach space $A$ is continuously and injectively
mapped into $X$, intertwining two linear cocycles. If the
difference in $X$ is injective on bounded two-sided sequences,
condition \eqref{lin:kernel} holds on $A$. This also holds
for the products over $h$ steps on $A$ if they intertwine
with the products on $X$, with bounded single-step norms on
$X$.
\end{corollary}
\begin{proof}
Restrict a bounded solution to $X$ at the given times.
In the grouped case fill the intervening times by the single
steps on $X$. This is a bounded homogeneous solution, hence
zero. Injectivity of the inclusion gives the assertion.
\end{proof}

\leanstep{The compact-operator alternative, the finite cyclic
estimate and the cutoff on the line can be verified independently.
Use actual sums on a finite cyclic index type. For the whole line
the cutoff has finite support. This avoids identifying the dual
of the space of bounded sequences with any space of sequences.}


\chapter{A criterion for the dichotomy by finitely many linear functionals}\label{ch:tests}
\chaptermark{A criterion by linear functionals}
\stab{
\isym{X}{X}\isymdef{X 0}{X^0}\isymdef{jmath}{\jmath}\isymdef{F}{\obslist}\isymdef{Gamma j}{\Gamma_j}\isymdef{a b}{[a,b]}\isym{Lambda i}{\Lambda_i}\isymdef{e i}{e_i}\isymdef{c obs}{\obscost}%
$X,\ X^0,\ \jmath$&A strong Banach space, a weaker one, and the compact inclusion from the first to the second.\\
$\obslist,\ \Gamma_j$&A norming linear space of functionals and the functional at time $j$.\\
$[a,b],\ \Lambda_i,\ e_i$&The block of times, the combined functional starting at $i$, and its dual norm in the strong space.\\
$\obscost$&The sum of the norms of all the individual functionals in the dual of the weaker space.\\
}
\section{The dual condition and finitely many linear functionals}\label{lin:tests}

The hypothesis \eqref{lin:dual} concerns arbitrary elements of
$X^*$. In the application the energy calculation is available
only for finite sums of evaluations. Approximating a general
functional on $C^s(J)$ by evaluations of bounded total variation
would fail even for differentiation at a point. Instead we
first solve a problem with estimates in a weaker norm.

Let $\jmath:X\to X^0$ be a compact continuous inclusion into
another Banach space. A linear subspace $\obslist\subset {X^0}^*$
is norming if
\[
          \norm y_{X^0}=\sup_{\Gamma\in\obslist,\ \norm\Gamma\le1}
                               |\Gamma(y)|.
\]
On an exact orbit and an integer interval $[a,b]$ take a
list $\Gamma_j\in\obslist$ for $a<j\le b$ and put
$\Gamma_a=0$. At level $i$ the combined functional is
\begin{equation}\label{lin:observation}
   \Lambda_i=\sum_{j=i}^b T_{j:i}^*\jmath^*\Gamma_j,\qquad
   e_i=\norm{\Lambda_i}_{X^*},\qquad
   \obscost=\sum_{j=a+1}^b\norm{\Gamma_j}_{{X^0}^*}.
\end{equation}
Thus $\obscost$ is the cost of all tests, while $e_a$
measures their combined dependence on the free initial
condition. The functionals in \eqref{lin:observation} satisfy
an inhomogeneous dual equation.

\begin{proposition}[A sufficient estimate on functionals]\label{lin:testcriterion}
\lean{mapping/Universality/ObservationCriterion,mapping/Universality/TestsOnOrbits,mapping/Universality/RightSolutions,mapping/Universality/PairingGrowth,mapping/Universality/WindowEdges,mapping/Universality/ObservedPieces}
Suppose for some fixed integer $h\ge1$ there are constants\index[subject]{exponential dichotomy!test by finitely many functionals}
$\theta_0<1$ and $C_h<\infty$ such that
\begin{equation}\label{lin:smoothing}
 \norm{T_{i+h:i}v}_X\le \theta_0\norm v_X+C_h\norm{\jmath v}_{X^0} .
\end{equation}
Assume the functionals in \eqref{lin:observation} satisfy
\begin{equation}\label{lin:average}
       \sum_{i=a+1}^b e_i\le \beta(b-a)(e_a+\obscost),
                \qquad \beta(n)/n\longrightarrow0 .
\end{equation}
Then \eqref{lin:dual} holds. In fact, for every bounded
input $w$ there is a solution of \eqref{lin:difference} with
$\Delta v=w$ and $\norm v_\infty\le K_1\norm w_\infty$.
Here the constants are uniform given uniform bounds in
\eqref{lin:smoothing} and \eqref{lin:average} and a bound on $M_*$.
\end{proposition}

We will use this proposition before knowing whether a bounded
solution is unique. The following finite version of duality
explains the particular denominator in \eqref{lin:average}.

\begin{lemma}[The free initial value]\label{lin:separation}
\lean{mapping/Universality/FreeInitial,mapping/Universality/ObservationMaps,mapping/Universality/ForcedSegment,mapping/Universality/WorstObservation,mapping/Universality/FiniteNorming,mapping/Universality/ObservationSeparation,mapping/Universality/DualMaximum}
For fixed $[a,b]$ the best constant in place of $\beta(b-a)$
in \eqref{lin:average} is
\[
 \sup_{\max_i\norm{w_i}_X\le1}\ \
 \inf_{v_a\in X}\max\left\{\norm{v_a}_X,\
                       \max_{a<i\le b}\norm{\jmath v_i}_{X^0}\right\},
         \qquad v_i=T_{i-1}v_{i-1}+w_i .
\]
\end{lemma}
\begin{proof}
Let $z_a=0$, $z_i=\sum_{a<j\le i}T_{i:j}w_j$. In the finite
product of copies of $X^0$ with maximum norm put
$y=(\jmath z_i)_{a<i\le b}$ and
$\mathcal A v=(\jmath T_{i:a}v)_{a<i\le b}$. For the functional
$\Gamma=(\Gamma_i)_{a<i\le b}$ on this product,
\[
      \Gamma(y)=\sum_{j=a+1}^b\Lambda_j(w_j),\qquad
      \mathcal A^*\Gamma=\Lambda_a,\qquad \norm\Gamma=\obscost .
\]
Every solution has observed values $\mathcal A v_a+y$. Testing this
identity and taking unit $w_j$ approaching the individual
dual norms with positive real sign proves one inequality.

Conversely, write $c$ for an admissible constant in
\eqref{lin:average}. For unit data the preceding formula gives
\[
          |\Gamma(y)|\le c(\norm{\mathcal A^*\Gamma}+\norm\Gamma).
\]
This holds for every functional on the product. In fact the
unit ball of $\obslist$ is weak-star dense in that of ${X^0}^*$
by the norming hypothesis and Hahn--Banach separation.
Approximate each component without increasing its norm.
The approximations converge uniformly on the image under
$\mathcal A$ of the unit ball since $\mathcal A$ is compact. Hence the dual
norm of the initial functional passes to the limit.

If $\mathbb B_X$ and $\mathbb B_{\rm prod}$ are the closed
unit balls, a second separation gives
\[
             y\in c\,\overline{\mathcal A(\mathbb B_X)+\mathbb B_{\rm prod}} .
\]
The right side has exactly the support function in the last
inequality. Thus we can write $y=c\,\mathcal A u+c\,z+e$
with $\norm u_X,\norm z_{\rm prod}\le1$ and $\norm e_{\rm prod}$
arbitrarily small. Taking $v_a=-cu$ gives the reverse bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{lin:testcriterion}]
For unit data on an interval of length $n$ take a solution
of cost at most $1+\beta(n)$ in Lemma~\ref{lin:separation}.
The first $h$ steps have $X$ norm bounded by a fixed multiple
of this cost. At each later index \eqref{lin:smoothing} gives
\[
         \norm{v_i}_X\le\theta_0\norm{v_{i-h}}_X+
                              C'_h(1+\beta(n)).
\]
The finitely many intermediate inputs contribute a bounded
amount. Summing the geometric progression gives the strong
bound $c(n)=C''_h(1+\beta(n))=o(n)$ on the whole piece.

For each $k\in\Z$ solve on $[k,k+n]$ for the given bounded
input, with bound $c(n)\norm w_\infty$. Call the solution
$v^{[k]}$ and extend it by zero. Average over starting times,
\[
                  u_i=\frac1n\sum_{k=i-n}^i v_i^{[k]} .
\]
The divisor is $n$ although there are $n+1$ terms. At site
$i$ exactly $n$ intervals contain the entire step from
$i-1$ to $i$. Only two boundary errors remain, giving
\begin{equation}\label{lin:edges}
  (\Delta u)_i=w_i+\frac{v_i^{[i]}-T_{i-1}v_{i-1}^{[i-n-1]}}n .
\end{equation}
Fix $n$ large enough for $(1+M_*)c(n)/n<1/2$. This solution
has norm at most $(1+1/n)c(n)\norm w_\infty$ and its error
has norm at most $\norm w_\infty/2$. Repeat on the residual
and sum the corrections.

Now let $\Lambda_i$ solve the homogeneous dual equation
in \eqref{lin:dual} and be bounded. For any finite set of indices
choose unit inputs approaching the corresponding dual norms
with positive real sign and take zero elsewhere. For an
interval $(a,b]$ containing these indices the solution gives
\[
     \sum_{i=a+1}^b\Lambda_i(w_i)
              =\Lambda_b(v_b)-\Lambda_a(v_a).
\]
The sum of the selected norms is at most
$K_1(\norm{\Lambda_a}+\norm{\Lambda_b})$.
First vary the finite set, using boundedness, to obtain
summability of the dual norms on the line. Then fix one
index and let both ends tend to infinity. Its functional
is zero.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1.18cm,y=.64cm]
 \fill[haze] (4.9,-.37) rectangle (6.1,5.3);
 \foreach \j in {0,...,5}{
    \draw[axisline] (\j,\j)--(\j+5,\j);
    \foreach \k in {0,...,5}{\fill[slate] (\j+\k,\j) circle[radius=.052cm];}
    \ifnum\j>0
    \draw[primary,->,line width=1.5pt] (5.06,\j)--(5.94,\j);
    \fi}
 \node[hot] at (5,0){};
 \draw[second,->] (5.1,0)--(5.88,0);
 \draw[axisline] (6,6)--(11,6);
 \foreach \i in {7,...,11}{\fill[slate] (\i,6) circle[radius=.052cm];}
 \node[hot] at (6,6){};
 \node[below] at (5,-.52){$i-1$};
 \node[below] at (6,-.52){$i$};
 \node[txt,anchor=west] at (6.66,0){One interval ends};
 \node[txt,anchor=west] at (0,6){One interval starts};
 \node[txt,anchor=east] at (11.5,2){Five complete steps};
\end{tikzpicture}
\caption[Why the divisor is the number of steps]{For blocks of
length five, five solutions contribute the whole equation across
the highlighted step. The two orange endpoints contribute the
boundary terms in \eqref{lin:edges}. Their norms are small after
division by five in this illustration, or by $n$ in the proof
as $n$ grows.}\label{fig:edge}
\end{bookfigure}

\begin{remark}[Why the observation norm may be weak]
The finite problem asks only for a bound on the initial
strong norm and all the observed weak norms. Estimate
\eqref{lin:smoothing} recovers the strong bound after a fixed
number of steps. Requiring control of every strong derivative
by point evaluations with bounded total variation would rule
out even the functional $v\mapsto v'(0)$. For example the
functions $\sin(nt)/n$ tend uniformly to zero, while their
derivatives at zero are all one.
\end{remark}

\leanstep{The only infinite sum in the construction of a bounded right
solution is the geometric series of corrections to the residual.
One can choose a new solution for every residual without
selecting a linear right inverse.}


\chapter{The symmetry estimate at the scales of the restrictive intervals}\label{ch:windows}
\chaptermark{The scales of the restrictive intervals}
\stab{
\isym{ell}{\ell}\isym{d}{d}\isym{u}{u}\isymdef{N H}{\abstractnorm_\HH}\isymdef{L}{\protect\widehat L}\isym{p}{p}\isymdef{P u}{\Pc_u}\isymdef{T u H}{\Thh}\isymdef{p}{p^\#}\isymdef{G p}{G(p)}\isymdef{loss p}{\loss(p)}\isymdef{r k}{r_k}\isymdef{kappa 1}{\kappa_1}\isymdef{V}{\Vcal}\isymdef{g k}{\protect\widetilde g_k}%
$\ell,\ d,\ u$&The given real order, the least even integer at least $\ell$, and an order in $[\ell,d]$.\\
$\abstractnorm_\HH$&The norm at the order $u$ on the half-plane. It is the area at $u=2$.\\
$\widehat L,\ p$&A finite evaluation test annihilating affine functions and its Cauchy kernel on $\HH$.\\
$\Pc_u,\ \Thh$&The centered pullback of fields by $Q_u$ and its transfer on differentials in the half-plane.\\
$p^\#,\ G(p),\ \loss(p)$&Reflection across the imaginary axis, the pointwise asymmetry and the loss of norm under one transfer.\\
$r_k,\ \kappa_1,\ \Vcal,\ \widetilde g_k$&Decreasing radii, a bound smaller than one for their successive ratios, a window in the half-annulus $\tfrac12<|z|<1$, and the integral of the asymmetry on the window at scale $r_k$.\\
}
\index[subject]{symmetry estimate!at the scales of the restrictive intervals}%
We have an estimate for the integral of the asymmetry on a band
in a strip. Our observations take place on concentric scales in the
half-plane, one for each restrictive interval. The exponential
chart takes horizontal translations to dilations. The two
horizontal lines in Theorem~\ref{r:integralbound} become two rays,
and the band becomes a sector. We can afford as many windows as there are renormalizations,
because we add the integrals before we square. Only the overlap of the windows matters, and the ratios of
the scales bound it.

\section{Choosing the even end}
From here on let
\begin{equation}\label{lin:interval}
  \ell\ge2,\qquad d=2\lceil\ell/2\rceil,\qquad
  \ell\le u\le d .
\end{equation}
Assume the hypotheses of Theorem~\ref{an:goal} on this interval.
So at each $u\in[\ell,d]$ with $u>2$ we have a norm $\abstractnorm$
with the four properties, and at $u=2$ we use the area. When
$\ell=d$ there is no parameter change. We use the estimate of
Chapter~\ref{ch:reflection} at a fixed $u$ first. The constants
controlling the later inverse on the entire interval will come from
compactness.

\section{The sizes of a test}
For a real finite sum $\widehat L$ of evaluations on $I$
annihilating affine functions, put
\[
 p(z)=q_{\widehat L}(z)=
       \widehat L\big(x\mapsto(z-x)^{-1}\big).
\]
As in Chapter~\ref{ch:pullback}, extend the test complex
linearly when using a complex kernel. Recall that $I_\HH(p)$
is $\int_\HH|p|\dA$. First, on this support
\begin{equation}\label{lin:area}
                     I_\HH(p)\le C\norm{\widehat L}_{\TV}.
\end{equation}
Here the total variation is the sum of the absolute coefficients
after combining equal evaluation points. On $|z|\le2$ integrate
each simple pole in a disk of radius three around it. On
$|z|>2$ subtract $1/z+x/z^2$, leaving $x^2/(z^2(z-x))$
with modulus at most $2/|z|^3$. Both integrals are finite. The
same bound applies in rescaled coordinates, since a dilation
preserves the area of a quadratic differential. We need this
estimate for the rescaled errors of Chapter~\ref{ch:observations}.
The total variation of a combined functional can be very large, so
it is of no use for the differential of a whole block.

In this chapter we use the half-plane form of the transfer,
\[
  \Thh p=q_{\widehat L\circ\Pc_u},\qquad
  (\Pc_u w)(x)=
  \begin{cases}
   (w(Q_u(x))-w(0))/Q_u'(x)&x\ne0,\\
   0&x=0 .
  \end{cases}
\]
It agrees with $\T_u$ in strip coordinates by
\eqref{p:intertwine}. In particular the new test annihilates
affines, since $\Pc_u1=0$ and $\Pc_u\id=\id/u$. The second size of
a test is its norm. The norm is comparable with the area on
holomorphic differentials. By invariance and disjoint restriction
it does not increase under the pullback by a holomorphic injection
$\psi:\HH\to\HH$. By \eqref{r:alltests} in the two exponential
charts it does not increase under the transfer of a test. So
\begin{equation}\label{lin:energybounds}
 I_\HH(p)\le\abstractnorm_\HH(p)\le C_{\rm eq}I_\HH(p),\quad
 \abstractnorm_\HH(\psi^*p)\le\abstractnorm_\HH(p),\quad
 \abstractnorm_\HH(\Thh p)\le\abstractnorm_\HH(p).
\end{equation}
The first two hold for every $p\in A^1(\HH)$. For later use set
\begin{align}
 p^\#(z)&=\overline{p(-\bar z)},&
 G(p)&=\sqrt{(|p|+|p^\#|)^2-|p+p^\#|^2},\label{lin:symgap}\\
 \loss(p)&=\abstractnorm_\HH(p)-\abstractnorm_\HH(\Thh p).&&\label{lin:loss}
\end{align}
The loss is nonnegative by \eqref{lin:energybounds}.
For $\stripQ=\exp_u^*p$ the reflection of $\stripQ$ is
$\exp_u^*p^\#$, by differentiation of the exponential.
Thus $G(p)\dA$ pulls back to $\asym_{\stripQ}\dA$, by
\eqref{r:asymprop}, and $\loss(p)=\loss(\stripQ)$ by conformal
invariance.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \fill[haze] (0,0) rectangle (5.2,4.12);
 \fill[sea!8!white] (0,1.03) rectangle (5.2,3.09);
 \draw[axisline] (0,0)--(5.2,0) (0,4.12)--(5.2,4.12);
 \draw[guide] (0,1.03)--(5.2,1.03) (0,3.09)--(5.2,3.09);
 \foreach \i in {0,...,3}{
   \pgfmathtruncatemacro{\pc}{85-17*\i}
   \fill[sea!\pc!white] (4.12-1.14*\i,1.42) rectangle ++(.58,.51);}
 \draw[second] (0,.22)--(5.2,.22) (0,3.9)--(5.2,3.9);
 \node[left] at (0,1.03){$\lambda$};\node[left] at (0,3.09){$u-\lambda$};
 \node[left] at (0,0){$0$};\node[left] at (0,4.12){$u$};
 \node[txt] at (.5,2.6){$W$};
 \draw[orbit] (5.55,2.05)--node[above]{$\exp_u$}(7.15,2.05);
 \begin{scope}[shift={(10.85,.42)}]
 \fill[haze] (-3.25,0) arc[start angle=180,end angle=0,radius=3.25]--cycle;
 \draw[axisline,->] (-3.42,0)--(3.46,0);
 \foreach \i in {0,...,3}{
    \pgfmathtruncatemacro{\pc}{85-17*\i}
    \pgfmathsetmacro{\r}{3.17*exp(-.48*\i)}
    \pgfmathsetmacro{\v}{.78*\r}
    \fill[sea!\pc!white] (63:\r) arc[start angle=63,end angle=90,radius=\r]--(90:\v) arc[start angle=90,end angle=63,radius=\v]--cycle;}
 \draw[second] (170:3.22)--(0,0)--(10:3.22);
 \node[dot] at (0,0){};
 \node[above] at (1.7,2.9){$\Vcal$};
 \node[txt] at (0,-.56){Concentric windows};
 \end{scope}
 \node[txt] at (2.6,-.25){Translated rectangles};
\end{tikzpicture}
\caption[Translations become dilations]{The upper and lower orange
trace lines are sent to two rays. The green rectangles in the band
$W$ are mapped to windows at the scales of the renormalizations. Successive
windows may overlap, a bounded number of times.
Both the angular width and the gaps have been enlarged for visibility.}
\label{fig:sector}
\end{bookfigure}

\section{Two rays and a family of concentric windows}\index[subject]{symmetry estimate!concentric windows}
A line at height $y$ maps to a ray at angle $\pi y/u$.
With $e=1/64$ as in Chapter~\ref{ch:reflection}, the quantity
$L_u(\stripQ)$ becomes
\begin{equation}\label{lin:tworays}
 L_u(\exp_u^*p)=\frac{\pi}{u}
 \sum_{y\in\{e,u-e\}}\int_0^\infty
     |r^2p(re^{\ii\pi y/u})|\frac{\dd r}r .
\end{equation}
Indeed $r=e^{\pi t/u}$ and $|\exp_u'(t+\ii y)|=(\pi/u)r$. The factor
$r^2$ comes from the quadratic differential. The measure $\dd r/r$
gives equal weight to every dyadic annulus, and two successive
return scales are a bounded distance apart in it. The same change of
variables explains why we can add the asymmetries over all the
scales.

\begin{normproposition}[One window for each renormalization]\label{lin:bandwindows}
\leancurrent{mapping/Universality/ActualWindows,mapping/Universality/WindowCount,mapping/Universality/ComparisonBand,mapping/Universality/MarkedWindows}
Let $u\ge2$ and let $W$ be the interior band of
Chapter~\ref{ch:reflection}. Choose a nonempty open set
$\Vcal\Subset\exp_u(W)\cap\{1/2<|z|<1\}$. Let $r_a>r_{a+1}>\dots>r_b>0$
with $r_{k+1}/r_k\le\kappa_1<1$, and for a test $\widehat L$ with
Cauchy kernel $p$ put
\[
 \widetilde g_k=\int_{r_k\Vcal}G(p)\dA\qquad(a\le k\le b).
\]
Then
\[
 \sum_{k=a}^b\widetilde g_k
 \le 4m\sqrt{\loss(p)\big(\loss(p)+K_u L_u(\exp_u^*p)\big)},\qquad
 m=1+\left\lceil\frac{\log 2}{|\log\kappa_1|}\right\rceil ,
\]
with the constant $K_u$ of Theorem~\ref{r:integralbound}.
\end{normproposition}
\begin{proof}
If $z\in r_k\Vcal$, then $|z|<r_k<2|z|$. At most $m$ of the radii
lie in this interval, since each is at most $\kappa_1$ times the
preceding one. The sets $r_k\Vcal$ lie in the sector $\exp_u(W)$,
which is invariant under dilations. So their indicators add up to at
most $m$ times the indicator of the sector, and
\[
 \sum_{k=a}^b\widetilde g_k\le m\int_{\exp_u(W)}G(p)\dA
 =m\int_W\asym_{\stripQ}\dA,\qquad\stripQ=\exp_u^*p,
\]
by the change of variables. Apply Theorem~\ref{r:integralbound} and
\eqref{lin:loss}.
\end{proof}

\begin{remark}[The small quantity to be estimated]
Neither the area of $p$ nor the total variation of its test
appears on the right. In Chapter~\ref{ch:observations} the loss
will be estimated by the cost of a block of functionals. In
Chapter~\ref{ch:read} the two ray integrals will be summed over the
scales of the restrictive intervals. Each estimate uses the same
test at the initial level, and the windows are placed at the actual
radii $r_k$ of these intervals.
\end{remark}

\leanstep{A dilation changes area by exactly the inverse of
the factor in the transformation law for the absolute value of
a quadratic differential. The bounded overlap of the dilates of
the window at the radii $r_k$ is a counting statement about a
sequence with ratios at most $\kappa_1$. In Lean it is
\verifiedsource{mapping/Universality/MarkedWindows.lean}{\leanid{marked_in_band}}.}


\chapter{The quadratic differential of a functional on the critical orbit}\label{ch:observations}
\chaptermark{The quadratic differential of a functional}
\stab{
\isym{u}{u}\isym{alpha}{\alpha}\isym{X}{X}\isym{X 0}{X^0}\isym{F}{\obslist}\isym{Lambda i}{\Lambda_i}\isymdef{L i}{L_i}\isym{e i}{e_i}\isym{a b}{[a,b]}\isymdef{delta j}{\delta_j}\isymdef{r j}{r_j}\isym{A}{A}\isym{L}{\protect\widehat L}\isym{p}{p}\isymdef{E j}{E_j}\isym{E}{E}\isym{Xi}{\Xi}%
$u,\ \alpha$&A current order in $[\ell,d]$ and $\alpha=1/u$.\\
$X,\ X^0,\ \obslist$&The full spaces $X^s=C^s(J,\R)$ and $C(J,\R)$, and the space of finite evaluation tests.\\
$\Lambda_i,\ L_i,\ e_i$&The combined functional on variations of the diffeomorphic part, its expression on phase fields and its initial dual norm at level $i$.\\
$[a,b],\ \delta_j,\ r_j$&The time block, the signed endpoint $a_{j:a}$ at depth $j-a$ relative to level $a$, and its absolute value.\\
$A,\ \widehat L,\ p$&An affine correction at the two endpoints, the corrected test and its Cauchy kernel.\\
$E_j,\ E,\ \Xi$&The test on a rescaled infinitesimal coordinate change, the sum of these tests and the discrepancy after the folding map.\\
}
\index[subject]{quadratic differential!of a functional on the critical orbit}%

In this chapter we represent a functional on the critical orbit by
a quadratic differential, and we bound the change of its norm
through the folding map. Apply a test at the end of a long orbit
segment. Its pullback to the first level may have very large
coefficients. It would
be tempting to estimate the area of the associated differential
by their sum. All we really need is the \emph{change} in its
norm through the folding map. An infinitesimal change of coordinates
provides a cancellation for exactly that difference.

\section{The linear target}
The order interval in this statement is the entire interval
\eqref{lin:interval}. The operator $T_i$ always denotes the
derivative at fixed order. We put $X=X^s$, $s\ge2$, and
use $X^0$ for the weaker space of Chapter~\ref{ch:tests}.

\begin{theorem}[Exponential dichotomy on towers]\label{lin:dynamics}
\lean{mapping/Universality/NormDichotomy,mapping/Universality/FourProperties,mapping/Universality/NormComparison,mapping/Universality/OrderAverage,mapping/Universality/FourOrders,mapping/Universality/ConditionalOrders,mapping/Universality/MarkedDichotomy,mapping/Universality/RegularitySplitting,mapping/Universality/TowerDichotomy,mapping/Universality/TowerProjections}
Under the hypotheses of Theorem~\ref{an:goal}, on the joint\index[subject]{exponential dichotomy!along towers}
compact family with $u\in[\ell,d]$, the
operators $T_i$ on $X$ have the uniform exponential dichotomy
\eqref{lin:dichotomy}. The same holds on $\Bsp^s$. On both
spaces $\Delta$ has a uniformly bounded inverse on bounded
two-sided sequences. The projections are continuous in operator
norm. The unstable spaces have finite, locally constant dimension.
The projections at different integer $s\ge2$ agree upon restriction
and the unstable ranges agree as spaces of functions.
\end{theorem}

Proposition~\ref{lin:smooth} verifies the highest derivative
and compactness conditions of Theorem~\ref{lin:abstract}.
Proposition~\ref{real:chains} gives recurrence already inside each
fiber. It remains to exclude a bounded homogeneous dual trajectory.
To do this we fix $u$ temporarily. Once we have vanishing for each
$u$, we will apply the abstract theorem once to the joint compact
family. This order of proof also explains why a constant depending
on $u$ in Proposition~\ref{lin:bandwindows} is sufficient.

\section{The two forms of a test}\label{lin:energy}
We use as $\obslist$ the finite real linear combinations of
evaluations on $J$. They norm $X^0$, and their norm is total
variation, denoted by $\norm{\cdot}_{\TV}$. All $\Lambda_i$
in \eqref{lin:observation} are again finite sums of evaluations
by \eqref{lin:return}--\eqref{lin:endpoint}. We will often vary the
\emph{values} of $f_i$ by a field $Z$ on $I$. The resulting
functional is
\[
                  L_i(Z)=\Lambda_i(Z\circ\phi_i).
\]
Its dual $C^s(I)$ norm is comparable with $e_i$ uniformly in
$i$. To recover a variation $v$ on $J$, take $Z=v\circ\psi_i$
on $\phi_i(J)$ and extend to the left by its Taylor polynomial
of degree $s$ at $\phi_i(0)$. These extensions have uniformly
bounded operator norms and depend continuously on the diffeomorphic part
for each fixed $v$.

Here is the difficulty. The total variation of $L_a$ can be
very large even if $e_a$ is small. Thus the area of its Cauchy
kernel need not be controlled by the initial dual norm. We will
bound the \emph{loss} of energy by this norm and the cost of
the functionals.

\begin{lemma}[Extension and total variation]\label{lin:extend}
\lean{mapping/Universality/PhaseObservations,mapping/Universality/PhaseExtension,mapping/Universality/PhaseJets,mapping/Universality/GlobalComposition,mapping/Universality/EvaluationTests}
The set $\obslist$ is norming on $X^0$. For $\Gamma\in\obslist$
its norm on $X^0$ is its total variation. The extension taking
$v$ to $Z$ above has norm bounded independently of the tower,
and its value on a fixed $v$ varies continuously on the marked
family in $C^s(I)$.
\end{lemma}
\begin{proof}
Point evaluations detect a point of maximum modulus. For the
reverse estimate on the total variation choose the signs of
the coefficients at the distinct atoms and interpolate linearly
between them. This continuous function has norm at most one
and realizes the sum of absolute values. For the extension
take the degree $s$ Taylor polynomial of $v$ to the left of
zero, calling the result $\widetilde v$. Put
$Z=\widetilde v\circ\psi_i$ on $I$. The full inverse ranges
are in a common bounded interval and the derivatives of the
inverses are uniformly bounded through order $s$. The chain
rule proves the bound. Uniform continuity of the derivatives
of a fixed $\widetilde v$ proves the asserted continuity.
One can equally use the Taylor extension at $\phi_i(0)$ of
the composition on the actual range, with the same bounds.
\end{proof}

\section{The action of a renormalization on a change of coordinates}\index[subject]{renormalization!change of coordinates}

Fix an integer block $[a,b]$ and the functionals of \eqref{lin:observation}, still
with $\Gamma_a=0$. Let $\delta_j$ denote the signed endpoint at level
$j$ in the coordinates of level $a$, and $r_j=|\delta_j|$, so $\delta_a=1$.
The real bounds give
\begin{equation}\label{lin:scales}
         0<\kappa_0\le r_{j+1}/r_j\le\kappa_1<1 .
\end{equation}
Correct $L_a$ by the unique combination $A$ of evaluations
at $-1,1$ agreeing with it on affine functions. Its coefficients
are bounded by $Ce_a$. From now on use the single differential
\[
                    \widehat L=L_a-A,\qquad p=q_{\widehat L}.
\]

For example, if $L_a(1)=m_0$ and $L_a(\id)=m_1$, then
\[
       A(Z)=\tfrac12(m_0-m_1)Z(-1)+\tfrac12(m_0+m_1)Z(1).
\]
This is the only use of evaluations outside the actual
range of the diffeomorphic part in the initial correction.

There is also a local cancellation to be used below. A pole
at $x$ moves to $\psi(x)$ when we change coordinates. To
compare the two kernels, the pullback contributes two factors
of the derivative at the variable $z$. The transformation of
the field contributes the reciprocal derivative at the atom.
One can see both factors in the following calculation.

\begin{example}[Subtract before estimating]\label{lin:pole}
Take the fractional linear chart $\psi(z)=z/(2-z)$ near
$[-1,1]$. Its pole is outside that interval. We have
\[
 \frac{\psi'(z)^2}{\psi'(x)(\psi(z)-\psi(x))}
     =\frac{1}{z-x}\frac{(2-x)^3}{(2-z)^3}.
\]
After subtracting $1/(z-x)$, the difference of two cubes
leaves the holomorphic function
\[
     \frac{(2-x)^2+(2-x)(2-z)+(2-z)^2}{(2-z)^3}.
\]
In particular the value on the diagonal is $3/(2-x)$.
For a general conformal chart the same value on the
diagonal is $\tfrac32\psi''(x)/\psi'(x)$, by Taylor expansion.
The pole of each summand gives no indication of the size
of the difference as a function of the atom.
\end{example}

\begin{bookfigure}
\begin{tikzpicture}[x=3.9cm,y=.295cm]
\begin{scope}
  \draw[axisline,->] (-.85,0)--(.87,0) node[right] {$z$};
  \draw[axisline,->] (0,-6.85)--(0,7.4);
  \begin{scope}
   \clip (-.8,-6.6) rectangle (.8,6.85);
   \foreach \a/\b in {-.8/-.07,.07/.8}{
    \draw[minor,densely dashed,domain=\a:\b,samples=100] plot(\x,{1/\x});
    \draw[primary,domain=\a:\b,samples=100] plot(\x,{8/(\x*(2-\x)^3)});
   }
  \end{scope}
  \node[orchid] at (-.55,-3.45){$1/z$};
  \node[sea] at (-.57,3.3){$\dfrac{8}{z(2-z)^3}$};
  \node[txt] at (0,-8.33){Two kernels at the atom $x=0$};
\end{scope}
\begin{scope}[shift={(1.99,0)}]
  \draw[axisline,->] (-.85,0)--(.87,0) node[right] {$z$};
  \draw[axisline,->] (0,-6.85)--(0,7.4);
  \draw[guide] (-.8,1.5)--(0,1.5);
  \draw[second,domain=-.8:.8,samples=101] plot(\x,{(12-6*\x+\x*\x)/(2-\x)^3});
  \node[hot] at (0,1.5){};
  \node[above left] at (-.015,1.5){$3/2$};
  \node[copper,fill=white] at (.06,-3.36){$\dfrac{12-6z+z^2}{(2-z)^3}$};
  \node[txt] at (0,-8.33){Their difference extends through zero};
\end{scope}
\end{tikzpicture}
\caption[The same principal part at a moving atom]{The real
sections of Example~\ref{lin:pole} on $[-4/5,4/5]$, at the
same vertical scale. Both kernels have residue one. Subtracting
them before pairing with the functional allows us to use
its dual norm on smooth functions.}\label{fig:pole}
\end{bookfigure}

\begin{lemma}[Cost of the energy loss]\label{lin:defect}
\leancurrent{mapping/Universality/BlockCosts,mapping/Universality/AbstractNorm,mapping/Universality/NormComparison,mapping/Universality/QuadraticComparison}
For the norm at the fixed order $u$, with area at $u=2$, we have
\[
  0\le\abstractnorm_\HH(p)-\abstractnorm_\HH(\Thh p)
            \le C(e_a+\obscost)
\]
uniformly in the length of the block and the functionals.
In the notation \eqref{lin:loss} this says that
$0\le\loss(p)\le C(e_a+\obscost)$.
\end{lemma}
\begin{proof}
For a field $Z$ and $j>a$ subtract the affine field matching
its values at $0,\delta_j$ and rescale. Put
\[
 \beta_j(x)=\frac{Z(\delta_jx)-xZ(\delta_j)-(1-x)Z(0)}{\delta_j},\qquad
 E_j(Z)=\Gamma_j\!\left(t\mapsto
  (\beta_j\circ f_j-f_j'\beta_j)(t^\alpha)\right).
\]
The test $E_j$ kills affine fields. In the coordinates of
level $j$ it is a combination of evaluations on $I$ with
total variation at most $C\norm{\Gamma_j}_{\TV}$, apart from the
factor $1/\delta_j$ outside the field. More precisely
$E_j(Z)=\delta_j^{-1}\widetilde E_j(Z(\delta_j\,\cdot))$ with this bound
on $\widetilde E_j$. Hence
$q_{E_j}(z)=\delta_j^{-2}q_{\widetilde E_j}(z/\delta_j)$.
Area is unchanged, using conjugation for $\delta_j<0$. By \eqref{lin:area},
\begin{equation}\label{lin:inputareas}
          E=\sum_{j>a}E_j,\qquad I_\HH(q_E)\le C\obscost .
\end{equation}

Let $\psi=\psi_a$ and take $Z=\Pc_u w$ for a smooth $w$.
We claim the identity of finite tests
\begin{equation}\label{lin:cancel}
 \Xi(w)=(\widehat L-E)(\Pc_u w)
      = L_a\left(\frac{w\circ\psi-w(0)}{\psi'}\right)-A(\Pc_u w).
\end{equation}
To see it, first consider a smooth odd field $Z$. The
infinitesimal change of coordinates on the map is
$Z\circ f_a-f_a'Z$. In an iterate the term $Z(f_a(x))$
from one step is multiplied at the next step by $f_a'(f_a(x))$
and cancels the input term of that step. For a renormalization of
period $q$ only $Z\circ f_a^q-(f_a^q)'Z$ remains. At $\delta_j$
the endpoint variation is $Z(\delta_j)$, since the multiplier
differs from one. Rescaling the output subtracts
$f_j(x)Z(\delta_j)/\delta_j$, and rescaling the input adds
$f_j'(x)xZ(\delta_j)/\delta_j$. Together these give precisely the
field tested in $E_j$, as $Z(0)=0$.

For $Z=\Pc_u w$ the variation of the diffeomorphic part in this calculation is
\[
            Z\circ\phi_a-\phi_a'(w-w(0)).
\]
The cancellation is valid even if this variation is only
continuous at a critical argument. Every formula for a finite
renormalization uses just its values, by \eqref{lin:return}--\eqref{lin:endpoint}.
Thus $E(Z)$ equals $\Lambda_a$ on the displayed variation.
In detail,
\[
 E(Z)=L_a(Z)-\Lambda_a\!\left(\phi_a'(w-w(0))\right).
\]
Use $\psi'\circ\phi_a=1/\phi_a'$ and subtract $A(Z)$ to
obtain \eqref{lin:cancel}.
No initial test appears because $\Gamma_a=0$.

The test $\Xi$ is supported on $J$, since $Q_u(I)=J$.
It kills affine functions because $\Pc_u$ carries affine
functions into affine functions.
Its dual $C^s(J)$ norm is at most $Ce_a$ by \eqref{lin:cancel},
since $A(\Pc_u w)$ is a bounded coefficient of size $O(e_a)$
times $w(1)-w(0)$. We next compare its kernel with $p$.
We claim
\begin{equation}\label{lin:kernelerror}
                       I_\HH(\psi^*q_{\Xi}-p)\le Ce_a.
\end{equation}
On a uniform neighborhood of $\phi_a(J)$ the kernel
\[
       \frac{\psi'(z)^2}{\psi'(x)(\psi(z)-\psi(x))}-\frac1{z-x}
\]
extends across the diagonal with uniformly bounded derivatives
through order $s$ in $x$. This follows by factoring
$\psi(z)-\psi(x)$ and using a common neighborhood of injectivity,
available by compactness and the derivative lower bound.
Apply \eqref{lin:cancel} to $w(t)=(\psi(z)-t)^{-1}$, extending
the real tests complex linearly. The displayed difference
is the kernel paired with $L_a$ after cancellation of the
diagonal. The remaining terms come from $w(0)$ and the two
endpoint corrections. They are bounded by $Ce_a$ times
\[
              1+|z-\phi_a(0)|^{-1}+|z-1|^{-1}+|z+1|^{-1},
\]
which is integrable on this neighborhood.

On the exterior, the $C^s$ bound on $L_a$ controls the kernel
away from $\phi_a(J)$, and the correction at $-1$ contributes
at most a simple pole. At infinity use the two cancellations
of $\widehat L$ as in \eqref{lin:area}, now in the $C^s$ norm of the
subtracted kernel. For $\psi^*q_{\Xi}$ change variables by $\psi$.
The image of the exterior misses a uniform neighborhood of
$J$ in $\HH$, by the local inverse near $J$ and global
univalence in $\HH$. The dual bound on $\Xi$ and the same
subtraction at infinity prove \eqref{lin:kernelerror}.

Finally $q_{\Xi}=\Thh(p-q_E)$. The transfer is nonexpanding
on tests by \eqref{an:hyp} and symmetrization, with the two-layer
formula at order two. Conformal invariance and \eqref{an:cut}
give the bound for $\psi^*$. Use area equivalence on the two
holomorphic errors in \eqref{lin:inputareas} and \eqref{lin:kernelerror}.
We obtain
\begin{align*}
 \abstractnorm_\HH(p)&\le \abstractnorm_\HH(\psi^*q_{\Xi})+Ce_a\\
 &\le \abstractnorm_\HH(\Thh p)+\abstractnorm_\HH(\Thh q_E)+Ce_a\\
 &\le \abstractnorm_\HH(\Thh p)+C(e_a+\obscost).
\end{align*}
This is the desired estimate.
\end{proof}


\chapter{The exponential dichotomy along towers}\label{ch:read}
\chaptermark{The exponential dichotomy}
\stab{
\isym{a b}{[a,b]}\isym{k}{k}\isymdef{delta k}{\delta_k}\isym{r k}{r_k}\isym{L}{\protect\widehat L}\isymdef{L k}{L_k}\isymdef{e k}{e_k}\isymdef{gamma k}{\gamma_k}\isym{B}{\Bnd}\isymdef{S}{\tot}\isymdef{P k}{P_k}\isymdef{F k}{F_k}\isymdef{A k}{A_k}\isymdef{norm zeta diamond}{\norm{\zeta}_\diamond}\isym{p}{p}\isym{g k}{\protect\widetilde g_k}%
$[a,b],\ k$&A finite orbit segment and a level in that segment.\\
$\delta_k,\ r_k$&Its signed central scale relative to level $a$ and the modulus of that scale.\\
$\widehat L,\ L_k$&The corrected test at the initial level and the combined functional at the current level.\\
$e_k,\ \gamma_k$&The norm of the combined functional $\Lambda_k$ on the variations in $X=X^s$, and the total variation of the functional $\Gamma_k$.\\
$\Bnd,\ \tot$&The cost at entry $e_a+\obscost$ and the total cost $\sum_ie_i+\obscost$ of a block.\\
$P_k,\ F_k$&Weighted sums of the costs of the earlier functionals and of those still to come.\\
$A_k,\ \norm{\zeta}_\diamond$&The size of the list at the scale $r_k$, and the norm which measures the decay of a profile $\zeta$ with its derivatives.\\
$p,\ \widetilde g_k$&The Cauchy kernel of $\widehat L$ and the integral of its asymmetry on the window at scale $r_k$.\\
}
\index[subject]{exponential dichotomy!along towers}%
In this chapter we prove the exponential dichotomy for the
derivatives of renormalization along a tower. We pass from the loss
of norm in a single fold to a long sequence of restrictive returns.
A perturbation supported in a deep
central interval is read just once on the way back to that interval.
We can therefore test every level with the same quadratic
differential $p$, each time at a different scale. The difficulty is
that its total area can be large even when the functionals are
small.

Chapter~\ref{ch:observations} bounds the loss of $p$ in one fold by
the cost at entry. Chapter~\ref{ch:windows} gives one window for each
renormalization, at the price of two ray integrals. In this chapter we sum
both ray integrals directly over the restrictive intervals. They
cost the total $\tot$, the quantity we are trying to bound. Since
the windows enter through a square root, this is enough. We obtain
an estimate independent of the length of the orbit segment, and the
dichotomy follows.

\section{The bound to be proved}\label{an:obs}
Fix an order $u$ in \eqref{lin:interval}. We keep the block $[a,b]$,
the functionals $\Gamma_j$ with $\Gamma_a=0$, the combined
functionals $\Lambda_i$ of \eqref{lin:observation} and the scales of
\eqref{lin:scales}. Write $\gamma_i=\norm{\Gamma_i}_{\TV}$ and
$\obscost=\sum_i\gamma_i$ for the cost of the individual
functionals. We distinguish two quantities by setting
\[
 \Bnd=e_a+\obscost,\qquad \tot=\sum_{i=a}^b e_i+\obscost .
\]
The first bounds the cost of one fold, by Lemma~\ref{lin:defect}.
The second measures the entire list.
Proposition~\ref{lin:testcriterion} asks for a bound on $\tot$ which
is sublinear in the length of the block. We will prove a bound
independent of that length.

\begin{normproposition}[Finite functionals]\label{an:target}
\leancurrent{mapping/Universality/BlockCosts,mapping/Universality/AbstractNorm,mapping/Universality/MarkedReading,mapping/Universality/RemainderBound}
Assume the four properties of Section~\ref{an:start} at the fixed
order $u$, with the area at $u=2$. There is a constant $C$ such
that every block as above satisfies
\[
 \boxed{\;\tot\le C\,\Bnd.\;}
\]
The constant may depend on $u$, the period bound, $s$ and the
comparison of the norm with the area. It does not depend on the
tower, the block or the functionals.
\end{normproposition}

The proof ends in Section~\ref{an:sumsec}. It uses the norm only
through Lemma~\ref{lin:defect} and
Proposition~\ref{lin:bandwindows}. From there on we estimate
integrals and test real functionals.

\section{Reading the central interval}
The first observation is that a perturbation supported inside a
restrictive interval is read once during the renormalization. This allows us
to recover $L_k$ from the same $\widehat L$ for all $k$. Put
\[
 P_k=\sum_{a\le i<k}\kappa_1^{k-i}\gamma_i
\]
to measure the earlier functionals at level $k$. Summing first
over $k$ gives $\sum_kP_k\le C\obscost$.

\begin{lemma}[A perturbation in the central interval]\label{lin:read}
\leancurrent{mapping/Universality/BlockCosts,mapping/Universality/EarlierReading}
For every function $\chi$ of class $C^s$ with compact support in
$(-1,1)$ and $a\le k\le b$ we have
\begin{equation}\label{lin:zoom}
 \left| \widehat L(\delta_k\chi(\cdot/\delta_k))-L_k(\chi)\right|
  \le P_k\norm\chi_0 .
\end{equation}
\end{lemma}
\begin{proof}
Put $Z=\delta_k\chi(\cdot/\delta_k)$. For the return from $a$ to $j\le k$,
the intermediate images are disjoint from the support of $Z$.
The final image picks up $Z$ and the periodic endpoint picks
up zero. Thus, by Lemma~\ref{lin:variation},
\[
 T_{j:a}(Z\circ\phi_a)=
 \begin{cases}
  (\delta_k/\delta_j)\chi(\delta_j\phi_j/\delta_k),&j<k,\\
  T_{j:k}(\chi\circ\phi_k),&j\ge k .
 \end{cases}
\]
The second line follows by composition after time $k$. So all the
functionals from $k$ on give $L_k(\chi)$. Each earlier one costs at
most $\gamma_j(r_k/r_j)\norm\chi_0\le\gamma_j\kappa_1^{k-j}\norm\chi_0$.
The correction at $\pm1$ vanishes, since $A(Z)=0$.
\end{proof}

The estimate is homogeneous. It requires no normalization of the
list. We extend all the tests complex linearly, so
\eqref{lin:zoom} holds for complex $\chi$ too.

\section{A single estimate at the return scales}\label{an:scalesec}
The Cauchy kernel at scale $r_k$ still sees points outside the
central interval. How much do they cost? At an earlier scale $r_j$
the kernel contributes a factor $r_k/r_j$ and the normalization of
the field contributes another. We can use the restrictive intervals
themselves to make this decomposition. Define the size of the list
at level $k$ by
\[
 A_k=\sum_{j=a}^k(r_k/r_j)^2\,(e_j+P_j+\gamma_j).
\]
Thus
\begin{equation}\label{an:scaleest}
 e_k\le A_k,\qquad \sum_{k=a}^b A_k\le C\tot .
\end{equation}
Indeed $\sum_kP_k\le C\obscost$, and summing in $k$ first costs
another geometric series, by \eqref{lin:scales}. For a real or
complex function $\zeta$ of class $C^s$ on $\R$ measure its decay,
with derivatives, by
\[
 \norm{\zeta}_\diamond
 =\max_{0\le l\le s}\,\sup_{t\in\R}\,(1+|t|)^{1+l}\,|\zeta^{(l)}(t)|.
\]
The Cauchy kernel $t\mapsto(z-t)^{-1}$ of a point $z\in\HH$ has
finite norm, and so does every function of class $C^s$ with compact
support.

\begin{normlemma}[Rescaled tests]\label{an:scale}
\leancurrent{mapping/Universality/RescaledProfiles,mapping/Universality/ReturnAnnuli,mapping/Universality/AnnularCharges,mapping/Universality/ReturnStopping,mapping/Universality/ReturnSizes,mapping/Universality/ProfilePairing,mapping/Universality/ProfileWeights}
For finite $\norm{\zeta}_\diamond$ and $r>0$,
\begin{equation}\label{an:profile}
 \left|\widehat L\big(r\, \zeta(\cdot/r)\big)\right|
 \le C\norm{\zeta}_\diamond
 \begin{cases}
 e_a/r,& r\ge1,\\
 A_k,& r_{k+1}\le r\le r_k,\quad a\le k<b,\\
 (r/r_b)\,A_b,&0<r\le r_b .
 \end{cases}
\end{equation}
At a common endpoint of two ranges both bounds hold.
\end{normlemma}
\begin{proof}
Normalize $\norm{\zeta}_\diamond\le1$. Recall that
$\norm{\widehat L}_{(C^s(I))^*}\le Ce_a$ and
$\norm{L_j}_{(C^s(I))^*}\le Ce_j$. For $r\ge1$, subtract the affine
Taylor polynomial at zero, which $\widehat L$ annihilates. The
remaining $C^s(I)$ norm is $O(1/r)$ since $s\ge2$.

For smaller $r$ choose $k$ as in the display, taking $k=b$ below the
last scale. Fix a smooth even cutoff $\omega$ equal to one on
$[-1/4,1/4]$ and supported in $(-1/2,1/2)$. With
$\omega_j(x)=\omega(x/r_j)$ split the field by
\[
             1=(1-\omega_a)+\sum_{j=a}^{k-1}(\omega_j-\omega_{j+1})+\omega_k.
\]
The first piece is supported in $|x|\ge1/4$. There the derivative of
order $l$ of $r\zeta(x/r)$ is at most
$r^{1-l}(r/|x|)^{1+l}\le4^{1+l}r^2$. So this piece costs $Cr^2e_a$.

For the $j$th difference put $x=\delta_jt$ and divide the field by
$\delta_j$. On its support $\kappa_0/4\le|t|\le1/2$, by
\eqref{lin:scales}. The rescaled cutoff has uniformly bounded
derivatives. The derivative of order $l$ of the rescaled field
before applying the cutoff is bounded by
\[
 (r/r_j)^{1-l}(1+r_j|t|/r)^{-1-l}\le C(r/r_j)^2.
\]
Thus \eqref{lin:zoom} at level $j$ bounds this contribution by
$C(r/r_j)^2(e_j+P_j)$.

For the last piece $\omega_k$ with $k<b$, we have $r/r_k\ge\kappa_0$.
Rescaling at $k$ gives a bounded $C^s$ norm, so the cost is
$C(e_k+P_k)$. At $k=b$ we use instead $\Lambda_b=\Gamma_b$ and only
the supremum norm in \eqref{lin:zoom}. This gives
$C(r/r_b)(\gamma_b+P_b)$. This last step explains the term
$\gamma_j$ in $A_j$. Since $r_a=1$ and $r\le r_k$, the earlier
pieces together cost at most $C(r/r_b)^2A_b$ below the last scale
and $CA_k$ otherwise. Adding the pieces proves \eqref{an:profile}.
\end{proof}

There are two applications. For $z$ in a compact subset $K_0$ of
$\HH$ the functions $\zeta(t)=(z-t)^{-1}$ have uniformly bounded
norm $\norm{\zeta}_\diamond$. The other application is to the
approximation of a smooth even field by its Poisson integral. We
record both estimates so that no bound on the total variation of
$\widehat L$ will be needed in passing to a limit.

Let $\Vcal$ be a window as in Proposition~\ref{lin:bandwindows},
and at the radii of \eqref{lin:scales} put
\[
 \widetilde g_k=\int_{r_k\Vcal}G(p)\dA\qquad(a\le k\le b).
\]
The quantity $\widetilde g_k$ measures the asymmetry of $p$ at the
scale of the restrictive interval of level $k$.

\begin{normproposition}[The sum over the levels]\label{an:band}
\leancurrent{mapping/Universality/ReturnTesting,mapping/Universality/ReturnGap,mapping/Universality/ActualWindows}
For each compact $K_0\subset\HH$, uniformly for $z\in K_0$,
\begin{equation}\label{an:ray}
 |r_k^2p(r_kz)|\le C_{K_0} A_k,\qquad
 \int_0^\infty |r^2p(rz)|\,\frac{\dd r}r\le C_{K_0}\tot.
\end{equation}
Consequently
\begin{equation}\label{an:g}
 \boxed{\displaystyle\sum_{k=a}^b \widetilde g_k\le C\sqrt{\Bnd\tot}.}
\end{equation}
\end{normproposition}
\begin{proof}
Apply Lemma~\ref{an:scale} to
$r^2p(rz)=\widehat L\big(r/(z-\cdot/r)\big)$. Each interval
$[r_{k+1},r_k]$ has logarithmic length at most $\log(1/\kappa_0)$.
The two tails $r\ge1$ and $r\le r_b$ cost at most
$C_{K_0}(e_a+A_b)$. Sum the bounds and use \eqref{an:scaleest}. This
is \eqref{an:ray}. Apply it on the two rays of
\eqref{lin:tworays}, whose angles are fixed. Thus
$L_u(\exp_u^*p)\le C\tot$. By Lemma~\ref{lin:defect},
$0\le\loss(p)\le C\Bnd$. Proposition~\ref{lin:bandwindows} and
$\Bnd\le\tot$ give \eqref{an:g}.
\end{proof}

\begin{lemma}[Removing the Poisson smoothing]\label{an:poisson}
\leancurrent{mapping/Universality/PoissonApproximation,mapping/Universality/PoissonFar,mapping/Universality/PoissonLocal,mapping/Universality/PoissonKernelJets,mapping/Universality/AverageJets,mapping/Universality/RescaledProfiles}
For $\chi\in C^\infty_c((-1,1))$ let $\chi_y$ be its Poisson\index[subject]{Poisson smoothing}
extension at height $y>0$, as a function on $\R$. There exists
$\epsilon_\chi(y)$, tending to zero as $y\downarrow0$, such that at
every level of every block
\[
  \left|\widehat L\big(r_k(\chi_y-\chi)(\cdot/r_k)\big)\right|
  \le C A_k\,\epsilon_\chi(y).
\]
\end{lemma}
\begin{proof}
Take $\epsilon_\chi(y)=\norm{\chi_y-\chi}_\diamond$. On $[-2,2]$
convolution with the Poisson kernel converges uniformly through
order $s$, by applying the approximate identity to each derivative.
For $|t|\ge2$ and $0<y<1$, differentiating $y/(\pi(t^2+y^2))$
under the integral gives
$|\chi_y^{(l)}(t)|\le C_\chi\, y\,|t|^{-2-l}$. Thus the weighted
norm tends to zero. Apply \eqref{an:profile} at $r=r_k$.
\end{proof}

\section{Functionals at a symmetric limit}
At level $k$, the earlier functionals have cost $P_k$. For those
still to come use
\[
 F_k=\sum_{j=k}^b2^{-(j-k)}\gamma_j .
\]
Its sum over $k$ is at most $2\obscost$. The purpose of the weights
is to force every fixed number of subsequent functionals to be
small when $F_k$ is small. For a fixed depth $h$ and $k+h\le b$ we
shall use the exact identity
\begin{equation}\label{an:short}
 \Lambda_k=\sum_{j=k}^{k+h-1}\Gamma_j T_{j:k}
                          +\Lambda_{k+h}T_{k+h:k} .
\end{equation}

\begin{normlemma}[Testing on a compact set]\label{an:test}
\leancurrent{mapping/Universality/ReturnTesting,mapping/Universality/RescaledProfiles,mapping/Universality/MarkedTesting}
For each compact set $K\subset X$ and $\varepsilon>0$ there is a
constant $C_{\varepsilon,K}$ such that at every level of every block
\begin{equation}\label{an:local}
 \sup_{v\in K}|\Lambda_k(v)|
 \le \varepsilon A_k+C_{\varepsilon,K}(\widetilde g_k+P_k+F_k).
\end{equation}
\end{normlemma}
\begin{proof}
If this failed, take a sequence of counterexamples with the proposed
constant tending to infinity. Since $e_k\le A_k$, the size $A_k$
must be positive, and we can divide each list by it. For suitable
$v_k\in K$ we then have
\[
 A_k=1,\quad |\Lambda_k(v_k)|>\varepsilon,\quad
 \widetilde g_k+P_k+F_k\longrightarrow0 .
\]
Here $k$ denotes the chosen level in each list. Necessarily
$b-k\to\infty$. Indeed on bounded remaining lengths the short
products are bounded and $F_k\to0$ forces every remaining cost to
vanish. For each fixed $j\ge0$ we have $\gamma_{k+j}\to0$.

Pass to limits of the towers shifted to $k$ and of $v_k$ in $K$,
writing $\phi$ for the limiting diffeomorphic part and $v$ for the limiting
variation. Since $X$ is separable and $e_k\le1$, we may assume that
$\Lambda_k$ converges weak-star on $X$ to a functional $\Lambda$,
and then $|\Lambda(v)|\ge\varepsilon$. For each $Y\in C^s(I)$ we
have $L_k(Y)\to L(Y)=\Lambda(Y\circ\phi)$, by the convergence of
$Y\circ\phi_k$ in $C^s$.

\normlead{Symmetry.}
By \eqref{an:ray} the differentials $p_k(z)=r_k^2p(r_kz)$ are
locally bounded on $\HH$. Extract a locally uniform limit
$p_\infty$. A change of variables gives
$\int_{\Vcal}G(p_k)\dA=\widetilde g_k\to0$, so $G(p_\infty)=0$ on
$\Vcal$. We claim that $p_\infty=p_\infty^\#$. Unless the limit is
zero, there is a disk in $\Vcal$ on which neither $p_\infty$ nor
$p_\infty^\#$ has a zero. There $G(p_\infty)=0$ means that the two
numbers have the same argument, so the holomorphic function
$p_\infty/p_\infty^\#$ takes positive real values. It is constant
on the disk by the open mapping theorem. The identity theorem
extends the proportionality to $\HH$, and reflecting twice shows
that the constant is one.

\normlead{Oddness.}
For an even $\chi\in C^\infty_c((-1,1))$, evaluation at the atoms
gives
\[
 \widehat L\big(r_k\chi_y(\cdot/r_k)\big)
 =-\frac1\pi\int_\R\operatorname{Im}p_k(t+\ii y)\,\chi(t)\dt .
\]
Indeed, an atom at $x$ contributes $r_k$ times the Poisson kernel
centered at $x/r_k$, after multiplying the imaginary part by
$-1/\pi$. At fixed $y>0$ the right side tends to zero, because the
imaginary part of the symmetric limit is odd in $t$.
Lemma~\ref{an:poisson} and $A_k=1$ let us remove the smoothing
uniformly in the lists. Since $\chi$ is even, replacing $r_k$ by
$\delta_k$ changes at most the sign. By \eqref{lin:zoom} and
$P_k\to0$ we conclude that $L(\chi)=0$ for every even interior
test.

\normlead{The support.}
Fix a depth $h$. In \eqref{an:short} the sum tends to zero in dual
norm, since each fixed short product is uniformly bounded and each
of the first $h$ costs tends to zero. The last functional may be
large. To eliminate it, take $Y$ supported off the limiting cycle
of intervals of depth $h$. Applied to $Y\circ\phi_k$, the operator
$T_{k+h:k}$ only samples $Y$ on the nearby cycle, including its
endpoints, by \eqref{lin:return}--\eqref{lin:endpoint}. Thus
$T_{k+h:k}(Y\circ\phi_k)=0$ \emph{exactly} for all large indices,
and $L(Y)=0$. No bound on $\Lambda_{k+h}$ is needed.

At depth $h$ every interval of the cycle meets the critical orbit,
and their maximum length tends to zero as $h\to\infty$. Thus the
support of $L$ lies in the closed critical orbit of the limit map
$f=\phi\circ Q_u$. By Theorem~\ref{real:compact} this set lies in
$(-1,1)$ and contains no pair $x,-x$ with $x\ne0$. Since $L$ kills
all even interior tests, its support there is symmetric. Hence it
is contained in $\{0\}$.

\normlead{Prescribing a whole germ.}
It remains to exclude a functional supported at zero. We give the
whole perturbation at once. Let $Y\in C^s(I)$ be any field. Since
only its germ at zero matters, multiply it by a smooth cutoff equal
to one near zero and supported in the interior of $\phi(J)$. On the
folding map interval $J$ put
\[
 w(t)=-\frac{Y(\phi(t))}{\phi'(t)},\qquad Z=\Pc_u w .
\]
Since $\phi(0)<0<\phi(1)$, the function $w$ vanishes near both
endpoints of $J$. So division by $Q_u'$ in the definition of $Z$
costs no derivatives, even for nonintegral $u$. The odd field $Z$ is
of class $C^s$ and vanishes near zero and near $\pm1$
(Figure~\ref{fig:oddjet}). The infinitesimal conjugacy by $\id+tZ$
changes the map $f_k$ by $Z\circ f_k-f_k'Z$, and $Q_u'Z=w\circ Q_u$.
At the nearby tower it therefore induces the variation of the diffeomorphic part
\[
 v_k^{\rm conj}=Z\circ\phi_k-\phi_k'w
                 \longrightarrow (Z+Y)\circ\phi\quad\text{in }X .
\]
Choose $h$ so large that $[-\kappa_1^h,\kappa_1^h]$ lies in the
region where $Z=0$. By \eqref{lin:scales} the restrictive interval
at that depth lies in this region. The conjugacy fixes the input
and the output of that renormalization, including the marked endpoint. Hence
$T_{k+h:k}v_k^{\rm conj}=0$. Only the first $h$ functionals remain
in \eqref{an:short}, and $\Lambda_k(v_k^{\rm conj})\to0$. We obtain
$L(Z+Y)=0$ and therefore $L(Y)=0$, since $Z$ vanishes near zero.

Finally, every $v\in X$ has the form $Y\circ\phi$ on $J$. Extend
$v\circ\phi^{-1}$ from $\phi(J)$ to the left by its Taylor
polynomial of degree $s$, as in Lemma~\ref{lin:extend}. Thus
$\Lambda=0$, contrary to $|\Lambda(v)|\ge\varepsilon$.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=6cm,y=2cm]
  \fill[haze] (-.13,-.05) rectangle (.13,1);
  \draw[axisline,->] (-1.06,0)--(1.1,0) node[right]{$x$};
  \draw[axisline,->] (0,-.88)--(0,1.21) node[right]{$f(x)$};
  \draw[primary,domain=-1:1,samples=101] plot(\x,{1.75*\x*\x-.75});
  \foreach \a in {-.654654,.654654}{
    \node[hot] at (\a,0){};
    \draw[guide] (\a,-.98)--(\a,0);}
  \draw[minor,domain=.54:.77,samples=48] plot(\x,{.4*(1-((\x-.655)/.115)^2)^3-1.4});
  \draw[minor,domain=-.77:-.54,samples=48] plot(\x,{-.4*(1-((\x+.655)/.115)^2)^3-1.4});
  \draw[minor] (-1,-1.4)--(-.77,-1.4) (-.54,-1.4)--(.54,-1.4) (.77,-1.4)--(1,-1.4);
  \node[left] at (-1,-1.4){$Z$};
  \draw[move] (.65,.11) to[out=134,in=8] (.04,.12);
  \draw[move] (-.65,.11) to[out=46,in=172] (-.04,.12);
  \node[above] at (.656,.46){$x_+$};
  \node[above] at (-.656,.46){$-x_+$};
  \node[txt] at (.49,-1.99){Prescribe the field near $x_+$};
  \node[txt] at (-.56,-1.99){Reflect the field oddly};
  \node[txt,above] at (0,1.24){The field vanishes on the central interval};
\end{tikzpicture}
\caption[Moving a germ back to a regular preimage]{In the
quadratic example from Chapter~\ref{ch:return} the positive
preimage of zero is $x_+=\sqrt{3/7}$. The small graph at
the bottom is drawn on a separate baseline. Changing the
field near $x_+$ changes the germ of the induced variation
at zero, even though the field itself is identically zero
there. We use only this local calculation from the
example.}\label{fig:oddjet}
\end{bookfigure}

\section{Summing before taking the dual norm}\label{an:sumsec}
We know how to test on compact sets. The entire unit ball of $X$ is too
large for this. The estimate for the highest derivative lets us replace
it, after one fixed block, by a compact set and an error strictly
smaller than one half.

\begin{proof}[Proof of Proposition~\ref{an:target}]
By the estimate \eqref{lin:strong} choose one length $h$ with
\[
 \norm{T_{i+h:i}v}_s\le\eta_h\norm v_s+C_h\norm v_0,
 \qquad 2\eta_h<1/4 .
\]
Take a finite $C^0$ net of the $X$ unit ball, with centers in the ball
and mesh $\rho$ so small that $C_h\rho<1/4$. Let $K$ be the union
of the images of these centers under all the length $h$ products.
This is compact in $X$ by strong continuity on the compact marked family.
For $i+h\le b$ the short functionals cost at most
$C'_h\sum_{j=i}^{i+h-1}\gamma_j$. Test the last term of
\eqref{an:short} on a net point and on the difference from it. We get
\[
 e_i\le C'_h\sum_{j=i}^{i+h-1}\gamma_j+
       \sup_{v\in K}|\Lambda_{i+h}(v)|+\tfrac12 e_{i+h}.
\]
The last $h$ levels together cost at most $C''_h\obscost$ by bounded short
products, also when the block has fewer than $h$ steps. Sum in $i$,
absorb the half and use \eqref{an:local} at the levels $i+h$.
We have $\sum_kA_k\le C\tot$ by \eqref{an:scaleest},
$\sum_k(P_k+F_k)\le C\obscost$, and
$\sum_k\widetilde g_k\le C\sqrt{\Bnd\tot}$ by \eqref{an:g}. This gives
\[
 \tot\le C_h^*\obscost+C_0\varepsilon\tot+
                    C_{\varepsilon,h}(\sqrt{\Bnd\tot}+\obscost).
\]
Choose $\varepsilon$ with $C_0\varepsilon<1/2$. Since
$\obscost\le\Bnd\le\tot$, we obtain $\tot\le C\sqrt{\Bnd\tot}$.
For $\tot>0$ divide by $\sqrt{\tot}$ and square.
\end{proof}

\begin{remark}[The order of the estimates]
The two ray integrals cost $\tot$, a quantity we are trying to
bound. Concavity makes that cost enter as $\sqrt{\Bnd\tot}$. This
is why a bound on the loss in a single fold suffices, and why no
factor depending on the number of renormalizations appears.
\end{remark}

\begin{normremark}[Where the choice of norm enters]
We can now see why we were free to choose the norm separately at
each order. In Lemma~\ref{lin:defect} we use invariance and restriction
to pull back by the inverse branch. The error is holomorphic, so
the upper area comparison suffices for it. Nonexpansion on symmetric
tests bounds the loss on symmetrizing by the loss in the fold.
In Theorem~\ref{r:integralbound} we use scalar concavity to enlarge the
gap and disjoint restriction to read it on the interior band.
From that point on we are estimating integrals and testing real
functionals. We never compare two norms at different orders.

In Lean we start with a
\verifiedsource{mapping/Universality/SolidNorm.lean}{solid norm}
comparable with area on holomorphic differentials. We write its
value as infinity outside its space of finite norm. The four assumptions
of Section~\ref{an:start} are the fields of
\verifiedsource{mapping/Universality/FourProperties.lean}{\leanid{FourProperties}}.
We first restrict to the image of the inverse branch. We then apply
the same restriction inequality to the
\verifiedsource{mapping/Universality/NormLayers.lean}{two outer layers}.
These calculations give the
\verifiedsource{mapping/Universality/NormComparison.lean}{comparison in the two charts}
used by
\verifiedsource{mapping/Universality/AbstractNorm.lean}{\leanid{FoldComparison}}.
Only in the
\verifiedsource{mapping/Universality/EnergyProperties.lean}{verification for $M$}
do we use Theorem~\ref{s:main}.

The proof of
\leanid{FoldComparison.finite_observations} uses
\verifiedsource{mapping/Universality/RayIntegral.lean}{\leanid{ray_integral_uniform}}
through its specialization to two fixed heights. At order two the
\verifiedsource{mapping/Universality/QuadraticComparison.lean}{area comparison}
supplies the two layers of width $1/2$.

The proof in Lean sums the sizes in
\verifiedsource{mapping/Universality/MarkedSizes.lean}{\leanid{two_sums}}
and uses
\verifiedsource{mapping/Universality/MarkedTesting.lean}{\mbox{\leanid{compact_marked}}}
for compact testing. These are the estimates of
Lemmas~\ref{an:scale} and~\ref{an:test} at the radii $r_k$.
The Cauchy bounds in \eqref{an:ray} are in
\verifiedsource{mapping/Universality/AnnularIntegral.lean}{\leanid{marked_rays}}.
The bounded overlap of the actual dilates is proved in
\verifiedsource{mapping/Universality/MarkedWindows.lean}{\leanid{marked_in_band}}.

One can also use the geometric sum
\[
 \sum_{j=a}^b \big(\max\{1/2,\kappa_1\}\big)^{|j-k|/2}(e_j+P_j).
\]
Up to a fixed factor this is
\verifiedsource{mapping/Universality/LocalScales.lean}{\leanid{sizeAt}}.
It controls $e_{k+h}$ with a factor at most $2^h$ for each fixed
$h\ge0$ with $k+h\le b$. The stopping argument bounds the annular
tests at $r_k$ and at the next larger dyadic radius by the same
quantity. This gives the alternative compact estimate
\verifiedsource{mapping/Universality/CompactReading.lean}{\leanid{compact_reading}}.
Both estimates use the same final absorption, since summing the
geometric series in $k$ still costs at most $C\tot$.
\end{normremark}

\begin{normremark}[A discrete way to test the remainder]
We can separate the analytic estimate for the two traces from the
dynamics even if we work exclusively with finite sums. Here is the
version used in the formalization.

Take any finite test $\widehat L$ supported in $[-1,1]$ annihilating
affine functions, and assume $s\ge2$. For $R>0$ let $\Hcal(R)$ be
the supremum of $|\widehat L(R\chi(\cdot/R))|$ over the real $C^s$
functions $\chi$ supported in $[-2,2]$ whose derivatives of orders
$0,\ldots,s$ are bounded by one. Fix $0<\tau\le1/4$. Suppose that on
every finite mesh of radii $0<R_i\le1$ we have
$\sum_i\Hcal(R_i)\le N_* L_*$ whenever
\[
 \#\{i:\tau t\le R_i\le t\}\le N_*,\qquad
 \sum_{R_i\le t} R_i/t\le N_*\qquad(t>0).
\]
Here $N_*$ measures the multiplicity of the mesh and $L_*$ is
independent of it. The dyadic radii $2^{-j}$, $0\le j\le h$, satisfy
both mesh conditions with $N_*=2+\lceil\log_2(1/\tau)\rceil$,
independently of $h$. If $R\le t\le2R$, rescaling the test by
$(R/t)\chi(t\,\cdot/R)$ gives $\Hcal(R)\le2^{s-1}\Hcal(t)$. So the
mesh condition bounds the integral of $\Hcal(R)$ in $\dd R/R$ up to
radius one by $C_\tau L_*$. For $R\ge1$ subtract the affine Taylor
polynomial of $R\chi(\cdot/R)$ at zero and multiply the difference
by a fixed cutoff equal to one on $[-1,1]$ and supported in
$[-2,2]$. The test is unchanged and the resulting function has $C^s$
norm at most $C/R$. Consequently $\Hcal(R)\le C\Hcal(1)/R$. A dyadic
partition of the Cauchy kernel in the variable $x/r$ bounds
$|r^2p(rz)|$ by $C_{K_0}\sum_{m\ge0}4^{-m}\Hcal(2^mr)$ for $z$ in a
compact $K_0\subset\HH$. So the two ray integrals of
\eqref{lin:tworays} are at most $CL_*$.

In the other direction, the argument of Lemma~\ref{an:scale} gives
this mesh estimate with $L_*=C\tot$ for the functionals of a
block. Take $\tau\le\kappa_0$. Each interval $[r_{k+1},r_k]$ contains
at most $N_*$ radii of the mesh. The second mesh condition sums the
ratios below the last scale. This explains why the ratio $r/r_b$ was
retained in \eqref{an:profile}.
\end{normremark}

\section{The uniform splitting}\index[subject]{exponential dichotomy!uniform splitting}
\begin{proof}[Proof of Theorem~\ref{lin:dynamics}]
Fix $u$ first. Proposition~\ref{an:target} gives \eqref{lin:average}
with a constant function of the length, hence a sublinear one.
Proposition~\ref{lin:smooth} supplies \eqref{lin:smoothing}, so
Proposition~\ref{lin:testcriterion} excludes every nonzero bounded
dual trajectory, including those with components outside the
space of finite tests. Propositions~\ref{real:chains} and~\ref{lin:smooth}
supply chain recurrence and \eqref{lin:compact}. Theorem~\ref{lin:abstract}
gives the dichotomy. More explicitly, at each order the argument
through Proposition~\ref{lin:testcriterion} has proved the
qualitative statement \eqref{lin:dual}. The base for
Theorem~\ref{lin:abstract} is now the entire compact union over
\eqref{lin:interval}. Its exact trajectories stay at a single
order, and \eqref{lin:compact} holds with common constants.
Thus both the inverse bound and the exponent are uniform in $u$,
although the constant of Proposition~\ref{an:target} need not be.
There is no comparison of norms at different orders.

For completeness we improve strong continuity to operator
norm continuity. By invariance, the bound on the inverse on
the unstable space and \eqref{lin:strong}, for every $h\ge1$,
\[
     \norm{U_i v}_s\le C e^{-\tau h}\norm{T_{i+h:i}v}_s
          \le C e^{-\tau h}(\eta_h\norm v_s+C_h\norm v_0).
\]
Use this for the difference between a unit vector and a
center of a finite $\norm{\cdot}_0$-net of the unit ball.
First choose $h$ large, then the mesh small for that $h$.
Strong continuity at the finitely many centers proves norm
continuity of $U_i$, hence of $P_i$.

Finally every unstable vector has a predecessor, and the
image of every step lies in $\Bsp^s$. Hence $\ran U_i\subset \Bsp^s$
and both projections preserve $\Bsp^s$. For data in $\Bsp^s$ the
solution on $X$ also takes values there, since
$v_{i+1}=T_iv_i+w_{i+1}$. This gives all the assertions on
the normalized space.

To compare the regularities, observe that an impulse in $X^{s+1}$ has a bounded solution there.
Under inclusion it is a bounded solution in $X^s$ and so agrees
with the unique one. Hence the projections commute with inclusion.
The projection of $X^{s+1}$ onto the unstable range in $X^s$
is dense there by polynomial approximation. It is a linear
subspace of a finite-dimensional space and is therefore closed.
This proves equality of the ranges. The same argument applies
to normalized variations by subtracting the value at one.
\end{proof}

\roadstage{part:persistence}{Continuation of towers in the critical order}{
\stab{
\isym{u}{u}\isym{t}{t}\isym{sigma}{\sigma}\isym{h}{h}%
$u,\ t$&The starting and ending parameter of a small continuation.\\
$\sigma,\ h$&The shift and the number of levels grouped in one operator.\\
}
Suppose we change the order of the critical point. We can follow a
given periodic endpoint, and we can even follow any given finite
number of renormalizations. The permitted change may seem to go to zero
with the number of renormalizations.

We solve all the return equations together. There is a second
question. A solution consists of functions with marks, whereas a
limit tower was obtained from actual renormalizations. Why is the new solution
still such a limit?

We answer these questions first for a family of operators. The same
argument will let us follow a single forward orbit at a fixed order
without putting its initial map in a space of analytic functions.}{
\routegraph{Correct an error}{A single bound for the inverse works on the line and on cycles of any length.}
{Stay in the family}{Corrected cycles are actual renormalizations. Compactness puts the continuation of an entire orbit in the selected fiber.}
{Follow a future}{Close longer and longer prefixes with the same starting time. One limit follows the whole future.}}
\newcommand{\basepar}{\mathcal I}
\newcommand{\abc}{\mathfrak A}
\newcommand{\markset}{\mathfrak D}
\newcommand{\fib}{\mathfrak Y}
\newcommand{\transp}{\mathscr H}


\chapter{An abstract persistence theorem}\label{ch:persistence}
\chaptermark{Persistence in a selected family}
\stab{
\isym{I}{\basepar}\isym{u}{u}\isym{t}{t}\isym{A}{\abc}\isymdef{D}{\markset}\isymdef{R t b}{\markop_{t,b}}\isym{Y}{Y}\isym{z i}{z_i}\isymdef{b i}{b_i}\isymdef{Y}{\fib}\isymdef{Y u}{\fib_u}\isym{Delta}{\Delta}\isym{K}{K}%
$\basepar,\ u,\ t$&A compact real interval of parameters, the current parameter and a nearby parameter.\\
$\abc,\ \markset$&A complex Banach space with a real form and a finite set of marks.\\
$\markop_{t,b}$&The operator used at parameter $t$ for mark $b\in\markset$.\\
$Y,\ z_i,\ b_i$&An orbit, its state at time $i$ and the mark prescribing the next operator.\\
$\fib,\ \fib_u$&A compact family of marked orbits and the subfamily at $u$.\\
$\Delta,\ K$&The linearized system and a common bound for its inverse in the maximum norm.\\
}
\index[subject]{persistence theorem}%
In this chapter we prove a persistence theorem in an abstract
setting. A hyperbolic fixed point persists under perturbation. For a
periodic point we could apply that argument to the renormalization around its cycle.
But the neighborhood obtained that way might depend on the length
of the cycle, and there is no such renormalization for a general orbit. We
regard the whole list of states as a single unknown. We will see
precisely which part of the fixed point argument needs to be uniform.

\section{The family to be continued}
The real form of $\abc$ is the fixed space $\abc_{\R}$ of an
isometric conjugate-linear involution. An orbit at $u$ consists of
the real parameter and a doubly infinite list
\[
 Y=(u,(b_i,z_i)_{i\in\Z}),\qquad b_i\in\markset,\quad
 z_i\in\abc_{\R},\qquad z_{i+1}=\markop_{u,b_i}(z_i).
\]
On this set we use the product topology, with discrete marks and
the norm topology on the individual states. The shift $\sigma$
advances the list by one place and leaves $u$ fixed. Let $\fib$
be a compact family invariant under both shifts. Write $\fib_u$
for its fiber at $u$. We assume the following throughout this
chapter.
\begin{enumerate}
\item For each mark $b$ the map $(t,z)\mapsto\markop_{t,b}(z)$
is holomorphic on an open neighborhood in $\C\times\abc$ of
all $(u,z_0)$ occurring with this mark in $\fib$. It preserves
the real form for real inputs.
\item The operators $T(Y)=D_z\markop_{u,b_0}(z_0)$ are compact.
For every $Y\in\fib$, any bounded two-sided solution in $\abc$ of
$v_{i+1}=T(\sigma^iY)v_i$ is zero.
\item Each $\fib_u$ is chain recurrent for the shift in the
product topology.
\end{enumerate}
Only the first two properties will be used to correct cycles.
We make a separate assumption for identifying the answer.

\begin{definition}[Selection by periodic orbits]\label{per:selection}
There is an open neighborhood $\mathscr V$ of the triples\index[subject]{selection by periodic orbits|textbf}
$(u,b_0,z_0)$ occurring in $\fib$, in the real parameter, mark
and state space, with the following property. Every real
periodic solution of the marked equations at $t\in\basepar$
all of whose triples belong to $\mathscr V$ belongs to $\fib_t$.
Periodicity here includes the list of marks.
\end{definition}

\begin{example}[Why specify the selection?]
For $\markop_{t,b}(z)=z^2$ in $\C$ with one mark and
$\basepar=[-1,1]$, keep the constant orbit $0$ at all parameters
and the constant orbit $1$ just at $0$. The family is compact and
each point is fixed by the shift. The linear multipliers are $0$
and $2$, so both bounded kernels on the line vanish. The constant
orbit $1$ persists as a solution of the equations, but disappears
from the selected family as soon as we change the parameter.
Definition~\ref{per:selection} excludes exactly this difficulty
on periodic solutions.
\end{example}

We need two different notions of closeness. Product convergence
only controls a given finite window once we go far enough in a
sequence. For two lists with the same marks, write
\[
              d_\infty(Y,Z)=\sup_{i\in\Z}\norm{z_i(Y)-z_i(Z)}_{\abc}.
\]
This distance between state lists compares even arbitrarily
remote times. We keep the change of parameter separate.

\begin{theorem}[Persistence of the selected orbits]\label{per:abstract}
\lean{mapping/Universality/OrbitDisk,mapping/Universality/RealGerms,mapping/Universality/ProductTransport}
Under the three assumptions above there are $r>0$, $\delta>0$\index[subject]{persistence theorem!selected orbits}
and $C_*>0$ independent of $Y$ with the following property.
For $Y\in\fib_u$ and $|t-u|<\delta$ there is a unique bounded
solution with the same marks and state distance at most $r$
from $Y$. Its state list depends holomorphically on $t$ in the
supremum norm, is real for real $t$, and its distance from $Y$
is at most $C_*|t-u|$.

Suppose in addition that Definition~\ref{per:selection} holds.
Periodic orbits are dense in each $\fib_u$ in the product topology.
For all $u,t\in\basepar$ the local continuations patch to
homeomorphisms
\begin{equation}\label{per:transport}
   \transp_{t,u}:\fib_u\longrightarrow\fib_t,\qquad
   \transp_{v,t}\transp_{t,u}=\transp_{v,u},\qquad
   \transp_{t,u}\sigma=\sigma\transp_{t,u}
\end{equation}
which preserve \emph{all} the marks. In particular the number
of realizations of any given two-sided list is preserved, without
any assumption that it is one.
\end{theorem}

\section{A correction independent of the period}
Choose a product metric on $\fib$. For a cyclic $\epsilon$-chain
$Y^0,\ldots,Y^{m-1}$ in a fiber, record $z_i=z_0(Y^i)$ and
$b_i=b_0(Y^i)$ with subscripts now read modulo $m$. The error
at $i+1$ is the difference of the zeroth states of $Y^{i+1}$
and $\sigma Y^i$. By uniform continuity there is a nondecreasing
modulus $\omega$ with $\omega(\epsilon)\to0$ as $\epsilon\to0$
and
\begin{equation}\label{per:error}
 \max_i\norm{z_{i+1}-\markop_{u,b_i}(z_i)}_{\abc}
                           \le\omega(\epsilon).
\end{equation}
We include exact orbits with indices in $\Z$ and $\omega(0)=0$.
The next lemma makes no claim about membership in $\fib$.

\begin{lemma}[Correction of a list]\label{per:correct}
\lean{mapping/Universality/CyclicCorrection,mapping/Universality/OrbitDisk}
For the orbits and all sufficiently accurate cycles just described
there is a common closed ball of radius $r$ in the space of
bounded changes of the states on which the system at $t$ has a
unique solution. For constants $K,C$ independent of the orbit
or cycle, the solution $z_i+w_i$ satisfies
\begin{equation}\label{per:bound}
         \norm{w}_\infty\le 2K\big(\omega(\epsilon)+C|t-u|\big).
\end{equation}
Here $|t-u|<\delta$. The corrections on a cycle are periodic,
even if its recorded states before correction do not themselves
satisfy the orbit equations.
\end{lemma}
\begin{proof}
Holomorphy implies norm continuity of the derivative. A norm
compact collection of compact operators is collectively compact.
Indeed, take a finite operator norm net, then finite nets for
the images of the unit ball under its centers. The combined
net has at most the sum of the two errors. Apply
Theorem~\ref{lin:primal} on the compact joint family, which
is chain recurrent because each fiber is. It supplies $K$
bounding the inverses of
\[
          (\Delta w)_{i+1}=w_{i+1}-D_z\markop_{u,b_i}(z_i)w_i
\]
both on cyclic products with the maximum norm and on bounded
lists on the line. In the cyclic case we evaluate the derivative
at the \emph{recorded} points, before correcting the jumps.

For a small bounded change $w$ form the residual
\[
             F_t(w)_{i+1}=z_{i+1}+w_{i+1}
                          -\markop_{t,b_i}(z_i+w_i).
\]
There is a common radius on which all the operators are bounded.
To see this even in infinite dimension, at each point first
choose a ball of boundedness by continuity. Cover the compact
set of centers by finitely many balls of one fourth these
radii. On a smaller common neighborhood, the Cauchy inequalities
on complex lines, followed by polarization for the second
derivative, give common bounds $C,C'$ for the first two
derivatives. The Taylor remainders are therefore uniform in
$i$. In particular $F$ is complex differentiable in the
supremum norm, since the remainder divided by the norm of the
change tends to zero \emph{uniformly}. We have
\[
 \norm{F_t(0)}_\infty\le\omega(\epsilon)+C|t-u|,\qquad
 \norm{D_w F_t(w)-\Delta}\le C'(\norm w_\infty+|t-u|).
\]
Choose $r$ first, then $\epsilon_0$ and $\delta$, small enough
that all balls are inside the declared neighborhoods and
\[
 KC'(r+\delta)\le\tfrac12,\qquad
 K\big(\omega(\epsilon_0)+C\delta\big)<r/4 .
\]
When selection is assumed also choose $r,\delta$ inside the
uniform margin for $\mathscr V$. The map
$w\mapsto w-\Delta^{-1}F_t(w)$ has Lipschitz constant at most
$1/2$ on the closed ball, and sends zero within $r/4$ of zero.
It maps the ball to itself. Iterating from zero gives a Cauchy
sequence because successive differences are bounded by a
geometric series with first term at most
$K(\omega(\epsilon)+C|t-u|)$. Its limit solves the equations
and obeys \eqref{per:bound}. The same Lipschitz bound applied
to two solutions gives uniqueness. Complex conjugation preserves
the equations for real data, and the iteration from real zero
stays real. For variable $t$ the iterates are holomorphic and
converge uniformly. Cauchy's integral formula on small parameter
circles passes to the uniform limit, proving the asserted
holomorphy.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[fill=haze,draw=none] (1.2,1.07) rectangle (11.98,2.5);
\foreach \x/\y/\yr/\l in {1.8/1.8/1.85/{-2},4.2/2/1.88/{-1},6.6/1.68/1.66/0,9/1.71/1.87/1,11.4/1.96/2.08/2}{
  \draw[guide] (\x,.46)--(\x,3.78);
  \node[dot] at (\x,\y){};
  \node[hot] at (\x,\yr+1.58){};
  \draw[move] (\x,\y+.14)--(\x,\yr+1.43);
  \node[below] at (\x,.43){$\l$};}
\draw[primary] (1.8,1.8)--(4.2,2)--(6.6,1.68)--(9,1.71)--(11.4,1.96);
\draw[second] (1.8,3.43)--(4.2,3.46)--(6.6,3.24)--(9,3.45)--(11.4,3.66);
\draw[guide] (11.4,1.96)..controls (13.6,2.5) and (13.6,-.7)..(11.4,-.65)--(1.8,-.65)..controls(-.38,-.65) and (-.38,2)..(1.8,1.8);
\node[boxlabel] at (6.6,4.21){Same marks, corrected states at $t$};
\node[txt,fill=white] at (6.6,-.65){Additional points of a closing chain};
\node[txt,anchor=west] at (12.1,3.66){$t$};
\node[txt,anchor=west] at (12.1,1.79){$u$};
\end{tikzpicture}
\caption[A finite window with a long closing chain]{Preserve the
displayed five sites of the orbit in the list before correction.
On that list every jump outside the window is small. After
correction every equation holds, including the last one back to
the first. The vertical distance between rows is exaggerated.}
\label{fig:transport}
\end{bookfigure}

\section{Membership, continuity and patching}
\begin{proof}[Proof of Theorem~\ref{per:abstract}]
For an exact orbit the first assertion is
Lemma~\ref{per:correct} with $C_*=2KC$. Now assume selection.
Fix a marked orbit $Y$ at $u$ and a nearby real parameter $t$.
For each $n$ choose a cyclic chain of error less than $1/n$
in $\fib_u$ containing the \emph{exact} window
$\sigma^{-n}Y,\ldots,\sigma^nY$. To justify this use of recurrence,
repeat a very accurate cycle through $\sigma^{-n}Y$ until its
length exceeds $2n+1$. Replace its first $2n+1$ entries by the
corresponding exact iterates. For fixed $n$, uniform continuity
over these finitely many steps lets us make the new last jump
of this window as small as desired. The jump back to the first
entry is unchanged.

Correct the cycle at $t$ by Lemma~\ref{per:correct}. By the
choice of neighborhoods the periodic solution is in $\fib_t$.
Take a product limit of a subsequence with the central site
always labeled zero. For each fixed $i$ the limit has mark
$b_i(Y)$ and
\[
             \norm{z_i(\text{limit})-z_i(Y)}_{\abc}
                           \le C_*|t-u| .
\]
It is the \emph{same subsequence} for every $i$. The bound is
independent of $i$, so it holds in the supremum distance. The
uniqueness radius identifies this limit with the solution on
the line. This proves membership. Setting $t=u$ in the construction
proves density of periodic solutions.

The local assignment commutes with $\sigma$ by uniqueness.
Take $\delta$ smaller if needed so that $2C_*\delta<r$. Continuing
backward then gives the inverse. For continuity take a sequence
in the source converging in the product topology. Every convergent
subsequence of its images has the correct limit marks and the
same distance bound, by taking limits one index at a time.
Compactness and uniqueness force convergence of the whole
sequence. This argument works also for varying nearby source
and target parameters.

For three parameters in an interval of length less than $\delta$,
the total displacement of two continuations is at most
$2C_*\delta<r$. Thus two steps agree with one. Subdivide the
interval between arbitrary parameters into shorter intervals
and compose. Inserting more subdivision points does not change
the answer. Common refinements and cancellation of inverse
pairs prove \eqref{per:transport}, including the case of
backtracking. The holomorphic germs at the real parameters
agree on overlaps along the interval by uniqueness and the
identity principle.
\end{proof}

\begin{remark}[Two uses of compactness]\label{per:twouses}
The first use is to choose a single correction radius for an
infinite collection of equations. It takes place at the level
of one state. The second is to take a product limit of actual
periodic orbits. It asks for only a fixed window at a time.
We have never asked the whole family of lists to be compact
in $d_\infty$. Even a full shift on two distinct states would
fail that condition.
\end{remark}

\section{Persistence of a sign}
Later we will want to know whether a strict inequality at
one tower is still possible at nearby parameters. Theorem~\ref{per:abstract}
gives a way of following that tower. There is a shorter
argument if all we need is that \emph{some} nearby tower
satisfies the inequality. It stops at the correction of
finite windows. We isolate it because it dispenses even with
uniqueness of the correction.

Write $p(Y)=u$ for the parameter of a point of the compact
family $\fib$. In the next proposition the parameter space
may be any Hausdorff space. The marks belong to a Hausdorff
space and the states to a metric space with distance
$\dist$. The set of indices may be arbitrary.

\begin{proposition}[Openness from finite corrections]\label{per:finiteopen}
\lean{mapping/Universality/WindowTrigger}
Suppose $p$, the marks $b_i$ and the states $z_i$ are
continuous. Suppose that in a fixed fiber two points with
equal marks and equal states at every index coincide. Assume
that for every $Y$, every finite set of indices $J_0$ and
every $\varepsilon>0$, all parameters $t$ sufficiently close
to $p(Y)$ admit a point $Z$ with $p(Z)=t$ satisfying
\begin{equation}\label{per:finlift}
 b_i(Z)=b_i(Y),\qquad \dist(z_i(Z),z_i(Y))\le\varepsilon
                       \qquad(i\in J_0).
\end{equation}
Then $p$ is open. The neighborhood of $p(Y)$ may depend
on all three choices, and $Z$ may change with the window.
\end{proposition}
\begin{proof}
Let $\mathscr U$ be open and $Y\in\mathscr U$. Suppose that
every neighborhood of $p(Y)$ contains a parameter outside
$p(\mathscr U)$. Fix $J_0$ and $\varepsilon$ for the moment.
The set of points outside $\mathscr U$ satisfying
\eqref{per:finlift} is compact, since it is closed in
$\fib$. Its image under $p$ is therefore closed. That image
meets every neighborhood of $p(Y)$. In fact we can first
shrink the neighborhood to the one supplied by the
hypothesis. At a parameter outside $p(\mathscr U)$ the
approximating point has to be outside $\mathscr U$ as well.
Consequently there is such a point over $p(Y)$ itself.

We have now produced a closed nonempty subset of
$\fib_{p(Y)}\setminus\mathscr U$ for each finite test.
Finitely many tests can be met together, using the union
of their index sets and the least of their tolerances.
Compactness gives a point satisfying all tests. It agrees
with $Y$ in every mark and state in the same fiber. Thus
it is $Y$, which belongs to $\mathscr U$. This contradiction
shows that $p(\mathscr U)$ is a neighborhood of $p(Y)$.
\end{proof}

\begin{remark}[Obtaining the finite corrections]\label{per:obtain}
In our abstract theorem take an exact window containing
$J_0$, close an accurate chain through it and apply
Lemma~\ref{per:correct}. For the tolerance in \eqref{per:finlift}
choose the jump so small that $2K\omega(\epsilon)<\varepsilon/2$.
Next restrict $t$ so that $2KC|t-u|<\varepsilon/2$.
By selection the corrected cycle is a point of the required
fiber. Its period and all of its marks outside the window
can be left unspecified. We have proved openness even before
taking an infinite limit of the corrected cycles. Equality of
all marks \emph{alone} would be a very different separation
hypothesis, one we will only prove in Chapter~\ref{ch:closing}.
\end{remark}

\section{Correction along an infinite forward orbit}
For a one-sided approximate orbit there may be no distinguished
past. We will want \emph{one} past, and we want the discrepancy
to stay uniformly small at every future time.

\begin{proposition}[An extendible chain]\label{per:ray}
\lean{mapping/Universality/ExtendibleRays,mapping/Universality/ChainClosings,mapping/Universality/QuantitativeSelection}
Keep the hypotheses of Theorem~\ref{per:abstract}, including\index[subject]{continuation in the critical order!forward orbits}
selection. Suppose $Y^0,Y^1,\ldots$ in $\fib_u$ have jumps less
than $\epsilon\le\epsilon_0$. Assume that every finite initial
piece is part of a cyclic $\epsilon$-chain in the same fiber.
Then some $Z\in\fib_u$ satisfies, simultaneously for all $j\ge0$,
\begin{equation}\label{per:raybound}
       b_j(Z)=b_0(Y^j),\qquad
       \norm{z_j(Z)-z_0(Y^j)}_{\abc}\le 2K\omega(\epsilon).
\end{equation}
In particular the hypothesis on closing holds if all the
$Y^j$ lie in one subset in which any point can be joined to
any other by chains of arbitrarily small error and positive
length.
\end{proposition}
\begin{proof}
For each $m$ complete the piece $Y^0,\ldots,Y^m$ by a chain
back to $Y^0$. Correct at the same parameter $u$. By selection
the corrected solution belongs to $\fib_u$. Take a convergent
subsequence in this compact fiber keeping the initial site fixed.
For a given $j$, every $m\ge j$ supplies the prescribed mark and
the bound by \eqref{per:bound}. The mark is discrete and the
inequality closed, so both pass to the limit. The final assertion
follows by joining $Y^m$ to $Y^0$ and omitting the repeated last
entry.
\end{proof}

\leanstep{Separate the estimate on the fixed point from its
identification. For the first, use bounded functions with the
supremum norm indexed by either a finite cyclic group or the
integers. For the second, the sets of admissible target orbits
satisfying the first $m$ inequalities in \eqref{per:raybound}
are nonempty nested closed subsets of a compact fiber. The
finite intersection argument only sees these subsets.}


\chapter{Continuation in the critical order with fixed combinatorics}\label{ch:continue}
\chaptermark{Continuation in the critical order}
\stab{
\isym{u}{u}\isym{t}{t}\isymdef{ell d}{[\ell,d]}\isym{h}{h}\isym{b}{b}\isym{q}{q}\isym{a}{a}\isym{theta l}{\theta_l}\isym{T epsilon J}{T_\epsilon(J)}\isymdef{A epsilon}{\abc_\epsilon}\isymdef{H t u}{\transp_{t,u}}%
$u,\ t,\ [\ell,d]$&The initial and nearby orders and the real interval ending at the first even integer at or above $\ell$.\\
$h,\ b,\ q$&A block length in renormalizations, the list of $h$ prime types and the product of their periods.\\
$a,\ \theta_l$&The signed periodic endpoint of the block and its $l$th input to the initial diffeomorphic part, $0\le l<q$.\\
$T_\epsilon(J),\ \abc_\epsilon$&The open $\epsilon$-tube about $J$ and its bounded holomorphic functions with the supremum norm.\\
$\transp_{t,u}$&Continuation of a tower from order $u$ to order $t$.\\
}
\index[subject]{continuation in the critical order}%
In this chapter we work in spaces of analytic functions. The
reason is the following. The estimate on the
highest derivative is excellent for a renormalization of long period, but composition
on $C^s$ can lose a derivative. Here all the centers are analytic.
After grouping a fixed number of steps we will only evaluate a
varying function well inside its domain. One complex neighborhood
will suffice for \emph{all} the grouped equations.

\section{Choose the length before the width}
For a tube as in Lemma~\ref{real:tube}, put
$\abc_\epsilon=H^\infty(T_\epsilon(J))$. Conjugation is
$v(z)\mapsto\overline{v(\bar z)}$. Completeness follows by
uniform convergence and Cauchy's formula on interior circles.
The interval of parameters is \eqref{lin:interval}. For a block
of $h$ successive steps based at $Y_i$ use the mark
$b=(\tau_i,\ldots,\tau_{i+h-1})$, a list of prime types. There
are only finitely many such marks. Write $\markop_{t,b}$ for
the diffeomorphic part of this marked renormalization.

\begin{lemma}[A collar for every evaluation]\label{per:collar}
\lean{mapping/Universality/MarkedCollar,mapping/Universality/EvaluationCollar,mapping/Universality/AnalyticComposition,mapping/Universality/AnalyticBlock,mapping/Universality/BlockCompact,mapping/Universality/BlockDerivative}
There are $h\ge1$ and $\epsilon>0$, common to the marked
family, for which the following assertions hold.
\begin{enumerate}
\item Every chart of the block of length $h$ has
$\sup_{T_\epsilon(J)}|\theta_l'|<1/2$ and maps $T_\epsilon(J)$
into $T_{\epsilon/2}(J)$.
\item The maps $(t,\phi)\mapsto\markop_{t,b}(\phi)$ are
holomorphic into $\abc_\epsilon$ on open neighborhoods of the
corresponding centers in $\C\times\abc_\epsilon$. Throughout
smaller common neighborhoods all arguments of the varying
diffeomorphic part on $T_\epsilon(J)$ stay in $T_{3\epsilon/4}(J)$.
\item The derivative in the diffeomorphic part is compact on $\abc_\epsilon$.
At the centers its restriction to $J$ is given by
\eqref{lin:return} and \eqref{lin:endpoint}.
\end{enumerate}
\end{lemma}
\begin{proof}
By \eqref{lin:charts}, $\max_l\sup_J|\theta_l'|$ tends
uniformly to zero as $h$ tends to infinity. Fix $h$ so the
maximum is less than $1/4$. Now $q\le B^h$ is bounded, all
lateral arguments are uniformly separated from zero and the
initial diffeomorphic parts are uniformly bounded on a common larger
tube. By finite composition and compactness, all these base
charts extend and have derivative of modulus less than $1/2$
on a common tube of width $\epsilon$, even on its closure.
Integrate this derivative on the segment from a closest point
of $J$ to each point of the tube. As $\theta_l(J)\subset J$,
this gives the first assertion.

Here is the formula with a complex order. At the base point set
$\varepsilon_0=\sgn a$ and for $1\le l<q$ let $\varepsilon_l$
be the sign of the $l$th lateral interval. Near positive
arguments take the logarithm real on the positive axis. With
$A$ a candidate endpoint near $a$, define
\begin{align*}
  \Theta_0(z)&=\exp\big(t\log(\varepsilon_0 A)\big)\,z,\\
  \Theta_{l+1}(z)&=
   \exp\big(t\log\big(\varepsilon_{l+1}\phi(\Theta_l(z))\big)\big)
                           \qquad(0\le l<q-1).
\end{align*}
First use only $z=1$ and solve
$\phi(\Theta_{q-1}(1))-A=0$ for $A$. At the center the
derivative with respect to $A$ is $(f_i^q)'(a)-1$, strictly
positive with a uniform lower bound. Each evaluation at the
center lies in $J$. Thus the holomorphic implicit function
theorem in the scalar unknown $A$ applies, with parameter
$(t,\phi)$. One can also subtract the equation divided by its
central derivative from $A$ and iterate on a small closed
disk, as in Lemma~\ref{per:correct}. This proves uniformity
on a finite cover.

Now let $z$ range over $T_\epsilon(J)$. At the base point
all the inputs $\Theta_l(z)$ lie in the half-width tube.
There is a uniform margin in the logarithms after shrinking
$\epsilon$, since only finitely many regular branches are used.
Decrease the balls of parameters and of diffeomorphic parts so that the inputs stay
in the three-quarter tube, inductively on $l$. To justify this
induction in the norm of bounded functions, if $\Theta$ takes
values there and $\norm{w}_\infty<\epsilon/8$, write
\[
       (\phi+v)(\Theta+w)=
           \sum_{k=0}^\infty
           \frac{(\phi^{(k)}+v^{(k)})\circ\Theta}{k!}\,w^k.
\]
Cauchy's estimate on circles of radius $\epsilon/6$ makes
the series normally convergent. This proves continuity and
holomorphy of each successive evaluation in both variables.
The same reasoning applies to the logarithm on the specified
neighborhoods. The output is $\phi(\Theta_{q-1})/A$.
Notice that $z$ itself is never raised to a nonintegral power.

The local formulas are compatible. On the compact set of
centers, two copies of exactly the same real order, input
and list have the same marked endpoints by
Theorem~\ref{real:compact} and Proposition~\ref{real:usual}.
They give the same analytic germs by uniqueness of the
implicit root. More explicitly, take finitely many chart
neighborhoods whose closures at the centers are inside larger
neighborhoods of definition. If incompatible overlaps occurred
arbitrarily near the compact set, a subsequence of such overlaps
would approach a common center in the two larger neighborhoods.
There the germs coincide, a contradiction. In taking the
smaller charts we keep only centers whose marked root lies in
the uniqueness disk, possible by continuity of the marks on
the compact family. Thus we obtain the required open neighborhoods
for each $b$.

Finally differentiate the finite formula. At the centers this
is exactly Lemma~\ref{lin:variation}. The term involving the
endpoint has rank at most one, and the other terms are finite
sums of bounded coefficients times $v\circ\Theta_l$. For
a bounded sequence of $v$'s, the Cauchy bound on the derivative
and a finite net give a uniformly convergent subsequence on
the closed three-quarter tube. Each corresponding composition
then converges in the norm on the full tube. The same reasoning
applies on smaller neighborhoods of the centers. This proves
compactness.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \r/\color in {1.64/ink,1.23/copper,.82/sea}{
  \draw[draw=\color,line width=.91pt,fill=\color!5] (2,\r)--(9,\r)
     arc[start angle=90,end angle=-90,radius=\r]--(2,-\r)
     arc[start angle=-90,end angle=-270,radius=\r]--cycle;}
\draw[axisline] (2,0)--(9,0);
\node[below] at (2,0){$0$};\node[below] at (9,0){$1$};
\foreach \x/\w in {2/.56,3.35/.26,5.34/.61,7.1/.51,8.12/.39}{
  \draw[primary,line width=2pt] (\x,0)--++(\w,0);}
\draw[second] (5.56,1.16) circle[radius=.274];
\fill[copper] (5.56,1.16) circle[radius=.041];
\draw[move] (4.17,2.38)--(5.31,1.37);
\node[txt,anchor=east] at (4.18,2.4){Cauchy circle};
\draw[guide] (9,1.64)--(11.45,1.64);
\draw[guide] (9,1.23)--(11.45,1.23);
\draw[guide] (9,.82)--(11.45,.82);
\node[anchor=west] at (11.46,1.64){$\epsilon$};
\node[anchor=west,copper] at (11.46,1.23){$3\epsilon/4$};
\node[anchor=west,sea] at (11.46,.82){$\epsilon/2$};
\draw[move] (7.42,-1.59) to[out=180,in=-15] (5.72,-.44);
\node[below,copper] at (6.55,-1.68){$\theta_l$};
\end{tikzpicture}
\caption[The collar for a varying evaluation]{In units of the
outer radius the image of each base chart has distance at most
$1/2$ from $J$. The perturbed chart can use another $1/4$.
A circle of radius $\epsilon/6$ about a perturbed argument
still fits. The green segments represent a few real chart images.}
\label{fig:collar}
\end{bookfigure}

\section{Marked solutions which are limits of renormalizations}
Record a tower at multiples of $h$, putting the $h$ consecutive
types starting at each recorded time into its mark. Denote this
grouping by $\mathfrak g_h$. Its image in the variables of
Chapter~\ref{ch:persistence} is $\fib$, with
$\abc=\abc_\epsilon$ and $\markset=\Theta_B^h$. It intertwines
$\sigma^h$ on the original family with the shift on grouped lists.

\begin{proposition}[The hypotheses for the grouped family]\label{per:grouped}
\lean{mapping/Universality/GroupedRecognition,mapping/Universality/GroupingHomeomorphism,mapping/Universality/GroupedKernel,mapping/Universality/BlockRecurrence,mapping/Universality/RecognitionRegion,mapping/Universality/RealizeBlocks,mapping/Universality/PeriodicRealization}
The image of $\bigcup_{u\in[\ell,d]}\K_u$ under $\mathfrak g_h$
is compact. Grouping is a homeomorphism onto it. All the hypotheses
of Theorem~\ref{per:abstract} hold, including
Definition~\ref{per:selection}.
\end{proposition}
\begin{proof}
Use Theorem~\ref{real:compact} on a slightly larger tube than
the one in the definition of $\abc_\epsilon$, decreasing
$\epsilon$ first if needed. Grouping is continuous. The omitted
diffeomorphic parts and endpoints are determined by the finite renormalizations,
and the analytic full inverse is determined on $I$ by its
values on the actual image of the diffeomorphic part. Thus grouping is
injective. Compactness of the source and the Hausdorff property
of the target give the assertion about the topology.

A cyclic chain for $\sigma$ can be repeated $h$ times, then read
every $h$th place. The error for this new chain is at most
$(2^h-1)$ times the previous error in \eqref{real:metric}.
This proves recurrence of $\sigma^h$ in each fiber by
Proposition~\ref{real:chains}. Use uniform continuity of grouping
to obtain the same conclusion in the image.

Compactness of the derivatives follows from
Lemma~\ref{per:collar}. Restriction to $J$ is a continuous
injection of the real form of $\abc_\epsilon$ into $X^s$ for
every finite $s$ by the Cauchy inequalities and the identity
theorem. The linearized formulas intertwine this inclusion with
the grouped products on $X^s$. Theorem~\ref{lin:dynamics} and
Corollary~\ref{lin:transferkernel} give vanishing of the bounded
real kernel. For a complex solution take its two real components
with respect to conjugation. Both satisfy the same equation,
and both vanish.

For selection consider a real periodic list near the compact
set of triples of this family. For every recorded state its
predecessor equation gives $\phi(1)=1$. Its derivative is
positive and its critical value is strictly between $-1$ and
zero, by the uniform margin and the $C^1$ restriction bound.
Insert the $h-1$ unrecorded levels between successive states.
Lemma~\ref{lin:marks} gives all the prescribed intervals,
inclusions and contacts. The last diffeomorphic part in each block is
the next recorded state. Therefore the renormalizations exist
indefinitely, and repeat. Their infinite list of prime orders
excludes a smaller step by Proposition~\ref{real:symbolic}.
For clarity, the Schwarzian sign needed for the usual endpoint
convention also persists. On $0<|x|\le1$,
\begin{equation}\label{per:negative}
 x^2\Sch(\phi\circ Q_t)(x)
       =t^2 |x|^{2t}(\Sch\phi)(|x|^t)-\frac{t^2-1}{2}.
\end{equation}
This is uniformly negative on the compact family, including
the continuous value at zero. Closeness in $C^3$ suffices.
The endpoint $1$ is repelling by the same compactness argument,
and the interior cycles repel by Lemma~\ref{real:singer} and
the recurrent nonperiodic critical orbit. Hence the selected
endpoints agree with the usual ones. All these requirements
are open on a fixed finite block. The resulting periodic tower
is a limit of its own levels at multiples of its period.
For the inverse coordinates take a subsequential limit along
these multiples and use analytic uniqueness. Thus this periodic
list belongs to the declared fiber. This is exactly selection.
\end{proof}

\begin{theorem}[Continuation of the actual towers]\label{per:towers}
\lean{mapping/Universality/ActualTowers,mapping/Universality/TowerDisks,mapping/Universality/InverseTransport,mapping/Universality/InverseEquation,mapping/Universality/InverseDomain,mapping/Universality/FullRunProduct,mapping/Universality/AdvanceTransport,mapping/Universality/DenseTowers}
For $u,t\in[\ell,d]$ there are homeomorphisms\index[subject]{continuation in the critical order!marked towers}
$\transp_{t,u}:\K_u\to\K_t$ preserving each type and satisfying
\eqref{per:transport} for the original one-step shift. Periodic
towers are dense in each fiber. For small $|t-u|$ the continued
diffeomorphic parts and full inverses depend holomorphically on the order
on common complex neighborhoods of $J$ and $I$, respectively.
For each fixed nonnegative integer $k$ there is $C_k$,
independent of the chosen tower and index, with
\begin{equation}\label{per:regular}
 \sup_{i\in\Z}
 \left(\norm{\widetilde\phi_i-\phi_i}_{C^k(J)}
      +\norm{\widetilde\psi_i-\psi_i}_{C^k(I)}\right)
 \le C_k|t-u|
\end{equation}
for nearby real orders. Tildes refer to the transported tower.
\end{theorem}
\begin{proof}
Theorem~\ref{per:abstract} and Proposition~\ref{per:grouped}
give the assertion for grouped lists, including density. Insert
the intervening renormalizations also for complex parameters near $u$.
For these finitely many shorter blocks we may have to give
up part of the width of the tube in the \emph{output}. Finite
composition on a smaller tube with all input arguments in the
original tube, with positive margin, works exactly as in
Lemma~\ref{per:collar}. This gives a uniform disk in the
parameter, a common spatial tube and a common bound at every
index.

We check commutation with one step. For real parameters the
two lists being compared are now in the joint compact family.
On its set of individual levels the restriction from the
original tube to the smaller one is continuous and injective
on the diffeomorphic parts. Its inverse on this compact image is uniformly
continuous. Thus the shifted lists, when grouped, are close
in the original $\abc_\epsilon$ norm uniformly in the index
as $t\to u$. They have identical prescribed marks. By uniqueness
of continuation in the radius of Theorem~\ref{per:abstract},
shifting after continuation agrees with continuing the shift.
Subdivision proves this for distant parameters as well.

\subsection*{Getting to the part of the inverse missed by the diffeomorphic part}
The diffeomorphic part near $J$ has an inverse near its image, which need
not contain $-1$. Go back $k_0$ levels. At level $i-k_0$ the
diffeomorphic part has derivative at zero uniformly bounded below. A local
inverse $\chi_t$ exists on a disk of common radius about the
critical value, with holomorphic dependence on $t$. This follows
from the same implicit argument using the uniform bound on a
second derivative. Choose $k_0$ large enough that the first
lateral interval of this renormalization of long period, which contains the critical
value, lies at the base parameter in the concentric disk of
half that radius. The uniform mesh estimate permits this choice.

Let $A(t)$ be the signed endpoint of this block, and let
$L_t$ denote the forward lateral composition from the first
lateral interval onto the central one. The inverse we need is
\begin{equation}\label{per:inv}
    \widetilde\psi_i(y)=
 \frac{\chi_t\big(L_t^{-1}(A(t)y)\big)}
 {\exp\big(t\log(\sgn(A(u))A(t))\big)} .
\end{equation}
On the actual image the formula follows by reversing the
compositions in \eqref{dyn:charts}. At the base parameter the
lateral inverse takes the entire rescaled interval into the
chosen disk. Every inverse in this now fixed block is regular.
Uniform implicit neighborhoods for the inverses therefore give
a tube of $I$ and a parameter disk on which \eqref{per:inv}
is defined and bounded. Uniqueness on the actual image and
the identity principle identify it with the selected full
inverse. Finally apply the Cauchy inequalities in the spatial
variable and then in the parameter on slightly smaller domains.
Integration of the resulting parameter derivative along $[u,t]$
gives \eqref{per:regular}.
\end{proof}

\begin{remark}[How much continuation is needed?]
For the argument at the even order we need the marking and
continuity of three real observables. The estimates above give
more, including uniform continuity on the whole tower at once.
No identification of different towers with the same marks has
entered this proof.
\end{remark}

\leanstep{Keep the exponent as a complex variable only in the
regular chart formulas. A sign is discrete data from the center
of the chart, never a function to be differentiated. Use the
restriction map to transfer a zero kernel. For the full inverse
prove \eqref{per:inv} first on the actual image and then use
uniqueness of analytic continuation on the real interval.}


\chapter{Towers with prescribed forward combinatorics}\label{ch:tail}
\chaptermark{Prescribed forward combinatorics}
\stab{
\isym{f}{f}\isym{s}{s}\isym{phi n f}{\phi_n(f)}\isym{h}{h}\isymdef{N}{N}\isym{W}{W}\isymdef{Omega h}{\Omega_h}\isymdef{Y j}{Y^j}\isym{Z}{Z}%
$f,\ s,\ \phi_n(f)$&An initial map with a $C^s$ diffeomorphic part and the diffeomorphic part at its $n$th renormalization.\\
$h,\ N$&The fixed grouping length and a starting depth chosen once for the whole comparison.\\
$W,\ \Omega_h$&The two-sided list obtained by filling the unused past, and its limit set under shifts by $h$.\\
$Y^j,\ Z$&A tower approximating the window at the $j$th block and the one tower ultimately used for all blocks.\\
}
\index[subject]{tower!prescribed forward combinatorics}%
The diffeomorphic part of an initial map need not extend past the interval
as a holomorphic function. Its deep renormalizations approach the set
of analytic levels. A priori they could follow one tower for a while,
move over to another one, and keep doing this forever. In this
chapter we find a \emph{single}
tower which works from one time on. Neither the maps nor the
sequence of their types need be periodic.

\begin{theorem}[Following an arbitrary tail]\label{per:tail}
\lean{mapping/Universality/ArbitraryTail,mapping/Universality/FollowActual,mapping/Universality/ReadRealBlock,mapping/Universality/JointLimits,mapping/Universality/JetRecognition,mapping/Universality/DetermineJets}
Fix $s\ge3$, $u\in[\ell,d]$, the bound $B$ and an infinitely
renormalizable $f$ as in Theorem~\ref{th:univ}, of order $u$.
For every $\zeta>0$ and every sufficiently large starting depth
$N$ there is $Z\in\K_u$ such that for all $n\ge0$
\begin{equation}\label{per:tailbound}
 \tau_n(Z)=\tau_{N+n}(f),\qquad
             \norm{\phi_n(Z)-\phi_{N+n}(f)}_s<\zeta .
\end{equation}
Here $\phi_n(Z)$ denotes the level $n$ diffeomorphic part of $Z$.
The analogous estimate can be required at the same time for
the full inverses in $C^s(I)$ and for the marked endpoints.
\end{theorem}

\section{Observation in the real topology}
After discarding finitely many levels, take all full inverses
of $f$ as in Definition~\ref{def:inverse}. Fill the past by
repeating the first available level to obtain a doubly infinite
list $W$, retaining the original depth indices on the tail.
Use the metric of \eqref{real:metric} with $C^s$ in place of
$C^3$ on the functions. Call it $d_s$. By
Theorem~\ref{real:compact} the shift orbit of $W$ has compact
closure there. For a residue $0\le p<h$, let
\[
       \Omega_h(p)=
           \bigcap_{m\ge0}\overline{\{\sigma^{p+jh}W:j\ge m\}}.
\]
This is the set of limits of observation windows along one
residue class. The filling is irrelevant since the total weight
of its entries tends to zero. Each $\Omega_h(p)\subset\Omega(f)$.
We abbreviate $\Omega_h(p)$ to $\Omega_h$ while $p$ is fixed.

\begin{lemma}[The sequence of windows]\label{per:nearby}
\lean{mapping/Universality/WindowChain,mapping/Universality/GroupedApproximation,mapping/Universality/ApproximateInLimit}
Given $\delta_1>0$, for all sufficiently large $N\equiv p$
modulo $h$ there are $Y^j\in\Omega_h$, $j\ge0$, such that
\[
 d_s(Y^j,\sigma^{N+jh}W)<\delta_1,\qquad
 d_s(\sigma^hY^j,Y^{j+1})<(2^h+1)\delta_1 .
\]
Every finite initial piece of this chain can be closed within
$\Omega_h$ with the same error bound.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{real:omega} to the self-map $\sigma^h$ and
the initial list $\sigma^p W$. It gives the first inequality
at \emph{all} sufficiently late times by choosing one nearby
limit for each window independently. The shift by $h$ has
Lipschitz constant at most $2^h$ in $d_s$, which gives the
second inequality. The chain from $Y^m$ back to $Y^0$ is the
second conclusion of the same lemma applied in $\Omega_h$.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \row/\last in {0/2,1/4,2/6}{
 \begin{scope}[shift={(0,-1.43*\row)}]
 \node[txt,anchor=east] at (1.47,0){$m=\last$};
 \draw[primary] (2,0)--(2+1.5*\last,0);
 \foreach \j in {0,...,\last}{
    \node[dot] at (2+1.5*\j,0){};
    \node[above=1pt] at (2+1.5*\j,0){$Y^{\j}$};}
 \draw[move,densely dashed] (2+1.5*\last+.12,0) to[out=0,in=0]
   (2+1.5*\last,-.64)--(2,-.64) to[out=180,in=180] (1.91,0);
 \end{scope}}
\draw[guide] (2,1.21)--(2,-4.85);
\draw[primary,->] (2,-4.67)--(13,-4.67);
\foreach \j in {0,...,7}{
  \node[dot] at (2+1.5*\j,-4.67){};
  \node[below] at (2+1.5*\j,-4.8){$Z_{\the\numexpr\j\relax h}$};}
\node[txt,anchor=west] at (2.16,1.07){Fixed starting window at depth $N$};
\node[txt,anchor=west] at (9.9,-.5){Close the prefix};
\node[txt,anchor=east] at (1.47,-4.67){Limit};
\end{tikzpicture}
\caption[Keep the left end fixed]{Rows above the last show
successively longer prefixes before correction. The dashed
paths can use arbitrarily many extra sites and different marks
on each row. After correcting, take a product limit. Every
fixed future block is eventually in the prescribed part of
every row.}\label{fig:arbitrary}
\end{bookfigure}

\section{Correction in the analytic topology}
\begin{proof}[Proof of Theorem~\ref{per:tail}]
There are two compactness arguments to keep apart. First,
on the compact set of actual towers the $d_s$ topology and
the product topology of the grouped lists with state norm
$\abc_\epsilon$ correspond by Proposition~\ref{per:grouped}
and Theorem~\ref{real:compact}. Therefore arbitrarily small
$d_s$ jumps for $\sigma^h$ give arbitrarily small jumps in the
grouped family. This conversion is only applied to pairs of
towers, never to the initial map.

Second, on the compact set of blocks of towers, nearness of
the initial states in $\abc_\epsilon$ with the same order
and mark implies nearness of all $h$ marked levels, including
the full inverse functions, in $C^s$. Otherwise take two
sequences of such blocks violating a fixed tolerance. Extract
converging subsequences of their towers. The limiting initial
diffeomorphic parts coincide, so the finite list of marked renormalizations is the
same, by uniqueness of endpoints. The analytic full inverses
coincide on the actual images and hence everywhere. This
contradicts the fixed tolerance. This argument gives the
uniformity we need without an estimate for analytic continuation
of arbitrary close functions.

Choose a desired error in the marked coordinates less than
$\min(1/3,\zeta/3)$. By the second assertion choose
$\epsilon_1\le\epsilon_0$ so small that
$2K\omega(\epsilon_1)$ in \eqref{per:raybound} ensures that
error on the $h$ levels. By the first assertion take
$\delta_1$ in Lemma~\ref{per:nearby} small enough for the
grouped jumps to be less than $\epsilon_1$. Decrease it further
so that $3\cdot 2^{h-1}\delta_1$ is less than the desired
coordinate error. The weight of any of the first $h$ forward
coordinates in $d_s$ is at least $2^{1-h}/3$. Thus on each
block $Y^j$ and the corresponding part of $W$ already have
identical marks and coordinate discrepancies below that error.

Apply Proposition~\ref{per:ray} to the grouped list of the
$Y^j$. The closing chains also have the requisite accuracy by
the same uniform continuity. Ungroup the resulting orbit to
obtain $Z$. For each $n=jh+l$, $0\le l<h$, compare $Z_{jh+l}$
first with $(Y^j)_l$ and then with $W_{N+jh+l}$. Adding the
two discrepancies gives the stated bound, with exact equality
of types at each step. Take the largest starting threshold
over the finitely many residues $p$. This proves the assertion
for every sufficiently large $N$.
\end{proof}

\begin{remark}[No periodicity in the comparison]\label{per:aperiodic}
The closing chains here supply one member of the selected
fiber. We are free to change them as the prefix grows. There
is no requirement that two maps be closed with the same
symbols, and there is no reduction of the comparison of two
itineraries to the case of a periodic itinerary. Nor have we
yet proved convergence to $Z$. We will use the dichotomy to
turn the small uniform bound \eqref{per:tailbound} into a
decaying bound in Chapter~\ref{ch:plaque}.
\end{remark}

\leanstep{The two inequalities can be formalized as one lemma
on compatible metrics on a compact family and another on the
finite weights in a product metric. For each $m$, store the
initial piece of length $m+1$ and quantify existentially over
its completion. Taking a limit only requires closed inequalities
for each fixed position.}


\roadstage{part:entry}{Complex bounds and the starting condition at deep levels}{
\stab{
\isym{u}{u}\isym{d}{d}\isym{D}{\D}\isym{m}{m}%
$u,\ d$&An order in $[\ell,d]$ and the even order $d=2\lceil\ell/2\rceil$.\\
$\D,\ m$&The margin of the starting condition and its lower limit along the forward renormalizations of one map.\\
}
We know what the starting condition gives. In this stage we verify
it. An affine diffeomorphic part satisfies it strictly
(Proposition~\ref{sg:affinecase}). The diffeomorphic parts on a tower
need not be anywhere near affine.

The weak form of the condition at one level of a tower gives the
strict form one step later. To transport this fact we use first a
path of changes of coordinates at order $d$, then continuation
of the whole family of towers from $d$ to $\ell$. The observable
on the first path is a lower limit along one forward orbit.
On the second it is a minimum over the fiber.}{
\routegraph{Strictness}{Move two endpoint jets. A third variation rules out equality at the lifted negative cycle.}
{Beltrami coefficients}{Straighten a single deep renormalization by a symmetric extension. The dilatation of a transition stays small at every depth.}
{Order}{A predecessor excludes a zero minimum. Continuation of a minimizing tower proves closedness.}}


\chapter{Strict inequalities after one renormalization}\label{ch:strict}
\chaptermark{Strictness after one renormalization}
\stab{
\isym{u}{u}\isym{f}{f}\isym{S}{S}\isym{a}{a}\isym{q}{q}\isym{b}{b}\isym{phi}{\protect\wh\phi}\isym{psi}{\protect\wh\psi}\isym{S}{\protect\wh S}\isym{D}{\D}\isym{h 0}{h_0}\isym{delta}{\delta}\isym{x}{x}\isym{P}{P}%
$u,\ f,\ S$&The current order, the level map $\phi\circ Q_u$ and the map $Q_u\circ\phi$ in the coordinates of the diffeomorphic part.\\
$a,\ q,\ b$&The signed endpoint, the step period and $b=|a|^u$, the endpoint in the coordinates of the diffeomorphic part.\\
$\wh\phi,\ \wh\psi,\ \wh S$&The diffeomorphic part of $Rf$, its full inverse and the map in the coordinate of the diffeomorphic part at the next level.\\
$\D,\ h_0,\ \delta$&The three margins taken together, the cycle threshold and $1-1/u$ at the current order.\\
$x,\ P$&The lifted minimum of the new negative fixed point and the inverse multiplier of its cycle.\\
}
\index[subject]{starting condition!strict after one renormalization}%
We return to varying orders, with $\alpha=1/u$ and with $u$
in place of the order in \eqref{sg:three} and in
Chapter~\ref{sg:sec:heredity}. That chapter reads the three margins of
a renormalization at the present level. If $f$ satisfies the starting condition, the first two
margins of $Rf$ are positive and the third is nonnegative
(Lemma~\ref{tr:pass}). The proof keeps two segments which end at the
endpoint $b$ and a cycle of minimum $x<b$
(Figure~\ref{fig:liftedtests}). We use them again here.

A weak inequality at the fixed point is not enough, because we shall
take a minimum of the margin over a compact family of towers, and
this minimum could vanish. On a tower every level has a past. In this
chapter we show that one step after the weak form of the starting
condition its strict form holds.

\section{Variation of the second derivative with a fixed cycle}
At the fixed point of the new decreasing branch the comparison
only gave a weak inequality. We will use the freedom of making
a perturbation away from the critical orbit. The perturbed maps
need not belong to the family of towers. We apply the sign
argument at just one level of such a map.

\begin{lemma}[Free second jets]\label{tr:jets}
\lean{mapping/Universality/FreeSecondJets,mapping/Universality/JetPrescriptions,mapping/Universality/FiniteJetVariation,mapping/Universality/FixedCriticalOrbit,mapping/Universality/FreeJet}
Let $\phi$ be a full diffeomorphic part of a tower level and let $D_0$ be
a finite set of inputs disjoint from the closed critical orbit
in the coordinates of the diffeomorphic part, $Q_u(\mathcal O_f)$. We may change the
second derivatives at the inputs of $D_0$ by arbitrary sufficiently
small independent amounts, preserving values and first derivatives
there. We can fix any disjoint compact set of additional inputs.
The perturbed full diffeomorphic part can be taken increasing with strictly
negative Schwarzian, with the original critical orbit and with
all positive-minimum cycles repelling.
\end{lemma}
\begin{proof}
For each $z\in D_0$ choose a small interval about $z$, with
disjoint closures, missing the two closed sets in the statement.
Choose a smooth function $\rho_z$ supported there and identically
one close to $z$. Add a small multiple of
$\rho_z(t)(t-z)^2/2$ to $\phi$. Restrict this expression to
the full input interval also at either endpoint. Require the
endpoint values and derivatives to remain fixed by avoiding any
other endpoint with the support. We can likewise avoid zero
because it belongs to the closed orbit. The strict bounds for
$\phi'$ and for $-\Sch\phi$ persist by compactness of the
interval and continuity in $C^3$, using Lemma~\ref{real:Sch}
and inversion. In particular the inverse domain is unchanged.

Nothing has changed on the forward orbit of zero. Its recurrence
and nonperiodicity preclude convergence to a periodic orbit.
By \eqref{per:negative} and Lemma~\ref{real:singer}, every
interior periodic orbit still repels. The derivative at $1$
has been kept fixed and is greater than one. Lift positive
cycles of $S$ as in Chapter~\ref{ch:trigger}.
\end{proof}

\begin{proposition}[Strictness after one renormalization]\label{tr:strict}
\lean{mapping/Applications/StrictStep}
At every level of every tower of order $u\in[\ell,d]$,\index[subject]{starting condition!strict after one renormalization}
\begin{equation}\label{tr:implication}
               \D(f)\ge0\quad\Longrightarrow\quad \D(Rf)>0 .
\end{equation}
\end{proposition}
\begin{proof}
Keep the two segments ending at $b$ and the lifted cycle of
minimum $x$ from Lemma~\ref{tr:pass}. Neither endpoint input
$\psi(-1)$ or $1$ occurs on them. In fact either one maps
under $S$ to $1$ and then stays there. None of the three
terminal points is $1$. The same two inputs are absent from
$Q_u(\mathcal O_f)$ by Theorem~\ref{real:compact}.
The old decreasing fixed point also avoids them.

Use Lemma~\ref{tr:jets} to make the first two old margins
strict, changing no jet on the indicated finite orbits or
at the old decreasing fixed point. For the signs of the changes,
\[
                 \N\psi(\phi(t))=-\frac{\phi''(t)}{\phi'(t)^2}.
\]
Decrease $\phi''$ at $\psi(-1)$ and increase it at $1$
whenever necessary. The third old test is unchanged. The
segment from zero is fixed because the entire critical orbit
is fixed. Apply Theorem~\ref{sg:th:sign} and
Proposition~\ref{sg:pr:witness} to the same two segments,
with the same witness and the same jets. Their $H$ values
prove the strict endpoint inequalities for the original
renormalization. Apply Theorem~\ref{sg:th:cycle} to the unchanged
lifted cycle. We now have the weak third inequality.

Suppose this last inequality were an equality. The point $x$
is disjoint from the other points of its least cycle, the
old decreasing fixed point and the endpoint inputs. It also
avoids the closed critical orbit in the coordinates of the diffeomorphic part. If
a periodic point of positive minimum were in this set, its
next phase image would be a periodic point in $\mathcal O_f$,
contrary to Theorem~\ref{real:compact}. Perturb the corrected
diffeomorphic part near $x$, taking an increment $\lambda$ in its second
derivative there while keeping its first jet and all the
other prescribed jets fixed. Lemma~\ref{tr:jets} allows
either sign of $\lambda$.

Write $D_q=(S^q)'(x)$ for the fixed multiplier of the lifted
cycle. Only the innermost second derivative in
$S^{q-1}\circ S$ changes. Its increment is
$\lambda Q_u'(\phi(x))$. The outer derivative at $S(x)$ is
$D_q/S'(x)$. Consequently by \eqref{sg:equiv} the exact change
in the curvature is
\begin{equation}\label{tr:change}
             \lambda\,\frac{xQ_u'(\phi(x))}
                            {\delta D_q S'(x)} .
\end{equation}
The coefficient is nonzero. The right side of
\eqref{sg:eq:fullbound} is unchanged since $P=1/D_q$ is
unchanged. One choice of sign would violate that inequality.
This contradicts Theorem~\ref{sg:th:cycle} for the perturbed
diffeomorphic part and proves \eqref{tr:implication}.
\end{proof}

\section{A single preceding level}
If $G$ is any initial map of our order and period bound,
write
\begin{equation}\label{tr:liminf}
        m(G)=\liminf_{n\to\infty}\D(R^nG)
            =\min_{Y\in\Omega(G)}\D(f_0(Y)).
\end{equation}
Only a tail of the first expression is needed. Every subsequential
limit of the margins is obtained on a tower by compactness,
and every tower in $\Omega(G)$ is obtained along a subsequence.
The margins are continuous there. This proves the equality
and finiteness, whatever extension was used on the smooth
initial tail.

\begin{lemma}[The threshold is skipped]\label{tr:skip}
\lean{mapping/Universality/Trigger}
For a nonempty compact space $K$ let $\sigma:K\to K$ be
a continuous surjection. Let $D:K\to\R$ be continuous and
satisfy $D(Y)\ge0\Rightarrow D(\sigma Y)>0$. Then
$\min_K D\ne0$. If $D(\sigma^jY)>0$ eventually for every
$Y\in K$, then $\min_K D>0$.
\end{lemma}
\begin{proof}
At a zero minimum the predecessor of a minimizing point has
nonnegative value. Its image must have positive value, a
contradiction. For the second assertion the open sets
$\{Y:D(\sigma^jY)>0\}$ increase with $j$ and cover $K$.
A finite subcover gives a common time $j$. Surjectivity of
$\sigma^j$ proves positivity on $K$, and compactness gives
a strictly positive minimum.
\end{proof}

\begin{corollary}\label{tr:eventual}
\lean{mapping/Applications/InitialMarginGap,mapping/Universality/InitialGap,mapping/Universality/ExtensionMargins,mapping/Universality/WindowMargins,mapping/Universality/MovingMargins,mapping/Universality/SuccessiveMargins}
We have $m(G)\ne0$. Eventual positivity of the three margins
is equivalent to $m(G)>0$. Furthermore there are $N$ and
$\varepsilon>0$ such that for $n\ge N$
\[
 \D(R^nG)\ge-\varepsilon\quad\Longrightarrow\quad
                     \D(R^{n+1}G)>\varepsilon .
\]
\end{corollary}
\begin{proof}
The shift maps $\Omega(G)$ onto itself because the defining
depths can also be decreased by one. Apply Lemma~\ref{tr:skip}
and Proposition~\ref{tr:strict} to \eqref{tr:liminf}.
Eventual positivity implies a nonnegative lower limit, hence
a positive one. A positive lower limit gives eventual positivity.
For the last assertion otherwise choose failures with $n\ge j$
and $\varepsilon=1/j$. A limiting pair of consecutive levels
would violate \eqref{tr:implication}.
\end{proof}

\begin{remark}[The role of the minimum]
A point of a tower could pass through zero with a strictly
negative predecessor. It is the \emph{minimum} over an invariant
set that cannot pass through zero. This distinction is what
lets us work with a connected parameter interval without a
bound on the first successful renormalization along the entire path.
\end{remark}

\leanstep{For a single orbit do the compactness step before
the connectedness step. On the compact limit set the minimum
is attained. The first part of Lemma~\ref{tr:skip} then uses
only the lower bound for a predecessor and strict improvement
at its image. The second part can be proved using a finite
subcover or a subsequence of shifts into the past.}


\chapter{Complex bounds and straightening}\label{ch:straightening}
\chaptermark{Complex bounds and straightening}
\stab{
\isym{d}{d}\isym{F}{F}\isym{g}{g}\isym{P k}{P_k}\isymdef{q k}{q_k}\isym{U}{U}\isym{V}{V}\isym{zeta}{\zeta}\isymdef{F}{\protect\widetilde F}\isym{mu}{\mu}\isymdef{h t}{\mathfrak h_t}\isymdef{G t}{G_t}%
$d,\ F$&The even order in \eqref{lin:interval} and a deep renormalization of a level map at that order.\\
$g,\ P_k,\ q_k$&The original level map, its central interval at depth $k$ and the cumulative period of that interval.\\
$U,\ V$&The source and range of its polynomial-like restriction, with $\overline U\subset V$.\\
$\zeta$&The rotation factor $\exp(2\pi\ii/d)$.\\
$\widetilde F,\ \mu$&A quasiregular extension to the plane and the invariant Beltrami coefficient to be integrated.\\
$\mathfrak h_t,\ G_t$&The normalized solution for $t\mu$ and the map in that coordinate, for $0\le t\le1$.\\
}
\index[subject]{complex bounds}\index[subject]{straightening}%
In this chapter we use the complex bounds to straighten a deep
renormalization at the even order. A polynomial gives us a starting
point for the three inequalities of the starting condition. Take a
single analytic map at the even order. By straightening
a deep renormalization we can reach a polynomial of that degree. We
want more information about the \emph{path} than about which
polynomial is obtained.

There is a small danger here. A real analytic map of local
degree $d$ need not be analytic in $x^d$. The next term of its
Taylor series might have degree $d+1$. We will arrange the
straightening so that the entire cyclic group of symmetries
survives along the path. This will keep the output in our
coordinate of the diffeomorphic part without a further change of the real variable.

\section{Complex bounds}
A Jordan disk is the bounded complementary component of a
simple closed curve. A polynomial-like map $F:U\to V$ of\index[subject]{polynomial-like map|textbf}
degree $d$ is a proper holomorphic map of degree $d$ between
topological disks in the plane with $U$ relatively compact
in $V$. Proper means that the inverse image of a compact
subset of $V$ is compact in $U$. We use real-symmetric disks
and a map commuting with complex conjugation.

To read the complex bounds theorem we need the real tower in the
original units. In particular maximality refers to \emph{each}
cumulative period. Let us check this point before quoting the
theorem.

There are two elementary points worth isolating. A new cycle
comes with disjointness for a return map. We need disjointness
at \emph{all} times for the original map, including times
immediately after folding. Next, a possible competitor for
maximality need not be symmetric.

For the next lemma, a cycle of an interval $P$ with time $n$
means that $g^n$ sends $P$ into itself, takes the endpoint
set into itself, and the images $g^i(P)$, $0\le i<n$, have
pairwise disjoint interiors. We allow time one. We do not
require that $n$ be the least restrictive period.

\begin{lemma}[Inserting one cycle]\label{tr:insertcycle}
\lean{mapping/Universality/CycleInsertion,mapping/Applications/TowerIntervals}
Let $g:I\to I$ be continuously differentiable, with
$g'(x)\ne0$ off zero. Suppose that $P\subset I$ has a cycle
of time $n\ge1$ for $g$ and $P'\subset P$ has a cycle of
time $m\ge1$ for $g^n$. Then $P'$ has a cycle of time $nm$
for $g$.
\end{lemma}
\begin{proof}
The return and endpoint conditions follow from
$g^{nm}=(g^n)^m$. Notice that an open overlap of two
images cannot disappear on further iteration. Choose a
nonzero point in the overlap. On a small open interval
about it the derivative does not vanish. The image of
that interval is open. We may repeat the argument, choosing
a new nonzero point at each step.

Take $0\le i<j<nm$. Write
\[
              i=n h+r,\qquad j=n h'+r',
              \qquad 0\le r,r'<n .
\]
Here $h,h'$ count completed passages and $r,r'$ count
steps in the current passage. As $g^n(P)\subset P$,
we have $g^i(P')\subset g^r(P)$ and the analogous
inclusion for $j$. If $r\ne r'$ we are done.

For $r=r'$ we have $h<h'$. Advance both images by
$n-r$ steps. They become the images of $P'$ under
$(g^n)^{h+1}$ and $(g^n)^{h'+1}$. If $h'+1<m$ their
interiors are disjoint by the new cycle. If $h'+1=m$
the second is contained in $P'$, and $0<h+1<m$.
Disjointness now follows by comparing times $h+1$ and
zero of the new cycle. In either case an open overlap
at the original times would persist until this comparison.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \j in {0,...,3}{
   \node[txt] at (3+2.65*\j,4.43){$r=\j$};
   \draw[guide] (3+2.65*\j,.79)--(3+2.65*\j,4.09);}
 \foreach \h in {0,1,2}{
   \node[anchor=east,txt] at (1.77,3.73-1.16*\h){$h=\h$};
   \foreach \j in {0,...,3}{
     \pgfmathtruncatemacro{\w}{4*\h+\j}
     \coordinate (v\w) at (3+2.65*\j,3.73-1.16*\h);
     \node[circle,fill=haze,draw=sea,text=ink,minimum size=7.5mm,inner sep=1pt]
         (n\w) at (v\w){$\w$};}}
 \node[anchor=east,txt] at (1.77,.01){$h=3$};
 \node[circle,fill=paper,draw=sea,densely dashed,minimum size=7.5mm,inner sep=1pt] (n12) at (3,.01){$12$};
 \foreach \i in {2,10}{
   \draw[draw=copper,line width=1.1pt] (v\i) circle (.415);}
 \foreach \i/\j/\k in {2/3/4,10/11/12}{
   \draw[move] (n\i)--(n\j);
   \draw[move,rounded corners=3pt] (n\j.east)--++(.55,0)--++(0,-.58)
     -| (n\k.north);}
 \node[anchor=west,txt] at (3.68,.02){The last image is contained in the image at time zero.};
\end{tikzpicture}
\caption[Inserting a cycle of period three into one of period four]{Each
row represents one passage through the old cycle. The images at
times $2$ and $10$ lie in the same old piece. After two more
steps we compare times $4$ and $12$. These are separated by
the comparison at times $4$ and $0$. The numbers denote times,
independent of the spatial order of the intervals.}
\label{fig:insertcycle}
\end{bookfigure}

An interval enlarged past a repelling fixed endpoint
would have to stop somewhere. We first see why this is
impossible on the side containing that endpoint.

\begin{lemma}[A positive crossing]\label{tr:crossing}
\lean{mapping/Universality/FixedPoint}
Let $a<b$, and let $H$ be continuous on $[a,b]$ with
$H(a)=a$. Suppose that at every fixed point $x$ in this
interval $H$ has derivative strictly greater than one, with
one-sided derivatives sufficient at the endpoints. Then
$H(b)>b$.
\end{lemma}
\begin{proof}
At such a fixed point the slope
$(H(y)-H(x))/(y-x)$ is greater than one for every
sufficiently close $y\ne x$ in the interval. Consequently
$H(y)-y$ is positive immediately to its right and negative
immediately to its left. If $H(b)\le b$, choose $c$ just
to the right of $a$ with $H(c)>c$. The set of fixed points
in $[c,b]$ is nonempty by continuity and is compact. Let
$x$ be its least element. Then $c<x$, and some $y$ strictly
between $c$ and $x$ satisfies $H(y)<y$. Continuity gives
a fixed point between $c$ and $y$, contradicting the
choice of $x$.
\end{proof}

\begin{lemma}[A competing interval]\label{tr:competitor}
\lean{mapping/Universality/FixedPoint}
Let $[l,r]\subset [u,v]$ with $l<0<r$, and let $H$
be $C^1$ near $[u,v]$. Suppose that
\begin{enumerate}
\item $H$ maps each of the two intervals into itself and
$H(l)=H(r)\in\{l,r\}$,
\item $H'(x)\ne0$ for $x\in [u,v]\setminus\{0\}$, and
\item $|H'(x)|>1$ at every fixed point in $[u,v]$.
\end{enumerate}
Then $u=l$ and $v=r$.
\end{lemma}
\begin{proof}
First suppose $H(l)=H(r)=r$. On $(0,v]$ the derivative
has one sign, and that sign is positive since $H(0)\le r=H(r)$.
Indeed a negative sign would give $H(0)>H(r)$ by the mean
value theorem. All fixed points in $[r,v]$ therefore have
derivative greater than one. If $r<v$,
Lemma~\ref{tr:crossing} gives $H(v)>v$, contrary to
invariance. Thus $v=r$. If now $u<l$, then $l$ is an
interior maximum point of $H$ on $[u,v]$, since
$H(l)=v$. This contradicts $H'(l)\ne0$.
For $H(l)=H(r)=l$ use the same argument for
$x\mapsto-H(-x)$ on $[-v,-u]$. Its derivative at $x$
is $H'(-x)$.
\end{proof}

\begin{remark}
The larger interval in Lemma~\ref{tr:competitor} need not
even have its endpoints mapped into its endpoint set. Its
forward invariance and regularity away from the critical
point suffice once we have the expansion at fixed points.
The condition that the two endpoints have the same image
concerns only the \emph{smaller} interval.
\end{remark}

\begin{lemma}[The real data at the even order]\label{tr:realdata}
\lean{mapping/Applications/FullCycles,mapping/Applications/CycleCompletion}
Let $g$ be a level of a tower in $\K_d$. Write $P_k=[-|a_k|,|a_k|]$
for the central interval in the original coordinate at depth $k$
and use $q_k$ for the accumulated period. Then $P_0=I$, $q_0=1$,
the intervals are nested, the periods are strictly increasing
and $q_{k+1}\le Bq_k$. Each $P_k$ is maximal among intervals
of period $q_k$ mapping into themselves with endpoint set
preserved by the renormalization and with disjoint interiors of their
first $q_k$ images. The map $g$ is real analytic on a neighborhood
of $I$, takes the two endpoints to $1$ and has just one
critical point of order $d$.
\end{lemma}
\begin{proof}
The last assertions follow from Theorem~\ref{real:compact}
and $Q_d(x)=x^d$. In particular the first nonconstant
coefficient at zero is the positive first derivative of
the diffeomorphic part at zero.

At depth $k$ let $p$ be the next step period and let
$b$ denote the signed endpoint of this step in the normalized
coordinate. With $a_0=1$ we have
\[
 q_{k+1}=q_k p,\qquad a_{k+1}=a_k b,\qquad
 R^k g(x)=g^{q_k}(a_k x)/a_k .
\]
The last formula follows inductively by iterating the
conjugacy by $x\mapsto a_k x$. This dilation takes the cycle
of time $p$ in the normalized coordinate to the cycle of
$P_{k+1}$ for $g^{q_k}$ in $P_k$. A reversal of order
interchanges the two endpoints and preserves disjointness
of interiors. Starting with the cycle of time one in $I$,
apply Lemma~\ref{tr:insertcycle} at each step. This proves
the renormalization, nesting and disjointness assertions at every
cumulative period. Since $2\le p\le B$ we have the required
strict increase and upper bound.

Consider any competing interval of time $q_k$ containing
$P_k$. Each intermediate image is nondegenerate since $g$
is nonconstant on every interval of positive length.
If such an image contained zero, even as an endpoint,
its interior would meet the interior of the competing
interval. Hence no intermediate image contains zero.
The chain rule now shows that $H=g^{q_k}$ has nonzero
derivative everywhere in the competing interval except at
zero. The values of $H$ at the endpoints of $P_k$ agree
by evenness and belong to its endpoint set.
At a fixed point of $H$ the multiplier is a positive
integer power of the multiplier for the least period.
It has modulus greater than one by Theorem~\ref{real:compact}.
Lemma~\ref{tr:competitor} proves maximality, including
against nonsymmetric competitors.

\end{proof}

\begin{theorem}[Complex bounds, the unicritical conclusion]\label{tr:complex}
\lean{mapping/vendor/ComplexBounds/statements,mapping/Applications/BoundsApplication}
Suppose a real analytic map $g$ on a neighborhood of $I$ takes\index[subject]{complex bounds!unicritical maps}
$I$ into itself, sends its endpoints into the endpoint set and has just one
critical point, at zero, of even order $d\ge2$. Assume a nested
sequence $P_k$ containing zero with return periods $q_k$ and
all the interval, maximality and period properties of
Lemma~\ref{tr:realdata}. There is a holomorphic extension of
$g$ near $I$ such that, for each sufficiently large $k$, its
$q_k$th iterate has a proper restriction between bounded simply
connected plane domains. The source contains $P_k$ and has
closure inside the target. The renormalization has a single critical
point, at zero, of local degree $d$, with its critical fiber
reduced to that point. Every other fiber has $d$ points.
\end{theorem}

We use the unicritical case of the complex bounds of Smania
\cite[Theorem~1 and Definition~5.2]{SmaniaComplex}, with the
real input and degree conclusions also specified in
\cite{CBLean}. In the
multimodal statement one counts a product of local degrees.
There is just one factor here. All intermediate visits after
the first are regular. We need neither a common depth over
the family nor the quantitative modulus estimate.
Theorem~\ref{tr:complex} is an external theorem. The chapter of
the guide \cite{LeanGuide} on the complex bounds interface gives its
exact statement and
explains the distinction between the two appearances of the
number 5.2 in this book. There is a useful shortcut in
the signed analytic boundary theorem of
\cite{CBLean}. By an argument given in the same chapter of the
guide, in its section on a shorter route, the individual real
cycles already give a restriction with analytic boundaries
and the prescribed sign. Maximality and the repulsion of
periodic points are unnecessary for that construction.
We explain the passage from the more elementary complex
conclusion above as well, to separate the role of the
critical fiber from that of the geometry.

Pass to the signed endpoint coordinate, conjugating source
and target by the same real dilation. Write $F$ for this
renormalization and $U,V$ for its domains, so $I\subset U$ and
$F(I)\subset I$. The reality of the germ on the interval is
automatic. The symmetry of the \emph{domains} deserves a
separate argument. We give it in a form that does not depend
on how the domains were constructed.

\begin{lemma}[The disk model of a unicritical renormalization]\label{tr:powermodel}
\lean{mapping/Universality/DiskPower,mapping/Applications/ReturnCoordinates}
Let $F:U\to V$ be proper between bounded simply connected\index[subject]{polynomial-like map!disk model}
domains, with one critical point at zero of local degree $d$
and $F^{-1}(F(0))=\{0\}$. In disk coordinates sending the
marked points to zero it has the form $w\mapsto \gamma w^d$
for some $|\gamma|=1$. If $V_0\subset V$ is a simply connected
domain containing $F(0)$, its full inverse image in $U$ is
a simply connected domain.
\end{lemma}
\begin{proof}
Choose Riemann maps $\chi,\eta$ of $U,V$ onto $\DD$ sending
$0,F(0)$ respectively to zero. Divide
$\eta\circ F\circ\chi^{-1}$ by $w^d$, removing the singularity
at zero. The quotient is holomorphic and never vanishes.
Properness implies that the modulus of the numerator tends
uniformly to one as $|w|\to1$. Otherwise the inverse image of
a smaller closed disk would fail to be compact. The denominator
has the same limiting modulus. Apply the maximum principle on
concentric disks to the quotient and its reciprocal. Its
modulus is everywhere one, so it is constant.

Absorb the rotation into $\eta$. Let $\xi$ be a Riemann map
of $\DD$ onto $\eta(V_0)$ taking zero to zero. The function
$\xi(w)/w$, with value $\xi'(0)$ at zero, has no zero.
Choose a holomorphic $d$th root $h$ of it. Then
\[
             \omega(z)=z h(z^d),\qquad
             \omega(z)^d=\xi(z^d).
\]
The image of $\omega$ is exactly the required inverse image
in the $\chi$ coordinate. Every root occurs since $\omega$
commutes with multiplication by any $d$th root of unity.
If $\omega(z)=\omega(z')$, injectivity of $\xi$ gives
$z^d=(z')^d$ and cancellation of $h(z^d)$ gives $z=z'$.
This proves the assertion. A holomorphic function without zeros
on a simply connected domain has a holomorphic root of any order with
a prescribed initial value. For a proof from a primitive of the
logarithmic derivative see the lemma on a prescribed root in
\cite{LeanGuide}.
\end{proof}

We will use the following continuation principle twice.
Its hypothesis concerns the inverse image of a compact set
under just one of the two maps.

\begin{lemma}[Two representatives of a germ]\label{tr:propergerm}
\lean{mapping/Universality/ProperGerm}
Let $U,W,V$ be open subsets of the plane, with $U$ connected.
Suppose $F:U\to V$ and $G:W\to V$ are holomorphic,
$G$ is proper, and the maps agree near a point
$a\in U\cap W$. Then $U\subset W$ and $G|_U=F$.
\end{lemma}
\begin{proof}
Let $C$ be the component of $U\cap W$ containing $a$.
It is open, and the identity theorem gives equality on $C$.
Take $z\in U\cap\overline C$ and a closed disk about $F(z)$
of positive radius contained in $V$. Near $z$ the image
under $F$ lies in this disk. All the points of $C$
sufficiently close to $z$ therefore lie in its inverse image
under $G$. The latter set is compact in the plane, by
properness. It contains $z$, so $z\in W$. The set
$C\cup\{z\}$ is connected and contained in $U\cap W$.
Thus $z\in C$. This proves that $C$ is relatively closed
in $U$. Since $U$ is connected we get $C=U$, as desired.
\end{proof}

\begin{lemma}[Recovering real symmetry]\label{tr:realdomains}
\lean{mapping/Universality/ProperGerm,mapping/Applications/NormalizedReturns}
Under the conclusions of Theorem~\ref{tr:complex} in the new\index[subject]{real symmetry}
coordinate there is a restriction to conjugation-invariant
domains $U_0,V_0$ with $I\subset U_0$, $\overline{U_0}\subset
V_0$, the same degree and the same critical fiber. On $U_0$
the map commutes with complex conjugation.
\end{lemma}
\begin{proof}
Write $V^*=\{\bar z:z\in V\}$, and define $V_0$ to be the
component of $V\cap V^*$ containing $I$. It is invariant
under conjugation. It is simply connected. For example, the
interior of any Jordan curve in this component lies in each
of $V,V^*$ by simple connectedness. The interior together
with the curve is connected, hence lies in this component.
This is the Jordan curve criterion for simple connectedness
of a plane domain.

Put $U_0=U\cap F^{-1}(V_0)$. Lemma~\ref{tr:powermodel} gives
a single simply connected domain. It contains $I$ and the
restricted map is proper by the compact inverse image
criterion. The reflected map $F^*(z)=\overline{F(\bar z)}$
is likewise proper from $U_0^*$ to $V_0$, since both
reflections take compact sets to compact sets. It agrees
with $F$ on $I$, hence in a neighborhood of zero by the
identity theorem. Lemma~\ref{tr:propergerm} gives
$U_0\subset U_0^*$ and equality of the maps throughout
$U_0$. Reflecting the inclusion gives $U_0=U_0^*$.

Finally $\overline{U_0}\subset\overline U\subset V$ and by
symmetry $\overline{U_0}\subset V^*$. This closure is
connected and meets $I$, so it lies in $V_0$. No fiber over
the new target was cut. This verifies both compact containment
and the degree assertion.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=.97cm,y=.97cm]
\begin{scope}[shift={(3.25,0)}]
  \begin{scope}
    \clip (0,.54) circle (2.33);
    \fill[haze] (0,-.54) circle (2.33);
  \end{scope}
  \draw[axisline] (-2.95,0)--(2.95,0);
  \draw[sea,line width=1pt] (0,.54) circle (2.33);
  \draw[orchid,dashed,line width=1pt] (0,-.54) circle (2.33);
  \node[sea] at (0,2.31){$V$};
  \node[orchid] at (0,-2.34){$V^*$};
  \node[boxlabel] at (0,.99){$V_0$};
  \draw[second] (-1.32,0)--(1.32,0);
  \node[hot] at (-1.32,0){};\node[hot] at (1.32,0){};
  \node[copper,below] at (0,-.05){$I$};
  \node[txt] at (0,-3.35){Take the component containing $I$};
\end{scope}
\begin{scope}[shift={(10.91,0)}]
  \fill[haze] (0,0) ellipse (2.9 and 1.99);
  \draw[sea,thick] (0,0) ellipse (2.9 and 1.99);
  \draw[axisline] (-3.25,0)--(3.25,0);
  \fill[paper] (0,0) ellipse (2 and 1.14);
  \draw[orchid,dashed,thick] (0,0) ellipse (2 and 1.14);
  \draw[copper,line width=1.2pt] (-1.32,0)--(1.32,0);
  \node[hot] at (-1.32,0){};\node[hot] at (1.32,0){};
  \node[copper,below] at (0,-.05){$I$};
  \node[orchid] at (0,.59){$U_0=U_0^*$};
  \node[sea] at (0,-1.6){$V_0$};
  \draw[move] (1.05,.64) to[bend left=50] (1.8,1.36);
  \node[copper] at (1.06,1.22){$F$};
  \node[txt] at (0,-3.35){Properness recovers the reflected source};
\end{scope}
\end{tikzpicture}
\caption[A symmetric restriction of a proper renormalization]{The shaded
overlap on the left is the new target. On the right the two
restrictions agree first near the real interval. Compact inverse
images prevent their common domain from ending inside either
source. The domains are schematic.}
\label{fig:symrestrict}
\end{bookfigure}

Rename the symmetric domains $U,V$.

In the rest of this chapter $I\subset U$, $F(I)\subset I$,
$F(0)\in(-1,0)$, $F(\pm1)=1$ and
$F(z)=\phi_F(z^d)$ near zero with $\phi_F'(0)>0$. The
critical orbit stays in $I$. The filled set is the set of
points that never leave $U$ under forward iteration. In
particular it contains $I$.

\begin{lemma}[Geometric rotations]\label{tr:deck}
\lean{mapping/Applications/AnalyticCollars}
Under these hypotheses one can choose $U,V$ with analytic
Jordan boundaries, $F$ regular across $\p U$, and
\[
                  \zeta U=U,\qquad F(\zeta z)=F(z)
                         \quad(z\in U).
\]
\end{lemma}
\begin{proof}
Take the maps $\chi,\eta$ in Lemma~\ref{tr:powermodel}
with positive derivatives at the marked points. Their
conjugate reflections have the same normalization, so they
are real symmetric by uniqueness. The coefficient of $z^d$
in the disk model is positive since $\phi_F'(0)>0$, and
has modulus one. Hence $\gamma=1$.

There is a direct way to see the rotations in the original
coordinate. The map $G(z)=F(\zeta z)$ on $\zeta^{-1}U$
is proper over $V$. Near zero the formula
$F(z)=\phi_F(z^d)$ gives $G(z)=F(z)$. Apply
Lemma~\ref{tr:propergerm} to get $\zeta U\subset U$ and
$F(\zeta z)=F(z)$ there. Use the inverse rotation for
the opposite inclusion. In disk coordinates the same
rotation is $w\mapsto\zeta w$. Indeed
$\chi(\zeta z)/\zeta$ has the same normalization as
$\chi(z)$. This also verifies the symmetry of the
smaller source in the next step.

Take $r_0<1$ so close to one that $\overline U$ is inside
$\eta^{-1}(r_0\DD)$. Replace $V$ by this smaller disk and $U$
by $\chi^{-1}(r_0^{1/d}\DD)$. The new source is the entire
preimage of the new range, is still rotationally invariant,
and contains $I$ because $F(I)\subset I$. The new boundaries
are analytic and the old domain supplies a collar of the
new source on which $F$ is regular. We keep the same names
for the smaller disks.
\end{proof}

\section{Quasiconformal maps and the Beltrami equation}\index[subject]{quasiconformal map}\index[subject]{Beltrami equation}
For an orientation preserving quasiconformal map $h$ in a
complex coordinate, write $h_z=\p h$ and $h_{\bar z}=\db h$
for its weak complex derivatives. Here quasiconformal means
a homeomorphism in $W^{1,2}_{\rm loc}$ with
$|h_{\bar z}|\le k|h_z|$ almost everywhere for some $k<1$.
The quotient $\mu_h=h_{\bar z}/h_z$ is its Beltrami coefficient,
specified up to changes on null sets. The dilatation bound
is $(1+k)/(1-k)$. We also use continuous open discrete maps
with this derivative inequality, called quasiregular. The
following are the foundational results from plane mapping
theory used in this construction.

\begin{theorem}[Normalized Beltrami equation and compactness]\label{tr:mrmt}
\lean{mapping/SphericalTheorem,mapping/Universality/SphereMapping,mapping/Universality/SphericalCharts,mapping/Universality/NormalizedPairs,mapping/Universality/SphericalLimit,mapping/Universality/EssentialCoefficient,mapping/Universality/LocalBeltrami}
A measurable coefficient $\mu$ on the sphere with
$\norm\mu_\infty<1$ has a unique quasiconformal solution
$h_{\bar z}=\mu h_z$ fixing $0,1,\infty$. For a common
bound $\norm\mu_\infty\le k<1$ the normalized homeomorphisms
and their inverses form a compact family for uniform spherical
convergence, allowing all such coefficients. As the norm
bound tends to zero the homeomorphisms tend uniformly to
the identity. A quasiregular map with zero coefficient
almost everywhere is holomorphic in local charts.
\end{theorem}

We use the measurable Riemann mapping theorem in the normalized
form of Ahlfors and Bers \cite{AB}, and the compactness, chain
rule, null-set and removability properties in
\cite{AhlforsQC,LV}. For the limit at zero one can argue as
follows. Every subsequence has a further normalized limit.
The compactness theorem with each fixed upper bound on the
dilatation greater than one forces the limit to have dilatation
one. It is conformal and fixes three points. Thus every such
limit is the identity. The statement about zero coefficient
is also the distributional Cauchy--Riemann lemma. Convolve on
smaller disks with a smooth approximate identity, use the
ordinary Cauchy--Riemann equations for the convolutions and
then local uniform convergence by continuity.

For later use we spell out two formulas from the chain rule.
On a regular branch of a holomorphic $F$ the pullback of a
coefficient is
\begin{equation}\label{tr:pull}
        (F^*\mu)(z)=\mu(F(z))\frac{\overline{F'(z)}}{F'(z)}.
\end{equation}
This follows by differentiating $h\circ F$ with $\mu_h=\mu$.
In particular this pullback is linear and preserves the
pointwise modulus at the corresponding arguments. If $k_1,k_2$
are quasiconformal homeomorphisms, then almost everywhere
\begin{equation}\label{tr:transition}
 \left|\mu_{k_2\circ k_1^{-1}}(k_1(z))\right|
     =\frac{|\mu_{k_2}(z)-\mu_{k_1}(z)|}
            {|1-\overline{\mu_{k_1}(z)}\mu_{k_2}(z)|}.
\end{equation}
To see the cancellation put $A=k_2\circ k_1^{-1}$. In
$k_2=A\circ k_1$ the quotient of the two derivatives is
$(\mu_{k_1}+w)/(1+\overline{\mu_{k_1}}w)$ with
$w=(\mu_A\circ k_1)\overline{(k_1)_z}/(k_1)_z$.
Solve for $w$ and take moduli. Quasiconformal maps and their
inverses preserve null sets, so we may take essential suprema
after this substitution. These formulas also show that two
local coordinates with the same coefficient have a conformal
transition. For a branched map apply this observation off its
isolated branch points and use continuity there.

\section{An extension with one possible visit to the distortion}
We give the construction in the straightening argument of
Douady and Hubbard \cite{DH} with the angular lift chosen to
preserve our symmetries. It is useful that the width of the
annulus where we perform the interpolation may depend on $F$.

\begin{lemma}[A symmetric exterior extension]\label{tr:surgery}
\lean{mapping/Applications/ExteriorMap,mapping/Applications/ExteriorRegular}
There is a quasiregular extension $\widetilde F$ to the sphere,\index[subject]{quasiconformal extension}
equal to $F$ on $\overline U$, real symmetric and satisfying
$\widetilde F(\zeta z)=\widetilde F(z)$. It maps the exterior of
$U$ to the exterior of $V$, is holomorphic outside a closed collar
of $\p U$ contained in $V$, and has local degree $d$ at infinity.
Each orbit visits the region of nonzero dilatation at most once.
\end{lemma}
\begin{proof}
Use exterior conformal coordinates $\Phi_U,\Phi_V$ from the
exteriors of the two disks onto $\{|w|>1\}$, fixing infinity
with positive leading coefficient. We regard infinity as part
of each exterior. These are Riemann maps after inversion.
They extend conformally through their analytic boundaries
by Jordan boundary correspondence and Schwarz reflection
\cite[Chapter~1]{Pom}. Reflection across an analytic arc is
obtained by straightening the arc in a local conformal coordinate.
Uniqueness gives real symmetry, and
$\Phi_U(\zeta z)=\zeta\Phi_U(z)$ since
$\zeta^{-1}\Phi_U(\zeta z)$ has the same normalization.

In these coordinates the prescribed boundary map has an angular
lift $\gamma:\R\to\R$ given by
\[
 \Phi_V\big(F(\Phi_U^{-1}(e^{\ii\theta}))\big)
          =e^{\ii\gamma(\theta)},\qquad \gamma(0)=0 .
\]
Indeed the positive real boundary point maps to the positive
real boundary point. The symmetric disks meet the real axis
in intervals, as follows in the real Riemann coordinates of
Lemma~\ref{tr:deck}, and $F$ is increasing to the right of
zero up to that endpoint. The circle map is a regular covering
of degree $d$ with positive orientation. Hence $\gamma'>0$,
$\gamma(\theta+2\pi)=\gamma(\theta)+2\pi d$ and real symmetry
gives oddness. By the rotation symmetry its increment under
$\theta\mapsto\theta+2\pi/d$ is a constant integral multiple
of $2\pi$. Repeating $d$ times shows that the multiple is one.

Choose $R_*>1$ so near one that the closed exterior collar
$1\le|\Phi_U(z)|\le R_*$ lies in $V$. Choose a smooth
$0\le\lambda\le1$ equal to zero near $1$ and one near and
beyond $R_*$. For $r\ge1$ set
\begin{equation}\label{tr:extension}
 \begin{split}
  \Gamma(r,\theta)&=(1-\lambda(r))\gamma(\theta)
                                  +\lambda(r)d\theta,\\
  \widetilde F(\Phi_U^{-1}(r e^{\ii\theta}))
           &=\Phi_V^{-1}\!\left(r^d e^{\ii\Gamma(r,\theta)}\right).
 \end{split}
\end{equation}
This agrees with the old map at the boundary. Oddness of the
lift and its increment under $2\pi/d$ give both symmetries.
In logarithmic polar coordinates the diagonal derivatives are
$d$ and $(1-\lambda)\gamma'+\lambda d$. They have positive
lower bounds. The off-diagonal derivative is bounded on the
collar because $\gamma(\theta)-d\theta$ is periodic. Thus the
ratio of largest to smallest stretch is bounded. Away from
the collar both pieces are holomorphic. Across the seam the
pieces agree and have bounded first derivatives on their
sides. The weak derivative is given by the two classical
derivatives almost everywhere, by integration by parts with
the matching boundary terms cancelling. Each regular boundary
arc maps locally homeomorphically across the seam since its
two sides go to opposite sides of the image arc. This proves
quasiregularity. At infinity the formula is a power between
conformal charts. The whole exterior goes to the exterior of
$V$, which is itself contained in the exterior of $U$ and
misses the collar. The assertion about visits follows.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(3.03,0)}]
 \draw[ink,line width=.7pt,fill=haze] (0,0) circle[radius=2.72];
 \draw[copper,fill=apricot!42,domain=0:360,samples=174,smooth,variable=\t]
   plot ({(2.08+.15*cos(4*\t))*cos(\t)},{(2.08+.15*cos(4*\t))*sin(\t)})--cycle;
 \draw[sea,fill=white,domain=0:360,samples=174,smooth,variable=\t]
   plot ({(1.64+.13*cos(4*\t))*cos(\t)},{(1.64+.13*cos(4*\t))*sin(\t)})--cycle;
 \foreach \a in {0,45,...,315}{
    \draw[slate!58] (\a:{1.64+.13*cos(4*\a)})--(\a:{2.08+.15*cos(4*\a)});}
 \draw[primary] (-1.27,0)--(1.27,0);
 \node[dot] at (0,0){};\node[below] at (0,-.02){$0$};
 \node[above] at (0,.15){$I$};
 \node[boxlabel] at (0,1.08){$U$};
 \node at (0,2.48){$V$};
 \draw[move] (2.12,-2.45)--(1.23,-1.35);
 \node[txt,anchor=west] at (1.85,-2.65){Collar};
\end{scope}
\begin{scope}[shift={(10.96,0)}]
 \fill[apricot!42] (0,0) circle[radius=2.73];
 \draw[copper] (0,0) circle[radius=2.73];
 \draw[sea,fill=white] (0,0) circle[radius=1.56];
 \foreach \x in {0,15,...,345}{
    \pgfmathsetmacro{\xother}{\x+10*sin(3*\x)}
    \draw[slate!65] (\x:2.73) to[out={\x+180},in=\xother] (\xother:1.56);}
 \draw[axisline,->] (0,0)--(1.55,0);
 \node[txt,above] at (.69,.12){$1$};
 \node[dot] at (0,0){};
 \node[below] at (0,0){$\Phi_V$};
 \node[txt] at (0,-3.11){Circular coordinates on the image};
\end{scope}
\draw[move,line width=1pt] (6.08,.08)--(7.86,.08);
\node[above] at (6.97,.11){$\widetilde F$};
\node[txt] at (2.97,-3.11){Support of the interpolation};
\end{tikzpicture}
\caption[Extending through a collar]{In the source the colored
collar lies between $\p U$ and $\p V$. The interpolation maps
it outside $V$ and matches a power in the exterior charts.
The drawing of the angular interpolation shows one sheet of the
covering, with a small degree used for visibility.}
\label{fig:surgery}
\end{bookfigure}

\begin{lemma}[Invariant Beltrami coefficient]\label{tr:invariant}
\lean{mapping/Applications/InvariantExterior}
There is a compactly supported coefficient $\mu$ with\index[subject]{Beltrami coefficient!invariant}
$\norm\mu_\infty=k<1$ such that $\widetilde F^*\mu=\mu$
almost everywhere. It vanishes on the filled set, is real
symmetric and is invariant as a Beltrami coefficient under
multiplication by $\zeta$.
\end{lemma}
\begin{proof}
Use the standard complex structure outside $V$, represented
by coefficient zero. On the exterior of $U$ pull that structure
back once by $\widetilde F$, giving $\mu_{\widetilde F}$.
The definitions coincide outside $V$ since the map is holomorphic
there. At a point which first exits $U$ after $n\ge1$ iterates,
pull this coefficient back by the holomorphic map $F^n$.
At points which never exit use zero. The pieces are measurable.
Boundaries and critical preimages form a null exceptional set.
Equation~\eqref{tr:pull} shows that the essential norm is no
larger than that on the collar, strictly less than one. The
definition gives invariance by separating off the first
pullback. On the filled set this also holds since $F$ is
holomorphic there.

For conjugation use the symmetry of the extension and the
pullback to see that $\mu(\bar z)=\overline{\mu(z)}$ almost
everywhere. For the rotation $L_\zeta(z)=\zeta z$ use
\[
      L_\zeta^*\mu=L_\zeta^*\widetilde F^*\mu
                  =(\widetilde F\circ L_\zeta)^*\mu
                  =\widetilde F^*\mu=\mu .
\]
This is invariance of the field, which in coordinates reads
$\mu(\zeta z)\overline\zeta/\zeta=\mu(z)$.
\end{proof}

\section{The intermediate maps}
\begin{proposition}[A path in the coordinate of the diffeomorphic part]\label{tr:path}
\lean{mapping/Applications/MovingRepulsion,mapping/Universality/ConjugateAttraction,mapping/Universality/ConjugateRepulsion,mapping/Universality/RealConjugateCycles,mapping/Universality/MarkedConjugacy,mapping/Applications/AnalyticMotion}
For $0\le t\le1$, let $\mathfrak h_t$ be the normalized solution with
coefficient $t\mu$. Then $\mathfrak h_t$ is real, strictly increasing
on the real axis, odd and commutes with $L_\zeta$. On
$\mathfrak h_t(U)$ the map
\[
                        G_t=\mathfrak h_t\circ F\circ \mathfrak h_t^{-1}
\]
is holomorphic. Its restriction to $I$ is of the form
$\phi_t(x^d)$ with a real analytic increasing diffeomorphic part satisfying
$\phi_t'>0$. All $G_t$ have the original marked renormalization types
and repelling periodic orbits on $I$. At the two ends
\begin{equation}\label{tr:ends}
            G_0=F,\qquad G_1(z)=c+(1-c)z^d,\qquad -1<c<0 .
\end{equation}
\end{proposition}
\begin{proof}
Uniqueness in Theorem~\ref{tr:mrmt} gives
$\overline{\mathfrak h_t(\bar z)}=\mathfrak h_t(z)$. The real restriction is
increasing since it fixes $0$ and $1$. Invariance of $t\mu$
under the rotation implies that $\mathfrak h_t L_\zeta \mathfrak h_t^{-1}$ is a
conformal automorphism of the sphere fixing zero and infinity.
It is multiplication by some $d$th root of unity. Its order is
$d$ and its action around zero has rotation number $1/d$.
For an elementary verification, lift $\mathfrak h_t$ on the punctured
plane by the exponential to a continuous map $H$ with
$H(w+2\pi\ii)=H(w)+2\pi\ii$, using orientation preservation.
The difference $H(w+2\pi\ii/d)-H(w)$ has constant exponential
and therefore is constant. Summing it $d$ times gives
$2\pi\ii$. This proves commutation with $\zeta$. In particular
$\mathfrak h_t$ is odd since $d$ is even, and $\mathfrak h_t(I)=I$.

On $U$ the map $F$ is holomorphic. Linearity in \eqref{tr:pull}
gives $F^*(t\mu)=t\mu$ there. Hence $G_t$ is holomorphic on
$\mathfrak h_t(U)$ by the transition rule. It has local degree $d$ at
zero and is regular elsewhere there, since local topological
degree is unchanged by conjugacy. It satisfies
$G_t(\zeta z)=G_t(z)$, so its Taylor coefficients at zero
vanish unless their degrees are divisible by $d$. The
coefficient of $z^d$ is positive since zero is a minimum
on the real axis. Thus $\phi_t(w)=G_t(w^{1/d})$ for $w>0$
extends analytically with positive derivative through zero.
On $(0,1]$ it has positive derivative by the orientation
of the regular branch. We have $\phi_t(1)=1$ and
$-1<\phi_t(0)<0$.

The real conjugacy sends every full cycle to a full cycle.
It preserves symmetry of the central interval, all orders of
the labels and minimality of the periods. If a periodic point
of $F$ repels, a local inverse of its period has iterates
converging uniformly to it on a small closed complex disk.
The corresponding inverse for $G_t$ has iterates converging
uniformly on the image of that disk by conjugacy. On a smaller
round disk the Cauchy estimate makes their derivatives at the
fixed point tend to zero. These derivatives are powers of the
inverse multiplier, proving repulsion.

Finally $\mathfrak h_0=\id$ in the notation of the path. At $t=1$
invariance holds on the whole sphere for the quasiregular
extension. The global conjugate is holomorphic, with its
only pole at infinity of order $d$. It is a polynomial of
degree $d$. Local degree $d$ at zero and a fixed point at one
give \eqref{tr:ends}, with $c=\mathfrak h_1(F(0))$. The conjugacy at
this last parameter is conformal almost everywhere on the
filled set because its coefficient vanishes there.
\end{proof}

\begin{remark}[How much of straightening entered?]
The construction proves existence of a straightening in this
special case. We have made no comparison between straightenings
of different renormalizations. In particular we do not identify a
polynomial by its combinatorics. The coefficient on the collar
may have norm very close to one, since only a single path is
under consideration.
\end{remark}

\leanstep{Separate the proper disk map, the angular lift and
the measurable coefficient. The equation for the lift increment
is an equality of continuous functions with values in a discrete
set. The first exit sets form a countable measurable partition.
The equivariance proof should use the pullback law of a
Beltrami coefficient, including its rotation factor.}


\chapter{The starting condition holds at every deep level}\label{ch:parameter}
\chaptermark{The starting condition at deep levels}
\stab{
\isym{t}{t}\isymdef{t}{t'}\isym{k}{k}\isym{a n}{a_n}\isymdef{h t n}{\mathfrak h_{t,n}}\isymdef{m G t}{m(G_t)}\isym{u}{u}\isymdef{b u}{b(u)}%
$t,\ t',\ k$&Two Beltrami parameters and the essential norm of the straightening coefficient.\\
$a_n,\ \mathfrak h_{t,n}$&The signed endpoint at depth $n$ for $F$ and the normalized conjugacy in that interval.\\
$m(G_t)$&The smallest margin among the limits of deep renormalizations of $G_t$.\\
$u,\ b(u)$&The critical order being continued and the minimum margin on its entire fiber.\\
}
\index[subject]{starting condition!at every deep level}%
In this chapter we prove that the starting condition holds at every
sufficiently deep renormalization, with a uniform margin. We have a
path from a renormalization to a polynomial, and we know that the
weak form of the condition gives the strict form one step later.
One still has to choose
the right quantity to follow. A strict inequality at a given
depth persists under a sufficiently small change at that depth.
The starting condition at depths tending to infinity
need not give an inequality at the limiting parameter by this
argument alone.

The quantity in \eqref{tr:liminf} has a predecessor available
at a minimizing level. To use this observation we need a
comparison of the entire tails that does not deteriorate as
we change scale.

\section{Normalization at each renormalization}
Let $F,G_t,\mathfrak h_t$ be as in Proposition~\ref{tr:path}.
We use the signed depth-$n$ endpoint $a_n$ for $F$ in the
original coordinates. Its image $\mathfrak h_t(a_n)$ is the
corresponding endpoint for $G_t$ by preservation of the marks.
Thus
\begin{equation}\label{tr:scaled}
  \mathfrak h_{t,n}(z)=
                \frac{\mathfrak h_t(a_n z)}{\mathfrak h_t(a_n)},
 \qquad
 R^nG_t=\mathfrak h_{t,n}\circ R^nF\circ\mathfrak h_{t,n}^{-1}
                                      \quad\text{on }I .
\end{equation}
Oddness matters here if the signed endpoint is negative.
The normalized conjugacies are plane homeomorphisms fixing
$0,1,\infty$, increasing and odd on the real line.

\begin{lemma}[One estimate at all depths]\label{tr:uniformqc}
\lean{mapping/Universality/Transition,mapping/Universality/SolutionArc}
For $A_n=\mathfrak h_{t',n}\circ\mathfrak h_{t,n}^{-1}$ and
$k=\norm{\mu}_\infty<1$,
\begin{equation}\label{tr:qcbound}
       \norm{\mu_{A_n}}_\infty
              \le \frac{k|t'-t|}{1-k^2}\qquad(n\ge0).
\end{equation}
Consequently $\sup_n\norm{A_n-\id}_{C^0(I)}$ tends to zero
as $|t'-t|\to0$.
\end{lemma}
\begin{proof}
The common input dilation $z\mapsto a_n z$ cancels. The two
remaining dilations before and after the transition are
conformal, so they do not change the essential norm of the
coefficient. In \eqref{tr:transition} the modulus of the
coefficient of the unscaled transition at $\mathfrak h_t(z)$
is
\[
                 \frac{|t'-t|\,|\mu(z)|}
                           {1-tt'|\mu(z)|^2}.
\]
This proves \eqref{tr:qcbound}. If the second assertion
failed we could choose a sequence of pairs with difference
tending to zero and a failing depth for each pair.
Theorem~\ref{tr:mrmt} makes the corresponding normalized
transitions converge to the identity. Spherical and Euclidean
convergence agree on $I$, which all these maps preserve.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \y/\st/\label in {3.8/{F}/{a_n},1.9/{G_t}/{\mathfrak h_t(a_n)},0/{G_{t'}}/{\mathfrak h_{t'}(a_n)}}{
   \draw[axisline] (.4,\y)--(5.66,\y);
   \node[anchor=east] at (.19,\y){$\st$};
   \node[dot] at (3,\y){};
   \node[txt,below] at (3,\y-.11){$0$};
   \draw[primary] (9.17,\y)--(13.58,\y);
   \node[dot] at (11.38,\y){};
   \node[anchor=west] at (13.73,\y){$1$};
   \draw[move] (5.96,\y)--(8.82,\y) node[midway,above=3pt]{$1/\label$};}
 \draw[second] (2.48,3.8)--(3.52,3.8);
 \draw[second] (2.05,1.9)--(3.95,1.9);
 \draw[second] (2.31,0)--(3.69,0);
 \foreach \x/\xx/\y/\yy in {2.48/2.05/3.8/1.9,3.52/3.95/3.8/1.9,2.05/2.31/1.9/0,3.95/3.69/1.9/0}
  {\draw[guide,->] (\x,\y-.06)--(\xx,\yy+.06);}
 \draw[orbit] (9.53,3.61)--(9.53,2.13) node[midway,right]{$\mathfrak h_{t,n}$};
 \draw[orbit] (9.53,1.73)--(9.53,.21) node[midway,right]{$A_n$};
 \draw[move] (12.6,3.63)--(12.6,.18) node[pos=.26,right]{$\mathfrak h_{t',n}$};
 \node[txt] at (3,4.4){Depth $n$ in each original map};
 \node[txt] at (11.38,4.4){The same interval $I$};
\end{tikzpicture}
\caption[The common input dilation cancels]{The three horizontal
arrows are signed changes of scale. On the right the bottom
transition is normalized at the same three points for every
$n$. No estimate on the ratio of lengths of the two small
intervals is needed.}\label{fig:rescaleqc}
\end{bookfigure}

\begin{proposition}[Continuity of the lower limit]\label{tr:continuity}
\lean{mapping/Universality/ReturnObservation,mapping/Universality/GraphMargin,mapping/Universality/SignedAxisReturn,mapping/Universality/RecordArc,mapping/Applications/PathLowerMargin}
The function $t\mapsto m(G_t)$ is continuous on $[0,1]$.
\end{proposition}
\begin{proof}
Let $M$ be a common upper bound on the first derivatives of
the phase maps of $\K_d$, by Theorem~\ref{real:compact}.
On the compact collection of individual levels at $d$, the
margin is uniformly continuous even when we use only the
uniform distance on phase maps. To check this take two
sequences with that distance tending to zero. Extract
convergent subsequences in the marked topology. The two
limits have identical maps. The folding map is onto $J$, hence
their diffeomorphic parts agree. The full inverses agree on the actual
range and therefore everywhere by analyticity. Thus their
margins agree, proving the assertion by compactness.

Fix $\varepsilon>0$ and choose $\eta>0$ so that distance at
most $(1+M)\eta$ between two such limit maps gives a difference
of margins less than $\varepsilon$. Choose the allowed change
in the parameter by Lemma~\ref{tr:uniformqc} so that
$\norm{A_n-\id}_{C^0(I)}\le\eta$ for every $n$. Since $A_n$
maps $I$ onto itself, $\norm{A_n^{-1}-\id}_0=\norm{A_n-\id}_0$
on $I$. Conjugacy gives
\begin{align*}
  \norm{R^nG_{t'}-R^nG_t}_{C^0(I)}
   &\le \norm{A_n-\id}_{C^0(I)}
             +\norm{(R^nG_t)'}_{C^0(I)}
                                \norm{A_n^{-1}-\id}_{C^0(I)} .
\end{align*}
For the fixed pair take depths tending to infinity which
realize $m(G_t)$. Pass to further subsequences at these
\emph{same} depths giving marked limits for both maps.
The first derivatives converge by the real compactness
theorem. Only in the limit do we bound the derivative in the
last display by $M$. The limiting maps are within
$(1+M)\eta$, so their margins differ by less than
$\varepsilon$. The second limit has margin at least $m(G_{t'})$.
Thus
\[
                 m(G_{t'})\le m(G_t)+\varepsilon.
\]
Reverse the roles to obtain the other inequality. No uniform
bound on the time to enter the compact regime as $t$ varies
has been used.
\end{proof}

\section{A Beltrami path at the even critical order}\index[subject]{straightening!Beltrami path}
\begin{proposition}[The even fiber]\label{tr:even}
\lean{mapping/UniformEntry,mapping/Applications/EvenWindow,mapping/Applications/MappingMargin}
Every level of every tower in $\K_d$ satisfies $\D>0$.
\end{proposition}
\begin{proof}
Start with any level of any tower in the fiber and choose
one deep renormalization $F$ by Theorem~\ref{tr:complex}. On the path
of Proposition~\ref{tr:path} consider
\[
           E_+=\{t\in[0,1]:m(G_t)>0\}.
\]
It is open by Proposition~\ref{tr:continuity}. At a limit of
such parameters $m(G_t)\ge0$ by the same continuity. The
zero value is impossible by Corollary~\ref{tr:eventual}.
Thus $E_+$ is also closed. For the polynomial at $t=1$,
Lemma~\ref{tr:pass} gives nonnegative margins at every renormalization.
Again $m(G_1)\ne0$, so $1\in E_+$. Connectedness gives
$0\in E_+$. Consequently all sufficiently deep renormalizations of
the original level have positive margin.

We have proved eventual positivity for \emph{each} point of
the compact fiber. A shift of any tower reads its next renormalization,
and the full inverse there is the one given by
\eqref{real:psistep}. On $\K_d$ use Lemma~\ref{tr:skip} with
$D(Y)=\D(f_0(Y))$. Its hypotheses follow from
Propositions~\ref{tr:strict} and~\ref{real:chains} and
Theorem~\ref{real:compact}. Hence the minimum over the entire
fiber is positive. Shifts allow us to read any level as the
zeroth one.
\end{proof}

\begin{remark}[A view from the past]
The last paragraph has a useful equivalent proof. If one
level had nonpositive margin, every one of its predecessors
would have strictly negative margin by
\eqref{tr:implication}. Shift the tower toward the past by
times tending to infinity and extract a product limit. At
each fixed index the limiting margin is nonpositive. This
tower contradicts eventual positivity at its zeroth level.
The limit must remain in the selected family. This is why
we used its compactness in both directions.
\end{remark}

\section{Continuation in the critical order}
Now use the whole compact fiber, including its past. For
$u\in[\ell,d]$ put
\begin{equation}\label{tr:fibermin}
                 b(u)=\min_{Y\in\K_u}\D(f_0(Y)).
\end{equation}
The minimum exists by compactness and
Proposition~\ref{real:everypast}. By Lemma~\ref{tr:skip}
we already know $b(u)\ne0$ at each parameter.

\begin{theorem}[The starting condition at deep levels]\label{tr:entry}
\lean{mapping/UniformEntry,mapping/Applications/UniformTail,mapping/Applications/EvenWindow,mapping/Universality/SmoothEntry,mapping/Universality/SmoothLengths}
For the bound $B$ and the orders in \eqref{lin:interval}\index[subject]{starting condition!at every deep level}
there is $\epsilon_*>0$ with the following properties.
Every tower level has $\D\ge2\epsilon_*$. For each initial
map with these data and $C^s$ diffeomorphic part, $s\ge3$, at every
sufficiently deep renormalization
\begin{equation}\label{tr:tail}
     \Sch\psi_n>0\ \text{on }I,\qquad
                       \D(R^nf)\ge\epsilon_* .
\end{equation}
The starting depth may depend on the initial map. The inverse
branch sign, the assertion with a witness and the negative cycle
bound then hold for all lengths simultaneously at every one
of these levels.
\end{theorem}
\begin{proof}
Let $E=\{u:b(u)>0\}$. If $E$ were not open, at some
$u\in E$ minimizers along $u_j\to u$ with $b(u_j)\le0$
would have a subsequence converging in the joint compact
family. Its limiting level would have nonpositive margin
by continuity, contradicting $b(u)>0$.

To prove closedness, let $u_j\in E$ tend to $u$. Choose
a minimizing tower $Y$ at $u$. Continue \emph{this} tower
to $u_j$ using Theorem~\ref{per:towers}. The zeroth diffeomorphic parts
and full inverses converge in $C^3$ by \eqref{per:regular}.
Their margins at $u_j$ are positive, so $b(u)\ge0$. Since
$b(u)\ne0$, we have $b(u)>0$. This is the direction of the
argument that needs persistence. Joint compactness by itself
would allow a new bad tower to occur at a limiting order.

By Proposition~\ref{tr:even} the set contains $d$.
Connectedness proves $E=[\ell,d]$, including the singleton
case. The minimum of the continuous margin over the compact
joint family is now strictly positive. Choose $2\epsilon_*$
at most this minimum.

For a single map any sequence of failures of the second
inequality in \eqref{tr:tail} at depths tending to infinity
would give a limiting tower violating the bound just proved.
The first inequality follows from Lemma~\ref{real:Sch}.
All cycles repel on the tail by Theorem~\ref{real:compact},
so the branch hypotheses of Definition~\ref{sg:assumptions}
hold. Apply Theorem~\ref{sg:th:sign},
Proposition~\ref{sg:pr:witness} and Theorem~\ref{sg:th:cycle}.
\end{proof}

\begin{remark}[A shorter proof of the open and closed assertion]\label{tr:project}
Let $p$ send a tower to its order. There is a useful way to
recognize the complement of $E$ in \emph{two} ways,
\[
 [\ell,d]\setminus E
   =p\{Y:\D(f_0(Y))\le0\}
   =p\{Y:\D(f_0(Y))<0\}.
\]
The first equality uses attainment of the minimum.
For the second, take any level with nonpositive margin.
Its predecessor has negative margin by \eqref{tr:implication}
and has the same order. The reverse inclusion is immediate.

The first image is closed by joint compactness. The second
is open by Proposition~\ref{per:finiteopen}. To verify that
proposition, group the levels as in Chapter~\ref{ch:continue}.
The grouped diffeomorphic parts and the lists of intervening marks
determine the ungrouped tower, since each intervening
renormalization is taken on its marked branch and the full inverse
is unique by analyticity. The grouping is continuous on the
compact family, and its inverse on the image is continuous
by compactness. The cyclic corrections of
Remark~\ref{per:obtain} therefore give the required openness.
By Proposition~\ref{tr:even} the two images miss $d$.
Connectedness makes them empty. This argument uses just
one predecessor at the instant when a weak inequality
might be an equality.
\end{remark}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
  \draw[axisline,->] (0,0)--(6.2,0);
  \draw[axisline,->] (.45,-.72)--(.45,3.05);
  \fill[copper!12] (.47,-.14) rectangle (5.77,.14);
  \draw[guide] (5.77,0)--(5.77,2.41);
  \draw[primary] (.45,1.14) to[out=25,in=175] (2.2,1.22) to[out=-5,in=180] (3.75,.68) to[out=0,in=220] (5.77,2.41);
  \node[dot] at (.45,1.14){};\node[hot] at (5.77,2.41){};
  \node[anchor=west] at (.72,2.4){$m(G_t)$};
  \node[below] at (.45,-.19){$0$};\node[below] at (5.77,-.2){$1$};
  \node[right] at (6.12,0){$t$};
  \node[txt] at (3.13,-1.03){One renormalization and its polynomial};
\end{scope}
\begin{scope}[shift={(7.27,0)}]
  \draw[axisline,->] (0,0)--(6.2,0);
  \draw[axisline,->] (.45,-.72)--(.45,3.05);
  \fill[copper!12] (.47,-.14) rectangle (5.77,.14);
  \draw[guide] (5.77,0)--(5.77,2.3);
  \foreach \i in {1,...,4}{
    \draw[sea!35!white,line width=.9pt,domain=.45:5.77,samples=112]
      plot(\x,{1.65+.43*sin((\x*54+\i*83))+.105*\i});}
  \draw[primary,domain=.45:5.77,samples=190]
      plot(\x,{min(min(1.755+.43*sin(\x*54+83),1.86+.43*sin(\x*54+166)),min(1.965+.43*sin(\x*54+249),2.07+.43*sin(\x*54+332)))});
  \node[anchor=west] at (.69,2.78){$b(u)$};
  \node[below] at (.45,-.19){$\ell$};\node[below] at (5.77,-.19){$d$};
  \node[right] at (6.12,0){$u$};
  \node[txt] at (3.13,-1.03){The minimum over the fiber};
\end{scope}
\end{tikzpicture}
\caption[Two observables for two parameter intervals]{Schematic
graphs, with the zero line highlighted. On the left take
limits of deeper and deeper renormalizations. On the right minimize
over all towers, whose separate continuations are indicated by
the thin curves. The argument excluding zero is the same.}
\label{fig:minima}
\end{bookfigure}

\begin{remark}[No rigidity input at the even order]
The polynomial at the end of one Beltrami path may have been
chosen without knowing anything about the polynomial at the
end of another one. Even the existence of a unique tower of
given types at $d$ has not been used. The transport
\eqref{per:transport} is applied to a minimizing tower, with
no prior choice of a representative for each symbolic list.
\end{remark}

\leanstep{The first use of connectedness needs continuity of
$m$. The second can use just a closed total space over a
compact interval together with local lifts of individual
points of the fibers. For the actual construction one can
also pull every minimum back by the homeomorphism
$\transp_{u,\ell}$ and minimize functions on a single compact
space. Both arguments must quantify over the entire fiber.}


\roadstage{part:cross}{Transversality to the topological classes}{
\stab{
\isym{phi}{\phi}\isym{V}{V}\isym{w}{w}\isymdef{A w}{\A w}%
$\phi,\ V$&A diffeomorphic part and its variation, both in the coordinates of $J$, with $V(1)=0$.\\
$w,\ \A w$&The slope $-(V/\phi')'$ and the corresponding slope after a renormalization.\\
}
Raise a diffeomorphic part in a direction of strictly positive slope.
We would like to see its critical point cross a prescribed
itinerary. To do so we will follow a finite list of renormalizations
until its last critical value reaches an endpoint.

There is a difficulty even when we start on the tower itself.
As we move the diffeomorphic part, the last renormalization may have an attractor.
We first locate every use of repulsion in the sign argument.
We can then estimate the variation up to the last mark and
use the estimate on a full interval of parameters.}{
\routegraph{Outside the last interval}{The finite list retains enough repelling cycles for the sign proof.}
{Cut the sum at a height}{A signed sum of inverse derivatives has a positive lower bound. The change of scale contributes an integral of positive slopes.}
{The two sides}{A line near the transverse direction reaches both sides. A second intersection with the class is impossible.}}


\chapter{The sign of inverse branches when the last renormalization has an attractor}\label{ch:exterior}
\chaptermark{A last renormalization with an attractor}
\stab{
\isym{S}{S}\isymdef{b}{b_*}\isym{p}{p}\isymdef{phi end}{\phi_{\rm end}}\isym{W}{W}\isym{y}{y}\isym{H W}{H_W}\isym{A}{A}\isymdef{g A}{g_A}\isym{beta}{\beta}%
$S,\ b_*,\ p$&The map in the coordinates of the diffeomorphic part, the last restrictive endpoint in these coordinates and the period of the whole list.\\
$\phi_{\rm end}$&The last renormalized diffeomorphic part. Its critical value may be zero.\\
$W,\ y,\ H_W$&An inverse itinerary, its terminal height and its normalized curvature.\\
$A,\ g_A,\ \beta$&A positive prefix used in the comparison, its inverse and the partner of a periodic minimum.\\
}
\index[subject]{sign of inverse branches!with an attractor at the last level}%
In this chapter we extend the sign of inverse branches to parameters
at which the last renormalization has an attracting cycle. Consider
an interval of parameters on which the first $n$
marked renormalizations exist. A nearby parameter may have only these
renormalizations. In particular an attracting cycle in the last
restrictive interval is quite compatible with every preceding
marked endpoint being repelling. If we were to invoke the sign
theorem for \emph{all} cycles at these parameters, we would
have no justification for its repulsion hypothesis.

We call the \dfn[height of a point]{height} of a point its coordinate in $J$.
In the arguments that use units of a particular height, every
comparison with $b_*$ below is made after returning to the
original units.

\begin{theorem}[The exterior sign]\label{ext:sign}
\lean{mapping/Universality/ExteriorMark,mapping/Universality/CutoffTests,mapping/Applications/GeneralizedSign,mapping/vendor/EntropyRealPowers/SignStep}
Keep Definition~\ref{sg:assumptions} except for the repulsion\index[subject]{sign of inverse branches!exterior sign}
condition \eqref{sg:eq:repel}. Suppose that for some
$0<b_*<1$ and integer $p\ge2$ we have
\begin{equation}\label{ext:mark}
 \begin{gathered}
 S^j([0,b_*])\subset[b_*,1]\quad(0<j<p),\qquad
 S^p(b_*)=b_*,\\
 S^p(b_*t)=b_*|\phi_{\rm end}(t)|^\ell,\qquad 0\le t\le1,\\
 \phi_{\rm end}'>0,\qquad\phi_{\rm end}(1)=1,\qquad
                         -1<\phi_{\rm end}(0)\le0.
 \end{gathered}
\end{equation}
Assume every cycle with minimum at least $b_*$ is repelling.
The conclusions of Theorem~\ref{sg:th:sign} and
Proposition~\ref{sg:pr:witness} hold for terminal heights
$y\ge b_*$. Theorem~\ref{sg:th:cycle} holds for cycles with
minimum at least $b_*$. The witness itself may end below $b_*$.
\end{theorem}

\section{Two tests against the diagonal}
Most of the sign argument moves the height up. There are two
places where a comparison with the diagonal moves it down.
We handle these first.

\begin{lemma}[The prefix below the diagonal]\label{ext:below}
\lean{mapping/Universality/ExteriorBarrier,mapping/vendor/EntropyRealPowers/Meeting}
Under \eqref{ext:mark} and exterior repulsion, suppose an
increasing inverse $g_A$ is defined for $0<y\le t_*$,
$t_*\ge b_*$, with $G_A(0)<0$ and all intermediate
positions strictly above $b_*$ for $0<y<t_*$. Assume also
$g_A(t_*)<t_*$. Then $g_A(y)<y$ throughout that range.
\end{lemma}
\begin{proof}
Take the first zero of $g_A(y)-y$ coming from zero if there
is one. At $y\ge b_*$ the inverse multiplier is less than
one by repulsion, precluding a first zero approached from
below. If $y<b_*$ the segment from $y$ back to $y$ must
have length exactly $p$. A shorter one cannot end below
$b_*$ by the first line of \eqref{ext:mark}. A longer one
would already visit $[0,b_*]$ at time $p$. Since the inverse
increases from a negative value there is $0<v<y$ with
$g_A(v)=0$. The increasing regular branch gives
$S^p(0)=v>0$ and $(S^p)'(0)>0$. The formula in
\eqref{ext:mark} gives either a negative derivative if
$\phi_{\rm end}(0)<0$, or value zero if $\phi_{\rm end}(0)=0$.
Both are impossible.
\end{proof}

\begin{lemma}[Separation above the cutoff]\label{ext:separate}
\lean{mapping/Applications/IntervalInduction,mapping/vendor/EntropyRealPowers/LastOppositeReach}
In Lemma~\ref{sg:le:separate}, for the conclusion with
$t>\beta\ge b_*$ it suffices to assume repulsion for cycles
of minimum at least $b_*$.
\end{lemma}
\begin{proof}
For the shortest positive collection of turns at $t$, the
increasing ordinary inverse lies above the diagonal just
below $t$. Follow it as far as $\beta$. At an intersection
in $[\beta,t)$ its intermediate positions are at least
$\beta$. For a single turn they stay above $t$ by continuation
below the minimum. For two turns of a negative cycle the
intervening point lies between $t$ and its partner, by
Lemma~\ref{sg:le:partner}, and the remaining intermediate
points are at least $t$. At a last intersection before $t$
the derivative would be at least one. This contradicts
exterior repulsion. Consequently $G_E(\beta^\alpha)>\beta$.
As the signed argument decreases to $-\beta^\alpha$, the
initial point cannot cross $\beta$ while the terminal value
is below $\beta$ since the orbit of $\beta$ never drops
below it. Thus $G_E(-\beta^\alpha)\ge\beta$. Every additional
copy of the increasing inverse preserves $[\beta,t)$.
Strict monotonicity gives the separation even when the
positive terminal argument is below $\beta^\alpha$.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
  \fill[copper!8] (.6,.5) rectangle (3,4.22);
  \draw[axisline,->] (.6,.5)--(6.25,.5);
  \draw[axisline,->] (.6,-.23)--(.6,4.36);
  \draw[guide] (3,.15)--(3,4.3);
  \draw[guide] (.6,.5)--(5.58,4.15);
  \draw[primary] (.6,-.05) to[out=55,in=209] (5.48,2.75);
  \node[txt] at (4.52,3.98){Diagonal};
  \node[sea,above] at (4.8,2.45){$g_A$};
  \node[below] at (3,.41){$b_*$};
  \node[txt] at (3.12,-.64){Below the cutoff use the return at zero};
\end{scope}
\begin{scope}[shift={(7.28,0)}]
  \fill[haze] (2.8,.5) rectangle (5.53,4.21);
  \draw[axisline,->] (.6,.5)--(6.25,.5);
  \draw[axisline,->] (.6,-.23)--(.6,4.36);
  \draw[guide] (.6,.5)--(5.54,4.2);
  \draw[guide] (2.8,.5)--(2.8,4.2);
  \draw[primary] (2.8,2.98) to[out=35,in=196] (5.53,4.198);
  \node[dot] at (5.53,4.198){};
  \draw[move] (5.17,1.15)--(3.12,1.15);
  \node[sea] at (3.35,3.86){$g_E$};
  \node[below] at (2.8,.41){$\beta$};\node[below] at (5.53,.41){$t$};
  \node[txt] at (3.27,-.64){Stop at the lower periodic minimum};
\end{scope}
\end{tikzpicture}
\caption[The two diagonal arguments]{On the left an increasing
branch from a negative value stays below the diagonal. A first
intersection in the shaded interval would force an increasing
return at zero. On the right only the part above $\beta$ is needed
for the positive turns fixing $t$.}\label{fig:exterior}
\end{bookfigure}

\section{Where the induction calls on a shorter segment}
\begin{proof}[Proof of Theorem~\ref{ext:sign}]
Run the induction of Chapter~\ref{sg:sec:induction} with
assertion (i) restricted to terminal points at least $b_*$
and assertion (ii) to minima at least $b_*$. The decreasing
fixed point is at least $b_*$ since $S([0,b_*])\subset[b_*,1]$.
Thus both starting estimates are still Lemma~\ref{sg:base}.
There is no positive landing in one step at a height at
least $b_*$. Otherwise, on the increasing branch one would
have $S(t)>t$ at the landing height $t$ and there would be
a nonrepelling fixed point between it and $1$ by the argument
of Lemma~\ref{sg:landingone}.

We detail the remaining checks because the last sign of a
witness can take its terminal value below the cutoff.
\begin{enumerate}
\item The first meeting in Lemma~\ref{sg:le:meeting} is
strictly above the terminal height. Any diagonal equality
tested in raising that height has all its intermediate points
at least as high as the terminal value. Thus the required
repulsion concerns an exterior cycle. The no-crossing observation
after that lemma only uses forward invariance of the orbit
above its minimum.
\item For Proposition~\ref{sg:pr:allcomparison}, the partner
of a negative cycle is strictly above its minimum. In
Lemma~\ref{sg:le:entry} the sign at entry is used at that
partner or at heights tending to the partner from below.
These heights can all be taken above $b_*$. The subsequent
visits in Chapter~\ref{sg:sec:partner} use the chain rule and
the tangent estimates. The space for a landing and the three
multiplier ranges in Chapters~\ref{sg:sec:space}
and~\ref{sg:sec:extended} introduce no new lower cycle.
\item When testing a negative cycle itself, its first meeting
is strictly above its minimum. In Chapters~\ref{sg:sec:positive}--%
\ref{sg:sec:first} the sign is used on the cycle at that
meeting, on a prefix there or on its realization ending
above the meeting. Moving a lower bound down to the original
height uses \eqref{sg:eq:dec} or Lemma~\ref{sg:le:transfer},
which depend only on the Schwarzian inequality.
\item The successive minima of \eqref{sg:eq:chain} exceed
the preceding partners. Even the first one is the meeting
height of the initial cycle, strictly above $b_*$. Thus every
use of Lemma~\ref{sg:le:e} can approach the landing from
below with height still above $b_*$. The comparison
\eqref{sg:eq:subdiag} is justified by Lemma~\ref{ext:below},
with the unit restored, since \eqref{sg:eq:firstdata}
gives $G_A(0)<0$. All other cycles considered in the order
comparison occur at the two meetings or their partners.
This includes the double turn of Lemma~\ref{sg:le:double}.
When an increasing inverse fixing a partner is followed
above that partner, a new intersection with the diagonal
would also be a periodic minimum above the cutoff.
\item The shorter positive landings of
Lemma~\ref{sg:le:eupper} occur at higher meetings.
The opposite argument in Lemma~\ref{sg:le:longlanding}
uses the sign above the landing height. In
Proposition~\ref{sg:pr:partnerfirst} the lower minimum is
the partner of the last chain minimum, so
Lemma~\ref{ext:separate} gives the precise separation needed.
Chapter~\ref{sg:sec:both} uses the sign on the landing and
on the turns at the partner, then transfers it down by
\eqref{sg:eq:dec}. The last comparison in
Chapter~\ref{sg:sec:end} only involves real numbers.
\end{enumerate}
This proves the cycle step on the restricted set of heights.
Finally Lemma~\ref{sg:le:signstep} uses the cycle at the new
meeting and the prefix at that height. Its witness supplies
a second realization, with no need to apply a sign assertion
at the terminal point of the witness itself. The length step
therefore closes on exactly the stated range.
\end{proof}

\leanstep{Include a lower cutoff in the predicates of the
simultaneous induction. Store all heights in original units
before multiplying by a change of units. The two diagonal
lemmas are the only points where the unrestricted statement
about all periodic points would have been stronger than the
available hypotheses.}


\chapter{The cutoff inequality for first return sums}\label{ch:cutoff}
\chaptermark{The cutoff inequality}
\stab{
\isym{b}{b}\isym{L}{\mathcal L}\isym{s}{s}\isymdef{z j}{z_j}\isymdef{m s}{m(s)}\isym{y}{y}\isym{P ij}{P_{ij}}\isym{K ij}{K_{ij}}\isym{v}{v}\isym{omega}{\omega}\isymdef{Sigma}{\Sigma}\isymdef{i}{i^-}\isymdef{i}{i^+}%
$b,\ \mathcal L$&The next restrictive endpoint in the coordinates of the diffeomorphic part and the compact set of points at or above $b$ whose images are also at or above $b$.\\
$s,\ z_j,\ m(s)$&A starting height, its $j$th image and its first positive return time to $[0,s]$, possibly infinite.\\
$y,\ P_{ij},\ K_{ij}$&The return value, and the inverse derivative and normalized nonlinearity from $z_j$ back to $z_i$.\\
$v,\ \omega,\ \Sigma$&A cutoff height, a discount between zero and one and the discounted sum of the selected inverse derivatives.\\
$i^-,\ i^+$&The nearest earlier and later indices with height strictly below the height at $i$.\\
}
\index[subject]{cutoff inequality}%
In this chapter we prove the cutoff inequality. Starting at a
periodic minimum, add the inverse derivatives for a complete
turn. Now delete all terms whose corresponding height is
greater than or equal to a prescribed number. Some terms
are negative. We show that the sum is still positive, with
a lower bound which also remembers the derivative of the full
turn. The inequality for periodic minima comes from a comparison
including nonperiodic starting points.

\section{The two orders of the endpoints}
Fix a full step, with endpoint $b=|a|^\ell$ in
the coordinates of the diffeomorphic part. Assume the hypotheses of Theorem~\ref{ext:sign}
for a final interval $[0,b_*]$ with $b_*\le b$. In particular
$b$ is a periodic minimum and $S^j([0,b])\subset[b,1]$ until
the return of this step. For $s\in[b,1]$ put $z_j=S^j(s)$
and let $m=m(s)$ be the first $j>0$ with $z_j\le s$.
If no such time exists, set $m=\infty$. We now use $s$ as
a position in the interval. No smoothness index varies in
this chapter.

The sign theorem concerns an orbit with its \emph{initial}
position no larger than the last one. Here we meet the other
ordering as well. The two are related by moving the terminal
position until the two ends agree.

\begin{lemma}[A return to the left]\label{cut:left}
\lean{mapping/Universality/ReturnMinimum,mapping/Universality/ReturnCurvature,mapping/Universality/FoldedPull,mapping/Universality/TerminalInverse,mapping/Applications/LeftSign}
If $m<\infty$ and $y=z_m$, then
\begin{equation}\label{cut:log}
               y|P_{0m}|<s,\qquad yK_{0m}>0.
\end{equation}
At $y=0$ the products mean their limits $0$ and $1$.
\end{lemma}
\begin{proof}
At $y=s$ apply exterior repulsion and Theorem~\ref{ext:sign}
at the minimum, including the positive geometric multiplier
of \eqref{sg:eq:turns} if more than one turn is used.
At $y=0$ use the last regular input formula
\[
       \frac{S(z)}{S'(z)}=\frac{\phi(z)}{\ell\phi'(z)}
\]
with its continuous extension at the zero of $\phi$. The
preceding inverse derivatives are regular. The term of
\eqref{sg:weighted} for the last step gives $1+O(y^\alpha)$
after multiplication by $y$, and each earlier term tends to
zero because the final inverse derivative is $O(y^{-\delta})$.
Here the length is fixed.

Suppose $0<y<s$. Let $g$ be the given inverse. Raise its
terminal value $v$ until $g(v)=v$. As long as $g(v)>v$,
all intermediate positions stay above $g(v)$. In fact,
at a first equality $z_i(v)=g(v)$, $0<i<m$, applying
the remaining $m-i$ steps would give
$v=z_{m-i}(v)\ge g(v)$, a contradiction. Consequently the
recursion continues until a fixed point, at the latest at
one. If $y<b$, the start $s$ is strictly above $b$, since
the first return of $b$ ends at $b$. As long as $v<b$ the
start cannot cross $b$, whose orbit never drops below $b$.
Thus the fixed point obtained has height at least $b$.
The sign at that point is positive by
Theorem~\ref{ext:sign}, using \eqref{sg:eq:turns} for repeated
turns. Strict decrease of $K$ from \eqref{sg:eq:dec} proves
the second inequality back at $y$.

To obtain the first inequality vary the starting point within
a component of strict returns of length $m$ with $y>0$.
On its closure consider
\[
             \mathscr L(s)=s-|P_{0m}|y.
\]
The endpoint values are positive. At a zero terminal value
this follows from the extension just computed. If a return
becomes an equality, including at an intermediate time,
the terminal value is $s$. Indeed a repetition of $s$ makes
the remaining images repeat images at least $s$, and the
terminal value is at most $s$. Use repulsion of the resulting
cycle. At $b$ and $1$ the same reasoning applies.

On the component the sign of $P_{0m}$ is constant. With
$H(y)=yK_{0m}$, differentiation gives
\[
 \frac{\dd}{\dd s}(P_{0m}y)=1-\delta H(y),\qquad
 \mathscr L'(s)=1-\sgn(P_{0m})(1-\delta H(y)).
\]
Here $y'=1/P_{0m}$, while $P_{0m}=g'(y)$.
At a stationary point we must have $H=0$ or $H=2/\delta$.
Since
\[
          yH'(y)=H-\frac{\delta}2 H^2
                              -\frac{y^2}{\delta}\Sch g<0
                 \quad\text{at either of these values},
\]
we get $\mathscr L''(s)=\delta H'(y)/|P_{0m}|<0$ there.
No interior minimum is possible. This proves the first
inequality as well.
\end{proof}

\begin{lemma}[Regular neighborhood]\label{cut:exp}
\lean{mapping/Universality/ExteriorExpansion,mapping/Universality/ExteriorRegion,mapping/Universality/LocalExpansion}
Let $\mathcal L=\{x\in[b,1]:S(x)\ge b\}$. On a compact
neighborhood of $\mathcal L$ in the line, $S$ is regular
and $C^3$, with a continuation at one. For some $A>0$,
$\lambda>1$,
\[
       |(S^j)'|\ge A\lambda^j
\]
whenever the first $j$ inputs belong to this neighborhood.
\end{lemma}
\begin{proof}
The compact set misses the critical input $\psi(0)$ and
contains no entire nonrepelling orbit. Since $\Sch\psi\ge0$,
inversion gives $\Sch\phi\le0$. Both $f$ and $S$ have strictly
negative Schwarzian on their regular branches. The fixed point
one repels. By Lemma~\ref{real:singer} at most one interior
cycle of $f$ can be nonrepelling, since otherwise the forward
orbit of zero would approach each of two disjoint finite sets.
The same finiteness holds for $S$ by lifting cycles and
including a possible cycle through zero. Leave one point of
each nonrepelling cycle out of an open regular neighborhood
of $\mathcal L$, and extend at one as in
Corollary~\ref{real:twoexp}. Apply
Proposition~\ref{real:pr:expansion} on a smaller compact
neighborhood. We used that proposition directly to allow
the exceptional cycle inside the last interval.
\end{proof}

\section{The cutoff and the tree of minima}
\begin{theorem}[Cutoff inequality]\label{cut:theorem}
\lean{mapping/Universality/CutoffEndpoint,mapping/Universality/LastCrossing,mapping/Universality/PositiveTail,mapping/Universality/DiscountLimit,mapping/Universality/CutoffInequality,mapping/Applications/LeftSign}
Let $S$ have the regular neighborhood of Lemma~\ref{cut:exp}.\index[subject]{first return!cutoff inequality}
Suppose the sign $K_{0m}>0$ holds on every segment in
\eqref{sg:eq:goal} with $y\ge b$, and that
$y|P_{0m}|<s$, $yK_{0m}\ge0$ on finite first returns from
$s\ge b$, with the conventions of Lemma~\ref{cut:left}.
Then whenever $b\le s<v\le1$ and $m=m(s)<\infty$,
\begin{equation}\label{cut:sum}
     \sum_{\substack{0\le j<m\\z_j<v}} P_{0j}
                  \ge \frac{s-P_{0m}z_m}{2v}>0 .
\end{equation}
\end{theorem}

We will prove the result first with a discount. This gives
control of all the jumps caused by crossing the cutoff. The
discount disappears at the end for a finite return.

Fix $0<\omega<1$ and temporarily take $v$ which is not a
periodic point with entire orbit in $[b,1]$. The excluded
set is countable. For a fixed period such points are isolated
zeros of the iterate minus the identity, since expansion along
the cycle for all multiples implies repulsion. On $[b,v)$ put
\begin{equation}\label{cut:quotient}
 \begin{split}
  \Sigma(s)&=\sum_{\substack{0\le j<m\\z_j<v}}\omega^jP_{0j},
       \qquad D_\omega(s)=s-\omega^mP_{0m}z_m,\\
  \Psi(s)&=\Sigma(s)/D_\omega(s).
 \end{split}
\end{equation}
At infinite time take $D_\omega(s)=s$. For $j<m$ all the
inputs preceding $z_j$ are in $\mathcal L$. The sums have
uniformly small tails by expansion. We have
$(1-\omega)s\le D_\omega(s)<2s$ and
\begin{equation}\label{cut:limit}
                         \lim_{s\uparrow v}\Sigma(s)=1 .
\end{equation}
Otherwise some fixed positive $j$ would have $s<z_j<v$
arbitrarily close to $v$, with all the preceding images at
least $s$. Passing to the limit makes $v$ periodic with orbit
in $[b,1]$.

\begin{lemma}[Differentiate at a strict return]\label{cut:deriv}
\lean{mapping/Universality/ReturnTree,mapping/Universality/RecordCurvature,mapping/Universality/DiscountedReturns,mapping/Universality/CutoffDerivative,mapping/Universality/CutoffQuotient,mapping/Universality/StrictCrossing}
Off the closed set\index[subject]{first return!derivative of a sum}
\[
          \mathcal Z=\{s\in[b,1]:S^i(s)\ge s\ (i\ge1)\},
\]
the first return is strict and its time is locally constant.
Where no height before that return equals $v$,
\begin{equation}\label{cut:diff}
 \Sigma'(s)=-\delta\sum_{\substack{0<i<m\\z_i<v}}
                     \omega^i K_{i^-,i}\Sigma(z_i),\qquad
 D_\omega'(s)\ge1-\omega^m>0 .
\end{equation}
All $K_{i^-,i}$ here are positive. At a crossing of $v$ the
quotient $\Psi$ jumps downwards as $s$ increases, with its
value at the crossing between the two limits.
\end{lemma}
\begin{proof}
If some image is below $s$, an earlier equality to $s$
would make the sequence periodic with no lower image.
This proves strictness and the assertion on time by finite
continuity. The heights before the return are distinct.
A repetition would force all subsequent points to remain
among these heights. Differentiation as in Lemma~\ref{cut:left}
gives
\[
 (P_{0j})'=-\delta K_{0j},\qquad
 D_\omega'=1-\omega^m(1-\delta z_mK_{0m}) .
\]
The first formula concerns $1\le j<m$. The second extends
through $z_m=0$ by the formula for $S/S'$ in that lemma.

For each intermediate $i$ let $i^-$ and $i^+$ be the nearest
indices before and after $i$ with lower height. They exist
because both ends are lower than every intermediate position.
Splitting the nonlinearity at successive minima gives
\begin{equation}\label{cut:records}
             K_{0j}=\sum_{1\le i\le j<i^+}K_{i^-,i}P_{ij}.
\end{equation}
In fact apply $K_{0j}=K_{j^-,j}+P_{j^-,j}K_{0,j^-}$
repeatedly until reaching zero. The selected indices are
exactly the minima read backwards from $j$. A position $i$
is selected when no lower position intervenes up to $j$,
which is $j<i^+$. The segment from $i^-$ to $i$ has initial
height lower than $z_i$, and intermediate positions strictly
higher. Thus $K_{i^-,i}>0$. If $z_j<v$ for a selected $i$,
then $z_i\le z_j<v$. Conversely for such an $i$ the selected
terms run from $i$ to $i^+-1$, stopping just before the first
return from $z_i$. Their sum with the discount is
$\omega^i\Sigma(z_i)$. Interchanging two finite sums proves
\eqref{cut:diff}.

At most one height can equal $v$. If $P_{0j}>0$, the height
increases since $z_j'=1/P_{0j}$ and a positive contribution
leaves the sum. If $P_{0j}<0$, a negative contribution enters.
In both cases the denominator is continuous and positive.
This proves the jump assertion.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \fill[haze] (.6,.47) rectangle (13.39,3.34);
 \draw[guide] (.6,3.34)--(13.39,3.34);
 \node[left] at (.58,3.34){$v$};
 \draw[axisline,->] (.6,.48)--(13.67,.48);
 \draw[slate] (1,1.2)--(2.5,4.14)--(4,2.03)--(5.5,3.79)--(7,2.47)--(8.5,2.96)--(10,4.34)--(11.5,1.69)--(13,.75);
 \foreach \i/\y in {0/1.2,1/4.14,2/2.03,3/3.79,4/2.47,5/2.96,6/4.34,7/1.69,8/.75}{
   \node[below=2pt] at (1+1.5*\i,.48){$\i$};
   \fill[ink!75] (1+1.5*\i,\y) circle[radius=.047];}
 \foreach \x/\y in {1/1.2,4/2.03,7/2.47,8.5/2.96}{
    \node[hot] at (\x,\y){};}
 \draw[move,line width=1pt] (8.41,2.8) to[out=-138,in=-42] (7.08,2.32);
 \draw[move,line width=1pt] (6.92,2.34) to[out=-146,in=-15] (4.16,1.99);
 \draw[move,line width=1pt] (3.91,1.94) to[out=-146,in=-14] (1.16,1.16);
 \draw[sea,decorate,decoration={brace,amplitude=5pt}] (7,4.63)--(11.5,4.63);
 \node[txt] at (9.25,5.12){From $i=4$ to $i^+=7$};
 \node[txt] at (2.61,4.72){Read back from $j=5$};
 \node[below=6pt,sea] at (4,.12){$i^-$};
 \node[below=6pt,sea] at (7,.12){$i$};
 \node[below=6pt,sea] at (11.5,.12){$i^+$};
\end{tikzpicture}
\caption[Reading the minima backwards]{The cut keeps heights
strictly below $v$. The backwards list from $5$ is $5,4,2,0$.
The contribution of the segment from $2$ to $4$ reappears
for $j=4,5,6$ before cutting. The height at $6$ is deleted.
The remaining two terms give the discounted sum starting at $4$.}
\label{fig:cut}
\end{bookfigure}

\section{The image of the exceptional set}
An inequality on the derivative where the return time is
constant would leave us with the analogue of a Cantor function.
The following lemma explains why this does not occur here.
We give the proof since the cutoff makes the quotient
discontinuous at some exceptional points.

\begin{lemma}[One-sided values and a null image]\label{cut:null}
\lean{mapping/Universality/ExceptionalLimits,mapping/Universality/SurvivorDensity,mapping/Universality/NullComparison,mapping/Universality/MonotoneSums,mapping/Universality/ExceptionalImage}
For $s\in\mathcal Z\cap[b,v)$,
\begin{equation}\label{cut:series}
    \Psi(s)=\frac1s\sum_{\substack{j\ge0\\S^j(s)<v}}
                              \omega^j P_{0j}(s).
\end{equation}
The one-sided limits exist and
$\Psi(s-)\ge\Psi(s)\ge\Psi(s+)$, with only the right
inequality used at $b$. The image
$\Psi(\mathcal Z\cap[b,v))$ has Lebesgue measure zero.
\end{lemma}
\begin{proof}
At a periodic minimum sum the series over complete turns.
The multiplier for the series is $\omega^m P_{0m}$ and its
absolute value is less than one. The resulting denominator
is $s(1-\omega^m P_{0m})$. At infinite time the formula
is the definition. Along a sequence approaching from one
side with return times tending to infinity, the denominators
tend to $s$. For the final term use expansion through the
penultimate input and boundedness of $S/S'$ in the last
step. Each term of the numerator has the indicated one-sided
limit because whenever $S^j(s)=v$, the derivative of that
iterate is nonzero. Uniform summability gives the limit of
the series, with the same downward jump rule as before.
If instead a subsequence has a fixed finite return time,
the limit point must be periodic and the fixed time is a
multiple of its least period. There is no visit to $v$ on
that cycle by our choice of $v$. Summing over these complete
turns gives the same limit. These alternatives apply to
subsequences of every approaching sequence, proving the
one-sided assertions.

\smallskip
\emph{Two nested neighborhoods.}
Choose $\eta>0$ such that the closed $2\eta$-neighborhood
of $\mathcal L$ is in the regular expanding neighborhood.
For $r>0$ use $\mathcal L_r$ for the closed $r$-neighborhood.
On an interval $D$ whose first $j$ inputs remain in
$\mathcal L_{2\eta}$ the distortion of $S^j$ is bounded
independently of $D,j$. In fact
\[
 |S^i D|\le A^{-1}\lambda^{-(j-i)}|S^j D|
       \quad(0\le i<j),\qquad
 \operatorname{osc}_D\log|(S^j)'|
          \le \sup_{\mathcal L_{2\eta}}|\N S|
                                    \sum_{i<j}|S^i D|.
\]
The last image has bounded length because the last input
is in a fixed compact set. Also
\[
       |P_{0j}'(s)|
        \le\sum_{i=0}^{j-1}
          \left|\frac{S''}{(S')^2}(S^i s)\right|
                                          |P_{i+1,j}(s)|\le C
\]
by the chain rule and the same geometric series, with the
empty product one. In these estimates $C$ denotes a finite
bound for this fixed map and neighborhood.

\smallskip
\emph{Nullity in the domain.}
Let $\mathcal L_\infty$ consist of points all of whose
nonnegative images remain in $\mathcal L$. It is closed and
contains $\mathcal Z$. It has no interval of positive length,
since expansion would make its images arbitrarily long.
Suppose $\mathcal Z$ had a density point. Take shrinking
closed intervals about it and stop each at the first time
its image is no longer contained in $\mathcal L_\eta$.
There is such a time by expansion, and the stopping image has
length at least $\eta$ since it still meets $\mathcal L$.
The images lie in a fixed compact set. Take a subsequence on
which both endpoints converge to the two ends of an interval
of length at least $\eta$. The relative measure of the
complement of $\mathcal L_\infty$ in the stopping images
tends to zero by bounded distortion, since the points of
$\mathcal Z$ have all their images in $\mathcal L_\infty$.
An open interval in the interior of the limiting interval
missing this closed set is thus impossible. The interval would
be contained in $\mathcal L_\infty$, a contradiction. The
Lebesgue density theorem proves that $\mathcal Z$ is null.

\smallskip
\emph{The cost of changing a cutoff.}
For $j\ge1$ let $Y_j$ consist of the preimages of $v$ by
$S^j$ whose first $j$ inputs lie in $\mathcal L_\eta$.
For each such point take the component containing it of the
open set where the first $j$ inputs have distance less than
$2\eta$ from $\mathcal L$. The components for distinct
preimages are disjoint because $S^j$ is strictly monotone
on each. At a boundary of a component at least one of the
first $j$ positions has distance $2\eta$ from $\mathcal L$.
Compare with the corresponding position of its preimage
of $v$. The interval between them has length at least $\eta$.
Expansion for the remaining steps gives a common positive
lower bound for the length of the last image of the component.
Bounded distortion then gives a lower bound for the length
of the component by a constant times $|P_{0j}|$ at the
preimage. They all lie in a bounded set. Hence
\begin{equation}\label{cut:jumps}
                     \sum_{x\in Y_j}|P_{0j}(x)|\le C .
\end{equation}
The passage from $\eta$ to $2\eta$ is what supplies a lower
length bound even for a preimage near the edge of the smaller
neighborhood.

Finally take $s<s'$ in $\mathcal Z\cap[b,v)$. Compare
\eqref{cut:series} until the first image of $[s,s']$
leaving $\mathcal L_\eta$. Until this time the derivative
bound for $P_{0j}$ controls the difference of the coefficients
by $C(s'-s)$. A change of cutoff at $j$ costs at most
$C|P_{0j}(x)|$ by distortion for some $x\in Y_j\cap[s,s']$.
At the stopping time the inverse derivative is $O(s'-s)$
by the length lower bound $\eta$ and distortion. All later
terms are controlled by expansion along the two individual
orbits. The factor $1/s$ has bounded derivative on $[b,v]$.
It follows that
\begin{equation}\label{cut:variation}
 |\Psi(s)-\Psi(s')|\le C_\omega
 \left(s'-s+\sum_{j\ge1}\omega^j
              \sum_{x\in Y_j\cap[s,s']}|P_{0j}(x)|\right).
\end{equation}
The expression in parentheses is the measure of $[s,s']$
for length plus a finite atomic measure by \eqref{cut:jumps}.
Outside the countably many atoms the exceptional set is null
for this measure. Cover that part by an open set of arbitrarily
small measure and split the open set into disjoint intervals.
On each interval the diameter of the image is bounded by
$C_\omega$ times its measure. Thus the image of this part is
null. Add the countably many remaining values.
\end{proof}

\section{The last crossing of a horizontal line}
\begin{proof}[Proof of Theorem~\ref{cut:theorem}]
Suppose $\Psi(s)<1/(2v)$ somewhere. Choose a positive number
$c_*$ strictly between these values outside the exceptional
image of Lemma~\ref{cut:null}. Let $s_*$ be the supremum of
points in $[b,v)$ with $\Psi\le c_*$. Since the numerator
tends to one and $D_\omega<2s$, we have $s_*<v$. From the
right $\Psi(s_*+)\ge c_*$. From the left or at $s_*$
itself we have a value or a limiting value at most $c_*$.
The downward jump rule forces
$\Psi(s_*)=\Psi(s_*+)=c_*$. This argument also covers
$s_*=b$, when $b$ itself must be in the sublevel set.

Our choice of $c_*$ puts $s_*$ off $\mathcal Z$. The first
return time is constant near $s_*$. Just to its right none
of the heights before return equals $v$, by regularity and
finiteness. Every contributing intermediate height $z_i$ is
strictly greater than $s_*$ and below $v$, so
$\Psi(z_i)>c_*>0$ and $\Sigma(z_i)>0$. Equation~\eqref{cut:diff}
gives $\Sigma'\le0$ and $D_\omega'>0$ there. Since the quotient
is positive there, it strictly decreases from its right limit
$c_*$. This contradicts the definition of $s_*$. Thus
$\Psi\ge1/(2v)$ on the entire interval. For a finite return
let $\omega$ tend up to one in \eqref{cut:quotient}.
Finally approximate any excluded $v$ from below by allowed
cutoffs. The finite list of retained visits stabilizes because
the inequality $z_j<v$ is strict. This proves \eqref{cut:sum}.
\end{proof}

\leanstep{Make \eqref{cut:records} a combinatorial lemma on a
finite array of distinct heights. For \eqref{cut:variation}
use a measure defined by a countable sum of weighted Dirac
masses. The exceptional image estimate requires outer measure
only. No measurability of the image is needed in order to
choose the intermediate value in the last-crossing argument.}


\chapter{Growth of a positive direction under renormalization}\label{ch:slopes}
\chaptermark{Growth of a positive direction}
\stab{
\isym{phi}{\phi}\isym{phi}{\protect\wh\phi}\isym{V}{V}\isymdef{theta}{\vartheta}\isym{w}{w}\isym{T}{T}\isym{A}{\A}\isym{q}{q}\isym{b}{b}\isymdef{theta j}{\theta_j}\isym{p}{p}\isym{v}{v}%
$\phi,\ \wh\phi$&The diffeomorphic parts before and after one renormalization at order $\ell$. A hat always indicates the new units in this chapter.\\
$V,\ \vartheta,\ w$&A variation of the diffeomorphic part, its quotient by $\phi'$ and the negative derivative of that quotient.\\
$T,\ \A$&The linearized renormalization of the diffeomorphic part and its action on slopes.\\
$q,\ b,\ \theta_j$&The period, the new endpoint in the old coordinate of the diffeomorphic part and the input chart at time $j$.\\
$p,\ v$&The scale direction in quotient coordinates and the argument of a slope in the integral term.\\
}
\index[subject]{unstable direction!growth}%
\sourcenote{For period doubling, Jiang, Morita and Sullivan~\cite{JMS} used an invariant cone to find an expanding direction.}Consider a perturbation $V$ satisfying $V(1)=0$. Divide by
$\phi'$ to measure it in units of displacement of the input.
We use the slope of this displacement with the sign chosen
so that a positive slope raises the critical value. Thus
\begin{equation}\label{sl:slope}
 \vartheta=\frac{V}{\phi'},\qquad
 w=-\vartheta',\qquad
 V(t)=\phi'(t)\int_t^1 w(v)\,\dd v .
\end{equation}
For example, the direction $V(t)=(1-t)\phi'(t)$ has slope
identically one. The scale term in the derivative of a renormalization
subtracts a multiple of a fixed function. This could undo the
effect of adding the contributions from the individual visits.
We will see that it does not, and that the scale itself helps.

\section{Control up to the last mark}
Here a finite list consists of successive full cycles with
repelling marked endpoints. Suppose their critical values,
in normalized coordinates, are in $(-1,0)$, allowing also
zero at the very last level. In the initial units the central
interval of the whole list has endpoint $b_*$ after folding.
The first return to it has period the product of the step
periods. In particular \eqref{ext:mark} holds. To check the
first line, at a time which is not a multiple of the first
period the orbit lies in a first-level lateral interval.
At multiples of that period we make the same argument in the
return coordinates and continue down the list.

\begin{proposition}[Uniform bounds at renormalized levels]\label{sl:finite}
\lean{mapping/Universality/IntervalStep,mapping/Universality/LiftedMarks,mapping/Universality/LastMark,mapping/Universality/SuffixRepulsion,mapping/Universality/InverseDistortion,mapping/Universality/EndpointGap,mapping/Universality/ReturnedBounds,mapping/Applications/FiniteTests}
Assume the initial diffeomorphic part has a full $C^3$ inverse with
nonnegative Schwarzian. Assume the first two margins of
\eqref{sg:three} are positive, the last one nonnegative and
every cycle of $S$ of minimum at least $b_*$ repelling.
At every step the hypotheses of Theorem~\ref{ext:sign}
hold with the remaining list. At each renormalized level the
full inverse has nonnegative Schwarzian, the first two margins
are positive and
\begin{equation}\label{sl:bounds}
 \norm{\N\wh\psi}_\infty\le\ell-1,\qquad
 e^{-2(\ell-1)}\le\wh\phi'\le 2e^{2(\ell-1)},\qquad
                  (Rf)'(1)\ge1+\Delta_\ell
\end{equation}
for a constant $\Delta_\ell>0$ depending only on $\ell$.
\end{proposition}
\begin{proof}
Let $b$ be the next endpoint. In the new units the last
endpoint is $b_*/b$. A cycle with minimum at least $b_*/b$
lifts by \eqref{tr:block} to a periodic orbit. Each inserted
intermediate height is at least $b$, so the lifted minimum is
at least $b_*$. Its multiplier, taken for the lifted number
of steps, is the multiplier in the new units. This passes
the repulsion assumption to the new coordinates.

Apply Theorem~\ref{ext:sign} to the current list. The proof
of Lemma~\ref{tr:pass} uses the sign for the two endpoints
only at terminal height $b\ge b_*$. The witness starting
at zero may end at zero, as allowed by \eqref{sg:eq:witness}.
The composition formula before Lemma~\ref{tr:pass} passes
the Schwarzian inequality to the full inverse. If there is
a further step, the fixed point of the new decreasing branch
is at or above its restrictive endpoint. In fact the new
central interval in the coordinates of the diffeomorphic part maps above its own
right endpoint on the first step. Its fixed point therefore
lifts to a cycle of minimum at least $b_*$. The cycle estimate
in Theorem~\ref{ext:sign} gives the third inequality, as in
Lemma~\ref{tr:pass}. This completes the induction. At a final
critical value zero we need only the two endpoint margins.

Monotonicity of $\N\wh\psi$ gives its bound in
\eqref{sl:bounds}. On the actual image of the renormalized
diffeomorphic part,
\[
       \log\wh\phi'(t)=-\log\wh\psi'(\wh\phi(t)).
\]
Thus its oscillation is at most $2(\ell-1)$. The integral
of $\wh\phi'$ lies in $[1,2)$, which gives both bounds.
The new $\wh S=Q\circ\wh\phi$ is convex, by
\eqref{sg:single} on both regular branches and continuity
of its derivative across the critical point. Write $t_c$
for the zero of $\wh\phi$ and $M=2e^{2(\ell-1)}$. The
increasing branch has length at least $1/M$ because
$\wh\phi(1)-\wh\phi(t_c)=1$. Choose
\[
 r_0=\min\{(2M)^{-1},(2\ell M^\ell)^{-1/(\ell-1)}\}.
\]
On $[t_c,t_c+r_0]$ we have
$\wh S'\le\ell M^\ell r_0^{\ell-1}\le1/2$. By monotonicity,
\[
 1=\int_{t_c}^1\wh S'(t)\,\dd t
       \le r_0/2+(1-r_0)\wh S'(1).
\]
Since $\wh S'(1)=(Rf)'(1)$, we may take
$\Delta_\ell=r_0/(2(1-r_0))$.
\end{proof}

\section{Two positive contributions}
Let $T$ act as in \eqref{lin:return}--\eqref{lin:endpoint}
on a single step and put
$\A w=-(TV/\wh\phi')'$ using \eqref{sl:slope}.
We can work with continuous $w$ since the displayed formula
for $T$ acts on $C^1$ directions for these $C^3$ diffeomorphic parts.
For $C^1$ curves of diffeomorphic parts in $C^3$ it gives the parameter
derivative of the new diffeomorphic part in $C^2$. This follows by
differentiating the finite compositions with the spatial
derivatives up through order two. Each variable composition
requires at most one more spatial derivative of the outer
function.

\begin{lemma}[The contribution of the scale]\label{sl:mass}
\lean{mapping/Universality/ActionFormula,mapping/Universality/IntegralDensity,mapping/Universality/RepeatedCutoff,mapping/Universality/LateralCurvature,mapping/Universality/DensityTerms,mapping/Universality/DensityLower,mapping/Universality/SlopeGain,mapping/Universality/BoundedDensity,mapping/Universality/MovingIndicator,mapping/Universality/MovingStep,mapping/Universality/ContinuousDensity,mapping/Universality/PeriodTwoDensity}
Under the hypotheses of Proposition~\ref{sl:finite},
at every step of the list and for $w\ge0$ we have
\begin{equation}\label{sl:massineq}
 \A w(t)-\sum_{j=0}^{q-1}w(\theta_j(t))
   \ge \frac{\ell-1}{2\ell}(1-|\wh\phi(t)|)
                      \int_b^1\frac{w(v)}v\,\dd v .
\end{equation}
The difference on the left is integration against a bounded
kernel supported on $[b,1]$ in the variable $v$. The kernel
depends continuously in $C(J,L^1(J))$ on the marked step
in $C^2$.
\end{lemma}
\begin{proof}
By the return and endpoint formulas, on writing
$p(t)=\ell t-\wh\phi(t)/\wh\phi'(t)$ we get
\begin{equation}\label{sl:quot}
 \frac{TV(t)}{\wh\phi'(t)}
  =\sum_{j=0}^{q-1}\frac{\vartheta(\theta_j(t))}{\theta_j'(t)}
       -\frac{p(t)}{p(1)}
             \sum_{j=0}^{q-1}\frac{\vartheta(\theta_j(1))}{\theta_j'(1)} .
\end{equation}
The correction makes the expression vanish at one. We have
\[
 p(1)=\ell\big(1-1/(Rf)'(1)\big)>0,\qquad
 p'(t)=\ell-1-\wh\phi(t)\N\wh\psi(\wh\phi(t))
                  \ge(\ell-1)(1-|\wh\phi(t)|).
\]
Take the negative derivative and substitute the integral of
$w$ for $\vartheta$. Differentiating each argument of
$\vartheta$ gives exactly one evaluation of $w$, even when
the argument moves backwards. After these $q$ evaluations
the remaining density is
\begin{equation}\label{sl:kernel}
 \sum_{\substack{1\le j<q\\\theta_j(t)<v}}
                 \frac{\theta_j''(t)}{\theta_j'(t)^2}
       +\frac{p'(t)}{p(1)}
           \sum_{\substack{0\le j<q\\\theta_j(1)<v}}
                 \frac1{\theta_j'(1)} .
\end{equation}
The first chart is affine and all chart derivatives for
$j<q$ are nonzero. All heights in the two cutoffs belong
to $[b,1]$. A half-interval indicator changes in $L^1$
by exactly the distance moved by its endpoint. This proves
the boundedness, support and continuity assertions.

For $v>b$ the last sum equals $1/b$ times the sum in
\eqref{cut:sum} at $s=b$, over all turns up to time $q$.
The hypotheses of Theorem~\ref{cut:theorem} follow from
Theorem~\ref{ext:sign} and Lemmas~\ref{cut:left} and~\ref{cut:exp}.
If the least period is $m$ with inverse multiplier $P$,
each additional turn multiplies the one-turn sum by another
power of $P$. Multiply the lower bound $b(1-P)/(2v)$ by
$(1-P^{q/m})/(1-P)>0$. The derivative of
$S^q(bt)=b\wh S(t)$ at $t=1$ gives
$P^{q/m}=1/(Rf)'(1)$. Thus the second term of
\eqref{sl:kernel} is at least $p'(t)/(2\ell v)$.

For the first sum take $0\le t<1$. Write $z_j=\theta_j(t)$
up to $q-1$ and $z_q=b|\wh\phi(t)|^\ell$. Both ends are
strictly below $b$ and the intermediate heights are at
least $b$. These intermediate heights are distinct, since
a repetition would put the terminal height on a cycle above
or at $b$. By \eqref{sg:equiv},
$\theta_j''/(\theta_j')^2=\delta K_{0j}$. We may therefore
use \eqref{cut:records}, whose derivation only requires the
two ends to be below the intermediate heights. The first
sum of \eqref{sl:kernel} becomes
\[
 \delta\sum_{\substack{0<i<q\\z_i<v}}
       K_{i^-,i}
       \sum_{\substack{i\le j<i^+\\z_j<v}}P_{ij}.
\]
For each outer term $z_{i^-}<z_i$ and the intervening
positions are higher, so $K_{i^-,i}>0$ by the exterior sign.
For each inner sum the time $i^+-i$ is the first return
from $s=z_i\ge b$ to $[0,s]$. It is positive by
\eqref{cut:sum}. Integrate the two estimates against $w$.
Continuity at $t=1$ proves \eqref{sl:massineq} there too.
\end{proof}

\section{The case of period two}
\begin{example}[The two steps of the density]\label{sl:example}
Return to Example~\ref{ex:two}. The differentiation of
\eqref{sl:quot} itself makes sense at this small order.
For the two charts we find
\[
 b=\frac9{49},\quad\theta_0(t)=bt,\quad
 \theta_1(t)=\left(-\frac34+\frac9{28}t\right)^2.
\]
Here $\theta_0(1)=\theta_1(1)=b$. Both terms in the scale
sum enter at once. Their sum is
$49/9-98/27=49/27$, despite the reversal on the lateral.
At $t=0$ we have
\[
 p'(0)=1+\frac{\wh\phi(0)\wh\phi''(0)}{\wh\phi'(0)^2}
       =\frac{47}{42},\quad p(1)=\frac{10}{9},\qquad
 \frac{\theta_1''(0)}{\theta_1'(0)^2}=\frac89 .
\]
Consequently the kernel at zero is the sum of
$(329/180)\mathbf 1_{(9/49,1]}$ and
$(8/9)\mathbf 1_{(9/16,1]}$. For $w=1$ this gives
\[
    \A w(0)=2+\frac{329}{180}\frac{40}{49}
                   +\frac89\frac7{16}=\frac{163}{42}.
\]
The two point evaluations account for just the initial $2$.
\end{example}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[haze] (2.89,0) rectangle (12.69,2.2);
\fill[copper!13] (7.4375,2.2) rectangle (12.69,3.27);
\draw[axisline,->] (.69,0)--(13.3,0) node[right]{$v$};
\draw[axisline,->] (.69,0)--(.69,4.04);
\draw[guide] (.69,2.2)--(2.89,2.2);
\draw[guide] (.69,3.27)--(7.4375,3.27);
\draw[primary] (2.89,0)--(2.89,2.2)--(12.69,2.2);
\draw[second] (7.4375,2.21)--(7.4375,3.27)--(12.69,3.27);
\draw[guide] (7.4375,0)--(7.4375,2.2);
\draw[guide] (12.69,0)--(12.69,3.27);
\node[below] at (.69,0){$0$};\node[below] at (12.69,0){$1$};
\node[below] at (2.89,0){$9/49$};\node[below] at (7.4375,0){$9/16$};
\node[left] at (.69,2.2){$\frac{329}{180}$};
\node[left] at (.69,3.27){$\frac{163}{60}$};
\node[sea] at (7.79,1.1){Scale correction};
\node[copper] at (10.06,2.72){Lateral curvature};
\end{tikzpicture}
\caption[Two contributions to a slope]{Density in \eqref{sl:kernel}
for the example at $t=0$. Its integral is the gain beyond the
two evaluations on a constant slope. The areas in green and
orange are $94/63$ and $7/18$.}\label{fig:slope}
\end{bookfigure}

\begin{corollary}[One evaluation that grows]\label{sl:expand}
\lean{mapping/Universality/GrowingEvaluation}
Let $V$ be an initial variation with slope at least\index[subject]{unstable direction!expanding evaluation}
$\eta>0$ under the assumptions of Proposition~\ref{sl:finite}.
Write $V_n$ for its transport through the $n\ge1$ steps.
Then
\begin{equation}\label{sl:eval}
  -\left(\frac{V_n}{\phi_n'}\right)'\ge\eta q_n,
       \qquad V_n(0)\ge e^{-2(\ell-1)}\eta q_n .
\end{equation}
\end{corollary}
\begin{proof}
A step of period $q$ multiplies a lower bound for the slope
by at least $q$ because \eqref{sl:massineq} has $q$ evaluations.
Induct over the steps. Integrate the last slope from zero
to one, use $V_n(1)=0$ and apply \eqref{sl:bounds} at zero.
\end{proof}

\begin{remark}
At a tower, take $V(t)=(1-t)\phi'(t)$. For every $n$ the
variation $T_{n:0}V$ grows at zero by at least a constant
times $q_n$, and hence at least a constant times $2^n$.
This is a lower bound for a specific direction.
A bound on the \emph{dimension} of the expanding space will
require a separate argument.
\end{remark}

\leanstep{Prove the quotient formula for a finite list of scalar
charts and differentiate it in the spatial coordinate. Group
the $q$ evaluation terms separately from the two integrals.
The equality of two integrals with moving endpoints can be
proved directly by integrating on the constituent intervals.
The value assigned to a cutoff at equality does not affect
the integral.}


\chapter{Transversal families cross the topological class}\label{ch:crossing}
\chaptermark{Crossing the topological class}
\stab{
\isym{Y}{Y}\isym{phi}{\phi_*}\isym{kappa}{\kappa}\isym{X}{\ambient}\isym{C kappa}{\klass_\kappa}\isym{X kappa pm}{\ambient_\kappa^\pm}\isymdef{V}{V_*}\isym{W}{W}\isym{tau}{\tau}\isymdef{q i}{q_i}\isymdef{a i}{a_i}\isymdef{c i}{c_i}\isymdef{sigma n}{\sigma_n}\isym{H}{H}%
$Y,\ \phi_*,\ \kappa$&A tower of order $\ell$, its diffeomorphic part at level zero and the sequence of its future prime types.\\
$\ambient,\ \klass_\kappa,\ \ambient_\kappa^\pm$&The auxiliary space of diffeomorphic parts, the class of the target itinerary and the positive and negative comparison sets.\\
$V_*,\ W,\ \tau$&A transverse direction at $\phi_*$, a nearby direction and the parameter along a line.\\
$q_i,\ a_i,\ c_i$&Time, signed endpoint in the initial units and normalized critical value at depth $i$.\\
$\sigma_n,\ H$&The sign of $a_n$ and a fixed hyperplane of variations of the diffeomorphic part.\\
}
\index[subject]{transversality!to the topological class}%
In this chapter we prove that a transversal family crosses the
topological class. We find maps on the two sides of an itinerary as
close as we please to a map with that itinerary. We cannot follow the
infinite orbit of a varying map by continuity. We follow the
first $n$ renormalizations instead. The last critical value will move
so fast that the full allowed range is exhausted on a short
parameter interval. We must check what can break before
either end of the range is reached.

\section{A neighborhood in the space of diffeomorphic parts}
Recall \eqref{eq:ambient}. The space $\ambient$ is open in
the affine space of $C^{12}$ diffeomorphic parts taking value one at one,
by \eqref{per:negative}. Let $\klass_\kappa$ be the diffeomorphic parts
there with the critical signs of $\kappa$, and
$\ambient_\kappa^\pm$ those with the respective comparisons
of Proposition~\ref{real:symbolic}. The latter are open by
that proposition, including at zero critical returns.
The argument there applies also for $\phi(0)\ge0$.
A member of $\klass_\kappa$ has all the renormalizations of the
itinerary, and its interior cycles repel by
Lemma~\ref{real:singer}. Its fixed endpoint repels by definition.

Fix $Y$ and put
\[
 V_*(t)=(1-t)\phi_*'(t).
\]
It belongs to $\Bsp^{12}$ by analyticity. Theorem~\ref{tr:entry}
and Lemma~\ref{real:Sch} give a full inverse with positive
Schwarzian and all three margins positive. These conditions hold
also in an open ball of diffeomorphic parts about $\phi_*$, with a
specified choice of full extension. To see this, extend
$\phi_*$ a little beyond the left endpoint of its full domain
and extend the perturbation on the left of zero by its degree
three Taylor polynomial at zero. The resulting diffeomorphic part is
$C^3$ on a common interval and continuously close to the full
reference in $C^3$. Its derivative stays positive and its
left endpoint value stays below $-1$. Inversion gives a full
inverse close in $C^3$ on $I$. Decrease the ball so that
$\phi(0)<0$ and the ball lies in $\ambient$. Finally, for
some $\eta>0$ and $r>0$,
\begin{equation}\label{gr:open}
 -\left(\frac{W}{\phi'}\right)'\ge\eta
 \quad\text{whenever }\quad \norm{W-V_*}_{12}<r,\quad W(1)=0
\end{equation}
throughout this ball. At the center the slope is one.
The construction can be made uniformly around tower centers
by compactness of the analytic diffeomorphic parts and their full inverses.
Alternatively finitely many reference extensions suffice,
using the same direction within each of finitely many balls.

\section{The first mark which can break}
Let $\varphi$ be any member of the class inside this ball,
take $W$ as in \eqref{gr:open} and set
$\phi_\tau=\varphi+\tau W$ while the line stays in the ball.
Continue the first $n$ marks from $\tau=0$ with repelling
endpoints and with all normalized critical values
$c_i(\tau)=\phi_{i,\tau}(0)$ in $(-1,0)$, $0\le i\le n$.
Take the maximal open interval about zero of this continuation.
It exists by Lemma~\ref{lin:marks}. Local uniqueness makes
any two continuations from zero agree throughout their common
interval. We indicate the dependence of $a_i$ on $\tau$ only
when necessary.

\begin{lemma}[Speed of the last value]\label{gr:growth}
\lean{mapping/Universality/WeakSecants,mapping/Universality/TrappingCut,mapping/Universality/ExteriorSinger,mapping/Universality/CycleExtension,mapping/Universality/ExtendedInput,mapping/Universality/ContinuedList,mapping/Universality/ContinuedMultiplier,mapping/Universality/LastValueSpeed,mapping/Applications/LineSpeed}
Throughout the continuation interval
\[
                    c_n'(\tau)\ge C_*q_n,\qquad
                    C_*=\eta e^{-2(\ell-1)} .
\]
All renormalized endpoint multipliers are at least $1+\Delta_\ell$.
\end{lemma}
\begin{proof}
In the original phase coordinate a periodic orbit outside
the interior of the last central interval either meets its
boundary or stays a positive distance from that interval.
In the first case it is the marked repelling cycle. In the
second case it cannot attract the critical point, which
returns to the interval at every multiple of $q_n$. Thus it
repels by Lemma~\ref{real:singer} and the fixed endpoint
condition. Lifting positive-minimum cycles from the coordinate
of the diffeomorphic part verifies the last hypothesis of
Proposition~\ref{sl:finite}. Differentiate the finite renormalization
along the line. The initial variation is $W$. Its transport
at zero in the last units equals $c_n'(\tau)$, so
\eqref{sl:eval} and \eqref{sl:bounds} give both assertions.
\end{proof}

\begin{lemma}[Both ends are reached]\label{gr:reach}
\lean{mapping/Universality/NondegenerateBands,mapping/Universality/MarkedCycleLimit,mapping/Universality/ClosedValues,mapping/Universality/ReturnDataLimit,mapping/Universality/BoundaryStep,mapping/Universality/BoundaryList,mapping/Universality/ListClosure,mapping/Universality/OpenSections,mapping/Universality/MaximalSection,mapping/Universality/ListRealization,mapping/Universality/ListCharts,mapping/Universality/BoundedRise,mapping/Universality/ParameterSegment,mapping/Universality/LimitingReturn,mapping/Universality/TerminalMarks,mapping/Universality/ReachedEnds,mapping/Applications/ReachSegment}
For all sufficiently large $n$ the endpoints
$\tau_n^-<0<\tau_n^+$ of this interval are inside the
parameter range of the ball. With limiting marks we have
\begin{equation}\label{gr:ends}
   |\tau_n^\pm|\le(C_*q_n)^{-1},\qquad
   c_n(\tau_n^-)=-1,\qquad c_n(\tau_n^+)=0 .
\end{equation}
At the upper end the critical point has least period $q_n$.
\end{lemma}
\begin{proof}
The distance bound follows by integrating the speed while
the value varies in an interval of length one. For $n$
large this excludes the boundary of the parameter range.
For the rest of the proof $n$ is fixed.

Take any sequence approaching an end from inside. The scalar
$c_n$ has a one-sided limit in $[-1,0]$ by monotonicity.
We now extract a limit of the marks. In the original
coordinates we have $|f_\tau'(x)|\le L|x|^{\ell-1}$ with
one $L\ge1$ along the segment. Repulsion at the endpoint
in these coordinates gives
\[
  1<|(f_\tau^{q_i})'(a_i)|\le L^{q_i}|a_i|^{\ell-1}
               \quad(1\le i\le n).
\]
Thus no central radius can shrink to zero on this finite
list. Pass to a subsequence with convergent endpoints.
All lateral positions at the intermediate times of each
block stay away from zero. In the initial coordinates they
are outside its central interior, or in the lateral intervals
of an earlier block. Hence the finite formulas
\eqref{dyn:charts} give convergence of the renormalized diffeomorphic parts
and their derivatives. Passing to a further subsequence
we may take limits of the endpoints of all full lateral
intervals too. Each of these intervals maps onto a central
interval in a bounded number of steps with bounded derivative
in its own level. Its limiting length is positive. The
disjoint interiors therefore force every relative central
radius to remain strictly less than one. The continued
inclusions, orientations and endpoint equations hold at
the limit.

An earlier critical value cannot reach zero, since it belongs
to a lateral interval of the next cycle. It cannot equal
$-1$ either. Its next image would be $1$ and the orbit
could never return to the next central interval. If the last
value were interior, we would have a full set of limiting
marks with repelling endpoints by Lemma~\ref{gr:growth}.
Lemma~\ref{lin:marks} continues these marks across the end.
This continuation agrees with the incoming one near a
sufficiently late term of the convergent subsequence by
local uniqueness of the endpoint roots and the regular
inverse branches. The continuations then agree up to the end
of the original interval. This contradicts maximality.
Thus strict increase forces the two endpoint values in
\eqref{gr:ends}. At the upper end the first $q_n-1$ critical
images still avoid zero by the limiting lateral positions.
The image at $q_n$ is zero, proving exactness of the period.
\end{proof}

\begin{remark}
At the lower end the last critical image can touch the
boundary. We only use its limiting itinerary. We have not
continued a branch through that contact. At the upper end
the return still lands strictly inside the central interval.
The finite derivative formulas and the lower bound in
\eqref{gr:growth} pass to it by continuity.
\end{remark}

\section{Read the first discrepancy}
\begin{lemma}[Crossing at each intersection]\label{gr:cross}
\lean{mapping/Universality/LateralSigns,mapping/Universality/TerminalComparison,mapping/Universality/TowerPrefixes,mapping/Universality/ClassLists,mapping/Universality/CrossingParameters,mapping/Applications/CrossWord}
At every point of $\klass_\kappa$ in this ball, every line
with direction satisfying \eqref{gr:open} has parameters
arbitrarily near zero on the right in $\ambient_\kappa^+$
and on the left in $\ambient_\kappa^-$.
\end{lemma}
\begin{proof}
Let $\sigma_n=\sgn a_n$. The orientations of the lateral
branches of the $q_n$-return give
$\sigma_n=\prod_{i=1}^{q_n-1}\omega_i$. This sign does not
change in taking limiting marks. Except at multiples of
$q_n$, the signs for the two limiting maps are the same
as those for the target, since the orbit at each intervening
time lies on the same side of zero. At $\tau_n^+$ the sign
at $q_n$ changes from $-\sigma_n$ to zero. Multiplying the
difference by $\sigma_n$ gives a positive comparison.

At $\tau_n^-$ the successive images at times $q_n,2q_n,\ldots$
are $-a_n,a_n,a_n,\ldots$ in the initial units. In the
target level $n$ coordinates let $j>1$ be the first time
the critical image is negative again. This time exists by
Proposition~\ref{real:symbolic}. Thus the first discrepancy
occurs at $jq_n$ and the sign of the difference is
$\sigma_n$. The product of all preceding signs is
\[
 \underbrace{\sigma_n^j}_{\text{lateral blocks}}\,
 \underbrace{(-\sigma_n)\sigma_n^{j-2}}_{\text{earlier returns}}
       =-\sigma_n.
\]
This gives a negative comparison. Let $n$ tend to infinity
in \eqref{gr:ends}.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[haze] (1.6,.5) rectangle (5.36,3.96);
\draw[axisline,->] (.3,3.96)--(6.68,3.96) node[right]{$\tau$};
\draw[axisline,->] (3.58,.03)--(3.58,4.58);
\draw[guide] (.38,.5)--(6.6,.5);
\draw[guide] (1.6,.5)--(1.6,3.96);
\draw[primary] (1.6,.5) to[out=39,in=212] (3.58,1.94)
                  to[out=32,in=240] (5.36,3.96);
\node[hot] at (1.6,.5){};\node[hot] at (5.36,3.96){};
\node[above] at (1.6,3.96){$\tau_n^-$};\node[above] at (5.36,3.96){$\tau_n^+$};
\node[left] at (.4,.5){$-1$};
\node[above left] at (3.54,3.96){$0$};
\node[sea] at (5.73,2.32){$c_n(\tau)$};
\node[txt] at (3.55,-.39){The last normalized value};
\begin{scope}[shift={(7.04,0)}]
 \foreach \i in {1,2,3,4}{
  \draw[guide] (1.7+1.25*\i,.4)--(1.7+1.25*\i,3.87);}
 \node[txt] at (4.38,4.29){Time in units of $q_n$};
 \foreach \k in {1,2,3,4}{\node[fill=white] at (1.7+1.25*\k,3.69){$\k$};}
 \foreach \y/\lab in {2.82/Target,1.84/Right,.86/Left}
      {\node[txt,anchor=west] at (.55,\y){\lab};}
 \foreach \i/\v in {1/-,2/+,3/+,4/-}{\node[sea,fill=white] at (1.7+1.25*\i,2.82){$\v$};}
 \node[fill=copper!12,rounded corners=2pt,text=copper] at (2.95,1.84){$0$};
 \foreach \i/\v in {1/-,2/+,3/+}{\node[fill=white] at (1.7+1.25*\i,.86){$\v$};}
 \node[fill=copper!12,rounded corners=2pt,text=copper] at (6.7,.86){$+$};
 \node[txt] at (3.9,-.39){Signs in level $n$ coordinates};
\end{scope}
\end{tikzpicture}
\caption[The two first differences]{Left, the component followed
in Lemma~\ref{gr:reach}. Its length is at most $1/(C_*q_n)$.
Right, an illustration with $j=4$. The comparison stops at the
first colored box on each row. To recover the signs in the
initial coordinates multiply by $\sigma_n$ and insert each
lateral block.}\label{fig:differences}
\end{bookfigure}

\section{One point on each vertical}
\begin{proof}[Proof of Theorem~\ref{th:local}]
Consider a line segment in the ball in a direction\index[subject]{main theorems!C, local topological class}
$\norm{W-V_*}_{12}<r$, with its natural orientation.
Its intersection with $\klass_\kappa$ is relatively closed.
If there were two points in this intersection and the
entire interval between them were in the class, this would
contradict Lemma~\ref{gr:cross} at an interior point. Otherwise
choose a component of the complement between them. Its two
endpoints belong to the class. The component has positive
comparisons near its left end and negative comparisons near
its right end, by the same lemma. It would be the union of
two disjoint nonempty relatively open sets, a contradiction.
Thus every such segment meets the class at most once.

Put $H=\{v\in\Bsp^{12}:v(0)=0\}$. Since $V_*(0)>0$ we have
$\Bsp^{12}=H\oplus\R V_*$. Choose $a_-<0<a_+$ small with
$\phi_*+a_\pm V_*\in\ambient_\kappa^\pm$, using
Lemma~\ref{gr:cross}. By openness both caps
$\phi_*+h+a_\pm V_*$ keep their comparisons for
$\norm h_{12}<r_1$ in $H$, and the cylinder between them
lies in the ball. Each vertical segment must meet
$\klass_\kappa$ by connectedness. Write its unique intersection
as $\phi_*+h+\gamma(h)V_*$. For two such points with
$\tau=\gamma(h_2)-\gamma(h_1)\ne0$, the direction
$V_*+(h_2-h_1)/\tau$ must stay outside the open $r$-ball
of directions. Hence
\begin{equation}\label{gr:Lip}
        |\gamma(h_2)-\gamma(h_1)|
                   \le r^{-1}\norm{h_2-h_1}_{12}.
\end{equation}
Near the center, subtract $\gamma(h)$ from the vertical
coordinate. The inverse adds it back. Restrict the image
to a product neighborhood of zero. This gives the required
homeomorphism.
\end{proof}

\begin{proposition}[Uniform local comparison charts]\label{gr:uniform}
\lean{mapping/Universality/PatchInverse,mapping/Universality/OpenTests,mapping/Universality/PatchSlope,mapping/Universality/NormalizedLines,mapping/Universality/FactorSides,mapping/Universality/FactorCone,mapping/Universality/MovingCylinder,mapping/Universality/PersistentCaps,mapping/Universality/FiniteCharts,mapping/Universality/FactorCharts,mapping/Universality/TowerCenters,mapping/Universality/TowerDirections,mapping/Universality/TowerComparison,mapping/Applications/UniformComparison,mapping/Applications/EntryComparison,mapping/UniformEntry}
The line uniqueness and the two caps can be chosen on\index[subject]{topological class!local comparison charts}
finitely many neighborhoods covering the tower centers,
using the itinerary of each center in its neighborhood.
There is a uniform radius about each center lying in one
such cylinder. We may use the center's own direction
$V_Y(t)=(1-t)\phi_0(Y)'(t)$ in the line uniqueness assertion.
\end{proposition}
\begin{proof}
The cap comparisons above persist as the target varies in
a sufficiently small cylinder of words. When the first
discrepancy has nonzero sign on both sides this uses just
the finite prefix ending there. At a zero critical return
of time $p$, the proof of Proposition~\ref{real:symbolic}
uses the prefix through $p+i$, where $i$ is the first
difference of the target from its $p$-shift. This finite
prefix is also fixed on a neighborhood. The map from a tower
to each such prefix is continuous by the finite type rule.
Shrink the two caps and the neighborhood of the reference
tower accordingly. All orientations and the line uniqueness
proof apply there to the new target at every intersection.
The new center lies strictly inside the cylinder with a
positive margin by decreasing the neighborhood. Its own
direction belongs to the chosen open cone by continuity in
$C^{13}$. Take a finite subcover and the minimum of the
resulting positive radii. For line uniqueness the caps are
unnecessary, so this last assertion also follows directly
from \eqref{gr:open}.
\end{proof}

\leanstep{Prove the graph implication for a closed subset of a
normed affine space whose complement is split into two open
sets. Quantify the two one-sided approaches at every point
of the closed set and every direction in a fixed open ball.
The dynamical lemma supplies precisely those hypotheses.}


\roadstage{part:unstable}{The unstable direction and the local stable sets}{
\stab{
\isym{P i}{P_i}\isym{U i}{U_i}\isym{W}{W}\isym{beta}{\beta}%
$P_i,\ U_i$&The stable and unstable projections at level $i$ of a tower.\\
$W,\ \beta$&A variation of the diffeomorphic part and a field in the phase coordinate.\\
}
By now we have a splitting at every level and a direction
whose image grows at least as fast as the return time. Could
a two-dimensional plane be expanding? To rule this out we
will find in every suitable plane a nonzero deformation
induced, to first order, by a change of coordinates.

The next question concerns the nonlinear orbit. We can
correct its linear approximation in a weaker norm. The
difficulty is to retain estimates in the original norm
at every renormalization. Once we do this, the graph obtained by
correction can be compared with the one obtained by crossing.}{
\routegraph{A scalar condition}{The pullback has to take the prescribed value at one point. Summability bounds its solution as a discount is removed.}
{Two norms}{A large finite block contracts the contribution from the highest derivative. We solve for the whole future in the lower norm.}
{Identification}{A local stable set lies in one topological class. Projection along a transverse direction shows that locally it fills that class.}}


\chapter{Horizontal directions and the dimension of the unstable space}\label{ch:rank}
\chaptermark{Horizontal directions}
\stab{
\isym{f}{f}\isym{phi}{\phi}\isym{psi}{\psi}\isym{c}{c}\isym{W}{W}\isym{beta}{\beta}\isym{A phi}{A_\phi}\isym{P ell}{\Pc_\ell}\isymdef{Z I}{Z_I}\isymdef{D c}{D_c}\isym{L}{L}\isym{U i}{U_i}\isymdef{T n 0}{T_{n:0}}\isym{E}{E}\isym{q n}{q_n}\isymdef{q R}{[q]_R}%
$f,\ \phi,\ \psi,\ c$&A tower map, its increasing diffeomorphic part, the full inverse and the critical value.\\
$W,\ \beta$&A variation on $J$ and an odd Zygmund field on the line supported in $I$.\\
$A_\phi,\ \Pc_\ell$&Pullback by the diffeomorphic part and centered pullback by the folding map.\\
$Z_I,\ D_c,\ L$&The Banach space of these fields, the hyperplane of fields vanishing at $c$ and the combined pullback on that hyperplane.\\
$U_i,\ T_{n:0}$&The unstable projection at level $i$ and the linearized renormalization through $n$ levels.\\
$E,\ q_n,\ [q]_R$&A disk omitted by $\psi$, the differentials obtained by restricting and folding in turn at the even order, and the local size \eqref{localsize}.\\
}
\index[subject]{cohomological equation}\index[subject]{infinitesimal conjugacy}\index[subject]{unstable direction!dimension}%
Under the hypotheses of Theorem~\ref{an:goal}, fix a level of a tower
in $\K_\ell$ and call it level zero. We first compute what a conjugacy by a
small change of coordinates does to the diffeomorphic part. Differentiating
$(\id+t\beta)\circ f=f_t\circ(\id+t\beta)$ formally at $t=0$
leads to the cohomological equation
\begin{equation}\label{rk:coho}
           W(Q(x))=\beta(f(x))-f'(x)\beta(x),\qquad x\in I .
\end{equation}
We call $W$ \dfn[horizontal direction]{horizontal} when this equation has a field of the
specified class. We will use the equation itself, with no
differentiability assumption on $\beta$. At zero it reads
$\beta(c)=W(0)$. This is a single constraint. Our task is to
show that solving away from zero adds no further obstruction
for the dimension estimate.

\begin{theorem}[The unstable space has dimension one]\label{rk:one}
\lean{mapping/Applications/TowerRank,mapping/Applications/EntryRank,mapping/Universality/UnstableLine,mapping/Universality/DirectionGrowth,mapping/Universality/UnitVariation,mapping/Universality/ProjectedRank,mapping/Universality/DensePairRank,mapping/Universality/PairRestriction,mapping/Universality/HorizontalPlane,mapping/Universality/EvenEndpoint,mapping/Universality/EvenDiscount,mapping/Universality/ConditionalOrders,mapping/UniformEntry}
For every tower under consideration, every level $i$ and\index[subject]{unstable direction!dimension}
every integer $s\ge2$ we have
\[
                  \dim U_i\Bsp^s=1 .
\]
The vector $V_Y(t)=(1-t)\phi_0(Y)'(t)$ is transverse to
$\ran P_0$ at every tower $Y$. For fixed $s$,
$\inf_{Y\in\K_\ell}\norm{U_0 V_Y}_s>0$.
\end{theorem}

\section{The constraint at the critical value}
We need an open disk lost at each pullback. A univalent map of the half-plane can miss
just a slit. For the inverse of the diffeomorphic part of a tower we have
more information, since there is always a preceding level.

\begin{lemma}[An omitted disk]\label{rk:omit}
\lean{mapping/Universality/TowerInverseChart,mapping/Universality/LateralRoot,mapping/Universality/LateralExtension,mapping/Universality/CycleLifts,mapping/Universality/OmittedQuadrant,mapping/Universality/TowerOmission}
The full inverse $\psi$ of every diffeomorphic part of a tower omits an open
disk of $\HH$.
\end{lemma}
\begin{proof}
Write $F=\Phi\circ Q$ for the preceding map, $\Psi$ for
its full inverse of the diffeomorphic part, $a$ for the signed endpoint and
$q$ for its step period. By Theorem~\ref{real:compact} the
full inverses are univalent self-maps of $\HH$, real and
regular on an open interval containing $I$. Use reflection
to define them on the lower half-plane. To invert the renormalization
first multiply by $a$ and follow the $q-1$ inverse branches
of $F$. Call this composition $G$. Each lateral inverse has
the form $z\mapsto\pm\Psi(z)^{1/\ell}$, taking the root
positive on the positive axis before applying its prescribed
sign. It maps either incoming half-plane into one half-plane,
inside a sector of opening $\pi/\ell$ adjoining the real
axis. Since $G$ is increasing at the real interval, its
outgoing half-plane is $\HH$. There is at least one such
root. By \eqref{real:psistep} and analytic continuation,
\[
                     \psi(z)=|a|^{-\ell}\Psi(G(z)),
                      \qquad z\in\HH .
\]
Take a disk in $\HH$ outside the closed sector of the last
root. Its image under $|a|^{-\ell}\Psi$ is an open set in
$\HH$, disjoint from $\psi(\HH)$ by injectivity. It contains
a disk.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
 \fill[haze] (0,0) rectangle (3.9,2.94);
 \draw[axisline] (-.14,0)--(4.02,0);
 \node[sea] at (1.95,1.53){$\HH$};
 \node[txt] at (1.95,-.42){Initial half-plane};
\end{scope}
\draw[move] (4,1.63)--(4.94,1.63) node[midway,above]{$G$};
\begin{scope}[shift={(5.1,0)}]
 \draw[axisline] (-.14,0)--(4.02,0);
 \fill[haze] (.54,0)--(3.89,0)--(3.89,1.76)--cycle;
 \draw[guide] (.54,0)--(3.89,1.76);
 \path[fill=sea!30] (.82,0)..controls (2,.72) and (2.43,.18)..(3.89,1.31)--(3.89,0)--cycle;
 \draw[copper,fill=copper!12,thick] (1.68,1.94) circle(.54);
 \node[sea] at (3.22,.28){$G(\HH)$};
 \node[txt] at (1.95,-.42){After the last root};
\end{scope}
\draw[move] (9.12,1.63)--(10.4,1.63) node[midway,above]{$\scriptstyle |a|^{-\ell}\Psi$};
\begin{scope}[shift={(10.61,0)}]
 \draw[axisline] (-.14,0)--(4.02,0);
 \path[fill=sea!26] (.24,0) to[out=72,in=183] (1.7,.91)
    to[out=3,in=210] (3.91,1.53)--(3.91,0)--cycle;
 \draw[copper,fill=copper!12,thick] (1.06,2.27) to[out=112,in=174](2.23,2.75)
    to[out=-6,in=57] (2.62,1.97) to[out=-123,in=-68](1.06,2.27);
 \fill[copper] (1.94,2.34) circle(.26);
 \node[sea] at (2.33,.43){$\psi(\HH)$};
 \node[txt] at (1.95,-.42){The omitted open set};
\end{scope}
\end{tikzpicture}
\caption[An open set survives the last inverse]{The sector
has been widened for clarity. Only its proper inclusion in
the half-plane matters here. The image of the orange disk may
be distorted, but remains open and disjoint from the image
of the sector.}\label{fig:omit}
\end{bookfigure}

\section{Whole layers at the even order}\index[subject]{area!whole layers at even order}
The splitting is now available, with finite locally constant unstable
dimension. At any real order $\ell\ge4$ we can compute it directly
using Theorem~\ref{d:corrected} of Part~\ref{part:pullback}, which
does not depend on the present part. To see how little we need at
lower orders in Theorem~\ref{an:goal}, we give a second argument. It needs
a summability estimate for just one map at the even endpoint $d$.
We include $d=2$. Of the seven properties of
Section~\ref{d:sevensec} it uses the first, the second and the sixth.
None of these involves an order.

Write $\T^{\HH}_d$ for the transfer in half-plane coordinates.
Let $\psi:\HH\to\HH$ be a holomorphic injection whose image misses
an open disk $E\Subset\HH$. In the application $\psi$ is the full
inverse of the diffeomorphic part at one level. Lemma~\ref{rk:omit} provides such a disk.

For a holomorphic differential $q$ of finite area set
\[
 q_1=\T^{\HH}_d q,\qquad q_{n+1}=\T^{\HH}_d(\psi^*q_n)\quad(n\ge1).
\]
For $R>0$ we measure each differential near a segment of the real
axis by the local size \eqref{localsize},
\[
 [q]_R=\left(\int_{D_R}y^{12}|q|^2\dA\right)^{1/2},\qquad
 D_R=\{x+\ii y:|x|<R,\ 0<y<1\}.
\]
The disk enters through its weighted area $\vartheta(E)>0$, defined
in \eqref{theta}.

\begin{normproposition}[Summability at an even order]\label{an:even}
\leancurrent{mapping/Universality/EvenRestriction,mapping/Universality/RestrictionSaving,mapping/Universality/EvenNorm}
Under these assumptions, for every $R>0$,
\[
 \boxed{\displaystyle
 \sum_{n\ge1}[q_n]_R\le
 \frac{3}{c_R\,\vartheta(E)}\, I_\HH(q),}
 \qquad c_R=\big(\sqrt\pi\,(R^2+4)\,e^{4R}\big)^{-1}.
\]
\end{normproposition}

To see why a lost disk controls the sum, try following the area of
the differential. Restriction discards its integral on the disk. But
the coefficient could be very small there, as in
Proposition~\ref{d:separation}. The norm $M$ of
Chapter~\ref{ch:conformal} loses a fixed multiple of the local size
instead. This is its sixth property. And what does the folding map cost? At
an even order nothing, in any norm with the first two properties.

\begin{normlemma}[Following the unit layers]\label{an:layers}
\leancurrent{mapping/Universality/EvenLayerFormula,mapping/Universality/EvenNorm,mapping/Universality/EvenOperator}
At the even order $d$, for every $\stripQ\in A^1(S_d)$ and $z\in S_1$,
\begin{equation}\label{an:layerformula}
 \T_d\stripQ(z)=
 \sum_{\substack{0\le j<d\\ j\ {\rm even}}}\stripQ(z+\ii j)
 +\sum_{\substack{0\le j<d\\ j\ {\rm odd}}}
              \overline{\stripQ(\bar z+\ii(j+1))}.
\end{equation}
Let $\abstractnorm$ be a norm as in Section~\ref{d:sevensec} with
properties 1 and 2. Then
\[
 \abstractnorm_{S_1}(\T_d\stripQ)\le\abstractnorm_{S_d}(\stripQ),
 \qquad
 \abstractnorm_\HH(\T^{\HH}_d q)\le\abstractnorm_\HH(q)
\]
for all $\stripQ\in A^1(S_d)$ and $q\in A^1(\HH)$. In particular
this holds for the area and for the norm $M$ of
Chapter~\ref{ch:conformal}, also at $d=2$.
\end{normlemma}
\begin{proof}
Use the logarithmic coordinates of Chapter~\ref{ch:pullback}. Symmetrize, apply
Corollary~\ref{s:folds} with $k=d/2$, and use the order-two identity on the
last two layers. Expanding the symmetric average cancels every
factor two. In strip coordinates we obtain \eqref{an:layerformula}.
Indeed, the reflected partner of layer $j$ is layer $d-1-j$,
of opposite parity. Each unit layer occurs once.
This identity holds on tests, and the sum extends
continuously to all differentials of finite area by the triangle
inequality and disjointness. The density theorem of Chapter~\ref{ch:pullback} gives
the asserted transfer on the whole space.

Write $S_1+\ii j$ for the $j$th unit layer. For even $j$ the
corresponding summand is the pullback of the restriction of $\stripQ$
to this layer by the translation $z\mapsto z+\ii j$. For odd $j$ the
point $\bar z+\ii(j+1)$ has imaginary part $j+1-\im z$, between
$j$ and $j+1$. So the summand comes from the restriction of $\stripQ$
to the $j$th layer by the reflection in the line $\im z=(j+1)/2$,
with conjugation. By property 1 each summand has the norm of the
restriction of $\stripQ$ to its layer. The layers are pairwise
disjoint simply connected subdomains of $S_d$. So the triangle
inequality and property 2 give
\[
 \abstractnorm_{S_1}(\T_d\stripQ)
 \le\sum_{0\le j<d}\abstractnorm_{S_1+\ii j}\big(\stripQ|_{S_1+\ii j}\big)
 \le\abstractnorm_{S_d}(\stripQ).
\]
The exponential charts are conformal bijections, and property 1
moves the inequality to $\HH$. The area has both properties, with
equality in the second. The norm $M$ has them by
Theorem~\ref{three}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{an:even}]
Let $M$ be the norm of Chapter~\ref{ch:conformal}. By
Lemma~\ref{an:layers} we have $M_\HH(\T^{\HH}_d p)\le M_\HH(p)$ for
every $p\in A^1(\HH)$. The set $O=\HH\setminus\psi(\HH)$ contains
$E$, so $\vartheta(O)\ge\vartheta(E)$. All the $q_n$ and $\psi^*q_n$
belong to $A^1(\HH)$. By the sixth property, which is
Theorem~\ref{loss}, for every $n\ge1$
\[
 M_\HH(q_{n+1})\le M_\HH(\psi^*q_n)
 \le M_\HH(q_n)-c_R\,\vartheta(E)\,[q_n]_R .
\]
Add these inequalities for $1\le n\le N$. Since $M_\HH(q_{N+1})\ge0$,
\[
 c_R\,\vartheta(E)\sum_{n=1}^N[q_n]_R\le M_\HH(q_1)\le M_\HH(q)
 \le3\,I_\HH(q).
\]
The last two steps are Lemma~\ref{an:layers} and
Proposition~\ref{solid}\,(iii). Let $N$ tend to infinity.
\end{proof}

\begin{normremark}[What we use at the even order]\label{an:evenprops}
Only three properties of the norm enter, the first, the second and
the sixth. The norm of Chapter~\ref{ch:conformal} has them by
Theorems~\ref{three} and~\ref{loss}, with no restriction on the
order. At the even order each unit layer moves by an isometry in
strip coordinates. This is why the inequality of the fourth property
comes for free there. At the other orders it is the content of
Chapter~\ref{ch:contraction}. For real orders between $\ell$ and
$d$ the dichotomy used only the four hypotheses on the assumed norm.
Neither that argument nor the proof at $d$ compares norms at
different orders.
\end{normremark}

\begin{remark}[The formal proof at the even order]\label{an:evenformal}
The proof in
\currentsource{mapping/Universality/EvenRestriction.lean}{\leanid{EvenRestriction.lean}}
uses properties 1, 2 and 6. The earlier proof in
\verifiedsource{mapping/Universality/EvenSummability.lean}{\leanid{EvenSummability.lean}}
reaches the same sum by another route, without the norm. It follows
a pointwise majorant $m\ge|q|$ of mass $3\,I_\HH(q)$. This is a
positive mixture of Jacobians $|g'|^2$ of univalent maps, obtained
from the reproducing formula on the disk. The layer formula copies
the majorant with no loss of mass. Each restriction by $\psi$ removes
at least $\vartheta(E)\,m(\ii)$ from the mass, by \eqref{reserve}.
On $D_R$ we have $y^6|q_n|\le e^{4R}m_n(\ii)$ by Lemma~\ref{near}.
The constant obtained in this way is
$3\sqrt{2R}\,e^{4R}/\vartheta(E)$. Both proofs remain available.
\end{remark}

\section{A contraction on a hyperplane}\index[subject]{horizontal direction!contraction}
We first describe the norm at $\ell=d$, then explain the choice
available for every real $\ell\ge4$. We use
$Z_I$ for the space of odd Zygmund fields supported in $I$.
For such a field $\beta$, write
$\Gamma_\beta$ for its real functional on integrable holomorphic
quadratic differentials, as in Chapters~\ref{ch:pullback} and~\ref{ch:answer}. Use the norm
\[
  I^*(\beta)=\sup_{ I_\HH(q)\le1}|\Gamma_\beta(q)|.
\]
This is equivalent to the Zygmund seminorm on $Z_I$ by the area
duality estimates of Chapter~\ref{ch:pullback}. In detail, the bounded extension
and Stokes formula bound the functional by the seminorm times
area. Conversely test with normalized second differences, whose
Cauchy differentials have uniformly bounded area by scaling.

Let $\Pc_d$ be the centered pullback and $A_\phi$ the pullback by the diffeomorphic part
of Chapter~\ref{ch:answer}. For a Zygmund field $v$, testing first
on Cauchy differentials gives the first identity below. The second
holds for $v$ supported compactly in the real interval of the inverse
chart, by the change of variables in Chapter~\ref{ch:answer}.
\[
 \Gamma_{\Pc_d v}(q)=\Gamma_v(\T^{\HH}_d q),\qquad
 \Gamma_{A_\phi v}(q)=\Gamma_v(\psi^* q).
\]
For clarity, the first formula on tests bounds their pairing with
$\Pc_d v$ by $ I^*(v)$ times the area of the test differential.
Normalized second differences therefore put $\Pc_d v$ in the
Zygmund class. Density now extends the identity to all $q$. Since
$\T^{\HH}_d$ and $\psi^*$ are nonexpanding for area, $\Pc_d A_\phi$
has norm at most one on the hyperplane $\beta(c)=0$ with values
in $Z_I$. We check the support below.

For any real $\ell\ge4$ we can instead work with $M^*$ on $Z_I$.
Its equivalence with the Zygmund seminorm and the contraction
estimates for $\Pc_\ell$ and $A_\phi$ are Theorems~\ref{a:answer}
and~\ref{a:factor}. In either case the chosen norm makes $Z_I$ a Banach space. The only affine function of this support is zero. Lemma~\ref{d:zyg} bounds the uniform
norm by the seminorm because both endpoint values vanish.
A Cauchy sequence converges uniformly, and passage to the
limit in every second difference gives convergence in the
seminorm. Bounded sets are equicontinuous by the same lemma.

Let $D_c=\{\beta\in Z_I:\beta(c)=0\}$. Point evaluation is
continuous, and a smooth odd field supported inside $I$ can
take value one at $c\in(-1,0)$ by taking a bump and reflecting
it oddly. Thus $D_c$ is a closed hyperplane. Put
$L\beta=\Pc_\ell A_\phi\beta$ on $D_c$. Since
$A_\phi\beta(0)=\beta(c)/\phi'(0)=0$ and $\psi(1)=1$, the
pullback vanishes for $|x|>1$. It is odd because $Q$ is even
and $Q'$ is odd. By the transpose identities,
\begin{equation}\label{rk:L}
                 L:D_c\longrightarrow Z_I,\qquad \norm L\le1 .
\end{equation}
Its value at $c$ is free. Thus one cannot simply iterate $L$
as an endomorphism of $D_c$.

\begin{lemma}[A hyperplane after a discount]\label{rk:index}
\lean{mapping/Universality/ClosedHyperplane,mapping/Universality/HyperplaneInverse,mapping/Universality/HyperplanePerturbation,mapping/Universality/DiscountHyperplane}
Let $D$ be a closed hyperplane in a real Banach space $Z$.
If $L:D\to Z$ is linear of norm at most one, then
$(\id-tL)D$ is a closed hyperplane for every $0\le t<1$.
\end{lemma}
\begin{proof}
Fix $t_0<1$ and put $S_t=\id-tL$. For $0\le t\le t_0$,
$\norm{S_tv}\ge(1-t_0)\norm v$, giving closed range.
Whenever the range is a hyperplane, choose a functional
$\lambda$ of norm one with this kernel, and an $e\in Z$
with $\lambda(e)=1$ and $\norm e\le2$. For the bijection
\[
           D\times\R\longrightarrow Z,\qquad
                        (v,a)\longmapsto S_tv+ae
\]
the inverse at $z$ has $a=\lambda(z)$ and
$\norm v\le3\norm z/(1-t_0)$. Use the sum norm on the
product. Perturbing $t$ by less than
$(1+3/(1-t_0))^{-1}$ keeps the bijection invertible by
a Neumann series. Its restriction to $D\times\{0\}$ again
has codimension one. Starting at zero, finitely many steps
of half this size cover the interval.
\end{proof}

\section{Removing the discount}
\begin{proposition}[One horizontal direction in a plane]\label{rk:discount}
\lean{mapping/Universality/HorizontalPlane,mapping/Universality/EvenEndpoint,mapping/Universality/EvenDiscount,mapping/Universality/EvenSummability,mapping/Universality/TowerCorrection,mapping/Universality/TrappedTower,mapping/Universality/FreeSolution,mapping/Universality/DiscountCompactness,mapping/Universality/DiscountEstimate,mapping/Universality/FactorOrder,mapping/Universality/QuadraticPair}
Suppose $\ell\ge4$ is real or $\ell=d$ is the even endpoint. In\index[subject]{horizontal direction!intersection with a plane}
any two-dimensional space of smooth variations of the diffeomorphic part vanishing
near $1$ there is a nonzero $W$ satisfying
\eqref{rk:coho} with $\beta\in Z_I$.
\end{proposition}
\begin{proof}
For each $W$ put $b_W=W/\phi'$ on $J$. Extend it by zero to
the right of one. On the left of zero multiply its Taylor
polynomial of degree seven by a cutoff equal to one near
zero and supported in $(-2,2)$. These are linear choices,
giving fields of class $C^7$ supported in $[-2,2]$.
Fix $\gamma\in Z_I$ smooth, supported in $(-1,1)$, with
$\gamma(c)=1$.

For $\mu>1$ seek a solution of
\begin{equation}\label{rk:discounted}
          \mu\beta=\Pc_\ell(A_\phi\beta-b_W),\qquad
                        \beta(c)=W(0).
\end{equation}
With $\beta=W(0)\gamma+v$, the unknown $v$ lies in $D_c$,
and the equation becomes
\[
 (\mu\id-L)v
      =\Pc_\ell\big(A_\phi(W(0)\gamma)-b_W\big)-\mu W(0)\gamma.
\]
At zero the expression in parentheses on the right vanishes,
since $W(0)\gamma(c)/\phi'(0)=b_W(0)$. It also vanishes on
$(1,\infty)$. The transpose estimates above and the centering
at zero put the right side in $Z_I$. It depends linearly on $W$.
By Lemma~\ref{rk:index} at $t=1/\mu$, membership of this
right side in the range imposes at most one scalar linear
condition. Its kernel in the given plane contains a unit
vector $W_\mu$, in any fixed norm of the plane. Solve for
$v$ and denote the resulting field by $\beta_\mu$.

The lower bound used in the hyperplane lemma degenerates
as $\mu\downarrow1$. What we need is a bound for $\beta_\mu$ which
survives this limit. Put $b=b_{W_\mu}$.

\emph{Every real order $\ell\ge4$.}
Apply Theorem~\ref{d:corrected} with this same map at each step.
For $1\le j\le N$ take
\[
 \alpha_j=\mu^{-j}\beta_\mu,\qquad U_j=\mu^{-j}b,\qquad
 \alpha_0=\beta_\mu .
\]
The recursion is \eqref{rk:discounted} multiplied by $\mu^{-j}$.
Each $\alpha_j$ is supported in $I$, compactly contained in the
interval of reality. Lemma~\ref{rk:omit} gives a positive omitted
weight since the density is positive throughout $\HH$. Thus, with
$K$ independent of $\mu$ and $N$,
\[
 M^*(\beta_\mu)\le\mu^{-N}M^*(\beta_\mu)+K\norm b_{C^7}.
\]
Let $N$ tend to infinity at fixed $\mu$.

\emph{The even endpoint $\ell=d$.}
Put $\beta=\beta_\mu$. For the $q_n$ of Proposition~\ref{an:even} the transpose identities
and \eqref{rk:discounted} give by iteration
\[
 \Gamma_\beta(q)=\mu^{-N}\Gamma_\beta(\psi^*q_N)
              -\sum_{n=1}^N\mu^{-n}\Gamma_b(q_n).
\]
The first term tends to zero for fixed $\mu>1$ by area nonexpansion.
Here is where the seven derivatives enter. In the extension of $b$
from Lemma~\ref{d:pairing}, the terms through degree five cancel
when we apply $\db$ near the real line. The remaining term is a
constant times $y^6 b^{(7)}(x)$. Thus Lemma~\ref{d:pairingall} and
Proposition~\ref{an:even}, with the disk of Lemma~\ref{rk:omit}, give
\[
  \sum_{n\ge1}|\Gamma_b(q_n)|
  \le 250\sqrt2\,\norm b_{C^7}\sum_{n\ge1}[q_n]_2
  \le C_E\norm b_{C^7} I_\HH(q).
\]
We keep the initial differential fixed throughout the sum. Only now
do we take the supremum over $I_\HH(q)\le1$, obtaining
\[
                  I^*(\beta_\mu)\le C_E\norm{b_{W_\mu}}_{C^7}.
\]
In either calculation the $C^7$ norm of $b$ is bounded on the
unit sphere of the plane. Now let $\mu$ tend down to one. Pass to a subsequence on
which $W_\mu$ converges to a unit vector $W$ and
$\beta_\mu$ converges uniformly by equicontinuity and
compact support. Second differences put the limit $\beta$
in $Z_I$. For $x\ne0$, multiplying \eqref{rk:discounted}
by $f'(x)$ gives
\[
       \mu f'(x)\beta_\mu(x)=
             \beta_\mu(f(x))-W_\mu(Q(x)).
\]
Pass to the limit at each such $x$. At zero take the limit
of $\beta_\mu(c)=W_\mu(0)$. This proves \eqref{rk:coho}.
\end{proof}

\begin{remark}[The two different uniformities]
The omitted disk may depend on the map. We use
Proposition~\ref{rk:discount} for one plane at one map.
What matters is that the corrected pullback bound there is
independent of the number of iterates and the discount. A
common lower bound for the area of all the disks is unnecessary.
\end{remark}

\section{Horizontal directions do not expand}\index[subject]{horizontal direction!nonexpansion}
\begin{lemma}[Normalization of a field]\label{rk:stable}
\lean{mapping/Universality/HorizontalStable,mapping/Universality/WeakFuture,mapping/Universality/HorizontalReturn,mapping/Universality/NormalizedOddField,mapping/Universality/FieldThroughFold}
A smooth variation $W$ with $W(1)=0$ satisfying
\eqref{rk:coho} for some $\beta\in Z_I$ has $U_0W=0$.
\end{lemma}
\begin{proof}
Write $W_n=T_{n:0}W$. In the initial coordinates differentiate
$f_t^{q_n}$ at fixed input using $\phi_t=\phi+tW$.
The derivative with respect to $t$ at zero is
\[
 \begin{split}
 &\sum_{j=0}^{q_n-1}(f^{q_n-1-j})'(f^{j+1}(x))\,
       \big(\beta(f^{j+1}(x))-f'(f^j(x))\beta(f^j(x))\big)\\
 &\hspace{38mm}=\beta(f^{q_n}(x))-(f^{q_n})'(x)\beta(x).
 \end{split}
\]
All internal terms cancel in consecutive pairs. At $x=a_n$
the differentiated endpoint equation therefore reads
\[
 (1-(f^{q_n})'(a_n))\dot a_n
           =(1-(f^{q_n})'(a_n))\beta(a_n).
\]
The multiplier is greater than one. Hence $\dot a_n=\beta(a_n)$.
Differentiating the renormalization at $a_nx$ and dividing
by $a_n$ gives
\begin{equation}\label{rk:renorm}
 \begin{split}
 W_n(Q(x))&=\beta_n(f_n(x))-f_n'(x)\beta_n(x),\\
 \beta_n(x)&=\frac{\beta(a_nx)-x\beta(a_n)}{a_n}.
 \end{split}
\end{equation}
Indeed the perturbation of the input contributes
$f_n'(x)x\dot a_n/a_n$ and that of the denominator contributes
$-f_n(x)\dot a_n/a_n$. This computation uses no spatial
derivative of $\beta$.

Oddness makes $\beta_n$ vanish at both endpoints. The affine
term has zero second differences and the scaling preserves
the seminorm, including when $a_n<0$. Lemma~\ref{d:zyg}
therefore bounds $\sup_I|\beta_n|$ by $[\beta]_Z$. The
derivatives $f_n'$ are uniformly bounded and $Q(I)=J$, so
\eqref{rk:renorm} bounds $\norm{W_n}_0$ uniformly in $n$.

To use the dichotomy we need a bound in $C^s$. Take $h$
such that $\eta_h\le1/2$ in \eqref{lin:strong}. On every
residue class modulo $h$ iterate
\[
    \norm{W_{n+h}}_s\le\tfrac12\norm{W_n}_s+
                                  C_h\sup_j\norm{W_j}_0 .
\]
The starting values for these finitely many classes are
finite. Thus $\sup_n\norm{W_n}_s<\infty$. The second inequality
of \eqref{lin:dichotomy} gives
$\norm{U_0 W}_s\le C e^{-\tau n}\norm{U_n W_n}_s\to0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rk:one}]
First work at any order covered by Proposition~\ref{rk:discount}.
Suppose the rank were at least two.
By density of smooth
functions in $\Bsp^s$ choose two smooth variations with
linearly independent projections under $U_0$. For this
density one may approximate the highest derivative by
polynomials, integrate with the prescribed lower jets and
subtract the value at one. Independence persists under
small perturbations of the two projected vectors.

Each variation can be cut off near $1$ without changing
its projection. In fact every $\theta_j(J)$ of the first
return for $0\le j<q$ is a compact subset of $[0,1)$.
The central chart has length $|a|^\ell<1$ and a point $1$
on a lateral chart would give a phase endpoint $\pm1$
whose orbit could never reach the central interval.
By \eqref{lin:return}--\eqref{lin:endpoint} the difference
made by such a cutoff has zero first image. It has zero
unstable projection since the restriction of $T_0$ to the
unstable space is injective. Apply
Proposition~\ref{rk:discount} to the plane of the modified
variations. The nonzero horizontal direction it gives has
zero projection by Lemma~\ref{rk:stable}, a contradiction.

This proves the upper bound directly at every real $\ell\ge4$.
For a lower order covered by Theorem~\ref{an:goal}, fix any tower
at $\ell$. Theorem~\ref{per:towers} continues it along $[\ell,d]$
up to an actual tower at $d$. By
Theorem~\ref{lin:dynamics} the rank is locally constant on this
path, hence constant by connectedness. This proves the upper bound
at the original tower, including the case of a singleton interval.

For the lower bound the vector $V_Y$ has unit slope. All levels satisfy
the hypotheses of Corollary~\ref{sl:expand} by
Theorem~\ref{tr:entry} and Theorem~\ref{real:compact}.
If $U_0V_Y=0$, its images would decay by \eqref{lin:dichotomy},
contradicting growth at zero in \eqref{sl:eval}. This gives
the lower bound on the dimension and transversality. The
vector depends continuously on the tower in every fixed
$C^s$ norm. The same is true of its unstable projection by
Theorem~\ref{lin:dynamics}. Compactness gives the uniform
positive lower bound for its norm. We could choose any
level as the initial one, which proves the result.
\end{proof}

\leanstep{Where do the two proofs of
Proposition~\ref{rk:discount} part company? The
\currentsource{mapping/Universality/FreeSolution.lean}{compactness argument}
is the same in both cases. For each discount
we choose a unit vector in the kernel of a real functional on
a fixed plane. We first extract a subsequence of vectors, then
a subsequence of fields. For the latter we need a bound
independent of the discount.}

For real $\ell\ge4$ the estimate
\currentsource{mapping/Universality/DiscountedCorrection.lean}{\leanid{Restriction.estimate}}
uses the one-step maximum of Theorem~\ref{d:corrected}. We can absorb
the discounted term at once. The
\currentsource{mapping/Universality/HorizontalRestriction.lean}{horizontal direction}
then uses only properties 1, 6 and the weak inequality in 4.
At $d$ the
\currentsource{mapping/Universality/EvenDiscount.lean}{iteration of the discounted equation}
starts with $t=1/\mu$. The index $k=0$ gives $q_1$, before any
restriction by $\psi$. In
\currentsource{mapping/Universality/EvenDirection.lean}{\leanid{Solution.even_with_sixth}}
we apply Proposition~\ref{an:even} at each fixed $q$, then take
the supremum. The even endpoint uses only whole layers and the
quantitative loss under restriction. Neither proof uses property 5.

The proof of
\verifiedsource{mapping/Applications/TowerRank.lean}{\leanid{lines_from_fiber}}
follows the tower from $\ell$ to $d$ and uses the local
constancy of the rank along this path. To implement the cutoff
we factor the first return through restriction to the union
of its chart images. We only have to preserve the first image
of each variation. No approximation in $C^s$ is asserted for
the cutoff itself.

\begin{remark}[When whole layers or a small angle suffice]
How much of Chapter~\ref{ch:contraction} do we need for A--J?
We have just seen that the rank calculation at $d$ uses only
whole layers. It remains to check the fourth hypothesis of
Theorem~\ref{an:goal} on the way from $\ell$ to $d$.

If $\ell\ge650\pi$, then every $u\in[\ell,d]$ still satisfies
$u\ge650\pi$. Corollary~\ref{s:maincor} gives the fourth
hypothesis for $M$ throughout this interval. This is the
short proof of A--J in
\currentsource{mapping/UniformEntry.lean}{\leanid{ChapterOne.large}}.
More generally, it suffices that \eqref{s:range} hold at each
order in the interval.

If $\ell$ is even, the interval consists of $\ell$ alone.
Lemma~\ref{an:layers} then gives \eqref{an:hyp} for $M$ from
invariance and disjoint restriction. At two, area already suffices.
This gives
\currentsource{mapping/UniformEntry.lean}{\leanid{ChapterOne.even}}.
Both proofs dispense with the calculation at the cut in Section~\ref{hc:sec:fold}.
\end{remark}


\chapter{Finitely many renormalizations in two norms}\label{ch:nonlinear}
\chaptermark{Two norms}
\stab{
\isym{s}{s}\isym{B s}{\Bsp^s}\isymdef{B s 1}{\Bsp^{s-1}}\isym{h}{h}\isymdef{i}{i}\isym{L i}{L_i}\isymdef{F i}{\mathcal F_i}\isymdef{E i}{E_i}\isymdef{a v}{a(v)}\isymdef{theta l v}{\theta_l(v)}%
$s,\ \Bsp^s,\ \Bsp^{s-1}$&An integer at least three and the strong and weak spaces of variations on $J$ vanishing at one.\\
$h,\ i,\ L_i$&The number of steps in the block, its first level and its linearization $T_{i+h:i}$.\\
$\mathcal F_i,\ E_i$&The change in the renormalized diffeomorphic part and its difference from the linear prediction.\\
$a(v),\ \theta_l(v)$&The signed endpoint of the entire perturbed block and its input charts, indexed by the iterate time $l$.\\
}
In this chapter we choose the norms in which the nonlinear
renormalization is estimated. A translation of the argument of a continuous function is
small for that function. It need not be small for the whole
unit ball. At the last derivative a variation of the diffeomorphic part
can produce exactly this translation. We first examine where
the last derivative occurs. This will allow us to keep two
estimates, each with the norm it actually needs.

\section{The two estimates}
Choose an exact tower of order $\ell$, a level $i$ and an
integer $h\ge1$. In this chapter read $\phi_i$ from the tower.
For $v$ near zero in $\Bsp^s$ follow the next $h$ marks on
$\phi_i+v$. Subtract $\phi_{i+h}$ from the resulting diffeomorphic part
to get $\mathcal F_i(v)$. Write
\[
     L_i=T_{i+h:i},\qquad E_i(v)=\mathcal F_i(v)-L_i v.
\]
The integer $h$ here can be chosen afresh. We do not require
it to coincide with the grouping length used for analytic
continuation. Lemma~\ref{lin:marks} gives common radii for
fixed $h$. We can require every normalized critical value to
remain in $(-1,0)$, all marked multipliers to be greater
than one and all intermediate diffeomorphic parts to stay close to their
references in $C^s$.

\begin{lemma}[A centered estimate and a secant estimate]\label{pl:block}
\lean{mapping/Universality/JetEstimates,mapping/Universality/TwoEstimates,mapping/Universality/ShortDeviations,mapping/Universality/NearbyErrors,mapping/Universality/WindowErrors,mapping/Universality/SecantComparison,mapping/Universality/SecantLeading,mapping/Universality/SecantDiagonal,mapping/Universality/SecantBlock,mapping/Universality/LostDerivative}
For every $\epsilon>0$ take $h$ sufficiently large, then\index[subject]{renormalization operator!estimates in two norms}
$A>0$ sufficiently small. Uniformly on towers, for
$\norm v_s,\norm{\widetilde v}_s\le A$ we have
\begin{align}
        \norm{E_i(v)}_s&\le\epsilon\norm v_s,\label{pl:center}\\
        \norm{E_i(\widetilde v)-E_i(v)}_{s-1}
                    &\le\epsilon\norm{\widetilde v-v}_{s-1}.
                                                 \label{pl:secant}
\end{align}
For each of the finitely many shorter blocks, the change
from its reference is at most $C_h\norm v_s$ in $C^s$.
\end{lemma}
\begin{proof}
\emph{Finite formulas.}
Let $q$ be the product period of the block. At the current
level put $\Phi_v=\phi_i+v$. The signed endpoint $a(v)$
solves $f_v^q(a(v))=a(v)$ for $f_v=\Phi_v\circ Q$.
All positions on that cycle avoid zero. For fixed $h$
the scalar derivative in the implicit equation is bounded
away from zero, by compactness and repulsion. The function
$v\mapsto a(v)$ is twice continuously differentiable on a
small $C^s$ ball with bounded first two derivatives. Indeed
each evaluation $(v,x)\mapsto v(x)$ has first differential
$b(x)+v'(x)\dot x$ on an increment $(b,\dot x)$. Its
second differential consists of the two cross terms with
first derivatives of the increments and $v''(x)$ times
the two scalar increments. Apply the finite chain rule
and divide by the scalar derivative in solving the first
and second implicit equations. The evaluation points stay
in the interior at the marked cycle.

The renormalized diffeomorphic part $\Phi_v^{\rm ret}=\phi_{i+h}+\mathcal F_i(v)$
is given on $J$ by
\begin{equation}\label{pl:charts}
 \theta_0(v)(t)=|a(v)|^\ell t,\quad
 \theta_{l+1}(v)=Q\circ\Phi_v\circ\theta_l(v)\ (l+1<q),\quad
 \Phi_v^{\rm ret}=a(v)^{-1}\Phi_v\circ\theta_{q-1}(v).
\end{equation}
All folding maps displayed here are evaluated away from zero.
The point zero is allowed as the first input of $\Phi_v$.
Its argument there stays zero. Bounds for fixed $h$ follow
from these finite compositions and a finite cover of the
compact family. For example
$\norm{\theta_l(v)-\theta_l(0)}_0\le C_h\norm v_s$ by
successive application of the ordinary mean value inequality.
The same bound holds for their derivatives through $s$
by writing $\Phi_v=\phi_i+v$, moving the argument in the
smooth diffeomorphic part $\phi_i$ and bounding the term containing
$v$ by its own norm. Induct on $l$, using the chain rule at
each derivative. This proves the claim on shorter blocks as
well, with constants allowed to depend on the length.

\smallskip
\emph{One highest derivative.}
For $k\ge2$ the $k$th derivative of a composition $u\circ b$
has the two terms
\[
       (u^{(k)}\circ b)(b')^k+(u'\circ b)b^{(k)}
\]
and a sum containing only derivatives of orders at most
$k-1$. At $k=2$ this follows by differentiating once more
after the first derivative. Differentiating the two displayed
terms proves the formula inductively, as the other terms
created are of lower order for $k+1$. In particular each
occurrence of $v^{(s)}$ in \eqref{pl:charts} contributes
linearly. The factor coming from the subsequent branches is
the derivative of the whole renormalization divided by the derivative
through the chosen occurrence. Its coefficient is therefore
\begin{equation}\label{pl:coef}
   B_{l,s}(v)=
     \frac{(\Phi_v^{\rm ret})'\,\theta_l(v)'^{\,s-1}}
                         {\Phi_v'\circ\theta_l(v)} .
\end{equation}
Here the power applies to the spatial derivative of the chart.
The formula at $v=0$ is exactly \eqref{lin:top}.

Choose $h$ so that at both orders $k=s$ and $k=s-1$ the
sum $\sum_{l<q}\norm{B_{l,k}(0)}_0$ is less than
$\epsilon/8$ by \eqref{lin:charts}. For this fixed length
decrease $A$ so that the sum at $v$ is less than
$\epsilon/4$ at both orders. This uses only continuous
dependence of first derivatives. The top terms to be
compared in the centered difference are
\[
       \sum_{l<q}\big(B_{l,s}(v)\,v^{(s)}\circ\theta_l(v)
                   -B_{l,s}(0)\,v^{(s)}\circ\theta_l(0)\big).
\]
Their total norm is at most $3\epsilon\norm v_s/8$ by adding
the two separate bounds.

\smallskip
\emph{Remainders at the smooth center.}
To make explicit what is left, for $0\le k<s$ and each
input pair $x=\theta_l(0)(t)$, $\widetilde x=\theta_l(v)(t)$,
\[
 \begin{split}
    v^{(k)}(\widetilde x)&=v^{(k)}(x)+O(\norm v_s|\widetilde x-x|),\\
    \phi_i^{(k)}(\widetilde x)&=\phi_i^{(k)}(x)
      +\phi_i^{(k+1)}(x)(\widetilde x-x)+O(|\widetilde x-x|^2).
 \end{split}
\]
The second expansion holds also for $k=s$ by compactness
of the reference family in $C^{s+2}$. By the scalar implicit
estimate, $a(v)=a(0)+Da(0)v+O_h(\norm v_s^2)$. Substitution
first for the undifferentiated charts gives their linear
expansions with remainder $O_h(\norm v_s^2)$. Substitute
the two displayed formulas into the finite products for
spatial derivatives through $s$, after separating the top
terms just estimated. The derivatives of the intervening
power functions are smooth on the compact lateral ranges.
A product with at least two increments is $O_h(\norm v_s^2)$.
The single increments are precisely the remaining terms of
$L_i v$, by differentiation of the same formulas at the
reference. This identifies the entire remainder, with a
bound $C_h\norm v_s^2$. Decreasing $A$ proves
\eqref{pl:center}.

\smallskip
\emph{A line between two perturbed diffeomorphic parts.}
For fixed $v$ the directional derivative $\mathcal L_i(v)b$
of the renormalization in a $C^s$ direction $b$ exists into $C^{s-1}$.
It is \eqref{lin:return}--\eqref{lin:endpoint} on the
perturbed charts, including the variation of $a(v)$.
For this assertion differentiate \eqref{pl:charts} along
the line and at most $s-1$ times spatially. The coefficients
in the resulting linear operator involve derivatives of
$\Phi_v$ through $s$, and point evaluations of $b$ through
$s-1$. The only evaluations of $b^{(s-1)}$ have coefficients
$B_{l,s-1}(v)$. The endpoint term evaluates only $b$ itself.
The formula thus extends to a bounded operator on
$\Bsp^{s-1}$. Compare it with $L_i$ in this norm. The top
terms again cost at most $3\epsilon\norm b_{s-1}/8$.
All other evaluations move by at most
$C_h\norm v_s\norm b_{s-1}$, since they have order at most
$s-2$. Each coefficient changes by $O_h(\norm v_s)$, using
the smooth reference and bounding derivatives of $v$ by
their own norm. Shrinking $A$ once more gives
\[
       \norm{(\mathcal L_i(v)-L_i)b}_{s-1}
                          \le\epsilon\norm b_{s-1}.
\]
Take $b=\widetilde v-v$ and integrate the directional
derivative on the segment from $v$ to $\widetilde v$.
Continuity along this fixed segment follows from uniform
continuity of the last derivatives of the two diffeomorphic parts.
This proves \eqref{pl:secant}.
\end{proof}

\begin{example}[The lost derivative]\label{pl:example}
Take $m\ge2$, write $\nu=2\pi m$ and put
\[
 v_m(t)=\nu^{-s}\big(\sin(\nu t-s\pi/2)-\sin(\nu-s\pi/2)\big).
\]
Then $v_m(1)=0$, $\norm{v_m}_s=1$ and
$v_m^{(s)}(t)=\sin(\nu t)$. Translate the argument by
$1/(2m)$, on the part where both points are in $J$. The
two last derivatives differ by two in supremum norm for
every $m$. One derivative lower the distance is $2/\nu$.
This is the reason for estimating the two top terms
separately in the proof.
\end{example}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \shiftx/\freq/\cut in {0/2/3.9,7.47/5/4.68}{
 \begin{scope}[shift={(\shiftx,0)}]
  \fill[haze] (.3,0) rectangle (.3+\cut,2.58);
  \draw[axisline,->] (.3,1.29)--(5.97,1.29);
  \draw[axisline,->] (.3,-.08)--(.3,2.99);
  \draw[primary,domain=0:1,samples=130] plot({.3+5.2*\x},{1.29+sin(360*\freq*\x)});
  \draw[second,dashed,domain=0:{1-1/(2*\freq)},samples=130]
        plot({.3+5.2*\x},{1.29-sin(360*\freq*\x)});
  \draw[<->,copper,line width=.8pt] ({.3+1.3/\freq},.32)--({.3+1.3/\freq},2.26);
  \draw[<->,ink] (.3+\cut,-.25)--(5.5,-.25);
  \node[below] at ({.3+.5*(\cut+5.2)},-.28){$\tfrac1{\the\numexpr2*\freq\relax}$};
  \node[txt] at (2.9,3.09){$m=\freq$};
  \node[below right] at (5.57,1.22){$1$};
  \node[below left] at (.3,1.29){$0$};
 \end{scope}}
\end{tikzpicture}
\caption[Small translations of the last derivative]{The
solid curve is the highest derivative in Example~\ref{pl:example}.
The dashed curve reads it a half-period farther to the right.
The horizontal distance shrinks while the vertical distance
marked by the arrow stays equal to two.}\label{fig:translate}
\end{bookfigure}

\begin{remark}
Equation~\eqref{pl:center} compares the nonlinear renormalization
only with its linear prediction based at a tower. We never
use a small Lipschitz constant for $E_i$ on a whole ball
in the strong norm. In contrast \eqref{pl:secant} compares
two arbitrary points of that strong ball, with both sides
of the estimate measured in the weaker norm.
\end{remark}

\leanstep{Separate the lemma on the highest derivative of a
composition from a finite list of lower-order products. Each
product in the second group only requires estimates on
evaluation, multiplication and inversion of scalars bounded
away from zero. Prove a bound on a directional derivative
along a fixed segment into the weak space before using the
mean value inequality.}


\chapter{The local stable set is a graph}\label{ch:plaque}
\chaptermark{The local stable set}
\stab{
\isym{Y}{Y}\isym{h}{h}\isym{k}{k}\isym{P i}{P_i}\isym{U i}{U_i}\isymdef{G i j}{\G_{i,j}}\isym{w}{w}\isymdef{v k}{v_k}\isymdef{b k}{b_k}\isymdef{xi Y}{\xi_Y}%
$Y,\ h,\ k$&A tower, the length of one block in renormalizations and a nonnegative block index. Its level is $kh$.\\
$P_i,\ U_i,\ \G_{i,j}$&The stable and unstable projections and the response at level $i$ to a unit input at level $j$.\\
$w,\ v_k,\ b_k$&The prescribed initial stable component, the deviation at block $k$ and the error input there.\\
$\xi_Y$&The initial unstable component as a function of $w$ on the local stable set.\\
}
\index[subject]{local stable set}%
In this chapter we construct the local stable set of a tower and
show that it is a graph. The splitting allows us to prescribe the
stable component at time zero. The unstable component will be determined by
the requirement that the whole future stay near the tower.
A solution within a small ball will already converge
exponentially. For this implication we only need the
centered estimate of the preceding chapter.

\section{The linear problem on the half-line}
For $r\ge2$ use the supremum norm
$\norm{v}_{\infty,r}=\sup_{k\ge0}\norm{v_k}_r$ on sequences
in $\Bsp^r$. For inputs $b$ the supremum starts at $k=1$.
The linear initial problem is
\begin{equation}\label{pl:linear}
           P_0v_0=w,\qquad
           v_{k+1}-L_{kh}v_k=b_{k+1}\quad (k\ge0).
\end{equation}
The subscript $kh$ on $L$ refers to the first level of a
block. In contrast $v_k$ is indexed by blocks.

\begin{lemma}[Response on the half-line]\label{pl:linearlemma}
\lean{mapping/Universality/JetHalfLine,mapping/Universality/UniformHalfLine,mapping/Universality/TowerResponse,mapping/Universality/HalfLineEstimate,mapping/Universality/WeightedInputs,mapping/Universality/BlockResponse,mapping/Universality/GridProjection,mapping/Universality/GridForcing}
Let $w\in P_0\Bsp^r$ and let $b$ be bounded. There is exactly
one bounded solution of \eqref{pl:linear}. There are
$K\ge1$, $\gamma>0$ independent of $h$ and the tower such
that, with $c_k=\exp(\gamma\min(k,m))$ for each integer
$m\ge0$,
\begin{equation}\label{pl:weighted}
        \norm{cv}_{\infty,r}
           \le K(\norm w_r+\norm{cb}_{\infty,r}).
\end{equation}
These constants can be taken the same for any prescribed
finite list of $r$'s.
\end{lemma}
\begin{proof}
Use Theorem~\ref{lin:dynamics}. The full-line input response
at $i\ge j$ is $\G_{i,j}=T_{i:j}P_j$. For $i<j$ it is
$-(T_{j:i}|_{\ran U_i})^{-1}U_j$. Thus for all $i,j$,
$\norm{\G_{i,j}}\le C_1 e^{-\tau|i-j|}$ with a common
$C_1$ using the uniform projection bounds. Put
\begin{equation}\label{pl:Green}
             v_k=T_{kh:0}w+\sum_{j\ge1}\G_{kh,jh} b_j .
\end{equation}
The series converges absolutely at every index. At $k=0$
each term of the sum is unstable. Between impulses the
response propagates by $L_{kh}$, and the jump at an impulse
is $P_{jh}+U_{jh}=\id$. This verifies the equations.
A bounded homogeneous solution with zero initial stable
part has zero unstable part as well by inverse contraction
in \eqref{lin:dichotomy}. Hence it vanishes.

Choose $0<\gamma<\tau$. Since $c_k/c_j\le e^{\gamma|k-j|}$
and $h\ge1$, multiplication by $c_k$ in \eqref{pl:Green}
costs at most the convergent sum
$C_1\sum_{j\in\Z} e^{-(\tau-\gamma)|j|}$ for the input term.
The initial term is bounded by a constant times $\norm w_r$.
This proves \eqref{pl:weighted}. Take the least exponent and
the largest constant over a finite list.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \draw[axisline,->] (.35,1.92)--(14.55,1.92);
 \foreach \k in {0,...,8}{
  \draw[axisline] (.94+1.54*\k,1.86)--(.94+1.54*\k,1.98);
  \node[below] at (.94+1.54*\k,1.81){$\k$};}
 \foreach \k in {0,...,3}{
   \pgfmathsetmacro{\heightbar}{1.56*pow(.56,3-\k)}
   \draw[second,line width=3pt] (.94+1.54*\k,1.06)--++(0,-\heightbar);}
 \foreach \k in {4,...,8}{
   \pgfmathsetmacro{\heightbar}{1.73*pow(.56,\k-4)}
   \draw[primary,line width=3pt] (.94+1.54*\k,1.96)--++(0,\heightbar);}
 \draw[move,thick] (6.9,-.91) to[out=185,in=-39] (1,.62);
 \draw[orbit,thick] (7.37,3.86) to[out=-5,in=170] (13.4,2.44);
 \node[sea,anchor=west] at (8.14,4.18){Forward on the stable space};
 \node[copper,anchor=west] at (7.1,-.91){Backward on the unstable space};
 \draw[guide] (7.1,.72)--(7.1,3.97);
 \node[txt] at (7.1,4.3){$b_4$};
 \node[txt,anchor=west] at (1,3.19){Initial time at $k=0$};
\end{tikzpicture}
\caption[The effect of a future input]{An input at block
$4$ changes even the initial value. The lengths depict bounds.
The lower bars indicate the minus sign of the backward
response. It changes only the unstable component at zero,
as required by \eqref{pl:linear}.}\label{fig:impulse}
\end{bookfigure}

\section{Exponential capture}
\begin{proposition}[An orbit which stays close]\label{pl:capture}
\lean{mapping/Universality/CaptureMarked,mapping/Universality/CaptureCharts,mapping/Universality/MarkedSequence,mapping/Universality/BlockCharts,mapping/Universality/ExponentialCapture}
For each $s\ge3$ there exist a radius $A_s>0$, a constant\index[subject]{local stable set!exponential capture}
$C_s<\infty$ and $0<\rho_s<1$ independent of the tower
such that the following holds. Suppose a marked future has
the same branches as $Y$ and the deviations of its renormalized
diffeomorphic parts from those of $Y$ stay within $A_s$ in $C^s$ at
every depth. Write $v_0$ for the initial difference. At
each depth $n\ge0$,
\begin{equation}\label{pl:decay}
         \norm{\phi_n-\phi_n(Y)}_s
                  \le C_s\rho_s^n\norm{P_0v_0}_s.
\end{equation}
It suffices to have the bounds at the block beginnings,
with the indicated branches used on the intervening blocks.
\end{proposition}
\begin{proof}
Choose $K,\gamma$ in Lemma~\ref{pl:linearlemma} for
$r=s,s-1$. Take $\epsilon$ so small that
$K e^\gamma\epsilon<1/4$, and then choose $h,A_s$
by Lemma~\ref{pl:block}. For the subsequence of deviations
$v_k$ at levels $kh$ we have \eqref{pl:linear} with
$w=P_0v_0$ and $b_{k+1}=E_{kh}(v_k)$. By \eqref{pl:center},
\[
       \norm{cb}_{\infty,s}\le e^\gamma\epsilon
                                      \norm{cv}_{\infty,s}.
\]
The shift from $k$ to $k+1$ costs exactly the displayed
upper bound on the weight ratio. For every truncation
$m$ the weighted norm is finite, so we may absorb this term
in \eqref{pl:weighted}. This gives
$\norm{cv}_{\infty,s}\le 2K\norm w_s$. For fixed $k$ take
$m\ge k$. We obtain $\norm{v_k}_s\le2Ke^{-\gamma k}\norm w_s$.
Insert the intervening levels using the last assertion of
Lemma~\ref{pl:block}. Take $\rho_s=e^{-\gamma/h}$ and increase
$C_s$ by at most the finite multiplicative cost of those
levels and $\rho_s^{-(h-1)}$.
\end{proof}

\begin{corollary}[A smooth map follows an analytic tower]\label{pl:smooth}
\lean{mapping/Universality/ExponentialTail,mapping/Universality/CaptureTrace,mapping/Universality/JetOffsets,mapping/Universality/TraceSequence,mapping/Universality/CaptureMarked,mapping/Universality/ArbitraryTail}
For each map as in Theorem~\ref{th:univ}, every sufficiently
large $N$ admits a $Y\in\K_\ell$ with the exact combinatorics from
$N$ and exponential comparison \eqref{pl:decay} for
$\phi_{N+n}(f)$ and $\phi_n(Y)$.
\end{corollary}
\begin{proof}
Use Theorem~\ref{per:tail} with a tolerance smaller than
$A_s$ and than the uniform persistence radius for the chosen
block, including its endpoints. The renormalized marked branches
are exactly the continuations used in the proposition. To see
this, at each block use the closeness of all marked endpoints
and local uniqueness of the simple roots in Lemma~\ref{lin:marks}.
Apply Proposition~\ref{pl:capture}.
\end{proof}

\section{Construction of the local stable set}
We next need small orbits for all prescribed small stable
components. An orbit constructed in this way will have the
required itinerary. Only afterwards will we show that every
nearby member of the class occurs on this graph.

\begin{theorem}[The local stable set is a graph]\label{pl:graph}
\lean{mapping/Universality/StableGraph,mapping/Universality/GraphMembership,mapping/Universality/BuildGraph,mapping/Universality/ForwardGraph,mapping/Universality/ForwardLetters,mapping/Universality/BlockBall,mapping/Universality/GraphHeight,mapping/Universality/SiteLimit}
Let $s\ge3$. For each $\delta_0>0$ there is $R_0>0$ such\index[subject]{local stable set!graph}
that for every tower $Y$ and every
$w\in P_0\Bsp^s$ of norm at most $R_0$, there is a graph
point
\begin{equation}\label{pl:point}
                \phi_0(Y)+w+\xi_Y(w),\qquad
               \xi_Y(w)\in U_0\Bsp^s,\quad \xi_Y(0)=0 ,
\end{equation}
with a future following all the given marks. It satisfies
\eqref{pl:decay}. The graph obeys
\begin{equation}\label{pl:smallLip}
 \norm{\xi_Y(w')-\xi_Y(w)}_s\le\delta_0\norm{w'-w}_{s-1}.
\end{equation}
The radius and all estimates are uniform on $\K_\ell$.
For $s=12$ all the graph points lie in the corresponding
class $\klass_\kappa$ in $\ambient$.
\end{theorem}
\begin{proof}
First the strong and weak norms on $U_0\Bsp^s$ are uniformly
equivalent. Indeed the line is spanned by $U_0 V_Y$ and
the projections on the two spaces agree by
Theorem~\ref{lin:dynamics}. The numerator of
$\norm{U_0V_Y}_s/\norm{U_0V_Y}_{s-1}$ is uniformly bounded
and the denominator uniformly positive by Theorem~\ref{rk:one}.
Call an upper bound for this ratio $D_s$.

Keep $K,\gamma$ as before and take $\epsilon$ satisfying
the previous bound and $2D_s K^2\epsilon\le\delta_0$.
Choose $h,A$ as in Lemma~\ref{pl:block}, shrinking $A$ so
that the finitely many intervening steps also fall in the
radius of Proposition~\ref{pl:capture}. We make this last
choice to use the same exponential rate even if the block
length has changed. Take $R_0\le A/(4K)$. For a sequence
$z$ with $\norm z_{\infty,s}\le A$, solve \eqref{pl:linear}
with prescribed $w$ and with
$b_{k+1}=E_{kh}(z_k)$. Denote this solution by $v$.
By \eqref{pl:weighted} at $m=0$ and \eqref{pl:center},
\[
                  \norm v_{\infty,s}
                  \le K(\norm w_s+\epsilon A)\le A/2 .
\]
By \eqref{pl:secant} and \eqref{pl:weighted} in order $s-1$,
the distance of the outputs for two input sequences is at
most $K\epsilon$ times the weak supremum distance.

Start the iteration with the zero sequence. Successive
weak differences are bounded by a geometric sequence, so
we get a limit $v$ in the complete weak sequence space.
There is a point to check here. The strong ball was used for
the estimates, and one cannot appeal to its completeness
for this weaker metric. We recover the last derivative
one site at a time.

At site zero, $P_0v_0=w$ by continuity and compatibility.
The weak unstable space is exactly the strong unstable
space, so $v_0$ belongs to $\Bsp^s$. If $u_m\to u$ in
$C^{s-1}$ with $\norm{u_m}_s\le A/2$ and $u\in C^s$, then
$\norm u_s\le A/2$. Indeed the Lipschitz bound $A/2$
for $u_m^{(s-1)}$ passes to the limit, and one can now
differentiate $u^{(s-1)}$. Apply this at zero. Suppose
the conclusion is known through site $k$. For iteration
number $p$ the equations read
\[
       v^{p+1}_{k+1}=L_{kh}v^{p+1}_k+E_{kh}(v^p_k).
\]
Since $v_k$ is in the strong ball, \eqref{pl:secant}
allows passage to the weak limit in the last term.
Thus $v_{k+1}=\mathcal F_{kh}(v_k)$, which belongs to
$\Bsp^s$ by the finite return formulas. Apply the Lipschitz
bound for the last lower derivative once again. This proves
by induction that the limit is a small strong orbit. Its
uniqueness among such orbits with the same initial stable
part follows from the weak contraction estimate.

Set $\xi_Y(w)=U_0v_0$. The zero sequence solves the equations
for $w=0$. For two initial stable data, subtract the equations
and absorb $K\epsilon$ to obtain
\[
           \norm{v'-v}_{\infty,s-1}
                        \le2K\norm{w'-w}_{s-1}.
\]
At site zero in \eqref{pl:Green} only the input sum contributes
to the unstable projection. Hence the weak norm of the
difference of initial unstable components is bounded by
$K\epsilon\norm{v'-v}_{\infty,s-1}$. Multiply by $D_s$
to get \eqref{pl:smallLip}.

Insert the intermediate renormalizations. All the marks persist,
and their infinite list determines the critical itinerary
by Proposition~\ref{real:symbolic}. The diffeomorphic parts at these
sites can be required to satisfy \eqref{per:negative}
strictly and to have repelling fixed endpoints, since the
references do so uniformly. By recurrence and
Lemma~\ref{real:singer} the interior cycles repel.
The marked and usual least returns agree by
Proposition~\ref{real:usual}. Thus \eqref{pl:decay} applies.
For $s=12$ this proves the asserted membership in $\ambient$
and the class.
\end{proof}

\leanstep{In the iteration use a sequence of strong solutions
and its limit in the weak sequence space. Store the equality
of unstable ranges under the inclusion of the two spaces.
Recover strong membership at zero, then induct on the site
as in the proof. In the weighted estimate first bound every
finite truncation of the weights. This avoids using the desired
decay to justify convergence of a weighted series.}


\chapter{The local stable set is the local topological class}\label{ch:compare}
\chaptermark{Stable set and topological class}
\stab{
\isym{Y}{Y}\isym{phi}{\phi_*}\isymdef{V Y}{V_Y}\isymdef{P 0}{P_0}\isymdef{U 0}{U_0}\isym{xi Y}{\xi_Y}\isymdef{pi Y}{\pi_Y}\isym{z}{z}\isym{t}{t}\isymdef{sim}{\sim}%
$Y,\ \phi_*,\ V_Y$&A tower, its initial diffeomorphic part and the direction with unit slope there.\\
$P_0,\ U_0,\ \xi_Y$&The two projections and the nonlinear unstable component over the stable space.\\
$\pi_Y$&The scalar coefficient of the unstable projection in the basis $U_0V_Y$.\\
$z,\ t$&A displacement from $\phi_*$ and a parameter on the line through that displacement parallel to $V_Y$.\\
$\sim$&Exponential comparison of diffeomorphic parts along the entire future at a common rate.\\
}
\index[subject]{local stable set!is the local topological class}\index[subject]{topological class}%
In this chapter we prove that, near a tower, the local stable set
is the topological class. The local stable set lies in a single
class of itineraries. To reverse the inclusion we face a possible first departure.
An initial point could have the prescribed signs, follow the
tower for many steps, then leave the neighborhood where our
estimates apply. To deal with such a point we shall use only
what we know about the two graphs at time zero.

\section{Intersection with transversal lines}
In this chapter use $s=12$. Since $U_0V_Y$ spans the
unstable line, define the continuous linear functional
$\pi_Y$ on $\Bsp^{12}$ by
\[
                  U_0z=\pi_Y(z)U_0V_Y .
\]
In particular $\pi_Y(V_Y)=1$. By Theorems~\ref{lin:dynamics}
and~\ref{rk:one} there is a common $M\ge1$ bounding
$\norm{\pi_Y}$, $\norm{P_0}$ and $\norm{V_Y}_{12}$.
We will exploit that $\xi_Y$ may be taken arbitrarily flat
by shrinking its domain as in Theorem~\ref{pl:graph}.

\begin{proposition}[Uniform identification]\label{pl:identify}
\lean{mapping/Applications/UniformGraphs,mapping/Universality/UniformIdentification,mapping/Universality/IdentifyNear,mapping/Universality/GraphEquation,mapping/Universality/ProjectedHeight,mapping/Universality/ScalarAxis,mapping/Universality/AnchoredDirection}
For some $r_*>0$ independent of $Y$, every\index[subject]{topological class!identification with the stable set}
$\phi_*+z\in\klass_\kappa$ with $\norm z_{12}<r_*$ lies
on the local stable set of $Y$. Here $\kappa$ is the combinatorics
of $Y$. In particular
\begin{equation}\label{pl:uniform}
 \norm{\phi_n(\phi_*+z)-\phi_n(Y)}_{12}
                 \le C\rho_{12}^n\norm z_{12},\qquad n\ge0 ,
\end{equation}
where on the left we identify a diffeomorphic part with its normalized
map when taking renormalizations.
\end{proposition}
\begin{proof}
Use \eqref{pl:smallLip} with $\delta_0$ so small that
$M^3\delta_0\le1/4$. Let $R_0$ be the resulting radius.
To place the line $\phi_*+z+tV_Y$ on the local stable set at
some $t$, project onto the two components. The stable
component must be $P_0(z+tV_Y)$. The remaining equation is
\begin{equation}\label{pl:transverse}
        t=\pi_Y\!\left(\xi_Y(P_0(z+tV_Y))\right)-\pi_Y(z).
\end{equation}
Its right side has Lipschitz constant at most $M^3\delta_0$
in $t$ whenever it is defined.

Choose $a_*>0$ so small that $M^2a_*<R_0/2$ and the
segment $|t|\le a_*$ for $z=0$ fits within half the uniform
radius in Proposition~\ref{gr:uniform}. Now take $r_*>0$
so small that $M r_*<R_0/2$, every such displaced segment
stays within that uniform radius, and
$(M+M^2\delta_0)r_*<a_*/2$. Then the right side of
\eqref{pl:transverse} at zero has modulus at most $a_*/2$,
so it sends $[-a_*,a_*]$ into itself. Its fixed point supplies
an intersection with the local stable set, thus an intersection
with $\klass_\kappa$. We already have one at $t=0$. Line
uniqueness from Proposition~\ref{gr:uniform} forces the
fixed point to be zero. Now apply \eqref{pl:decay} and the
uniform bound on $P_0$.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
 \fill[haze] (.48,.22) rectangle (6.33,4.36);
 \draw[axisline,->] (.14,2.1)--(6.67,2.1);
 \draw[axisline,->] (3.2,.05)--(3.2,4.69);
 \draw[primary] (.59,2.53) to[out=-15,in=180] (3.2,2.1)
                  to[out=0,in=197] (6.19,2.66);
 \draw[move,thick] (3.64,.42)--(5.81,4.05);
 \node[hot] at (4.04,1.089){};
 \node[below right] at (4.04,1.07){$z$};
 \node[sea] at (1.51,2.99){$w+\xi_Y(w)$};
 \node[dot] at (4.73,2.25){};
 \node[right,fill=haze] at (5.49,3.52){$V_Y$};
 \node[txt] at (3.31,-.37){Intersect the local stable set};
\end{scope}
\draw[orbit] (6.91,2.38)--(7.6,2.38);
\begin{scope}[shift={(7.72,0)}]
 \fill[haze] (.48,.22) rectangle (6.33,4.36);
 \draw[axisline,->] (.14,2.1)--(6.67,2.1);
 \draw[axisline,->] (3.2,.05)--(3.2,4.69);
 \draw[primary] (.59,2.53) to[out=-15,in=180] (3.2,2.1)
                  to[out=0,in=197] (6.19,2.66);
 \draw[move,thick] (3.64,.42)--(5.81,4.05);
 \node[hot,inner sep=2.2pt] at (4.73,2.25){};
 \node[above left] at (4.65,2.35){$z$};
 \node[txt,align=center] at (3.31,-.37){If $z$ has the itinerary, $t=0$};
 \node[sea] at (1.77,3.19){$\klass_\kappa-\phi_*$};
\end{scope}
\end{tikzpicture}
\caption[Projection along a tilted direction]{A section with
the stable space horizontal. On the left $z$ is arbitrary.
The contraction solves for the intersection along a direction
which need not be the unstable line. On the right the line
already meets the class at $z$. The newly found point must
be $z$ itself.}\label{fig:tilt}
\end{bookfigure}

\begin{remark}[Order of the argument]
We first obtained the local stable set from small orbits. We
then used the sign of the variation along a line to exclude
a second point of the class on the line. At no stage have
we assumed that equality of the future symbols makes a pair
of orbits stay close.
\end{remark}

\section{A neighborhood of an arbitrary member of the class}
Fix an arbitrary bounded combinatorics $\kappa$. For two diffeomorphic parts
$\phi,\widetilde\phi\in\klass_\kappa$ write
$\phi\sim\widetilde\phi$ if there is a finite $C$ such that
\[
      \norm{\phi_n(\phi)-\phi_n(\widetilde\phi)}_{12}
                       \le C\rho_{12}^n\quad(n\ge0).
\]
This is an equivalence relation by the triangle inequality,
with exactly the same rate for all comparisons. We emphasize
that $C$ may depend on the two diffeomorphic parts.

\begin{proposition}[Openness inside an arbitrary class]\label{pl:open}
\lean{mapping/Applications/EntryGraphs,mapping/Universality/OpenClasses,mapping/Universality/ItineraryTail,mapping/Universality/JetComparison,mapping/Universality/ClassData,mapping/Universality/ContinuousReturns,mapping/Universality/ReturnCoincidence,mapping/Universality/ClassTrace}
Each equivalence class of $\sim$ is relatively open and
closed in $\klass_\kappa$.
\end{proposition}
\begin{proof}
Let $\phi$ be any member. By Theorem~\ref{per:tail} choose
one depth $N$ and one tower $Y$ with the combinatorics of $\phi$
from $N$ and with
$\norm{\phi_N(\phi)-\phi_0(Y)}_{12}<r_*/3$. All the first
$N$ marks of $\phi$ are repelling and persist nearby by
Lemma~\ref{lin:marks}. For nearby members of $\klass_\kappa$
these are their actual marks by Proposition~\ref{real:usual}.
Thus for all such $\widetilde\phi$ in a sufficiently small
neighborhood,
\[
   \norm{\phi_N(\widetilde\phi)-\phi_N(\phi)}_{12}<r_*/3.
\]
Both diffeomorphic parts at depth $N$ belong to the auxiliary space
there by closeness to the tower, decreasing $r_*$ if needed
using \eqref{per:negative}. Both have its itinerary. Apply
Proposition~\ref{pl:identify} to each and add the estimates.
To count from the original time, multiply the constant by
$\rho_{12}^{-N}$ and enlarge it for the first $N$ renormalizations.
This proves relative openness. Every other equivalence class
is relatively open by the same argument, proving relative
closedness.
\end{proof}

\begin{remark}[A combinatorics with no repeated block structure]
Only the tail starting at the chosen $N$ was used for this
point. The next point may use another time and another tower.
We require neither a return of a combinatorics to itself nor a path
of common length for the whole class. The remaining task is
to rule out a separation which puts two diffeomorphic parts of towers in
different relatively open and closed sets.
\end{remark}

\leanstep{In \eqref{pl:transverse} the unknown is a scalar.
Using the norm of the unstable projection divided by the norm
of a continuous nonvanishing vector gives a bound on $\pi_Y$
without choosing coordinates on a varying bundle. In the
openness lemma, package the comparison across a finite time
shift as a separate lemma with a changed prefactor.}


\roadstage{part:global}{Convergence of renormalization for arbitrary bounded combinatorics}{
\stab{
\isym{kappa}{\kappa}\isym{C kappa}{\klass_\kappa}\isym{omega}{\omega}\isymdef{Z omega}{Z_\omega}%
$\kappa,\ \klass_\kappa$&An infinite list of bounded prime types and its critical topological class in the auxiliary space.\\
$\omega,\ Z_\omega$&A finite critical word ending with its first zero and the diffeomorphic parts realizing that word.\\
}
Place two towers in the same topological class. We can compare
nearby points of the class, but the two towers may be far
apart. How can one bring local estimates to bear on them?

A useful detour is to draw paths \emph{outside} the class.
The critical relations along such paths have finite periods.
We will join maps with the same finite critical relation,
then join the two towers through each of the two open sides.
A square spanned by those paths will rule out a separation
of the two towers inside the class.}{
\routegraph{Finite orbits}{Use the critical cycle as a set of interpolation nodes. Keep expansion between small intervals about the nodes.}
{Two sides}{Change coordinates to restore negative Schwarzian. Each side of the infinite word becomes accessible by paths.}
{The whole shift}{Compactness makes the comparison uniform on pairs of towers. Shift the starting time into the past to obtain uniqueness.}}


\chapter{Maps with a periodic critical point of prescribed itinerary}\label{ch:finite}
\chaptermark{Periodic critical points}
\stab{
\isym{X}{\ambient}\isym{phi}{\phi}\isym{f}{f}\isym{p}{p}\isym{x j}{x_j}\isym{omega}{\omega}\isym{Z omega}{Z_\omega}\isym{w}{w}\isym{v}{v}\isymdef{w j}{w_j}\isymdef{T j}{T_j}\isymdef{T j}{T_j'}%
$\ambient,\ \phi,\ f$&The space of \eqref{eq:ambient}, a diffeomorphic part and its map $\phi\circ Q$.\\
$p,\ x_j,\ \omega,\ Z_\omega$&Least critical period, the image at time $j$, the word of signs through period $p$ and its class in $\ambient$.\\
$w,\ v$&A coordinate for the ambient space and a density used to change the metric of a single map.\\
$w_j,\ T_j,\ T_j'$&A weight at the $j$th orbit point, a small interval about it and the concentric interval of half the length.\\
}
\index[subject]{periodic critical point}%
Take a map whose critical point has least period $p$. Its finite list of signs determines
the order of the whole cycle, including the order of
the absolute values. Moving these positions independently
would be simple for general increasing diffeomorphic parts. We want
negative Schwarzian on every regular branch, and prescribing
values does not by itself give us that inequality.

We will obtain a path in three stages. First change the
metric for each end map so it expands in one step between
small intervals around the critical orbit. Next interpolate
the data of the intervals and their images. Last, restore
the Schwarzian inequality along this path. We will use the
expansion already present along the path to do this.

\section{The ambient coordinate}
There is a useful contrast between the ambient space and
the class in which we seek a path. The former becomes convex
in a single coordinate.

\begin{lemma}[A convex model for the auxiliary space]\label{side:ambient}
\lean{mapping/Universality/AmbientIff,mapping/Universality/AmbientTopology,mapping/Universality/ConvexModel}
The map $\phi\mapsto w=(\phi')^{-1/2}$ identifies
$\ambient$ homeomorphically with the convex open subset of
$C^{11}(J)$ given by
\begin{equation}\label{side:convex}
 \begin{gathered}
   w>0,\qquad w(1)<\sqrt\ell,\qquad
                       \int_0^1 w(t)^{-2}\,\dd t<2,\\
       t^2 w''(t)+\frac{\ell^2-1}{4\ell^2}w(t)>0
                         \qquad (0\le t\le1).
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
The inverse sends $w$ to
$\phi(t)=1-\int_t^1 w(u)^{-2}\,\dd u$.
Both operations are continuous in the indicated norms by
the chain rule on functions with range in a compact
subinterval of $(0,\infty)$ locally. Differentiating twice
gives $\Sch\phi=-2w''/w$. Now use \eqref{per:negative}
and multiply by $w$ to obtain the last strict inequality.
At $t=0$ it holds automatically. The integral condition
is convex because $x\mapsto x^{-2}$ is convex on the
positive axis. The other conditions are strict linear
inequalities. Pointwise strictness is open here by
compactness of $J$.
\end{proof}

\begin{remark}
If we had imposed $\phi(0)<0$ on all of $\ambient$, the
integral in \eqref{side:convex} would also have to exceed
one. This explains the choice made in \eqref{eq:ambient}.
Every infinitely renormalizable map in our comparison still
has a negative critical value.
\end{remark}

\section{The order of the interpolation nodes}
Write $x_j=f^j(0)$ with indices read modulo $p$ when the
critical point is periodic. For a word
$\omega=(\sgn x_1,\ldots,\sgn x_{p-1},0)$ with no earlier
zero, denote by $Z_\omega$ its realization set in $\ambient$.
In this part the letter $\omega$ without a subscript denotes
a finite target, and we use the subscripted signs of a target
when comparing individual positions.

\begin{theorem}[Connecting one finite relation]\label{side:finite}
\lean{mapping/Universality/FinitePaths,mapping/Universality/AmbientArc,mapping/Universality/ThreeEdges,mapping/Universality/ModifyInput,mapping/Universality/AuxiliaryPath,mapping/Universality/SidePaths}
For every realized finite word $\omega$, any two members\index[subject]{periodic critical point!paths with fixed itinerary}
of $Z_\omega$ can be joined by a continuous path in $Z_\omega$
in the $C^{12}$ norm of diffeomorphic parts.
\end{theorem}

We prove the theorem through Chapter~\ref{ch:restore}.
Throughout these chapters we may use auxiliary maps satisfying
all conditions of \eqref{eq:ambient} except the Schwarzian
inequality. They have the chosen critical word. When $p=1$
the only critical relation is $\phi(0)=0$, and the same
constructions work with one central interval.

\begin{lemma}[Finite order and transversality]\label{side:nodes}
\lean{mapping/Universality/TransverseRelation,mapping/Universality/CriticalMotion,mapping/Universality/LastInput,mapping/Universality/FoldedNodes,mapping/Universality/PeriodicNodes,mapping/Universality/MovingPrimitive}
The word determines the order of the points $x_j$ and of
their moduli $|x_j|$, $0\le j<p$. In each list all positions
are distinct. The derivative of the critical relation
$\phi\mapsto f^p(0)$ is nonzero along its zero set of least
period $p$.
\end{lemma}
\begin{proof}
Advance two distinct time labels until their signs differ.
This happens in a period since only one time label has
sign zero. At that time their order is known. Pull the
order backwards, reversing it exactly on the decreasing
branch. Evenness and strict increase of the diffeomorphic part give
\[
               |x_i|<|x_j|\ \Longleftrightarrow\
                            x_{i+1}<x_{j+1}.
\]
Two equal moduli would give the same successor. No modulus
is one because one is fixed and the cycle contains zero.
For a variation $V(1)=0$, differentiation along this finite
orbit gives
\[
     \sum_{j=0}^{p-1}(f^{p-1-j})'(x_{j+1})\,V(|x_j|^\ell).
\]
The first input is fixed, and subsequent inputs before
time $p$ avoid the critical point. Prescribe a smooth $V$
equal to one at $|x_{p-1}|^\ell$, zero at all other inputs
and at one. The sum is one.
\end{proof}

\section{A metric for the two endpoint maps}
We say a map has expansion away from zero if for every
open neighborhood $D$ of zero there are $A>0,\lambda>1$
such that
\begin{equation}\label{side:exp}
 |(f^n)'(x)|\ge A\lambda^n
       \quad\text{if }f^i(x)\notin D\quad(0\le i<n).
\end{equation}
Decrease $A$ to at most one to include $n=0$. Every member
of $Z_\omega$ has this property by Lemma~\ref{real:singer}
and Corollary~\ref{real:twoexp}. Only the marked cycle
can fail to repel.

\begin{lemma}[Expansion in one step between marked intervals]\label{side:metric}
\lean{mapping/Universality/OneStepMetric,mapping/Universality/ContractingBoxes,mapping/Universality/SmoothBoxMetric,mapping/Universality/ExpandingMetric,mapping/Universality/CycleDeformation,mapping/Universality/PulledJets,mapping/Universality/CoordinateFactor,mapping/Universality/CycleExpansion}
For a map in $Z_\omega$ there is a smooth increasing odd
diffeomorphism $h:I\to I$ linear near zero and a disjoint
collection of intervals $T_j$ about $x_j$ and their
reflections about zero, counting $T_0$ just once, with
the following properties. Write $g=hfh^{-1}$, and $T$ for
the union of these intervals.
\begin{enumerate}
\item Each $h(\pm T_j)$ maps into the interior of $h(T_{j+1})$.
\item Outside $\Int h(T)$ one has $|g'|>1$.
\item On $T_j$ away from $x_j$,
\[
         |h(f(x))-h(x_{j+1})|<\tfrac12|h(x)-h(x_j)|.
\]
\end{enumerate}
There is a path from $f$ to $g$ in the auxiliary maps,
preserving the word and \eqref{side:exp}.
\end{lemma}
\begin{proof}
Use time order for the next construction. Set $w_0=1$.
In the order $j=p-1,\ldots,1$ choose
$w_j=32(1+|f'(x_j)|)w_{j+1}$, with $w_p=w_0$.
For $d_0>0$ small the intervals
\[
       T_j=[x_j-d_0/w_j,x_j+d_0/w_j]
\]
and their reflections are disjoint in $(-1,1)$ apart from
the repetition at zero. By continuity and $f'(0)=0$ we may
require
\[
             w_{j+1}|f'(x)|<w_j/16\qquad(x\in T_j)
\]
also at $j=0$. Evenness and the mean value inequality
send each $\pm T_j$ inside the concentric half $T'_{j+1}$.

We seek an even smooth density $v>0$ constant near zero
with
\begin{equation}\label{side:density}
 \begin{aligned}
 v(x)&< |f'(x)|\,v(f(x)) &&(x\notin\Int T),\\
 v&<2w_j &&\text{on }T_j,\qquad
                  v>w_j/2\quad\text{on }T'_j .
 \end{aligned}
\end{equation}
Choose an even positive continuous $a$ equal to $|f'|$
off $\Int T$ and at least $2w_j/w_{j+1}$ on $\pm T'_j$.
One may use this last constant there and interpolate linearly
on each remaining collar. Choose $v_0>0$ continuous and even,
equal to $w_j$ on $\pm T_j$ by interpolation in the gaps.
Put $a_n(x)=\prod_{i=0}^{n-1}a(f^i(x))$, $a_0=1$.
Until first entry into $T$ the product grows at least as
in \eqref{side:exp} for $D=\Int T$. The first step from
$T$ costs at most a fixed factor since $\min a>0$.
From the next step onwards the orbit is in the concentric
halves. The successive lower bounds $2w_j/w_{j+1}$
telescope to at least $2^k\min w_j/\max w_j$ over $k$
steps. Thus $a_n(x)\ge C\min(\lambda,2)^n$ for some
$C>0$ independent of $x,n$.

Take $1<\mu<\min(2,\lambda)$ and set
\[
            v_*(x)=\min_{n\ge0}\mu^{-n}a_n(x)v_0(f^n(x)).
\]
Uniform growth reduces this to a minimum of finitely many
positive continuous functions. The result is even, bounded
above by $v_0$, and equals $w_j$ on each $\pm T'_j$, by
telescoping starting there. Shifting the index of the
minimum gives $\mu v_*(x)\le a(x)v_*(f(x))$.
Consequently \eqref{side:density} holds with strict margins.
Extend constantly past the ends of $I$ and smooth by an
even nonnegative kernel of integral one with sufficiently
small support. Uniform approximation preserves the margins
and leaves the density constant near zero.

Define $h(x)=\int_0^x v/\int_0^1 v$. The derivative of
$g$ at $h(x)$ is $f'(x)v(f(x))/v(x)$, giving (ii).
For (iii), at least half of the segment from $x_j$ to $x$
is in $T'_j$. Hence the ratio in question is bounded by
\[
           \frac{2w_{j+1}|f(x)-x_{j+1}|}
                          {(w_j/4)|x-x_j|}<\frac12 .
\]
The inclusion (i) already held before changing coordinates.

Use the conjugacies $h_t=(1-t)\id+t h$, $0\le t\le1$.
They preserve signs and multipliers. They preserve
\eqref{side:exp} by taking the inverse image of the
neighborhood and multiplying the derivative of an iterate
by the ratio of two derivatives of $h_t$, bounded above
and below. The new diffeomorphic part is
\begin{equation}\label{side:factor}
      s\longmapsto h_t\big(\phi([h_t^{-1}(s^{1/\ell})]^\ell)\big).
\end{equation}
Near zero the inner argument is linear in $s$ on a common
neighborhood for the whole path. Away from zero composition
and inversion are continuous in the indicated norms. This
gives the required $C^{12}$ path of diffeomorphic parts.
\end{proof}

\leanstep{Use a finite cyclic index type for the orbit, with a
separate linear order for the absolute values. In the minimum
defining $v_*$, first prove the existence of a common last
index from the exponential lower bound. A minimum over that
finite range is enough for continuity. To prove the shifted
inequality also compare with the term one past the last index,
using the lower bound which discarded it.}


\chapter{Interpolation along a path of periodic critical orbits}\label{ch:interpolate}
\chaptermark{Interpolation}
\stab{
\isymdef{r i}{r_i}\isym{y i}{y_i}\isymdef{J i}{J_i}\isym{a i}{a_i}\isym{b i}{b_i}\isym{B i}{B_i}\isymdef{Y e}{Y(e)}\isym{m}{m}\isymdef{q}{q_*}\isym{L}{L}%
$r_i,\ y_i$&The $i$th modulus in increasing order and its signed successor, beginning with $r_0=0$.\\
$J_i,\ a_i,\ b_i,\ B_i$&A marked interval about $r_i$, its endpoints and the signed interval about $y_i$ which receives its image.\\
$Y(e)$&The prescribed output at a node $e$ of the interpolation.\\
$m,\ q_*,\ L$&The desired average derivative on a piece, a common small derivative and a common large one.\\
}
In this chapter we carry out the second stage of the construction
of Chapter~\ref{ch:finite}, the interpolation of the data of the
intervals and of their images. The new coordinate in
Lemma~\ref{side:metric} lets us interpolate by inequalities on the \emph{first} derivative
and on secants. In particular the conditions on the positions
and values of the nodes will be linear. This is why we
interpolate on the positive phase interval before writing the
result in the coordinate of the diffeomorphic part.

\section{The marked data form a convex set}\index[subject]{interpolation of periodic orbits}
We now use the order of the moduli. Given one of the
conjugated endpoint maps $g$, write
$0=r_0<r_1<\cdots<r_{p-1}<1$ for the moduli of the
critical orbit and $y_i=g(r_i)$ for their successors, with
sign. Lemma~\ref{side:nodes} determines the permutation
and the signs in the list $y_i$. It is a strictly increasing
list, and each $y_i$ is a prescribed $\pm r_k$, including
zero. Set $r_p=y_p=1$ as a final interpolation node outside
the cycle.

On the positive half of the phase interval mark
\[
 J_0=[0,b_0],\qquad
 J_i=[a_i,b_i],\quad a_i<r_i<b_i\quad(1\le i<p),
                  \qquad a_p=1 .
\]
Require $b_0>0$ and $b_i<a_{i+1}$ for $0\le i<p$.
Here $a_i$ denotes the left endpoint in this finite
interpolation, with no renormalization scale involved.
The corresponding receiving interval is $B_i=\sgn(y_i)J_k$
when $r_k=|y_i|>0$, and $B_i=[-b_0,b_0]$ when $y_i=0$.
We prescribe values $Y(e)$ at every endpoint and at
$r_i$, with $Y(r_i)=y_i$ also for $i=p$. Require strict
increase of all values in the order of the nodes, and
\begin{align}
 Y(e)&\in\Int B_i,\qquad |Y(e)-y_i|<|e-r_i|
              &&(e\in\partial J_i,\ e\ne r_i),\label{side:enddata}\\
 Y(a_{i+1})-Y(b_i)&>a_{i+1}-b_i
              &&(0\le i<p).\label{side:gaps}
\end{align}
Every condition is linear in the free positions and values,
since the signs of the differences in \eqref{side:enddata}
are fixed. Taking $J_i$ from the positive halves of the
family $h(T)$ in Lemma~\ref{side:metric} and $Y(e)=g(e)$
gives data satisfying all these strict inequalities.
For the gap inequality integrate $g'>1$. Thus the straight
segment of data between the two maps is admissible.

\begin{bookfigure}
\begin{tikzpicture}[x=11cm,y=3.63cm]
 \foreach \aa/\bb in {0/.05,.22/.43,.635/.865}{
   \fill[haze] (\aa,-.97) rectangle (\bb,1.04);}
 \draw[axisline,->] (0,-.97)--(0,1.12);
 \draw[axisline,->] (-.02,0)--(1.06,0);
 \draw[guide] (0,-.77)--(.77,-.77);
 \draw[guide] (0,.32)--(.77,.32);
 \foreach \x/\y in {.32/0,.77/.32,1/1}{\draw[guide] (\x,-.97)--(\x,\y);}
 \draw[primary] (0,-.77)--(.05,-.762);
 \draw[second] (.05,-.762)--(.22,-.016);
 \draw[primary] (.22,-.016)--(.32,0)--(.43,.0176);
 \draw[second] (.43,.0176)--(.635,.2984);
 \draw[primary] (.635,.2984)--(.77,.32)--(.865,.3352);
 \draw[second] (.865,.3352)--(1,1);
 \foreach \aa/\bb in {0/-.77,.32/0,.77/.32,1/1}{
   \node[dot] at (\aa,\bb){};}
 \foreach \aa/\bb in {.05/-.762,.22/-.016,.43/.0176,.635/.2984,.865/.3352}{
   \node[hot] at (\aa,\bb){};}
 \draw[axisline] (0,-.97)--(1,-.97);
 \node[left] at (0,-.77){$-r_2$};
 \node[left] at (0,.32){$r_1$};
 \node[left] at (0,0){$0$};
 \node[below] at (.32,-.97){$r_1$};
 \node[below] at (.77,-.97){$r_2$};
 \node[below] at (1,-.97){$1$};
 \node[sea] at (.025,.88){$J_0$};
 \node[sea] at (.325,.88){$J_1$};
 \node[sea] at (.75,.88){$J_2$};
 \node[above] at (1,1){$(1,1)$};
 \node[txt,copper] at (.53,-.48){Gap};
 \draw[move] (.53,-.4)--(.53,.085);
 \node[txt,fill=white,inner sep=1pt] at (.692,-.623){$0\mapsto-r_2\mapsto r_1\mapsto0$};
\end{tikzpicture}
\caption[A three-cycle as interpolation data]{On the positive
phase axis $r_1=0.32$ and $r_2=0.77$. Green secants have slope
$0.16$, and each orange secant has slope greater than one.
The broken line records values at nodes. We still have to
construct a smooth diffeomorphic part through these points.}\label{fig:nodes}
\end{bookfigure}

\begin{lemma}[Conditions within a fiber]\label{side:fiber}
\lean{mapping/Universality/FiberLink,mapping/Universality/ConvexFiber,mapping/Universality/FiberExpansion,mapping/Universality/LayoutOrbit,mapping/Universality/MarkedMinimum,mapping/Universality/TerminalExpansion}
For fixed data \eqref{side:enddata}--\eqref{side:gaps}
consider normalized increasing diffeomorphic parts interpolating all
$Y(e)$ in the phase coordinate, satisfying
\begin{equation}\label{side:fib}
 \begin{aligned}
   |g(x)-y_i|&<|x-r_i|&& (x\in J_i,\ x\ne r_i),\\
   g'(x)&>1&& (b_i\le x\le a_{i+1}).
 \end{aligned}
\end{equation}
This is a convex set of diffeomorphic parts. Every such map has the
given finite word, a repelling fixed endpoint and expansion
\eqref{side:exp}.
\end{lemma}
\begin{proof}
The values $g(x)=\phi(Q(x))$ and derivatives
$g'(x)=\phi'(Q(x))Q'(x)$ are linear in $\phi$. This gives
convexity. The values at the centers prescribe the orbit,
including all signs. The last closed gap includes one.

By monotonicity and \eqref{side:enddata}, every marked
interval and its reflection map inside the receiving interval.
The distance to the corresponding signed center decreases
strictly until a center is reached. For any neighborhood $D$
of zero every orbit entering these closed intervals must
visit $D$ within a bounded number of further steps. In detail,
the successive distances tend to zero. Otherwise their
positive limit, on a subsequence with the same center and
converging positions, would give equality of two consecutive
distances by continuity. The receiving intervals follow the
cycle and hence visit the central one within $p$ steps.
The sets $g^{-j}(D)$ therefore form an open cover of the
compact union of the marked intervals and their reflections.
Take a finite subcover.

Outside the interiors the derivative has modulus bounded
below by some $\lambda>1$ by compactness of the finitely
many gaps. On the complement of $D$ it has a positive
minimum if that complement is nonempty. For a segment
avoiding $D$ only a bounded final number of steps after
first entry into the marks can require this latter bound.
Decrease the prefactor to cover those steps. This proves
\eqref{side:exp}, even though the interpolated maps have
yet to satisfy the Schwarzian inequality.
\end{proof}

\section{Fitting the derivative}
We now give a construction on the entire compact segment of
data. Ratios of lengths on its finitely many subintervals
vary in compact subsets of the indicated open ranges.
Thus we may choose common bounds even if a gap is very
small at one end of the segment.

\begin{proposition}[Interpolation on the segment]\label{side:pathH}
\lean{mapping/Universality/AuxiliaryPath,mapping/Universality/FittingSegment,mapping/Universality/FactorSegment,mapping/Universality/FilledFactor,mapping/Universality/FilledPhase,mapping/Universality/MeetingGerms,mapping/Universality/BendingSecants,mapping/Universality/GapProfile,mapping/Universality/InterpolatedData,mapping/Universality/MetricFiber}
Two members of $Z_\omega$ can be joined by a continuous
path of auxiliary diffeomorphic parts with the given critical word
and expansion \eqref{side:exp} at each point of the path.
\end{proposition}
\begin{proof}
For a half of a marked interval from $r_i$ to an endpoint
$e\ne r_i$, prescribe the average derivative
\[
                m=\frac{Y(e)-y_i}{e-r_i}\in(0,1).
\]
On each gap the prescribed average is greater than one.
Take $0<q_*<1$ below every prescribed average and $L>1$
above them all along the segment of data.

Use the normalized distance $s=|x-r_i|/|e-r_i|$ from a
center, increasing from zero to one. Choose a smooth
nondecreasing function $\eta$ equal to zero for arguments
at most zero and to one for arguments at least one.
Set
\[
  u_i(s)=
   \begin{cases}q_*s^{\ell-1}&i=0,\\q_*&i>0,\end{cases}
 \qquad
 d_\alpha(s)=u_i(s)+(L-u_i(s))\eta((s-\alpha)/\epsilon_0).
\]
At $\alpha=\epsilon_0$ the average tends to $L$ as
$\epsilon_0\downarrow0$. At $\alpha=1-2\epsilon_0$ it
tends to the average of $u_i$, at most $q_*$. Fix a common
small $\epsilon_0$ so these two averages bracket all the
required values on marked pieces. For averages $m_+>m>m_-$
take the combination with coefficient
$(m-m_-)/(m_+-m_-)$ on the first profile. This gives a
nondecreasing derivative as a function of distance from the
center. Its average on any initial portion is at most $m$,
proving the first inequality in \eqref{side:fib}. This works
on both sides because the derivative is taken in the
increasing phase coordinate, irrespective of the direction
in which we measure distance.

In a gap choose $l_*>1$ below every gap average. On the
unit interval make a smooth profile between $l_*$ and $L$,
equal to $L$ near both endpoints and to $l_*$ except on
short end intervals. Make those intervals short enough
that the average is below every gap average. Combine the
profile with the constant $L$ to attain the prescribed
average. This gives the second inequality in \eqref{side:fib}.

Integrate the piecewise derivative, starting with value
$y_0$ at zero. Every prescribed increment has been realized.
The profiles agree with constant $L$ near each outer join
and constant $q_*$ near every nonzero center. Near zero
the derivative is exactly $q_*(x/b_0)^{\ell-1}$, so the
diffeomorphic part there is
\[
          t\longmapsto y_0+
                          \frac{q_*}{\ell b_0^{\ell-1}}\,t .
\]
It has positive derivative also at zero. Elsewhere the
passage to the diffeomorphic part uses only smooth coordinates. The
diffeomorphic parts depend continuously in $C^{12}$ along the whole
segment. Indeed lengths have a positive minimum, the
coefficients of the profile combinations are continuous
and there are uniform neighborhoods of all joins in the
normalized coordinates on which adjacent formulas agree.
This also covers $p=1$, when there is just the central
piece and the last gap.

Start with each of the paths of Lemma~\ref{side:metric}.
The endpoint of such a path belongs to the fiber of its
own data by that lemma. Join it by a straight segment in
the fiber to the interpolating diffeomorphic part just constructed.
The path of interpolating diffeomorphic parts joins the two resulting
maps. Reverse the two steps at the other end. Use
Lemma~\ref{side:fiber} on the fiber segments and on the
interpolation path. This proves the proposition.
\end{proof}

\leanstep{Keep all free data in a finite product of copies of
$\R$. The reference word fixes the successor and its sign.
The condition that one value lie in the interior of a moving
interval is two strict linear inequalities. Compactness of
one segment permits common profile parameters. There is
no need to construct a selection on the space of all data.}


\chapter{Restoring negative Schwarzian derivative}\label{ch:restore}
\chaptermark{Negative Schwarzian derivative}
\stab{
\isym{f}{f}\isym{p}{p}\isym{G}{G}\isym{u}{u}\isym{h}{h}\isymdef{D j}{D_j}\isymdef{B n}{B_n}\isymdef{R n}{R_n}\isym{k}{k}\isymdef{k rho}{k_\rho}%
$f,\ p,\ G$&An auxiliary map along the path, its critical period and the return $G=f^p$ at zero.\\
$u,\ h$&A negative function and an odd change of coordinates with prescribed Schwarzian.\\
$D_j,\ B_n,\ R_n$&The spatial derivative of the $j$th iterate, a weighted sum through time $n-1$ and the sum with a terminal penalty.\\
$k,\ k_\rho$&The inverse change of coordinates and its modification on a small interval around zero.\\
}
\index[subject]{Schwarzian derivative!negative}%
In this chapter we find smooth conjugates of $f$ with negative
Schwarzian. Write $u=\Sch h$ for the Schwarzian of the
coordinate change. Then
\begin{equation}\label{side:conj}
 \Sch(hfh^{-1})(h(x))\,h'(x)^2
       =\Sch f(x)+f'(x)^2 u(f(x))-u(x).
\end{equation}
The right side is affine in $u$. We will first solve a
strict inequality for $u$ and integrate it. A second issue
will remain at zero. A smooth odd coordinate change can
produce a diffeomorphic part which has too few derivatives.

\section{A maximum of finitely many functions}\index[subject]{Schwarzian derivative!restoration of negativity}
\begin{lemma}[A negative potential]\label{side:potential}
\lean{mapping/Universality/NegativePotential,mapping/Universality/WeightedPotential,mapping/Universality/OpenPotential,mapping/Universality/SmoothPotential,mapping/Universality/StoppingPotential,mapping/Universality/UniformPenalty,mapping/Universality/CriticalTurn}
Every map on the path of Proposition~\ref{side:pathH}
admits a smooth even $u<0$ on $I$ with
\begin{equation}\label{side:target}
        \Sch f(x)+f'(x)^2u(f(x))-u(x)<0\qquad(x\ne0).
\end{equation}
Along the path these functions can be chosen continuously
in every $C^k$ norm.
\end{lemma}
\begin{proof}
Fix one map. Put $D_j(x)=(f^j)'(x)$ with $D_0=1$, set
$s_*(x)=\Sch f(x)+1$ for $x\ne0$, and define
\[
 B_n(x)=\sum_{j=0}^{n-1}D_j(x)^2s_*(f^j(x)),\qquad B_0=0.
\]
If one of the $n$ inputs is zero we set $B_n=-\infty$.
The constant one is the strict margin we will use in
smoothing. We first check what happens after an orbit
passes close to zero.

Since the critical point has exact period $p$ all subsequent
positions up to time $p-1$ avoid zero. Thus
$G(x)=a|x|^\ell+O(|x|^{2\ell})$ with $a\ne0$.
The expansion is obtained from a $C^{12}$ function of
$|x|^\ell$ and may be differentiated on the punctured
interval. On a small $D=(-d_0,d_0)$, for $0<|x|\le d_0$,
we have
\begin{equation}\label{side:entry}
 \begin{gathered}
 G(\overline D)\subset D,\quad G(x)\ne0,\quad
 \left|\frac{xG'(x)}{G(x)}\right|\ge\gamma>1,\\
           B_r(x)\le-b/x^2\qquad(1\le r\le p)
 \end{gathered}
\end{equation}
for some $b>0$. In fact the absolute logarithmic derivative
tends to $\ell$ and the first term of the sum has leading
term $-(\ell^2-1)/(2x^2)$ by \eqref{per:negative}. The
remaining inputs stay uniformly off zero and their terms
are bounded. For $n=kp+r$ with $1\le r\le p$, the complete
blocks contribute nonpositive terms, so by the last block
alone,
\begin{equation}\label{side:after}
 B_n(x)\le-b\frac{|(G^k)'(x)|^2}{|G^k(x)|^2}
                      \le-b\frac{\gamma^{2k}}{|x|^2}.
\end{equation}
The last inequality multiplies the $k$ successive
logarithmic derivatives, whose intermediate positions
cancel. Thus $B_n$ tends uniformly to $-\infty$ on $D$.

Before entry use \eqref{side:exp}. If the first $k$ inputs
avoid $D$, apply it to each suffix to get
\[
 |D_j(x)/D_k(x)|\le A^{-1}\lambda^{-(k-j)}\qquad(0\le j<k).
\]
Consequently
\begin{equation}\label{side:before}
      B_k(x)\le K D_k(x)^2,\qquad
      K=A^{-2}\sup_{I\setminus D}\max(s_*,0)
                                \sum_{m\ge1}\lambda^{-2m}.
\end{equation}
This estimate uses the derivative through the entry time
and the Schwarzian only at the preceding inputs.

Choose a terminal penalty $M\ge K+1$ so large that
\[
 R_n(x):=B_n(x)-M D_n(x)^2\le-K-1\qquad(n\ge0,\ x\in D).
\]
For all large $n$ use \eqref{side:after}. For the finitely
many remaining positive $n$ use the same bound sufficiently
near zero. On the remaining compact portion of $\overline D$
no $D_n$ in this finite list vanishes by \eqref{side:entry}
and avoidance of zero during each turn. Thus increasing
$M$ suffices. At $n=0$ we have $R_0=-M$.

If the first $n$ inputs avoid $D$, \eqref{side:before} gives
$R_n\le-D_n^2$. At first entry time $k<n$,
\[
       R_n(x)=B_k(x)+D_k(x)^2R_{n-k}(f^k(x))
                               \le-D_k(x)^2.
\]
All $R_n$ are negative. They tend to $-\infty$ uniformly
on $I$. To see uniformity, first take $k$ large and use
$|D_k|\ge A\lambda^k$, including the case of avoidance
with $k=n$. For bounded $k$ use \eqref{side:before} and
$R_{n-k}\le B_{n-k}\to-\infty$ uniformly on $D$, together
with $|D_k|\ge A\lambda^k$. This includes $k=0$.

It follows that $u_*(x)=\max_{n\ge0}R_n(x)$ is the maximum
of a fixed finite family. It is even, strictly negative
and continuous. For the last point, near an input first
hitting zero at time $j<n$, the derivative $D_j$ does
not vanish and the summand with that index tends to
$-\infty$. The remaining terms are bounded above at fixed
$n$, since $s_*$ is bounded above. Therefore
$\max(-M,R_n)$ extends continuously across the singularity.
The recurrence for the sums yields
\[
        u_*(x)=\max\{-M,\ s_*(x)+f'(x)^2u_*(f(x))\}
                              \qquad(x\ne0).
\]
This gives \eqref{side:target} with margin at least one.

Approximate $u_*$ uniformly by a smooth even function with
error less than both $\min(-u_*)/2$ and
$1/(2+2\norm{f'}_\infty^2)$. For instance approximate by
a polynomial and average it with its reflection. The strict
inequality persists for this choice on a neighborhood of
the parameter. Indeed near zero use \eqref{per:negative}
to dominate all bounded terms, and on the remaining compact
set use continuity. Cover the parameter interval by finitely
many such neighborhoods. For a continuous system of weights,
take distances to their respective complements in $[0,1]$
and divide by their positive sum, using weight one before
normalization for a neighborhood equal to the entire
interval. The weighted sum of the chosen smooth functions
is continuous in every $C^k$ norm. It remains even, negative
and satisfies \eqref{side:target} by affinity.
\end{proof}

\section{A change of output and a change of input}
\begin{lemma}[Integrate the potential]\label{side:integrate}
\lean{mapping/Universality/IntegratePotential,mapping/Universality/IntegratedWeight,mapping/Universality/WeightCurvature,mapping/Universality/VolterraJets,mapping/Universality/TwiceSummed,mapping/Universality/VolterraSeries,mapping/Universality/VolterraBounds}
For $u$ as in Lemma~\ref{side:potential} and $0\le t\le1$
there is an increasing odd smooth diffeomorphism $h_t:I\to I$
with $\Sch h_t=t u$ and $h_0=\id$. It depends continuously
in every $C^k$ norm on both parameters.
\end{lemma}
\begin{proof}
Solve
\[
       w''=-\tfrac12 t u w,\qquad w(0)=1,\qquad w'(0)=0.
\]
For completeness, on $[0,1]$ iterate the integral operator
\[
                 Av(x)=\int_0^x(x-y)(-tu(y)/2)v(y)\,\dd y.
\]
Integration of $y^{2n}(x-y)$ on $[0,x]$ gives
$x^{2n+2}/((2n+1)(2n+2))$. By induction,
\[
              |A^n1(x)|\le(\norm u_\infty/2)^n\frac{x^{2n}}{(2n)!}.
\]
The series $\sum_{n\ge0}A^n1$ therefore converges uniformly.
It solves $w=1+Aw$, and uniqueness follows
by the same factorial bound on iterations of a difference.
It is at least one, since the summands are nonnegative.
Even reflection solves the same equation on the other half.
The equation gives smoothness, and uniform convergence on
the compact parameter set followed by the equation and its
successive derivatives gives continuous dependence. Set
\[
           h_t(x)=\frac{\int_0^x w(y)^{-2}\,\dd y}
                            {\int_0^1 w(y)^{-2}\,\dd y}.
\]
Its derivative is positive. By the formula used in
Lemma~\ref{side:ambient}, $\Sch h_t=-2w''/w=tu$.
\end{proof}

At $t=1$ the exact conjugate has negative Schwarzian.
At either end of the original path the same holds for all
$t$ by \eqref{side:conj} and affinity. However, let
$k=h_t^{-1}$. For $k(x)=\alpha x+\beta x^3+O(x^5)$,
\[
    [k(s^{1/\ell})]^\ell=
          \alpha^\ell s+
          \ell\alpha^{\ell-1}\beta s^{1+2/\ell}
                                 +O(s^{1+4/\ell}) .
\]
For every $\ell>2$ we have $1<1+2/\ell<2$, so the displayed
second term can already cost a second derivative at zero. To treat
all orders, including two, in the same way we arrange linearity of
the input coordinate near zero. We are free to leave the
output coordinate alone.

\begin{lemma}[A local correction in the input]\label{side:modify}
\lean{mapping/Universality/ModifyInput,mapping/Universality/PatchedFactor,mapping/Universality/CanonicalJets,mapping/Universality/PatchOrbit,mapping/Universality/OutsidePatch,mapping/Universality/InsidePatch,mapping/Universality/PatchRadius,mapping/Universality/ScaledInput}
For a common small $\rho>0$ there are modified maps
$F_t=h_t\circ f\circ k_\rho$ with the same critical word
and fixed endpoint multiplier as $f$, with diffeomorphic parts continuous
in the $C^{12}$ norm in both parameters. We have $F_0=f$.
The map $F_1$ has negative Schwarzian on all regular branches.
If $f$ already has this property, every $F_t$ has it.
\end{lemma}
\begin{proof}
Choose a smooth even function $\chi$ between zero and one
equal to one on $[-1/2,1/2]$ and zero outside $(-1,1)$.
With $\alpha=k'(0)>0$ set
\[
 k_\rho(x)=k(x)+\chi(x/\rho)(\alpha x-k(x)).
\]
Oddness gives $\alpha x-k(x)=O(|x|^3)$ and its first three
derivatives are $O(|x|^{3-j})$ for $j=1,2,3$. A derivative
on the cutoff costs a reciprocal power of $\rho$, so on
$|x|\le\rho$ we have
\[
     k_\rho'(x)=\alpha+O(\rho^2),\qquad
     k_\rho''(x)=O(\rho),\qquad k_\rho'''(x)=O(1).
\]
The constants are uniform by compactness of the parameter
square, and $\alpha$ has a positive minimum. Thus $k_\rho$
is an odd increasing diffeomorphism and $\Sch k_\rho$ remains
bounded. Make $\rho$ smaller than every nonzero modulus
$|h_t(x_j)|$ on the square. This is possible since the
word is fixed, with finitely many nonzero signs. For $p=1$
there is no such restriction. Since the correction also
fixes zero, the critical orbit is exactly $h_t(x_j)$.
Near the fixed endpoint we have the exact conjugation,
so the multiplier there is unchanged.

For $0<|x|\le\rho$, use the chain rule to write
\[
 \Sch F_t(x)=
 \big[\Sch f+(t u\circ f)(f')^2\big](k_\rho(x))k_\rho'(x)^2
           +\Sch k_\rho(x)\le -c_0/x^2+C_0'
\]
for some uniform $c_0>0$ and finite $C_0'$. Indeed $u<0$,
\eqref{per:negative} gives the first negative singular term,
and $|k_\rho(x)|$ is comparable with $|x|$. Decrease $\rho$
so that this bound is strictly negative. For $|x|\ge\rho$
use the exact conjugation formula, evaluated at the input
$k(x)$, and \eqref{side:target}. This proves both assertions
about the sign.

Finally the diffeomorphic part of $F_t$ is
\[
     s\longmapsto h_t\big(\phi([k_\rho(s^{1/\ell})]^\ell)\big).
\]
For $0\le s\le(\rho/2)^\ell$ the inner argument is exactly
$\alpha^\ell s$. Thus it is a $C^{12}$ diffeomorphic part of positive
derivative on the whole interval and depends continuously
in that norm on both parameters. At $t=0$ the input and
output coordinates are the identity.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[haze] (1.27,.85) rectangle (12.47,4.15);
\draw[guide] (1.27,.85)--(12.47,.85);
\draw[primary,->] (1.27,.85)--(1.27,4.15);
\draw[primary,->] (1.27,4.15)--(12.47,4.15);
\draw[primary,->] (12.47,4.15)--(12.47,.85);
\foreach \x in {1.27,12.47}{\foreach \y in {.85,4.15}{\node[dot] at (\x,\y){};}}
\foreach \x in {3,4.9,6.8,8.7,10.6}{
  \draw[guide,->] (\x,1.2)--(\x,3.74);}
\node[below] at (1.27,.74){$f_{\rm left}$};
\node[below] at (12.47,.74){$f_{\rm right}$};
\node[txt] at (6.87,4.65){All regular branches have negative Schwarzian};
\node[txt,fill=white] at (6.87,.85){Interpolated path with expansion off zero};
\node[sea] at (.49,2.52){$t$};
\node[txt,fill=haze] at (6.87,2.48){The same finite critical word everywhere};
\node[txt] at (6.87,.13){Position on the path};
\end{tikzpicture}
\caption[Three edges give the desired path]{The bottom edge
satisfies the correct finite relation. Its Schwarzian can have
either sign. The two original endpoints have negative
Schwarzian. Consequently the left, top and right edges of the
modified family give a path entirely in $Z_\omega$.}
\label{fig:schwarzian}
\end{bookfigure}

\begin{proof}[Proof of Theorem~\ref{side:finite}]
Take the interpolated path of Proposition~\ref{side:pathH}.
Apply Lemmas~\ref{side:potential}, \ref{side:integrate}
and~\ref{side:modify} along it. Start at the first map
and increase $t$ from zero to one. Follow the modified
path at $t=1$. At the last map decrease $t$ back to zero.
Lemma~\ref{side:modify} puts every map of these three arcs
in $Z_\omega$ and verifies continuity of the diffeomorphic parts there.
\end{proof}

\leanstep{One can avoid extended-real recursions by defining
$\max(-M,R_n)$ to be $-M$ whenever an input has hit zero.
First prove the formula on segments avoiding zero. Then
use divergence to $-\infty$ at the first critical input to
extend continuity of the clipped expression. For the ODE a
factorial majorant gives existence and parameter dependence
in one construction.}


\chapter{Connecting two maps with the same combinatorics}\label{ch:sides}
\chaptermark{Maps with the same combinatorics}
\stab{
\isym{kappa}{\kappa}\isym{C kappa}{\klass_\kappa}\isym{X kappa pm}{\ambient_\kappa^\pm}\isym{Z omega}{Z_\omega}\isym{A}{A}\isymdef{B}{B'}\isym{F}{F}\isym{H}{H}%
$\kappa,\ \klass_\kappa$&An arbitrary bounded combinatorics and its class of diffeomorphic parts in $\ambient$.\\
$\ambient_\kappa^\pm,\ Z_\omega$&The two strict comparison sets and the class of a finite critical relation.\\
$A,\ B'$&The two pieces of a hypothetical separation of $\klass_\kappa$.\\
$F,\ H$&On the parameter square, a difference of distances and a signed distance to the class.\\
}
In this chapter we connect two infinitely renormalizable maps with
the same bounded combinatorics by paths on each side of their
topological class. Suppose two towers
with the same combinatorics were in different relatively open and
closed pieces of the topological class. One could try to find a path
between them in the class. The crossing argument gives more immediate access
to its complement. We shall join the two diffeomorphic parts through
the positive side and then through the negative side. Every
filling of this pair of paths would have to encounter both
pieces of the separation in an incompatible way.

\section{Open comparisons with a finite word}
We compare two words by the product of preceding signs
times the difference at the first discrepancy, as in
Proposition~\ref{real:symbolic}. A finite word stops at
its first zero. If both words stop together with no earlier
disagreement, they agree. In every other comparison with a
finite word there is a first discrepancy.

\begin{lemma}[Stability at an earlier critical return]\label{side:finiteopen}
\lean{mapping/Universality/FiniteSides,mapping/Universality/CriticalRelation}
For a realized finite word $\omega$ the sets of diffeomorphic parts
strictly above and strictly below $\omega$ are open in
$\ambient$. Their complement is $Z_\omega$.
\end{lemma}
\begin{proof}
Write $p$ for its length. When the changing map has nonzero
sign at the first discrepancy, openness follows by continuity
of the finite orbit, including a discrepancy at time $p$.
Suppose the map instead has first zero at time $m<p$.
Choose an interval about zero on which its $m$th iterate
maps strictly inside and has derivative of modulus less
than $1/3$, with the first $m-1$ images off zero. For all
nearby maps these conditions persist. As in the proof of
Proposition~\ref{real:symbolic}, if the new image at $m$
is nonzero, all subsequent multiples of $m$ have its sign.
The intervening signs repeat the initial block.

The only case to check is the new sign $\omega_m$ itself.
Let $i>0$ be the first index with
$\omega_{m+i}\ne\omega_i$. It exists with $i\le p-m$
because $\omega_p=0$ and $\omega_{p-m}\ne0$.
In a realization of $\omega$ the point $x_{m+1}$ is strictly
greater than the critical value $x_1$. They are distinct
since $m<p$. Pulling back from the discrepancy gives
\[
           \Big(\prod_{j=1}^{i-1}\omega_j\Big)
                         (\omega_{m+i}-\omega_i)>0.
\]
The perturbed word repeats the initial block through time
$m+i$, so its comparison first differs at $m+i$ with
difference $\omega_i-\omega_{m+i}$. Multiplication by the
preceding signs gives comparison sign
$-\prod_{j=1}^m\omega_j$, exactly the sign at a zero
in place of $\omega_m$. Choosing the other nonzero sign
at $m$ gives this same comparison immediately. This proves
openness in every case.
\end{proof}

\section{One finite relation between two comparisons}
\begin{proposition}[Paths on each side]\label{side:paths}
\lean{mapping/Universality/PrimePaths,mapping/Universality/PrimeSides,mapping/Universality/SidePaths,mapping/Universality/FinitePaths}
Each nonempty side $\ambient_\kappa^\pm$ is path connected.\index[subject]{topological class!paths on each side}
\end{proposition}
\begin{proof}
Take $g,h\in\ambient_\kappa^+$, identifying maps with
diffeomorphic parts, and take $N$ larger than their two first discrepancy
indices with the target. The class is nonempty by
Proposition~\ref{real:everypast} and Theorem~\ref{real:compact}.
Follow a path in $\ambient$ from $g$ to the class, using
Lemma~\ref{side:ambient}. Stop at the first contact, which
exists by closedness. The path before contact is entirely
on the positive side by connectedness and openness of both
sides.

On a final subinterval through the contact all the first
$N$ signs agree with the target because they are nonzero
there at contact. Choose a point strictly before contact
in this subinterval. A later sign differs at this point.
If the corresponding critical image is zero take the point
itself. Otherwise that image passes through zero between the
point and the contact by continuity, since at contact it
has the opposite sign. Take the finite word $\omega$ of
this new map up to its \emph{first} zero. This zero occurs
after $N$ and before the path reaches the class.

The whole set $Z_\omega$ lies on the positive side by
the first comparison with $\kappa$. Both $g$ and $h$ are
strictly above $\omega$ because $\omega$ agrees with the
target beyond their discrepant indices. Every member of
$\klass_\kappa$ is strictly below $\omega$. A path from
either map to the class stopped at first contact must
therefore meet $Z_\omega$ strictly before contact, by
Lemma~\ref{side:finiteopen}. Join the two resulting points
inside $Z_\omega$ by Theorem~\ref{side:finite}, and use the
two initial path segments. The whole concatenation lies in
$\ambient_\kappa^+$. Reversing the comparisons proves the
claim for the negative side.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \fill[haze] (.24,1.07)--(13.97,1.07)--(13.97,4.24)--(.24,4.24)--cycle;
 \draw[primary] (.24,1.07)--(13.97,1.07);
 \node[below,sea] at (7.08,.98){$\klass_\kappa$};
 \draw[minor] (.24,2.42) to[out=4,in=181] (4.32,2.54)
        to[out=-1,in=173] (9.79,2.34) to[out=-7,in=182] (13.97,2.55);
 \draw[orchid,line width=2.35pt] (4.32,2.54) to[out=-1,in=173] (9.79,2.34);
 \node[orchid,above] at (7,2.65){$Z_\omega$};
 \draw[move,thick] (2.1,3.82) to[out=-12,in=120] (4.32,2.54);
 \draw[move,thick] (11.8,3.82) to[out=-165,in=65] (9.79,2.34);
 \draw[guide] (4.32,2.54) to[out=-60,in=132](5.2,1.07);
 \draw[guide] (9.79,2.34) to[out=-115,in=55](8.95,1.07);
 \foreach \x/\y in {2.1/3.82,11.8/3.82,4.32/2.54,9.79/2.34}{\node[hot] at (\x,\y){};}
 \node[left] at (2,3.82){$g$};\node[right] at (11.88,3.82){$h$};
 \node[txt] at (6.94,3.84){Positive comparisons};
 \node[txt] at (6.94,.12){Negative comparisons};
\end{tikzpicture}
\caption[A finite bridge on one side]{This diagram records
the order of the comparisons. Choose the finite relation
after both initial discrepancies. Each path to the target
class meets it before first contact. The dashed terminal
arcs are then discarded.}\label{fig:finitebridge}
\end{bookfigure}

\section{A planar intermediate value argument}
We need a version of the two-dimensional intermediate
value property in which some corner signs are allowed to
vanish. Here is a direct finite proof.

\begin{lemma}[Two zero sets in a square]\label{side:square}
\lean{mapping/Universality/Square}
Let $F,H:[0,1]^2\to\R$ be continuous. Suppose $F$ is
strictly negative on the left edge and strictly positive on
the right edge. Suppose $H$ is negative on the open bottom
edge and positive on the open top edge. Then $F$ and $H$
have a common zero.
\end{lemma}
\begin{proof}
Divide the square into $m^2$ equal squares and triangulate
each by the same diagonal. Mark a vertex black if $F\le0$
and white if $F>0$. An edge is mixed if its endpoints have
different colors. Each triangle has either zero or two
mixed edges. In each triangle of the second kind join the
midpoints of its mixed edges by a segment.

At every interior mixed midpoint two segments meet. Boundary
mixed midpoints have degree one. None lie on the left or
right edge. The number on the bottom is odd, because the
color changes an odd number of times between the two ends.
Thus at least one polygonal component goes from the bottom
to the top. Indeed components with endpoints pair those
endpoints, and bottom-to-bottom components can account only
for an even number of bottom midpoints. All midpoints used
on either horizontal edge are interior to that edge.

By the intermediate value theorem $H$ vanishes somewhere
on this polygonal path. The triangle containing this point
has an edge where $F$ vanishes. Thus there are two points,
one in each zero set, at distance at most $\sqrt2/m$.
Use compactness as $m\to\infty$ and continuity to obtain
a common zero.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=.73cm,y=.73cm]
\begin{scope}
 \fill[haze] (0,0) rectangle (8,8);
 \draw[thin,rulegray] (0,0) grid (8,8);
 \foreach \a in {0,...,7}{\foreach \b in {0,...,7}{\draw[rulegray,thin] (\a,\b)--++(1,1);}}
 \draw[axisline] (0,0) rectangle (8,8);
 \draw[second,line width=1.55pt]
(3.5,0)--(3.5,0.5)
(3.5,0.5)--(3.5,1)
(3,1.5)--(2.5,1.5)
(2.5,1.5)--(2.5,2)
(3.5,1)--(3.5,1.5)
(3.5,1.5)--(3,1.5)
(6,1.5)--(5.5,1.5)
(5.5,1.5)--(5.5,2)
(6.5,2)--(6,1.5)
(2,2.5)--(1.5,2.5)
(1.5,2.5)--(1.5,3)
(2.5,2)--(2.5,2.5)
(2.5,2.5)--(2,2.5)
(5.5,2)--(6,2.5)
(6.5,2)--(6.5,2.5)
(6.5,2.5)--(6,2.5)
(1.5,3)--(2,3.5)
(3,3.5)--(2.5,3.5)
(2.5,3.5)--(2,3.5)
(3.5,4)--(3,3.5)
(3.5,4)--(4,4.5)
(5,4.5)--(4.5,4.5)
(4.5,4.5)--(4,4.5)
(5.5,5)--(5,4.5)
(4,5.5)--(3.5,5.5)
(3.5,5.5)--(3.5,6)
(5,5.5)--(4.5,5.5)
(4.5,5.5)--(4,5.5)
(5.5,5)--(5.5,5.5)
(5.5,5.5)--(5,5.5)
(3.5,6)--(4,6.5)
(4.5,7)--(4,6.5)
(4.5,7)--(5,7.5)
(5.5,8)--(5,7.5);
 \foreach \a/\b in {0/0,1/0,2/0,3/0,0/1,1/1,2/1,3/1,0/2,1/2,2/2,6/2,0/3,1/3,0/4,1/4,2/4,3/4,0/5,1/5,2/5,3/5,4/5,5/5,0/6,1/6,2/6,3/6,0/7,1/7,2/7,3/7,4/7,0/8,1/8,2/8,3/8,4/8,5/8}{\fill[ink] (\a,\b) circle[radius=.067];}
 \foreach \a/\b in {4/0,5/0,6/0,7/0,8/0,4/1,5/1,6/1,7/1,8/1,3/2,4/2,5/2,7/2,8/2,2/3,3/3,4/3,5/3,6/3,7/3,8/3,4/4,5/4,6/4,7/4,8/4,6/5,7/5,8/5,4/6,5/6,6/6,7/6,8/6,5/7,6/7,7/7,8/7,6/8,7/8,8/8}{\draw[ink,fill=white] (\a,\b) circle[radius=.067];}
 \node[txt] at (4,8.63){Mixed edges and their midpoints};
 \node[below,copper] at (3.5,-.06){Start};
 \node[above,copper] at (5.5,8.02){};
\end{scope}
\begin{scope}[shift={(11,0)}]
 \draw[axisline] (0,0) rectangle (8,8);
 \fill[haze] (0,3.4) to[out=20,in=205] (4.22,4.09)
        to[out=25,in=159] (8,3.85)--(8,8)--(0,8)--cycle;
 \draw[axisline] (0,0) rectangle (8,8);
 \draw[primary] (0,3.4) to[out=20,in=205] (4.22,4.09)
        to[out=25,in=159] (8,3.85);
 \draw[second] (3.5,0) to[out=83,in=-165] (3.1,3.03)
        to[out=15,in=-88] (4.22,4.09) to[out=92,in=-124] (5.5,8);
 \node[dot,inner sep=2pt] at (4.22,4.09){};
 \node[sea,below] at (1.68,3.47){$H=0$};
 \node[copper,right] at (4.73,5.91){$F=0$};
 \node[txt,rotate=90] at (-.49,4){$F<0$};
 \node[txt,rotate=-90] at (8.49,4){$F>0$};
 \node[txt] at (4,8.63){$H>0$ on the open edge};
 \node[txt] at (4,-.56){$H<0$ on the open edge};
\end{scope}
\end{tikzpicture}
\caption[A bottom-to-top chain of mixed edges]{On the left,
a closed component near the lower right does not affect the
parity count. The long orange path stays within one triangle
diameter of the first zero set. On the right is the simplest
configuration of zero sets. The proof does not assume the
sets are curves.}\label{fig:triangulate}
\end{bookfigure}
\section{Two towers with the same combinatorics}
\begin{theorem}[Comparison for arbitrary combinatorics]\label{side:main}
\lean{mapping/Universality/FutureAgreement,mapping/Universality/TowerPair,mapping/Universality/CenterData,mapping/Universality/CompareCenters,mapping/Universality/AmbientCrossing,mapping/Universality/RestrictCrossing,mapping/Universality/OpenClasses}
If $Y,Z\in\K_\ell$ have the same types at all nonnegative\index[subject]{tower!comparison for arbitrary combinatorics}
indices then $\phi_0(Y)\sim\phi_0(Z)$.
\end{theorem}
\begin{proof}
Let $\kappa$ be the common list. Write $y=\phi_0(Y)$ and
$z=\phi_0(Z)$. If they belonged to different equivalence
classes, take $A$ to be the class of $y$ under $\sim$ and
$B'=\klass_\kappa\setminus A$. By Proposition~\ref{pl:open}
these are disjoint nonempty relatively closed sets in
$\klass_\kappa$, hence closed in $\ambient$.

At each tower center a short positive half of a transverse
line lies entirely in $\ambient_\kappa^+$. It has no second
intersection with the class by line uniqueness, and positive
comparisons occur arbitrarily close to the center by
Lemma~\ref{gr:cross}. The same holds for the negative half
and the other side. Join the positive endpoints by
Proposition~\ref{side:paths} and add the two short segments.
This gives a path $p_+$ from $y$ to $z$ with interior in
$\ambient_\kappa^+$. Do the same in $\ambient_\kappa^-$
to get $p_-$. In the convex coordinate of
Lemma~\ref{side:ambient}, write $\mathcal W(\phi)=(\phi')^{-1/2}$
and fill the square by
\[
   D(s,t)=\mathcal W^{-1}\big((1-t)\mathcal W(p_-(s))
                                  +t\mathcal W(p_+(s))\big).
\]
The two vertical edges are constant, equal to $y$ and $z$.

Use distances in the norm of the diffeomorphic parts and put
\[
 F(s,t)=\dist(D(s,t),A)-\dist(D(s,t),B').
\]
On the left it is strictly negative, on the right strictly
positive. Define $H$ to be the distance from $D(s,t)$ to
$\klass_\kappa$, with positive sign on $\ambient_\kappa^+$,
negative sign on $\ambient_\kappa^-$ and zero on the class.
It is continuous on each open side and continuous at the
class because its absolute value is the distance to the
class. Its signs on the open horizontal edges are opposite.
Lemma~\ref{side:square} gives a common zero. At $H=0$ the
map lies in one of $A,B'$, where one distance is zero and
the other strictly positive. This contradicts $F=0$.
\end{proof}

\begin{remark}[What was needed of the class]
The argument only uses access from both sides at the two
chosen diffeomorphic parts of towers. Relative openness of the asymptotic
classes was proved at \emph{every} point of the topological
class by following a tail. This is why we could work without
first constructing a differentiable path inside an infinite
class, and without returning the itinerary to itself.
\end{remark}

\leanstep{For the square lemma a finite graph suffices at each
mesh. Its vertices are mixed edges and its internal vertices
have degree two. If no connected component met both horizontal
edges then the sum of the numbers of odd-degree vertices over
the components meeting the bottom would be odd, contradicting
the degree sum formula. The checked Lean proof uses a
different construction. We glue local integer-valued
functions on the square. See the lemma on four open sets in
\cite{LeanGuide}.}


\chapter{Uniqueness of the bi-infinite tower}\label{ch:closing}
\chaptermark{Uniqueness of the tower}
\stab{
\isymdef{K ell}{\K_\ell}\isym{sigma}{\sigma}\isymdef{R}{\mathcal R_+}\isym{Y}{Y}\isym{Z}{Z}\isymdef{r}{r_*}\isym{rho s}{\rho_s}\isym{N}{N}\isym{n}{n}%
$\K_\ell,\ \sigma$&The compact family of marked towers and the shift of one level.\\
$\mathcal R_+,\ Y,\ Z$&The compact relation of pairs of towers agreeing in their future types, and its two coordinates.\\
$r_*,\ \rho_s$&The uniform radius for local identification in $C^{12}$ and the rate for an orbit that stays close in $C^s$.\\
$N,\ n$&A starting depth chosen for the two smooth maps and the number of further renormalizations.\\
}
\index[subject]{tower!uniqueness}%
In this chapter we prove that a bi-infinite tower is determined by
its combinatorics. We have proved an exponential comparison for any
pair of towers with the same combinatorics. The constant can still
depend
on the pair. For uniqueness we will start the comparison
farther and farther in the past. A constant that grows
with that choice of starting time could cancel the entire
gain. We first remove this dependence.

\section{A common entry time}
\begin{lemma}[Compactness of the comparison]\label{end:uniform12}
\lean{mapping/Universality/UniformOrders,mapping/Universality/CommonPrefactor,mapping/Universality/CloseTowers,mapping/Universality/TowerObservation}
There is $C_{12}'<\infty$ such that
\begin{equation}\label{end:at12}
          \norm{\phi_n(Y)-\phi_n(Z)}_{12}
                \le C_{12}'\rho_{12}^n\qquad(n\ge0)
\end{equation}
for all $(Y,Z)$ in the relation
\[
 \mathcal R_+=\{(Y,Z)\in\K_\ell^2:\tau_j(Y)=\tau_j(Z)
                                               \text{ for }j\ge0\}.
\]
\end{lemma}
\begin{proof}
The relation is closed by continuity of every type, hence
compact. For each $j\ge0$ the set of pairs in this relation
with $\norm{\phi_j(Y)-\phi_j(Z)}_{12}<r_*$ is relatively
open. These sets cover by Theorem~\ref{side:main}.
A finite subcover supplies an integer $m$ such that every
pair enters at \emph{some} $j\le m$. The entrance time
need not be continuous. From that $j$ the pair still has
the same combinatorics. By \eqref{pl:uniform}, for $n\ge j$ its
distance is at most $C r_*\rho_{12}^{n-j}$. At earlier
times use the diameter $D$ of the initial diffeomorphic parts of towers
in $C^{12}$. Thus we may take
$C_{12}'=\rho_{12}^{-m}\max(D,C r_*)$.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \fill[haze] (1.17,-.08) rectangle (6.24,4.2);
 \draw[axisline,->] (.78,0)--(14.2,0) node[right]{$n$};
 \draw[guide] (1.17,2.85)--(13.8,2.85);
 \node[left] at (1.17,2.85){$r_*$};
 \draw[guide] (6.24,-.09)--(6.24,4.45);
 \node[below] at (1.17,-.09){$0$};
 \node[below] at (6.24,-.09){$m$};
 \draw[slate,thin] (1.17,3.46)--(2.45,2.52);
 \draw[slate,thin] (1.17,3.78)--(2.8,3.36)--(3.8,3.49)--(4.6,2.68);
 \draw[slate,thin] (1.17,3.24)--(2.88,3.95)--(4.5,3.8)--(6.24,2.43);
 \foreach \a/\b in {2.45/2.52,4.6/2.68,6.24/2.43}{
   \draw[sea!75,line width=.94pt,domain=\a:13.68,samples=80] plot(\x,{\b*exp(-.45*(\x-\a))});
   \node[hot] at (\a,\b){};}
 \draw[second,domain=6.24:13.68,samples=70] plot(\x,{3.83*exp(-.45*(\x-6.24))});
 \node[txt] at (3.72,4.68){A finite cover bounds the wait};
 \node[txt,anchor=west] at (8.88,2.08){One exponential bound};
 \draw[move] (10.36,1.84)--(9.64,.91);
\end{tikzpicture}
\caption[The entrance time may vary]{Orange dots represent
successful entrance times of three pairs. The later green
curves illustrate decaying bounds. Shifting the decay estimate
by the largest time in a finite subcover gives the same
upper bound for every pair. No bound on the lengths of paths
in parameter space is used.}\label{fig:uniform}
\end{bookfigure}

\section{A two-sided sequence determines a tower}
\begin{proof}[Proof of Theorem~\ref{th:unique}]
Surjectivity is Proposition~\ref{real:everypast}. Suppose\index[subject]{main theorems!B, uniqueness of towers}
two towers $Y,Z$ have identical types for all integer levels.
Fix any $i\in\Z$. For every $n\ge0$ the pair
$(\sigma^{i-n}Y,\sigma^{i-n}Z)$ belongs to $\mathcal R_+$.
Using Lemma~\ref{end:uniform12} at time $n$ yields
\[
            \norm{\phi_i(Y)-\phi_i(Z)}_{12}
                             \le C_{12}'\rho_{12}^n .
\]
The left side is independent of $n$. Let $n$ tend to infinity.
The two diffeomorphic parts therefore agree at every level. The full
inverses agree on the actual ranges and hence on $I$ by
analytic continuation. By Proposition~\ref{real:usual}
and repulsion, the signed endpoints and lateral branches are
the unique marked ones. Thus $Y=Z$.

The type map, continuous and bijective from a compact space
to the Hausdorff space $\Theta_B^{\Z}$, has continuous inverse.
It intertwines the two shifts, as claimed. In particular the
tower of every word occurs as an actual limit of a single
map by the construction in Proposition~\ref{real:everypast}.
Taking the joint closure has added no extra representative.
\end{proof}

\begin{remark}[A periodic word as a consequence]
When the two-sided list repeats after $p$ positions, the
tower repeats after $p$ levels by uniqueness. If $p$ is the
least symbolic period then no smaller period is possible
for the marked tower. The proof for arbitrary lists was
already complete before making this observation.
\end{remark}

\section{The norm of the original diffeomorphic parts}
\begin{lemma}[Every finite differentiability order]\label{end:every}
\lean{mapping/Universality/UniformOrders,mapping/Universality/TransferEntry,mapping/Universality/CommonPrefactor,mapping/Applications/EntryRank}
For each integer $s\ge3$ there is a uniform $C_s'<\infty$
such that
\begin{equation}\label{end:everys}
     \norm{\phi_n(Y)-\phi_n(Z)}_s\le C_s'\rho_s^n
            \qquad ((Y,Z)\in\mathcal R_+,\ n\ge0)
\end{equation}
with the rate of Proposition~\ref{pl:capture}.
\end{lemma}
\begin{proof}
We first obtain uniform convergence without specifying a rate.
For each fixed integer $l$, the shifted pair at time $n$
has the same type at position $l$ as soon as $n\ge-l$.
If marked distances failed to tend uniformly to zero for
pairs in $\mathcal R_+$, choose pairs and times tending to
infinity with a fixed positive discrepancy. A convergent
subsequence of the shifted pairs has identical limiting
words at all integer positions. This contradicts uniqueness.
By Theorem~\ref{real:compact} this argument applies in
$C^s$ for the diffeomorphic parts, and also to the marked endpoints and
any finite window.

Choose a common depth from which all these differences are
below the radius in Proposition~\ref{pl:capture}, and the
marks of its fixed block lie in the uniqueness neighborhoods
of Lemma~\ref{lin:marks}. Apply that proposition on the tail,
absorbing the uniform projection bound, the diameter of
diffeomorphic parts of towers and the common time shift into $C_s'$. The
same diameter bounds the finitely many earlier times after
another increase of $C_s'$.
\end{proof}

\section{Prescribing the past of a tower}\index[subject]{tower!prescribing the past}

\stab{
\isym{f}{f}\isym{s}{s}\isymdef{W n f}{W_n(f)}\isymdef{d s}{d_s}\isym{Y}{Y}\isymdef{sigma nY}{\sigma^nY}%
$f,\ s$&The initial map and the differentiability order of its diffeomorphic part.\\
$W_n(f)$&The list of marked levels of $f$ seen from depth $n$.\\
$d_s$&The metric of \eqref{real:metric} with the $C^s$ distances on both functions of a level.\\
$Y,\ \sigma^nY$&A completion of the combinatorics of $f$ and the same tower seen from level $n$.\\
}

In Chapter~\ref{ch:plaque} we had to find a tower whose past
would let us start the comparison. We did not yet know
whether the two-sided types determined the tower.
Now that we have Theorem~\ref{th:unique}, how much care
must we take in choosing the past?

Write $W_n(f)$ for the doubly infinite list with the marked
level of $f$ at depth $n+i$ in position $i$. Where that
level is unavailable, repeat the first full marked level.
This convention affects no fixed position at large depths.
A list obtained by this filling need not satisfy the equations
of a tower. Both the list and the tower have a distance in
the product metric $d_s$ used in Theorem~\ref{per:tail}.

\begin{lemma}[Any completion of the combinatorics]\label{end:anypast}
\lean{mapping/Universality/AnyCompletion,mapping/Universality/LateTraces,mapping/Universality/JointLimits,mapping/Universality/Following}
Let $f$ be as in Theorem~\ref{th:univ}. Given $\eta>0$ there
is a depth $N=N(f,s,\eta)$ such that for every $n\ge N$ and
every $Y\in\K_\ell$ with $\tau_j(Y)=\tau_j(f)$ for $j\ge0$,
\[
                  d_s\bigl(W_n(f),\sigma^nY\bigr)<\eta .
\]
In particular, the past of $Y$ can be chosen anew for each $n$.
\end{lemma}
\begin{proof}
Otherwise there are depths $n_k\to\infty$ and completions
$Y^{[k]}$ with distances at least $\eta$. By
Theorem~\ref{real:compact}, pass to a subsequence on which
$W_{n_k}(f)$ converges to a tower in $\Omega(f)$.
Pass to a further subsequence on which $\sigma^{n_k}Y^{[k]}$
also converges. Both limits belong to $\K_\ell$, and all this
convergence holds in $d_s$.

Fix $i\in\Z$. For large $k$ the level $n_k+i$ of $f$ is
available and $n_k+i\ge0$. The two types in position $i$
are then both $\tau_{n_k+i}(f)$. The type is a discrete
coordinate. Hence the two limiting towers agree in this
position. Since $i$ was arbitrary, Theorem~\ref{th:unique}
identifies the two limits. Their distance cannot be at
least $\eta$.
\end{proof}

\begin{corollary}[A common reference]\label{end:reference}
\lean{mapping/Universality/CommonReference,mapping/Universality/ReferenceBounds,mapping/Universality/CompletionMarks,mapping/Universality/CaptureMarked}
For $f$ as in Lemma~\ref{end:anypast} there is a finite
$C(f,s)$ such that for \emph{every} completion $Y$ of its
combinatorics and every $n\ge0$,
\[
            \norm{\phi_n(f)-\phi_n(Y)}_s
                         \le C(f,s)\rho_s^n .
\]
Here $\rho_s$ is the rate of Proposition~\ref{pl:capture}.
\end{corollary}
\begin{proof}
Use the block length of Proposition~\ref{pl:capture}. Make
$\eta$ so small that closeness in $d_s$ puts the diffeomorphic part at
the central level inside the radius of that proposition
and the marked endpoints of the block in the neighborhoods
of Lemma~\ref{lin:marks}. This choice is uniform. There are
only finitely many coordinates under consideration, each
has positive weight in \eqref{real:metric}, and the possible
reference blocks form a compact set. Take $N$ as in the
lemma, beyond the first full level. Hold $Y$ fixed from now
on. At each block starting at or after $N$, the simple roots
are the prescribed continuations, and the diffeomorphic parts stay
within the required radius at every intermediate level.

Apply Proposition~\ref{pl:capture} starting from $\sigma^NY$.
The stable projections are uniformly bounded, as is
$\norm{\phi_N(f)-\phi_N(Y)}_s$. Thus we obtain a bound
$C\rho_s^{n-N}$ for $n\ge N$ with $C$ independent of $Y$.
For $0\le j<N$ the numbers
$\rho_s^{-j}\norm{\phi_j(f)-\phi_j(Y)}_s$ are bounded
uniformly in $Y$ by compactness. Take the maximum of
these bounds and $C\rho_s^{-N}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:univ}]
Extend the common combinatorics of $f$ and $g$ by any past and\index[subject]{renormalization!exponential convergence}\index[subject]{main theorems!A, exponential convergence}
take the tower $Y$ of Theorem~\ref{th:unique} for this list.
For every $n\ge0$, Corollary~\ref{end:reference} gives
\[
\begin{split}
 \norm{\phi_n(f)-\phi_n(g)}_s
   &\le \norm{\phi_n(f)-\phi_n(Y)}_s+
          \norm{\phi_n(g)-\phi_n(Y)}_s\\
   &\le \bigl(C(f,s)+C(g,s)\bigr)\rho_s^n .
\end{split}
\]
There was no need to synchronize the two starting depths.
By Lemma~\ref{end:anypast}, both $W_n(f)$ and $W_n(g)$
approach $\sigma^nY$ in $d_s$. Their mutual distance tends
to zero. The same subsequences therefore converge to the
same marked limits. If the limits are read first in $d_{\rm seq}$,
precompactness in $d_s$ and uniqueness of a limit in the weaker
topology give the same conclusion.
\end{proof}

\begin{remark}[Where we need a uniform constant]
For the two initial maps we can pay a different constant
for each. In the proof of Theorem~\ref{th:unique} we moved
both maps of a tower pair back an arbitrarily large number
of levels. There the prefactor had to be uniform on the
whole relation. This is also what we obtain in
Lemma~\ref{end:every} for each higher norm. The present
shortcut comes after the uniform comparison in the auxiliary
norm. It cannot replace that argument.
\end{remark}

\begin{corollary}[The limiting geometry seen by a single map]\label{end:omega}
\lean{mapping/Universality/LimitLetters,mapping/Universality/InitialUniversality}
The set $\Omega(f)$ is carried by the type map precisely\index[subject]{omega-limit set!of a single orbit}
onto the two-sided limits of the combinatorics of $f$ observed at
depths tending to infinity. In particular, for any pure
power $p_c$ realizing the same combinatorics, $\Omega(f)=\Omega(p_c)$.
\end{corollary}
\begin{proof}
One inclusion follows by reading types at a convergent
sequence of windows. For a symbolic limit, extract a
converging subsequence of the actual windows at those depths
and use uniqueness for that list. The second assertion also
follows at once from Theorem~\ref{th:univ}.
\end{proof}

\begin{remark}[Which rigidity was used?]
The even order supplied a path from one deep renormalization to one
polynomial. We used this to prove that the starting condition
holds strictly, that is, that the margin is positive. We never invoked
uniqueness of a real polynomial with prescribed itinerary
or rigidity of two polynomial-like towers at the even order.
The comparison establishing uniqueness occurred at the
original order. Its inputs were a uniform dichotomy, a
one-dimensional unstable space, a crossing on each transverse
line and the finite critical relations.
\end{remark}

\leanstep{The compact-relation argument works for abstract
observations of a dynamical system. Keep the uniform prefactor
separate from the pair-dependent one. In the proof of
injectivity a shift by $i-n$ can be represented as $n$
iterations of the inverse homeomorphism beginning at level
$i$. This avoids arithmetic on negative natural indices.}

\section{The full shift on the set of limit maps}\label{om:analytic}\index[subject]{two-sided shift}
\index[subject]{renormalization operator!analytic hyperbolicity}
\index[subject]{omega-limit set!uniform hyperbolicity}%
\stab{
\isym{Omega ell B}{\Omega_{\ell,B}}\isym{K ell}{\K_\ell}\isymdef{tau g}{\tau(g)}\isymdef{X f}{X_f}\isymdef{A D}{\mathcal A(D)}\isymdef{L g}{\mathcal L_g}\isymdef{D alpha}{D_\alpha}\isymdef{D beta}{D_\beta}\isymdef{P g s}{P_g^s}\isymdef{P g u}{P_g^u}%
$\Omega_{\ell,B},\ \K_\ell$&The set of limit maps and the fiber of marked towers at the fixed order and period bound.\\
$\tau(g),\ X_f$&The two-sided word of a limit map $g$ and the set of limiting words of the orbit of $f$.\\
$\mathcal A(D),\ \mathcal L_g$&Analytic variations vanishing at $1$ on $D$ and the derivative of the return in these coordinates.\\
$D_\alpha,\ D_\beta$&The input and output domains for one step, indexed by the pieces containing $g$ and $Rg$.\\
$P_g^s,\ P_g^u$&Projections onto the stable hyperplane and the unstable line at $g$.\\
}
If we start with a map of period-doubling combinatorics, we see
only one point in its omega-limit set. How many initial maps do
we need to see all of $\Omega_{\ell,B}$? We already have a power
map that displays every two-sided word. What remains is to see
why its orbit accumulates on every limit \emph{map}.

\begin{proposition}[One orbit gives the whole set]\label{om:shift}
\leancurrent{mapping/Universality/OmegaAllMaps,mapping/Universality/OmegaLimitCriterion,mapping/Universality/OmegaUniformMaps,mapping/Universality/OmegaGlobalShift,mapping/Universality/OmegaGlobalOrbits,mapping/Universality/OmegaWords,mapping/Universality/OmegaConjugacy,mapping/Universality/OmegaLimit,mapping/Universality/OmegaSmoothSplitting,mapping/Universality/OmegaPresentation,mapping/Universality/OmegaHomeomorphism,mapping/Universality/OmegaAtFiber}
Fix $\ell\ge2$ and integers $B\ge2$, $s\ge3$. Assume the conclusions\index[subject]{omega-limit set!realization by one power map}\index[subject]{symbolic coding}
of Theorems~\ref{th:unique}, \ref{lin:dynamics} and~\ref{rk:one} at
this order and period bound. In particular we can take $\ell=2$ or
any real $\ell\ge4$. For each initial map $f$ of Section~\ref{om:main}
write $\tau_j(f)$ for its prime type at depth $j\ge0$. Let
$X_f\subset\Theta_B^\Z$ consist of the words whose block on
$[-m,m]\cap\Z$ occurs with arbitrarily large centers in
$(\tau_j(f))_{j\ge0}$ for every $m\ge0$.

There is a power map $p_c$ as in Proposition~\ref{real:oneorbit}
such that, for the projection $\pi$ to the central map,
\[
    \Omega(p_c)=\K_\ell,\qquad
    \omega_R(p_c)=\pi(\K_\ell)=\Omega_{\ell,B}.
\]
Reading the types of the entire orbit gives a topological conjugacy
\[
    \tau:(\Omega_{\ell,B},R)\ \longrightarrow\
               (\Theta_B^\Z,\sigma),\qquad
    \tau(\omega_R(f))=X_f .
\]
In particular $\omega_R(f)=\Omega_{\ell,B}$ if and only if
$X_f=\Theta_B^\Z$. More precisely, fix $g\in\Omega_{\ell,B}$ and
depths $n_k\to\infty$. The following conditions are equivalent.
\begin{enumerate}
\item The maps $R^{n_k}f$ converge uniformly to $g$ on $I$.
\item The factors $\phi_{n_k}(f)$ converge to $\phi_g$ in $C^s(J)$.
\item For every $m\ge0$, eventually $\tau_{n_k+i}(f)=\tau_i(g)$
for all integers $-m\le i\le m$.
\end{enumerate}
The linearized renormalizations at fixed order on the normalized
$C^s$ variations over $\Omega_{\ell,B}$ have a
uniform exponential dichotomy. The stable space has codimension
one and the unstable space has dimension one.
\end{proposition}
\begin{proof}
Choose $p_c$ by Proposition~\ref{real:oneorbit}. Take any marked
tower $Y\in\K_\ell$. Its two-sided word occurs as the type sequence
of some $Z\in\Omega(p_c)$. Since $Z$ also belongs to $\K_\ell$,
Theorem~\ref{th:unique} gives $Y=Z$. This proves the first equality,
even though in forming $\K_\ell$ we took the joint closure over
all orders.

Now let $g\in\omega_R(f)$. Lift $g$ to a marked limit of the same
orbit as in the proof of Theorem~\ref{om:omega}. This tower belongs
to $\K_\ell$, so it occurs along the orbit of $p_c$. Projecting
back to level zero gives
\[
   \omega_R(f)\subset\pi(\K_\ell)=\omega_R(p_c)
                          \subset\Omega_{\ell,B}.
\]
Taking the union over $f$ proves equality. The construction of
$p_c$ used only the letters. Its affine diffeomorphic part belongs
to every $C^s(J)$, and projection on this one orbit works in each
of these norms.

By Theorem~\ref{om:omega} and its proof, $\pi$ on $\Omega(p_c)$
is a homeomorphism onto $\omega_R(p_c)$ and intertwines the shift
of levels with $R$. Compose its inverse with the type map of
Theorem~\ref{th:unique}. This gives $\tau$. For any other $f$, the
same inverse carries $\omega_R(f)$ onto $\Omega(f)$, since
$\Omega(f)\subset\Omega(p_c)$ and $\pi$ is injective there.
By Corollary~\ref{end:omega} the image in words is exactly $X_f$.

Let us keep the prescribed depths $n_k$. From any subsequence we
can extract a further one on which the marked windows converge,
say to $Y$, and the factors converge in $C^s(J)$ to the central
factor of $Y$. For uniform convergence of the maps to $g$, this
forces $\pi(Y)=g$, since $Q_\ell(I)=J$. For eventual agreement
of the blocks, it forces the word of $Y$ to be $\tau(g)$, by
discreteness of the alphabet. In either case $Y=\pi^{-1}(g)$.
Thus every subsequence has a further subsequence with the same
limits for the factors and the letters. This proves the three
equivalences, since convergence of the factors implies uniform
convergence of the maps. It also shows that a uniform limit
automatically belongs to $\omega_R(f)$, by taking just one
convergent subsequence of windows. Finally the identity from the
compact smooth limit set to the space of continuous maps on $I$
is continuous and injective, hence a homeomorphism onto its image.

Finally apply the projections of Theorem~\ref{lin:dynamics} along
the history $\pi^{-1}(g)$ of each $g\in\Omega_{\ell,B}$. On
normalized variations, the functions in $C^s(J,\R)$ vanishing at
$1$, we obtain continuous projections with the same uniform
exponential estimates. Theorem~\ref{rk:one} gives rank one for the
unstable projection. Its kernel is the stable space.
\end{proof}

\begin{remark}[Scope]
The injectivity proof uses neither a norm comparison for the transfer
operator nor uniqueness for a prescribed word. In the range
$2<\ell<4$ the symbolic and hyperbolic conclusions above still require
these hypotheses, for example via Theorem~\ref{an:goal}. The dichotomy concerns the linearized returns on the
limit set. It makes no assertion of Fr\'echet differentiability on an
open set in a single finite $C^s$ norm.
\end{remark}

The omega-limit set is compact, but this alone tells us nothing about
the derivative in the ambient space. We need a map on an open set of
variations. There is a useful distinction here between differentiating
a long return on a common complex domain and differentiating one
return in charts.

For a symmetric bounded domain $D$ containing $J$ we use the real
Banach space
\[
  \mathcal A(D)=\{v\in H^\infty(D):v(\bar z)=\overline{v(z)},\
                         v(1)=0\}
\]
with the supremum norm. The diffeomorphic parts lie in $1+\mathcal A(D)$.
We complexify by dropping the reality condition. All analytic
statements below concern the diffeomorphic part. We do not extend
$x\mapsto |x|^\ell$ through the critical point.

For orders close to even integers, Cruz and Smania
\cite[Definition~3.3]{CS} use a compact restriction in the space of
pairs, and Gorbovickis and Yampolsky \cite[Theorem~1.7]{GY} formulate
hyperbolicity for an iterate in analytic coordinates. Here we start
with Theorem~\ref{lin:dynamics} and also treat a single step.

\subsection{The two analytic models}\index[subject]{renormalization operator!analytic models}
We will establish the two assertions of Theorem~\ref{th:omegaK}
about the ambient space.
\begin{enumerate}
\item There are an integer $h\ge1$ and a single complex neighborhood
$D$ of $J$ such that $R^h$ has a real analytic extension to a
neighborhood of the limit set in $1+\mathcal A(D)$.
\item For $R$ itself one can use finitely many analytic charts, each
modeled on the same real Banach space of bounded holomorphic functions
on the unit disk, real on the real diameter and vanishing at zero.
\end{enumerate}
In each case we shall prove compactness of the derivative and
uniform hyperbolicity in the respective analytic norm.

By an extension we mean the analytic continuation of the prescribed
return and of its periodic endpoint. Nearby maps need not admit an
infinite sequence of renormalizations. The assertion for one step
uses changes of domain. It does not require every single return to
map one fixed round tube strictly inside itself.

\subsection{Why finite differentiability gives a different estimate}
For $g\in\Omega_{\ell,B}$ let $\phi_g$ be its diffeomorphic part, $q_g$ its
first period, and $a_g$ its signed endpoint. A point $t\in J$ in the
new input coordinate asks us to evaluate $\phi_g$ at the points
\begin{equation}\label{om:charts}
 \theta_{g,j}(t)=|g^j(a_g t^{1/\ell})|^\ell,\quad
 0\le j<q_g,\qquad
 \phi_{Rg}(t)=a_g^{-1}\phi_g(\theta_{g,q_g-1}(t)).
\end{equation}
In particular $\theta_{g,0}(t)=|a_g|^\ell t$. The remaining charts
use only regular branches of the fold.

\begin{remark}[A test for compactness]
On a single finite $C^s$ space even the bounded linearization of
Lemma~\ref{lin:variation} need not gain compactness. In fact, take
smooth variations supported inside a fixed closed subinterval of
$(0,|a_g|^\ell)$ with nonempty interior. Every lateral input lies
outside this support, and the periodic endpoint is unchanged.
On these variations the formula is simply
\[
       v\longmapsto
       \frac{\phi_{Rg}'(t)}{|a_g|^\ell\phi_g'(|a_g|^\ell t)}
                     v(|a_g|^\ell t).
\]
The weight is smooth and nowhere zero. Dividing by it and undoing
the affine change of input recovers the variation by a bounded
operator on this range. Hence the linearization is bounded below
on an infinite-dimensional subspace and cannot be compact. The
estimate for a long block in Proposition~\ref{lin:smooth} gives
a small operator plus a compact one in this norm. The existence of
the bounded linearization alone would not establish Fr\'echet
differentiability of the nonlinear map in the same norm.
\end{remark}

\subsection{A collar for a single step}
Put $T_d=\{z\in\mathbb C:\operatorname{dist}(z,J)<d\}$ for $d>0$.
For a block of $k$ steps let $\mathcal C_k(g)$ be the finite set of
compositions obtained by choosing one chart at each successive map,
in the order
\[
 \theta_{g,j_0}\circ\theta_{Rg,j_1}\circ\cdots\circ
                         \theta_{R^{k-1}g,j_{k-1}}.
\]
Set $\mathcal C_0(g)=\{\id\}$. These are precisely the input charts
for the block. For two steps the selected time is $j_0+q_g j_1$,
by the return identity. Taking an absolute value in the intermediate
coordinate has no effect, by evenness, also after the final fold
when $j_0=0$. Iteration gives the general assertion.

\begin{lemma}[Finitely many domains]\label{om:domains}
\leancurrent{mapping/Universality/OmegaGlobalRate,mapping/Universality/OmegaChain,mapping/Universality/OmegaPeak,mapping/Universality/OmegaWeight,mapping/Universality/OmegaDisks,mapping/Universality/OmegaPartition,mapping/Universality/OmegaFit,mapping/Universality/OmegaCollar,mapping/Universality/OmegaTube,mapping/Universality/OmegaRestriction,mapping/Universality/OmegaCoordinate,mapping/Universality/OmegaModel,mapping/Universality/OmegaAtlas}
There is a finite partition of $\Omega_{\ell,B}$ into sets that are
both open and closed in $\Omega_{\ell,B}$. To each piece $\alpha$ we can assign
a bounded simply connected symmetric domain $D_\alpha$ containing
$J$. If $g$ belongs to $\alpha$ and $Rg$ to $\beta$, then
\begin{equation}\label{om:collar}
     \theta_{g,j}(\overline{D_\beta})\Subset D_\alpha
                   \qquad (0\le j<q_g).
\end{equation}
Here $\Subset$ means compact containment. All these charts and the
diffeomorphic parts extend holomorphically past the closures of
their respective domains.
\end{lemma}
\begin{proof}
Take $h$ as in Lemma~\ref{per:collar}. For all sufficiently small
$\epsilon>0$ the charts of length $h$ take $\overline{T_\epsilon}$
into $T_{\epsilon/2}$. Indeed, their derivatives on $J$ have modulus
less than $1/4$ for $h$ large, and we can shrink the tube uniformly.
First reserve a larger common tube where the one-step formulas are
holomorphic and all lateral logarithms are defined. Take $\epsilon$
small enough that the charts of lengths up to $h$ are defined across
$\overline{T_\epsilon}$ and their images stay well inside the reserved
tube. This uses only finitely many steps, compactness and the locally
constant types. On each fixed list of types all these charts vary
continuously on the closed tube by Theorem~\ref{real:compact} and
the return formulas.

Choose $\,\epsilon/2<d_0<\cdots<d_{h-1}<\epsilon$. Around $J$ form
the open set
\[
 O_g=\bigcup_{k=0}^{h-1}\ \bigcup_{\theta\in\mathcal C_k(g)}
                                      \theta(T_{d_k}).
\]
All images are open by the open mapping theorem, since the charts
have nonzero derivatives on $J$. The union is connected, since the term of length zero contains $J$ and
every other term meets $J$. Each one-step chart at $g$ takes
$\overline{O_{Rg}}$ into $O_g$. For lengths below $h-1$ the next
radius is strictly larger. For length $h-1$ we return to the
innermost tube by the choice of $h$.

This inclusion persists if we replace $O_g$ and $O_{Rg}$ by
$O_y$ and $O_z$ for $y$ close to $g$ and $z$ close to $Rg$,
independently. Indeed, the closed images vary continuously in
Hausdorff distance. Each compact subset of an open image persists
under small uniform perturbations of the chart, by Rouch\'e's
theorem on small circles about interior preimages and a finite
cover. This also works for a finite union of open images.
In fact the relation
$\theta_{x,j}(\overline{O_z})\subset O_y$ for all $j$ is open at every
triple $(g,g,Rg)$ by this argument. This compact set of triples
therefore has a uniform tolerance for the replacements.
By Proposition~\ref{om:shift}, finite central cylinders give a
partition into clopen pieces of smaller diameter. On each piece
retain the open set of one representative.

Finally fill the holes of each of these finitely many domains,
obtaining $D_\alpha$. Here is why this preserves the strict
inclusions. The polynomial hull of a plane compact set fills its
bounded complementary components. The closure of the filled source
is contained in the hull of the original closure, still inside the
reserved convex tube. A holomorphic chart on this tube maps that
hull into the hull of the image, by the maximum principle applied
to polynomials of the chart. The latter hull is compactly contained
in the filled target, since every compact subset of a simply
connected plane domain has its hull there. The filled domains are
symmetric and simply connected, as required.
\end{proof}

\subsection{The nonlinear operator and its derivative}
\begin{proof}[Proof of Theorem~\ref{th:omegaK}]
Proposition~\ref{om:shift} gives the conjugacy and identifies the\index[subject]{hyperbolicity!renormalization}\index[subject]{main theorems!K, full shift on the limit maps}
whole set with $\omega_R(p_c)$. Thus it suffices to construct the
analytic extension and prove the estimates for this one orbit.
All choices below are made on the compact set $\Omega_{\ell,B}$.

For one step, vary $\Phi$ near $\phi_g$ in $1+\mathcal A(D_\alpha)$
and $A$ near $a_g$. The inputs in \eqref{om:charts} become
\[
 \Theta_0(z)=(\sgn(a_g) A)^\ell z,\qquad
 \Theta_{j+1}(z)=(\varepsilon_{j+1}\Phi(\Theta_j(z)))^\ell
                         \quad (0\le j<q_g-1).
\]
The sign $\varepsilon_{j+1}$ is the sign on the corresponding
lateral interval. We take the logarithm real on the positive axis.
The scalar equation $\Phi(\Theta_{q_g-1}(1))-A=0$ has derivative
$(g^{q_g})'(a_g)-1\ne0$ in $A$ at the center. It defines $A$
holomorphically by the implicit function theorem.

By \eqref{om:collar} all evaluations remain strictly inside the input
domain, even on a fixed neighborhood of $\overline{D_\beta}$, for
$\Phi$ in a small ball about the center. The finitely many logarithms
also keep a common margin. Cauchy's estimates give norm-convergent
Taylor series for composition there, as in Lemma~\ref{per:collar}.
Thus the map
\[
              \Phi\longmapsto A^{-1}\Phi(\Theta_{q_g-1})
\]
is holomorphic and uniformly bounded on that larger output domain.
Restriction to $D_\beta$ is compact by Montel's theorem. This proves
both local relative compactness and compactness of the Fr\'echet
derivative. For $R^h$ the same argument applies directly with
$D=T_\epsilon$ by Lemma~\ref{per:collar}.

Let us identify this derivative on $J$. Vary $\phi_g$ in the direction
$v\in\mathcal A(D_\alpha)$, first keeping $a_g$ fixed. The contribution
of the $j$th visit is $v(\theta_{g,j})$ times the product of all the
subsequent derivatives, including the output division. By the chain
rule this product is $\phi_{Rg}'/((\phi_g'\circ\theta_{g,j})\theta_{g,j}')$.
Thus the variation at fixed scale is
\[
  (\mathcal V_g v)(t)=\phi_{Rg}'(t)\sum_{j=0}^{q_g-1}
  \frac{v(\theta_{g,j}(t))}
       {\phi_g'(\theta_{g,j}(t))\,\theta_{g,j}'(t)} .
\]
Now let $\dot a_g$ be the velocity of the continued endpoint. Varying
the scale changes the input by $\ell t\,\dot a_g/a_g$ and also
changes the output division. Since the normalized variation vanishes
at $1$, we obtain
\[
 (DR_g\cdot v)(t)=(\mathcal V_g v)(t)
       +\big(\ell t\phi_{Rg}'(t)-\phi_{Rg}(t)\big)\frac{\dot a_g}{a_g},
 \qquad \frac{\dot a_g}{a_g}=-\frac{(\mathcal V_g v)(1)}{(Rg)'(1)-1}.
\]
Here $(Rg)'(1)=\ell\phi_{Rg}'(1)$ is the spatial derivative of the
renormalized map. This recovers Lemma~\ref{lin:variation} on analytic
variations, including the rank-one correction.

For a fixed itinerary of the block the local return germs agree
near a common center by uniqueness of the continued periodic root.
Different itineraries of that length occupy disjoint compact subsets
of the limit set. In the one-step model also separate the finitely
many possible target pieces within each source piece. Compactness
then gives compatible neighborhoods, shrinking a finite cover as
in Lemma~\ref{per:collar}. For each $D_\alpha$ choose the Riemann
map from the disk sending zero to $1$ with positive derivative.
It commutes with conjugation. Composition of $\Phi-1$ with this map
identifies the chart isometrically with the stated disk space.
Take the partition fine enough to fix the first type on each piece.
We use a separate copy for each piece. Equivalently, translate these
bounded chart neighborhoods by sufficiently separated real multiples
of the function $z\mapsto z$. They then form a disjoint union of open
sets in a single Banach space, with the same derivatives.

\smallskip\noindent\emph{The splitting in the analytic norm.}
Write $S$ for either $R$ or $R^h$, and $\mathcal L_g$ for its derivative
in the analytic charts at $g$.
The base is compact in these charts by Theorem~\ref{real:compact}.
Restriction to $J$ is continuous by Cauchy's estimates and is
injective by the identity theorem. Thus the chart topology on this
compact set agrees with the original $C^s$ topology.
It is chain recurrent by the omega-limit argument of
Lemma~\ref{real:omega} on windows and the homeomorphism in
Theorem~\ref{om:omega}. For the power repeat a sufficiently fine
cyclic chain $h$ times and sample every $h$th step, using uniform
continuity. In the common model space the family of derivatives is
norm continuous and consists of compact operators. It is collectively
compact since for any positive accuracy we can first take a finite
operator norm net and then a finite net in the image of the unit ball
for each chosen operator.

Restriction of variations to $J$ defines continuous injections
into the normalized $C^s$ space, uniformly bounded by Cauchy's
estimates. They intertwine $\mathcal L_g$ with the corresponding smooth
linearizations. A bounded two-sided analytic solution of the
linearized equation would therefore give a bounded two-sided
solution in $C^s$. The dichotomy of Proposition~\ref{om:shift}
forces the latter to vanish, hence also the former. The compact
operator criterion of Theorem~\ref{lin:primal} gives a uniform
exponential dichotomy in the analytic norm.

For $R^h$ we use the smooth dichotomy at block times, with
the same projections and the exponential rate raised to the power
$h$. The stable space restricts into the smooth stable space by forward
decay. The unstable space restricts into the smooth unstable line
by the existence of a decaying past. Its dimension is therefore
at most one. If it were zero, all analytic variations would restrict
into the closed stable hyperplane. But these restrictions contain
every real polynomial vanishing at $1$, and such polynomials are
dense in the normalized $C^s$ space by approximation of the highest
derivative and integration. Thus the analytic unstable dimension
is one, and the stable codimension is one. Consequently the analytic
stable space is exactly the inverse image of the smooth stable
hyperplane under restriction. For example, the variation
$t\mapsto(1-t)\phi_g'(t)$ belongs to our analytic space and is
transverse to this hyperplane by Theorem~\ref{rk:one}.

More explicitly, write $P_g^s,P_g^u$ for the complementary invariant
projections, $E_g^s,E_g^u$ for their ranges, and $\mathcal L_g^{(n)}$
for the derivative of $S^n$ at $g$. For some $C>0$ and $0<\rho<1$,
independent of $g$ and $n\ge1$, the estimates just obtained are
\[
 \|\mathcal L_g^{(n)} P_g^s\|\le C\rho^n,\qquad
 \|(\mathcal L_g^{(n)}|_{E_g^u})^{-1}\|\le C\rho^n .
\]
The inverse in the second estimate is defined on $E_{S^n g}^u$.
The projections are continuous in operator norm. To see this, let
$g_i\to g$. Strong continuity gives uniform convergence on the unit
ball of the line $E_g^u$. On $E_g^s$, invariance gives
\[
 \|P_{g_i}^u|_{E_g^s}\|
 \le C\rho^n\|P^u_{S^n g_i}\|\,
              \|\mathcal L_{g_i}^{(n)}|_{E_g^s}\|.
\]
The projections are uniformly bounded. For fixed $n$ the last factor
converges to a quantity at most $C\rho^n$, by norm continuity of the
derivatives. Letting $n$ tend to infinity gives convergence to zero
on the stable unit ball. The two estimates prove norm continuity of
$P^u$ and hence of $P^s$.

\newpage
\noindent\emph{How much does the unstable line expand?}
Corollary~\ref{sl:expand} follows one particular variation through the
successive restrictive intervals. This variation need not lie on
the unstable line. We will remove its stable component and keep the
product of the periods in the estimate.

For each $g$ use the unit-slope variation $V_g(t)=(1-t)\phi_g'(t)$
and put $u_g=P_g^u V_g$. Its nonvanishing follows from the
transversality just proved. In our analytic norms $g\mapsto V_g$
is continuous by Cauchy's formula on the larger domains. Thus for
some $m>0$ and $M>0$, independent of the map and the time,
\[
 m\le\|u_g\|\le M,\qquad \|\mathcal L_g^{(n)}P_g^s V_g\|\le M .
\]
Put $k=n$ for $S=R$ and $k=hn$ for $S=R^h$. By
Theorems~\ref{tr:entry} and~\ref{real:compact}, we may apply
Corollary~\ref{sl:expand} on the entire orbit starting at $g$.
The restriction formula for the derivative gives
\[
 e^{-2(\ell-1)}q_k(g)
 \le (\mathcal L_g^{(n)} V_g)(0)
 \le \|\mathcal L_g^{(n)}u_g\|+M .
\]
Evaluation here is at the real input $t=0$ in the diffeomorphic
part, before the change to disk coordinates. The inverse estimate
on the unstable line gives $m\le C\|\mathcal L_g^{(n)}u_g\|$.
We can therefore absorb the last $M$ at a cost independent of $n$.
For $v=\lambda u_g$ this yields
\[
 \|\mathcal L_g^{(n)}v\|\ \ge\
 \frac{e^{-2(\ell-1)}}{M(1+CM/m)}\, q_k(g)\,\|v\| .
\]
This proves \eqref{om:periodrate} including the first few iterates.
\end{proof}

Each step contributes its own period to the estimate. Thus a block of
successive periods $2,3,2$ contributes $12$. If this block repeats,
we can even remove the prefactor in the estimate for one lap.

\begin{corollary}[The unstable multiplier of a periodic orbit]\label{om:multiplier}
\leancurrent{mapping/Universality/OmegaGlobalRate,mapping/Universality/OmegaPeriodic,mapping/Universality/OmegaGrowth}
Under the hypotheses of Theorem~\ref{th:omegaK}, suppose that\index[subject]{unstable multiplier!periodic orbit}
$g\in\Omega_{\ell,B}$ and $R^p g=g$ for an integer $p\ge1$.
Let $\mu_g$ denote the eigenvalue of $D(R^p)_g$ on $E_g^u$.
Then $|\mu_g|\ge q_p(g)$.
\end{corollary}
\begin{proof}
Take a nonzero vector $v\in E_g^u$. After $j$ laps the chart is
unchanged and $D(R^{jp})_g\cdot v=\mu_g^j v$ by the chain rule.
Also $q_{jp}(g)=q_p(g)^j$. Dividing \eqref{om:periodrate} by
$\|v\|$ gives
\[
             |\mu_g|^j\ge c_{\rm u}\,q_p(g)^j .
\]
Take $j$th roots and let $j$ tend to infinity.
\end{proof}
In particular the estimate is a lower bound. It does not imply
comparability with $q_n(g)$ from above.


\roadstage{part:geometry}{Topological classes as Banach manifolds and the stable lamination}{
\stab{
\isym{phi}{\phi}\isym{b}{b}\isym{C kappa}{\klass_\kappa}\isym{L ell B}{\Locus}%
$\phi,\ b$&A normalized diffeomorphic part and a variation vanishing at one.\\
$\klass_\kappa,\ \Locus$&A class with prescribed combinatorics and the union of the classes in our auxiliary space.\\
}
We have compared two maps of the same combinatorics. Now fix
one of them and vary its diffeomorphic part. Which velocities $b$ can we
realize by curves in the topological class?

A long initial list of renormalizations takes us close to a tower,
where we can differentiate the local stable set. The difficulty is
in coming back. The finite renormalization can cost a derivative, and
the defining equation of the graph has to survive composition
with that renormalization. We shall see why control of a single normal
with one derivative suffices. This also lets us reach both sides
of the class at every one of its points.

We can then ask how the different classes sit together in
$\Locus$, and which of them belong to the same global stable set.}{
\routegraph{The tangent space}{Read the normal on a linearized renormalization. Lift variations to prove that the resulting functional is nonzero.}
{The whole class}{Keep the orientation through a renormalization. Use the two paths and the square at a pair of arbitrary diffeomorphic parts.}
{Nearby combinatorics}{Use a common chart for a cylinder. Match the tail at equal depths to describe the global stable set.}}

\chapter{Topological classes are Banach manifolds}\label{ch:smoothclass}
\chaptermark{Topological classes are manifolds}
\stab{
\isym{ell}{\ell}\isym{s}{s}\isym{B s}{\Bsp^s}\isym{Y}{Y}\isym{h}{h}\isym{k}{k}\isym{P 0}{P_0}\isym{U 0}{U_0}\isym{w}{w}\isym{xi Y}{\xi_Y}\isym{v k}{v_k}\isymdef{L kh v k}{\mathcal L_{kh}(v_k)}%
$\ell,\ s,\ \Bsp^s$&The fixed critical order, the differentiability index and the space of $C^s$ variations vanishing at one.\\
$Y,\ h,\ k$&The reference tower, a fixed block length and the index of a block starting at level $kh$.\\
$P_0,\ U_0,\ w,\ \xi_Y$&The projections onto the stable space and the unstable line at the first level, the stable coordinate and the unstable height.\\
$v_k,\ \mathcal L_{kh}(v_k)$&The displacement of the diffeomorphic part at the beginning of block $k$ and the linearization of the block there.\\
}
\index[subject]{topological class!is a Banach manifold}%
The proof of universality did not need a differentiable class. In
Proposition~\ref{pl:identify} we only solved
a scalar fixed point equation. Its right side had Lipschitz
constant at most $1/4$. Uniqueness of the intersection on the
transverse line then identified the fixed point. Once the
future stayed close, the centered estimate \eqref{pl:center}
gave the exponential bound in Proposition~\ref{pl:capture}.
Neither step differentiates a graph.

We now prove Theorem~\ref{th:smoothclass}. An arbitrarily small
Lipschitz constant in \eqref{pl:smallLip} already gives
$D\xi_Y(0)=0$, since the small graphs agree near their common
center by uniqueness of small forward orbits. Away from the center the difficulty is the following. A
diffeomorphic part on the graph can have exactly
$s$ derivatives. A derivative of a renormalization consumes one of
these, and a difference of two linearizations can cost one
more. At $s=3$ this leaves only one derivative. The dichotomy
in Theorem~\ref{lin:dynamics} starts at two.

The way out is to ask how much we need to estimate. At time
zero the error after linearization has no stable component.
A bound on this single vector will suffice. The calculation
of the slope in Lemma~\ref{sl:mass} gives just such a bound.

\section{The kneading sequence determines the topological class}\index[subject]{kneading sequence!topological classification}

We first relate the class we have been using to a class
of maps of the entire interval. This is the part of
kneading theory that we need from \cite[Section~II.3]{dMvS}.
We give the order construction to identify precisely the role
of repulsion.

\begin{lemma}[No interval misses the backward orbit]\label{sc:dense}
\lean{mapping/Universality/BackwardOrbit,mapping/Universality/DenseCuts,mapping/Universality/NearCuts,mapping/Universality/LateEntrance,mapping/Universality/EntryKoebe,mapping/Universality/EntryCover,mapping/Universality/EntryEnds,mapping/Universality/FirstBranch,mapping/Universality/CentralClearance,mapping/Universality/RegularEscape,mapping/Universality/NegativeCross,mapping/CheckIntervalDependencies}
For a map as in Theorem~\ref{th:smoothclass}, the set of
points which eventually reach zero is dense in $I$.
\end{lemma}
\begin{proof}
We first ask for a visit to an arbitrarily small neighborhood of
zero. Take a nondegenerate closed interval in $(-1,1)$. It lies
in some forward invariant $[-\tau,\tau]$ with $\tau<1$. For $\tau$
close to one, $f(\tau)<\tau$ by repulsion at one and $f(0)>-\tau$. If all
the images missed a neighborhood of zero, they would stay in a
compact subset of the two regular branches. Lemma~\ref{real:le:small}
would then force our interval to have length zero.

Fix a depth $N$ so that the renormalization $F=f_N$ has negative Schwarzian
off zero, as in the proof of Proposition~\ref{real:usual}. All
its periodic orbits repel, by rescaling. The same visit argument
applies to $F$. It suffices to prove density for $F$. In fact,
an image of our original interval meets the interior of $I_{N,0}$
and is nondegenerate, so the intersection contains an interval of
positive length. A point in it which reaches zero under the renormalization
gives a preimage of zero in the original interval.

We need some space around the small central intervals of $F$.
Take one of radius $r$ and period $q$, with central parent of
radius $R$. We claim there is a fixed $d>0$ such that at every
sufficiently large depth
\[
 |F^i(0)|\le(1+2d)r
 \quad\Longrightarrow\quad q\mid i\quad\text{and}\quad |F^i(0)|<r.
\]
Use $\eta$ from Theorem~\ref{real:bounds}. The children lie
strictly inside their parents by the endpoint argument of
Lemma~\ref{real:oneturn}. Both end gaps in the central parent
therefore have length at least $2\eta R$. Take $d=\eta^2/2$.
The enlarged interval lies inside the parent. If the critical
image belongs to a lateral child there, the child has length
at least $2\eta R$. The next generation keeps this image at
distance at least $\eta$ times that length from either end of
the child. This exceeds $2dr$, even if the child touches the
central interval. Thus the label is zero modulo $q$, and the
next generation again gives strict inclusion.

Suppose now that an open interval $W\subset(-1,1)$ contains
no point which reaches zero under $F$. For each such small $r$
choose $x$ in the closed middle third of $W$ which enters
$(-r,r)$, and let $n$ be its first entrance time. As $r$ tends
to zero, $n$ tends to infinity. Any fixed finite list of images
of that middle third stays a positive distance from zero.

Cut $I$ at its endpoints and at all points reaching zero before
time $n$. On the closed interval $A$ between successive cuts
containing $x$, the map $g=F^n$ is strictly monotone. We claim
that its image covers $[-(1+2d)r,(1+2d)r]$. Otherwise an endpoint
$b$ of $A$ maps into this enlarged interval. It cannot be an
endpoint of $I$, so $F^i(b)=0$ for some $i<n$. The claim about
critical images gives $q\mid(n-i)$ and $|g(b)|<r$. But
$|F^i(x)|\ge r$. Between $b$ and $x$ there is a point mapping
at time $i$ to one of the two endpoints of $[-r,r]$. After a
positive multiple of $q$ further steps it is again at an
endpoint, contradicting monotonicity between $b$ and $x$.

Take $y\in A$ with $g(y)$ equal to the endpoint of $[-r,r]$
opposite to $g(x)$, and take $z$ between $x$ and $y$ with
$g(z)=0$. For $t$ between $z$ and $y$ the integrated secant
estimate in the proof of Lemma~\ref{real:oneturn} gives
\[
 |g'(t)|\le (1+1/d)\frac{|g(t)-g(x)|}{|t-x|}.
\]
Here the Schwarzian of the branch is negative, so the two-point
estimate has constant one. Integrate from $x$ away from $t$
to the end of the branch, using the image space of at least
$2dr$ beyond $g(x)$ and taking a limit from the interior at the
end of the branch. The mean value theorem on the segment from
$z$ to $y$, whose image has length $r$, gives
\[
                 |x-z|\le 2(1+1/d)|z-y|.
\]

The left side is at least $|W|/3$. To see why the right side
tends to zero, take the supremum of all cuts to the left of
$W$ and the infimum of all cuts to its right, allowing all
times and including $\pm1$. The two ends of $A$ converge to
these limits since any fixed cut occurs for all sufficiently
large $n$. On the side of $z$, both $z$ and $y$ lie between
the corresponding limit and the end of $A$, since $z$ itself
is a cut at time $n$. This proves the contradiction.

\end{proof}

\begin{proposition}[Conjugacy from the critical signs]\label{sc:order}
\lean{mapping/Universality/CriticalConjugacy,mapping/Universality/ForcedMarking,mapping/Universality/IntervalConjugacy,mapping/Universality/OrderCuts,mapping/Universality/LiftSigns,mapping/Universality/SignPairs,mapping/Universality/BackwardOrbit}
For two normalized maps satisfying the hypotheses of
Theorem~\ref{th:smoothclass}, equality of the critical signs
is equivalent to topological conjugacy. The conjugacy is
unique, increasing and odd.
\end{proposition}
\begin{proof}
A conjugacy must preserve the fixed endpoint, since the other
endpoint is mapped to it. It is thus increasing, and carries
the turning point to the turning point. It preserves all
critical signs. The two preimages of any value above the
minimum are opposites, so conjugacy also forces oddness.

Conversely, match the critical points and their iterates by
time, and match the endpoints. The resulting correspondence
preserves order by \eqref{real:order} and commutes with the
two maps. None of the positive critical images is an endpoint,
by nonperiodic recurrence. We have an order bijection on two
forward invariant sets. Enlarge each set by all its preimages.
A value has preimages precisely when it lies at or above the
critical value. The equality case gives the turning point.
Above it we match the two preimages by their signs. On the
negative side the order reverses and on the positive side
it is preserved. A point already matched has its prescribed
sign and its image already matched, so no old assignment
changes. This proves the same assertions on the enlarged sets.

The increasing union of these correspondences has dense
domain and range by Lemma~\ref{sc:dense}. Extend it at a
point by the supremum of the assigned values to its left,
including the point if assigned. There is no jump because
the range is dense, and no constant interval because the
domain is dense and the original correspondence strictly
increasing. This is an increasing homeomorphism fixing the
endpoints. The conjugacy equation holds by continuity.
Every assignment in the construction was forced.
\end{proof}

\begin{remark}[The auxiliary space]
For a member of $\klass_\kappa$ in $\ambient$, the infinite
word determines all the least periods by
Proposition~\ref{real:symbolic}. The critical point is
recurrent and nonperiodic. Lemma~\ref{real:singer} and
repulsion at one give repulsion of every cycle. Thus
Proposition~\ref{sc:order} applies to the entire class in this
space. We shall check repulsion separately when pulling a
chart back to a diffeomorphic part outside $\ambient$.
\end{remark}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\letter in {0/f,7.6/g}{
 \begin{scope}[shift={(\x,0)}]
 \draw[axisline,->] (.3,.6)--(6.55,.6) node[right]{$x$};
 \draw[axisline,->] (3.3,-.2)--(3.3,3.63);
 \draw[guide] (.55,.6)--(.55,3.27)--(6.05,3.27)--(6.05,.6);
 \ifdim \x pt=0pt
  \draw[primary,domain=-1:1,samples=80] plot({3.3+2.75*\x},{.08+3.19*(\x)^2});
  \foreach \r/\y in {1.64/1.2145,2.18/2.0845}{
   \draw[second] (3.3-\r,\y)--(3.3+\r,\y);
   \foreach \sg in {-1,1}{
    \draw[guide] (3.3+\sg*\r,.6)--(3.3+\sg*\r,\y);
    \node[hot,inner sep=1.6pt] at (3.3+\sg*\r,\y){};
   }
  }
 \else
  \draw[primary,domain=-1:1,samples=80] plot({3.3+2.75*\x},{.21+3.06*(\x)^4});
  \foreach \r/\y in {1.91/.9221,2.37/1.898}{
   \draw[second] (3.3-\r,\y)--(3.3+\r,\y);
   \foreach \sg in {-1,1}{
    \draw[guide] (3.3+\sg*\r,.6)--(3.3+\sg*\r,\y);
    \node[hot,inner sep=1.6pt] at (3.3+\sg*\r,\y){};
   }
  }
 \fi
 \node[txt] at (1.45,3.6){Branches of $\letter$};
 \node[below] at (.55,.6){$-1$};
 \node[below] at (6.05,.6){$1$};
 \node[below] at (3.3,-.21){$0$};
 \end{scope}
}
\draw[move] (6.47,1.62)--(7.68,1.62);
\end{tikzpicture}
\caption[Matching the two preimages]{One extension of an order
correspondence. Match the lower horizontal levels in the two
pictures and the upper ones. The four new points have forced
partners. On the left branch the larger value has the smaller
preimage. The shapes are schematic.}\label{fig:preimageclass}
\end{bookfigure}

\section{Return to a tower in the chosen norm}

For this chapter let $\ambient_s$ denote the conditions of
\eqref{eq:ambient} imposed in $C^s$. In particular
$\ambient_{12}=\ambient$. We first need to be sure that the
graph captures nearby members in the very norm in which we
want to differentiate.

\begin{lemma}[The local identification for every $s\ge3$]\label{sc:identify}
\lean{mapping/Universality/GraphRadius,mapping/Universality/ConjugateClass,mapping/Universality/TowerSlices,mapping/Universality/ForwardGraph,mapping/Universality/IdentifyNear,mapping/UniformEntry}
Fix $s\ge3$. There is a radius independent of the tower
such that in the $C^s$ ball of this radius at $\phi_0(Y)$,
the diffeomorphic parts with the critical signs of $Y$ are precisely
the points of the graph \eqref{pl:point} in the ball.
The assertion holds on reducing the domain of the graph
to any prescribed smaller common ball and reducing the
identification radius accordingly.
\end{lemma}
\begin{proof}
The space $\ambient_s$ is open by \eqref{per:negative}.
At each tower center the extension of a perturbation used
before \eqref{gr:open} only uses its first three derivatives.
Proximity in $C^s$ controls this extension in $C^3$.
In particular the full inverse has positive Schwarzian
and the three margins are positive. The direction
$V_Y(t)=(1-t)\phi_0(Y)'(t)$ belongs to every $\Bsp^s$.
A $C^s$ ball of directions about it gives the same positive
lower bound in \eqref{gr:open}.

For clarity, the differentiation in Lemma~\ref{gr:growth}
can be performed on the \emph{whole} finite renormalization at
once. In \eqref{pl:charts} we have finitely many evaluations,
regular lateral powers and a scalar implicit root. One
parameter derivative and up to two spatial derivatives need
at most three derivatives of the input. Regrouping the
result gives the one-step variations in \eqref{sl:quot}.
Thus no derivative is spent per renormalization. The compactness
argument in Lemma~\ref{gr:reach} uses the bounds on first
derivatives and continuation of finitely many marks.
The sign calculation in Lemma~\ref{gr:cross} is unchanged.
This gives the line uniqueness of Chapter~\ref{ch:crossing}
in $\ambient_s$, uniformly by the finite covering argument
of Proposition~\ref{gr:uniform}.

The graph in Theorem~\ref{pl:graph} follows the prescribed
branches. The last paragraph of its proof puts every point
in $\ambient_s$ and gives the prescribed signs also when
$s\ne12$. On the unstable line the two norms of orders
$s$ and $s-1$ are uniformly equivalent. The nonzero vector
$U_0V_Y$ and the stable projection give the same functional
$\pi_Y$ as in Chapter~\ref{ch:compare}, bounded uniformly
in this norm by Theorems~\ref{lin:dynamics} and~\ref{rk:one}.
Take the common bound $M$ of that chapter in $C^s$ and
choose $M^3\delta_0\le1/4$ in \eqref{pl:smallLip}. The
scalar equation \eqref{pl:transverse} now has a solution on
each sufficiently short displaced line. For a diffeomorphic part of the
given itinerary this solution must again be zero by line
uniqueness. The explicit choices after \eqref{pl:transverse}
allow any reduction of the graph radius.
\end{proof}

\begin{remark}[The order of the choices]\label{sc:choices}
Fix the bound $K$ of Lemma~\ref{pl:linearlemma} at $s$ and
$s-1$, and take $\epsilon$ as small as in the proof of
Theorem~\ref{pl:graph}. We can require
$K e^\gamma\epsilon<1/4$. Choose the block length $h$ by
Lemma~\ref{pl:block}. All subsequent reductions of the
strong radius are made at this fixed $h$. In particular each
intermediate diffeomorphic part is close in $C^3$ to its reference and
its first two derivatives have common bounds with the first
derivative bounded away from zero. We write $v_k$ for the
displacement at level $kh$, reserving $i$ for the level
itself. The linearized block at the reference is $L_{kh}$.
\end{remark}

\section{Two derivative estimates at a displaced diffeomorphic part}

At a displacement $z$ on level $i$ let $\mathcal L_i(z)$
be the directional derivative of the block
$\mathcal F_i$ in \eqref{pl:charts}. As in the last part of
Lemma~\ref{pl:block}, it is obtained by applying
\eqref{lin:return} and \eqref{lin:endpoint} to the displaced
data. In particular $\mathcal L_i(0)=L_i$. The exponent stays fixed.

\begin{lemma}[Moving an evaluation twice]\label{sc:finite}
\lean{mapping/Universality/SecondEstimates,mapping/Universality/SecondWindows,mapping/Universality/BlockChanges}
For displacements $z,\widetilde z$ in the chosen strong
ball the linearization acts boundedly on $\Bsp^j$ for
$1\le j\le s-1$, with bounds depending on the block length.
For $d\in\Bsp^{s-1}$ we have
\begin{align}
 \norm{(\mathcal L_i(z)-L_i)d}_{s-1}
       &\le\epsilon\norm d_{s-1},\label{sc:small}\\
 \norm{(\mathcal L_i(\widetilde z)-\mathcal L_i(z))d}_{s-2}
       &\le C_h\norm{\widetilde z-z}_{s-1}\norm d_{s-1},
                                                   \label{sc:change}\\
 \norm{\mathcal F_i(\widetilde z)-\mathcal F_i(z)
         -\mathcal L_i(z)(\widetilde z-z)}_{s-2}
       &\le C_h\norm{\widetilde z-z}_{s-1}^2.       \label{sc:second}
\end{align}
For a fixed finite list at a single $C^s$ diffeomorphic part with
repelling marks and the hypotheses of Lemma~\ref{lin:marks},
the boundedness and the last two inequalities hold locally
with a constant depending on that list. In this case the
change of the output in $C^{s-1}$ is bounded by a constant
times the change of the input in $C^{s-1}$.
\end{lemma}
\begin{proof}
For a given list the signed endpoint and its velocity are
controlled by the scalar periodic equation. All its
evaluations are regular. The linearization in the diffeomorphic part has terms
of the form
\[
              c_l(t)d(\theta_l(t))
       \quad\hbox{and}\quad e_l(t)d(\theta_l(1)),
\]
where $\theta_l$ now uses the displaced diffeomorphic part. By
\eqref{lin:return}--\eqref{lin:endpoint} the coefficients
are products and quotients of the finite charts, diffeomorphic parts
and their first derivatives, and the scalar multiplier
minus one enters a denominator. The marks persist, the
relevant derivatives of the charts do not vanish, and
the denominators are bounded away from zero. This proves
boundedness on the stated spaces. Inequality~\eqref{sc:small}
is precisely the operator estimate proved immediately
before \eqref{pl:secant}. The estimate first applies to
$C^s$ directions and extends by density.

For \eqref{sc:change}, put
$\Delta=\norm{\widetilde z-z}_{s-1}$. First the endpoint
moves by at most $C_h\Delta$, by differentiation of its
scalar equation along the segment. Follow the charts in
\eqref{pl:charts} through spatial order $s-1$. In comparing
two terms with a derivative of the diffeomorphic part of order $j\le s-1$,
change the diffeomorphic part at the same input at cost at most
$\Delta$. Moving this input costs its displacement times
a common $C^s$ bound. All derivatives of the lateral powers
on the compact ranges are bounded. Starting with
$\theta_0$, induction on the visits now gives
$C_h\Delta$ for the change of each chart through order
$s-1$. In particular the coefficients above change by
at most $C_h\Delta$ through order $s-2$. In the output
derivatives through order $s-2$ the difference of two
evaluations of $d^{(j)}$ costs at most
$C_h\Delta\norm d_{s-1}$, including when $j=s-2$.
Subtracting the products one factor at a time gives
\eqref{sc:change}. The endpoint terms obey the same bound
with no spatial derivative falling on their evaluations.

Along a fixed segment of strong inputs the derivative into
$\Bsp^{s-1}$ is continuous, by the finite formulas and
uniform continuity of the highest spatial derivatives on
that segment. Integrate first its bound in $\Bsp^{s-1}$
and then its difference from the initial derivative in
$\Bsp^{s-2}$. This proves both remaining assertions. For a
fixed list away from the compact family we use the same
proof on one sufficiently small neighborhood of its base.
No smallness in \eqref{sc:small} is asserted there.
\end{proof}

\section{Only the initial unstable component}

Take an orbit of the local stable set and write
\[
 \Phi_k=\phi_{kh}(Y)+v_k,\qquad
 v_{k+1}=\mathcal F_{kh}(v_k),\qquad
 A_k=\mathcal L_{kh}(v_k).
\]
Here $\Phi_k$ is a diffeomorphic part and $A_k$ acts on variations at the
beginning of the block. At each single step of this orbit we
can use Lemma~\ref{sl:mass}. To check this point, make the
strong ball sufficiently small at the intermediate steps
as in Remark~\ref{sc:choices}. The extension used in
Chapter~\ref{ch:crossing} supplies the required full inverse
at each starting level. Its Schwarzian and the three margins
are strictly positive by continuity at the tower. All
cycles repel by recurrence, \eqref{per:negative} and
Lemma~\ref{real:singer}. Apply Proposition~\ref{sl:finite}
to the one step. We do not have to identify the extensions
chosen at successive levels, since the slope uses only the
actual diffeomorphic parts on $J$.

\begin{lemma}[An error seen with one derivative]\label{sc:forced}
\lean{mapping/Universality/StrongInitial,mapping/Universality/GraphEstimates,mapping/Applications/FiniteSlopes}
There is a constant $C_h$ uniform over these orbits such
that every bounded sequence $Z_k$ in $\Bsp^1$, $k\ge0$,
with $Z_0\in U_0\Bsp^s$ satisfies
\begin{equation}\label{sc:weakbound}
       \norm{Z_0}_s\le C_h
               \sup_{k\ge0}\norm{Z_{k+1}-A_kZ_k}_1 .
\end{equation}
\end{lemma}
\begin{proof}
For a diffeomorphic part $p$ in the orbit define the slope of $W$ by
$-(W/p')'$, as in \eqref{sl:slope}. Its uniform norm is at
most $C\norm W_1$, with a common $C$ from the bounds on
$p',1/p'$ and $p''$. If this slope is at least $m\ge0$
everywhere, the one-step image has slope at least $2m$
by \eqref{sl:massineq} and the fact that the period is at
least two. Insert the intermediate variations during one
block. An error $e$ added at the last site therefore
changes the lower bound $2^h m$ by at most $C\norm e_1$.
This also holds for the action on $C^1$ directions, by
the explicit finite formula.

Consequently a sequence starting with slope at least
$1/2$ and having every error smaller than
$\alpha=1/(4C)$ in $C^1$ cannot be bounded in $C^1$.
At each step between retained sites its minimum slope
grows by a factor at least $3/2$, since
$2m-1/4\ge 3m/2$ for $m\ge1/2$.

We know the initial unstable line, but its slope need
not have been computed. Write $V=V_Y$ and
$Z_0=c\,U_0V$ using Theorem~\ref{rk:one}. For $c=0$
there is nothing to prove. For $c\ne0$ consider
\[
       W_k=c^{-1} Z_k+T_{kh:0}P_0V .
\]
This sequence is bounded in $\Bsp^1$ by the linear stable
estimate. It starts at $V$, whose slope relative to $\Phi_0$
is at least $1/2$ by closeness in $C^2$ to the reference.
Its error is
\[
  W_{k+1}-A_kW_k
     = c^{-1}(Z_{k+1}-A_kZ_k)
       +(L_{kh}-A_k)T_{kh:0}P_0V .
\]
By \eqref{sc:change} with $z=0$, the second term has
$C^1$ norm at most
$C_h\norm{v_k}_{s-1}\norm{T_{kh:0}P_0V}_{s-1}$.
Here we use $s-2\ge1$. The last norm is bounded uniformly
by Theorem~\ref{lin:dynamics}. Reduce the strong radius at
the fixed $h$ so that this product is less than $\alpha/2$.
If the supremum in \eqref{sc:weakbound} were less than
$|c|\alpha/2$, all errors of $W$ would be smaller than
$\alpha$, a contradiction. Thus $|c|$ is at most $2/\alpha$
times that supremum. Use the common bound on
$\norm{U_0V}_s$ to finish.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
 \draw[axisline,->] (.25,.35)--(6.55,.35) node[right]{$k$};
 \draw[axisline,->] (.57,.12)--(.57,4.32);
 \draw[guide] (.57,.775)--(6.36,.775);
 \node[left] at (.55,.775){$\tfrac12$};
 \foreach \k in {0,1,2,3,4}{
  \pgfmathsetmacro{\lo}{.25+.25*pow(2,\k)}
  \pgfmathsetmacro{\hi}{.5+.5*pow(2,\k)}
  \pgfmathsetmacro{\xx}{1+1.22*\k}
  \node[below] at (\xx,.34){$\k$};
  \draw[primary,line width=2.1pt] (\xx,.36)--(\xx,{.35+.85*\lo});
  \ifnum\k<4
   \draw[second,->] (\xx,{.35+.85*\lo})--({\xx+1.2},{.35+.85*\hi});
   \draw[move] ({\xx+1.22},{.35+.85*\hi})--({\xx+1.22},{.35+.85*(\hi-.25)});
  \fi}
 \node[txt,anchor=west] at (.96,4.16){Minimum slope};
\end{scope}
\draw[guide] (7.3,.1)--(7.3,4.36);
\begin{scope}[shift={(7.85,0)}]
 \draw[axisline,->] (.1,.58)--(6.63,.58) node[right]{$P_0$};
 \draw[axisline,->] (1.15,.09)--(1.15,4.12) node[above]{$U_0$};
 \draw[primary,->] (1.15,.58)--(1.15,3.17);
 \draw[second,->] (1.15,3.17)--(5.61,3.17);
 \draw[orbit,->] (1.15,.58)--(5.61,3.17);
 \node[left] at (1.06,2.43){$c^{-1}Z_0$};
 \node[above] at (3.42,3.17){$P_0V$};
 \node[below right] at (4.24,2.41){$V$};
\end{scope}
\end{tikzpicture}
\caption[Detecting one unstable component]{At left the weakest
one-step growth, with an error of $1/4$ removed after each
doubling. At right the addition of an unperturbed stable
trajectory makes the initial vector exactly $V$. Its slope
is known even though the slope of $U_0V$ is not.}\label{fig:weaknormal}
\end{bookfigure}

\section{The derivative and the normal functional}\index[subject]{normal functional!to a topological class}

We keep the same block length. For a stable coordinate
$w\in P_0\Bsp^s$ in the open graph ball, let $v_k(w)$
be its orbit of displacements. Recall the estimate obtained
in the proof of Theorem~\ref{pl:graph},
\begin{equation}\label{sc:traj}
 \sup_{k\ge0}\norm{v_k(\widetilde w)-v_k(w)}_{s-1}
                       \le 2K\norm{\widetilde w-w}_{s-1}.
\end{equation}
It concerns differences of two orbits in the weaker norm.
A bound for each orbit relative to the reference would not
give this inequality.

\begin{lemma}[The perturbed linear problem]\label{sc:response}
\lean{mapping/Universality/DisplacedResponse,mapping/Universality/GraphEstimates,mapping/Applications/FiniteSlopes}
For $b\in P_0\Bsp^{s-1}$ there is exactly one bounded
solution in $\Bsp^{s-1}$ of
\begin{equation}\label{sc:tangent}
          P_0\zeta_0(b)=b,\qquad \zeta_{k+1}(b)=A_k\zeta_k(b).
\end{equation}
Here the subscripted $\zeta_k(b)$ are vectors along the
displaced orbit of $w$. They depend linearly on $b$,
with $\sup_k\norm{\zeta_k(b)}_{s-1}\le2K\norm b_{s-1}$.
In fact $\norm{\zeta_k(b)}_{s-1}\le2K e^{-\gamma k}\norm b_{s-1}$.
\end{lemma}
\begin{proof}
Given a trial sequence $Z$, solve \eqref{pl:linear} with
stable datum $b$ and input $(A_k-L_{kh})Z_k$ at site $k+1$.
The resulting map of bounded sequences has Lipschitz
constant at most $K\epsilon$ by \eqref{sc:small} and
Lemma~\ref{pl:linearlemma}. Its unique fixed point solves
\eqref{sc:tangent}. The equation and uniqueness give
linearity. The estimate on its norm follows by absorbing
$K\epsilon$. For the truncated weights of \eqref{pl:weighted}
the input term costs at most $K e^\gamma\epsilon$ times the
weighted norm. Absorb it and choose the truncation past
the desired site. The finitely many ungrouped steps within
each block have uniformly bounded linearizations on
$\Bsp^{s-1}$ by Lemma~\ref{sc:finite}.
\end{proof}

\begin{proposition}[A differentiable local stable set]\label{sc:regular}
\lean{mapping/Universality/GraphPresentation,mapping/Universality/GraphAxis,mapping/Universality/StableHeight}
For fixed $s\ge3$ the graph height $\xi_Y$ is $C^{1,1}$.
Its derivative at $w$ extends to $P_0\Bsp^{s-1}$ by
\[
                    D\xi_Y(w)b=U_0\zeta_0(b).
\]
It vanishes at the origin. With a common constant on the
chosen balls, for $\Delta w=\widetilde w-w$ we have
\begin{align}
 \norm{\xi_Y(\widetilde w)-\xi_Y(w)-D\xi_Y(w)\Delta w}_s
       &\le C\norm{\Delta w}_{s-1}^2,             \label{sc:quad}\\
 \norm{(D\xi_Y(\widetilde w)-D\xi_Y(w))b}_s
       &\le C\norm{\Delta w}_{s-1}\norm b_{s-1}. \label{sc:lip}
\end{align}
The second inequality holds for the extended derivatives.
\end{proposition}
\begin{proof}
For the moment define $D_w b=U_0\zeta_0(b)$. This is a bounded
linear map into $U_0\Bsp^s$ by Lemma~\ref{sc:response} and
the equivalence of norms on the unstable line. Put
\[
 Z_k=v_k(\widetilde w)-v_k(w)-\zeta_k(\Delta w).
\]
Since the stable components at zero cancel,
\[
           Z_0=\xi_Y(\widetilde w)-\xi_Y(w)-D_w\Delta w.
\]
The sequence is bounded in $\Bsp^{s-1}$. Its error
$Z_{k+1}-A_kZ_k$ is exactly the remainder on the left of
\eqref{sc:second} for the two inputs at site $k$. Thus the
supremum of the $C^1$ norms of the errors is bounded by
$C_h(2K)^2\norm{\Delta w}_{s-1}^2$ by \eqref{sc:traj}.
Apply Lemma~\ref{sc:forced}. The result gives
\eqref{sc:quad} with $D_w$ and identifies the Fr\'echet
derivative in the strong norm, since
$\norm{\Delta w}_{s-1}\le\norm{\Delta w}_s$.

Next use the two solutions of \eqref{sc:tangent} with the
\emph{same} datum $b$ at $\widetilde w$ and $w$. Write
$\widetilde A_k$ for the operators along the first orbit.
Their solution difference $Z_k=\widetilde \zeta_k(b)-\zeta_k(b)$
starts in the unstable line, and
\[
        Z_{k+1}-A_kZ_k=(\widetilde A_k-A_k)\widetilde \zeta_k(b).
\]
Inequalities \eqref{sc:change} and \eqref{sc:traj} and the
bound in Lemma~\ref{sc:response} give the uniform error
bound $C_h(2K)^2\norm{\Delta w}_{s-1}\norm b_{s-1}$ in
$C^1$. A second application of Lemma~\ref{sc:forced} proves
\eqref{sc:lip}. At $w=0$ the unperturbed stable orbit of
$b$ already solves \eqref{sc:tangent}, so $D_0b=0$.
\end{proof}

One more use of the same argument will let us differentiate
the defining equation after a long finite renormalization. For
$d\in\Bsp^{s-1}$ define
\begin{equation}\label{sc:normal}
           \nu_w d=U_0d-D\xi_Y(w)P_0d .
\end{equation}
This is the normal component of the displacement $d$
relative to the tangent graph. It takes values in the
fixed unstable line.

\begin{lemma}[A normal defined with one derivative]\label{sc:one}
\lean{mapping/Universality/CovectorExtension,mapping/Universality/BetweenBlocks,mapping/Universality/StrongNormal,mapping/Universality/GraphTangentTest}
The map $\nu_w$ is the identity on $U_0\Bsp^s$ and
$\norm{\nu_w d}_s\le C\norm d_1$. It therefore extends
continuously to $\Bsp^1$. For $d\in\Bsp^{s-1}$ the
following are equivalent.
\begin{enumerate}
\item $\nu_w d=0$.
\item The forward linearized trajectory of $d$ is bounded in $\Bsp^1$.
\item The same trajectory converges exponentially to zero in $\Bsp^{s-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
The identity on the line follows from $P_0U_0=0$.
Take $b=P_0d$ in \eqref{sc:tangent}. Form the sequence
$Z_0=d-\zeta_0(b)$ and $Z_k=-\zeta_k(b)$ for $k>0$. Its initial
value is $\nu_w d$. The only error is $-A_0d$ at the first
step. Lemma~\ref{sc:forced} and the bound on $A_0$ in
$\Bsp^1$ give the desired estimate. For the extension,
approximate the first derivative of a variation uniformly
by polynomials and integrate from one. This gives density
with the correct endpoint condition.

When $\nu_wd=0$ we have $d=\zeta_0(b)$. Lemma~\ref{sc:response}
gives exponential decay, also on inserting intermediate
steps. This implies boundedness in $C^1$. Conversely,
subtract $\zeta_k(b)$ from the bounded trajectory at the block
beginnings. The resulting sequence starts at $\nu_w d$,
is bounded in $\Bsp^1$ and has zero errors. Apply
Lemma~\ref{sc:forced} once more.
\end{proof}

\begin{remark}[What has been differentiated]
The derivative just constructed belongs to a graph over
a stable space of diffeomorphic parts. Even at $s=3$ it is locally
Lipschitz. The linearized motion of points \emph{on}
the graph was obtained in $C^{s-1}$. No differentiability
of the renormalization operator as a map from $C^s$ to
itself has been used.
\end{remark}

\section{The normal functional after finitely many renormalizations}

The level at which the initial map first comes close to a
tower can be arbitrarily deep. We will pull the defining
equation of the graph back to that map. By
Lemma~\ref{sc:one} we can test the normal using variations
with one derivative. In this space there is an elementary
lift, even when two intervals of the cycle touch.

\begin{lemma}[Lifting a prescribed output]\label{sc:lift}
\lean{mapping/Universality/MarkedLifting,mapping/Universality/WeakCoordinates,mapping/Universality/WeakList,mapping/Universality/StepFormula,mapping/Universality/FoldedStep,mapping/Universality/FactorLinearization,mapping/Universality/FiniteLifting}
At a full marked step with a $C^s$ diffeomorphic part as in
Lemma~\ref{lin:marks}, the linearization in the coordinate
of the diffeomorphic part extends to a bounded surjection
$\Bsp^1\to\Bsp^1$. Consequently the linearization of any
fixed finite list of such steps maps $\Bsp^s$ to a dense
subspace of $\Bsp^1$.
\end{lemma}
\begin{proof}
Write $\phi,\wh\phi$ for the two diffeomorphic parts at the ends of the
step, $a$ for its signed endpoint, $q$ for the period and
$b=|a|^\ell$ for the endpoint after folding. The first
input to $\phi$ is $\theta_0(t)=bt$. Each later input
$\theta_j(t)$ lies in $[b,1)$ by disjointness from the
central interior. Equality at $1$ in the upper bound is
excluded, since the fixed endpoint cannot return to the
central interval. The $\theta_j$ have nowhere vanishing
derivative.

Let the desired output be $d\in\Bsp^1$. Divide it by
$\wh\phi'$ and call the quotient $z$. We seek an input
$\phi'\vartheta$ with $\vartheta(1)=0$. By
\eqref{sl:quot} it suffices to arrange
\begin{equation}\label{sc:liftidentity}
       \sum_{j=0}^{q-1}
            \frac{\vartheta(\theta_j(t))}{\theta_j'(t)}
                        =z(t).
\end{equation}
The value at $1$ then vanishes, so the scale correction
is zero. Boundedness of the operator follows directly
from \eqref{sl:quot} and regularity of the charts.

On $[b,1]$ first prescribe $\vartheta=0$ at one and at
all the distinct points $\theta_j(1)$. Prescribe derivative
zero there except at $b$, where we prescribe
\[
  \vartheta'(b)=\frac{z'(1)}{m},\qquad
        m=\#\{j:0\le j<q,\ \theta_j(1)=b\}.
\]
The number $m$ is positive because $j=0$ is counted.
A cubic polynomial on each consecutive interval with the
given endpoint values and slopes supplies a $C^1$ function
on $[b,1]$. Now set
\begin{equation}\label{sc:inner}
  \vartheta(bt)=b\left(z(t)-
       \sum_{j=1}^{q-1}
           \frac{\vartheta(\theta_j(t))}{\theta_j'(t)}\right).
\end{equation}
All the values on the right have already been specified.
At $t=1$ the value from the left at $b$ is zero.
For the derivative notice that
\[
  \left(\frac{\vartheta\circ\theta_j}{\theta_j'}\right)'(1)
                =\vartheta'(\theta_j(1))
\]
because the value of $\vartheta$ there vanishes. Thus the
left derivative supplied by \eqref{sc:inner} is
$z'(1)-(m-1)z'(1)/m=z'(1)/m$. Every contact has contributed
with the same sign, even on a decreasing branch. This
proves $C^1$ matching and \eqref{sc:liftidentity}.

Lift successively through the finite list in reverse order.
The composition agrees on smooth directions with the
linearization of the list by the finite chain rule.
Approximate the lifted variation in $\Bsp^1$ by polynomials
vanishing at one. Continuity of this finite product on
$\Bsp^1$ proves density.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \fill[haze] (.5,.5) rectangle (5.34,3.43);
 \fill[apricot!20] (5.34,.5) rectangle (14.04,3.43);
 \draw[guide] (5.34,.15)--(5.34,3.7);
 \draw[axisline,->] (.32,1.85)--(14.36,1.85);
 \draw[primary] (.5,1.14) to[out=44,in=195] (2.1,2.29)
   to[out=15,in=195] (3.32,1.55) to[out=15,in=225] (5.34,1.85);
 \draw[second] (5.34,1.85) to[out=45,in=180] (8.83,1.85)
   --(12.13,1.85)--(14.04,1.85);
 \draw[orbit] (4.51,1.02)--(6.17,2.68);
 \foreach \x/\lab in {.5/0,5.34/b,8.83/{\theta_j(1)},12.13/{\theta_l(1)},14.04/1}{
   \draw[guide] (\x,1.85)--(\x,.44);
   \node[below] at (\x,.43){$\lab$};}
 \foreach \x in {5.34,8.83,12.13,14.04}{\node[hot] at (\x,1.85){};}
 \node[txt] at (2.84,3.08){Solve for the first input};
 \node[txt] at (10.3,3.08){Prescribe the values and first derivatives};
 \node[above left,orchid] at (5.06,2.04){$z'(1)/m$};
\end{tikzpicture}
\caption[Matching at the folded endpoint]{First determine the
variation in quotient coordinates on the right. The left part
is then determined by the desired output. When the marked
endpoint is visited several times, the slope at the join is
divided by the number of visits.}\label{fig:liftclass}
\end{bookfigure}

\section{A chart at the original diffeomorphic part}

Return to a diffeomorphic part $\phi$ as in Theorem~\ref{th:smoothclass}.
Choose the common radius of Lemma~\ref{sc:identify} small
enough for all the estimates above. By Theorem~\ref{per:tail}
there is a depth $N$ and a tower $Y$ with exactly the combinatorics
of $f$ from $N$ such that $\phi_N(f)$ lies within one third
of this radius of $\phi_0(Y)$. We make the choice for $f$
alone. Since every cycle repels, all its first $N$ marks
persist. For a nearby diffeomorphic part $p$ write
\[
      \Delta_N(p)=\phi_N(p\circ Q_\ell)-\phi_0(Y)
\]
using this finite continuation, regardless of whether there
is any further renormalization. By Lemma~\ref{lin:marks} this
displacement stays in the chosen ball in $\Bsp^s$.

\begin{lemma}[Recognizing the class at a fixed depth]\label{sc:pull}
\lean{mapping/Universality/OriginalChart,mapping/Universality/ClassEquation,mapping/Universality/FixedDepth,mapping/Universality/DepthChoice,mapping/Universality/ConjugacyTest,mapping/Universality/OriginalRepulsion,mapping/Universality/ReturningCycle,mapping/Universality/OutsideGrowth,mapping/Universality/RegularExpansion,mapping/UniformEntry}
In a sufficiently small neighborhood of $\phi$, the maps
topologically conjugate to $f$ are exactly the zeros of
\begin{equation}\label{sc:defining}
        \mathcal H(p)=U_0 \Delta_N(p)-\xi_Y(P_0 \Delta_N(p)).
\end{equation}
\end{lemma}
\begin{proof}
Shrink the neighborhood so that $P_0 \Delta_N(p)$ is in the graph
domain, using the projection bound when choosing the initial
radius. The finite list determines all signs at times not
divisible by its product period $q_N$. At multiples of $q_N$
the signs are the signs in the renormalized system multiplied
by the sign of the continued endpoint $a_N$. This follows
by iterating \eqref{dyn:R} and using the lateral intervals
at the other times. Hence the initial signs agree exactly
when the renormalized itinerary is that of $Y$. By
Lemma~\ref{sc:identify} this is equivalent to
$\mathcal H(p)=0$. Conjugacy implies these signs.

Suppose conversely that they agree. The map has all the
prescribed types by Proposition~\ref{real:symbolic}. All
cycles of the renormalized system repel by its membership in
the graph ball, \eqref{per:negative}, recurrence and
Lemma~\ref{real:singer}. A periodic orbit which meets the
interior of the continued central interval therefore repels.
Take a common multiple of its period and $q_N$ at that
point and use affine conjugacy of the iterates.

The other cycles avoid a fixed open interval $V$ about zero
contained in all these central intervals. For the original
map $f$, the compact set
$\bigcap_{j\ge0} f^{-j}(I\setminus V)$ is forward invariant,
contains no critical point and has only repelling cycles.
By Ma\~n\'e's expansion theorem \cite{Mane}, as recalled in
Chapter~\ref{ch:expansion} before
Lemma~\ref{real:le:small}, there is a fixed $m$ with
$|(f^m)'|>2$ there. For nearby maps this rules out any
nonrepelling cycle avoiding $V$. Otherwise take a sequence
of such maps converging to $f$ and on each offending cycle
choose a point where the absolute derivative of the $m$th
iterate is at most one. Such a point exists because the
product over the cycle equals the absolute multiplier to
the power $m$. A subsequential limit belongs to the compact
set above by continuity of every fixed iterate, but has
$|(f^m)'|\le1$. This contradiction proves repulsion for
the remaining cycles. Now Proposition~\ref{sc:order} gives
the conjugacy.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:smoothclass}]
We differentiate \eqref{sc:defining} with care about the\index[subject]{main theorems!D, Banach manifold structure}
norms. Write $w=P_0\Delta_N(p)$ and $T_{N:0}(p)$ for the linearization of
the finite list at $p$. The notation for a product of
linearizations extends \eqref{lin:return}--\eqref{lin:endpoint}
to these marked diffeomorphic parts. At the reference $p=\phi$ we also
write $T_{N:0}(\phi)b=DR_f^N\cdot b$ in the coordinates of the diffeomorphic part.
For $\widetilde p=p+b$ in the neighborhood put
$e=\Delta_N(\widetilde p)-\Delta_N(p)$. Lemma~\ref{sc:finite}
gives
\begin{align*}
   \norm e_{s-1}&\le C_N\norm b_s,\\
   \norm{e-T_{N:0}(p)b}_1&\le C_N\norm b_s^2,\\
   \norm{(T_{N:0}(\widetilde p)-T_{N:0}(p))d}_1
                &\le C_N\norm b_s\norm d_s\qquad(d\in\Bsp^s).
\end{align*}
The same fixed list gives a uniform local bound from
$\Bsp^s$ to $\Bsp^{s-1}$ for $T_{N:0}(p)$.
Apply \eqref{sc:quad} with increment $P_0e$ and use the
bounded projection on $\Bsp^{s-1}$. This gives
\[
   \norm{\mathcal H(\widetilde p)-\mathcal H(p)-\nu_w e}_s
                           \le C_N'\norm b_s^2.
\]
By Lemma~\ref{sc:one} we can replace $e$ here by
$T_{N:0}(p)b$ at a further quadratic cost. This proves
\begin{equation}\label{sc:derivative}
             D\mathcal H(p)=\nu_w T_{N:0}(p)
                     \quad\hbox{on }\Bsp^s .
\end{equation}
In subtracting two such derivatives, first change the normal
and keep $T_{N:0}(\widetilde p)$ fixed. Inequality~\eqref{sc:lip}
bounds this term on $d$ by a constant times
$\norm{P_0e}_{s-1}\norm{T_{N:0}(\widetilde p)d}_{s-1}$.
Next keep $\nu_w$ fixed and change the product. Use
Lemma~\ref{sc:one} and the third estimate above. Both
terms are bounded by $C_N''\norm b_s\norm d_s$, establishing
local Lipschitz continuity in the operator norm.

The derivative at $\phi$ is onto the unstable line.
Otherwise it would be zero. By Lemma~\ref{sc:lift} its
vanishing would force the continuous extension of $\nu_w$
to vanish on $\Bsp^1$, contradicting the identity on that
line in Lemma~\ref{sc:one}. We can choose a polynomial
variation $V$ vanishing at one on which the derivative is
nonzero, by the approximation in the proof of
Lemma~\ref{sc:lift}. Use the splitting into
$\ker D\mathcal H(\phi)$ and $\R V$. The implicit function
theorem gives a $C^1$ scalar height over that kernel.
To see the additional regularity, fix a linear coordinate
on the unstable line. At a graph point $p$ the derivative
of the height on a horizontal increment $d$ is
\[
             -\frac{D\mathcal H(p)d}{D\mathcal H(p)V}.
\]
The denominator stays bounded away from zero after
shrinking the domain. The graph parametrization is locally
Lipschitz by its continuous derivative. The quotient is
therefore locally Lipschitz in operator norm. By
Lemma~\ref{sc:pull} the resulting $C^{1,1}$ hypersurface
is exactly the topological class in this neighborhood.

Finally, $T_{N:0}(\phi)b$ lies in $\Bsp^{s-1}$ for
$b\in\Bsp^s$. The kernel of \eqref{sc:derivative} thus
consists precisely of the directions with bounded
linearized future in $\Bsp^1$, by Lemma~\ref{sc:one}.
Inserting the finite prefix does not affect boundedness.
At a tower center we take $N=0$, so that
$D\xi_Y(0)=0$ gives the stable tangent space $P_0\Bsp^s$.
\end{proof}

\begin{remark}[What is uniform]
The graph at the beginning of the tail has common estimates
over the tower family for fixed $s,\ell,B$. The finite depth
$N$, the coordinate neighborhood at $\phi$ and the constants
for pulling the graph back may depend on $\phi$. Neither a
choice of one common depth for all smooth initial diffeomorphic parts
nor periodicity of the word has been used.
\end{remark}

\section{The case of a neutral endpoint}

The extra hypothesis in Theorem~\ref{th:smoothclass} has a
different purpose from any assumption made for exponential
universality. We can see this without changing a single
point of the critical orbit.

\begin{proposition}[A one-sided tangent]\label{sc:neutral}
\lean{mapping/Universality/OneSidedTangent,mapping/Universality/NeutralSegment,mapping/Universality/MultiplierBound,mapping/Universality/NoRetraction,mapping/Universality/EndpointSegment,mapping/Universality/NeutralCore,mapping/Universality/NeutralBend,mapping/Universality/UnchangedBand}
For every order and every infinite word of prime types as\index[subject]{topological class!neutral endpoint}
in Theorem~\ref{th:unique} there is a normalized map with
a smooth diffeomorphic part and this word whose topological class in the
normalized $C^s$ space of diffeomorphic parts, $s\ge3$, is not an embedded
$C^1$ submanifold without boundary at its diffeomorphic part.
\end{proposition}
\begin{proof}
Use Proposition~\ref{real:symbolic} to realize the word by
$p_c(x)=c+(1-c)Q_\ell(x)$. For $0\le x<1$ we have
$p_c(x)<x$, since $x^\ell\le x$ and $c<0$.
Moreover $p_c'(1)>1$. Choose $b<1$ so close to one that
$|c|<b$, $p_c(b)>0$ and
\[
              p_c(x)<x-(1-x)^2<x\qquad(b\le x<1).
\]
The first strict inequality follows from the endpoint
derivatives. Use a smooth nondecreasing cutoff, zero up to
$b$ and one near $1$, as the weight of $x-(1-x)^2$ in a
convex combination with $p_c$ on $[0,1]$. Reflect the
result evenly to get $g$. Both original branches have
positive derivative for $x>0$ and the derivative of the
cutoff multiplies a nonnegative difference. Thus $g$ has
positive derivative there. Its diffeomorphic part $p$ is smooth,
since near zero the diffeomorphic part is still affine, and $g'(1)=1$.
The interval $[-b,b]$ is invariant because $|c|<b$ and
$0<p_c(b)<b$. The critical orbit is unchanged.

Take a smooth variation $W$ supported in $(b^\ell,1]$,
equal to $t-1$ near $t=1$ and nonpositive everywhere.
For every sufficiently small $\lambda\ge0$ the diffeomorphic part
$p+\lambda W$ is increasing. The corresponding map
$g_\lambda$ agrees with $g$ on $[-b,b]$, and both lie
below the diagonal on $[b,1)$. We claim that $g_\lambda$
is conjugate to $g$. Begin with the identity on $[-b,b]$.
Set $b_0=b$ and define $b_{j+1}$ as the positive
preimage of $b_j$ by $g$. Use the analogous points for
$g_\lambda$. Both sequences increase to one since there
is no other positive fixed point. On $[b_0,b_1]$ pull
the identity on $[g(b),b]$ back by the two increasing
branches. On each subsequent interval pull the conjugacy
back from the preceding interval. The definitions agree
at their endpoints. Extend by continuity at one, and by
odd reflection to the negative side. This proves the claim.

For any nearby conjugate the derivative at the fixed
endpoint must be at least one. Otherwise the graph would
lie above the diagonal just to the left of one and below
it at zero, giving an additional fixed point in $(0,1)$.
Hence the affine observable $p_1\mapsto\ell p_1'(1)$ has
a minimum on the class at $p$. On a $C^1$ submanifold
without boundary its derivative would vanish on every
tangent vector. The one-sided curve $p+\lambda W$ has
initial velocity $W$ in that tangent space, as can be
seen by differentiating its vanishing normal coordinate
from the right. But $\ell W'(1)>0$. This is impossible.
\end{proof}

\begin{remark}[Two distinct conclusions]
Theorem~\ref{th:univ} still applies to this example. A
condition about the topological class on the entire interval
can detect the endpoint even when the restrictive returns
never visit the region we changed.
\end{remark}

\leanstep{Separate the crossing, the estimate for one initial
component and the calculus of the graph. In the last step
the second-order error is measured in the norm with one
derivative before applying the normal. The lifting lemma
requires matching just a value and a first derivative at
each contact. In a formal statement of the tangent criterion
record the norms of the input, the intermediate linear
trajectory and the output separately.}


\chapter{The two sides of a topological class}\label{ch:connected}
\chaptermark{The two sides of a class}

\stab{
\isym{ell}{\ell}\isym{B}{B}\isym{phi}{\phi}\isym{f}{f}\isym{X}{\ambient}\isym{kappa}{\kappa}\isymdef{omega j kappa}{\omega_j(\kappa)}\isym{C kappa}{\klass_\kappa}\isym{X kappa pm}{\ambient_\kappa^\pm}\isym{L ell B}{\Locus}\isym{itin}{\itinerary}%
$\ell,\ B$&We assume the hypotheses of Theorem~\ref{an:goal}. The integer $B\ge2$ bounds the least periods of successive restrictive intervals.\\
$\phi,\ f,\ \ambient$&The diffeomorphic part $\phi$ belongs to the auxiliary space \eqref{eq:ambient}. It gives $f=\phi\circ Q_\ell$ on $I$.\\
$\kappa,\ \omega_j(\kappa)$&The combinatorics lists prime types from level zero. The sign it prescribes for the critical image at time $j\ge1$ is $\omega_j(\kappa)$.\\
$\klass_\kappa,\ \ambient_\kappa^\pm$&The class realizes these signs. The two open sides correspond to the two strict comparisons.\\
$\Locus,\ \itinerary$&The locus is the union of the classes. The itinerary map sends each diffeomorphic part in it to its combinatorics in $\Sigma_B$.\\
}
\index[subject]{topological class!two sides}%

In this chapter we show that a topological class has two sides at
each of its points. On either side we can already join
any two points by Proposition~\ref{side:paths}. The difficulty
is at the endpoints of the desired path. At a tower we can leave
the class in either direction. At an arbitrary diffeomorphic part, even with a
smooth graph chart, we must exclude that both local
halves have the same itinerary comparison.

We do this by following the orientation of one restrictive
interval. Then we can use the square of Lemma~\ref{side:square}
with arbitrary endpoints in the class.

\section{The class as a fiber}

By Proposition~\ref{real:symbolic} each prescribed sign
$\omega_j(\kappa)$ is nonzero and depends on a finite prefix of
$\kappa$. Conversely the signs recover the types. Thus
\[
 \klass_\kappa=\{\phi\in\ambient:
    \sgn f^j(0)=\omega_j(\kappa)\text{ for every }j\ge1\}
\]
is exactly the fiber of $\itinerary$ over $\kappa$. Every combinatorics
occurs. For instance, extend it by any past and take the central
diffeomorphic part of the tower of Theorem~\ref{th:unique}. The critical point
of each member is recurrent and nonperiodic. The interior cycles
repel by Lemma~\ref{real:singer} and the endpoint repels by
\eqref{eq:ambient}. Proposition~\ref{sc:order} therefore identifies
this fiber with a topological class for conjugacy on all of $I$.

At the first discrepancy $m$ the sign of
\begin{equation}\label{cn:comparison}
 \left(\prod_{j=1}^{m-1}\omega_j(\kappa)\right)
       \big(\sgn f^m(0)-\omega_m(\kappa)\big)
\end{equation}
decides which of $\ambient_\kappa^+$ and $\ambient_\kappa^-$
contains the diffeomorphic part. An empty product is one. Both comparisons
are open by Proposition~\ref{real:symbolic}, even if $f^m(0)=0$.
This gives closedness of the individual class in $\ambient$.
We will also need to let the prescribed signs vary.

\begin{lemma}[Limits of itineraries]\label{cn:closed}
\lean{mapping/Universality/SymbolicClasses,mapping/Universality/DisplayClasses}
The relation $\phi\in\klass_\kappa$ is closed in
$\ambient\times\Sigma_B$. The locus $\Locus$ is closed in
$\ambient$, and $\itinerary:\Locus\to\Sigma_B$ is continuous.
\end{lemma}
\begin{proof}
Let $\phi_i\to\phi$ in $\ambient$ and $\kappa_i\to\kappa$
with $\phi_i\in\klass_{\kappa_i}$. Suppose $f^m(0)=0$.
Since $(f^m)'(0)=0$, a sufficiently small closed interval
about zero is mapped strictly inside itself by $f^m$ with
derivative of modulus less than $1/2$. Both properties
persist for the $m$th iterates of the nearby maps. Their
critical orbits then approach periodic orbits. Recurrence
would put the critical point on such an orbit, contradicting
nonperiodicity.

Thus no critical sign of the limit vanishes. At each fixed
time $j$ the actual sign passes to the limit by continuity,
while $\omega_j(\kappa_i)$ is eventually $\omega_j(\kappa)$.
This gives $\phi\in\klass_\kappa$. Compactness of the product
of the finite alphabets gives a convergent subsequence of
combinatorics for any convergent sequence of diffeomorphic parts in the locus.
The closed relation places its limit diffeomorphic part in the locus.
Every convergent subsequence of combinatorics has the same limit
by uniqueness. This proves continuity.
\end{proof}

\section{Reaching a prescribed side}

Recall why we can join diffeomorphic parts in a strict comparison set.
In the coordinate $\mathcal W(p)=(p')^{-1/2}$ of
Lemma~\ref{side:ambient} the whole space becomes an open convex
subset of $C^{11}(J)$. A path to the class can be stopped at
a finite critical relation. For two diffeomorphic parts on the same side
choose the relation so far along the target itinerary that it
lies between both diffeomorphic parts and the target. Lemma~\ref{side:finiteopen}
justifies stopping, and Theorem~\ref{side:finite} joins the two
stopping points within that relation. This is the construction
of Proposition~\ref{side:paths}.

\begin{proposition}[The complementary components]\label{cn:sides}
\lean{mapping/Universality/StrictComponents,mapping/Universality/PrimePaths,mapping/Universality/FinitePaths,mapping/Universality/PrimeComponents}
Both $\ambient_\kappa^-$ and $\ambient_\kappa^+$ are nonempty\index[subject]{topological class!complementary components}
and path connected. They are the two connected components of
$\ambient\setminus\klass_\kappa$.
\end{proposition}
\begin{proof}
Take a tower with this combinatorics. Lemma~\ref{gr:cross} gives both
comparisons arbitrarily close to its diffeomorphic part. Apply
Proposition~\ref{side:paths} to the two nonempty sides. They
are disjoint, open and exhaust the complement. A connected
subset of the complement can meet only one of them.
\end{proof}

\begin{remark}[Why allow a positive critical value?]
The diffeomorphic part $p(t)=(1+t)/2$ belongs to $\ambient$. Its first sign
differs from that of every prescribed combinatorics. Requiring $p(0)<0$
throughout the ambient space would add
$\int_0^1\mathcal W(p)(t)^{-2}\,\dd t>1$ to \eqref{side:convex}.
The convexity argument for the upper bound on the integral
would no longer give us paths.
\end{remark}

\section{Orientation at a deep renormalization}

\stab{
\isym{N}{N}\isymdef{q N}{q_N}\isymdef{a N}{a_N}\isym{p}{p}\isymdef{f p}{f_p}\isymdef{Phi N p}{\Phi_N(p)}\isym{lambda}{\lambda}\isym{epsilon}{\epsilon}%
$N,\ q_N,\ a_N$&The depth is fixed. The product of the first $N$ periods is the return time in $I$, and the signed endpoint gives the rescaling in $I$.\\
$p,\ f_p,\ \Phi_N(p)$&The nearby diffeomorphic part gives $f_p=p\circ Q_\ell$. We take the diffeomorphic part of the renormalization using just the first $N$ continued marks.\\
$\lambda,\ \epsilon$&A second target has the same first $N$ types. The sign of the rescaling is $\epsilon=\sgn a_N$.\\
}

Fix $\phi\in\klass_\kappa$ and a depth $N\ge1$. Each of its
first $N$ endpoints repels and all the corresponding critical
values are interior. In the neighborhood of Lemma~\ref{lin:marks}
the continued marks give
\begin{equation}\label{cn:continued}
 \Phi_N(p)(Q_\ell(x))
        =\frac{f_p^{q_N}(a_N(p)x)}{a_N(p)}\qquad(x\in I).
\end{equation}
This is a map of $I$ into itself. Its iterates are available
even if there is no further restrictive interval. Below we write
$a_N$ for $a_N(p)$.

\begin{lemma}[The sign survives the renormalization]\label{cn:sign}
\lean{mapping/Universality/CylinderComparison,mapping/Universality/TraceBlocks,mapping/Universality/ClassReturns,mapping/Universality/ReturnComparison,mapping/Universality/ForcedSigns}
If $\lambda$ and $\kappa$ have the same first $N$ types, comparison
of $p$ with $\lambda$ agrees with comparison of $\Phi_N(p)$ with
$\shift^N\lambda$, including equality.
\end{lemma}
\begin{proof}
At each time $kq_N$ the critical image belongs to $a_N I$.
During the next $q_N-1$ iterates it visits the prescribed lateral
intervals. These avoid zero, and their signs occur in the same
order in every block, for the target as well as for $p$.
One can read them by successively taking residues as in
Proposition~\ref{real:symbolic}. Their product is $\epsilon$.
To see it without differentiating a long iterate, follow the
two points $a_N$ and $0$. At the first image
$f_p(a_N)-f_p(0)>0$ since the diffeomorphic part is increasing. During each
lateral visit the sign of the difference of the images is
multiplied by the sign of the branch. The two images stay on
that same branch and remain distinct by strict monotonicity.
At the renormalization their difference is
\[
        f_p^{q_N}(a_N)-f_p^{q_N}(0)
             = a_N\big(1-\Phi_N(p)(0)\big).
\]
The last factor is positive. Thus the change of order of the
two points gives exactly $\sgn a_N$.

At the multiples of $q_N$, iterating \eqref{cn:continued}
shows that the original sign is the renormalized sign multiplied
by $\epsilon$. The target has the same rescaling sign since
it has the same lateral signs. This proves the equivalence
for equality.

If the first renormalized discrepancy is at time $j$, the original
one is at time $jq_N$. In \eqref{cn:comparison} the $j$ lateral
blocks supply $\epsilon^j$, the $j-1$ preceding multiples supply
an extra $\epsilon^{j-1}$, and the difference of signs supplies
$\epsilon$. The correction to the renormalized comparison is
\[
               \epsilon^j\,\epsilon^{j-1}\,\epsilon
                   =\epsilon^{2j}=1 .
\]
Multiplication by $\epsilon$ also carries zero to zero, so the
same calculation works at a critical relation.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
\node[txt,anchor=east] at (2.15,1.43){original};
\node[txt,anchor=east] at (2.15,-.25){renormalized};
\foreach \i/\x/\t in {1/2.4/q_N,2/6/2q_N,3/9.6/3q_N}{
  \path[fill=haze,rounded corners=2pt] (\x,1.04) rectangle ++(1.59,.78);
  \node[sea] at (\x+.795,1.43){$\epsilon$};
  \node[txt] at (\x+2.52,2.14){$\t$};
  \draw[guide] (\x+2.52,1.01)--(\x+2.52,.15);
  \node[txt] at (\x+2.52,-.88){$\i$};
}
\foreach \i/\x in {1/2.4,2/6}{
 \node at (\x+2.52,1.43){$\epsilon\,\omega'_{\i}$};
 \node at (\x+2.52,-.25){$\omega'_{\i}$};
}
\node[copper] at (12.12,1.43){$\epsilon\,d'_3$};
\node[copper] at (12.12,-.25){$d'_3$};
\draw[move] (12.12,.1)--(12.12,.97) node[midway,right]{$\times\epsilon$};
\draw[axisline] (2.42,.58)--(4.02,.58);
\node[txt] at (3.22,.28){lateral product};
\end{tikzpicture}
\caption[Orientation at a third renormalized image]{Suppose the first
renormalized discrepancy occurs at time three. The first two renormalized
target signs are $\omega'_1,\omega'_2$ and $d'_3$ is the actual sign
minus the target sign at time three. In the top row we multiply
all six entries. Every lateral product contributes the same sign
as the following rescaling.}
\label{fig:cnblocks}
\end{bookfigure}

\section{Both comparisons at an arbitrary diffeomorphic part}

Take a common radius for Lemmas~\ref{gr:cross} and~\ref{sc:identify}
at the diffeomorphic parts of towers, with $s=12$. By Theorem~\ref{per:tail}
we can choose $N$ and a tower $Y$ with combinatorics $\shift^N\kappa$
so that $\Phi_N(\phi)$ lies within one third of this radius
of $\phi_0(Y)$. We retain the same strict margin on shrinking
the neighborhood of $\phi$ slightly, choosing $N$ with room
to spare. We display the dependence of \eqref{sc:defining} on
the tower by writing
\begin{equation}\label{cn:equation}
 \begin{aligned}
  \Delta_Y(p)&=\Phi_N(p)-\phi_0(Y),\\
  \mathcal H_Y(p)&=U_Y\Delta_Y(p)-\xi_Y(P_Y\Delta_Y(p)).
 \end{aligned}
\end{equation}
Here $P_Y,U_Y$ are the level-zero stable and unstable projections,
and $\xi_Y$ gives the height of the local stable set. The equation
takes values in the unstable line. Lemma~\ref{sc:pull} identifies
its zeros with the class near $\phi$.

\begin{proposition}[Both sides at every point]\label{cn:access}
\lean{mapping/Universality/HalfSegments,mapping/Universality/ReturnedComparison,mapping/Universality/ReturnedCylinder,mapping/Universality/PullComparison,mapping/Universality/ClassSeparation,mapping/UniformEntry}
Through each $\phi\in\klass_\kappa$ there is a line with a
short open half-segment in $\ambient_\kappa^+$ and the other
in $\ambient_\kappa^-$. The boundary of either side in
$\ambient$ equals $\klass_\kappa$.
\end{proposition}
\begin{proof}
At $\Phi_N(\phi)$ take a small product neighborhood after
subtracting the local stable set height as in Figure~\ref{fig:graph}.
Its two open halves are connected. By Lemma~\ref{sc:identify}
they are disjoint from the renormalized class. Since both strict
comparisons are open, the comparison on each half is constant.
Lemma~\ref{gr:cross} gives points of both comparisons in this
neighborhood. Thus the two signs of the height difference
give opposite comparisons.

The derivative $D\mathcal H_Y(\phi)$ is onto the unstable line
by \eqref{sc:derivative} and Lemmas~\ref{sc:one} and~\ref{sc:lift},
as in the proof of Theorem~\ref{th:smoothclass}. Choose a
variation $V\in\Bsp^{12}$ with $D\mathcal H_Y(\phi)V\ne0$.
In a scalar coordinate on that line,
\[
       \mathcal H_Y(\phi+tV)=tD\mathcal H_Y(\phi)V+O(t^2).
\]
The two half-segments therefore have images under $\Phi_N$ in
opposite halves. Apply Lemma~\ref{cn:sign}, reversing $V$ if
necessary. Each member of the class belongs to both boundaries.
Openness and disjointness of the sides give the reverse inclusions.
\end{proof}

\section{Exclusion of a separation by two paths}\label{cn:square}

Suppose two diffeomorphic parts $p_0,p_1$ in the class belonged to different
pieces of a separation. By Proposition~\ref{cn:access} we can
leave each on its positive side. We
join the two displaced points by Proposition~\ref{cn:sides}. Do
the same on the negative side. We obtain paths $p_+$ and $p_-$
from $p_0$ to $p_1$ satisfying
\[
                   p_\pm((0,1))\subset\ambient_\kappa^\pm .
\]
Only their endpoints belong to the class.

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small,line cap=round,
  midarrow/.style={postaction={decorate},decoration={markings,mark=at position .52 with {\arrow{Latex}}}}]
\begin{scope}
 \draw[sea,line width=1.1pt,midarrow] (0,0) .. controls (.55,1.85) and (4.45,1.85) .. (5,0);
 \draw[copper,line width=1.1pt,midarrow] (0,0) .. controls (.55,-1.85) and (4.45,-1.85) .. (5,0);
 \fill[ink] (0,0) circle (1.8pt) (5,0) circle (1.8pt);
 \node[left] at (0,0) {$p_0$}; \node[right] at (5,0) {$p_1$};
 \node[sea] at (2.5,1.76) {$p_+$ in $\ambient_\kappa^+$};
 \node[copper] at (2.5,-1.76) {$p_-$ in $\ambient_\kappa^-$};
 \node[ink] at (2.5,0) {paths in $\ambient$};
\end{scope}
\begin{scope}[shift={(8.1,0)}]
 \fill[sea!5] (0,-1.36) rectangle (4.55,1.36);
 \draw[ink] (0,-1.36) -- (0,1.36) (4.55,-1.36) -- (4.55,1.36);
 \draw[sea,line width=1.1pt,midarrow] (0,1.36) -- (4.55,1.36);
 \draw[copper,line width=1.1pt,midarrow] (0,-1.36) -- (4.55,-1.36);
 \node[above,sea] at (2.275,1.41) {$H>0$};
 \node[below,copper] at (2.275,-1.41) {$H<0$};
 \node[left] at (0,0) {$F<0$}; \node[right] at (4.55,0) {$F>0$};
 \node[ink] at (2.275,0) {$\Gamma(s,t)$};
 \foreach \x in {0,4.55} \foreach \y in {-1.36,1.36} \fill[ink] (\x,\y) circle (1.6pt);
\end{scope}
\end{tikzpicture}
\caption[Two paths around a class]{The two paths and their parameter square. The vertical edges
collapse to $p_0$ and $p_1$. The horizontal signs hold on the open
edges. At all four corners $H=0$.}\label{fig:cnpaths}
\end{bookfigure}

In the convex coordinate of Lemma~\ref{side:ambient} interpolate between
the paths. The resulting filling of the square is
\begin{equation}\label{cn:fill}
 \Gamma(s,t)=\mathcal W^{-1}\big((1-t)\mathcal W(p_-(s))
                                  +t\mathcal W(p_+(s))\big).
\end{equation}
Along each vertical we meet the class. Choosing a meeting point
continuously in $s$ would already give us the desired path.
The next argument avoids making such a choice.

\begin{remark}[Why open edges suffice]
In Lemma~\ref{side:square} we gave a finite proof. There is also
a winding number interpretation of this form of the
Poincar\'e--Miranda theorem.
Suppose the continuous pair $(F,H)$ has the strict signs in
Figure~\ref{fig:cnpaths}. If it never vanished, its boundary loop would contract in
$\R^2\setminus\{0\}$ by contracting the square to its center. Its
winding number would be zero. On the boundary interpolate linearly
from $(F(s,t),H(s,t))$ to $(2s-1,2t-1)$. On both vertical edges
the first coordinates have the same strict sign, including at the
corners. On the remaining open edges the second coordinates have
the same strict sign. Thus the interpolation avoids zero. The last
loop traverses the boundary of $[-1,1]^2$ once, a contradiction.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{th:connected}]
Suppose $\klass_\kappa=A_0\sqcup A_1$ with both sets nonempty and\index[subject]{main theorems!E, two sides of a class}
relatively closed in the class. They are closed in $\ambient$ because
$\klass_\kappa$ is. Take $p_0\in A_0$ and $p_1\in A_1$ and construct
\eqref{cn:fill} using Proposition~\ref{cn:access} at these points.

Measure distances in the norm of the diffeomorphic parts $\norm{\cdot}_{12}$. Let $F$
compare the distances to the two pieces. Let $H$ measure the distance
to the class, signed according to the itinerary. At a parameter
$(s,t)$ put $p=\Gamma(s,t)$ and set
\[
\begin{aligned}
 F(s,t)&=\dist(p,A_0)-\dist(p,A_1),\\
 H(s,t)&=
 \begin{cases}
  \phantom{-}\dist(p,\klass_\kappa),&p\in\ambient_\kappa^+,\\
   0,&p\in\klass_\kappa,\\
  -\dist(p,\klass_\kappa),&p\in\ambient_\kappa^- .
 \end{cases}
\end{aligned}
\]
The distance functions are continuous. The strict sides are open,
and $H$ is continuous even at parameters mapping into the class
since its absolute value is the distance to the class.
The four signs in Figure~\ref{fig:cnpaths} follow from the choice of
the paths and the two constant vertical edges.

At a common zero given by Lemma~\ref{side:square}, the equation $H=0$
places $p$ in $A_0\cup A_1$. Thus one distance is zero. The equation
$F=0$ makes the other zero too, putting $p$ in both closed sets.
This contradiction proves connectedness.

All periodic orbits repel, as checked at the start of the chapter.
Theorem~\ref{th:smoothclass} with $s=12$ therefore gives an
embedded $C^{1,1}$ hypersurface at every point. Each point
has a neighborhood in the class homeomorphic to an open ball in a
Banach space. Its path component is open in the class. Connectedness
forces there to be only one path component. Propositions
\ref{cn:sides} and \ref{cn:access} give the separation and
boundary assertions.
\end{proof}

\begin{remark}[Where the extra access enters]
Theorem~\ref{side:main} uses the square for a pair of diffeomorphic parts of towers.
There we only need to leave the class at those two points. Here
Proposition~\ref{cn:access} lets us use the endpoints of any
proposed separation. The proof of Theorem~\ref{th:smoothclass}
used no connectedness assertion about the whole class.
\end{remark}

\leanstep{For the orientation calculation, group the finite product
in blocks ending at a multiple of the return time. A sign can vanish
in the last difference. No cancellation by that difference is valid.
In the topological argument use relative closedness in the metric
space of diffeomorphic parts. The square proves connectedness first. Only the
last step uses local path connectedness.}

\chapter{The lamination by topological classes}\label{ch:plaques}
\chaptermark{The lamination by topological classes}

\stab{
\isym{phi}{\phi}\isym{kappa}{\kappa}\isym{N}{N}\isym{Y}{Y}\isymdef{Y lambda}{Y_\lambda}\isymdef{P Z}{P_Z}\isymdef{U Z}{U_Z}\isymdef{xi Z}{\xi_Z}\isym{chi}{\chi}\isymdef{G lambda}{G_\lambda}%
$\phi,\ \kappa,\ N$&We fix a diffeomorphic part, its combinatorics and the depth of one continued renormalization $\Phi_N$ as in \eqref{cn:continued}.\\
$Y,\ Y_\lambda$&The reference tower follows the combinatorics of $\phi$ from depth $N$. A varying tower keeps its past and takes its combinatorics from $\lambda$ at the same depth.\\
$P_Z,\ U_Z,\ \xi_Z$&For a tower $Z$ we use the two projections and the graph height at level zero.\\
$\chi,\ G_\lambda$&A single linear functional reads the height difference on nearby unstable lines. This gives a real defining function at the original level.\\
}
\index[subject]{lamination by topological classes}%

In this chapter we show that the topological classes form a
lamination. Disjoint smooth hypersurfaces need not come with a
common graph domain. For a fixed $\phi\in\klass_\kappa$ we would like to keep
one transverse line through each point of a whole ball in the
tangent space. In particular we must reach the nearby classes on
these very lines. We will keep the first $N$ renormalizations unchanged
as a list of branches and vary the tower at their output.

\section{Choosing the centers}

Choose $N$ and $Y$ as for \eqref{cn:equation}, with the initial
error as small as needed below. On a cylinder about $\kappa$
fixing at least the first $N$ types, define $Y_\lambda$ by
taking the negative indices of $Y$ and the nonnegative list
$\shift^N\lambda$. The homeomorphism in the proof of
Theorem~\ref{th:unique} makes this choice continuous, with
$Y_\kappa=Y$. The past merely selects a center.

Theorem~\ref{lin:dynamics} gives continuity of the projections
in operator norm on $\Bsp^{12}$. Take a nonzero vector $e$ on
the unstable line of $Y$ and a continuous linear functional
$\chi$ with $\chi(e)=1$, using Hahn--Banach. For every sufficiently
nearby tower $Z$ put
\[
                 e_Z=\frac{U_Ze}{\chi(U_Ze)} .
\]
The denominator stays above $1/2$. Thus $e_Z$ is a continuous
bounded choice of basis on these lines. A vector $z$ on the
line of $Z$ is exactly $\chi(z)e_Z$. Define
\begin{equation}\label{lm:defining}
             G_\lambda(p)=\chi\big(\mathcal H_{Y_\lambda}(p)\big).
\end{equation}
In \eqref{cn:equation} we use the same $\Phi_N$ for all $\lambda$.

\begin{lemma}[A common family of defining functions]\label{lm:functions}
\lean{mapping/Universality/CommonEquations,mapping/Universality/ReadEquation,mapping/Universality/ContinuousEquation,mapping/Universality/MovingTarget,mapping/Universality/VaryFuture,mapping/UniformEntry}
There are a ball about $\phi$ in $\ambient$ and a cylinder about
$\kappa$ such that on their product
\[
       G_\lambda(p)=0\quad\Longleftrightarrow\quad p\in\klass_\lambda .
\]
The functions are jointly continuous in $(p,\lambda)$. As
functions of $p$ they are $C^{1,1}$ with uniformly bounded
derivatives and a common Lipschitz bound for these derivatives.
Moreover $DG_\kappa(\phi)\ne0$.
\end{lemma}
\begin{proof}
We first specify how much room to leave in the charts. Take a
common identification radius $r_0$ in Lemma~\ref{sc:identify}
so that the corresponding balls stay in $\ambient$. Use the
graph of Theorem~\ref{pl:graph} with constant $\delta_0$ in
\eqref{pl:smallLip}, reducing the domain for
Proposition~\ref{sc:regular} if necessary. Call its common
radius $R_0$ and let $M\ge1$ bound the norms of $P_Z$.
Choose $\eta>0$ so that
\[
        M\eta<R_0,\qquad (1+\delta_0)M\eta<r_0/2 .
\]
By Theorem~\ref{per:tail} we may start with
$\norm{\Phi_N(\phi)-\phi_0(Y)}_{12}<\eta/3$.
Continuity of the finite continuation and the centers now gives
$\norm{\Delta_Z(p)}_{12}<\eta$ throughout a product of a ball
and a cylinder, where $Z=Y_\lambda$. The point $\Phi_N(p)$ and
the graph point with stable coordinate $w=P_Z\Delta_Z(p)$
are both within $r_0/2$ of the center. For the latter use
$\xi_Z(0)=0$ and \eqref{pl:smallLip}. The vanishing of
\eqref{lm:defining} is therefore equivalent to membership in
the renormalized class, by Lemma~\ref{sc:identify}. Lemma~\ref{cn:sign}
gives precisely $p\in\klass_\lambda$.

We check continuity without assuming any regularity of the
graph construction in the tower. Suppose
$(p_i,\lambda_i)\to(p,\lambda)$ in this product and write
$Y_i=Y_{\lambda_i}$. Then
\[
  w_i=P_{Y_i}\Delta_{Y_i}(p_i)\longrightarrow
       P_{Y_\lambda}\Delta_{Y_\lambda}(p)=w_\lambda .
\]
The heights $\xi_{Y_i}(w_i)$ are bounded. Each is a bounded
scalar multiple of $e_{Y_i}$, and these bases converge. Hence
the sequence of heights is precompact in $\Bsp^{12}$.
For any subsequential limit $z$ the graph points converge
along that subsequence to
\[
             \phi_0(Y_\lambda)+w_\lambda+z .
\]
The limit lies within the identification ball by the margin
chosen above. The graph points have combinatorics $\shift^N\lambda_i$,
so Lemma~\ref{cn:closed} places the limit in the class with
combinatorics $\shift^N\lambda$. Since $z$ lies in the unstable line,
the stable coordinate of the limit is $w_\lambda$. Uniqueness
of the graph point gives $z=\xi_{Y_\lambda}(w_\lambda)$.
Thus the heights converge, proving joint continuity.

For the derivative estimates, all the nearby targets use exactly
the same finite continuation. Write $T_{N:0}(p)$
for its linearization in the coordinates of the diffeomorphic part. At a tower $Z$ and
stable coordinate $w$ write
\[
             \nu_{Z,w}=U_Z-D\xi_Z(w)P_Z .
\]
This operator reads the normal component on the graph.
Lemma~\ref{sc:one}, estimate \eqref{sc:lip} and the common bound
for $P_Z$ on $\Bsp^{11}$ give
\[
 \norm{\nu_{Z,w}d}_{12}\le C\norm d_1,\qquad
 \norm{(\nu_{Z,w}-\nu_{Z,\widetilde w})d}_{12}
       \le C\norm{w-\widetilde w}_{11}\norm d_{11}
\]
on the common graph domains. Here and below $C$ is independent
of the nearby combinatorics. For $Z=Y_\lambda$ and $w=P_Z\Delta_Z(p)$,
the finite renormalization calculation \eqref{sc:derivative} gives
\[
                DG_\lambda(p)d=\chi\big(\nu_{Z,w}T_{N:0}(p)d\big).
\]
For two inputs $p,\widetilde p$, with corresponding stable coordinates
$w,\widetilde w$ at this same $Z$, Lemma~\ref{sc:finite} gives
\[
\begin{aligned}
 \norm{w-\widetilde w}_{11}
   &\le C_N\norm{p-\widetilde p}_{12},\\
 \norm{T_{N:0}(p)d}_{11}&\le C_N\norm d_{12},\\
 \norm{(T_{N:0}(p)-T_{N:0}(\widetilde p))d}_{1}
   &\le C_N\norm{p-\widetilde p}_{12}\norm d_{12}.
\end{aligned}
\]
The constants $C_N$ may depend on the original diffeomorphic part and its
chosen list. First change the normal in the derivative formula,
then change the finite linearization. The first change costs at most
$C\norm{\chi}C_N^2\norm{p-\widetilde p}_{12}\norm d_{12}$ by
the bound for the difference of normals. The second costs at
most $C\norm{\chi}C_N\norm{p-\widetilde p}_{12}\norm d_{12}$ by
the one-derivative bound. This proves
both uniform derivative bounds. Finally,
Lemma~\ref{sc:lift} gives dense range of $T_{N:0}(\phi)$
in $\Bsp^1$ on $\Bsp^{12}$ inputs. The extended normal is the identity
on the unstable line, so $DG_\kappa(\phi)$ cannot vanish.
\end{proof}

\begin{remark}[Why a fixed transverse vector suffices]\label{lm:vector}
Choose $V\in\Bsp^{12}$ with $DG_\kappa(\phi)V>0$.
For small $t\ne0$ the difference quotients
\[
             \frac{G_\lambda(\phi+tV)-G_\lambda(\phi)}{t}
\]
are continuous in $\lambda$. Their errors in approximating
$DG_\lambda(\phi)V$ are bounded by $\tfrac12 C_N |t|\norm V_{12}^2$
uniformly in $\lambda$. Thus this single directional derivative
is continuous at $\kappa$. By the common Lipschitz bound in $p$,
after shrinking both neighborhoods there is $c>0$ with
\begin{equation}\label{lm:transverse}
                       DG_\lambda(p)V\ge c .
\end{equation}
This argument requires no derivative in a symbolic parameter.
\end{remark}

\begin{remark}[The tangent space in dynamical terms]
At $p\in\klass_\lambda$ in the chart, the tangent space is
$\ker DG_\lambda(p)$.
Theorem~\ref{th:smoothclass} identifies it
with the variations $d\in\Bsp^{12}$ for which the linearized renormalizations
$DR_{f_p}^n\cdot d$ in the coordinates of the diffeomorphic part stay bounded in $C^1$ as
$n$ varies. At a tower center this is the stable subspace.
Here the derivative acts on a variation of the diffeomorphic part, with the
order $\ell$ fixed.
\end{remark}

\section{The local product and the tangent hyperplanes}\label{lm:product}

Write $E=\ker DG_\kappa(\phi)$. We have the topological direct sum
$\Bsp^{12}=E\oplus\R V$. Thus a nearby diffeomorphic part has a unique expression
$\phi+h+tV$ with $h\in E$. Our aim is to solve for $t$ on the same
ball of $h$ for all nearby combinatorics.

\begin{proposition}[Common plaques]\label{lm:plaques}
\lean{mapping/Universality/CommonPlaques,mapping/Universality/Plaques,mapping/Universality/PlaqueBox,mapping/Universality/PlaqueSections,mapping/Universality/RootRegularity,mapping/UniformEntry}
There are an open ball $\mathcal U$ about zero in $E$, a cylinder\index[subject]{lamination by topological classes!local product}
$K$ about $\kappa$ and a number $a>0$ such that the map
\begin{equation}\label{lm:chart}
  (h,\lambda)\longmapsto \phi+h+\gamma_\lambda(h)V,
  \qquad (h,\lambda)\in\mathcal U\times K ,
\end{equation}
is a homeomorphism onto a relatively open neighborhood of $\phi$
in $\Locus$. Here $\gamma_\lambda(h)\in(-a,a)$ is the unique
height realizing $\lambda$ on that segment. The derivatives
$D\gamma_\lambda$ are uniformly bounded and have a common Lipschitz
constant on $\mathcal U$.
\end{proposition}
\begin{proof}
Choose $a$ and the ball small enough to stay in
\eqref{lm:transverse} for $|t|\le a$. Holding $a$ fixed, shrink
$\mathcal U$ and $K$ so that $|G_\lambda(\phi+h)|<ca/2$ by joint
continuity. The scalar function $t\mapsto G_\lambda(\phi+h+tV)$
is strictly increasing with derivative at least $c$. It is negative
at $-a$ and positive at $a$. Its unique zero has modulus less than
$a/2$. By Lemma~\ref{lm:functions} the zero is exactly the desired
height. For converging data every subsequential limit of heights in
$[-a/2,a/2]$ solves the limiting equation. Uniqueness proves joint
continuity.

The image is the intersection of the open box
$\phi+\mathcal U+(-a,a)V$ with $\itinerary^{-1}(K)$ in $\Locus$. This is
relatively open by Lemma~\ref{cn:closed}. The inverse reads the
projection onto $E$ of the displacement from $\phi$ and the
continuous combinatorics $\itinerary$. For fixed $\lambda$ the implicit function
theorem gives, at $p=\phi+h+\gamma_\lambda(h)V$,
\[
             D\gamma_\lambda(h)d
                  =-\frac{DG_\lambda(p)d}{DG_\lambda(p)V},
                       \qquad d\in E .
\]
Let $M_1$ bound $\norm{DG_\lambda(p)}$ in the dual of $\Bsp^{12}$
and $M_2$ bound its Lipschitz constant. Then
$\norm{D\gamma_\lambda(h)}\le M_1/c$. The segment between two
base points lies in $\mathcal U$, so the graph parametrization
is Lipschitz with constant $A=1+M_1\norm V_{12}/c$.
To compare the quotients at $h$ and $\widetilde h$, change the
numerator first. This costs at most
$M_2 A\norm{h-\widetilde h}_{12}/c$. The reciprocals of the
denominators differ by at most
$M_2 A\norm V_{12}\norm{h-\widetilde h}_{12}/c^2$. It follows that
\[
 \norm{D\gamma_\lambda(h)-D\gamma_\lambda(\widetilde h)}_{E^*}
          \le \frac{M_2 A^2}{c}\norm{h-\widetilde h}_{12}.
\]
Every constant is common to the cylinder.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small,line cap=round]
 \fill[sea!4] (-5.1,-1.35) rectangle (5.1,1.35);
 \draw[ink!50,thin,dashed] (-5.1,0) -- (5.1,0);
 \draw[ink,->] (0,-1.52) -- (0,1.64) node[right] {$V$};
 \draw[sea!70,line width=.85pt] (-5,-.81) .. controls (-2.5,-1.13) and (-1.3,-1.08) .. (0,-1.04)
      .. controls (1.3,-1) and (2.5,-.89) .. (5,-1.13);
 \draw[sea!70,line width=.85pt] (-5,-.62) .. controls (-2.5,-.97) and (-1.3,-.9) .. (0,-.88)
      .. controls (1.3,-.86) and (2.5,-.71) .. (5,-.89);
 \draw[sea,line width=1.2pt] (-5,.24) .. controls (-2.8,-.03) and (-1.4,0) .. (0,0)
      .. controls (1.4,0) and (2.5,.08) .. (5,-.18) node[right] {$\klass_\kappa$};
 \draw[copper,line width=1.2pt] (-5,.8) .. controls (-2.8,.62) and (-1.4,.72) .. (0,.65)
      .. controls (1.4,.58) and (2.5,.71) .. (5,.45) node[right] {$\klass_\lambda$};
 \draw[copper!70,line width=.85pt] (-5,1.12) .. controls (-2.8,.97) and (-1.4,1.15) .. (0,1.04)
      .. controls (1.4,.93) and (2.5,1.07) .. (5,.84);
 \foreach \y in {-1.04,-.88,0,.65,1.04} \fill[ink] (0,\y) circle (1.7pt);
 \node[anchor=north west] at (.07,-.03) {$\phi$};
 \draw[ink,<->] (-.57,.03) -- (-.57,.65) node[midway,left] {$\delta$};
\end{tikzpicture}
\caption[Five plaques in one chart]{A section through the product chart. We show five plaques.
The height gap $\delta$ on the central vertical controls the
difference of the two slopes there.}\label{fig:lmplaques}
\end{bookfigure}

\begin{remark}[What the transverse coordinate measures]
On a fixed vertical, $\lambda\mapsto\gamma_\lambda(h)$ is a
continuous injection from the compact cylinder $K$ into $\R$.
Its image is a Cantor set if there are at least two prime types,
since $K$ is then a product of infinitely many copies of a finite
alphabet with at least two letters. For one type it is a single
point. The height measures displacement in the fixed direction $V$.
No particular metric on symbolic sequences is needed.
\end{remark}

\section{Continuity of the tangent hyperplanes}\index[subject]{tangent hyperplanes!continuity}
Suppose that two plaques pass very close to each other on one
vertical. If their slopes there were very different, a short step
in the base would force them to cross. The length of this step gives
the exponent in the estimate.

\begin{lemma}[Two ordered graphs]\label{lm:ordered}
\lean{mapping/Universality/SegmentTaylor,mapping/Universality/OrderedGraphs}
Let $\gamma_1,\gamma_2$ be real $C^{1,1}$ functions on an open ball
$\mathcal U$ in a Banach space $E$, with $\gamma_1<\gamma_2$.
Let $L>0$ bound both Lipschitz constants of their derivatives.
Fix $h$ with the closed ball of radius $r>0$ about $h$ in
$\mathcal U$. If $\delta=\gamma_2(h)-\gamma_1(h)\le Lr^2$, then
\begin{equation}\label{lm:holder}
       \norm{D\gamma_2(h)-D\gamma_1(h)}_{E^*}
                            \le 2\sqrt{L\delta}.
\end{equation}
\end{lemma}
\begin{proof}
The gap $b=\gamma_2-\gamma_1$ is positive and $\operatorname{Lip}(Db)\le2L$.
For a unit vector $d\in E$ and $0<t\le r$, Taylor's inequality
at $h$ in the two directions gives
\[
              0<b(h\pm td)\le\delta\pm t\,Db(h)d+Lt^2 .
\]
Consequently $|Db(h)d|\le\delta/t+Lt$. Set $t=\sqrt{\delta/L}$
and take the supremum over unit vectors. We never have to choose
a vector attaining the norm.
\end{proof}

\begin{bookfigure}
\begin{tikzpicture}[x=3.5cm,y=1.33cm]
 \draw[axisline,->] (0,0)--(2.58,0) node[right]{$t$};
 \draw[axisline,->] (0,0)--(0,3.12);
 \draw[guide] (0,2)--(1,2)--(1,0);
 \draw[guide] (0,1)--(1,1);
 \node[anchor=east] at (0,1){$\sqrt{L\delta}$};
 \node[anchor=east] at (0,2){$2\sqrt{L\delta}$};
 \node[below] at (1,-.025){$\sqrt{\delta/L}$};
 \draw[second] (0,0)--(2.38,2.38) node[right]{$Lt$};
 \draw[primary,domain=.35:2.38,samples=65] plot (\x,{1/\x}) node[right]{$\delta/t$};
 \draw[minor,domain=.39:2.38,samples=65] plot (\x,{\x+1/\x}) node[right]{$\delta/t+Lt$};
 \node[dot] at (1,1){};
 \fill[orchid] (1,2) circle (1.9pt);
 \draw[orbit] (1.21,2.77) .. controls (1.1,2.74) and (1.01,2.52) .. (1.0,2.09);
 \node[txt,anchor=west] at (1.21,2.77){best bound};
\end{tikzpicture}
\caption[Balancing the two slope errors]{Increasing the step
reduces the cost of the initial height gap and increases the
Taylor error. Their sum is smallest where the two costs agree.
This step is available if $\delta\le Lr^2$.}
\label{fig:lmstep}
\end{bookfigure}

\begin{proof}[Proof of Theorem~\ref{th:lamination}]
Lemma~\ref{cn:closed} gives closedness. In\index[subject]{main theorems!F, lamination}
Proposition~\ref{lm:plaques} two distinct combinatorics give disjoint
graphs. Their order is constant on the connected ball $\mathcal U$.
We may thus apply Lemma~\ref{lm:ordered} to any two of them in
increasing order. On smaller balls we may fix $r$ uniformly.
Write $M_3$ for the common bound on the slopes. If
$\delta>Lr^2$, we have $2M_3\le 2M_3\sqrt{\delta}/(r\sqrt L)$.
This covers the remaining gaps with the same exponent. At
height $\gamma_\lambda(h)$
the tangent hyperplane consists of the vectors
\[
                      d+(D\gamma_\lambda(h)d)V,\qquad d\in E .
\]
Thus \eqref{lm:holder} controls the variation of these hyperplanes
in graph coordinates. In particular on a smaller ball, for a
common constant $C$ and all $\lambda,\mu\in K$,
\[
\begin{aligned}
 \norm{D\gamma_\lambda(h)-D\gamma_\mu(\widetilde h)}_{E^*}
  &\le C\sqrt{|\gamma_\lambda(h)-\gamma_\mu(h)|}
      +L\norm{h-\widetilde h}_{12}.
\end{aligned}
\]
The first term is the estimate on a vertical. The second is
the leafwise Lipschitz bound. Joint continuity of the heights
therefore gives joint continuity of the tangents in operator norm.

The charts \eqref{lm:chart} cover $\Locus$. On overlaps the
transverse coordinate is the same combinatorics $\itinerary$ and a plaque is
carried into a plaque. The changes in the leaf coordinate are
restrictions of affine projections composed with the graph
parametrizations. They are $C^{1,1}$ along plaques. Every connected
subset has constant future by Lemma~\ref{cn:closed}, since
disjoint cylinders separate distinct combinatorics. Each fiber is
connected by
Theorem~\ref{th:connected}. Its plaques are relatively open in the fiber,
so their maximal connected unions are exactly the fibers.
\end{proof}

\leanstep{Use a continuous choice of basis on the unstable lines
only in one cylinder. Prove continuity of scalar heights by
compactness of a closed real interval and uniqueness of the
limit. The slope estimate is a separate lemma on two ordered
real functions on a ball. It uses the operator norm bound on
every unit vector and is independent of the itinerary space.}

\chapter{Global stable sets and their leaves}\label{ch:stablefuture}
\chaptermark{Global stable sets}

\stab{
\isym{f}{f}\isym{g}{g}\isym{phi}{\phi}\isym{p}{p}\isym{phi n f}{\phi_n(f)}\isymdef{phi n g}{\phi_n(g)}\isymdef{W st f}{W^{\mathrm{st}}(f)}\isym{kappa}{\kappa}\isym{lambda}{\lambda}\isymdef{sigma N}{\shift^N}%
$f,\ g,\ \phi,\ p$&The maps are $f=\phi\circ Q_\ell$ and $g=p\circ Q_\ell$. We compare their diffeomorphic parts at the same depth.\\
$\phi_n(f),\ \phi_n(g)$&These are the diffeomorphic parts of $R^n f$ and $R^n g$, starting with $\phi$ and $p$ at depth zero.\\
$W^{\mathrm{st}}(f)$&The global stable set consists of diffeomorphic parts whose renormalizations approach those of $f$ in $C^{12}$.\\
$\kappa,\ \lambda,\ \shift^N$&A common shift erases the first $N$ types of each combinatorics. The remaining types must agree index by index.\\
}
\index[subject]{global stable set}%

Renormalization forgets the first type. If we can change a
finite prefix and realize the new combinatorics, the two maps become
indistinguishable asymptotically. In this chapter we determine when a sequence of changes at
sparser and sparser depths has the same effect.

\section{The obstruction at a mismatched level}

Write $W^{\mathrm{st}}(f)$ for the global stable set in
the coordinates of the diffeomorphic part. We require all the renormalizations of $g$ to
exist and put
\[
 p\in W^{\mathrm{st}}(f)\quad\Longleftrightarrow\quad
 \norm{\phi_n(g)-\phi_n(f)}_{12}\longrightarrow0 .
\]
We describe its intersection with $\Locus$.

\begin{proposition}[Agreement after a common depth]\label{st:tail}
\lean{mapping/Universality/StableReturns,mapping/Universality/StableCenters,mapping/Universality/StableReference,mapping/Universality/StableLimits,mapping/Universality/EqualDepth,mapping/Universality/ObservedReturns,mapping/Universality/StableClasses,mapping/Universality/StableFamily,mapping/UniformEntry}
For $\phi\in\klass_\kappa$,\index[subject]{global stable set!agreement of tails}
\begin{equation}\label{st:tailformula}
 W^{\mathrm{st}}(f)\cap\Locus
   =\bigcup_{\substack{\lambda\in\Sigma_B\\
        \shift^N\lambda=\shift^N\kappa\ \text{for some }N\ge0}}
       \klass_\lambda .
\end{equation}
Convergence on the left is exponential. The connected component
of $\phi$ in this intersection is $\klass_\kappa$.
\end{proposition}
\begin{proof}
If the two combinatorics agree from depth $N$, apply
Theorem~\ref{th:univ} to $R^Nf$ and $R^Ng$.
For some $0<\rho_{12}<1$ this gives
\[
 \norm{\phi_{N+n}(g)-\phi_{N+n}(f)}_{12}
       \le C(f,g,N)\rho_{12}^{\,n}\qquad(n\ge0).
\]
The finite prefix only changes the constant when counting from zero.

Conversely, suppose the distances tend to zero but the types differ
at arbitrarily large levels $n_i$. By
Theorem~\ref{real:compact}, after
passing to subsequences at the same depths, the two lists of marked
renormalizations converge on finite windows to two towers. Their level-zero
types are distinct, since the alphabet is finite and we can keep
the two different types fixed. Their level-zero diffeomorphic parts are identical
by convergence of the distances. This is impossible. The diffeomorphic part
determines the critical signs and hence the first prime type.
Thus the types agree at every sufficiently large level.

Finally $\itinerary$ is continuous by Lemma~\ref{cn:closed}. Two different
combinatorics can be separated by disjoint sets specified by finite
prefixes. Every connected subset of $\Locus$ therefore has constant
combinatorics. Theorem~\ref{th:connected} gives connectedness of the entire
fiber, proving the component assertion.
\end{proof}

\begin{remark}[Changing just one type]\label{st:first}
Suppose $\Theta_B$ has distinct types $\alpha$ and $\beta$.
Prepend each of them to the same infinite combinatorics $\kappa$ and
choose diffeomorphic parts in $\klass_{\alpha\kappa}$ and $\klass_{\beta\kappa}$.
The maps cannot be conjugate, since their first types differ.
After one renormalization they have the same combinatorics. Their global stable
sets coincide by the triangle inequality, although their topological
classes are disjoint. In particular a local stable set cannot
simply be replaced by the global stable set in the identification
with a topological class. For a one-letter alphabet \eqref{st:tailformula}
has just one term.
\end{remark}

\section{Density from a common chart}

Fix the reference combinatorics $\kappa$. To visit a neighborhood of
another diffeomorphic part, the common chart lets us prescribe an arbitrary
sufficiently long prefix. From that depth on, copy $\kappa$
without changing its indices.

\begin{bookfigure}
\begin{tikzpicture}[x=1.25cm,y=.91cm]
 \foreach \i in {0,...,7}{
   \node[txt] at (\i,3.16){$\i$};
   \node at (\i,2.32){$\kappa_{\i}$};
   \node at (\i,1.32){$\lambda_{\i}$};
 }
 \foreach \i in {0,1,2}{
   \node[rounded corners=1.5pt,fill=copper!12,text=copper,minimum width=1.04cm,minimum height=.68cm] at (\i,.15){$\lambda_{\i}$};
   \draw[move] (\i,.96)--(\i,.61);
 }
 \foreach \i in {3,...,7}{
   \node[rounded corners=1.5pt,fill=sea!10,text=sea,minimum width=1.04cm,minimum height=.68cm] at (\i,.15){$\kappa_{\i}$};
 }
 \draw[guide] (2.5,-.43)--(2.5,3.57);
 \draw[primary] (2.6,1.93) rectangle (7.42,2.71);
 \draw[orbit] (7.5,2.32) .. controls (8.9,2.32) and (8.9,.15) .. (7.5,.15);
 \foreach \y in {.15,1.32,2.32} \node at (7.82,\y){$\cdots$};
 \node[txt,anchor=east] at (-.67,3.16){depth};
 \node[txt,anchor=east] at (-.67,2.32){reference};
 \node[txt,anchor=east] at (-.67,1.32){nearby chart};
 \node[txt,anchor=east] at (-.67,.15){chosen plaque};
 \node[txt,text=copper] at (1,-.65){prescribed prefix};
 \node[txt,text=sea] at (5,-.65){same tail from depth three};
\end{tikzpicture}
\caption[A plaque in the stable set]{Here the neighborhood
prescribes three types. The first type copied from the reference
is $\kappa_3$. Starting again at $\kappa_0$ would generally
change the subsequent comparisons at equal depths.}
\label{fig:sttail}
\end{bookfigure}

\begin{proof}[Proof of Theorem~\ref{th:globalstable}]
Proposition~\ref{st:tail} gives the equivalence and the rate.\index[subject]{main theorems!G, global stable sets}
The same component argument applies to each class in the union,
since every connected subset of the locus has constant combinatorics.
For density fix the
combinatorics $\kappa$ of the reference map and any nonempty open set in
$\Locus$. In a product chart it contains the product of an open
base ball and a cylinder prescribing, say, the first $m$ types.
Complete that prefix with the types of $\kappa$ from index $m$
onward. The entire resulting plaque in this smaller box lies in
the prescribed global stable set by \eqref{st:tailformula}. Thus the stable
set meets every nonempty open set, even though each of its
components is relatively closed in $\Locus$.
\end{proof}

\begin{proposition}[A dense set with closed components]\label{st:thin}
\lean{mapping/Universality/ThinClasses,mapping/Universality/StableNeighborhoods,mapping/Universality/SmallStableSet,mapping/UniformEntry}
If $\Theta_B$ has at least two elements, each global stable set\index[subject]{global stable set!density}
in $\Locus$ is a countable union of closed nowhere dense classes.
Its complement in the locus is also dense.
\end{proposition}
\begin{proof}
At a fixed depth $N$ there are only $|\Theta_B|^N$ prefixes.
By \eqref{st:tailformula} this gives a countable union. Each
class is closed by Theorem~\ref{th:connected}. In a product chart
no single combinatorics can contain an open cylinder, since we can
change a type beyond any fixed prefix. Thus every class has
empty interior in the locus. Finally, in any prescribed cylinder
choose each type after its prefix different from the reference
type at that depth. The resulting plaque misses the stable set.
\end{proof}

\section{A closer look on one transverse line}

Can a dense stable set be locally connected? In our case the
answer can already be read on a single vertical in the chart of
Proposition~\ref{lm:plaques}.

\begin{proposition}[A countable dense transversal]\label{st:local}
\lean{mapping/Universality/StableTransversal,mapping/Universality/StableTopology,mapping/Universality/StableNeighborhoods,mapping/Universality/StableComponents,mapping/UniformEntry}
Assume $|\Theta_B|\ge2$. In every chart \eqref{lm:chart}, the\index[subject]{transversal!countable dense intersection}
intersection with $W^{\mathrm{st}}(f)\cap\Locus$ corresponds to
$\mathcal U$ times a countable dense subset of $K$ without
isolated points. Neither $\Locus$ nor the stable set relative
to $\Locus$ is locally connected at any of its points. In both
spaces connected components and path components coincide.
\end{proposition}
\begin{proof}
By \eqref{st:tailformula} membership in the stable set on a
plaque depends only on its combinatorics. The eligible combinatorics in
$K$ are countable by the finite prefix count and dense by the
proof of Theorem~\ref{th:globalstable}. Given one of them,
change a single symbol outside any specified prefix. This
gives a different eligible combinatorics in the same cylinder.

In either product, every connected set projects onto a single
combinatorics. But every neighborhood of a point contains points with
other combinatorics, even if we restrict to the stable set.
No connected set can therefore be a neighborhood of the point.
The component statements of Theorems~\ref{th:lamination}
and~\ref{th:globalstable}, together with path connectedness in
Theorem~\ref{th:connected}, give the last assertion.
\end{proof}

\begin{remark}[One prime type]
With one prime type, for instance when $B=2$, every cylinder
about the unique combinatorics is a singleton. The entire locus is
then one locally path connected hypersurface and one global
stable set relative to the locus.
\end{remark}

\begin{remark}[Scope]
Theorem~\ref{th:connected} concerns the whole auxiliary space
$\ambient$, even the diffeomorphic parts that cease to be renormalizable.
The product charts describe $\Locus$ only. Extending separation
to an ambient space without the Schwarzian condition would
require a replacement for the paths of
Proposition~\ref{side:paths}. The exponent in \eqref{lm:holder}
concerns geometric height. It gives no estimate in terms of the
first symbol at which two combinatorics disagree.
\end{remark}

\leanstep{Separate the alignment of two observations at the same
depth from the compactness theorem producing towers. For the
density argument work first with a cylinder of sequences, keeping
the original index on the tail. Pull this statement back through
a product chart. Continuity of the itinerary map alone would give
no such conclusion.}


\roadstage{part:universality}{Universality in phase and parameter space}{
\stab{
\isym{H m}{H_m}\isym{P m}{\mathcal P_m}\isym{t}{t_*}\isym{delta}{\delta}%
$H_m,\ \mathcal P_m$&The conjugacy of the two renormalizations at depth $m$ and the postcritical set of the first one.\\
$t_*,\ \delta$&A transverse crossing of the doubling class and the expanding eigenvalue at the fixed tower.\\
}
Take two infinitely renormalizable maps of the same critical order
with the same bounded combinatorics. Suppose all their periodic
orbits repel. Theorem~\ref{th:univ} brings their renormalizations
exponentially close. A conjugacy respects the order of the
critical orbit. To estimate its distortion we first move finitely
many preimages of zero. To differentiate it we follow a single
nested sequence of intervals.

Now move across the class. A small displacement of the parameter
becomes visible after many renormalizations. We will measure it twice,
when the critical point is periodic and when the corresponding
cycle loses stability. The two measurements give the same ratio.}{
\routegraph{Three points}{Bound the change in the ratio of adjacent lengths by integrating a Zygmund field.}
{One address}{Complete a lateral return and sum differences of logarithmic secant slopes.}
{A transverse curve}{Compare the same two multiplier crossings in successively rescaled families.}}

\chapter{Quasisymmetric conjugacies and universality in phase space}\label{ch:phase}
\chaptermark{Quasisymmetric conjugacies}
\stab{
\isym{Q}{Q}\isym{f}{f}\isym{g}{g}\isym{H}{H}\isym{H i}{H_i}\isymdef{Phi t}{\Phi_t}\isym{f t}{f_t}\isymdef{eta t}{\eta_t}\isymdef{alpha t}{\alpha_t}\isymdef{alpha t}{\phaseZ{\alpha_t}}%
$Q,\ f,\ g$&We abbreviate $Q_\ell$ to $Q$ and write $f=\phi\circ Q$, $g=p\circ Q$.\\
$H,\ H_i$&The increasing conjugacy on $I$ and the one in the normalized coordinates of the $i$th renormalization.\\
$\Phi_t,\ f_t,\ \eta_t$&A path of diffeomorphic parts in the class, the corresponding maps and the conjugacies from $f$ to $f_t$.\\
$\alpha_t,\ \phaseZ{\alpha_t}$&The velocity in phase space and its Zygmund seminorm.\\
}
\index[subject]{quasisymmetric conjugacy}\index[subject]{universality!in phase space}%
In this chapter we prove Theorem~\ref{th:qs}. Fix $B\ge2$ and an
order $\ell\ge2$ covered by Theorem~\ref{an:goal}. This includes two and every
real order at least four by Proposition~\ref{an:threshold}. Throughout
the chapter $f$ and $g$ are infinitely renormalizable maps of order
$\ell$ with normalized $C^3$ diffeomorphic parts. They have the same
sequence of prime types, each of period at most $B$.

In the space $\ambient$ we can integrate along the class
already at depth zero. Its diffeomorphic parts are $C^{12}$, the endpoint repels
and the Schwarzian of the map is negative off zero. The infinite
itinerary guarantees repulsion of the remaining cycles by
Lemma~\ref{real:singer}. In the larger $C^3$ space we will join
two sufficiently deep renormalizations in one graph chart. Finally,
Theorem~\ref{th:post} gives a positive H\"older continuous derivative
of $H$ at every postcritical point.

\section{Integrating on the preimages of zero}

Consider a piecewise $C^1$ path $t\mapsto\Phi_t$ in $C^3(J)$,
$0\le t\le1$, from $\phi$ to $p$ within one class as in
Theorem~\ref{th:qs}. Write $f_t=\Phi_t\circ Q$ and let $\eta_t$ conjugate
$f$ to $f_t$. The types determine the critical signs by
Proposition~\ref{real:symbolic}. By Lemma~\ref{sc:dense} and
Proposition~\ref{sc:order}, the preimages of zero are dense
and the conjugacy is unique, increasing and odd. Thus $\eta_0=\id$ and $\eta_1=H$.

We first isolate the estimate which converts infinitesimal motion
into a bound for $\qsconst$. For a continuous field $\alpha$ put
\[
 \phaseZ{\alpha}=\sup_{x-r,x+r\in I,\ r>0}
       \frac{|\alpha(x+r)-2\alpha(x)+\alpha(x-r)|}{r}.
\]
We use only triples in $I$. Zero extension would impose an extra boundary condition.

\begin{proposition}[Integrating the field on precritical triples]\label{qs:integrate}
\lean{mapping/UniformEntry,mapping/Universality/IntegratedDistortion,mapping/Universality/PathLength,mapping/Universality/PhaseIntegral,mapping/Universality/SmoothMotion,mapping/Universality/FieldContinuity,mapping/Universality/PrecriticalTriples,mapping/Universality/PrecriticalSpeed,mapping/Universality/PrecriticalPath,mapping/Universality/PiecewiseGrowth,mapping/Universality/SignedLogarithm,mapping/Universality/AdjacentFields,mapping/Universality/ChordHalving,mapping/Universality/IntervalField}
Suppose on each smooth piece of the path that continuous fields
$\alpha_t$ on $I$ vanish at zero and satisfy
\begin{equation}\label{qs:coho}
 \partial_t f_t=\alpha_t\circ f_t-f_t'\alpha_t,\qquad
 \phaseZ{\alpha_t}\le \mu(t)
\end{equation}
with a piecewise continuous majorant $\mu$. For
$A=\int_0^1\mu(t)\,\dd t$ we have
\begin{equation}\label{qs:bound}
 \log \qsconst(H)\le 4\log 2\,\big(\exp(A/(2\log 2))-1\big).
\end{equation}
\end{proposition}

\begin{proof}
We argue on the preimages of zero. If $x$ first reaches zero in $k$ steps, $x_t=\eta_t(x)$
continues by the same $k$ regular inverse branches. It is $C^1$ on
each piece. The identity $\dot x_t=\alpha_t(x_t)$ holds at zero.
Differentiating $f_t(x_t)=\eta_t(f(x))$ and using \eqref{qs:coho}
gives it one step further back, hence at $x$.

Take three ordered preimages of zero. Let $a,b$ be the lengths of
their two image intervals at time $t$ and put $L(t)=\log(b/a)$.
Then $L'$ is the right chord slope of $\alpha_t$ minus the left one.
Halve the longer interval, keeping the common endpoint, until the
lengths have ratio less than two. Each halving changes the slope by
at most $\mu(t)/2$, and we use at most $|L|/\log 2$ halvings.

For the last comparison let $u\le v<2u$ be the two lengths. On the
longer interval the field differs from its chord by at most $\mu(t)v/2$.
To see this, subtract the chord and let $E$ be the maximum absolute
error. At a point attaining $E$ take a symmetric triple reaching
the nearer endpoint. The error there is zero, so the second
difference gives $2E\le E+\mu(t)v/2$. Thus shortening the chord to
length $u$ at the common endpoint costs at most $\mu(t)v/(2u)$ in
slope. Equal adjacent lengths cost at most $\mu(t)$ by definition.
We obtain
\[
 |L'|\le \mu(t)\left(2+\frac{|L|}{2\log 2}\right),\qquad
 4\log 2+|L(1)|\le (4\log 2+|L(0)|)\exp\!\left(\frac{A}{2\log 2}\right).
\]
For the second inequality integrate the derivative of
$\int_0^{L(t)}(4\log 2+|w|)^{-1}\,\dd w$ on successive pieces.
Its modulus is bounded by $\mu(t)/(2\log 2)$ even when $L(t)=0$.
The absolute value of this primitive is
$\log(4\log 2+|L(t)|)-\log(4\log 2)$.
Approximate an equally spaced triple by precritical triples.
Now $L(0)\to0$ and continuity gives \eqref{qs:bound}.
\end{proof}

\section{Uniform estimates along a path}

We now justify the hypothesis of Proposition~\ref{qs:integrate}.
The argument rests on first landing and affine approximation
estimates. Working
initially on preimages of zero makes the construction finite at each
point. We need uniformity both in the path parameter and in the
depth of the renormalization.

\begin{proposition}[Uniform Zygmund fields]\label{qs:fields}
\lean{mapping/UniformEntry,mapping/Universality/CompactResponse,mapping/Universality/UniformMotion,mapping/Universality/MovingConjugacy,mapping/Universality/PhaseResponse,mapping/Universality/SecantEquation,mapping/Universality/FieldEquation,mapping/Universality/ScaledChange,mapping/Universality/HalfSelection,mapping/Universality/CompactInducing,mapping/Universality/MarkedPaths}
For each parameter where the path has a velocity, the cohomological\index[subject]{Zygmund class!uniform bounds along a path}
equation in \eqref{qs:coho} has a unique continuous solution.
At a junction we treat the two one-sided velocities separately.
The solution is odd, vanishes at the endpoints and satisfies
\[
 \norm{\alpha_t}_\infty+\phaseZ{\alpha_t}\le C_*\norm{\dot\Phi_t}_2 .
\]
Here $C_*$ can be chosen for the whole path. It can also be chosen
uniformly for the following collection of paths. Take a sequence of
tower centers $Y_j$ and paths in the small $C^3$ local stable sets of
Theorem~\ref{pl:graph} based at $Y_j$, such that the maximum
$C^3$ distance to the respective center tends to zero as $j\to\infty$.
\end{proposition}

Fix $t$. For the proof write $F_i=R^i f_t$ with the parameter
suppressed, $W_i=\partial_t\phi_i(f_t)$ and $v_i=W_i\circ Q$.
Thus $W_0=\dot\Phi_t$. We use $C$ for bounds independent of
$t,i$ and of the velocity, allowing the value to increase. We first
normalize $\norm{W_0}_2=1$. Zero velocity gives the zero solution.

\begin{lemma}[Compactness and decay of the velocities]\label{qs:family}
\lean{mapping/Universality/MarkedPaths,mapping/Universality/SignedMarks,mapping/Universality/MarkedVelocities,mapping/Universality/MarkedArc,mapping/Universality/MarkedDecay,mapping/Universality/PairedEntry,mapping/Universality/CompactComparison,mapping/Universality/MarkedTail,mapping/Universality/CompactLevels,mapping/Universality/MarkedCenter,mapping/Universality/MarkedJets,mapping/Universality/MarkedMap,mapping/Universality/GraphJetGaps}
The marked levels just described have compact closure in the topology
of $C^3$ diffeomorphic parts and finite lists of marks. Every limit has repelling
cycles and dense preimages of zero. All levels beyond a common depth
have negative Schwarzian off zero. There are $C<\infty$ and
$0<\lambda<1$ such that
\begin{equation}\label{qs:decay}
                 \norm{W_i}_2\le C\lambda^i .
\end{equation}
In fact, let $f$ vary over a compact set of marked maps of the
given order, with repelling cycles. If $g$ has the same combinatorics,
has repelling cycles and is sufficiently close to $f$ in $C^3$
coordinates of the diffeomorphic part, then
\begin{equation}\label{qs:pairdecay}
 \norm{\phi_i(g)-\phi_i(f)}_2
     \le C\lambda^i\norm{\phi_0(g)-\phi_0(f)}_2,\qquad i\ge0.
\end{equation}
The constants and the required closeness are uniform on the compact set.
\end{lemma}
\begin{proof}
At each point on one path choose a depth $N$ as in
Lemma~\ref{sc:pull} with $s=3$.
The same prefix persists nearby. Since we stay in the class, the
renormalized diffeomorphic parts there belong to the same small local stable set over a
tower. Finitely many such neighborhoods suffice. The prefix diffeomorphic parts
are continuous in $C^3$, with their marks, and their linearizations
are locally bounded on $C^2$ by Lemma~\ref{sc:finite}.
The tails are exponentially close to the reference levels by
Proposition~\ref{pl:capture}. Thus any limit with the depth
tending to infinity belongs to the compact tower family of
Theorem~\ref{real:compact}. For bounded depths use continuity along
the path. Repulsion passes to a return by affine rescaling, and
Lemma~\ref{sc:dense} gives density. The strict sign holds
uniformly near the tower family by the chain rule for the Schwarzian
and the strict bound there.

The initial velocity is tangent, so its linearized renormalizations are bounded
in $C^1$ by Theorem~\ref{th:smoothclass}. At the entrance to the graph
apply Lemma~\ref{sc:one} to $W_N$. The bounded trajectory
is the exponentially decreasing solution of
Lemma~\ref{sc:response}, with bound proportional to
$\norm{W_N}_2$. The common estimates on intermediate renormalizations and
the finite prefix give \eqref{qs:decay}. The finite formulas
differentiate into $C^2$ even when the diffeomorphic parts are only $C^3$.

For the sequence of paths in Proposition~\ref{qs:fields} use $N=0$
on the small graphs. Their estimates are uniform. When the path
index tends to infinity, even a varying forward level is at vanishing
$C^3$ distance from the corresponding tower level by
Proposition~\ref{pl:capture}. The marks converge along the
same subsequences by persistence at every fixed finite depth.
The finitely many other paths are covered by the first argument.

Here is a way to get the decay before differentiating. It will
also give \eqref{qs:pairdecay}. At the entrance to the graph fix
the past of the reference tower. If the initial map varies, splice
its new combinatorics at the entrance onto this past. The center varies
continuously by the two-sided coding. Two maps with the same combinatorics
therefore use the same center. After reducing the neighborhood, both
renormalized diffeomorphic parts lie in the small graph by Lemma~\ref{sc:identify}.
This proves the compactness assertion above for any compact initial
set, even with varying combinatorics. Indeed, for a converging sequence of
initial maps the entrance depth stays fixed, and the distance to the
moving tower tends to zero at any sequence of depths tending to infinity.

At the retained sites of that graph let $z_k$ be the difference
of the two displacements. By \eqref{pl:secant} the error in its
linear recurrence at the next site is at most
$\epsilon\norm{z_k}_2$. Apply \eqref{pl:weighted} to this bounded
sequence. The weight changes by at most $e^\gamma$ at each step, so
\[
 \norm{cz}_{\infty,2}\le K\norm{P_0z_0}_2+
       K e^\gamma\epsilon\norm{cz}_{\infty,2}.
\]
Choose $\gamma>0$ small enough to absorb the last term and let the
truncation go to infinity. This gives exponential decay at the
retained sites. To fill a block, use the last assertion of
Lemma~\ref{sc:finite} for each of its finitely many initial sublists.
The constants are uniform by compactness of the levels and persistence
of the marks. The same argument treats the finite list preceding entry.
A finite cover of the initial compact set gives \eqref{qs:pairdecay}.
Taking difference quotients along a smooth piece recovers
\eqref{qs:decay}, also from either side at a junction.
\end{proof}

For a block of $h$ renormalizations at level $i$ let $d_{i,h}$ denote its
signed endpoint and $q_{i,h}$ its product period. Thus
$F_i^{q_{i,h}}(d_{i,h}x)=d_{i,h}F_{i+h}(x)$. The one-step absolute
scales are bounded away from zero and one by Lemma~\ref{qs:family}.
For fixed $h$ the same holds for $|d_{i,h}|$.

\begin{lemma}[First landing]\label{qs:land}
\lean{mapping/Universality/CommonLanding,mapping/Universality/ExteriorBlocks,mapping/Universality/BlockClearance,mapping/Universality/UniformCriticalRoom,mapping/Universality/CriticalRoom,mapping/Universality/DeepLanding,mapping/Universality/MarkedTail,mapping/Universality/SignedMarks}
We can fix $h$ such that, writing $d_i=d_{i,h}$ and $C_i=d_i I$,
at every sufficiently deep level $i$, if $m\ge0$ is the first time
that $F_i^m(x)\in\operatorname{int} C_i$, then
\begin{equation}\label{qs:half}
               \frac{|d_i|}{|(F_i^m)'(x)|}\le \frac12 .
\end{equation}
For this fixed $h$, at all levels
there are common $a_0>0$, $\Lambda>1$ such that
\begin{equation}\label{qs:expansion}
 |(F_i^m)'(x)|\ge a_0\Lambda^m
 \quad\text{if}\quad |F_i^j(x)|\ge |d_i|/2\quad(0\le j<m).
\end{equation}
In \eqref{qs:half} we may replace $1/2$ by any prescribed positive
number. Every sufficiently large $h$ then works, with $a_0,\Lambda$
chosen after $h$.
\end{lemma}
\begin{proof}
We work first on the negative Schwarzian tail. For $r=|d_{i,h}|$
there is a common $\delta>0$ such that no forward critical image
has modulus in $[r,(1+\delta)r]$. To see this, the critical orbits
at all normalized levels lie in $[-b_*,b_*]$ for a common $b_*<1$.
For $b=|F_i(0)|$ we have $F_i(b)<b$. Otherwise the critical orbit
would stay in $[b,1]$ from time two onward, whereas its first
central return lies strictly inside an interval of radius at most $b$.
Thus $[-b,b]$ is invariant. Take the maximum of $b$ over the compact
family for $b_*$.

Write $a=d_{i,1}$ and $q=q_{i,1}$. Disjoint interiors give
$|F_i^j(ax)|\ge |a|$ for $|x|\le1$ and $0<j<q$. Suppose equality
held for $|x|<1$. By evenness the remaining $q-j$ iterates would give
\[
 |a|\,|F_{i+1}(x)|=|F_i^q(ax)|=|F_i^{q-j}(a)|\ge |a|.
\]
But $F_{i+1}$ takes the open interval into itself. Thus the inequality
is strict even at $x=0$. On $|x|\le b_*$ compactness now gives
uniform relative space, since the periods are bounded and locally
constant.
For a time divisible by $q_{i,h}$ use the bound $b_*$ at level $i+h$.
Otherwise take the largest $j<h$ for which $q_{i,j}$ divides the
time, with $q_{i,0}=1$. Apply the one-step separation at $i+j$
to the remaining nonzero residue and scale back. The resulting
lower bound is $(1+\delta)|d_{i,j+1}|$ after decreasing $\delta$,
as required.

For $m>0$ the inverse branch $G$ at the landing extends over
$(-r,r)$. As the final point moves in this interval, no earlier
point can cross a central endpoint, whose forward orbit misses the
central interior. Thus there is no critical obstruction. The branch
extends over $[-(1+\delta/2)r,(1+\delta/2)r]$ for large $h$,
since an obstruction beyond $[-r,r]$ would be a critical image in
the excluded region or an image of an endpoint of $I$.
The function $|G'|^{-1/2}$ is positive and concave there by the
Schwarzian sign. Bounding its derivative by its value divided by
the distance to the nearer endpoint gives
$|G''/G'|\le4/(\delta r)$ on $[-r,r]$. Hence
\[
               r\sup_{[-r,r]}|G'|\le C\,|G([-r,r])|.
\]
The lengths on the right tend uniformly to zero with $h$.
Otherwise pass to a limiting map and a nondegenerate limiting
interval. The landing times tend to infinity along a subsequence,
since a fixed iterate cannot collapse this interval to zero.
An interior preimage of zero of the limit persists at its fixed
first hitting time by regularity. This contradicts avoidance of
zero before landing on the whole open branch. We obtain
\eqref{qs:half}, also for $m=0$ since $r$ tends uniformly to zero.

Finally fix $h$ and set $\sigma=\inf_i |d_i|/2>0$, taking the
infimum over the whole family. On the maximal forward invariant
set in $\{|x|\ge\sigma\}$, Ma\~n\'e's expansion theorem
\cite{Mane} gives a common iterate for each map with derivative
of modulus greater than two. By compactness, for that map some
finite number of successive inputs outside $(-\sigma,\sigma)$
already suffices for this derivative bound. The same finite test
persists in a neighborhood. Cover the family by finitely many
such neighborhoods. If the test uses $s_0$ inputs and gives expansion in $p_0\le s_0$
steps, advance by $p_0$ while at least $s_0$ inputs remain.
Use the uniform lower derivative bound outside $(-\sigma,\sigma)$
for the bounded remainder. This proves
\eqref{qs:expansion}, including the initial levels.
\end{proof}

\section{The field on the whole interval}

At level $i$ let $E_i$ be the set of points which eventually reach
zero, including zero itself. For $x\in E_i$ define $\beta_i(x)$ as
the velocity of its continuation by the prescribed inverse branches.
In particular $\beta_i(0)=0$.
Differentiating one step and then a change of scale gives
\begin{align}
 \beta_i(x)&=\frac{\beta_i(F_i(x))-v_i(x)}{F_i'(x)}
                               &&(x\in E_i\setminus\{0\}),\label{qs:step}\\
 \beta_i(d_i u)&=\dot d_i u+d_i\beta_{i+h}(u)
                               &&(u\in E_{i+h}).\label{qs:zoom}
\end{align}
In fact $E_i\cap C_i=d_i E_{i+h}$. Only multiples of $q_{i,h}$
can carry a point from the central interval to zero. The identity
of the corresponding continuations follows from the return formula
and uniqueness of the finite inverse branches. Equation \eqref{qs:decay}
and the differentiated periodic endpoint equation give
$|\dot d_i|\le C\lambda^i$, since $h$ is fixed and the marked
multipliers stay away from one.

\begin{lemma}[Velocities on the backward orbit]\label{qs:sup}
\lean{mapping/Universality/MovingScale,mapping/Universality/BackwardVelocity,mapping/Universality/UniformMotion,mapping/Universality/MovingConjugacy,mapping/Universality/MarkedVelocities}
On $E_i$ we have $|\beta_i|\le C\lambda^i$.
\end{lemma}
\begin{proof}
Follow a point until its first landing in the central interior.
Such a landing occurs at the latest when the point reaches zero.
No earlier point lies on the boundary. Iterating \eqref{qs:step}
and using \eqref{qs:expansion} bounds the sum of the inhomogeneous
terms by $C\lambda^i\sum_{j\ge1}\Lambda^{-j}$. At the landing
write $F_i^m(x)=d_i u$ and apply \eqref{qs:zoom}. The remaining
bound is
\[
 |\beta_i(x)|\le C\lambda^i+
             \frac{|d_i|}{|(F_i^m)'(x)|}\,|\beta_{i+h}(u)|.
\]
The coefficient is at most $1/2$ on the tail and uniformly bounded
on the finitely many earlier levels. If $x$ first hits zero at
time $k>0$, the new hitting time is $(k-m)/q_{i,h}<k$. Thus the
iteration actually ends, at a point of velocity zero. Summing the
geometric bound proves the lemma.
\end{proof}

It remains to estimate second differences without assuming that
three precritical points can be chosen equally spaced. We approximate
the field by an affine function on each interval. The movement of
the signed endpoint in \eqref{qs:zoom} then costs nothing.

\begin{lemma}[An affine approximation on each interval]\label{qs:affine}
\lean{mapping/Universality/BackwardVelocity,mapping/Universality/UniformMotion,mapping/Universality/MovingConjugacy,mapping/Universality/IntervalField}
For every nondegenerate closed interval $U\subset I$,
\[
 D_i(U):=\frac{1}{|U|}\inf_{T\ {\rm affine}}
          \sup_{E_i\cap U}|\beta_i-T|\le C\lambda^i .
\]
\end{lemma}
\begin{proof}
Fix $\eps>0$ much smaller than $\inf_i|d_i|/2$.
Follow $U_j=F_i^j(U)$ up to the first $m\ge0$ with
$|U_m|\ge\eps$ or $U_m\subset\operatorname{int} C_i$.
Earlier intervals stay outside $(-|d_i|/2,|d_i|/2)$, since they
are short and fail to lie in the central interior. Thus the time
is finite by \eqref{qs:expansion}. For $j<m$ we have
\[
 |U_j|\le a_0^{-1}\Lambda^{-(m-j)}|U_m|,\qquad
 \sum_{j<m}|U_j|^\nu\le C_\nu\eps^\nu\quad(\nu=1/2,1),
\]
since $|U_m|\le C\eps$ when $m>0$.
If $|U_m|\ge\eps$ we finish. Otherwise pass to $U'=U_m/d_i$ at
level $i+h$. This is a first landing for every point. An earlier
intersection with $C_i$ would contain a boundary point whose orbit
cannot enter the central interior. Thus $|U|/|U'|\le1/2$ on the
tail by \eqref{qs:half}, and the ratio is bounded on the initial
levels by \eqref{qs:expansion}. Hence after finitely many changes of
level we reach an interval of length at least $\eps$.

We first bound $O_i(U)=\osc_{E_i\cap U}\beta_i/\sqrt{|U|}$.
On a regular step \eqref{qs:step} gives
\begin{equation}\label{qs:oscill}
 O_i(U_j)\le (1+C|U_j|)\sqrt{\frac{|U_j|}{|U_{j+1}|}}\,
               O_i(U_{j+1})+C\lambda^i\sqrt{|U_j|}.
\end{equation}
Indeed the maximum of $1/|F_i'|$ is at most
$(1+C|U_j|)|U_j|/|U_{j+1}|$ by bounded logarithmic derivative.
The variation of this coefficient times the bound of Lemma~\ref{qs:sup},
and that of $v_i/F_i'$, together cost at most $C\lambda^i|U_j|$
before division. The distortion factors at this level have product
at most $\theta=\exp(C'\eps)$. The length ratios telescope. Thus the
errors together cost at most $C\theta\lambda^i m\sqrt{|U|}$, bounded
by $C\lambda^i$ by expansion. At a change of level,
\[
 O_i(U_m)\le \sqrt{|d_i|}\,O_{i+h}(U')+C\lambda^i\sqrt{|U_m|}.
\]
The total multiplier of $O_{i+h}(U')$ is at most
$\theta\sqrt{|U|/|U'|}$. Choose $\eps$ small enough that
$\theta\lambda^h<1$. Using Lemma~\ref{qs:sup} at the final interval
and summing over levels gives $O_i(U)\le C\lambda^i$.
The finitely many initial multipliers affect only $C$.

Now choose a best affine approximant $T$ on $E_i\cap U_{j+1}$.
It exists by density and finite dimensionality. Comparing with a
constant and using the oscillation estimate gives
\[
 \sup_{U_{j+1}}|T|\le C\lambda^i,\qquad
 |T'|\le C\lambda^i |U_{j+1}|^{-1/2}.
\]
The function $(T\circ F_i-v_i)/F_i'$ has second derivative bounded
by $C\lambda^i|U_j|^{-1/2}$ on $U_j$. Here we use the uniform
$C^3$ bound on regular branches, their lower derivative bound and
\eqref{qs:decay} in $C^2$. The regular steps stay a fixed distance
from zero, so the third derivative here is bounded even for
$2<\ell\le3$. Approximate this function by its tangent
and pull the remaining error back by \eqref{qs:step}. We get
\[
 D_i(U_j)\le (1+C|U_j|)D_i(U_{j+1})+C\lambda^i\sqrt{|U_j|}.
\]
At a change of level $D_i(U_m)=D_{i+h}(U')$ exactly, by
\eqref{qs:zoom}. The errors sum to at most $C\lambda^i$ at one
level and the distortion product is bounded by the same $\theta$,
choosing $C'$ for both estimates. At the last interval use
Lemma~\ref{qs:sup} and $|U_m|\ge\eps$. The same geometric sum over
levels proves the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{qs:fields}]
The oscillation bound gives a unique continuous extension of
$\beta_i$ from $E_i$ to $I$. The affine bound persists by density.
Subtract the approximant on $[x-r,x+r]$ in a second difference to
get $\phaseZ{\beta_i}\le 8C\lambda^i$. Equation \eqref{qs:step} in
undivided form extends to all of $I$, including zero. Comparing
opposite arguments gives oddness, and the equation at the repelling
endpoint gives $\beta_i(1)=0$. Any continuous solution must be odd
by the same comparison, hence zero at zero and determined everywhere
by the inverse branches and density. Restoring the velocity gives
$\alpha_t=\norm{W_0}_2\,\beta_0$ with $\beta_0$ computed for the unit direction.
\end{proof}

\begin{remark}[The Riemann integral]
On a smooth piece the fields at level zero vary continuously in
$C^0(I)$. Their uniform modulus of continuity gives compactness,
and every subsequential limit solves the limiting equation, whose
solution is unique. The conjugacies also vary continuously in $C^0$,
as follows by continuing a finite mesh of preimages of zero and using
monotonicity between mesh points. The identity on precritical points
therefore extends by density to the $C^0(I)$ Riemann integral
\[
 \eta_t=\id+\int_0^t\alpha_\tau\circ\eta_\tau\,\dd\tau .
\]
This argument uses no continuity in the Zygmund norm. Proposition~\ref{qs:integrate} only
needs the continuous majorant on each piece.
\end{remark}

\section{From a graph chart to the original interval}

For any path as above, Propositions~\ref{qs:integrate} and \ref{qs:fields}
give \eqref{qs:bound} with
\begin{equation}\label{qs:length}
                    A=C_*\int_0^1\norm{\dot\Phi_t}_2\,\dd t .
\end{equation}
In $\ambient$, Theorem~\ref{th:connected} supplies a continuous path in the
class and Theorem~\ref{th:smoothclass} gives $C^{1,1}$ charts.
Subdivide the path into finitely many arcs in charts with convex
coordinate domains and replace each arc by the lift of its chord.
This gives the required piecewise $C^1$ path. The factor $C_*$
in \eqref{qs:length} may depend on the path.

There is a more precise local conclusion. Close to a tower we can
bound the length by the difference of the two diffeomorphic parts. This is what
will give the rate in Theorem~\ref{th:qs}.

\begin{proposition}[The conjugacy near a marked tower]\label{qs:chart}
\lean{mapping/Universality/ChartConjugacy,mapping/Universality/ChartInducing,mapping/Universality/GraphJetGaps,mapping/Universality/StrongGraphEntry,mapping/Universality/GraphReturns,mapping/Universality/TowerTube}
There are $r_0>0$ and $C$ depending only on $\ell,B$ such that\index[subject]{quasisymmetric conjugacy!near a tower}
if $\phi,p$ are within $r_0$ in $C^3$ of the same diffeomorphic part of a tower
$\phi_0(Y)$ and have its combinatorics, then
\[
                      \log \qsconst(H)\le C\norm{\phi-p}_2 .
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{sc:identify} these diffeomorphic parts lie in the common
graph of Theorem~\ref{pl:graph}. Join them by
\[
 \Phi_t=\phi_0(Y)+w_t+\xi_Y(w_t),\qquad
 w_t=P_0\big((1-t)\phi+tp-\phi_0(Y)\big).
\]
Here $P_0$ projects onto the stable space and $\xi_Y$ is the graph
height in the unstable line. The projections are uniformly bounded
in $C^3$ and $C^2$. Take the radius small enough that the segment
stays in the graph domain and its lift in the identification ball.
The path stays in the class, with all periodic orbits repelling.
By Proposition~\ref{sc:regular} the height is $C^1$ and its
differential acts boundedly on $C^2$ stable data with a uniform
bound. Thus $\norm{\dot\Phi_t}_2\le C\norm{p-\phi}_2$.

If the assertion failed we could take radii tending to zero and
pairs with $\log \qsconst(H)>j\norm{\phi-p}_2$ for $j=1,2,\ldots$.
The graph paths just constructed approach their respective centers
uniformly in $C^3$. Proposition~\ref{qs:fields} supplies one $C_*$
for this sequence. Substitution into \eqref{qs:length} and
\eqref{qs:bound}, using $\exp(u)-1\le u\exp(u)$ for $u\ge0$, contradicts
the chosen inequalities.
\end{proof}

\section{Comparing two orbits directly}\label{qs:directsection}

There is another way to prove Proposition~\ref{qs:chart}.
Can we work with the two orbits alone? The difference of their
diffeomorphic parts is small in $C^2$ at all the sites of the graph construction,
by \eqref{sc:traj}. On a single branch this gives a small error
in the logarithm of a slope. A short interval, however, may have
to go through arbitrarily many branches. We will compare the errors
on the two sides of a triple before adding them.

Which derivatives should we compare? A bound on the third
derivative would let us move the argument of the second derivative.
For $2<\ell<3$, moving the argument of $Q''$ from zero to $x$
costs $\ell(\ell-1)|x|^{\ell-2}$. We would lose the linear
dependence on the distance of the diffeomorphic parts. The first derivative,
however, vanishes just where the second one varies too fast.

\begin{normlemma}[A weighted second derivative]\label{qs:weight}
\lean{mapping/Universality/FoldRegularity,mapping/Universality/BranchJets,mapping/Universality/WeightedComposition,mapping/Universality/ComposedBranches,mapping/Universality/BranchIteration,mapping/Universality/StageBounds}
Fix $\ell\ge2$. Let $F=\phi\circ Q_\ell$ and
$\widetilde F=p\circ Q_\ell$ map $I$ into itself, with the
$C^3(J)$ norms of the diffeomorphic parts bounded by a common constant.
For a fixed nonnegative integer $m$ put
$L=F^m/a$ and $\widetilde L=\widetilde F^m/b$, where
$|a|,|b|\ge r>0$. Then
\[
 \begin{aligned}
 \norm L_{C^2(I)}+\operatorname{Lip}(L'L'')&\le C,\\
 \norm{L-\widetilde L}_{C^1(I)}
    +\norm{L'L''-\widetilde L'\widetilde L''}_\infty
       &\le C\big(\norm{\phi-p}_2+|a-b|\big).
 \end{aligned}
\]
The constant depends only on $\ell,m,r$ and the common bound.
The first estimate also holds for $\widetilde L$.
\end{normlemma}
\begin{proof}
The folding map is $C^2$, including at zero. Its squared speed is
$(Q_\ell')^2=\ell^2 Q_{2(\ell-1)}$. Since $2(\ell-1)\ge2$,
the derivative of this square is Lipschitz on $I$. Half of
that derivative is $Q_\ell' Q_\ell''$.

For two successive maps $U,V$ the chain rule gives
\[
 (V\circ U)'(V\circ U)''
    =((V'V'')\circ U)(U')^3+(V'\circ U)^2 U'U'' .
\]
The three functions $V,V',V'V''$ are Lipschitz for the folding map
and for each diffeomorphic part. The formula shows that this property
persists under composition, with uniform bounds for a fixed
number of steps. The ordinary chain rule bounds the $C^2$ norms.
For the difference, first move the argument in each of these
three functions, then change the function at the new argument.
The first cost is bounded by a constant times the difference
of the inner maps in the uniform norm. The second is bounded
by the uniform difference of the corresponding functions.
Subtracting the products one factor at a time proves the
estimate by induction, starting with the common fold.
Finally division by $a$ multiplies the weighted derivative by
$a^{-2}$. Both $a^{-1}$ and $a^{-2}$ vary by at most a constant
times $|a-b|$ under our lower bounds.
\end{proof}

We use a family
$\mathcal H$ of changes of coordinate because a landing may take us
to a new level. For a segment $U$ write $|U|$ for its length. We
allow either orientation when taking its image by a branch.

\begin{lemma}[Distortion along expanding branches]\label{qs:direct}
\lean{mapping/Universality/InducedStep,mapping/Universality/DisplacementVariation,mapping/Universality/SlopeVariation,mapping/Universality/MixedSecants,mapping/Universality/DistortionStep,mapping/Universality/TripleInduction,mapping/Universality/InducedDistortion}
Fix $K\ge1$ and $\epsilon>0$. Let $\mathcal H$ be a family of
odd increasing homeomorphisms of $I$. Suppose that for each $H\in\mathcal H$
and each segment $U\subset I$ of length at most $\epsilon$ we can
choose $T\in\mathcal H$ and $C^2$ functions $L,\widetilde L$ on $I$
with
\[
 \begin{gathered}
 L(U)\subset I,\qquad T\circ L=\widetilde L\circ H\quad\text{on }U,\\
 \max\{\norm L_{C^2},\norm{\widetilde L}_{C^2}\}\le K,\qquad
 \operatorname{Lip}(\widetilde L'\widetilde L'')\le 2K^2,\\
 \max\{\norm{L-\widetilde L}_{C^1},
       \norm{L'L''-\widetilde L'\widetilde L''}_\infty\}\le K\Delta .
 \end{gathered}
\]
Assume $|L'|\ge4$ on $U$ and $|\widetilde L'|\ge4$ on the convex
hull of $U\cup H(U)$. For $\Delta\ge0$ sufficiently small,
\[
 \sup_{H\in\mathcal H}\big(\norm{H-\id}_\infty+
                       \log\qsconst(H)\big)\le C\Delta ,
\]
where the threshold and $C$ depend only on $K,\epsilon$.
\end{lemma}
\begin{proof}
First recover the second derivative where we need it. For two
branches $U_1,U_2$ with second derivatives bounded by $K$, if
$|U_1'(v)|\ge1$ then
\[
 |U_1''(v)-U_2''(w)|\le
 |(U_1'U_1'')(v)-(U_2'U_2'')(w)|+K|U_1'(v)-U_2'(w)|.
\]
Multiply the difference by $U_1'(v)$ and add and subtract
$U_2'(w)U_2''(w)$. Thus on $U$ the difference of the two second
derivatives is bounded by $(K+K^2)\Delta$. On the convex hull
of $U\cup H(U)$ the second derivative of $\widetilde L$ is
Lipschitz with constant $3K^2$.

Put $e_H=H-\id$. Comparing $\widetilde L(Hx)$ with $\widetilde L(x)$
gives
\[
 4|e_H(x)|\le |e_T(Lx)|+K\Delta .
\]
The supremum of the displacements is at most two to begin with,
so taking suprema gives $\norm{e_H}_\infty\le K\Delta$.

We claim that for $x,z\in I$ we have
\begin{equation}\label{qs:directosc}
 |e_H(z)-e_H(x)|\le C\Delta\sqrt{|z-x|}.
\end{equation}
For $|z-x|\ge\epsilon$ this follows from the first bound.
For a shorter chord let $a$ be the signed slope of $L$ on $[x,z]$
and $b$ that of $\widetilde L$ on $[Hx,Hz]$, with the intervals
understood without orientation. Averaging the first derivatives
along the affine parametrizations gives $|a-b|\le C_0\Delta$.
Subtraction at the two endpoints now gives
\[
 |b|\,|e_H(z)-e_H(x)|
   \le |e_T(Lz)-e_T(Lx)|+C_0\Delta|z-x|.
\]
For $C_0\Delta\le1$ we have $|b|\ge 1+\sqrt{|a|}$ since $|b|\ge4$.
After division by $|b|\sqrt{|z-x|}$ the coefficient of the next
quotient is at most $1-1/K$. The length grows by a factor at least
four, so a nondegenerate chord reaches the first case in finitely
many steps. Summation gives \eqref{qs:directosc}.

Take $y$ strictly between $x$ and $z$, and put $l=|z-x|$.
Use $a,b$ now for the signed slopes on the first subinterval
and its image by $H$, and $c,d$ for those on the second.
We have
\[
 |a-c|\le Kl,\qquad |(a-b)-(c-d)|\le C\Delta\sqrt l .
\]
For the second estimate, parametrize the four intervals affinely,
with a common parameter in $[0,1]$. At any parameter the inputs
to $L'$ are two points $v,w$ at distance at most $l$.
The inputs to $\widetilde L'$ are $v+s,w+t$ where $s,t$ are
the corresponding interpolations of the endpoint displacements.
Thus $|s|,|t|\le K\Delta$ and $|s-t|\le C\Delta\sqrt l$
by \eqref{qs:directosc}. The oscillation of $L'-\widetilde L'$
costs at most $(K+K^2)\Delta l$. To compare the two remaining increments,
write
\[
 \widetilde L'(v+s)-\widetilde L'(v)
       =s\int_0^1\widetilde L''(v+\tau s)\,\dd\tau .
\]
The cost is at most $K|s-t|+3K^2|t|(l+|s-t|)$. Integration over
the common parameter proves the estimate. Since
$ad-bc=a((a-b)-(c-d))-(a-b)(a-c)$ and both products have
modulus at least sixteen, we obtain
\[
 \left|\log|a/c|-\log|b/d|\right|\le C\Delta\sqrt l .
\]

Start with two adjacent intervals of equal length. At a step the
logarithm of the length ratio changes by $\log|a/c|$, of modulus
at most $Kl/4$. For the image triple the change is $\log|b/d|$.
Follow the triples until the span is at least $\epsilon$.
The sums of the lengths and of their square roots are uniformly
bounded by geometric series, read backwards from a span of at
most two. Thus the two final lengths in the first system have
bounded ratio and each is bounded below. At that scale the
displacement estimate bounds the difference of the two logarithmic
ratios by $C\Delta$, after decreasing the threshold for $\Delta$.
Summing the differences of the changes proves the assertion.
\end{proof}

The choice of branches is where the marked tower enters. In
particular, the graph estimate lets us skip levels. We shall
always land at a site where that estimate is available.

\begin{proof}[Second proof of Proposition~\ref{qs:chart}]
Write $\Delta=\norm{\phi-p}_2$. Take the block length $N$ of
Theorem~\ref{pl:graph} for $s=3$. By Lemma~\ref{sc:identify},
both initial diffeomorphic parts lie on the graph, with stable coordinates
given by projecting their differences from the center. The
projection is uniformly bounded in $C^2$. Thus \eqref{sc:traj}
gives
\[
 \norm{\phi_i(f)-\phi_i(g)}_2\le C\Delta,\qquad i\in N\mathbb N .
\]
We include $i=0$. As the initial radius tends to zero, the
$C^3$ distances of both diffeomorphic parts to the corresponding reference
diffeomorphic part tend uniformly to zero at all these sites, by the strong
estimate in Theorem~\ref{pl:graph}.

Put $F_i=R^if$, $\widetilde F_i=R^ig$ and use a tilde also for
the signed scales of $g$. Let $\mathcal H$ consist of the
conjugacies $H_i$ at the retained sites. For $h\in N\mathbb N$
we look for branches of the form
\[
 L(x)=\frac{F_i^m(x)}{d_{i,h}},\qquad
 \widetilde L(x)=\frac{\widetilde F_i^m(x)}{\widetilde d_{i,h}},
 \qquad T=H_{i+h},
\]
with $d_{i,0}=\widetilde d_{i,0}=1$. The conjugacies carry the
marked endpoints to each other by Proposition~\ref{sc:order}
and maximality of the restrictive intervals. The identity
$T\circ L=\widetilde L\circ H_i$ follows wherever $L$ takes
values in $I$. Both signs of $d_{i,h}$ are allowed.

Suppose no common radius, $\epsilon$ and $K$ work in
Lemma~\ref{qs:direct}. Take the initial radius and the allowed
span to be $1/j$, and try $K=j$. Along a subsequence the
reference levels at the failing sites converge to one marked
tower. Denote its present map by $F$ and the limiting point of
the failing segments by $x$. For any fixed number of retained
sites the diffeomorphic parts of both systems converge to those of this
tower, and the periods eventually agree. The conjugacies at
the failing sites converge uniformly to the identity. To see
this, choose a finite, arbitrarily fine net of preimages of zero
for $F$. Each of them persists for both maps by regularity up
to its first hit. The signs before the hit specify the inverse
branches uniquely, so the conjugacies pair these two nets.
Monotonicity gives the assertion between consecutive points.

For $F$ choose a large positive multiple $h$ of $N$ so that
the first landing in the open central interval at depth $h$,
in its normalized coordinate, has absolute derivative greater
than four. The proof of Lemma~\ref{qs:land} gives any prescribed
diffeomorphic part here, since the inverse lengths tend to zero. If $x$
enters the interval, take its first entrance time $m$. Otherwise
\eqref{qs:expansion} gives $m$ with $|(F^m)'(x)|>4$ and we use
$h=0$ in the branch formula.

For these fixed $m,h$, the scales converge and their differences
are $O(\Delta)$. In fact the common product period $q_{i,h}$ gives
\[
 d_{i,h}=\frac{F_i^{q_{i,h}}(0)}{F_{i+h}(0)} .
\]
The denominator stays away from zero and both levels occur
among our sites. The numerator changes by $O(\Delta)$ by the
finite chain rule in the uniform norm. The two signed scales
stay away from zero, so Lemma~\ref{qs:weight} gives the required
bounds on both branches and their difference.
The strict derivative tests persist on the shrinking segments and
on their convex hulls with their images under the conjugacies.
The landing in the interior persists as well, while for $h=0$
the image condition is automatic. This contradicts failure for
$K=j$ and proves the required uniformity. Shrink the initial
radius once more to apply Lemma~\ref{qs:direct}.
\end{proof}

\section{A uniform estimate from the first level}\label{qs:compactsection}

Can the estimate start at depth zero? The obstruction in the preceding
proof is quite specific. A limit of starting maps need not have
negative Schwarzian. We can still use one of its deep renormalizations,
provided we allow for the derivative accumulated on the way to it.

\begin{proposition}[Conjugacies near a compact family]\label{qs:compact}
\lean{mapping/Universality/CompactInducing,mapping/Universality/PairedStages,mapping/Universality/TailTest,mapping/Universality/InducingTest,mapping/Universality/AlignedLimit,mapping/Universality/UniformInduction,mapping/Universality/InducedDistortion,mapping/Universality/MarkedDecay}
Let $f$ vary in a compact family of marked maps as in
Lemma~\ref{qs:family}, at the fixed order $\ell$ and with all cycles
repelling. There are $r,C>0$ and $0<\lambda<1$ with the following
property. Suppose $g$ has the same combinatorics as $f$, all its cycles
repel and $\norm{p-\phi}_3\le r$. Write $e_i=H_i-\id$ for the
displacement of the increasing conjugacy of the renormalizations.
For all $i\ge0$ we have
\[
 \norm{e_i}_\infty+
 \sup_{\substack{x,z\in I\\x\ne z}}
          \frac{|e_i(z)-e_i(x)|}{\sqrt{|z-x|}}
       +\log\qsconst(H_i)
     \le C\lambda^i\norm{p-\phi}_2 .
\]
\end{proposition}
\begin{proof}
Adjoin all the renormalizations and take the compact closure
given by Lemma~\ref{qs:family}. We first prove the estimate at
depth zero for this larger family. By \eqref{qs:pairdecay} the
$C^2$ differences at every level are bounded by
$C\norm{p-\phi}_2$. The $C^3$ distances between corresponding
diffeomorphic parts tend uniformly to zero with $\norm{p-\phi}_3$. For this
last assertion use the common graph at the entrance in the proof
of Lemma~\ref{qs:family}. Both displacements from its center are
uniformly small on the tail by the strong graph estimate. For a
fixed finite prefix use continuity of the marked renormalizations.

Repeat the proof following Lemma~\ref{qs:direct}, retaining every
level. At a failing site we can pass to a limit $F$ in the larger
family. For each fixed number of further renormalizations both lists now
converge to the list for $F$. The argument with preimages of zero
still applies. We need only find the strict derivative test at
the limiting point $x$.

Choose $j$ so that the renormalization $F_j$ of $F$ has negative
Schwarzian, and write $a$ for its signed scale and $q$ for the
return time. If the orbit of $x$ avoids $(-|a|,|a|)$, exterior
expansion gives the test with no change of level. Otherwise let
$m$ be its first entrance time and put
\[
             y=F^m(x)/a,\qquad D=|(F^m)'(x)|>0 .
\]
In the coordinates of $F_j$ ask for expansion greater than $4/D$.
The first landing estimate and exterior expansion give $n,k\ge0$
such that, with $b$ the signed scale at depth $k$ for $F_j$,
\[
 |(F_j^n)'(y)|>(4/D)|b|,\qquad
             k=0\quad\text{or}\quad |F_j^n(y)|<|b| .
\]
For $k=0$ take $b=1$. Since $F_j^n(y)=F^{qn+m}(x)/a$,
the absolute derivative of $F^{qn+m}$ at $x$ is
$D|(F_j^n)'(y)|$. If $k=0$ it exceeds four and we keep the original
coordinates. If $k>0$ the image belongs to $(-|ab|,|ab|)$ and
the derivative exceeds $4|ab|$, since $|a|\le1$.
This supplies the strict test in both cases. Lemmas~\ref{qs:weight}
and~\ref{qs:direct}, including \eqref{qs:directosc},
give the estimate at depth zero.

Finally apply that estimate to each pair $R^if,R^ig$. The uniform
$C^3$ closeness just proved lets us use a single initial radius.
Equation~\eqref{qs:pairdecay} gives the factor $\lambda^i$.
\end{proof}

We can now go back to the cohomological equation. For a moving
pair of maps, the estimate on displacements gives compactness of
the difference quotients. It gives only a square root modulus,
whereas we want a second difference of order one. The missing
power comes from the ratio of the two image lengths.

\begin{proposition}[Differentiation in the uniform norm]\label{qs:secants}
\lean{mapping/UniformEntry,mapping/Universality/CompactResponse,mapping/Universality/PhaseResponse,mapping/Universality/SecantEquation,mapping/Universality/FieldEquation,mapping/Universality/ScaledChange,mapping/Universality/HalfSelection,mapping/Universality/MovingConjugacy}
Fix $f=\phi\circ Q$ in the compact family of\index[subject]{conjugacy!differentiation along a path}
Proposition~\ref{qs:compact}. Let $g_j=p_j\circ Q$ have the same
combinatorics as $f$ and all cycles repelling, with $p_j\to\phi$ in $C^3$.
Write $H^{(j)}$ for the increasing conjugacy from $f$ to $g_j$.
If real numbers $b_j$ satisfy $b_j(p_j-\phi)\to W$ in $C^2$, then
\[
 b_j(H^{(j)}-\id)\longrightarrow\alpha\quad\text{in } C^0(I),
 \qquad W\circ Q=\alpha\circ f-f'\alpha .
\]
The continuous solution is unique. It is odd, vanishes at the
endpoints and satisfies
$\norm{\alpha}_\infty+\phaseZ{\alpha}\le C\norm W_2$ with $C$
uniform on the compact family.
\end{proposition}
\begin{proof}
Write $\Delta_j=\norm{p_j-\phi}_2$. By Proposition~\ref{qs:compact}
the fields $b_j(H^{(j)}-\id)$ have supremum norm and
$1/2$-H\"older seminorm bounded by $C|b_j|\Delta_j$ for large $j$.
Choose a uniformly convergent subsequence by Arzel\`a--Ascoli
and denote its limit by $\alpha$. We have $H^{(j)}\to\id$
uniformly. To pass to the limit at $x$, use the identity
\[
 \begin{aligned}
 H^{(j)}(f(x))-f(x)
    &=(p_j-\phi)(Q(H^{(j)}(x)))\\
    &\quad + f(H^{(j)}(x))-f(x).
 \end{aligned}
\]
Multiply by $b_j$ and use the secant slope of $f$ for the last
difference, taking $f'(x)$ if $H^{(j)}(x)=x$. This gives the
equation, including at zero and at the endpoints. Comparing
opposite arguments shows that any continuous solution is odd
off zero, hence vanishes at zero. The equation determines it on
all preimages of zero. Density gives uniqueness and therefore
convergence of the whole sequence. The endpoint values follow
from the normalization of the conjugacies.

Take $x-r,x+r\in I$ with $r>0$, and let $l_j$ and $r_j$ be the
lengths of the images under $H^{(j)}$ of $[x-r,x]$ and $[x,x+r]$.
By the mean value theorem for the logarithm,
\[
 |b_j|\,|r_j-l_j|
 \le |b_j|(r_j+l_j)|\log(r_j/l_j)|
 \le C |b_j|\Delta_j (r_j+l_j).
\]
The left side tends to the absolute second difference of $\alpha$.
Since $r_j+l_j\to2r$, we get the claimed estimate.
\end{proof}

\begin{proof}[Second proof of Proposition~\ref{qs:fields}]
At a given $t$, take $f=f_t$ and $g_j=f_{s_j}$, where $s_j\to t$
along the chosen piece. Use $b_j=(s_j-t)^{-1}$. Composing the
conjugacy from $f_t$ to $f_{s_j}$ with $\eta_t$ gives $\eta_{s_j}$
by uniqueness. Proposition~\ref{qs:secants} therefore gives
\[
       \frac{\dd}{\dd t}\eta_t=\alpha_t\circ\eta_t
                          \quad\text{in } C^0(I).
\]
This includes both one-sided derivatives at a junction. The
compactness assertion of Lemma~\ref{qs:family} supplies a common
constant also for the sequence of paths there.

Apply the same argument at every level and use \eqref{qs:decay}.
The field at level $i$ agrees on $E_i$ with the velocity $\beta_i$
since the signs specify the same inverse branches. This gives
Lemma~\ref{qs:sup} directly. On any closed interval subtract the
chord of the field. The maximum error is at most half its Zygmund
seminorm times the length of the interval, by the reflection
argument in the proof of Proposition~\ref{qs:integrate}. We recover
Lemma~\ref{qs:affine} on the whole interval.
\end{proof}

\section{Returning to the original interval}

\begin{proof}[Proof of Theorem~\ref{th:qs}]
Complete the common combinatorics by any admissible past.\index[subject]{main theorems!H, quasisymmetric conjugacy}
By Corollary~\ref{end:reference} the two diffeomorphic parts at depth $n$
are exponentially close in $C^3$ to the same level of that tower.
For all sufficiently large $n$, Proposition~\ref{qs:chart} applies
there and Theorem~\ref{th:univ} gives \eqref{qs:rate}. This
argument uses only repulsion at deep levels, guaranteed by
Theorem~\ref{real:compact}. In particular $\qsconst(H_n)-1=O_{f,g}(\rho_3^n)$.

Now assume repulsion at every periodic orbit of the original maps.
By Proposition~\ref{sc:order} we have the unique increasing
odd conjugacy $H$. It carries each maximal restrictive interval
to its counterpart by preservation of order and of the return
relations. Write $a_n(f)$ and $a_n(g)$ for their signed endpoints
in the original coordinates. The normalized conjugacy is
\[
                 H_n(x)=\frac{H(a_n(f)x)}{a_n(g)} .
\]
Thus $H$ is quasisymmetric on some interval $[-r,r]$ about zero.

To extend the estimate, start with an equally spaced triple whose
span is an interval $U$. Stop at the first $m$ for which
$|f^m(U)|\ge r/2$ or $f^m(U)\subset[-r,r]$. Every earlier interval
avoids $(-r/2,r/2)$, and its image under $H$ avoids
$(-H(r/2),H(r/2))$. Expansion as in \eqref{qs:expansion} gives a finite
stopping time. Applied to each suffix of the two orbit segments,
it bounds the sums of the lengths of the earlier intervals in both
systems by geometric series. Summing the oscillations of
$\log|f'|$ and $\log|g'|$ there gives bounded distortion of $f^m$
on $U$ and of $g^m$ on $H(U)$, independently of the triple.

The two subintervals at the stopping time have comparable lengths
by distortion for $f^m$. If their union has length at least $r/2$,
each length has a fixed positive lower bound, so the same holds
for their images by $H$ by compactness. Otherwise use the central
quasisymmetry. For a bounded length ratio it applies by subdividing
the longer side into intervals of the shorter length and a remainder.
The remainder is bounded using the last full interval and a piece
of equal length inside it. Finally distortion for $g^m$ transports
the comparison back to the original image intervals, even if the
two sides have exchanged order.
\end{proof}

\begin{remark}[What the itinerary misses]\label{qs:neutral}
Without repulsion the conclusion on $I$ can fail even for smooth
diffeomorphic parts. In Proposition~\ref{sc:neutral} take
the pure map and its modification equal to $x-(1-x)^2$ near $1$.
The two agree on a common invariant central interval containing the
critical orbit. They are conjugate by extending the identity outwards
along the increasing branches and reflecting oddly. Yet the pure
map has a repelling endpoint and the modification a neutral one.
\end{remark}
\begin{proof}[Proof of the obstruction]
Follow an inverse orbit near $1$ for the pure map. Its distances
from $1$ are at most $C\theta_0^k$ for some $0<\theta_0<1$, by
local contraction. For the modified map the corresponding distances
$y_k$ satisfy
\[
 y_k=y_{k+1}+y_{k+1}^2,\qquad
 \frac1{y_{k+1}}-\frac1{y_k}=\frac1{1+y_{k+1}},
\]
so $y_k$ is comparable to $1/k$ for large $k$. An increasing
quasisymmetry of constant $\qsconst$ sends each terminal half interval
to an interval of length at most $\qsconst/(1+\qsconst)$ times the parent image
length. Iteration gives a positive H\"older exponent at $1$,
incompatible with these two rates.
\end{proof}

\chapter{Smoothness of the conjugacy on the postcritical set}\label{ch:post}
\chaptermark{The postcritical set}
\stab{
\isym{P m}{\mathcal P_m}\isym{H m}{H_m}\isymdef{gamma i u}{\gamma_i^u}\isymdef{V u i j}{V^u_{i,j}}\isymdef{Psi i j u}{\Psi_{i,j}^u}%
$\mathcal P_m,\ H_m$&The closure of the critical orbit of $R^m f$ and the increasing conjugacy from $R^m f$ to $R^m g$.\\
$\gamma_i^u,\ V^u_{i,j}$&The signed scale for one renormalization of $R^i u$ and the full interval of this cycle at time $j$, for $u=f,g$.\\
$\Psi_{i,j}^u$&The chart of that interval obtained by completing the return.\\
}
\index[subject]{postcritical set}\index[subject]{conjugacy!smoothness on the postcritical set}%
We prove Theorem~\ref{th:post} for $f=\phi\circ Q$ and $g=p\circ Q$,
where $Q=Q_\ell$. Both maps are infinitely renormalizable with the
same combinatorics, bounded by $B$, and all their periodic orbits
repel. We retain the normalization and regularity of Theorem~\ref{th:qs}.

At zero the estimate \eqref{qs:rate} and the signed scales suggest a
candidate for the derivative. At other postcritical points the nested
intervals can all be lateral. We compare the secant slopes of the
regular inverse branches from the central intervals to the lateral
ones, even when one endpoint approaches the other through a gap
in $\mathcal P_m$.

\section{The coordinates of one renormalization}

Let $r_i$ be the common period of the next renormalization at level $i$.
For $u=f,g$ let $\gamma_i^u=a_{i+1}(u)/a_i(u)$ be the signed
scale of that step. Denote the full intervals of this one cycle of
$R^i u$ by $V_{i,j}^u$, in time order $0\le j<r_i$. We map $I$ diffeomorphically onto these intervals by setting
\[
 \Psi_{i,0}^u(z)=\gamma_i^u z,\qquad
 \Psi_{i,j}^u(z)=
 \left((R^i u)^{r_i-j}\big|_{V_{i,j}^u}\right)^{-1}
                  (\gamma_i^u z)\quad(1\le j<r_i).
\]
For a lateral child we complete the return along the regular branches.
This choice avoids taking a root at the critical value. Conjugacy of
the marked renormalizations gives the exact identity
\begin{equation}\label{qs:postchart}
 H_i\circ\Psi_{i,j}^f=\Psi_{i,j}^g\circ H_{i+1}.
\end{equation}
For $j=0$ this is the definition of $H_{i+1}$. For $j>0$ apply the
two lateral compositions to the corresponding points and use the
central identity, then invert on the prescribed side.

\begin{lemma}[The charts and their comparison]\label{qs:postcontrol}
\lean{mapping/Universality/ConjugacyOnClosure,mapping/Universality/BlockComparison,mapping/Universality/ChartRegularity,mapping/Universality/ChartComparison,mapping/Universality/ChartSecants}
The charts have uniformly bounded $C^2$ norms and their absolute
derivatives are bounded away from zero. For every $i,j$,
\[
 \sup_I|H_i-\id|+\|\Psi_{i,j}^f-\Psi_{i,j}^g\|_{C^1(I)}
                      \le C\rho_3^i .
\]
\end{lemma}
\begin{proof}
If $z$ is the midpoint of an interval in $I$, then $H_i(z)$ differs
from the midpoint of its image by at most
$(\qsconst(H_i)-1)/(\qsconst(H_i)+1)$, since the image has length at most two.
Take one endpoint to be the nearer endpoint of $I$, which is fixed.
The other endpoint contributes at most half of $\sup_I|H_i-\id|$.
Taking suprema and using \eqref{qs:rate} proves the first bound.

For the charts use the common tower supplied by
Corollary~\ref{end:reference}. Its one-step marks persist in
uniform neighborhoods by Lemma~\ref{lin:marks}. The derivative
of the periodic equation in the marked endpoint stays bounded away
from zero. Thus the difference of the two signed scales is at most
$C\norm{\phi_i(f)-\phi_i(g)}_2$. Along the at most $B-1$ regular
inverse steps the absolute derivatives of the forward branches have
a common positive lower bound and the second derivatives are bounded.
At each step the mean value theorem controls the difference of inverse
values. Taking reciprocals of the derivatives at these values gives
the same bound for the first derivatives, with a fixed additional
factor. These bounds and the $C^2$ bounds for inverses follow on a
finite cover of the compact tower family. Theorem~\ref{th:univ} gives the rate,
and enlarging the constants covers the finitely many initial levels.
\end{proof}

\section{Points in the same intervals of the cycles}

For $m\le n$ and a list of labels $j_m,\ldots,j_{n-1}$ let
\[
 U^u_{m:n}=\Psi^u_{m,j_m}\circ\cdots\circ\Psi^u_{n-1,j_{n-1}}(I),
 \qquad U^u_{n:n}=I .
\]
By Lemma~\ref{real:nesting} these are exactly the full intervals at
relative depth $n-m$ for $R^m u$. Indeed, in the central parent the
next cycle is affinely rescaled. In a lateral parent the same cycle
is pulled back by completion of the return, with the cyclic change
of time labels described in that lemma. Iterating gives the displayed
composition, with matching labels for $f$ and $g$.

Let $\kappa\in(0,1/2)$ be the common real bound of Cruz and Smania\ia{Cruz, J.}\ia{Smania, D.}
in Theorem~\ref{real:bounds}. Every sufficiently deep child has relative length between
$\kappa$ and $1-\kappa$, and both end gaps in its parent have relative
length at least $\kappa$. The end gaps are positive because the parent
endpoints never enter the next central interval. This holds also
for lateral parents by completion of the return. Relative lengths
for $R^m u$ are those inside the original central interval at depth
$m$, by affine rescaling. Absorbing the finitely many early levels
gives a constant $c_*>0$ such that
\begin{equation}\label{qs:postdiam}
 c_*\kappa^{n-m}\le |U^u_{m:n}|\le C(1-\kappa)^{n-m}.
\end{equation}
End gaps always have relative length at least $c_*$, after reducing it.

Fix $x=x_m\in\mathcal P_m$. Its orbit address specifies a unique
nested list of intervals. In fact the orbit of zero lies in the
union of the children at each depth, and so does its closure.
Every such point is inside its parent by the end gaps at the next
depth, even when two parents touch. Write $x_{i+1}$ for the inverse
image of $x_i$ under the selected chart $\Psi^f_{i,j_i}$.
Then $x_{i+1}\in\mathcal P_{i+1}$. For an orbit point
in a lateral child, completing the return brings it to an iterate
at a multiple of $r_i$, and dividing by $\gamma_i^f$ gives an
orbit point of the next map. For the central child only the division
is needed. Pass to the closure to get the assertion.

For $y=y_m\ne x$ in $I$ take the largest $n\ge m$ with
$y\in U^f_{m:n}$ along this list. It exists by \eqref{qs:postdiam}.
Use the same inverse charts to define $y_i$ through level $n$.
Then $y_n$ is outside the child containing $x_n$. Since $x_n$
lies in a grandchild, the end gap inside that child separates it
from $y_n$. The identical argument in the original coordinates,
inside $U^f_{m:n+1}$, gives
\begin{equation}\label{qs:postsep}
 |x_n-y_n|\ge c,\qquad |x-y|\ge c\,\kappa^{n-m}
\end{equation}
for a common $c>0$. By \eqref{qs:postchart}, $H_i(x_i),H_i(y_i)$ follow
the matching labels for $g$.

\section{Two estimates for the same secant}\index[subject]{postcritical set!secant estimates}

For a regular chart $T$ define the logarithm of its absolute secant
slope by
\[
 \mathcal L(T;z,w)=\log\left|\frac{T(w)-T(z)}{w-z}\right|,
 \qquad \mathcal L(T;z,z)=\log|T'(z)|.
\]
Using the label $j_i$ selected by $x$, let
\[
 \Delta_i(z,w)=
 \mathcal L(\Psi^g_{i,j_i};H_{i+1}(z),H_{i+1}(w))
       -\mathcal L(\Psi^f_{i,j_i};z,w).
\]
On the diagonal we differentiate only the regular charts.

\begin{lemma}[Two bounds for a logarithmic secant]\label{qs:posttwo}
\lean{mapping/Universality/ConjugacyOnClosure,mapping/Universality/IncrementBounds,mapping/Universality/SecantControl,mapping/Universality/AddressLog,mapping/Universality/ChartSecants}
For every $z,w\in I$ we have $|\Delta_i(z,w)|\le C\rho_3^i$.
Along the two addresses above, for $m\le i<n$,
\[
 |\Delta_i(x_{i+1},y_{i+1})-\Delta_i(x_{i+1},x_{i+1})|
     \le C\min\{\rho_3^i,(1-\kappa)^{n-i-1}\}.
\]
\end{lemma}
\begin{proof}
The absolute secant slope is the integral of $|T'|$ along the
affine parametrization of the segment, also when the segment is
a point. By Lemma~\ref{qs:postcontrol} its logarithm is uniformly
Lipschitz in the two arguments and in the $C^1$ norm of the chart.
This gives the first bound even on arbitrarily short chords.
For the second, each of the two chords at level $i+1$ is contained
in its own $U^u_{i+1:n}$. Moving one endpoint to the other therefore
costs at most $C(1-\kappa)^{n-i-1}$ by \eqref{qs:postdiam}. We can also
bound the difference by twice the first bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:post}]
Define the candidate logarithmic derivative by the convergent sum\index[subject]{main theorems!I, postcritical regularity}
\[
 \mathcal D_m(x)=\sum_{i=m}^{\infty} \Delta_i(x_{i+1},x_{i+1}),
 \qquad |\mathcal D_m(x)|\le C\rho_3^m.
\]
For one renormalization take differences in \eqref{qs:postchart} at $x_{i+1}$
and $y_{i+1}$ and divide by $y_i-x_i$. Taking logarithms gives
\[
 \log\frac{H_i(y_i)-H_i(x_i)}{y_i-x_i}
 =\log\frac{H_{i+1}(y_{i+1})-H_{i+1}(x_{i+1})}{y_{i+1}-x_{i+1}}
      +\Delta_i(x_{i+1},y_{i+1}).
\]
The two charts have the same orientation, so this holds even on
decreasing branches. Thus the log slope from $x$ to $y$ for $H_m$ equals
\[
 \log\frac{H_n(y_n)-H_n(x_n)}{y_n-x_n}
          +\sum_{i=m}^{n-1} \Delta_i(x_{i+1},y_{i+1}).
\]
The first term is $O(\rho_3^n)$ by \eqref{qs:postsep} and
Lemma~\ref{qs:postcontrol}. For the finitely many small $n$, use
compactness of the separated pairs and strict monotonicity of $H_n$.
The omitted tail of $\mathcal D_m(x)$ has the same bound. Set
$\vartheta=\sqrt{\max\{1-\kappa,\rho_3\}}$. By Lemma~\ref{qs:posttwo} the
remaining error is at most
\[
 C\sum_{i=m}^{n-1}\min\{\rho_3^i,(1-\kappa)^{n-i-1}\}\le C'\vartheta^n.
\]
Indeed sum the second bound for $i<n/2$ and the first for $i\ge n/2$.
With $\zeta=\log\vartheta/\log\kappa\in(0,1)$, \eqref{qs:postsep} gives
$\vartheta^n\le C\vartheta^m|x-y|^\zeta$. Letting $y$ tend to $x$ proves
$H_m'(x)=\exp(\mathcal D_m(x))$ and both estimates.

If $y\in\mathcal P_m$ as well, apply \eqref{qs:postsec} at both ends
of the same chord. The log derivatives differ by at most
$2C\vartheta^m|x-y|^\zeta$. Exponentiation on a bounded interval gives
the corresponding estimate for the derivatives. For any $y\ne x$
in $I$, the logarithmic secant is uniformly bounded by
\eqref{qs:postrate} and \eqref{qs:postsec}. Exponentiate
\eqref{qs:postsec} on this bounded interval and multiply the
resulting bound by $|x-y|$. This gives the Taylor remainder
$C'\vartheta^m|x-y|^{1+\zeta}$ even when $y$ lies in a gap.
\end{proof}

\begin{remark}[The critical point and its value]
The charts at zero are central. We obtain
\[
 H'(0)=\prod_{i\ge0}\frac{\gamma_i^g}{\gamma_i^f}
       =\lim_{n\to\infty}\frac{a_n(g)}{a_n(f)},\qquad
 H'(f(0))=\frac{p'(0)}{\phi'(0)}\,H'(0)^\ell .
\]
For the formula at $f(0)$, divide
$H(f(x))-H(f(0))=p(|H(x)|^\ell)-p(0)$ by
$\phi(|x|^\ell)-\phi(0)$ and pass to the limit. The argument above
gives the derivative even from the other side of the critical value.
No differentiability on an open neighborhood of the postcritical
set is asserted.
\end{remark}

\chapter{Parameter universality for the period-doubling cascade}\label{ch:cascade}
\chaptermark{Parameter universality}
\stab{
\isym{f t}{f_t}\isym{phi t}{\phi_t}\isym{Q}{Q}\isym{t}{t_*}\isym{phi}{\phi_*}\isym{T}{T}\isym{s n}{s_n}\isym{t n}{t_n}%
$f_t,\ \phi_t,\ Q$&The maps of Theorem~\ref{th:cascade}, their diffeomorphic parts and the folding map $Q=Q_\ell$.\\
$t_*,\ \phi_*,\ T$&The crossing parameter, the fixed point of $\markop$ and its linearization there.\\
$s_n,\ t_n$&The superattracting parameter of least period $2^n$ and the subsequent doubling of that cycle.\\
}
\index[subject]{period-doubling cascade}\index[subject]{Feigenbaum ratio}\index[subject]{universality!in parameter space}%
In this chapter we prove the universality of the Feigenbaum ratio
in parameter space. We first fix the parameters at which it is
measured. A cycle of least period $2^n$ in the period-doubling cascade loses stability
at multiplier $-1$. Its second return then has multiplier $+1$.
Other windows can have the same least period. We will locate the
period-doubling cascade on one side of a transverse crossing, follow its
attractor all the way from one doubling to the next, and account
for the ambiguity on the other side. In Section~\ref{pu:puresection}
we verify transversality for the pure powers.

We work under the hypotheses of Theorem~\ref{th:cascade}. For
the renormalization operator $R$ of period two we use $\markop$ on
diffeomorphic parts as in Section~\ref{sec:paramgoals}. The order is fixed
throughout and may be any $\ell\ge2$ covered by Theorem~\ref{an:goal}.
The phase maps are $C^2$ at zero. In the regular part of a marked
renormalization every power after the first fold is evaluated off zero.
The third derivatives at a doubling are taken along a periodic
orbit disjoint from the critical point.

The distinction between adjacent windows can be made using the
whole open interval between doublings. We call a map \dfn[hyperbolic map]{hyperbolic} here if its critical orbit is attracted to an attracting cycle
and the map is uniformly expanding outside the attracting basins.

\begin{theorem}[Between consecutive doublings]\label{pu:hyperbolic}
\lean{mapping/Universality/CascadeGaps,mapping/Universality/UniformBasinExpansion,mapping/Universality/BasinExpansion,mapping/Universality/AttractingBasin,mapping/Universality/ExteriorExpansionReal}
Under the hypotheses of Theorem~\ref{th:cascade}, for all sufficiently\index[subject]{hyperbolic map!between consecutive doublings}
large $n$ the open interval with endpoints $t_n$ and $t_{n+1}$ is
a whole component of hyperbolic parameters in the family. At every
parameter in it there is a unique attracting cycle, of least period
$2^{n+1}$. Its basin contains zero and the map is uniformly expanding
on the complement of this basin. The unique superattracting
parameter in the interval is $s_{n+1}$.
\end{theorem}

\begin{bookfigure}
\begin{tikzpicture}[x=1cm,y=1cm]
 \fill[haze] (1.75,.04) rectangle (8.15,.72);
 \draw[primary] (1.75,.42)--(4.15,.42);
 \draw[second] (4.15,.42)--(8.15,.42);
 \draw[axisline,->] (-.25,0)--(13.7,0);
 \foreach \x/\lab in {0/t_*,1.75/t_{n+1},4.15/s_{n+1},8.15/t_n,12.35/s_n}{
   \draw[axisline] (\x,-.09)--(\x,.11);
   \node[below] at (\x,-.12){$\lab$};}
 \node[dot] at (1.75,.42){};
 \node[hot] at (4.15,.42){};
 \node[dot] at (8.15,.42){};
 \node[txt] at (2.95,1.07){$(-1,0)$};
 \node[txt] at (6.15,1.07){$(0,1)$};
 \node[txt] at (10.50,.84){\strut toward the crossing};
 \draw[move] (12.35,.42)--(8.8,.42);
 \node[txt,anchor=west] at (13.68,0){$u$};
\end{tikzpicture}
\caption[Between adjacent doublings]{The ordering in a coordinate
$u$ increasing away from the crossing. The labels above the shaded
interval give the ranges of the multiplier of the attracting
cycle of least period $2^{n+1}$. It passes through zero at
$s_{n+1}$. The distances are schematic.}\label{fig:cascade}
\end{bookfigure}

\section{The orientation of the unstable direction}\index[subject]{unstable direction!orientation}

The constant two-sided doubling word determines a single tower by
Theorem~\ref{th:unique}. Its shift has the same word, so its diffeomorphic part
$\phi_*$ is fixed. We write $T$ for the operator on variations of the diffeomorphic part
in the finite derivative formulas \eqref{lin:return} and \eqref{lin:endpoint} at this point.
By Theorem~\ref{lin:dynamics} and Theorem~\ref{rk:one}
there is a common unstable line in all the spaces $\Bsp^s$, $s\ge2$,
with invariant projection $U$. The complementary space contracts
exponentially. The vector
\[
            V_*(x)=(1-x)\phi_*'(x)
\]
has nonzero projection $e=UV_*$. We fix this normalization and
define the scalar unstable coordinate $\chi(v)$ by $Uv=\chi(v)e$.
We need the
sign of the eigenvalue and a sign along the entire interval $J$.

For a diffeomorphic part $P$ and a variation $W$ define its slope by
$\slope_P W=-(W/P')'$. A strictly positive slope raises the critical
value, since $W(1)=0$.

\begin{lemma}[A positive direction at the fixed tower]\label{pu:positive}
\lean{mapping/Universality/DoublingBase,mapping/Universality/DoublingLine,mapping/Universality/PositiveDirection,mapping/Universality/CommonEigenvalue,mapping/Universality/FiniteTests}
We have $Te=\delta e$ with $\delta\ge2$, $e(0)>0$ and
$\min_J\slope_{\phi_*}e>0$.
\end{lemma}
\begin{proof}
We can read the sign directly from either estimate in
\eqref{sl:eval}. Write $\delta$ for the real eigenvalue on the
unstable line. For any continuous linear functional $L$ on
$\Bsp^2$ we have
\[
 L(T^i V_*)=\delta^i L(e)+L(T^i(V_*-e)).
\]
The last term tends to zero. Since $V_*$ has slope one,
Corollary~\ref{sl:expand} gives
$(T^i V_*)(0)\ge \exp(-2(\ell-1))2^i$. Taking $L$ to be
evaluation at zero, we see that $\delta^i e(0)$ is positive for
all sufficiently large $i$. Consecutive indices give $\delta>0$,
then $e(0)>0$. Dividing by $2^i$ rules out $\delta<2$.

Now fix any $x\in J$, including either endpoint, and take
$L(W)=\slope_{\phi_*}W(x)$. The same corollary gives
$L(T^i V_*)\ge 2^i$. If $L(e)\le0$, the right hand side of the
displayed identity would be bounded above. Thus the slope of
$e$ is positive at every point. Continuity gives the minimum.
\end{proof}

\section{Rescaling a transverse curve}

Write $P_i(t)=\markop^i\phi_t$ on the finite continuation of the
first $i$ doublings, and $p_i=P_i(t_*)$. We will use the rate
$\norm{p_i-\phi_*}_4\le C\rho^i$, $0<\rho<1$, from
Theorem~\ref{th:univ}. At fixed finite depth the maps $P_i$
are continuous into $C^4$, once differentiable into $C^3$ and twice
into $C^2$, with continuous derivatives in these respective spaces.
This follows by differentiating the periodic endpoint equation
and the finite compositions in Chapter~\ref{ch:nonlinear}. All
power evaluations after the initial fold stay off zero.

The difficulty with the usual rescaling argument is that a small
change of an evaluation point need not be small on the unit ball
of the highest derivative. We give the estimates in the norms in
which we use them.

\begin{lemma}[A fixed block]\label{pu:block}
\lean{mapping/Universality/MaximumBlock,mapping/Universality/NormalizedBlock,mapping/Universality/FixedNeighborhood,mapping/Universality/FixedBlock,mapping/Universality/LongDoublings,mapping/Universality/ListInclusion,mapping/Universality/AcceptedLists,mapping/Universality/DoublingTrace}
For every sufficiently large fixed $h$ there is a $C^4$ ball about
$\phi_*$ in the space of normalized diffeomorphic parts on which the next $h$
doublings persist. Write
$L_P=D\markop^h_P$ for their finite linearization at $P$.
For a common constant $K$ on this ball,
\begin{align}
 \norm{\markop^h P-\phi_*}_4
    &\le \tfrac12\norm{P-\phi_*}_4+K\norm{P-\phi_*}_3,\label{pu:top}\\
 \norm{L_P W}_3&\le\tfrac12\norm W_3+K\norm W_2,\label{pu:middle}\\
 \norm{L_P Z}_2&\le\delta^{3h/2}\norm Z_2 .\label{pu:bottom}
\end{align}
The last constant also bounds the Lipschitz constant of $\markop^h$
in $C^2$ on this ball. For two diffeomorphic parts in the ball we have
\begin{equation}\label{pu:two}
 \norm{(L_{\widetilde P}-L_P)W}_2
     \le K\norm{\widetilde P-P}_3\norm W_3 .
\end{equation}
For one step, with a possibly larger $K$,
\begin{equation}\label{pu:one}
 \norm{(D\markop_P-T)W}_2\le K\norm{P-\phi_*}_3\norm W_3 .
\end{equation}
\end{lemma}
\begin{proof}
Use Proposition~\ref{lin:smooth} in orders four and three
with highest derivative coefficient below $1/4$. Apply the
centered estimate of Lemma~\ref{pl:block} at order four
and the linearized estimate of Lemma~\ref{sc:finite} at
the same order with error below $1/4$. This gives
\eqref{pu:top} and \eqref{pu:middle}. Apply the latter lemma at order
three to bound $\norm{L_P-T^h}_{2\to2}$ by one. These choices work
for all sufficiently large $h$ after shrinking the ball. Since
$\norm{T^h}_{2\to2}\le K_0\delta^h$ with $K_0$ independent of $h$,
we get \eqref{pu:bottom}. Integrate on segments for the Lipschitz bound.
Apply \eqref{sc:change} in order four to the block to obtain
\eqref{pu:two}, then to a single renormalization with one input fixed
at $\phi_*$ to obtain \eqref{pu:one}.

Let us also spell out what \eqref{pu:two} gives along a curve of
the regularity above. Put $W=\dot P$ and $Z=\ddot P$. In the
difference quotient of $L_P W$, the term with the difference of
the velocities tends to $L_P Z$. Here we use the uniform bound
\eqref{pu:bottom} and strong continuity on each fixed $C^2$ vector,
which follows from the finite formulas. The remaining term is the
difference of the operators applied to the old velocity. Thus
\[
 \norm{\partial_t^2(\markop^h P)-L_P Z}_2\le K\norm W_3^2 .
\]
We can keep the finite difference throughout the argument.
\end{proof}

\begin{lemma}[The transverse coefficient]\label{pu:normal}
\lean{mapping/Universality/BaseVelocities,mapping/Universality/ScaledTransport,mapping/Universality/StableCoordinate,mapping/Universality/TwoRecurrences,mapping/Universality/GeometricEnvelope,mapping/Universality/DoublingTrace,mapping/Universality/SmoothClasses}
There are a nonzero real number $a$ and $0<\beta<1$ such that
\[
       \delta^{-i}\dot P_i(t_*)=a e+O_{C^2}(\beta^i),\qquad
       \sup_i\delta^{-i}\norm{\dot P_i(t_*)}_3<\infty .
\]
\end{lemma}
\begin{proof}
Start at a late level $N$ with arbitrary $v_N\in\Bsp^3$ and iterate
$v_{i+1}=D\markop_{p_i}v_i$. Put $\widehat v_i=\delta^{N-i}v_i$.
From \eqref{pu:one},
\[
 \widehat v_{i+1}=(T/\delta)\widehat v_i+E_i,\qquad
                       \norm{E_i}_2\le C\rho^i\norm{\widehat v_i}_3 .
\]
Let $M_r$ be the maximum of $\norm{\widehat v_i}_r$ on a finite interval
$N\le i\le l$. Iterating \eqref{pu:middle} on each residue class
and using the bounded first $h$ steps gives
$M_3\le C(\norm{v_N}_3+M_2)$. Since $T/\delta$ is power bounded
on $\Bsp^2$, the displayed recursion gives
$M_2\le C\norm{v_N}_3+C\rho^N M_3$. Take $N$ large and absorb.
All constants are independent of $l,N$.

Consequently $\chi(\widehat v_i)$ tends exponentially to a linear functional
$\chi_N(v_N)$ with $|\chi_N(v_N)-\chi(v_N)|\le C\rho^N\norm{v_N}_3$.
The stable component tends exponentially to zero by convolution of
two geometric sequences. In particular $\chi_N(e)\ne0$ for large $N$.
At $p_N$ use the local stable set at $\phi_*$ in order four. Its normal
on $\Bsp^3$ has kernel exactly the vectors with bounded $C^1$
future by Lemma~\ref{sc:one}. All those vectors have
$\chi_N(v_N)=0$ by the convergence just proved. Both kernels have
codimension one and therefore coincide. By transversality and
the pullback of the graph in Lemma~\ref{sc:pull},
$\dot P_N(t_*)$ is outside this kernel. Taking
$a=\delta^{-N}\chi_N(\dot P_N(t_*))$ proves the lemma.
\end{proof}

\begin{proof}[A second proof that the coefficient is nonzero]
We can also apply the tangent test of
Theorem~\ref{th:smoothclass} at the original diffeomorphic part. Put
$v_i=\dot P_i(t_*)$ and suppose $a=0$. We know that
$\norm{v_i}_3=O(\delta^i)$. Let us see what we gain if
$\norm{v_i}_3=O(b^i)$ for some $1\le b\le\delta$.

By \eqref{pu:one}, $v_{i+1}-Tv_i=O_{C^2}((\rho b)^i)$.
Since $\delta^{-i}\chi(v_i)$ tends to zero, summing its
successive differences from $i$ to infinity gives
\[
  |\chi(v_i)|\le C\sum_{k=i}^\infty
      \delta^{i-k-1}(\rho b)^k=O((\rho b)^i).
\]
Write $b'=\max(1,\rho b)$. On the stable space sum from a
fixed initial level up to $i$, using the exponential contraction
of $T$ there. This gives $\norm{v_i}_2=O((b')^i)$.
Applying \eqref{pu:middle} along each residue class gives the
same bound in order three, since $1/2<(b')^h$.
Thus we may replace $b$ by $b'$. Finitely many repetitions
give bounded velocities, which by Theorem~\ref{th:smoothclass}
would put $\dot\phi_{t_*}$ in the tangent hyperplane.
\end{proof}

\begin{proposition}[The rescaled curve]\label{pu:curve}
\lean{mapping/Universality/UniversalGerm,mapping/Universality/LimitCurve,mapping/Universality/CompareZooms,mapping/Universality/ZoomEstimates,mapping/Universality/ParameterZoom,mapping/Universality/TransverseFamily,mapping/Universality/RapidInterpolation,mapping/Universality/InterpolateJets,mapping/Universality/RemovingBlocks,mapping/Universality/UniformArcs,mapping/Universality/TailCurve,mapping/Universality/MovingBlock,mapping/Universality/CurveAt}
For some $r>0$ the diffeomorphic parts\index[subject]{period-doubling cascade!rescaling a transverse curve}
\[
           G_n(z)=P_n\left(t_*+\frac{z}{a\delta^n}\right),
                           \qquad |z|\le r ,
\]
are defined for all sufficiently large $n$. They converge exponentially
to a curve $G$ uniformly in $C^3(J)$ and with one parameter derivative
in $C^2(J)$. We have $G(0)=\phi_*$ and $G'(0)=e$, where here the
prime denotes the derivative in $z$. With the normalization above
the germ of $G$ is independent of the family.
\end{proposition}

\begin{proof}
We first work on $|t-t_*|\le r_1\delta^{-i}$ with $r_1$ small.
Choose a closed ball of radius $\eps$ strictly inside the ball of
Lemma~\ref{pu:block}. Increase $N$ to put the base tail well inside it.
On the interval at level $i$, write $\operatorname{Lip}_2(\dot P_i)$
for the Lipschitz constant of the velocity with values in $C^2(J)$.
We claim that for $i\ge N$ on these intervals
\begin{equation}\label{pu:uniform}
 \begin{aligned}
 \norm{P_i-\phi_*}_4&\le\eps,&
 \delta^{-i}\norm{\dot P_i}_2&\le L_2,\\
 \delta^{-i}\norm{\dot P_i}_3&\le L_3,&
 \delta^{-2i}\operatorname{Lip}_2(\dot P_i)&\le D_2 .
 \end{aligned}
\end{equation}
Take $L_2$ greater than twice the base supremum in order two in
Lemma~\ref{pu:normal}. Choose $L_3$ larger than the base supremum
in order three and so large that
$\delta^{-h}(L_3/2+KL_2)<L_3$. At the first $h$ levels starting
at $N$ the velocity is locally Lipschitz in order two by the
finite formulas. Take $D_2$ larger than the corresponding scaled
bounds and so large that
$\delta^{-h/2}D_2+K\delta^{-2h}L_3^2<D_2$.
The first $h$ levels now satisfy \eqref{pu:uniform} after we
decrease $r_1$.

For the induction from $i-h$ to $i$ the finite continuation exists
on the smaller interval. Equation \eqref{pu:top} bounds the first
quantity by
\[
 \eps/2+K\big(\norm{p_{i-h}-\phi_*}_3+L_3r_1\big).
\]
Choose $N$ initially so the base term times $K$ is below $\eps/4$,
then $r_1$ so the other term costs less than $\eps/4$.
Equation \eqref{pu:middle} gives the bound $L_3$. For two parameters,
apply the operator at the first input to the difference of the
velocities. By \eqref{pu:bottom} its contribution to the scaled
Lipschitz constant is at most $\delta^{-h/2}D_2$. The difference of
the operators on the second velocity costs at most
$K\delta^{-2h}L_3^2$ by \eqref{pu:two}. This gives $D_2$, hence also
$\delta^{-2i}\norm{\ddot P_i}_2\le D_2$ wherever the second derivative
exists. Comparing with the base velocity gives the bound
$L_2/2+D_2r_1$ in scaled units. A last reduction of $r_1$ closes
the induction. We use a single continuation of the period two
renormalization near $\phi_*$, so the marks agree on overlapping intervals.

Take $0<r<|a|r_1$. Taylor's formula, \eqref{pu:uniform} and
Lemma~\ref{pu:normal} give, uniformly in this interval,
\begin{equation}\label{pu:first}
 G_n(z)=\phi_*+ze+O_{C^2}(\beta_1^n+z^2)
\end{equation}
for $\max(\rho,\beta)\le\beta_1<1$. To compare $G_{n+1}$ and $G_n$,
choose an integer $p$ with $\delta^{3h/2}\beta_1^p\le1/2$. For
each block of $h$ renormalizations that we remove, we leave at least $p$
renormalizations after level $N$. More precisely, put
$j=\lfloor(n-N)/(h+p)\rfloor$ and $k=hj$.
Remove the last $k$ renormalizations from both curves. Their inputs are
$G_{n+1-k}(z/\delta^k)$ and $G_{n-k}(z/\delta^k)$. Along both lists
the block inputs stay in the ball by \eqref{pu:uniform}. Thus
\[
 \sup_{|z|\le r}\norm{G_{n+1}(z)-G_n(z)}_2
      \le C\delta^{3k/2}\big(\beta_1^{n-k}+\delta^{-2k}\big).
\]
Since $n-k\ge N+pj$ and $\delta^h\ge4$, the two terms are bounded
by $C2^{-j}$. We can sum in $n$. For two families use the larger
starting depth, the slower of their two rates and the smaller
radius. Comparing the two curves at the same depth, each with
its own $a$, gives the same bound. This proves equality of the germs.

The uniform fourth derivative bound gives exponential convergence
in $C^3$ by interpolation. In the parameter, the Lipschitz constants
of the rescaled velocities in $C^2$ are at most $D_2/|a|^2$ by
\eqref{pu:uniform}. A one-sided
difference quotient of step equal to the square root of the uniform
$C^2$ error bounds the difference of the first derivatives by a
constant times that square root. Apply this to successive curves
and sum. Lemma~\ref{pu:normal} identifies the derivative at zero.
\end{proof}

\section{Two marked parameters in one renormalization}

We next need a target which the limiting curve actually reaches.
Local hyperbolicity alone gives no such target. The estimates for a
finite list in Proposition~\ref{sl:finite} allow the last map to have an attractor.
This is precisely where we will test its multiplier.

Shrink $r$ so that $G$ and all sufficiently late $G_i$ have the
following properties on $[-r,r]$. They stay in a $C^3$
neighborhood of $\phi_*$ as in Chapter~\ref{ch:crossing}, with a
full inverse of positive Schwarzian, three strict tests, negative
Schwarzian of the phase map off zero and a repelling endpoint.
Their parameter velocities have slope at least $\eta>0$ everywhere
on $J$. The first assertion uses Theorem~\ref{tr:entry}
and openness in $C^3$. Although that chapter works in a $C^{12}$
ambient space, the extension of a perturbation to the left of zero
uses just its degree-three Taylor polynomial. All these strict
inequalities persist in $C^3$. The second assertion uses Lemma~\ref{pu:positive} and
Proposition~\ref{pu:curve}. We denote any of these curves of diffeomorphic parts by
$P(z)$ and use a dot for differentiation in $z$ in this section.
The phase map at the start of each curve, meaning $z=0$, has the
infinite doubling itinerary.

\begin{lemma}[Reaching the two ends]\label{pu:reach}
\lean{mapping/Universality/Targets,mapping/Universality/MarkedCurve,mapping/Universality/TerminalContinuation,mapping/Universality/EdgeContinuity,mapping/Universality/EdgeFormula,mapping/Universality/ClosedSlope,mapping/Universality/TerminalSlope,mapping/Universality/ComponentReturn,mapping/Universality/CurveEnds,mapping/Universality/CurveSections,mapping/Universality/PositiveZoom,mapping/Universality/PositiveCurve}
Continue $j$ doublings from zero with repelling marks and all
critical values through level $j$ in $(-1,0)$. For all sufficiently
large fixed $j$ the component containing zero has endpoints
$z_-<0<z_+$ in $(-r,r)$. If $P^{[j]}(z)=\markop^j P(z)$ and
$c(z)=P^{[j]}(z)(0)$, then
\[
 c(z_-)=-1,\qquad c(z_+)=0,\qquad
 c'(z)\ge \eta \exp(-2(\ell-1))2^j,\qquad
 \slope_{P^{[j]}}\dot P^{[j]}\ge\eta 2^j .
\]
At the ends the finite formulas and slope estimates are understood
by one-sided continuation. At the upper end the critical point
has least period $2^j$ in the starting map.
\end{lemma}
\begin{proof}
These are Lemmas~\ref{gr:growth} and~\ref{gr:reach} with the velocity
of the curve in place of the direction of a line. We specify why the
change is allowed. Along the finite continuation, exterior cycles
repel by Lemma~\ref{real:singer}, since the critical orbit returns
to the final central interval and the boundary cycle repels.
Thus Proposition~\ref{sl:finite} and
Lemma~\ref{sl:mass} apply at each parameter. The slope
lower bound doubles at each step and the derivative of the last
diffeomorphic part is at least $\exp(-2(\ell-1))$. Integration of the slope from
zero to one gives the claimed speed. The finite chain rule needs
only continuity of the diffeomorphic parts in $C^3$ and a parameter derivative
continuous in $C^2$. The scalar endpoint equations use only regular
evaluations.

Both ends are within $\exp(2(\ell-1))/(\eta 2^j)$ of zero. For fixed
$j$ the compactness argument of Lemma~\ref{gr:reach}
now applies verbatim. In particular the marked multipliers remain
uniformly above one, earlier critical values stay interior, and no
lateral branch collapses. A limiting list with interior last value
would continue past the end. At the last value zero all intermediate
critical images avoid zero. At either end the finite formulas
have regular one-sided limits because their endpoint roots are
simple. We make no continuation of inverse branches through the
contact at the lower end.
\end{proof}

For the limiting curve fix $j$ as in Lemma~\ref{pu:reach}. From now on
$z_-,z_+$ refer to that curve. Write $F_z=\Phi_z\circ Q$ for its
last phase map, with $\Phi_z=\markop^jG(z)$. For $z<z_+$ in this
component, let $-d$ be the unique negative fixed point of $F_z$.
Its absolute multiplier is $\mu=\ell d^{\ell-1}\Phi_z'(d^\ell)$.
Spatial primes on diffeomorphic parts are derivatives in their argument.

\begin{lemma}[The multiplier crosses once]\label{pu:flip}
\lean{mapping/Universality/FlipCriterion,mapping/Universality/UniqueCrossing,mapping/Universality/MultiplierSign,mapping/Universality/MultiplierMotion,mapping/Universality/DecreasingPoint,mapping/Universality/CurveEvaluation}
On $[0,z_+)$ the function $\mu$ is strictly decreasing. It takes
the value one at a unique $z_{\rm d}\in(0,z_+)$, with nonzero
derivative. The same conclusions hold for the corresponding
intervals of the approximating curves.
\end{lemma}
\begin{proof}
Put $b_z=d^\ell$, $\vartheta=\dot\Phi_z/\Phi_z'$ and
$w=-\vartheta'$. Differentiating $\Phi_z(d^\ell)=-d$ gives
$\dot d=-\Phi_z'(b_z)\vartheta(b_z)/(1+\mu)$. Hence
\begin{equation}\label{pu:mult}
 \partial_z\log\mu
 =-w(b_z)+\frac{\vartheta(b_z)}{1+\mu}
     \left(\frac{\Phi_z''(b_z)}{\Phi_z'(b_z)}
              -\frac{(\ell-1)\Phi_z'(b_z)}d\right).
\end{equation}
The quantity in parentheses is the logarithmic derivative of
$|(Q\circ\Phi_z)'|$ on the decreasing branch. It is nonpositive
by convexity of $Q\circ\Phi_z$ from
Proposition~\ref{sl:finite}. Since $\vartheta(1)=0$ and
$w\ge\eta 2^j$, we have $\vartheta(b_z)>0$ and
$\partial_z\log\mu\le-\eta 2^j$. At zero the cycle repels.
As $c$ increases to zero, $d$ tends to zero and the upper
derivative bound in that proposition gives $\mu\to0$.
\end{proof}

\begin{remark}[Why this is a doubling]\label{pu:nondeg}
The signed multiplier crosses $-1$. At the crossing the second
iterate has derivative one and second derivative zero. Its third
derivative is its Schwarzian there, equal to twice the strictly
negative Schwarzian of the first return at the fixed point.
In coordinates centered at the moving fixed point divide the
second iterate minus the identity by the spatial coordinate.
The constant term is $\mu^2-1$, the linear term vanishes at the
crossing, and the quadratic coefficient there is strictly negative.
The implicit function theorem in the parameter gives a curve with
a nondegenerate extremum. The two nonzero solutions on the side
$\mu>1$ are exchanged by the renormalization, since its only nearby fixed
point is the one at the origin. Thus the bifurcation is a
nondegenerate flip.
\end{remark}

\section{The side of the period-doubling cascade}

We need to distinguish two issues. A transverse intersection gives
a unique parameter near a prescribed crossing in rescaled units.
To get uniqueness on a whole side of $t_*$ we must also control
cycles between successive crossings.

\begin{lemma}[Passage back to the family]\label{pu:transfer}
\lean{mapping/Universality/TransferParameters,mapping/Universality/RootBox,mapping/Universality/ObservedRoot,mapping/Universality/CrossingMotion,mapping/Universality/TransferSpeeds,mapping/Universality/UniformRates,mapping/Universality/CompactContinuation,mapping/Universality/TrackingMarks,mapping/Universality/CommonChart}
Let $z_{{\rm d},i}$ and $z_{+,i}$ be the two positive parameters of
Lemmas~\ref{pu:flip} and~\ref{pu:reach} for the curve $G_i$ with the same
fixed $j$. For some $0<\theta<1$,
\[
 z_{{\rm d},i}=z_{\rm d}+O(\theta^i),\qquad
 z_{+,i}=z_++O(\theta^i).
\]
On each compact subinterval of $(z_-,z_+)$, the continued diffeomorphic parts
$\markop^jG_i$ converge exponentially to $\Phi_z$ in $C^2$, and
their parameter derivatives converge exponentially in $C^1$.
\end{lemma}
\begin{proof}
Join the compact interval to zero. The simple endpoint roots
and regular evaluations in Lemma~\ref{lin:marks} persist
along this arc, using a finite cover and uniqueness on overlaps.
By Proposition~\ref{pu:curve} and Lemma~\ref{sc:finite} at
order three we obtain the two estimates for the diffeomorphic parts. In the
derivative estimate, change the velocity first and then the
linearization applied to a bounded $C^2$ velocity.

At $z_{\rm d}$ the fixed point is simple and bounded away from
zero. The $C^2$ estimate gives the same exponential error for its
position and hence for its multiplier. Between $z_{\rm d}$ and
$z_{{\rm d},i}$ the absolute multiplier of the approximating
curve is therefore at least $1/2$ for large $i$. By
\eqref{pu:mult} it decreases at speed at least $\eta 2^{j-1}$.
This gives the first estimate.

At the upper end we can work directly with the critical orbit.
Put $H(z)=(G(z)\circ Q)^{2^j}(0)$ and define $H_i$ in the same
way using $G_i$. In the continued formula at $z_+$ we have
$H(z)=A(z)c(z)$, where $A$ is the product of the signed marks.
Since $A$ is continuous and nonzero there, $H'(z_+)=A(z_+)c'(z_+)
\ne0$. Choose $0<z_1<z_+<z_2<r$ so close that $H(z_1)$ and $H(z_2)$
have opposite signs and $|H(z)|\ge |H'(z_+)|\,|z-z_+|/2$ on
$[z_1,z_2]$. The number of iterates is fixed, so Proposition~\ref{pu:curve}
gives exponential convergence of $H_i$ to $H$ on this interval.
For large $i$ the marks persist up to $z_1$ and $H_i$ has a zero
before $z_2$. It cannot vanish in the open component, where the
last value is negative. Thus $z_{+,i}\in[z_1,z_2]$. Apply the lower
bound to $H(z_{+,i})$ and use $H_i(z_{+,i})=0$.
\end{proof}

We orient the parameter by $u(t)=a(t-t_*)$. For $i=n-j$ define
\begin{equation}\label{pu:targets}
 u(s_n)=\delta^{-i}z_{+,i},\qquad
 u(t_n)=\delta^{-i}z_{{\rm d},i}.
\end{equation}
Both sequences are positive in this coordinate and decrease
strictly to zero for large $n$ by Lemma~\ref{pu:transfer}. For
$0\le u(t)\le u(s_n)$ we have the marked renormalization $R^n f_t$,
including its limiting formula at $s_n$. We use $z=\delta^i u(t)$
on this interval. The first $i$ levels exist by the construction
of $G_i$, and the last $j$ by Lemma~\ref{pu:reach}.

\begin{lemma}[Where a nonrepelling cycle can lie]\label{pu:locate}
\lean{mapping/Universality/CascadeStages,mapping/Universality/ParameterScale,mapping/Universality/LocatedCycles,mapping/Universality/FamilyCapture,mapping/Universality/ExteriorEntry,mapping/Universality/CentralCapture,mapping/Universality/OrbitTransport,mapping/Universality/LeastOrbit,mapping/Universality/MarkedBoxes,mapping/Universality/ReturnBox}
For all sufficiently large $n$ in these intervals, every
nonrepelling cycle of $f_t$ meets the interior of the central
interval of level $n$. It corresponds to a cycle of $R^n f_t$
with the same multiplier and least period divided by $2^n$.
Conversely, any interior cycle of the renormalization lifts with unchanged
multiplier and least period multiplied by $2^n$.
\end{lemma}
\begin{proof}
First fix a large depth $N$. At $t_*$ the renormalization of depth $N$
is close enough to the tower for its phase map to have negative
Schwarzian off zero and a repelling fixed endpoint. Both properties
persist near $t_*$, and the central intervals of depth $N$ contain
a common open interval about zero.

We use Ma\~n\'e's theorem as in the
proof of Lemma~\ref{sc:pull}. The compact set of points
of $f_{t_*}$ avoiding this open interval forever contains no critical
point and has only repelling cycles. Some fixed iterate has absolute
derivative greater than two there. If nonrepelling cycles avoiding
the interval existed for parameters tending to $t_*$, choose on each
cycle a point where this iterate has absolute derivative at most
one, using the product over the cycle. A limit point contradicts
the bound. Thus every nonrepelling cycle enters the central
interior at depth $N$.

At any marked depth, an interior periodic point returns to that
interior only at multiples of the marked time. The lateral
intervals avoid the interior and a boundary point stays on the
boundary under the marked renormalization. Affine conjugacy gives the
assertions about periods and multipliers. Apply this first at
depth $N$. By Singer's theorem in Lemma~\ref{real:singer}
the resulting nonrepelling cycle attracts the critical orbit of
$R^N f_t$ in the sense of distance to the cycle. This orbit visits
the closed central interval for the remaining $n-N$ steps at all
multiples of $2^{n-N}$. The cycle must meet that interval, and
its boundary belongs to a repelling orbit or maps onto one.
This proves the assertion at depth $n$.
\end{proof}

\begin{lemma}[Between two superattracting parameters]\label{pu:between}
\lean{mapping/Universality/CascadeBand,mapping/Universality/SingleStage,mapping/Universality/CycleSelection,mapping/Universality/AttractingPair,mapping/Universality/TwoPointBasin,mapping/Universality/DownwardZeros,mapping/Universality/SecondCritical,mapping/Universality/FoldedChord}
For all sufficiently large $n$,
\[
        0<u(s_{n+1})<u(t_n)<u(s_n).
\]
Between $s_{n+1}$ and $s_n$ the only neutral cycle occurs at
$t_n$. Neither endpoint has a neutral cycle.
\end{lemma}
\begin{proof}
Here write $F=\Phi\circ Q=R^n f_t$ and $c=\Phi(0)$.
This map has negative Schwarzian on its regular branches, by
composition starting at the fixed depth $N$ of Lemma~\ref{pu:locate}.
Its endpoint repels. At $s_{n+1}$ the critical point has least
period two for $F$, since its least period for $f_t$ is $2^{n+1}$.
Consequently the negative fixed point repels by Singer's theorem.
The strict monotonicity in Lemma~\ref{pu:flip} proves the ordering.

We claim that $F^2(0)<0$ in the open interval between the two
superattracting parameters. To see the direction of any crossing,
put $C_0=Q(c)$ and $S=Q\circ\Phi$. When $c<0$ and $F^2(0)=0$,
we have $S(0)=C_0>0$ and $S(C_0)=0$. The slope of this chord is
$-1$. The strict endpoint margins give $S''>0$ on $[0,C_0)$ by
Proposition~\ref{sl:finite}, so $S'(0)<-1$.
With $\vartheta=\dot\Phi/\Phi'$ and a dot in the
increasing $z$ coordinate, we obtain
\[
  \partial_z F^2(0)=\Phi'(C_0)
      \big(\vartheta(C_0)+S'(0)\vartheta(0)\big)<0 .
\]
In fact $\vartheta$ decreases strictly to zero by
Lemma~\ref{pu:reach}. The zero at $s_{n+1}$ is therefore followed
by negative values, and there can be no further zero with $c<0$.

It follows that $F([c,0])\subset[c,0)$ and $F$ decreases strictly
there. For $u(t_n)\le u(t)<u(s_n)$ the negative fixed point is
nonrepelling, with equality in the multiplier bound only at $t_n$.
For $u(s_{n+1})<u(t)<u(t_n)$ it repels. In this case
$F^2(x)-x>0$ just to the right of $-d$, whereas $F^2(0)<0$.
We find a fixed point $y$ of $F^2$ in $(-d,0)$. Its image
$F(y)<-d$ is the other point of a two-cycle.

Why does this cycle attract? On $[F(y),y]$ both passages avoid
zero, so $F^2$ has positive derivative and negative Schwarzian.
The derivative has the same value at both endpoints. It takes
the value one somewhere in the interior by the mean value
theorem. If the common endpoint value were at least one, the
derivative would attain a minimum in the interior, contrary to
the minimum principle in the proof of Lemma~\ref{real:singer}.
Thus the multiplier lies strictly between zero and one.

We have found a nonrepelling cycle throughout the interval,
including the critical cycles at its two ends. Each one lifts by
Lemma~\ref{pu:locate}. By the proof of that lemma the critical
orbit at depth $N$ approaches every nonrepelling cycle there.
Two disjoint finite orbits have positive distance, so there can
be only one. This also gives uniqueness in the original map.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cascade} up to the comparison of the two sequences]
The successive closed intervals in Lemma~\ref{pu:between} cover a\index[subject]{main theorems!J, parameter universality}
punctured one-sided neighborhood of $t_*$. The neutral cycle on
each has the asserted least period by Lemma~\ref{pu:locate}, and
Remark~\ref{pu:nondeg} applies. In the interior of each interval the
critical point cannot return to zero since $F([c,0])\subset[c,0)$.
This also identifies all superattracting parameters on this side.

Equations \eqref{pu:targets} and Lemma~\ref{pu:transfer} give
\eqref{pu:rate} with $A=\delta^j z_{\rm d}/a$ and the corresponding
formula for $s_n$ with coefficient $\delta^j z_+/a$. Subtracting
at consecutive indices gives
$t_n-t_{n-1}=A(1-\delta)\delta^{-n}(1+O(\theta^n))$,
which proves the ratio estimate. The same subtraction applies
to $s_n$.
\end{proof}

How much of the scale can we read from a single parameter
interval? In Figure~\ref{fig:cascade} we placed the superattracting
parameter somewhere between the two doublings. We can now say
where it lies, without knowing $t_*$ or the speed of the family.
Write $A_{\rm s}$ for the leading coefficient of $s_n-t_*$,
and keep $A$ for that of $t_n-t_*$.

\begin{proposition}[The position of the superattracting parameter]\label{pu:position}
\lean{mapping/UniformEntry,mapping/Universality/UniversalPosition,mapping/Universality/LeadingProducts,mapping/Universality/PrincipalAgreement,mapping/Universality/SeparatedTargets,mapping/Universality/SharedTargets,mapping/Universality/UniversalGerm}
Under the hypotheses of Theorem~\ref{th:cascade}, fix the\index[subject]{superattracting parameter!universal position}
normalization of the expanding vector $e$ and let $a$ be the
transverse coefficient of Lemma~\ref{pu:normal}. The products
$aA$ and $aA_{\rm s}$ depend only on the order and this choice of
$e$. They satisfy
\[
  0<aA<aA_{\rm s}<\delta\,aA .
\]
The last two ratios of Theorem~\ref{th:cascade} have the common
limit $\omega_\ell=A/A_{\rm s}$. In the open interval between
two consecutive doublings we have
\begin{equation}\label{pu:center}
 \frac{s_{n+1}-t_{n+1}}{t_n-t_{n+1}}
  =\frac{\omega_\ell^{-1}-1}{\delta-1}+O(\theta^n).
\end{equation}
The limiting fraction lies strictly between zero and one.
\end{proposition}

\begin{proof}
Compare two transverse families. On a small interval about
zero their limiting curves agree by Proposition~\ref{pu:curve}.
Choose a common positive lower bound for the slopes there,
decreasing the interval if necessary. Choose the same $j$ so large
that both ends in Lemma~\ref{pu:reach} lie inside this interval.
At zero we use the same list of $j$ doublings of the fixed map.
Its continuation along the common curve gives the same two
targets $z_{\rm d}$ and $z_+$ for both families. Thus in each
family
\[
        aA=\delta^j z_{\rm d},\qquad
        aA_{\rm s}=\delta^j z_+ .
\]
Increasing $j$ leaves the two sequences unchanged on a tail
by uniqueness on the principal side. Taking the limits of
$\delta^n(t_n-t_*)$ and $\delta^n(s_n-t_*)$ shows that the
products are independent of this choice.

We know $0<z_{\rm d}<z_+$. The ordering in
Lemma~\ref{pu:between} gives only $z_+/\delta\le z_{\rm d}$
in the limit. To see why equality is impossible, put $i=n-j$.
At $s_{n+1}$ the rescaled coordinate for level $n$ is
$z_{+,i+1}/\delta$. At that coordinate the critical point of
the last renormalization has period two. Since $z_+/\delta$ is in the
open component, Lemma~\ref{pu:transfer} gives
$F_{z_+/\delta}^{\,2}(0)=0$. The critical value is still
negative, so the period is exactly two. At $z_{\rm d}$ the
negative fixed point has multiplier $-1$. By
Lemma~\ref{real:singer} its basin would have to contain the
critical point, already on the two-cycle. This proves
$z_+/\delta<z_{\rm d}$.

Now divide the two asymptotic formulas, first for the
displacements from $t_*$ and then for their consecutive
differences. The common factors cancel, including the factor
$1-\delta$ in the differences. Both quotients are
$A/A_{\rm s}+O(\theta^n)$. Finally, in units of
$\delta^{-(n+1)}$ the numerator and denominator in
\eqref{pu:center} are $A_{\rm s}-A+O(\theta^n)$ and
$(\delta-1)A+O(\theta^n)$. This proves the formula and
completes the proof of Theorem~\ref{th:cascade}.
\end{proof}

\section{Following the attractor through the critical point}

As we travel from $t_n$ towards $t_{n+1}$, our coordinate $u$
decreases. We first see a two-cycle of the level $n$ renormalization.
Once it passes through zero we can follow it as a fixed point
one level deeper.

\begin{proof}[Proof of Theorem~\ref{pu:hyperbolic}]
By Lemma~\ref{pu:between} the ordering is
\[
  0<u(t_{n+1})<u(s_{n+1})<u(t_n)<u(s_n).
\]
For $u(s_{n+1})<u(t)<u(t_n)$ the proof of Lemma~\ref{pu:between}
gives an attracting two-cycle of $R^n f_t$ with positive
multiplier.

At $s_{n+1}$ the cycle contains the critical point and its
multiplier is zero. For $u(t_{n+1})<u(t)<u(s_{n+1})$ use
$R^{n+1}f_t$. Its negative fixed point has multiplier in $(-1,0)$
by Lemma~\ref{pu:flip} at the next level. In the three cases the
lift to $f_t$ has least period $2^{n+1}$ by Lemma~\ref{pu:locate}.
This proves existence throughout the open interval and identifies
the only zero of the multiplier.

To check the basin in the original coordinates, return to the
fixed depth $N$ in Lemma~\ref{pu:locate}. The attracting cycle gives
an attracting cycle there. By Singer's theorem the critical orbit
of $R^N f_t$ approaches it. Consequently the iterates of zero
under $f_t$ at multiples of $2^N$ approach the lifted cycle,
and continuity of the finitely many intervening iterates gives
the same conclusion for the whole orbit. Any other nonrepelling
cycle would likewise have to attract zero, which is impossible.

The complement of the basin is compact, forward invariant,
contains no critical point and has only repelling periodic
points. By Ma\~n\'e's expansion theorem~\cite{Mane} it is
uniformly expanding.

Let us check uniformity on compact subsets of the gap. A small
closed interval about a point of the cycle is mapped strictly
inside itself by the renormalization, with derivative of modulus less than
one. Both properties persist for nearby parameters. Every point
in the basin eventually enters the interior of this interval.
Thus membership in the basin is open jointly in the point and
the parameter.

At a given parameter write $C_0\gamma^k$ for a lower bound on
the absolute derivative of the $k$-th iterate on the complement,
where $C_0>0$ and $\gamma>1$. Choose $1<\gamma_0<\gamma$ and
then $m$ so large that $C_0\gamma^m/2>\gamma_0^m$.
For $0\le k\le m$ the bounds $C_0\gamma^k/2$ hold on the nearby
complements. Otherwise a sequence of violating points would
accumulate in the original complement, by the openness just
proved. Taking blocks of length $m$ and one shorter block gives
the bound $C_0\gamma_0^k/2$ for every $k$. A finite cover suffices.
Finally, both bounding parameters have a neutral cycle. This
proves maximality of the open interval.
\end{proof}

\chapter[Other periodic windows and the \texorpdfstring{family $x\mapsto|x|^\ell+c$}{pure powers}]{Other periodic windows and the family $x\mapsto|x|^\ell+c$}\label{ch:otherwindows}
\chaptermark{Other windows and the pure powers}
\stab{
\isym{G}{G}\isymdef{G i}{G_i}\isymdef{z}{z_-}\isymdef{F z}{F_z}\isym{p}{p}\isym{sigma}{\sigma}%
$G,\ G_i$&The limiting curve and the rescaled curves of Proposition~\ref{pu:curve}.\\
$z_-,\ F_z$&The parameter where the last critical value reaches $-1$ and the last phase map in this continuation.\\
$p,\ \sigma$&A period for this last map and a sign distinguishing the two closures of the orbit.\\
}
\index[subject]{periodic windows}%
The ratio in Theorem~\ref{th:cascade} suggests a way to recognize
the period-doubling cascade in a list of neutral parameters. In this chapter we examine whether the ratio
and the periods together do this. We keep the hypotheses and
notation of Chapter~\ref{ch:cascade}.

\begin{theorem}[The other side]\label{pu:others}
\lean{mapping/UniformEntry,mapping/Universality/AllCascades,mapping/Universality/GapCharacterization,mapping/Universality/OddPeriods,mapping/Universality/OppositeTails,mapping/Universality/TransferredWindows,mapping/Universality/OrbitRates,mapping/Universality/TransferSurfaces,mapping/Universality/WeakerCurves,mapping/Universality/WeakerEvaluations}
Under the hypotheses of Theorem~\ref{th:cascade}, for each choice of multiplier $+1$ or
$-1$ there are infinitely many distinct tails of strictly monotone
sequences on the opposite side with least periods $2^n$ and the
same limiting ratio $\delta$. Let $w_n\to t_*$ be any sequence
such that $f_{w_n}$ has a neutral cycle of least period $2^n$
for all sufficiently large $n$. Then $w_n=t_n$ eventually if
and only if, for every sufficiently large $n$, the open interval
between $w_n$ and $w_{n+1}$ contains only hyperbolic parameters.
\end{theorem}

\section{Periodic windows of the same period}

Return to the limiting curve and stand near its other end.
At $z_-$ the critical orbit of $F_z$ goes from zero to $-1$
and then to the repelling endpoint $1$. We will close a long
orbit by using just the positive inverse branch. This also
distinguishes the two possible meanings of a parabolic parameter.

Choose a short interval $E=[z_-,z_-+\eps_0]\subset(-r,0)$.
We use only the incoming finite formulas at $z_-$. The diffeomorphic part of
$F_z$ varies continuously in $C^3(J)$, with a continuous one-sided
parameter derivative in $C^2(J)$. The marked roots are simple
and the inputs to the intermediate powers stay off zero, as in
Lemma~\ref{pu:reach}. No inverse through the critical value is needed.

For $z\in E$ and a small fixed $d_0>0$ let $B_z$ be the positive
inverse branch of $F_z$ on $[-d_0,1]$. We choose $d_0$ so that
$F_z(d_0)<-d_0$ throughout $E$. Thus the first preimage and
all subsequent ones lie to the right of $d_0$. On $[d_0,1]$
the phase maps themselves vary continuously in $C^3$.
For an integer $p\ge2$ write
$H_{p,z}=B_z^{p-1}$ on $[-d_0,d_0]$. It specifies the point on
the positive side which needs $p-1$ passages to arrive at its
argument.

\begin{lemma}[Inverse branches near the endpoint]\label{pu:inverse}
\lean{mapping/Universality/FullSegment,mapping/Universality/FullNeighborhood,mapping/Universality/WindowSize,mapping/Universality/InverseDecay,mapping/Universality/InverseDisplacement,mapping/Universality/InverseLog,mapping/Universality/InverseVelocity,mapping/Universality/RightLog,mapping/Universality/InverseSector,mapping/Universality/PositiveInverse,mapping/Universality/EndpointChord}
Uniformly for $z\in E$ and $|x|\le d_0$, for some $0<\lambda<1$
and a constant $K_1$ independent of $p$ we have
\begin{align*}
  1-H_{p,z}(x)+H_{p,z}'(x)+|\partial_z H_{p,z}(x)|
    &\le K_1\lambda^p,\\
  |\partial_x\log H_{p,z}'(x)|&\le K_1,\qquad
  |\partial_z\log H_{p,z}'(x)|\le K_1 p .
\end{align*}
\end{lemma}
\begin{proof}
How fast does a positive preimage approach one? By
Lemma~\ref{pu:reach}, shrinking $E$ if necessary, we can fix
$1<\Lambda<\min\{1-c(z),F_z'(1)\}$ throughout $E$. We claim that
\[
       1-F_z(y)\ge\Lambda(1-y),\qquad 0\le y\le1.
\]
Suppose the graph rises above this line at $y$. The mean value
theorem gives a derivative larger than $\Lambda$ between zero
and $y$, and one smaller than $\Lambda$ between $y$ and one.
Since $F_z'(1)>\Lambda$, this contradicts the minimum principle
of Lemma~\ref{real:singer} on the positive branch for $z>z_-$.
At $z_-$ take the limit.

Write $y_k=B_z^k(x)$ for the $k$-th preimage. The claim gives
$1-y_k\le\Lambda^{-k}(1-x)$ and, for $k\ge1$,
\[
 (\Lambda-1)(1-y_k)\le y_k-y_{k-1}.
\]
On $[d_0,1]$ the spatial derivative of $\log F_z'$ is bounded
in modulus by some $K$. Thus each factor $1/F_z'(y_k)$ costs
at most
\[
 \Lambda^{-1}\exp\!\left(\frac{K}{\Lambda-1}(y_k-y_{k-1})\right).
\]
The exponents telescope. A product of any $j$ consecutive
factors is $O(\Lambda^{-j})$, which gives the estimate for
$\partial_x y_k$.

Differentiate $F_z(y_k)=y_{k-1}$ in the parameter. The direct
term $(\partial_z F_z)(y_k)$ is $O(1-y_k)$ since $F_z(1)=1$
throughout the family. Its contribution to $\partial_z y_m$
for $m\ge k$ is divided by the derivatives at $y_k,\ldots,y_m$.
Each contribution is therefore $O(\Lambda^{-m})$. Summing gives
$O(m\Lambda^{-m})$, which we absorb by taking
$\Lambda^{-1}<\lambda<1$. Finally differentiate
\[
 \log H_{p,z}'(x)=
       -\sum_{k=1}^{p-1}\log F_z'(y_k).
\]
Motion of the argument costs a summable sequence for either
derivative. Direct parameter differentiation of $\log F_z'$
costs a bounded amount at each term, giving the factor $p$.
\end{proof}

A point $x$ close to zero closes the desired orbit if its first
image is the negative of $H_{p,z}(x)$. By evenness the next
image then follows the prescribed positive branch. Put
\[
       \mathcal J_p(z,x)=F_z(x)+H_{p,z}(x).
\]
At an interior solution the local formula for the iterate and
its multiplier are
\begin{equation}\label{pu:close}
   F_z^p(y)=H_{p,z}^{-1}(-F_z(y)),\qquad
   (F_z^p)'(x)=-\frac{F_z'(x)}{H_{p,z}'(x)} .
\end{equation}
Here $y$ is near $x$. The sign of $x$ selects the multiplier.

\begin{proposition}[Two crossings near the full return]\label{pu:windows}
\lean{mapping/Universality/PersistingCycles,mapping/Universality/SurfacePerturbations,mapping/Universality/ReturnMatrix,mapping/Universality/StableZero,mapping/Universality/WindowBifurcations,mapping/Universality/FlipBranch,mapping/Universality/OrbitSeparation,mapping/Universality/ClosingJacobian,mapping/Universality/MultiplierIdentity,mapping/Universality/OriginalEquations,mapping/Universality/SpatialMultiplier,mapping/Universality/PhaseSurface,mapping/Universality/FactorSurface,mapping/Universality/SurfacePowers,mapping/Universality/SurfaceLimits,mapping/Universality/SurfaceComposition,mapping/Universality/SurfaceDerivatives,mapping/Universality/ClosingSequences,mapping/Universality/ClosingMultiplier,mapping/Universality/ClosingOrbit,mapping/Universality/ClosingLocation,mapping/Universality/ClosingSpeed,mapping/Universality/ClosingSigns,mapping/Universality/BalanceMotion,mapping/Universality/BalancedRadius,mapping/Universality/BalanceRatio,mapping/Universality/ClosingTest,mapping/Universality/TrialRoot}
For every sufficiently large integer $p$ and each\index[subject]{periodic windows!two crossings}
$\sigma\in\{-1,1\}$ there is a parameter $z_p^\sigma$ in the
interior of $E$ at which $F_z$ has a cycle of least period $p$
and multiplier $-\sigma$. With $\lambda$ as in Lemma~\ref{pu:inverse},
we have $0<z_p^\sigma-z_-=O(\lambda^p)$. The crossing for
$\sigma=-1$ is a nondegenerate
saddle-node and that for $\sigma=1$ a nondegenerate doubling.
Both persist under small changes of the family in spatial $C^2$
with one parameter derivative in spatial $C^1$, with negative
Schwarzian retained for the doubling.
\end{proposition}
\begin{proof}
First impose the absolute multiplier equation at $x=\sigma s$,
$s>0$, independently of orbit closure. It reads
\begin{equation}\label{pu:balance}
       F_z'(s)=H_{p,z}'(\sigma s).
\end{equation}
The spatial derivative in $s$ of the logarithm of the quotient
of the two sides equals $(\ell-1)/s+O(1)$ uniformly by
Lemma~\ref{pu:inverse} and the factor formula for $F_z'$. It is
positive on a fixed sufficiently short interval $0<s\le s_0<d_0/2$.
The quotient tends to zero as $s\downarrow0$ for each $p$, and
tends uniformly to infinity at $s_0$ as $p\to\infty$. Thus
\eqref{pu:balance} gives a unique $s=s_p^\sigma(z)$ there. Since
$F_z'(s)$ is comparable to $s^{\ell-1}$, the inverse branch
estimates and implicit differentiation give
\[
      s_p^\sigma=O(\lambda^{p/(\ell-1)}),\qquad
      |\partial_z s_p^\sigma|\le K_2 p\,s_p^\sigma .
\]
For the second estimate the parameter derivative of the logarithm
of the quotient is $O(p)$ and its spatial derivative is bounded
below by $(\ell-1)/(2s)$.

Now $\mathcal J_p(z,\sigma s_p^\sigma(z))$ tends to $c(z)+1$
in $C^1(E)$. Its derivative is therefore strictly positive for
large $p$ by Lemma~\ref{pu:reach}. Its value at the right end is
positive. At the left end, the spatial logarithmic derivative
bound of Lemma~\ref{pu:inverse} gives, for $|x|\le d_0/2$,
\[
  1-H_{p,z_-}(x)\ \ge\ \int_x^{d_0}H_{p,z_-}'(y)\,\dd y
                         \ \ge\ K_3 H_{p,z_-}'(x)
\]
with $K_3>0$ independent of $p$. At $x=\sigma s_p^\sigma(z_-)$
this is bounded below by a positive constant times $s^{\ell-1}$,
whereas $F_{z_-}(x)+1=O(s^\ell)$. Hence the reduced function is
negative at $z_-$. Its absolute value there is at most
$1-H_{p,z_-}(x)\le K_1\lambda^p$, since $F_{z_-}(x)\ge-1$.
The uniform lower bound on the derivative of the reduced function
now puts its unique zero $z_p^\sigma$ in the interior and gives the
asserted rate.

At the solution, time one has negative sign and times two through
$p-1$ have positive sign. Time zero has sign $\sigma$. The cyclic
word has exactly one transition from negative to positive and
cannot be a repetition. This proves least period $p$, and
\eqref{pu:close} gives multiplier $-\sigma$.

Let us check the Jacobian in the original coordinates. Write
$L(z,s)=\log F_z'(s)-\log H_{p,z}'(\sigma s)$, so that $L=0$
is the balance equation. At the solution, differentiation of
$H_{p,z}(F_z^p(x))=-F_z(x)$ gives
\[
  \dd(F_z^p(x)-x)=-\frac{\dd\mathcal J_p(z,x)}{H_{p,z}'(x)} .
\]
Along the curve $\mathcal J_p(z,\sigma s)=0$ the multiplier is
$-\sigma\exp L(z,s)$ by \eqref{pu:close}. Thus on its tangent
line the differential of the multiplier is $-\sigma\,\dd L$.
This determines the second row of the Jacobian up to a multiple
of the first. Passing from $s$ to $x=\sigma s$ cancels the
remaining sign. At $z=z_p^\sigma$, $s=s_p^\sigma(z)$, we obtain
\[
  \det\frac{\partial\big(F_z^p(x)-x,\,(F_z^p)'(x)+\sigma\big)}
                {\partial(z,x)}
   =\frac{\partial_s L(z,s)}{H_{p,z}'(x)}
       \frac{\dd}{\dd z}\mathcal J_p(z,\sigma s_p^\sigma(z))>0 .
\]
Here we used $\partial_s L\,\dd s_p^\sigma/\dd z=-\partial_z L$.
For $\sigma=-1$ the determinant is the product of
$\partial_z F_z^p(x)$ and $(F_z^p)''(x)$. Both factors are nonzero,
giving the saddle-node. For $\sigma=1$ the derivative of the first
equation in $x$ is $-2$. We can follow the periodic point in $z$,
and the derivative of its multiplier is half the displayed
determinant. The Schwarzian of the iterate is negative, so
Remark~\ref{pu:nondeg} applies.

For fixed $p$ the orbit stays off zero and the endpoints.
On a small closed ball about the solution the two original
equations vary in $C^1$ under the stated changes of the family.
The simple zero persists there. The finitely many inequalities
$F_z^k(x)\ne x$ for $0<k<p$ persist as well, so the period is
unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pu:others}]
Fix a sufficiently large integer $m$ and take $p=2^m$. Both
solutions of Proposition~\ref{pu:windows} lie strictly inside
$(z_-,0)$. Thus Lemma~\ref{pu:transfer} applies on compact intervals
about them. The Jacobian test gives corresponding parameters
$z_{p,i}^\sigma=z_p^\sigma+O_p(\theta^i)$ for the last maps
of $G_i$. For example, on a small ball the limit system has
an inverse with bounded derivative, so the displacement of the
persisting zero is bounded by a constant times the uniform
error of the equations. Here $p$ is fixed before $i$ tends
to infinity.

Set $i=n-j-m$ and return to the original parameter. The depth
$i+j$ renormalization lifts the orbit with least period $2^{i+j}p=2^n$
and unchanged multiplier. Its parameter satisfies
\[
 t_{n,m}^\sigma-t_*
       =\frac{z_{p,i}^\sigma}{a\delta^i}
       =\frac{\delta^{j+m}z_p^\sigma}{a}\,
               \delta^{-n}\big(1+O_m(\theta^n)\big).
\]
The coefficient has sign opposite to $A$. For each fixed $m$
this gives strict monotonicity on a tail and the claimed ratio
by subtraction. As $m$ increases the absolute values of the
coefficients tend to infinity, since $z_{2^m}^\sigma\to z_-<0$.
Thus for either multiplier infinitely many of these tails are
distinct.

For uniqueness use Proposition~\ref{pu:windows} once more, now
with one fixed large \emph{odd} period $p>1$ and $\sigma=-1$.
Exactly the same transfer produces saddle-nodes of least periods
$2^{i+j}p$ tending to the crossing on the opposite side.
None of these late parameters can simultaneously have a neutral
orbit of period a power of two. In fact the fixed-depth argument
of Lemma~\ref{pu:locate} works on both sides of $t_*$. Every
nonrepelling orbit enters the central interior at depth $N$,
and its cycle there attracts the critical orbit by Singer's
theorem. Hence there is at most one such orbit.

Suppose the open intervals in the statement are hyperbolic
from some index on. If a late term $w_n$ lies on the opposite
side, choose one of the neutral parameters with an odd factor
strictly between $w_n$ and $t_*$. It cannot be a term of the
tail. Since $w_k\to t_*$, at the first passage beyond this
parameter it lies strictly between two consecutive terms.
This contradicts hyperbolicity. No term of the tail can equal
$t_*$ since all its periodic orbits repel. Thus all late terms
lie on the principal side and Theorem~\ref{th:cascade} identifies
them. The converse is Theorem~\ref{pu:hyperbolic}. We did not
need to assume monotonicity of the competing sequence.
\end{proof}

\section{The \texorpdfstring{family $x\mapsto|x|^\ell+c$}{family of pure powers} is a global transversal}\label{pu:puresection}

We prove Theorem~\ref{th:pure} in quantitative form. Take the critical
value $t$ as parameter in our normalization,
\[
   f_t(x)=t+(1-t)|x|^\ell,\qquad
   \phi_t(y)=t+(1-t)y,\qquad -1<t<0 .
\]
The affine diffeomorphic part lets us test the velocity $V(y)=1-y$ before
taking the first return.

\begin{theorem}[Transversality of the pure powers]\label{pu:pure}
\lean{mapping/UniformEntry,mapping/Universality/PureCrossing,mapping/Universality/PowerOrbit,mapping/Universality/PureTransversality,mapping/Universality/PureReturns,mapping/Universality/PureSlope,mapping/Universality/PureInputs,mapping/Universality/PowerParameter,mapping/Universality/PureOrientation,mapping/Universality/AdditivePeriods,mapping/Universality/AdditiveFlips,mapping/Universality/AdditiveCascade,mapping/Universality/UniversalPosition,mapping/Universality/AdditiveBasins,mapping/Universality/AdditiveExpansion,mapping/Universality/AdditiveGaps,mapping/Universality/AdditiveBothSides}
For each real $\ell\ge2$, every infinite itinerary of bounded prime\index[subject]{pure powers!global transversal}\index[subject]{transversality!of the family of pure powers}
types is realized by $f_t$ at exactly one $t\in(-1,0)$. For
$x\mapsto |x|^\ell+c$ the unique real parameter with the same
critical signs is $c(t)=t(1-t)^{1/(\ell-1)}$.
Suppose now that $\ell$ satisfies the hypothesis of
Theorem~\ref{an:goal} and $s\ge3$ is an integer.
At such a realization let $\mathcal H_t^s$ be the tangent
space in $\Bsp^s$ to the topological class of $f_t$. Then
\[
       \inf_{W\in\mathcal H_t^s}\norm{V-W}_s=1,\qquad
       \inf_{W\in\mathcal H_t^s}
         \left\|\frac{V}{c'(t)}-W\right\|_s=\frac1{c'(t)}>0 .
\]
Here $V/c'(t)$ is the velocity of the normalized diffeomorphic part in
the additive parameter.

In particular both families are transverse at their Feigenbaum
parameters $t_*$ and $c_*=c(t_*)$. Theorems~\ref{th:cascade},
\ref{pu:hyperbolic} and~\ref{pu:others} apply with the same
expanding eigenvalue. The period-doubling cascades lie on the sides
$t>t_*$ and $c>c_*$, respectively. The limiting fraction
in \eqref{pu:center} is the same in both coordinates.
For the additive family the expansion off the attracting basin
holds on the whole real line, uniformly on compact subsets of
each principal gap.
\end{theorem}

\begin{proof}
Existence follows from Proposition~\ref{real:symbolic}.\index[subject]{main theorems!L, power family as a global transversal}
At any realization the critical point is recurrent and nonperiodic.
The Schwarzian of $f_t$ off zero is $-(\ell^2-1)/(2x^2)$, so all
interior cycles repel by Lemma~\ref{real:singer}. Also
$f_t'(1)=\ell(1-t)>1$. Thus Proposition~\ref{real:usual} gives
full marks from the start.

Let $q_n$ be the product of the first $n$ periods and $V_n$ the
image of $V$ under the corresponding linearized renormalizations.
The affine inverse satisfies the starting condition strictly by
Proposition~\ref{sg:affinecase}. The diffeomorphic part $\phi_t$ conjugates
$Q\circ\phi_t$ to $f_t$ on $[t,1]$, so its cycles also repel.
These are the hypotheses of Proposition~\ref{sl:finite}.
Since $\slope_{\phi_t}V=1/(1-t)$, Corollary~\ref{sl:expand}
gives
\[
       V_n(0)\ \ge\ \frac{\exp(-2(\ell-1))}{1-t}\,q_n
        \ \longrightarrow\ \infty,\qquad q_n\ge 2^n.
\]

Which way do we cross? On a short closed interval about a
realization the affine inverses have Schwarzian zero, the three margins
remain positive and the initial slope is at least $1/2$.
Lemmas~\ref{gr:growth} and~\ref{gr:reach} apply to each finite list.
As in Lemma~\ref{pu:reach}, the marked boundary repels and
Singer's theorem gives repulsion of the exterior cycles throughout
the continuation. With $q_n/2$ in place of $\eta 2^j$ the speed
bound brings both ends to the realization. The last value is $-1$
on the left and zero on the right. Lemma~\ref{gr:cross} gives
negative and positive comparisons with the word, respectively.

Between two realizations we could thus find a positive comparison
followed by a negative one. Starting at the former, take the first
point outside the positive comparison set. Both strict comparisons
are open by Proposition~\ref{real:symbolic}, so this point realizes
the word. It must admit negative comparisons arbitrarily close
on its left, a contradiction. This argument works for every $\ell\ge2$.

Dilating by $(1-t)^{1/(\ell-1)}$ conjugates $f_t$ to
$x\mapsto |x|^\ell+c(t)$ on the dilated interval, with
\[
 c(t)=t(1-t)^{1/(\ell-1)},\qquad
 c'(t)=(1-t)^{1/(\ell-1)}
       \left(1-\frac{t}{(\ell-1)(1-t)}\right)>0 .
\]
The critical signs are unchanged. Outside the range
$(-2^{1/(\ell-1)},0)$ a nonnegative $c$ fails the first sign,
while $c\le-2^{1/(\ell-1)}$ gives $|x|^\ell+c\ge -c$ for
$|x|\ge -c$. In the latter case all images of zero from the
second on are positive, contrary to the prescribed word.

We now use Theorem~\ref{an:goal}. Given a map as in
Theorem~\ref{th:smoothclass}, take the power map with its itinerary.
Their critical signs agree and all their periodic orbits repel.
By Proposition~\ref{sc:order} the maps are conjugate on the whole
interval. Conversely, any conjugacy preserves the critical signs,
so the uniqueness just proved gives a single intersection.

Let $b>0$. If $\norm{bV-W}_s<b$,
then $W'(y)\le-b+\norm{bV-W}_s<0$ on $J$. The slope
$\slope_{\phi_t}W=-W'/(1-t)$ has positive minimum.
Corollary~\ref{sl:expand} shows that the images of $W$ under the linearized
renormalizations are unbounded,
so Theorem~\ref{th:smoothclass} excludes it from
$\mathcal H_t^s$. The zero vector attains the distance $b$,
since $\norm{V}_s=1$. Take $b=1$ and then $b=1/c'(t)$,
the factor supplied by the chain rule.

Finally, at the Feigenbaum parameter,
$\delta^{-n}V_n(0)\to a e(0)$ by Lemma~\ref{pu:normal}.
Since $a\ne0$, $e(0)>0$ and $V_n(0)>0$, we have $a>0$.
The orientation in \eqref{pu:targets} puts the period-doubling
cascade on the right. The same holds in the additive parameter
because $c'(t_*)>0$. Apply Proposition~\ref{pu:position} to each family.

The dilation preserves least periods and derivatives of iterates.
It carries basins to basins since it multiplies all distances to
a cycle by the same factor. For $|x|>1$ we have $f_t(x)>|x|$ and
$|f_t'(x)|=\ell(1-t)|x|^{\ell-1}\ge\ell$. Hence no cycle was
missed and the derivative product there is at least $\ell^k$ in
absolute value after $k$ steps. If $C\lambda^k$ is the lower
bound of Theorem~\ref{pu:hyperbolic} on a compact parameter set
in the gap, $\min(C,1)\min(\lambda,\ell)^k$ works on the whole
complement of the basin. Conversely we can restrict to the dilated
interval. Thus the gap criterion is unchanged.
\end{proof}


\roadpart[The third application]{part:pullback}{The infinitesimal pullback argument}{
\stab{
\isymdef{f n}{f_n}\isymdef{P n}{P_n}\isymdef{v n}{v_n}\isymdef{alpha n}{\alpha_n}\isym{M}{M}%
$f_n,\ P_n$&A sequence of maps with one critical point and the pullback of fields by $f_n$, centered at its critical value.\\
$v_n,\ \alpha_n$&A field given at each step and a solution of $\alpha_n\circ f_n-f_n'\alpha_{n-1}=v_n$.\\
$M$&Any norm with the seven properties of Section~\ref{d:sevensec}.\\
}
In this part we consider a sequence of maps $f_n$, each with one
critical point, and we pull a vector field back through the
sequence, subtracting every time its value at the critical value.
By Part~\ref{part:analytic} the dual size of the field does not
increase. It need not tend to zero, since every centered pullback
fixes the field $x\log|x|$. We prove that the pullbacks of a regular
field do tend to zero, with an explicit rate.

This is the third application. It uses the norm alone, through its
seven properties, and nothing from Part~\ref{part:sign}. The maps of
the sequence need not be related. Their orders, their critical values
and their diffeomorphic parts may change at every step. For a single map we
obtain the infinitesimal pullback argument. The corrected pullbacks
which solve the cohomological equation stay bounded.}{
\routegraph{Translated powers}{The fifth property makes the local sizes summable, whatever the orders and the critical values.}
{Smooth diffeomorphic parts}{Near a family of models the seventh property takes the place of a holomorphic inverse.}
{One map}{A terminal field is pulled back with a correction at each step. Its dual size stays bounded.}}

\begin{partintro}{Decay of smooth vector fields under pullbacks}
\stab{
\isym{f n}{f_n}\isymdef{ell n}{\ell_n}\isymdef{c n}{c_n}\isym{P n}{P_n}\isymdef{P n}{\Pc^{(n)}}\isymdef{U n}{U_n}\isym{L}{L}\isym{Theta}{\Theta}\isym{q Theta}{q_\Theta}\isym{M}{M}\isym{M}{M^*}\isym{F}{F}\isym{q R}{[q]_\supprad}\isym{kappa R}{\kappa_\supprad}\isym{a n}{a_n}\isym{alpha n}{\alpha_n}%
$f_n,\ \ell_n,\ c_n$&The map at step $n$, a translated power $x\mapsto|x|^{\ell_n}+c_n$ possibly followed by a diffeomorphic part, its order and its critical value.\\
$P_n,\ \Pc^{(n)}$&The pullback of fields by $f_n$, centered at the critical value, and the product $P_1\cdots P_n$, which brings a field from time $n$ back to time zero.\\
$U_n,\ L$&A regular field given at step $n$, of class $C^7$ with support in an interval of length $2\supprad$, and a bound for the $C^7$ norms of these fields.\\
$\Theta,\ q_\Theta$&A test and its differential, as in Part~\ref{part:analytic}.\\
$M,\ M^*,\ F$&Any norm with the seven properties, the dual size of a field and the function of the fifth property.\\
$[q]_\supprad,\ \kappa_\supprad,\ a_n$&The local size \eqref{localsize} of a differential on a rectangle of width $2\supprad$, the constant of the fifth property and a real number which places the rectangle at step $n$.\\
$\alpha_n$&The fields obtained from a terminal field $\alpha_N$ by pulling back with a correction at each step, $\alpha_{n-1}=P_n(\alpha_n-U_n)$.\\
}
\section*{Decay of the pullbacks of a regular field}
Pull a field back through a sequence of maps, each with one critical
point, and subtract each time its value at the critical value. By
Part~\ref{part:analytic} the dual size of the field does not
increase. \emph{Does the field tend to zero?}

Not always. Every centered pullback by a power fixes the field
$x\log|x|$. This field is as rough as a Zygmund field can be. Its
second differences are of the order of the step at every scale. A
regular field is different. Its second differences are much smaller
than the step, and one can hope that the pullbacks use this up.

Why do we want to know? Let the maps of an orbit change a little. Is
the change the effect of changes of coordinates $\alpha_n$? To first
order this is an equation of the form
$\alpha_n\circ f_n-f_n'\,\alpha_{n-1}=v_n$, the cohomological
equation. We solve it backwards. Start from any field at time $N$.
At each step subtract a given regular field and pull back,
$\alpha_{n-1}=P_n(\alpha_n-U_n)$. Then
$\alpha_n\circ f_n-f_n'\,\alpha_{n-1}$ is $U_n\circ f_n$ plus a
constant, the value which the centering subtracts. The field at time
zero is the pullback of the terminal field minus the sum of the
fields $\Pc^{(n)}U_n$. So we must add the pullbacks of regular
fields over all times, with a bound which does not depend on the
number of terms. This is the infinitesimal pullback argument.

\section*{The budget of a test}
How can a sum over all times be bounded when each term is only known
not to grow? Look at a test $\Theta$ instead of the field. Its
differential changes at every fold, $q_0=q_\Theta$ and
$q_{n+1}$ the transfer of $q_n$. The fifth property says that each
fold lowers a certain function $F\le M$ by a definite amount,
\[
 F(q_{n+1})+\kappa_\supprad\,\big[q_n(\cdot+a_n)\big]_\supprad\le F(q_n).
\]
The amount is the local size of the current differential on a
rectangle, and the real number $a_n$ places the rectangle where we
like. So the local sizes at
all times add up to at most $M(q_\Theta)/\kappa_\supprad$. This is
the budget of the test (Figure~\ref{fig:introbudget}). And the local
size is all that a regular field sees. The value
$\Theta(\Pc^{(n)}U_n)$ is at most a constant times
$\|U_n\|_{C^7}$ times the local size of $q_n$ on a rectangle over
the support of $U_n$ (Lemma~\ref{d:pairing}). Summability follows.

\begin{bookfigure}
\begin{tikzpicture}[x=1.55cm,y=1.05cm]
 \draw[axisline,->] (0,0)--(7.5,0) node[right]{$n$};
 \draw[axisline,->] (0,0)--(0,3.75);
 \draw[guide] (0,3.2)--(7.2,3.2);
 \foreach \n/\a/\b in {0/3.2/2.65,1/2.65/2.35,2/2.35/1.7,3/1.7/1.52,4/1.52/1.12,5/1.12/.98}{
   \draw[primary] (\n,\a)--(\n+1,\a);
   \draw[second] (\n+1,\a)--(\n+1,\b);}
 \draw[primary] (6,.98)--(7,.98);
 \foreach \n in {0,...,6}{\node[below] at (\n+.5,0){\n};}
 \node[left] at (0,3.2){$F(q_0)$};
 \node[sea,anchor=west] at (6.2,1.3){$F(q_n)$};
 \node[copper,anchor=west] at (3.08,2.02){at least $\kappa_\supprad[q_2]_\supprad$};
 \node[txt,anchor=west] at (2.3,3.48){the whole budget is at most $M(q_\Theta)$};
\end{tikzpicture}
\caption[The budget of a test]{Each fold lowers the function $F$ of
the fifth property by at least $\kappa_\supprad$ times the local
size of the current differential. The drops add up to at most
$F(q_0)\le M(q_\Theta)$. A regular field is seen by the test only
through these local sizes, so its pullbacks are summable.}
\label{fig:introbudget}
\end{bookfigure}

\section*{The main results}
We give six results. In the first two, the maps are translated
powers. Both the orders $\ell_n$ and the critical values $c_n$ may
vary. We take the orders in the range where the properties used in
each estimate hold. For the norm of Part~\ref{part:analytic} we
may take any real $\ell_n\ge4$.

\begin{partresult}[Summability, Theorem~\ref{d:sum}]
\resultlinks{moving}
Let $U_n$ be fields of class $C^7$, each supported in some interval
of length $2\supprad$, with $C^7$ norms at most $L$. For every test
$\Theta$,
\[
 \sum_{n\ge0}\big|\Theta\big(\Pc^{(n)}U_n\big)\big|
     \le K_\supprad\,L\,M(q_\Theta),
 \qquad K_\supprad=\frac{250\sqrt\supprad}{\kappa_\supprad}.
\]
In particular the normalized second differences of the fields
$\Pc^{(n)}U_n$, at any fixed point and step, have a sum bounded by a
constant times $L$.
\end{partresult}

\begin{partresult}[Decay, Theorem~\ref{d:decay}]
\resultlinks{decay}
If $L\le1$, then
\[
 \sup_{x\in\R}\sum_{n\ge0}\big|\big(\Pc^{(n)}U_n\big)(x)\big|
     \le2+4\pi C_0K_\supprad ,
\]
and the tails of this series tend to zero uniformly on the line.
\end{partresult}

\begin{partresult}[The little Zygmund class, Theorem~\ref{d:th:sequence}]
\resultlinks{affine}
Let $f_n(x)=a_n|x|^{\ell_n}+c_n$, with $a_n\ne0$, map a nondegenerate
compact interval $J$ containing zero into itself. Suppose that
$\sup_n\big|\log|a_n|\big|/\ell_n<\infty$. Then the products
$\Pc^{(n)}$ are uniformly bounded on $Z(J)$. For every field $u$
in the little Zygmund class $z(J)$ the fields $\Pc^{(n)}u$ tend
uniformly to zero, and their arithmetic means tend to zero in $Z(J)$.
\end{partresult}

We next allow the diffeomorphic parts to vary independently.
Write $f_n=\phi_n\circ Q_n$ on $I=[-1,1]$, with
$Q_n(x)=|x|^{\ell_n}$. For each $n$ choose a model $\phi_{*,n}$
as in Theorem~\ref{d:th:B}, with the same $b>1$ for the whole
family and with $\ell_n\ge\ell_{*,n}$. Let $\vartheta_n>0$ be the
weighted area omitted by its inverse and $d_n=1-\phi_{*,n}(0)$.
For a variation $v_n=W_n\circ Q_n$ put
\[
 L=\sup_{n\ge1}\frac{\|W_n\|_{5,\mathrm D}}{d_n\vartheta_n}.
\]
We assume $L<\infty$. Given compatible fields $u_k$ as in
\eqref{d:eq:compat}, write $\alpha_k^{(N)}$ for the field obtained
by pulling $u_N$ back to time $k$ by \eqref{d:eq:back}.

\begin{partresult}[Independent perturbations of an arbitrary family, Theorem~\ref{d:th:B}]
\resultlinks{perturbations}
Each model admits a $C^{6,\mathrm D}$ neighborhood in which we
can choose the corresponding factor independently at each step.
If $A=\sup_k\|u_k\|_{Z(I)}<\infty$, then
\[
 \|\alpha_k^{(N)}\|_{Z(I)}\le C\big(\|u_N\|_{Z(I)}+L\big)
 \qquad(0\le k\le N).
\]
Along a common subsequence of terminal times these fields converge
uniformly for each fixed $k$ to a solution of \eqref{d:eq:system}
with the prescribed traces and $\sup_k\|\alpha_k\|_{Z(I)}\le C(A+L)$.
\end{partresult}

\begin{partresult}[Decay of the terminal contribution, Theorem~\ref{d:th:C}]
\resultlinks{terminal}
Under the preceding assumptions take $0<\omega_n\le1$ with
$\sum_n\omega_n=\infty$. Suppose that for every $\eta>0$ there
are fields $w_n$ of class $C^{5,\mathrm D}$ with
\[
 \sup_n\|u_n-w_n\|_{Z(I)}\le\eta,\qquad
 \sup_n\frac{\omega_n\|w_n\|_{5,\mathrm D}}{d_n\vartheta_n}<\infty .
\]
For each $k$ the means of $\alpha_k^{(n)}$, $k<n\le N$, with
weights $\omega_n$ converge uniformly as $N\to\infty$. The limit
satisfies $\sup_k\|\alpha_k\|_{Z(I)}\le CL$. If the weights are
bounded away from zero, the fields themselves converge uniformly.
\end{partresult}

For the last result we take factors $\phi_n$ whose inverses
$\psi_n$ are univalent self-maps of $\HH$. Let $\vartheta_n$ be
the weighted area of $\HH\setminus\psi_n(\HH)$. We now measure a
correction $U_n$ by the bound $\|U_n\|_{C^7}\le L\,\vartheta_n$,
with support in $[-\supprad,\supprad]$.

The role of the weight is explicit in Theorem~\ref{d:factorsum}.
Let $u_n$ be the contribution of $U_n$ at time zero. Under the
support hypotheses of that theorem, the sixth property gives
\[
 \sum_{n\ge1}|\Theta(u_n)|\le\Lambda_\supprad L\,M(q_\Theta),
 \qquad \Lambda_\supprad=\frac{250\sqrt\supprad}{c_\supprad}.
\]
Keeping the terminal field in the same estimate gives the following
bound for a finite sequence of corrected pullbacks.

\begin{partresult}[Corrected pullbacks stay bounded, Theorem~\ref{d:corrected}]
\resultlinks{maximum}
Let $\alpha_N\in Z(\R)$. Write $A_{\phi_n}$ for the pullback by
the diffeomorphic part and put
\[
 \alpha_{n-1}=\Pc_{\ell_n}(A_{\phi_n}\alpha_n-U_n),
 \qquad n=N,\ldots,1 .
\]
Suppose that for each $1\le n\le N$ the field $\alpha_n$ has
compact support in the interval where $\psi_n$ is real.
Then every $\alpha_n$ belongs to $Z(\R)$ and
\[
 M^*(\alpha_0)\le\max\{M^*(\alpha_N),\,\Lambda_\supprad L\}.
\]
The coefficient of the terminal dual size is one, independently
of the number of steps.
\end{partresult}

\resultlinks{pullback}
For a single map $f(x)=\phi(|x|^\ell)$ we can apply the estimate
to successive iterates of the same corrected pullback. Under the
support and critical value conditions of Corollary~\ref{d:onemap},
this gives a Zygmund solution of the twisted cohomological equation
\[
 \alpha(f(x))-f'(x)\alpha(x)=v(x)\qquad (x\in f^{-1}(X)),
\]
where $X$ is the trapped interval and
$v(x)=U(|x|^\ell)\phi'(|x|^\ell)$.

\section*{How to read this part}
The part has one chapter, and it uses the norm only through the
seven properties. Nothing from Part~\ref{part:sign} enters, and the
maps of the sequence need not be related. The estimates on the line
for translated powers use properties 1, 4 and 5. For diffeomorphic
parts close to a family of models we replace property 5 by property 7.
For a holomorphic inverse we use 1, 4 and 6.

What does the norm add? For maps with holomorphic extensions the
infinitesimal pullback argument works with quasiconformal vector
fields. Here there is no holomorphic extension through the critical
point. The bound comes from the contraction of the norm, and the
decay from the quantitative forms of that contraction in the fifth,
sixth and seventh properties. The orders may be real and may change
at every step.
\end{partintro}


\chapter{Infinitesimal pullbacks along sequences of unimodal maps}\label{ch:decay}
\chaptermark{Infinitesimal pullbacks}
\stab{
\isym{M Omega}{M_\Omega}\isym{M}{M}\isym{M}{M^*}\isym{L}{\mathcal L}\isym{C eq}{C_{\rm eq}}\isym{f n}{f_n}\isym{ell n}{\ell_n}\isym{c n}{c_n}\isym{a n}{a_n}\isym{P n}{P_n}\isym{P n}{\Pc^{(n)}}\isym{J}{J}\isymdef{Z J}{Z(J)}\isymdef{z J}{z(J)}\isymdef{Omega u}{\Omega_u}\isym{Theta}{\Theta}\isym{q Theta}{q_\Theta}\isym{T H ell c}{\T^\HH_{\ell,c}}\isym{R}{\supprad}\isym{D R}{D_\supprad}\isym{q R}{[q]_\supprad}\isym{B R q}{\Bnd_\supprad(q)}\isym{O}{O}\isym{theta O}{\vartheta(O)}\isym{F}{F}\isym{kappa R}{\kappa_\supprad}\isym{c R}{c_\supprad}\isym{phi n}{\phi_n}\isymdef{phi n}{\phi_{*,n}}\isymdef{g n}{g_{*,n}}%
$M_\Omega,\ M,\ M^*$ & In this chapter, any norm with the seven properties of Section~\ref{d:sevensec}, its instance $M=M_\HH$ on the half-plane and the dual size of a field.\\
$\mathcal L,\ C_{\rm eq}$ & The set of critical orders at which the properties are assumed and the constant of the comparison with area.\\
$f_n,\ \ell_n,\ c_n,\ a_n$ & The map $a_n|x|^{\ell_n}+c_n$ at step $n$, its order, its critical value and its affine coefficient.\\
$P_n,\ \Pc^{(n)}$ & The pullback of fields by $f_n$, centered at the critical value, and the product $P_1\cdots P_n$.\\
$J,\ Z(J),\ z(J),\ \Omega_u$ & A compact interval containing zero, the Zygmund class and the little Zygmund class on it, and the modulus of the second differences of a field $u$.\\
$\Theta,\ q_\Theta,\ \T^\HH_{\ell,c}$ & A test, its differential and the transfer on $A^1(\HH)$ for the critical value $c$.\\
$\supprad,\ D_\supprad,\ [q]_\supprad,\ \Bnd_\supprad(q)$ & A positive number, the rectangle $|x|<\supprad$, $0<y<1$, the local size \eqref{localsize} and the size \eqref{sm:BR} on translated rectangles.\\
$O,\ \vartheta(O)$ & The set omitted by an inverse and its weighted area \eqref{theta}.\\
$F,\ \kappa_\supprad,\ c_\supprad$ & The function of property 5 and the constants of properties 5, 6 and 7.\\
$\phi_n,\ \phi_{*,n},\ g_{*,n}$ & The diffeomorphic part at step $n$, its model and the inverse of the model.\\
}
\index[subject]{infinitesimal pullback argument}\index[subject]{cohomological equation!corrected pullbacks}%
Chapter~\ref{ch:answer} bounds a long product of pullbacks. Such a
product does not increase the dual size of a field. In general no more
is true, since every centered pullback fixes the Zygmund field
$x\log|x|$ (Remark~\ref{p:fixed}). So some regularity is needed. In this
chapter the orders, the critical values and the diffeomorphic parts may change
at every step. We show that the pullbacks of regular fields are
summable, that the pullbacks of fields of the little Zygmund class
tend to zero, and that the corrected pullbacks which solve the
equation $\alpha_n\circ f_n-f_n'\alpha_{n-1}=v_n$ stay bounded.

About the norm these arguments use the seven properties of
Section~\ref{d:sevensec}, and nothing else. The norm
of Chapter~\ref{ch:conformal} has all seven at every real order from
four on (Theorem~\ref{d:Mseven}). We do not use its definition. Each
statement of the chapter says which of the properties it uses.
Properties 5, 6 and 7 are used only here, with one norm and the same
constants at all the orders of a product.

There are three main results. Theorem~\ref{d:th:sequence} treats
powers followed by affine maps. It uses properties 1, 4 and 5.
Theorems~\ref{d:th:B} and~\ref{d:th:C} treat smooth diffeomorphic parts close to
a family of models whose inverses omit a set of positive area. They
use properties 1, 4 and 7. Sections~\ref{d:statsec}--\ref{d:decaysec}
give the estimates on the whole line for translated powers. The last
sections, from Section~\ref{d:factorsec} on, treat diffeomorphic parts with a
holomorphic inverse. Their main estimates use properties 1, 4 and 6.

\leanstep{The structure \leanid{FoldBasis} carries properties 1
and 4, with the weak inequality. For translated powers
\leanid{FoldFamily} adds property 5. For holomorphic inverses
\leanid{RestrictionFamily} adds property 6 to the same basis.
For smooth perturbations \leanid{SevenOn} requires property 7
only on the family of models in question.}

\section{Compositions of folding maps and affine maps}\label{d:sec:affine}
Can both the order and the affine diffeomorphic part vary? On a nondegenerate
compact interval $J$ containing zero, take
\[
 f_n(x)=a_n|x|^{\ell_n}+c_n,\qquad f_n(J)\subset J,\qquad
 \ell_n\ge4,\quad a_n\ne0,\quad n\ge1 .
\]
The orders are real. To pull a field back from time $n$ to time
$n-1$, subtract its value at the critical value $c_n$. Write
\[
 P_nu(x)=\frac{u(f_n(x))-u(c_n)}{f_n'(x)}\quad(x\ne0),
 \qquad P_nu(0)=0,\qquad \Pc^{(n)}=P_1\cdots P_n .
\]
Here $P_n$ acts first. Thus $\Pc^{(n)}$ brings a field at time $n$
back to time zero along $f_n\circ\cdots\circ f_1$.

For a continuous field $u$ on $J$ measure its second differences by
\[
 \Omega_u(h)=\sup_{\substack{0<t\le h\\x-t,x+t\in J}}
       \frac{|u(x-t)-2u(x)+u(x+t)|}{t},\qquad
 \|u\|_{Z(J)}=\|u\|_{\infty,J}+\underbrace{\Omega_u(|J|)}_{[u]_{Z(J)}} .
\]
The little Zygmund space $z(J)$ consists of the fields in $Z(J)$
for which $\Omega_u(h)\to0$ as $h\downarrow0$.

\begin{theorem}[Changing the order and the affine diffeomorphic part]\label{d:th:sequence}
\leancurrent{mapping/Universality/TerminalPowers,mapping/Universality/MeanProducts,mapping/Universality/ChordProducts,mapping/Universality/RegularProducts,mapping/Universality/SmoothRemainder}
Assume properties 1, 4 and 5, with $\ell_n\in\mathcal L$ for every\index[subject]{centered pullback!varying critical order}
$n$. Suppose
\[
 \boxed{\displaystyle \Lambda=\sup_{n\ge1}
           \frac{\big|\log |a_n|\big|}{\ell_n}<\infty.}
\]
Then $\|\Pc^{(n)}u\|_{Z(J)}\le C\|u\|_{Z(J)}$ for all $u\in Z(J)$.
For $u\in z(J)$ we have
\[
 \boxed{\displaystyle
 \|\Pc^{(n)}u\|_{\infty,J}\to0,\qquad
 \left\|\frac1N\sum_{n=1}^N\Pc^{(n)}u\right\|_{Z(J)}
 \le C\left(\Omega_u(N^{-1/6})+\frac{\|u\|_{\infty,J}}N\right)\to0.}
\]
For regular fields $U_n$ on $J$ with $L=\sup_n\|U_n\|_{C^7(J)}<\infty$,
the series $\sum_{n\ge1}|\Pc^{(n)}U_n|$ converges uniformly on $J$ and
for all real coefficients $e_n$,
\begin{equation}\label{d:eq:fullsigned}
 \left\|\sum_{n=1}^N e_n\Pc^{(n)}U_n\right\|_{Z(J)}
 \le C L\max_{1\le n\le N}|e_n| .
\end{equation}
In particular $e_n=1/N$ gives a bound of $CL/N$ for the mean.
We may use $C^{6,\sigma}$ for $1/2<\sigma\le1$, with $\sigma=1$ denoting a Lipschitz sixth derivative.
The constant depends only on $\Lambda$, an upper bound for
$\max_J|x|$, the norm constants and, when used, $\sigma$.
\end{theorem}

\section{The cohomological equation along a sequence of maps}\label{d:sec:setup}\index[subject]{cohomological equation!along a sequence of maps}
The order of the product matters. We fix the time $k$ at which
we want to solve the equation, prescribe a field at a later time
$N$ and pull it back to $k$. Increasing $N$ adds a map at the far
end of the orbit.

Let $f_n$ map a common compact interval containing zero into itself,
with its only critical point at zero. Let $v_n$ be the perturbation
at step $n$. To prescribe values along the critical orbits, choose
sets $E_j$ containing zero with $f_n(E_{n-1})\subset E_n$. The
smallest choice starts with $E_0=\{0\}$ and uses
\[
 E_n=\{0\}\cup f_n(E_{n-1}) .
\]
If all maps are equal we may instead use the same closed critical
orbit at every time. We call fields $u_j$ on the interval \dfn[compatible fields]{compatible} if $u_j(0)=0$ and
\begin{equation}\label{d:eq:compat}
 u_n\circ f_n-f_n'u_{n-1}=v_n\quad\text{on }E_{n-1},\qquad n\ge1 .
\end{equation}
Only the values on the indicated sets enter this condition.

At time $N$ put $\alpha_N^{(N)}=u_N$. For $n=N,\ldots,1$, put
$\alpha_{n-1}^{(N)}(0)=0$ and
\begin{equation}\label{d:eq:back}
 \alpha_{n-1}^{(N)}(x)=
 \frac{\alpha_n^{(N)}(f_n(x))-v_n(x)}{f_n'(x)}\qquad(x\ne0).
\end{equation}
Backward induction in \eqref{d:eq:compat} gives
$\alpha_k^{(N)}|_{E_k}=u_k|_{E_k}$. Our aim is to construct fields
$\alpha_k$ with this trace satisfying
\begin{equation}\label{d:eq:system}
 \alpha_n\circ f_n-f_n'\alpha_{n-1}=v_n
 \quad\text{on the entire interval},\qquad n\ge1.
\end{equation}

\subsection*{Where the estimates come from}
Theorem~\ref{d:th:sequence} treats affine diffeomorphic parts. Its proof is in
Section~\ref{d:sec:scale}, where we also apply it to
\eqref{d:eq:system}. Theorems~\ref{d:th:B} and~\ref{d:th:C}
treat smooth diffeomorphic parts near a possibly infinite family of models.
The first bounds all finite pullbacks. The second removes the
terminal norm by averaging with weights determined by the omitted
areas. Section~\ref{d:sec:rates} gives conditions in terms of those
areas alone. The example in Section~\ref{d:sec:two} shows why two
points of the trace already deserve some care.

All three proofs use only the properties of
Section~\ref{d:sevensec} and the test identities of
Chapters~\ref{ch:pullback} and~\ref{ch:answer}. The verification of
property~7 for the norm of Chapter~\ref{ch:conformal} is
Theorem~\ref{smooth}. The corollaries for a single map start in
Section~\ref{d:sec:single}.

\section{The area omitted by the inverse}\label{d:sec:propertyseven}\index[subject]{omitted area}
For a translated power the inverse of the diffeomorphic part maps the upper
half-plane $\HH$ onto itself. There we use property~5. For a
holomorphic injection $g:\HH\to\HH$ put $O=\HH\setminus g(\HH)$.
We measure the omitted set by its weighted area $\vartheta(O)$ of
\eqref{theta}. It is positive exactly when $O$ has positive area and
is at most $\vartheta(\HH)=4/15$. The weight fixes the scale at $\ii$.

For smooth diffeomorphic parts we use the size $\Bnd_\supprad(q)$ of
\eqref{sm:BR} on the translated rectangles $B_t=D_\supprad+\ii t$,
and the pullback of area $\Psi^\natural|q|=(|q|\circ\Psi)J_\Psi$ by
a diffeomorphism $\Psi=g+H$, as in property~7. We call $g$ a \dfn{model inverse} if it satisfies the hypotheses of that
property: it is a holomorphic injection of $\HH$ into itself with
$\vartheta(O)>0$ which continues analytically through an open real
interval $\realrange$, with real values and positive derivative.

\subsection*{The norm assumptions for smooth diffeomorphic parts}
We use conformal and reflection invariance (property~1),
nonexpansion on symmetric tests (property~4) and property~7.
All models and orders use the same norm. Recall that it is solid,
monotone in the modulus, and comparable with the area on holomorphic
differentials by \eqref{d:area}. For the norm of
Chapter~\ref{ch:conformal}, property~7 is Theorem~\ref{smooth}.

\section{Perturbations of the diffeomorphic parts}
Fix $I=[-1,1]$ and $K=[-b,b]$ with $b>1$. For a function $w$ on
a compact interval use the Dini norm
\[
 \|w\|_{j,\mathrm D}=\|w\|_{C^j}+
 \int_0^1\omega_{w^{(j)}}(s)\,\frac{\dd s}{s},
\]
where $\omega$ is the modulus of continuity. A model $\phi_*:[0,1]\to I$
has $\phi_*'>0$, $\phi_*(1)=1$ and inverse $g_*$ as in property~7,
with $\realrange_*\supset K$. Give it a minimum real order $\ell_*\ge4$
such that
\begin{equation}\label{d:eq:fit}
                        g_*(b)<b^{\ell_*}.
\end{equation}
For one model, $\ell_*\phi_*'(1)>1$ suffices if $b$ is close to one.
Assume property~4 for all orders used and property~7 for all the
model inverses.

\begin{theorem}[Independent perturbations of an arbitrary family]\label{d:th:B}
\leancurrent{mapping/Universality/IndependentModels,mapping/Universality/FiniteTerminals,mapping/Universality/BudgetStep,mapping/Universality/LiftedBranch,mapping/Universality/StateLift,mapping/Universality/StateExtension,mapping/Universality/CompatibleTraces}
Let $\mathfrak F$ be any family of such models for the same $b$.\index[subject]{diffeomorphic part!independent perturbations}
There is a radius $\varepsilon(\phi_*)>0$ for each model. At step $n$ choose
any $\phi_{*,n}\in\mathfrak F$, any allowed $\ell_n\ge\ell_{*,n}$,
and any $\phi_n:[0,1]\to I$ satisfying
\[
 \phi_n'>0,\quad\phi_n(1)=1,\qquad
 \boxed{\|\phi_n-\phi_{*,n}\|_{6,\mathrm D}<\varepsilon(\phi_{*,n}).}
\]
Let $g_{*,n}$ be the model inverse. We measure its omitted area
and the length of the model image by
\[
 \vartheta_n=\vartheta(\HH\setminus g_{*,n}(\HH)),\qquad d_n=1-\phi_{*,n}(0).
\]
Set $Q_n(x)=|x|^{\ell_n}$, $f_n=\phi_n\circ Q_n$ and
$v_n=W_n\circ Q_n$ with $W_n\in C^{5,\mathrm D}([0,1])$. Suppose
the fields $u_j$ vanish at zero, are compatible as in \eqref{d:eq:compat} and
\[
 A=\sup_{j\ge0}\|u_j\|_{Z(I)}<\infty,\qquad
 \boxed{L=\sup_{n\ge1}\frac{\|W_n\|_{5,\mathrm D}}{d_n\vartheta_n}<\infty.}
\]
Then the pullbacks in \eqref{d:eq:back} satisfy
\[
 \|\alpha_k^{(N)}\|_{Z(I)}\le C\big(\|u_N\|_{Z(I)}+L\big)
               \qquad(0\le k\le N).
\]
Along one subsequence of terminal times they converge uniformly
for each fixed $k$ to a solution of \eqref{d:eq:system} with the
prescribed traces and $\sup_k\|\alpha_k\|_{Z(I)}\le C(A+L)$.
Here $C$ depends only on $b$ and the common norm constants.
\end{theorem}

\begin{remark}
If $\phi_{*,n}(0)\le0$ for all $n$, then $d_n\ge1$ and we may use
$L=\sup_n\|W_n\|_{5,\mathrm D}/\vartheta_n$. If instead $d_n\ge d_{\min}>0$, the same choice works with a constant
depending also on $d_{\min}$. See Section~\ref{d:sec:rates} for an estimate
using only omitted areas even when $d_n\to0$.
\end{remark}

\section{Decay of the terminal vector field}
When the omission is small it can pay for only a small share of
the terminal data. Give time $n$ weight $\omega_n=d_n\vartheta_n$.
If $\inf_n d_n>0$ we can use $\omega_n=\vartheta_n$ instead. We include
ordinary means by allowing other weights as well.

\begin{theorem}[Decay of the terminal contribution]\label{d:th:C}
\leancurrent{mapping/Universality/TerminalDecay,mapping/Universality/TerminalLimit,mapping/Universality/SameForcing,mapping/Universality/TerminalAverages,mapping/Universality/FrequentLimit,mapping/Universality/WeightedGap,mapping/Universality/AlternatingVisits,mapping/Universality/FifthApproximation,mapping/Universality/FifthRate}
Under the hypotheses of Theorem~\ref{d:th:B}, choose $0<\omega_n\le1$.\index[subject]{infinitesimal pullback argument!terminal field}
Let $T_{k,N}=\sum_{n=k+1}^N\omega_n$ be the total weight after $k$
up to $N$. For approximants $w_n\in C^{5,\mathrm D}(I)$ put
\[
 \eta=\sup_{n\ge1}\|u_n-w_n\|_{Z(I)},\qquad
 B=\sup_{n\ge1}\frac{\omega_n\|w_n\|_{5,\mathrm D}}{d_n\vartheta_n}.
\]
No trace conditions are imposed on $w_n$. If $\eta,B$ are finite,
then for $0\le k<N$ and $T=T_{k,N}$,
\begin{equation}\label{d:eq:meanC}
 \boxed{\displaystyle
 \left\|\frac1T\sum_{n=k+1}^N\omega_n\alpha_k^{(n)}\right\|_{Z(I)}
       \le C\left(L+\eta+\frac BT\right).}
\end{equation}
Suppose $\sum_n\omega_n=\infty$ and $\eta$ can be made arbitrarily
small with $B$ finite for each approximation. For every fixed $k$
the means converge uniformly on $I$ to a field $\alpha_k$, and
\[
 \sum_{\substack{n>k\\
       \|\alpha_k^{(n)}-\alpha_k\|_\infty\ge\delta}}\omega_n<\infty
       \qquad(\delta>0).
\]
These fields solve \eqref{d:eq:system}, have the prescribed traces,
are independent of the terminal representatives for the chosen
weights and satisfy
\[
 \boxed{\sup_{k\ge0}\|\alpha_k\|_{Z(I)}\le CL.}
\]
If $\inf_n\omega_n>0$, the pullbacks themselves converge uniformly.

For $\omega_n=d_n\vartheta_n$ the approximation hypothesis follows from
$\Omega(h)=\sup_{n\ge1}\Omega_{u_n}(h)\to0$ as $h\downarrow0$.
For $T\ge1$ the left side of \eqref{d:eq:meanC} is then at most
\[
 CL+C\left(\Omega(T^{-1/5})+\frac AT\right).
\]
The same holds for $\omega_n=\vartheta_n$ if $d_n$ are bounded below
away from zero, with constants also depending on this bound.
\end{theorem}

\begin{remark}
For uniformly smooth data take $w_n=u_n$ and $\omega_n=d_n\vartheta_n$.
Their cost in the mean is $CB/T$. With $\omega_n=1$, we recover
the ordinary means whenever the corresponding $B$ is finite.
\end{remark}

\section{The two theorems on the line}\label{d:statsec}
How much does a smooth correction contribute after many pullbacks
by translated powers? Take $f(x)=|x|^\ell+c$ and the pullback
$P_{\ell,c}$ of \eqref{d:Pdef}, centered at the critical value. For
$c=0$ the field $x\log|x|$ is fixed. Thus some control at infinity
is essential. We assume that the corrections are smooth and have
bounded support. Even the location of the support may change at
every step. From here to Section~\ref{d:p:sec:interval} we assume
properties 1, 4 and 5.

Fix arbitrary real numbers $\ell_n\in\mathcal L$ and $c_n\in\R$ for $n\ge1$.
Write $P_n=P_{\ell_n,c_n}$, $\mathcal P^{(0)}=\id$ and
$\Pc^{(n)}=P_1\cdots P_n$. The rightmost operator acts first.
Recall from Section~\ref{d:pairsec} the space $C^7_\supprad$ of real
$C^7$ fields on $\R$ supported in $[-\supprad,\supprad]$, and its
norm. We allow $U_n(\cdot+a_n)\in C^7_\supprad$ for any centers
$a_n\in\R$. Put $L=\sup_{n\ge0}\|U_n\|_{C^7}$.
A test $\Theta=\sum_j\beta_j\delta_{x_j}$ is a finite real linear combination
of evaluations killing affine fields. Its differential is
$q_\Theta(z)=\sum_j\beta_j/(z-x_j)$. For the second difference
$\Theta_0=\delta_{-1}-2\delta_0+\delta_1$ we have
$M(q_{\Theta_0})=\pi C_0$, by our convention in
Section~\ref{d:sevensec}. We use the constant
\[
 K_\supprad =250\sqrt \supprad /\kappa_\supprad  .
\]
\begin{theorem}[Summability]\label{d:sum}
\leancurrent{mapping/Universality/MovingFields,mapping/Universality/FoldFamily,mapping/Universality/MovingRectangles,mapping/Universality/RegularPairing,mapping/Universality/DifferenceSums}
If $L<\infty$, then for every test $\Theta$,\index[subject]{summability!translated powers}
\[
 \boxed{\displaystyle \sum_{n\ge0}|\Theta(\Pc^{(n)} U_n)|\le K_\supprad  L\,M(q_\Theta).}
\]
In particular, for each $x\in\R$ and $r>0$,
\begin{equation}\label{d:sumeq}
 \sum_{n\ge0}\frac{|\Delta_r^2(\Pc^{(n)} U_n)(x)|}{r}\le\pi C_0 K_\supprad  L.
\end{equation}
Here $\Delta_r^2 v(x)=v(x+r)-2v(x)+v(x-r)$. All finite sums with
real coefficients of modulus at most one have Zygmund seminorm at most
$\pi C_0K_\supprad  L$.
\end{theorem}
\begin{theorem}[Decay]\label{d:decay}
\leancurrent{mapping/Universality/MovingDecay,mapping/Universality/MovingFields,mapping/Universality/SummedFields,mapping/Universality/CompactTails}
If $L\le1$, then\index[subject]{translated powers!decay}
\[
 \sup_{x\in\R}\sum_{n\ge0}|(\Pc^{(n)} U_n)(x)|\le 2+4\pi C_0K_\supprad ,
 \qquad
 \lim_{N\to\infty}\sup_{x\in\R}\sum_{n\ge N}|(\Pc^{(n)} U_n)(x)|=0 .
\]
\end{theorem}
In \eqref{d:sumeq} the triple of points stays fixed while we sum. The
conclusion about tails concerns values on the line.

\section{A quantity which decreases along the sequence}\label{d:p:sec:idea}
Pass the pullbacks from fields to tests. By Lemma~\ref{d:nonexp},
$\T^\HH_{\ell,c}\,q_\Theta=q_{\Theta\circ P_{\ell,c}}$ and
$M(\T^\HH_{\ell,c}\,q)\le M(q)$. We use these identities and the
boundary pairing independently of any particular choice of norm.

Write $\Theta_n=\Theta\circ\Pc^{(n)}$ and $q_n=q_{\Theta_n}$. Thus
\[
 q_0=q_\Theta,\qquad q_{n+1}=\T^\HH_{\ell_{n+1},c_{n+1}}q_n,
 \qquad \Theta(\Pc^{(n)} U_n)=\Theta_n(U_n).
\]
The issue is how to add the local sizes of these differentials over
all times. We keep the same $F$ at the two ends of every step.

\begin{proposition}[Summing the local sizes]\label{d:local}
\leancurrent{mapping/Universality/MovingRectangles,mapping/Universality/FoldFamily}
For every $q_0\in A^1(\HH)$ and every such sequence,\index[subject]{local size!summability}
\begin{equation}\label{d:p:eq:drop}
 \kappa_\supprad \sum_{n=0}^{N-1}\sup_{a\in\R}[q_n(\cdot+a)]_\supprad +F(q_N)
 \le F(q_0)\le M(q_0).
\end{equation}
\end{proposition}
\begin{proof}
In \eqref{d:fifth} the two values of $F$ are independent of $a$.
Take the supremum at each step and sum. All intermediate terms cancel.
\end{proof}

\begin{corollary}[Escape from the rectangle]\label{d:rect}
\leancurrent{mapping/Universality/MovingRectangles}
For arbitrary $a_n\in\R$ we have
\begin{equation}\label{d:p:eq:rect}
 F(q_N)+\frac{\kappa_3}{\sqrt6}
 \int_{D_3} y^6\sum_{n=0}^{N-1}|q_n(z+a_n)|\dA(z)\le M(q_0).
\end{equation}
\end{corollary}
\begin{proof}
Use Cauchy--Schwarz and $|D_3|=6$ in \eqref{d:p:eq:drop}.
\end{proof}

\begin{remark}
The final term here is $F(q_N)$. Property 2 bounds the norm of a
restriction by $M(q_N)$. It provides no comparison with the smaller
quantity $F(q_N)$ that we could use to replace the final term.
\end{remark}

\section{Two ways of following the test}
An observation of the local size is different from an observation
of cancellation. The following estimate from properties 1, 3 and 4
illustrates the difference.

For each $n$ put $p_n=q_n$. We reflect the input about the critical
point, which is zero. By \eqref{s:TH} the translation by the critical
value acts on the output. Put
$p_n^\#(z)=\overline{p_n(-\bar z)}$ and put
\[
 s_n=\frac{p_n+p_n^\#}{2},\qquad
 g_n^2=\left(\frac{|p_n|+|p_n^\#|}{2}\right)^2-|s_n|^2,\qquad g_n\ge0.
\]
The function $g_n$ measures the loss of alignment under reflection.
The next fold sees only $s_n$. Define
\[
 a_n=M(q_n),\qquad b_n=M(g_n),\qquad
 H_n(x)=M\big(\sqrt{|s_n|^2+xg_n^2}\big).
\]
Solidity ensures finiteness for every $x\ge0$. Scalar concavity makes
$H_n$ concave. The operator $\T^\HH_{\ell_{n+1},0}$ takes the same value on
$p_n$ and on $s_n$, by Lemma~\ref{p:mirror}. So translation
invariance and nonexpansion give $a_{n+1}\le H_n(0)$. Reflection
invariance and the triangle inequality give $H_n(1)\le a_n$. Monotonicity gives $t b_n\le H_n(t^2)$ for $t\ge1$.

\begin{lemma}[Squares of the reflection gaps]\label{d:squares}
\leancurrent{mapping/Universality/PlaneGap,mapping/Universality/PlaneMirror,mapping/Universality/InputReflection,mapping/Universality/ScalarReflection}
Under these assumptions $\sum_{n\ge0}b_n^2\le2a_0^2$.
\end{lemma}
\begin{proof}
For a fixed $n$ write $a=a_n$, $b=b_n$ and $d=H_n(0)$. For $t\ge1$
the chord from zero to one gives
\[
 tb\le H_n(t^2)\le d+t^2(a-d).
\]
If $b>0$ take $t=(a+d)/b\ge1$. Then
$ab^2\le(a+d)^2(a-d)\le2a(a^2-d^2)$. The conclusion
$b_n^2\le2(a_n^2-a_{n+1}^2)$ also holds if $b=0$. Sum over $n$.
\end{proof}

\begin{remark}[A symmetric test]\label{d:gap}
The nonzero test differential
\[
 q(z)=\frac{2}{z^2-1}-\frac{2}{z^2-4}
\]
satisfies $q^\#=q$. Its reflection gap vanishes while $[q]_\supprad >0$.
This explains the role of a separate estimate for the local size.
\end{remark}

\subsection*{Why this helps with infinitesimal pullbacks}
For a fixed translated power write $P=P_{\ell,c}$. Suppose we want
to bound $\alpha_{n+1}=P(\alpha_n-U)$ uniformly. The expansion
\[
 \alpha_n=P^n\alpha_0-\sum_{j=1}^n P^jU
\]
separates the terminal field from the corrections.
Lemma~\ref{d:nonexp} and duality bound the first term. To handle the
second one we will pair a regular field with a differential on its
support. This is precisely where \eqref{d:p:eq:drop} enters.

\section{The proof of summability}\label{d:sumproofsec}
Recall from Section~\ref{d:sevensec} the dual size $M^*$ of a field,
the functional $\Gamma_v$ on $A^1(\HH)$ and the comparison
\eqref{d:dualcomp} with the Zygmund seminorm. Lemma~\ref{d:pairing}
bounds the value of a test on a field of $C^7_\supprad$ by the local
size of its differential, and Proposition~\ref{d:local} adds the
local sizes over all times.

\begin{proof}[Proof of Theorem~\ref{d:sum}]
At time $n$ shift the poles of $\Theta_n$ from $x_j$ to $x_j-a_n$
and replace $U_n$ by $U_n(\cdot+a_n)$. The value of the test is
unchanged, while its differential becomes $q_n(\cdot+a_n)$.
Lemma~\ref{d:pairing} and Proposition~\ref{d:local} give
\[
 \sum_{n\ge0}|\Theta(\Pc^{(n)} U_n)|
 \le 250\sqrt \supprad \,L\sum_{n\ge0}[q_n(\cdot+a_n)]_\supprad 
 \le \frac{250\sqrt \supprad }{\kappa_\supprad }\,L\,M(q_\Theta).
\]
The last coefficient is $K_\supprad  L$. The normalized second difference
has norm $\pi C_0$ by translation and dilation invariance. This gives
\eqref{d:sumeq} and the assertion about signed sums.
\end{proof}
\begin{remark}[A single rectangle suffices]
There is a second proof using just the moving version of \eqref{d:p:eq:rect}.
Cover $D_\supprad $ up to vertical lines by $\lceil \supprad /3\rceil$ translates
$d+D_3$. For each such $d$, \eqref{d:p:eq:rect} gives
\[
 \sum_{n\ge0}\int_{a_n+d+D_3}y^6|q_n|\dA
 \le(\sqrt6/\kappa_3)M(q_0).
\]
Thus $548\sqrt6\,\lceil \supprad /3\rceil/(\pi\kappa_3)$ also works in
Theorem~\ref{d:sum}, by the integral bound in Lemma~\ref{d:pairing}.
This grows at most linearly with $\supprad $. We may move the observation
rectangle in property 5 without translating the input to
the folding map.
\end{remark}

There is also some room in the seven derivatives of the model
corrections. The rectangle measures an $L^2$ norm. We can pair it
with another $L^2$ norm, keeping track of the width of each band
above the real line.

\begin{lemma}[A half derivative in the correction estimate]\label{d:p:five:sob}
\leancurrent{mapping/Universality/SevenRays,mapping/Universality/RayBoundary,mapping/Universality/SquarePairing,mapping/Universality/RayEnergy,mapping/Universality/SobolevField,mapping/Universality/DifferenceSymbol,mapping/Universality/SymbolIntegral,mapping/Universality/SobolevRows,mapping/Universality/SobolevPairing}
For a real field $U$ supported in $[-\supprad ,\supprad ]$ and belonging to the
Sobolev space $H^{13/2}(\R)$, one has
\[
 |\Gamma_U(q)|\le C\|U\|_{H^{13/2}}[q]_{\supprad +1}
 \qquad(q\in A^1(\HH)).
\]
Here $\|U\|_{H^{13/2}}^2=\int_\R(1+\xi^2)^{13/2}|\widehat U(\xi)|^2
\dd\xi$ with the unitary Fourier transform and phase $-x\xi$.
\end{lemma}
\begin{proof}
Choose a smooth complex kernel $\rho$ supported in $(-1,1)$ with
$\int t^j\rho(t)\dd t=\ii^j$ for $0\le j\le6$. Multiply a nonnegative
bump by a polynomial of degree at most six and solve the moment
system. Its matrix is positive definite by integration of squares.
For $y>0$ set
\[
 V_0(x+\ii y)=\int \rho(t)U(x+ty)\dd t,\qquad
 m(s)=\int \rho(t)e^{\ii st}\dd t.
\]
The trace is $U$ and the moments give $m(s)=e^{-s}+O(s^7)$ at zero.
In the horizontal Fourier variable $\xi$ the derivative
$\bar\partial V_0$ has multiplier
$\ii\xi(m+m')(y\xi)/2$. Since $m+m'=O(s^6)$ at zero and is rapidly
decreasing at infinity, Plancherel and $s=y|\xi|$ give
\[
 \int_\HH y^{-12}|\bar\partial V_0|^2\dA
 \le C\int_\R|\xi|^{13}|\widehat U(\xi)|^2\dd\xi .
\]
Multiply by the vertical cutoff of Lemma~\ref{d:pairing}. Its
derivative contributes at most $C\|U\|_2^2$ to the squared integral
since $y\ge1/2$ there and $\|V_0(\cdot+\ii y)\|_2\le\|\rho\|_1\|U\|_2$.
The resulting extension is $C^1$ by Sobolev embedding and vanishes
off the closure of $D_{\supprad +1}$. The boundary pairing and
Cauchy--Schwarz give the claim.
\end{proof}

\begin{remark}[Which field carries this norm?]
With property 6 we may therefore assume
$\|U_n\|_{H^{13/2}}\le L\vartheta_n$ with support in $[-\supprad ,\supprad ]$ in
Theorems~\ref{d:factorsum} and~\ref{d:corrected}, replacing $\Lambda_\supprad $ by
$C/c_{\supprad +1}$. In Theorem~\ref{d:sum} use the same Sobolev bound $L$
on the translated fields and take $K_\supprad =C/\kappa_{\supprad +1}$.
By the fractional Sobolev criterion this includes $C^{6,\beta}$ with $\beta>1/2$ on a common compact
support. The integral of squared increments of $U^{(6)}$ divided by
the squared increment length is then finite, since
$\int_0^1 t^{2\beta-2}\dd t<\infty$. These estimates concern the corrections in the model coordinate.
\end{remark}

\section{From second differences to values}\label{d:decaysec}
Second differences leave the affine part undetermined. The first
pullback will give two values that fix this ambiguity, and
Lemma~\ref{d:zyg} then bounds the field.

\begin{proof}[Proof of Theorem~\ref{d:decay}]
Set $H=\pi C_0 K_\supprad $ and $A=2+4H$. For $N\ge0$ put
\[
 Y_N(x)=\sum_{n=0}^{N}|(\Pc^{(n)} U_n)(x)|,\qquad
 V_N=\sum_{n=0}^N\varepsilon_n\Pc^{(n)} U_n,\qquad \varepsilon_n=\pm1 .
\]
The finite sums are continuous by \eqref{d:foldtranspose} and
translation. We have
$[V_N]_Z\le H$. We prove $Y_N\le A$ by induction for all sequences.
The case $N=0$ is clear. For $|x|\ge2$ the first pullback gives
\[
 |P_1 v(x)|\le
 \frac{|v(|x|^{\ell_1}+c_1)|+|v(c_1)|}{\ell_1|x|^{\ell_1-1}} .
\]
Apply induction to the sequence starting at $U_1$ with first operator
$P_2$. The denominator is at least four, so $Y_N(x)\le1+A/2$.
For $|x|<2$ choose the signs giving $V_N(x)=Y_N(x)$. Apply the first
estimate of Lemma~\ref{d:zyg} on $[-2,2]$ to obtain
$Y_N(x)\le1+A/2+2H=A$.

For two fixed points choose the signs of the increments instead. Then
\[
 |Y_N(x+r)-Y_N(x)|\le
 \sum_{n=0}^N|(\Pc^{(n)} U_n)(x+r)-(\Pc^{(n)} U_n)(x)|
 \le r\big(2A+\tfrac12H\log_2(2/r)\big)
\]
for $0<r\le1$. The increasing limit is continuous, so convergence
is uniform on compact intervals. For $|x|\ge2$ the first pullback
bounds the entire sum from $n=1$ onward by $2A/(\ell_1|x|^{\ell_1-1})$.
This tends to zero at infinity and finishes the proof.
\end{proof}

\begin{remark}
By scaling, for any $L<\infty$ and $|\varepsilon_n|\le1$ the series
$\sum_{n\ge0}\varepsilon_n\Pc^{(n)} U_n$ converges absolutely and uniformly.
Passing to the limit at each triple in \eqref{d:sumeq} gives the same
Zygmund bound for its sum. This argument concerns uniform convergence
of the fields. Convergence in the Zygmund seminorm would require
control of the tails simultaneously over all triples.
\end{remark}

\section{Pullbacks on an invariant interval}\label{d:p:sec:interval}
Let us apply the two theorems where the dynamics takes place.
Fix $f(x)=|x|^\ell+c$ with $\ell\in\mathcal L$ and a compact interval
$I=[a,b]$, $a<b$, such that $c\in I$ and $f(I)\subset I$.
For example, take $I=[c,f(c)]$ whenever it is forward invariant.
Formula \eqref{d:Pdef} then defines an operator $P_I$ on fields on
$I$. To compute $P_Iv$ we need only $v(c)$ and the values of $v$ on
$f(I)$. This remains true at every subsequent pullback.

\begin{corollary}[Second differences in the dynamical interval]
\leancurrent{mapping/Universality/IntervalSummation,mapping/Universality/SevenExtension,mapping/Universality/GlueDerivatives,mapping/Universality/EndpointBasis,mapping/Universality/MovingDecay}
Let $v\in C^7(I)$ and $v_n=P_I^nv$. Put $\supprad =1+|I|/2$. There is an\index[subject]{second difference!invariant interval}
absolute constant $C_{\rm ext}$ such that
\begin{equation}\label{d:p:eq:interval}
 \boxed{\displaystyle
 \sup_{\substack{r>0\\x-r,\,x+r\in I}}
 \sum_{n\ge0}\frac{|\Delta_r^2 v_n(x)|}{r}
 \le C_{\rm ext}\,\pi C_0 K_\supprad \|v\|_{C^7(I)}.}
\end{equation}
The series $\sum_{n\ge0}|v_n|$ converges uniformly on $I$.
For any $|\varepsilon_n|\le1$, the same right hand side bounds the
Zygmund seminorm on $I$ of $\sum_{n\ge0}\varepsilon_n v_n$.
\end{corollary}
\begin{proof}
Extend $v$ to the left by its Taylor polynomial of degree seven at
$a$, multiplied by a fixed smooth cutoff in the distance from $a$.
Choose the cutoff equal to one near zero and zero at distances at
least one. Do the same at $b$. The two jets agree with those of $v$
through order seven. The product rule on the two added intervals of
length one gives an extension $U$ with
\[
 \operatorname{supp}U\subset[a-1,b+1],\qquad
 \|U\|_{C^7}\le C_{\rm ext}\|v\|_{C^7(I)}
\]
where $C_{\rm ext}$ depends only on the cutoff.
By induction $(P_{\ell,c}^{\,n}U)|_I=v_n$, independently of the
extension. Apply Theorems~\ref{d:sum} and~\ref{d:decay} with support
center $(a+b)/2$ and restrict to $I$.
\end{proof}

\subsection*{The correction in the infinitesimal pullback}
If $\alpha_{n+1}=P_I(\alpha_n-v)$, then
\[
 \alpha_n=P_I^n\alpha_0-\sum_{j=1}^n v_j .
\]
The second term is now controlled entirely by the data on $I$.
If $\alpha_0$ is the restriction of a Zygmund field on the line,
Lemma~\ref{d:nonexp} and duality control the first
term by the seminorm of any such extension, uniformly in $n$.
In \eqref{d:p:eq:interval} we fix the triple before summing. Moving the
supremum inside the sum would ask for a stronger result.

\section{One change of scale at each time}\label{d:sec:scale}
\subsection*{How small can an affine slope be?}
For $a_n>0$ the condition is $\sup_n|\log a_n|/\ell_n<\infty$.
For example, $a_n=e^{-\ell_n}$ is allowed even if $\ell_n\to\infty$.
If every $f_n$ maps $J$ onto $J$, the condition is automatic.
With $r=\max_{x\in J}|x|$ we have $|a_n|r^{\ell_n}=|J|$ in this case.

\begin{lemma}[Simultaneous normalization]
\leancurrent{mapping/Universality/BoundedScales,mapping/Universality/AffineProducts}
Under the slope condition of Theorem~\ref{d:th:sequence} there are
linear maps $h_j(x)=r_jx$, $j\ge0$, satisfying
\[
 e^{-4\Lambda/3}\le |r_j|\le e^{4\Lambda/3},\qquad
 \widetilde f_n(x)=h_n^{-1}(f_n(h_{n-1}(x)))
               =|x|^{\ell_n}+c_n/r_n .
\]
\end{lemma}
\begin{proof}
We need $|r_{n-1}|^{\ell_n}=|r_n|/|a_n|$. Choose $r_0>0$ and
$\operatorname{sgn}(r_n)=\operatorname{sgn}(a_n)$ for $n\ge1$.
To fix all magnitudes at once, put
\[
 \log |r_j|=-\sum_{k=j+1}^{\infty}
       \frac{\log |a_k|}{\ell_{j+1}\cdots\ell_k}.
\]
The absolute sum is at most $\Lambda\sum_{m\ge0}4^{-m}=4\Lambda/3$.
Separating the first term gives the required recursion. The sign of
$r_n$ cancels the sign of $a_n$.
\end{proof}

The new intervals $J_j=h_j^{-1}(J)$ lie in a fixed bounded interval
and $\widetilde f_n(J_{n-1})\subset J_n$. Write
$H_ju=(u\circ h_j)/r_j$ for the field in the new coordinate.
The chain rule, including the subtraction at the critical value, gives
\[
 H_{n-1}P_n=\widetilde P_nH_n,\qquad
 H_0\Pc^{(n)}=\widetilde P_1\cdots\widetilde P_nH_n ,
\]
where $\widetilde P_n$ is the centered pullback of $\widetilde f_n$.
Only the coordinate changes at the two ends remain. The Zygmund
seminorm is unchanged, and $(H_ju)^{(k)}(x)=r_j^{k-1}u^{(k)}(r_jx)$.

\begin{remark}[Why inclusion alone does not suffice]
Take $J=[-1,1]$, $f_n(x)=e^{-64^n}|x|^4$ and
$u(x)=x\sqrt{\log(e/|x|)}$, with $u(0)=0$.
For a small step $t$ and $|x|\le2t$, subtract $y\sqrt{\log(e/t)}$
on $|y|\le3t$. The error is at most $Ct/\sqrt{\log(e/t)}$
since $s|\log s|$ is bounded on $(0,3]$. Elsewhere use
$|u''(y)|\le C/(|y|\sqrt{\log(e/|y|)})$ on the triple.
Thus $\Omega_u(h)\le C/\sqrt{\log(e/h)}$ for small $h$, so $u\in z(J)$.
Yet $f_n\circ\cdots\circ f_1(x)=s_n|x|^{4^n}$, where $s_0=1$ and
$s_n=e^{-64^n}s_{n-1}^4$. All centerings vanish. At $x=1$ we get
\[
 (\Pc^{(n)}u)(1)=\frac{u(s_n)}{4^n s_n}
 =4^{-n}\sqrt{\log(e/s_n)}\ge2^n .
\]
\end{remark}

\label{d:sec:seqnorm}
\subsection*{Testing a sequence of translated powers}
Work on the line with the normalized maps of the lemma. Write
$\widetilde{\Pc}^{(n)}=\widetilde P_1\cdots\widetilde P_n$ and
$\widetilde{\Pc}^{(0)}=\id$. For a finite real test
$\Theta=\sum_j b_j\delta_{x_j}$ annihilating affine functions put
$q_\Theta(z)=\sum_j b_j/(z-x_j)$. The test identity of Lemma~\ref{d:nonexp}
for the transpose $\T^\HH_{\ell,c}$ of a translated power gives
\[
 q_n=q_{\Theta\circ\widetilde{\Pc}^{(n)}},\qquad
 q_0=q_\Theta,\qquad q_n=\T^\HH_{\ell_n,c_n/r_n}q_{n-1}.
\]

By Lemma~\ref{d:nonexp}, $M(q_n)\le M(q_{n-1})$.
Using the duality \eqref{d:dualcomp} only at the two ends gives
\[
 [\widetilde{\Pc}^{(n)}u]_{Z(\R)}\le C[u]_{Z(\R)} .
\]

Property 5 supplies a single function $0\le F\le M$ and, for each
$\supprad >0$, a common $\kappa_\supprad >0$ for all these orders and all $c\in\R$.
We use its estimate at the origin, with $D_\supprad =(-\supprad ,\supprad )\times(0,1)$,
\[
 F(\T^\HH_{\ell,c}q)+\kappa_\supprad [q]_\supprad \le F(q),\qquad
 [q]_\supprad ^2=\int_{D_\supprad }y^{12}|q|^2\dA .
\]
Thus $\kappa_\supprad \sum_{n=0}^N[q_n]_\supprad \le F(q_0)-F(q_{N+1})\le M(q_\Theta)$.

\begin{lemma}[Summing the tests]
\leancurrent{mapping/Universality/SevenRays,mapping/Universality/RayBoundary,mapping/Universality/SquarePairing,mapping/Universality/RayEnergy,mapping/Universality/HolderRays,mapping/Universality/HolderPairing,mapping/Universality/HolderSums}
For $\supprad >1$ and fields $V_n$ supported in $[-\supprad +1,\supprad -1]$ with
$\sup_n\|V_n\|_{C^{6,\sigma}(\R)}\le L'$, $1/2<\sigma\le1$, we have
\begin{equation}\label{d:eq:puresum}
 \sum_{n\ge0}|\Theta(\widetilde{\Pc}^{(n)}V_n)|
 \le C_{\supprad ,\sigma}L'M(q_\Theta).
\end{equation}
\end{lemma}
\begin{proof}
Here $\sigma=1$ means a Lipschitz sixth derivative, controlled by
the $C^7$ norm. The moment construction of Section~\ref{d:sec:vertical} through
degree six, cut off below height one, extends $V_n$ to $\widehat V_n$
supported in $\overline{D_\supprad }$ with
$|\bar\partial\widehat V_n|\le CL'y^{5+\sigma}$.
The Taylor polynomial extends holomorphically and a differentiated
kernel costs $1/y$ on the remainder of order $6+\sigma$. By the
boundary pairing of Lemma~\ref{a:pairing} and Cauchy--Schwarz,
\[
 |\Theta(\widetilde{\Pc}^{(n)}V_n)|
 \le C L'[q_n]_\supprad \left(\int_0^1 y^{2\sigma-2}\dd y\right)^{1/2}.
\]
The integral is finite and summing proves \eqref{d:eq:puresum}.
\end{proof}

\label{d:sec:seqbounds}
\begin{proof}[Proof of Theorem~\ref{d:th:sequence}, the full norm estimates]
Extend $H_n U_n$ from $J_n$ to a field $V_n$ on the line. Use the
degree-six Taylor polynomial at each endpoint times a fixed cutoff
at distance one. Across each join compare the sixth derivatives to
their common endpoint value. The scale bounds give a common $\supprad $
and $L'\le CL$ in \eqref{d:eq:puresum}, even for short intervals.
Only values on $J_n$ enter the product on $J_0$.
Take $V_0=0$ and $V_n=0$ for $n>N$ in this application.

By homogeneity take $|e_n|\le1$. Applied to a second difference of step $t$,
\eqref{d:eq:puresum} bounds the seminorm on the line of every signed
sum by $CL$, since $M(q_\Theta)=Ct$ by property 1. The same bound
holds starting at any later time. To recover the values, write
\[
 S_j=\sum_{n=j+1}^N e_n\widetilde P_{j+1}\cdots\widetilde P_nV_n,
 \qquad S_{j-1}=\widetilde P_j(e_jV_j+S_j),\quad S_N=0 .
\]
For $|x|\ge2$ the denominator of $\widetilde P_j$ is at least four,
so $|S_{j-1}(x)|\le(\|V_j\|_\infty+\|S_j\|_\infty)/2$.
On any interval of length $d$, the error in replacing a field by
its endpoint chord is at most $d/2$ times its Zygmund seminorm.
Indeed the midpoint errors in successive dyadic subdivisions are
bounded by $d/4,d/8,\ldots$ times that seminorm. On $[-2,2]$
this gives
\[
 \|S_{j-1}\|_\infty\le\tfrac12\|S_j\|_\infty+CL .
\]
Iterate and return by $H_0^{-1}$ to obtain \eqref{d:eq:fullsigned}.
Partial sums of absolute values are pointwise maxima of signed
sums. They are increasing, uniformly bounded and equicontinuous
on $J$, since a bounded Zygmund ball on a fixed interval has a
common modulus of continuity by doubling increments. Their pointwise
limit is therefore continuous, so convergence is uniform by Dini's theorem.

For a single $u\in Z(J)$ subtract its endpoint chord $p$.
The affine part gives $\Pc^{(n)}p(x)=p'x/(\ell_1\cdots\ell_n)$,
bounded in norm by $2\|u\|_\infty/4^n$ since $0\in J$.
Extend $H_n(u-p)$ by successive odd reflections at the endpoints
of $J_n$. Its supremum and seminorm are bounded by $C\|u\|_{Z(J)}$.
For triples crossing a join use the chord from the join to the
farthest point when the diameter is at most $|J_n|$. For larger
triples use the chord error on all of $J_n$.
Every partial product back from time $n$ has bounded seminorm by
the duality bound above. If $w_j$ denotes the field at time $j$ in this
backward iteration, the same argument outside $[-2,2]$ and then
inside by interpolation gives
\[
 \|w_{j-1}\|_\infty\le\tfrac12\|w_j\|_\infty+C\|u\|_{Z(J)} .
\]
Iteration and the change of coordinate $H_0^{-1}$ give the
single product bound.
\end{proof}

\label{d:sec:seqdecay}
\subsection*{The terminal field may also vary}
The estimates above allow a different field at
each terminal time. This will let us prescribe the trace separately
at each level.

\begin{proof}[Proof of Theorem~\ref{d:th:sequence}, the decay estimates]
Let $u_n\in Z(J)$ be uniformly bounded in this norm. Put
$A=\sup_n\|u_n\|_{\infty,J}$ and
$\omega(h)=\sup_n\Omega_{u_n}(h)$. Suppose $\omega(h)\to0$ at zero.
We prove the stronger assertion
\[
 \|\Pc^{(n)}u_n\|_{\infty,J}\to0,\qquad
 \left\|\frac1N\sum_{n=1}^N\Pc^{(n)}u_n\right\|_{Z(J)}
 \le C\left(\omega(N^{-1/6})+\frac A N\right).
\]
For smooth approximants $V_n$, apply the single product estimate to
$u_n-V_n$ and \eqref{d:eq:fullsigned} with $e_n=1/N$ to $V_n$. This gives
\[
 \left\|\frac1N\sum_{n=1}^N\Pc^{(n)}u_n\right\|_{Z(J)}
 \le C\left(\sup_n\|u_n-V_n\|_{Z(J)}
             +\frac1N\sup_n\|V_n\|_{C^7(J)}\right).
\]
Write $w_n=u_n-p_n$ for the remainder after subtracting the
endpoint chord. The chords contribute at most $2A/(3N)$ to the mean.
If $2h\ge|J|$, take $V_n=0$ for $w_n$ since $\|w_n\|_{Z(J)}\le C\omega(h)$.
For $0<h\le1$ with $2h<|J|$, extend $w_n$ by odd reflections.
Its normalized second differences at steps $t\le h$ are bounded on
the line by $C\omega(h)$. A triple crossing a join meets just one.
Continue the chord from the join to the farthest point across the
join. Its error on both sides is at most $2t\omega(h)$ by oddness
and dyadic subdivision on a segment of length at most $2t$.

Convolve $w_n$ with an even smooth mollifier of radius $h$ to get
$V_n$. Symmetry gives $\|V_n-w_n\|_\infty\le Ch\omega(h)$ by averaging
second differences. Use the difference bound for both fields for
steps at most $h$ and the supremum estimate for larger steps. Then
\[
 \|w_n-V_n\|_{Z(J)}\le C\omega(h),\qquad
 \|V_n\|_{C^7(J)}\le Ch^{-6}\omega(h).
\]
For the second bound subtract the chord on $[x-h,x+h]$ inside
the differentiated convolution. For $2\le k\le7$ the kernel kills
affine functions, giving $|V_n^{(k)}(x)|\le Ch^{1-k}\omega(h)$.
Oddness gives zero endpoint values, so Rolle's theorem controls
$V_n'$ and $V_n$ by $\|V_n''\|_\infty$. Apply the approximation
estimate to $w_n$ with $h=N^{-1/6}$ to prove the bound for the mean.

For fixed small $h$, uniform convergence of the absolute series
gives $\|\Pc^{(n)}V_n\|_\infty\to0$. The remaining error has limit
superior at most $C\omega(h)$ by the single product estimate and
the chord bound. Let $h\downarrow0$ and take $u_n=u$ to finish.
\end{proof}

\label{d:sec:affinecor}
\subsection*{The equation for powers and affine maps}
Let $\Pc_{k,n}=P_{k+1}\cdots P_n$ for $k<n$ and
$\Pc_{k,k}=\id$. The estimates for $\Pc^{(n)}$ apply with
the same constants starting at any $k$.

\begin{corollary}[Compatible data for affine diffeomorphic parts]
\leancurrent{mapping/Universality/AffineSolution,mapping/Universality/AffineEquation,mapping/Universality/CompatibleTraces,mapping/Universality/IntervalSelection}
In Theorem~\ref{d:th:sequence} let $L=\sup_n\|U_n\|_{C^7(J)}<\infty$
and $v_n=U_n\circ f_n$. Take compatible fields $u_j$ as in
\eqref{d:eq:compat} with $A=\sup_j\|u_j\|_{Z(J)}<\infty$. Then
\[
 \|\alpha_k^{(N)}\|_{Z(J)}\le C(\|u_N\|_{Z(J)}+L)\qquad(k\le N).
\]
There exists a solution of \eqref{d:eq:system} with these traces and
$\sup_k\|\alpha_k\|_{Z(J)}\le C(A+L)$. If in addition
$\sup_j\Omega_{u_j}(h)\to0$ as $h\downarrow0$, then for each fixed $k$
the fields $\alpha_k^{(N)}$ converge uniformly as $N\to\infty$ to
\[
 \alpha_k=-\sum_{j>k}\Pc_{k,j}U_j,\qquad
 \alpha_k|_{E_k}=u_k|_{E_k},\qquad
 \boxed{\sup_{k\ge0}\|\alpha_k\|_{Z(J)}\le CL.}
\]
\end{corollary}
\begin{proof}
At zero \eqref{d:eq:compat} gives $u_n(c_n)=U_n(c_n)$. As the trace
is preserved, the centering cancels at every step. Thus
\[
 \alpha_k^{(N)}=\Pc_{k,N}u_N-\sum_{j=k+1}^N\Pc_{k,j}U_j .
\]
Theorem~\ref{d:th:sequence} gives the first estimate. At each $k$ the
fields belong to a bounded Zygmund ball. By equicontinuity and
diagonal extraction one subsequence converges uniformly for all
fixed $k$. Pass to the limit in the trace and in \eqref{d:eq:back}
after multiplication by $f_n'$, using \eqref{d:eq:compat} at zero.

With the common little Zygmund modulus the terminal term tends to
zero by Section~\ref{d:sec:seqdecay}. The correction series converges
absolutely and uniformly, and \eqref{d:eq:fullsigned} passes to the
limit by lower semicontinuity.
\end{proof}

\begin{remark}[Which field must be regular?]
For $v_n(x)=W_n(|x|^{\ell_n})$ one needs control of
$U_n(y)=W_n((y-c_n)/a_n)$ on $f_n(J)$. This suffices by the Taylor
extension in Section~\ref{d:sec:seqbounds}, using $C^{6,1}$.
If $a_n\to0$, bounded $C^7$ norms of $W_n$ alone need not give
this control. Even $W_n(t)=t$ gives $U_n'=1/a_n$.
\end{remark}

\section{The role of the vertical translation}\label{d:sec:vertical}\index[subject]{vertical translation}
Recall $\Bnd_\supprad (q)$ from Section~\ref{d:sec:propertyseven}.
On a band $s/2<y<s$, $|x|<\supprad $, $s\le1$, the integral of $|q|$ is
at most $16s^{-4}\Bnd_\supprad (q)$ by taking $t=s/2$. We will also
apply this observation to bands with heights comparable to $s$ in
a fixed small collar, enlarging $\supprad $ once at the outset.

For comparison with property~6, fix $0<\supprad '<\supprad $. On a band of
height $s$ in $D_{\supprad '}$, the mean value estimate on disks of radius
$c s$ gives $\sup |q|\le C s^{-6}\Bnd_\supprad (q)$. The translated
rectangle with $t=s/4$ contains these disks for small fixed $c$.
Multiplying by the band integral gives
\[
 [q]_{\supprad '}^2=\int_{D_{\supprad '}}y^{12}|q|^2\dA
 \le C\Bnd_\supprad (q)^2\sum_{j\ge0}2^{-2j}.
\]
Thus property~7 with $H=0$ recovers the linear dependence on
$\vartheta(O)$ in property~6 for models with real continuation.

Fix one model and write $g=g_*$. Take $K\subset\operatorname{int}K_1\subset K_1\subset\realrange_*$.
For an increasing real inverse $\psi$ close to $g$ on $K_1$ put
$\varepsilon=\|\psi-g\|_{6,\mathrm D;K_1}$. Cut off $\psi-g$ inside
$K_1$ without changing it near $K$. Extend this difference into the
collar so that $\Psi=g+H$ agrees with $\psi$ near $K$ on the line,
$\|H\|_{C^2}\le C\varepsilon$ and
\begin{equation}\label{d:eq:collar}
 |H_{\bar z}|+y|D H_{\bar z}|\le y^5\omega_*(y),
 \qquad \sum_{j\ge0}\omega_*(2^{-j})\le C\varepsilon
\end{equation}
for a nondecreasing function $\omega_*$. To see this, use a smooth
complex kernel supported in $(-1,1)$ with moments $\ii^j$ through
degree six, convolve the cut-off difference at scale $y$ using
$x+ty$ as argument, and cut off in height. The moment conditions
are solvable by the polynomial Gram matrix. Subtract the degree-six
Taylor polynomial at each point before differentiating. Its
extension is holomorphic. The differentiated remainder of order $k$
is bounded by $Cy^{6-k}$ times the modulus of the sixth derivative.
The vertical cutoff contributes on finitely many fixed bands.
This proves \eqref{d:eq:collar}. In the $g$ coordinate the perturbation
is a small Lipschitz displacement, real on the edge and zero off
a real chart. Extension by zero and reflection show that it maps
$\HH$ onto itself. Thus $\Psi(\HH)=g(\HH)$.
In the collar we have $\Im\Psi\asymp y$ and $J_\Psi\asymp1$.

The difficulty is that $p=(q\circ\Psi)\Psi_z^2$ need not be
holomorphic. We next replace it by a holomorphic coefficient,
paying for the change with $\Bnd_\supprad (q)$.

Why use the fourth power of $t$? An extension of a $C^{5,\mathrm D}$
correction has $\bar\partial$ derivative of size $s^4$ times a
summable modulus on the band of height $s$. The factor $s^{-4}$
in the area estimate cancels that power exactly. For the inverse
chart we need one more derivative because we transport a vector
field, which introduces the derivative of the chart.

\section{Correcting one differential}
Choose $\supprad $ large enough to contain the horizontal projection of the
image of a slightly enlarged collar. We fix it before choosing the
height in property~7. We can then take the collar so low that these
images are below height one.

A small error in area need not have small norm, since our upper
bound in terms of area is available only on holomorphic
differentials. We will cover the error on each square by the
modulus of a holomorphic differential with a pole below the real
axis. We can then sum the norms of these differentials.

\begin{lemma}\label{d:lem:correction}
\leancurrent{mapping/Universality/TranslatedSize,mapping/Universality/JetMass,mapping/Universality/DiniBands,mapping/Universality/BandMass,mapping/Universality/AreaTransport,mapping/Universality/CollarGeometry,mapping/Universality/WeightedSource,mapping/Universality/CollarMass,mapping/Universality/SolidMajorant,mapping/Universality/PoleMajorants,mapping/Universality/PoleCover,mapping/Universality/LocalCauchy,mapping/Universality/PoleRemainder,mapping/Universality/FiniteRepair,mapping/Universality/SolidRepair,mapping/Universality/CollarRepair}
For $q\in A^1(\HH)$ there exists $p^\circ\in A^1(\HH)$ such that
\begin{align*}
 \int_\HH |p-p^\circ|\dA&\le C\varepsilon\Bnd_\supprad (q),\\
 M(p^\circ)&\le M(\Psi^\natural|q|)+C\varepsilon\Bnd_\supprad (q).
\end{align*}
Only solidity and area comparison on holomorphic coefficients
are needed for the estimates, provided $\Psi^\natural|q|$ belongs
to the normed space.
\end{lemma}

\begin{proof}
The change of area and $|\Psi_{\bar z}/\Psi_z|\le1/2$ give
$p\in L^1$. Its failure to be holomorphic is measured by
\[
 a=\bar\partial p=(q'\circ\Psi)\Psi_{\bar z}\Psi_z^2
           +2(q\circ\Psi)\Psi_z\Psi_{z\bar z}.
\]
In each dyadic band $s/2<y<s$, $s=2^{-j}$, use squares $D$ of
side $s/64$. Keep the squares meeting the collar of the perturbation.
Write $z_D$ for their centers and put
\[
 Q_D=\int_{\Psi(2D)}|q|\dA,\qquad
 K_D(w)=\frac{s^2}{(w-\overline{z_D})^4}.
\]
Here $2D$ denotes the concentric double. On $\Psi(D)$ the bounds
for $|q|$ and $|q'|$ are $Cs^{-2}Q_D$ and $Cs^{-3}Q_D$ by the mean
value and Cauchy estimates. The chart is uniformly bi-Lipschitz on
the enlarged collar. Consequently
\[
 \sup_D|a|\le C\varepsilon s^2 Q_D,\qquad
 \sup_D\big|\,|p|-\Psi^\natural|q|\,\big|
 =\sup_D (|q|\circ\Psi)|\Psi_{\bar z}|^2
 \le C\varepsilon^2s^8Q_D .
\]

Use the kernel
\[
 k(w,z)=\frac1{\pi(w-z)}
       \left(\frac{z-\bar z}{w-\bar z}\right)^3,\qquad
 e_D(w)=\int_D k(w,z)a(z)\dA(z).
\]
We have $\bar\partial_w k=\delta_z$ in $\HH$. We claim
\begin{equation}\label{d:eq:majorant}
 |e_D|+\mathbf1_D\big|\,|p|-\Psi^\natural|q|\,\big|
       \le C\varepsilon s^5 Q_D |K_D|.
\end{equation}
For $|w-z_D|\le 2s$, the integral of $|k|$ over $D$ is at most $Cs$
by integration of $C/|w-z|$, and $|K_D|\asymp s^{-2}$. Farther away
that integral is at most $Cs^5/|w-z_D|^4$. This proves
\eqref{d:eq:majorant} in both regions.

Each $K_D$ is holomorphic with bounded area norm by scaling.
The doubles have bounded overlap, also after applying $\Psi$.
At scale $s$ their images lie at heights comparable to $s$, so
\[
 \sum_{D\text{ at }s} Q_D\le Cs^{-4}\Bnd_\supprad (q),\qquad
 \sum_D Q_D\le C\int_\HH |q|\dA .
\]
The sum of the norms of the majorants in \eqref{d:eq:majorant} is
therefore at most $C\varepsilon\Bnd_\supprad (q)\sum_{j\ge0}2^{-j}$.
For clarity, no continuity of the norm under increasing limits is
required. Since the centers stay bounded,
$|K_D(w)|\le Cs^{-2}|w+\ii|^{-4}$. The entire tail $s\le r$ is
bounded pointwise by
\[
 C\varepsilon r^3\left(\int_\HH|q|\dA\right)|w+\ii|^{-4}.
\]
Its norm tends to zero by solidity and area comparison.

The series $e=\sum_D e_D$ converges in $L^1$ and satisfies
$\bar\partial e=a$ in distributions. Thus $p^\circ=p-e$ is
holomorphic up to a null set. Apply \eqref{d:eq:majorant} to bound
$\int|e|$ and to majorize $|p^\circ|$ by $\Psi^\natural|q|$ plus
the sum of the error bounds. This gives both assertions.
\end{proof}

\begin{remark}[Two pullbacks in the same norm]\label{d:rem:tensor}
Put $\Psi^\star q=(q\circ\Psi)\Psi_z^2$. We can replace
$\Psi^\natural|q|$ by $\Psi^\star q$ in \eqref{d:seventh}, with
$c_\supprad /2$ in place of $c_\supprad $. To see this take $\supprad '$ large enough for
the collar. The bound with $s^8$ in the proof of Lemma~\ref{d:lem:correction} and the
same summation bound the norm of the difference of the moduli
by $C_g\varepsilon_0^2\Bnd_{\supprad '}(q)$. Use \eqref{d:seventh} at
both radii and average. Shrink $\varepsilon_0$ until
$C_g\varepsilon_0^2\le c_{\supprad '}\vartheta(O)/2$. Conversely, solidity gives
the area version with the same coefficient as the tensor version.
\end{remark}

\section{A maximum for one step}
For a finite real test $\Theta=\sum_j b_j\delta_{x_j}$ killing affine
functions, put $q_\Theta(z)=\sum_j b_j/(z-x_j)$. We use the
real duality of Theorem~\ref{p:fulldual} and the
boundary pairing of Lemma~\ref{a:pairing}. For a Zygmund field $u$ on the
line, $\Gamma_u(q_\Theta)=\Theta(u)$ extends continuously to
$A^1(\HH)$. For a compactly supported extension $V$ with bounded
$\bar\partial V$, continuous up to the boundary and $C^1$ inside,
\[
 \Gamma_u(q)=-\frac2\pi\Re\int_\HH q\bar\partial V\dA,\qquad
 M^*(u)=\sup_{q\ne0}\frac{|\Gamma_u(q)|}{M(q)}
       \asymp [u]_{Z(\R)}.
\]
These facts use only the comparison on holomorphic differentials.
In particular a continuous compactly supported trace with such
an extension is Zygmund, by testing second differences.

Write $\phi=\psi^{-1}$ and, for $u$ supported in $K$, set
$A_\phi u=(u\circ\phi)/\phi'$ on $\psi(\operatorname{int}K_1)$,
extended by zero. Here is why the size of the chart need not enter
the cost of the correction. We use property~7 on two rectangles.
One can be as large as the chart requires. The other need only
cover the support of the correction.

\begin{proposition}[A fixed rectangle for the correction]\label{d:prop:step}
\leancurrent{mapping/Universality/FixedRectangle,mapping/Universality/SmoothRestriction,mapping/Universality/PreparedMotion,mapping/Universality/PerturbedCollar,mapping/Universality/ActualErrors,mapping/Universality/ActualEdge,mapping/Universality/MaximumEstimate}
Assume property~7. For each model there is $\delta>0$ such that,
if $\|\psi-g\|_{6,\mathrm D;K_1}\le\delta$, $u\in Z(\R)$ is supported
in $K$, and $U\in C^{5,\mathrm D}(\R)$ is supported in $[-1,2]$, then
\[
 \boxed{M^*(A_\phi u-U)\le
 \max\left\{M^*(u),\frac{C_{\rm cor}}{\vartheta(O)}\|U\|_{5,\mathrm D}\right\}.}
\]
The constant $C_{\rm cor}$ depends only on the norm constants at fixed scale.
\end{proposition}

\begin{proof}
First normalize $M^*(u)\le1$. The support bounds $\|u\|_\infty$
by a constant. Choose $V$ in the collar near $K$ with
\[
 |V|+y|DV|+|\bar\partial V|\le C .
\]
Use the convolution of Section~\ref{d:sec:vertical} with moments through degree one
and a fixed cutoff. The differentiated kernels have $L^1$ norm
$O(1/y)$. For $\bar\partial$ subtract the affine interpolant on
$[x-y,x+y]$. Its extension is holomorphic and the interpolation
error is at most $y[u]_{Z(\R)}$ by dyadic subdivision.

Set $\widetilde V(\Psi(z))=\Psi_z(z)V(z)$ in the image and extend
by zero. The support stays inside the chart except at its real edge.
The trace equals $A_\phi u$ since $\Psi_z=\psi'$ near $K$ on the
line. The chain rule gives
\begin{align*}
 J_\Psi(\bar\partial\widetilde V)\circ\Psi
  &=\Psi_z^2\bar\partial V
   +(\Psi_z\Psi_{z\bar z}-\Psi_{\bar z}\Psi_{zz})V
   -\Psi_{\bar z}\Psi_z V_z .
\end{align*}
The last two terms are bounded by $Cy^4\omega_*(y)$ on the collar
and vanish elsewhere. They contribute at most
$C\sum_{j\ge0}\omega_*(2^{-j})\Bnd_\supprad (q)$ to the boundary
pairing. Here we used the change of area and the band estimate
in Section~\ref{d:sec:vertical}, since heights change by bounded factors. In the
first term we integrate $p\,\bar\partial V$. Replacing $p$ by
$p^\circ$ costs at most $C\varepsilon\Bnd_\supprad (q)$ by
Lemma~\ref{d:lem:correction}. Therefore
\begin{align*}
 |\Gamma_{A_\phi u}(q)|
 &\le |\Gamma_u(p^\circ)|+C\varepsilon\Bnd_\supprad (q)\\
 &\le M(\Psi^\natural|q|)+C'\varepsilon\Bnd_\supprad (q).
\end{align*}
For $U$ use the construction of Section~\ref{d:sec:vertical} with moments through
degree five and a fixed vertical cutoff below height one. The
support is in $D_4$ up to its real edge. On the band of height
$s=2^{-j}$ its $\bar\partial$ derivative is bounded by $s^4 e_j$
with $\sum_j e_j\le C\|U\|_{5,\mathrm D}$. Thus
\[
 |\Gamma_U(q)|\le C\|U\|_{5,\mathrm D}\Bnd_4(q)
\]
with $C$ independent of $g$. Choose the collar and the threshold
to work at both radii $\supprad $ and $4$ in \eqref{d:seventh}. Averaging
the two inequalities gives
\[
 M(\Psi^\natural|q|)\le M(q)
 -\tfrac12\vartheta(O)\big(c_\supprad \Bnd_\supprad (q)+c_4\Bnd_4(q)\big).
\]
Shrink $\delta$ until $C'\delta\le c_\supprad \vartheta(O)/2$. This absorbs the
chart error. If $C\|U\|_{5,\mathrm D}\le c_4\vartheta(O)/2$ we obtain
$|\Gamma_{A_\phi u-U}(q)|\le M(q)$. For general data divide both
fields by the maximum in the statement with $C_{\rm cor}=2C/c_4$ and
rescale. If the maximum is zero, both fields vanish by compact
support.
\end{proof}

\section{Fitting the models together}\label{d:sec:fit}
If a field vanishes off $K$, its pullback by the diffeomorphic part is supported
in $\psi(K)$. If the corrected field vanishes at zero as well, its
pullback by the folding map has support in
\[
 \{x:|x|^\ell\le\psi(b)\}\subset(-b,b)
 \qquad\text{provided }\psi(b)<b^\ell.
\]
This explains \eqref{d:eq:fit}. To estimate the regular correction
we need only extend its values on $[0,1]$. This smaller interval is
what allows us to use a fixed rectangle in Proposition~\ref{d:prop:step}.

\begin{lemma}[The scale of the inverse]\label{d:lem:scale}
\leancurrent{mapping/Universality/RealScale,mapping/Universality/ScaleReserve,mapping/Universality/ScaleJets,mapping/Universality/OmissionTails,mapping/Universality/InverseScale}
Let $\phi_*$ be a model of Theorem~\ref{d:th:B}, $c=\phi_*(0)$,
$d=1-c$ and $a=(1+b)/2$. Then, with constants depending only on $b$,
\[
 g_*'\asymp_b 1/d\ \text{ on }[-a,a],\qquad
 \phi_*'/d\asymp_b1,\quad
 \|\phi_*'/d\|_{5,\mathrm D;[0,1]}\le C_b.
\]
Moreover $\vartheta(O)\le C_b d^5$ and $d\ge c_b b^{-\ell_*}$ for some
$c_b>0$.
\end{lemma}
\begin{proof}
By reflection $G=d g_*$ is univalent on the plane cut along
$(-\infty,-b]$ and $[b,\infty)$. The two half-planes have images
in opposite half-planes and the real interval maps increasingly.
Since $G(c)=0$ and $G(1)=d$, there is a point of $(c,1)$ where
$G'=1$. Koebe distortion along a fixed chain of disks gives upper
and lower bounds for $|G'|$ in a neighborhood of $[-a,a]$.
Cauchy's estimates bound the derivatives of $G'$ through order six
on this interval. Now $\phi_*(t)=G^{-1}(dt)$ for $0\le t\le1$.
Differentiating the inverse identity gives bounded derivatives of
$G^{-1}$ through order seven on $[0,d]$. Since $d\le2$, the sixth
derivative of $\phi_*'/d$ is bounded. This gives the Dini estimate
by the mean value theorem.

The disk of radius $(b-1)/2$ about $c$ lies in the reflected
domain. By Koebe's quarter theorem its image by $g_*$ contains
a disk centered at zero of radius $r_b/d$ for some $r_b>0$.
The upper half of this disk lies in $g_*(\HH)$. Thus each point of
$O$ has $|x|\ge r_b/(2d)$ or $y\ge r_b/(2d)$. The two tails in the
definition of $\vartheta$ contribute at most $C_b(e^{-2r_b/d}+d^5)$.
Finally integrate $g_*'\ge c_b'/d$ on $[1,a]$ and use
$1+c_b'(a-1)/d\le g_*(a)<b^{\ell_*}$.
\end{proof}

\begin{remark}
For bounded orders, or when every model image contains zero,
the length factor in Theorems~\ref{d:th:B} and~\ref{d:th:C} thus has a
uniform positive lower bound.
\end{remark}

\subsection*{A common support for all regular corrections}
The inverse may be defined on a different neighborhood of $K$ for
each model. The width of this neighborhood will only affect how
small a perturbation is allowed.

\begin{lemma}[Local choices]\label{d:lem:choices}
\leancurrent{mapping/Universality/DiniExtension,mapping/Universality/DiniDifference,mapping/Universality/FactorControl,mapping/Universality/PerturbedImage,mapping/Universality/CommonReserve,mapping/Universality/LocalCorrections,mapping/Universality/LocalChoices}
Fix a model as in Theorem~\ref{d:th:B} and retain $a,c,d$ from
Lemma~\ref{d:lem:scale}.
There is $\varepsilon(\phi_*)>0$ such that each admissible $\phi$
in this neighborhood extends to a diffeomorphic part with real inverse $\psi$
near $K$, satisfying $\psi(b)<b^{\ell_*}$ and the hypotheses of
Proposition~\ref{d:prop:step}. For $W\in C^{5,\mathrm D}([0,1])$ and
$w\in C^{5,\mathrm D}(I)$ we can extend the following two fields
from $[0,1]$ to $\R$,
\[
 U=\frac W{\phi'},\qquad V=\frac{w\circ\phi}{\phi'}.
\]
Both extensions are supported in $[-1,2]\cap\psi((-b,b))$ and
\[
 \|U\|_{5,\mathrm D}\le\frac{C_b}d\|W\|_{5,\mathrm D},\qquad
 \|V\|_{5,\mathrm D}\le\frac{C_b}d\|w\|_{5,\mathrm D}.
\]
\end{lemma}
\begin{proof}
Choose a slightly larger compact interval $K_1$ inside $\realrange_*$.
Invert $g_*$ near $g_*(K_1)$ and extend $\phi-\phi_*$ beyond
$[0,1]$ by degree-six Taylor polynomials with fixed cutoffs.
This is bounded in $C^{6,\mathrm D}$, as we see by comparing the
sixth derivatives with their endpoint values across each join.
The derivative of the extended model is bounded below on a compact
enlargement. Thus small perturbations have an inverse on $K_1$.

Differentiating $\phi\circ\psi=\id$ through order six gives
bounded inverse derivatives in Dini norm, with model-dependent
bounds. For composition by a Lipschitz function the modulus is
bounded by $\omega(Ct)$, which preserves the Dini condition. Using
$\psi=g_*\circ(\id-(\phi-\phi_*)\circ\psi)$ and the integral
mean value formula for $g_*$ yields
$\|\psi-g_*\|_{6,\mathrm D;K_1}\le C_*\|\phi-\phi_*\|_{6,\mathrm D}$.
Shrink the radius for Proposition~\ref{d:prop:step} and \eqref{d:eq:fit}.

By Lemma~\ref{d:lem:scale}, $g_*((-a,a))$ contains $[0,1]$ with a
margin bounded below in terms of $b$ alone. Indeed integrate $g_*'$
from $-a$ to $c$ and from $1$ to $a$. Preserve half that margin
under perturbation. Shrink the radius further so that $\phi'/d$
retains the lower and Dini bounds of Lemma~\ref{d:lem:scale} up to
a factor of two. Products, reciprocals and composition now give
the claimed bounds on $[0,1]$. Use Taylor polynomials of degree five
with cutoffs inside the common margin and $(-1,2)$ to finish.
\end{proof}

\label{d:sec:compact}
\subsection*{When do the model costs stay bounded?}
A different model can be selected at every step. If the models
range over a compact family, one can even choose common constants
without assuming that the constants in property~7 vary continuously.

\begin{proposition}[Compact families]\label{d:prop:compact}
\leancurrent{mapping/Universality/CompactFamilies,mapping/Universality/CompactParameters,mapping/Universality/SmallerSupports,mapping/Universality/EndpointMargins,mapping/Universality/TerminalDecay,mapping/Universality/ReweightSteps}
Let $\mathcal F$ be a compact set of pairs $(\phi_*,p)$ in
$C^{6,\mathrm D}([0,1])\times[0,1/4]$. Each diffeomorphic part satisfies the
model hypotheses through an open interval containing $I$, with
$\phi_*'(1)>p$. Here $p=1/\ell$ for a step of order $\ell$, and
$p=0$ is allowed as a limit. Then Theorems~\ref{d:th:B} and~\ref{d:th:C}
hold for arbitrary sequences of these pairs with $p>0$, using a
common $b>1$ and a common positive perturbation radius. One may
use $L=\sup_n\|W_n\|_{5,\mathrm D}$ and ordinary means with
$B=\sup_n\|w_n\|_{5,\mathrm D}$, with constants depending on the
compact family.
\end{proposition}
\begin{proof}
At a center $(\phi_*,p)$ choose $p'>p$ with $p'<\phi_*'(1)$.
Since $g_*'(1)<1/p'$, choose $b_*>1$ so close to one that $g_*$
extends across $[-b_*,b_*]$ and $g_*'<1/p'$ on $[1,b_*]$.
Use Lemma~\ref{d:lem:choices} with minimum order $\max(4,1/p')$
to get a neighborhood of diffeomorphic parts with this same derivative bound for the extended inverse
$\psi$ and a common positive lower bound on $\psi'$ there and on
$[-b_*,-1]$. Use orders with $1/\ell<p'$.
For every $1<t\le b_*$,
\[
 \psi(t)<1+(t-1)/p'\le 1+\ell(t-1)\le t^\ell .
\]
The derivative argument also works when $p=0$.

Cover $\mathcal F$ by these neighborhoods with half
their radii and take a finite subcover. Take $1<b<\min b_*$ over the
selected centers. The larger support intervals used in
Proposition~\ref{d:prop:step} allow every input supported in $K$.
Since $\psi(-1)\le0$ and $\psi(1)=1$, the derivative lower bounds
give a common margin around $[0,1]$ in $\psi((-b,b))$.
Choose the cutoffs anew inside the smaller intervals. Their
costs are uniformly bounded over the finite cover.
Take the minimum of the half radii. Every perturbation lies in a
full neighborhood of a selected center. Use that center as the
reference model throughout the step. The products $d\vartheta(O)$ of
these finitely many centers have a positive minimum. We need no
continuity of omitted area for the original family.
\end{proof}

\begin{remark}[A family approaching an affine map]
For $0<s\le1/10$ take $\phi_*(t)=(1-s)t+st^2$. Its inverse is
$g_*(z)=(\sqrt{(1-s)^2+4sz}-(1-s))/(2s)$, with the principal
root. It maps $\HH$ into a quadrant and is regular across
$[-3/2,3/2]$. Since $\phi_*(3/2)>3/2$, all these models fit with
$b=3/2$ and $\ell_*=4$. Here $d=1$. The omitted region is
$\Re z\le-(1-s)/(2s)$ in $\HH$,
so $\vartheta(O)=(2/15)e^{-2(1-s)/s}$. It tends to zero even though the
ordinary omitted area is infinite. For example, choosing
$s_n=2/(20+\log n)$ gives $\vartheta_n=(2/15)e^{-18}/n$.
For uniformly smooth terminal data and $\|W_n\|_{5,\mathrm D}=O(1/n)$,
the terminal term in \eqref{d:eq:meanC} with $\omega_n=\vartheta_n$ and
$k=0$ is $O(1/\log N)$.
\end{remark}

\subsection*{Pulling the field back one step}
For a real order $\ell$ write $Q(x)=|x|^\ell$. On the line let
\[
 \Pc_\ell w(x)=\frac{w(Q(x))-w(0)}{Q'(x)}\quad(x\ne0),
 \qquad \Pc_\ell w(0)=0.
\]
The transpose identity \eqref{d:foldtranspose} and property~4 give
$M^*(\Pc_\ell w)\le M^*(w)$. Averaging a test differential with
its reflection does not increase its norm and leaves its image by
the transpose unchanged. Continuity at zero follows from the local
Zygmund modulus $O(t\log(e/t))$.

\begin{proof}[Proof of Theorem~\ref{d:th:B}]
Apply Lemma~\ref{d:lem:choices} separately at each step, writing
$U_n$ for the extension of $W_n/\phi_n'$. Extend $u_N$ to a field
$\widehat u_N$ supported in $\operatorname{int}K$ with norm at most
$C_b\|u_N\|_{Z(I)}$. At each endpoint $e$ use
$\widehat u_N(e+t)=2u_N(e)-u_N(e-t)$ on the outside near $e$,
then cut off. For a triple crossing $e$ subtract the chord from $e$
to the farthest interior or reflected point. Its error is bounded
by the chord estimate in Section~\ref{d:sec:seqbounds}. Larger steps
are controlled by the supremum, and the product rule for differences
controls the fixed cutoff.

Put $z_N^{(N)}=\widehat u_N$ and take the backward steps
\[
 z_{n-1}^{(N)}=\Pc_{\ell_n}\big(A_{\phi_n}z_n^{(N)}-U_n\big).
\]
Suppose $z_n^{(N)}$ has support in $K$ and the prescribed trace.
With $c_n=f_n(0)$ we have $z_n^{(N)}(c_n)=u_n(c_n)=W_n(0)$
by \eqref{d:eq:compat}. The expression inside the fold therefore
vanishes at zero. Its support lies in $\psi_n(K)$ and
$\psi_n(b)<b^{\ell_n}$. Hence the new field again has support in
$K$. On $I$ the chain rule gives \eqref{d:eq:back}, which preserves
the trace. This completes the induction.

Proposition~\ref{d:prop:step} and nonexpansion of the folding map give
\[
 M^*(z_{n-1}^{(N)})\le
 \max\{M^*(z_n^{(N)}),C_b\frac{\|W_n\|_{5,\mathrm D}}{d_n\vartheta_n}\}.
\]
Iterate the maximum. Use duality at the two ends and
$\|z_k^{(N)}\|_\infty\le b[z_k^{(N)}]_{Z(\R)}$ by interpolation on
$K$. This gives the claimed bound independently of $N,k$.
Diagonal compactness as in Section~\ref{d:sec:affinecor} now gives
the solution and its traces.
\end{proof}

\section{Averaging over terminal times}\label{d:sec:weights}\index[subject]{infinitesimal pullback argument!averaging}
At level $n$ one new terminal field enters the sum. Every term
already present uses the same correction $U_n$. This explains the
two different coefficients in the next estimate.

\begin{lemma}[Weighted sums]\label{d:lem:weighted}
\leancurrent{mapping/Universality/IndependentModels,mapping/Universality/WeightedTerminals,mapping/Universality/WeightedLifts,mapping/Universality/TerminalSums}
Under the hypotheses of Theorem~\ref{d:th:B}, fix $k<M_0$ and real
coefficients $\lambda_{k+1},\ldots,\lambda_{M_0}$. Write
$\lambda_{\ge n}=\sum_{j=n}^{M_0}\lambda_j$ for their tail sums.
For $w_n\in C^{5,\mathrm D}(I)$ put
$\mathfrak b_n=\|w_n\|_{5,\mathrm D}/(d_n\vartheta_n)$ and take $\eta$ as in
Theorem~\ref{d:th:C} over these indices. Then
\begin{equation}\label{d:eq:weighted}
 \left\|\sum_{j=k+1}^{M_0}\lambda_j\alpha_k^{(j)}\right\|_{Z(I)}
 \le C\left(L\max_n|\lambda_{\ge n}|+\max_n \mathfrak b_n|\lambda_n|
                  +\eta\sum_n|\lambda_n|\right).
\end{equation}
\end{lemma}
\begin{proof}
For each terminal time $j$ extend $u_j-w_j$ by the reflected
extension in the proof of Theorem~\ref{d:th:B}. Call this field $e_j$.
It is supported in $\operatorname{int}K$ and $M^*(e_j)\le C\eta$.
Use $U_j,V_j$ from Lemma~\ref{d:lem:choices} for $W_j,w_j$.

In the proof of Theorem~\ref{d:th:B} change only the first step
back from each terminal time $j$. Start with
\[
 z_{j-1}^{(j)}=\Pc_{\ell_j}(A_{\phi_j}e_j+V_j-U_j).
\]
On $[0,1]$ the expression inside the fold is exactly
$(u_j\circ\phi_j-W_j)/\phi_j'$. Thus it vanishes at zero and is
supported on the line in $\psi_j(K)$. The resulting field is
supported in $K$, agrees with $\alpha_{j-1}^{(j)}$ on $I$ and
preserves the trace. Continue as before. Extending the regular
term only from $[0,1]$ keeps its support in $[-1,2]$ even if
$\psi_j(K)$ is very long.

Put $S_{M_0+1}=0$ and $S_n=\sum_{j=n}^{M_0}\lambda_j z_{n-1}^{(j)}$
for $k<n\le M_0$. Separate the new term $j=n$ to obtain
\[
 S_n=\Pc_{\ell_n}\big(A_{\phi_n}S_{n+1}
       -(\lambda_{\ge n}U_n-\lambda_n V_n)\big)
       +\lambda_n\Pc_{\ell_n} A_{\phi_n} e_n .
\]
Apply Proposition~\ref{d:prop:step} to the two terms, the second
with zero correction. By nonexpansion of the folding map,
\[
 M^*(S_n)\le
 \max\{M^*(S_{n+1}),\, C_b(|\lambda_{\ge n}|L+|\lambda_n|\mathfrak b_n)\}
                 +C|\lambda_n|\eta .
\]
Only their sum must have support in $K$, which holds by construction.
Iterate, interpolate on $K$ and restrict $S_{k+1}$ to $I$.
\end{proof}

\subsection*{Which terminal times can be exceptional?}
If the total weight diverges, two different limits cannot both be
approached along sets of infinite weight. To see this we alternate
between those sets, using a block of times for each visit.

\begin{proof}[Proof of Theorem~\ref{d:th:C}, convergence]
Take $M_0=N$ and $\lambda_n=\omega_n/T_{k,N}$ in
\eqref{d:eq:weighted}. The tail sums are at most one and
$\mathfrak b_n|\lambda_n|\le B/T_{k,N}$. This proves \eqref{d:eq:meanC}.

Fix $k$. Theorem~\ref{d:th:B} gives a compact closure in $C(I)$ for
the sequence $\alpha_k^{(n)}$, $n>k$. Some point of this closure
has the property that every neighborhood is visited with infinite
total weight. Otherwise finitely many neighborhoods of finite weight
would cover the closure, contradicting $\sum_n\omega_n=\infty$.

Suppose two such points exist. Choose $x\in I$ and neighborhoods
so that at $x$ every field in the first exceeds every field in the
second by at least $\delta>0$. Choose $2m$ successive finite sets of
indices, alternating between visits to the first and to the second
neighborhood. Each set starts after the preceding one ends, and
its total weight is at least one. In a set of total weight $T'$ put
$\lambda_n=\omega_n/T'$ for visits to the first neighborhood and
$\lambda_n=-\omega_n/T'$ for visits to the second. Use zero on
unused indices. Each pair contributes at least $\delta$ at $x$.
All tail sums have modulus at most one and
$|\lambda_n|\le\omega_n$. Thus \eqref{d:eq:weighted} gives
\[
 m\delta\le C(L+B+2m\eta).
\]
Let $m\to\infty$ for fixed approximants, then $\eta\downarrow0$.
This contradiction gives a unique such point $\alpha_k$.

Outside any open ball about $\alpha_k$ the compact remainder has
a finite cover by neighborhoods visited with finite weight.
This proves the assertion about exceptional times. Their contribution
to the normalized mean tends to zero by Theorem~\ref{d:th:B}. Inside
the ball the error is at most its radius. Hence the means converge
uniformly. If the weights are bounded below, each exceptional set
is finite.

The traces pass to the limit. For $k$ and $k+1$ simultaneously we
can choose arbitrarily late times outside both exceptional sets for
any prescribed tolerance. Taking tolerances tending to zero and
passing to the limit in \eqref{d:eq:back} after multiplication by
$f_{k+1}'$ gives \eqref{d:eq:system}, including at zero by
\eqref{d:eq:compat}. Lower semicontinuity in \eqref{d:eq:meanC} followed
by $\eta\downarrow0$ gives the bound $CL$. The difference of two
choices of representatives with the same trace satisfies the same
hypotheses with zero forcing. Its limit is zero.
\end{proof}

\label{d:sec:rates}
\subsection*{Rates for little Zygmund fields}\index[subject]{little Zygmund class!rates of decay}
The power of the total weight in Theorem~\ref{d:th:C} comes from
the five derivatives in the regular correction.

\begin{proof}[Proof of Theorem~\ref{d:th:C}, approximation and rate]
For $0<h\le1$ keep the endpoint chord of each $u_n$ and smooth the
reflected remainder as in Section~\ref{d:sec:seqdecay}. Adding back
the chord gives
\[
 \|u_n-w_n\|_{Z(I)}\le C\Omega(h),\qquad
 \|w_n\|_{5,\mathrm D}\le C\big(A+h^{-5}\Omega(h)\big).
\]
The chord has bounded slope on $I=[-1,1]$. Subtracting the local
chord inside the differentiated convolution bounds the sixth
derivative by $Ch^{-5}\Omega(h)$. This also bounds the Dini integral
of the fifth derivative by the mean value theorem. For $h=1$ use
just the chord.

If $\omega_n\le C' d_n\vartheta_n$, the second estimate gives
$B\le CC'(A+h^{-5}\Omega(h))$. Hence $\Omega(h)\to0$ suffices.
For $T=T_{k,N}\ge1$ set $h=T^{-1/5}$ in \eqref{d:eq:meanC}. This
gives the two asserted rates, with $C'=1$ for $d_n\vartheta_n$ and
$C'=1/\inf_n d_n$ for $\vartheta_n$ when the latter constant is finite.
\end{proof}

\begin{corollary}[Conditions using only the omitted areas]
\leancurrent{mapping/Universality/OmittedPrices,mapping/Universality/ReweightSteps,mapping/Universality/TerminalDecay,mapping/Universality/FifthRate,mapping/Universality/InverseScale}
Assume the dynamical hypotheses of Theorem~\ref{d:th:B}, bounded
compatible data and $\Omega(h)\to0$. If the model image lengths
are bounded below by a positive number, it suffices to assume
\[
 \sup_n\frac{\|W_n\|_{5,\mathrm D}}{\vartheta_n}<\infty,
 \qquad\sum_n\vartheta_n=\infty .
\]
Then the means with weights $\vartheta_n$ give the solution and bounds
of Theorem~\ref{d:th:C}. Without a lower bound on the image lengths
the same conclusion holds with $\vartheta_n^{6/5}$ in both hypotheses
and as weights. If $\inf_n\vartheta_n>0$, the unweighted conclusions
hold as well, including the rate with $T=N-k$.
\end{corollary}
\begin{proof}
In the first case $\vartheta_n\le C d_n\vartheta_n$. In general,
Lemma~\ref{d:lem:scale} gives $\vartheta_n^{1/5}\le C_b d_n$.
In each case the chosen weight is bounded by a constant times
$d_n\vartheta_n$. This bounds $L$ and permits the preceding approximation.
If $\inf_n\vartheta_n>0$ the same comparison holds for $\omega_n=1$.
\end{proof}

\begin{remark}
For a bounded family in $Z(I)$ the common little Zygmund condition
is equivalent to relative compactness in $z(I)$. A finite net gives
one implication. For the other, the approximants at each fixed
scale are bounded in $C^2$, hence relatively compact in $C^1$ and
in $Z(I)$. Let the scale tend to zero.
\end{remark}

\begin{remark}
Divergence of the sum allows individual weights to tend to zero.
The conclusion then controls exceptions by their total weight.
We do not claim convergence of every individual pullback in this case.
\end{remark}

\label{d:sec:two}
\subsection*{A critical value returning to zero}
Can we drop the approximation hypothesis in Theorem~\ref{d:th:C}
if there are just two points at each level? A single perturbation
of the first map suffices to see the difficulty.

\begin{proposition}[Two points per level]\label{d:prop:two}
\leancurrent{mapping/Universality/TwoPointValues,mapping/Universality/TwoPointSystem,mapping/Universality/TwoPointObstruction,mapping/Universality/TwoPointExample}
Even for one fixed model of order four and the smallest possible
$E_j$, the bound $\sup_k\|\alpha_k\|_{Z(I)}\le CL$ cannot hold
uniformly under the hypotheses of Theorem~\ref{d:th:B} alone.
This remains true with $\#E_j\le2$ and smooth representatives of
uniformly bounded Zygmund norm. The obstruction already occurs at
time zero.
\end{proposition}
\begin{proof}
Use $\phi_*(t)=(9t+t^2)/10$, one of the models in
Section~\ref{d:sec:compact}. For $0<s<1/4$ sufficiently small put
\[
 \phi_1=(1+s)\phi_*-s,\quad W_1=s\log(1/s),\qquad
 \phi_n=\phi_*,\quad W_n=0\quad(n\ge2).
\]
Here $W_1$ is constant. The first perturbation is $O(s)$ in
$C^{6,\mathrm D}$, so $L=s\log(1/s)/\vartheta_1\to0$.
With $E_0=\{0\}$ we get $E_j=\{0,p_j\}$ for $j\ge1$, where
$p_1=-s$ and $p_{j+1}=\phi_*(p_j^4)$. In particular
$|p_j|\le s^{4^{j-1}}$.

Write $\rho_j=\log(1/|p_j|)$ and prescribe the value $-\xi_jp_j\rho_j$
at $p_j$, with zero at the origin. The first equation gives $\xi_1=1$.
Logarithmic differentiation of $\phi_*(x^4)$ at $p_j$ gives exactly
the recursion for compatibility,
\[
 \xi_{j+1}=\xi_j\frac{4\rho_j}{\rho_{j+1}}
            \left(1+\frac{p_j^4}{9+p_j^4}\right),\qquad
 \rho_{j+1}=4\rho_j+\log\frac{10}{9+p_j^4}.
\]
Thus $\xi_j\le\exp(\sum_i |p_i|^4/9)\le C$. Also
$\xi_j\ge4^{j-1}\rho_1/\rho_j\ge \rho_1/(\rho_1+\log(10/9)/3)$.
Take $u_0=0$ and the smooth representatives
\[
 u_j(x)=\tfrac12\xi_j x\log\big((x^2+p_j^2)/2\big),\qquad j\ge1 .
\]
These have the prescribed trace. We verify the uniform norm bound
and then test the first equation near the critical point.

Write $p=|p_j|$. Up to the bounded factor $\xi_j$ and an affine term,
our field is $\tfrac12 x\log(x^2+p^2)$. Its second derivative is
bounded by $C/p$, which handles steps up to $p$. For larger steps
it differs from $x\log|x|$ by at most $Cp$, since
$t\log(1+t^{-2})$ is bounded for $t>0$. The latter field, set to
zero at zero, is Zygmund. Rescaling a second difference to step one
cancels the extra linear term, and step-one differences are continuous
and tend to zero at infinity. Thus $\sup_j\|u_j\|_{Z(I)}\le C$
independently of $s$. The normalized difference of $u_j$ at
$0,p,2p$ is $\xi_j\log(5/2)$, so the common little modulus fails.
In fact no bounded representatives with this trace have a common
little modulus. Doubling the increment from $0$ to $p_j$ up to a
fixed small scale $h$ gives
\[
 \xi_j\le \frac{C A}{h\rho_j}+C\Omega(h).
\]
Each doubling changes the slope by at most $\Omega(h)/2$. First
let $j\to\infty$ and then $h\downarrow0$ to contradict the lower bound.

Let $r>0$ solve $f_1(r)=0$. Every solution with the prescribed trace
has $\alpha_1(0)=\alpha_0(0)=0$, so
\[
 \alpha_0(r)=-\frac{s\log(1/s)}{f_1'(r)},\qquad
 r f_1'(r)=4s\left(1+\frac{r^4}{9+r^4}\right).
\]
Since $s=(1+s)r^4(9+r^4)/10$, we have
$\log(1/s)=4\log(1/r)+O(1)$. Doubling the increment from $0$ to $r$
until its length is between $1/2$ and $1$ gives
\[
 |\alpha_0(r)|\le Cr\log(e/r)\|\alpha_0\|_{Z(I)} .
\]
Consequently $\|\alpha_0\|_{Z(I)}$ stays bounded below while $L\to0$.
\end{proof}

\label{d:sec:separated}
\begin{corollary}[Separated finite traces]
\leancurrent{mapping/Universality/SeparatedLimit,mapping/Universality/SeparatedTraces,mapping/Universality/TerminalDecay}
In Theorem~\ref{d:th:B} suppose $\sum_n d_n\vartheta_n=\infty$ and distinct points of
each $E_j$ are at distance at least $\delta>0$. Then the prescribed
traces admit smooth representatives to which Theorem~\ref{d:th:C}
applies with $\omega_n=d_n\vartheta_n$ and $\eta=0$. The solution bound
$CL$ is independent of
$\delta$ and the cardinalities.
\end{corollary}
\begin{proof}
Take a smooth bump supported in $(-1,1)$ equal to one at zero.
Center copies of radius $\min(\delta/3,1)$ at each point of $E_j$
and multiply by the prescribed values. Disjointness bounds the
$C^6$ norm of their sum by $C_\delta A$ and hence bounds $B$ by
$C_\delta A$. Compatibility uses only the trace. Apply
\eqref{d:eq:meanC} and let $T\to\infty$.
\end{proof}

\subsection*{A common real interval of analyticity is not enough}
Could we let the radius of perturbation absorb every loss of
uniformity? The next sequence has zero perturbation of the models
and zero forcing. The obstruction comes from the endpoint multiplier.

\begin{proposition}[A sequence approaching a neutral endpoint]
\leancurrent{mapping/Universality/QuadraticChart,mapping/Universality/QuadraticModels,mapping/Universality/QuadraticPull,mapping/Universality/NeutralModels,mapping/Universality/NeutralEndpoint}
With only the individual conditions of Corollary~\ref{d:th:main}\index[subject]{neutral cycle!loss of uniform estimates}
on each model, the finite pullback bound of Theorem~\ref{d:th:B} can
fail even for order four, common real continuation of the inverses
and a single smooth terminal field.
\end{proposition}
\begin{proof}
Let $s_*>1$ solve $s_*(s_*+1)=8$. For $2\le s\le s_*$ put
\[
 a=\frac{s^2}{s^2-1},\qquad
 \phi_s(t)=a\big(1-(1+(s-1)t)^{-2}\big),\qquad
 g_s(z)=\frac{(1-z/a)^{-1/2}-1}{s-1}.
\]
The principal branch maps $\HH$ injectively into a translated
quadrant. These are inverse charts through one common neighborhood
of $I$, since $\min_s a>1$. Write $F_s(x)=\phi_s(|x|^4)$.
It fixes zero and one, and $F_s'(1)=8/(s(s+1))$.
On $(0,1)$ its derivative is a positive constant times
$x^3/(1+(s-1)x^4)^3$. It increases up to $x^4=1/(3(s-1))$
and then decreases to a value at least one. Thus $F_s'-1$ changes
sign exactly once inside $(0,1)$, from negative to positive.
Since $F_s(x)-x$ vanishes at both endpoints, $F_s(x)<x$ inside.

Choose $s_n=s_*-(s_*-2)2^{-n}$ and $f_n=F_{s_n}$. Every endpoint
multiplier exceeds one, yet $\prod_n f_n'(1)$ is finite because
$f_n'(1)-1=O(2^{-n})$. Take $E_j=\{0\}$, $u_j(x)=x$ and $W_n=0$.
With $x_0=x>0$ and $x_j=f_j(x_{j-1})$, the pullback at time zero is
\[
 \alpha_0^{(N)}(x)=x\prod_{j=1}^N
              \frac{f_j(x_{j-1})}{x_{j-1}f_j'(x_{j-1})}.
\]
Its limit at one is positive. For fixed $0<x<1$, compactness gives
$\sup_{s,\,0<t\le x}F_s(t)/t<1$, so $x_j\to0$. The ratios in
the product tend to $1/4$ by the uniform expansion at zero.
The pointwise limit is therefore zero on $(0,1)$ and discontinuous
at one. A bounded Zygmund ball is equicontinuous, a contradiction.
\end{proof}

\section{Consequences for a single map}\label{d:sec:single}
We now repeat one map. In this case $P_n=P$ and $\Pc^{(n)}=P^n$.
For a general Zygmund initial field the bound for single products
still holds. Averaging gives a solution with the prescribed trace.

\begin{corollary}[The translated power]\label{d:th:pure}
\leancurrent{mapping/Universality/PowerBounds,mapping/Universality/PowerRecursion,mapping/Universality/TranslatedInterval,mapping/Universality/StationaryMeans}
Assume the norm hypotheses of Theorem~\ref{d:th:sequence} for one real order $\ell\ge4$.\index[subject]{translated powers!one map}
Let $c\in\R$, $Q(x)=|x|^\ell$ and $f=Q+c$.
Let $J$ be any nondegenerate compact interval containing zero with
$f(J)\subset J$. Take $W\in C^7(Q(J))$, put $v=W\circ Q$, and
suppose $\alpha_0\in Z(J)$ vanishes at zero and satisfies
\[
 \alpha_0\circ f-f'\alpha_0=v
 \quad\text{on}\quad E_f=\overline{\{f^j(0):j\ge0\}} .
\]
Set $\alpha_{n+1}(0)=0$ and, for $x\in J\setminus\{0\}$, set
\[
 \alpha_{n+1}(x)=\frac{\alpha_n(f(x))-v(x)}{f'(x)} .
\]
Then $\alpha_n|_{E_f}=\alpha_0|_{E_f}$ for every $n$, and
\[
 \boxed{\displaystyle
 \sup_{n\ge0}\|\alpha_n\|_{Z(J)}
 \le C\big(\|\alpha_0\|_{Z(J)}+\|W\|_{C^7(Q(J))}\big).}
\]
The constant is uniform in $J,c,\ell$ when the norm constants are
uniform. A subsequence of the Ces\`aro means converges uniformly
on $J$ to a Zygmund solution with the prescribed trace.
The same statements hold with $C^{6,\beta}$ in place of $C^7$
for $1/2<\beta<1$, with a constant depending also on $\beta$.
\end{corollary}

\begin{proof}
Let $r=\max_{x\in J}|x|$. Since $Q(J)=[0,r^\ell]$ and $f(J)\subset J$,
we have $r^\ell\le|J|\le2r$, hence $r<2$. Put $U(y)=W(y-c)$ on
$f(J)$ and extend it as in Section~\ref{d:sec:seqbounds}. Its
$C^{6,\beta}$ norm is controlled by that of $W$, including $\beta=1$.

The equation at zero gives $\alpha_0(c)=U(c)$. If $\alpha_n$ keeps
the trace on $E_f$, the centering in $P(\alpha_n-U)$ cancels.
Forward invariance and the equation on $E_f$ give the same trace at
the next step. Inductively,
\[
 \alpha_{n+1}=P(\alpha_n-U),\qquad
 \alpha_n=P^n\alpha_0-\sum_{j=1}^n P^jU .
\]
Apply Theorem~\ref{d:th:sequence} with $\Lambda=0$ to both terms.
The means are equicontinuous on $J$, so a subsequence converges
uniformly. Average $\alpha_n\circ f-f'\alpha_{n+1}=v$. The shifted
means differ by $(\alpha_N-\alpha_0)/N$, which tends uniformly to
zero. The trace and the second difference bounds pass to the limit.
\end{proof}

\begin{remark}
This includes $J=[c,f(c)]$ when it is invariant and contains zero.
No assumption on recurrence or the size of the critical orbit is needed.
For little Zygmund data see Corollary~\ref{d:th:powerlittle}. For
finite $E_f$ see Corollary~\ref{d:th:powerfinite}.
\end{remark}

\subsection*{Perturbing a single model}
Theorems~\ref{d:th:B} and~\ref{d:th:C} apply first to constant sequences.
For merely Zygmund data a common limit for the fields at all levels
comes from averaging. For little Zygmund data the iterates themselves
converge.

\begin{corollary}[Perturbing the diffeomorphic part]\label{d:th:main}
\leancurrent{mapping/Universality/StationaryLimit,mapping/Universality/RepeatedMap,mapping/Universality/FixedParameters,mapping/Universality/FixedRectangle,mapping/Universality/TerminalDecay}
Fix a real $\ell\ge4$ satisfying property~4. Put $Q(x)=|x|^\ell$.
Let $\phi_*:[0,1]\to I$ have $\phi_*'>0$, $\phi_*(1)=1$,
$\ell\phi_*'(1)>1$, with inverse $g$ as in Section~\ref{d:sec:propertyseven} and $\realrange \supset I$.
Assume property~7 for this $g$. For some $\varepsilon_*,C_*>0$
the following holds.

Let $\phi:[0,1]\to I$ have $\phi'>0$, $\phi(1)=1$,
$\|\phi-\phi_*\|_{6,\mathrm D}<\varepsilon_*$. Put $f=\phi\circ Q$,
$v=W\circ Q$ with $W\in C^{5,\mathrm D}([0,1])$.
Let $\alpha_0\in Z(I)$ vanish at zero and satisfy
\[
 \alpha_0\circ f-f'\alpha_0=v\quad\text{on}\quad
 E_f=\overline{\{f^j(0):j\ge0\}}.
\]
Set $\alpha_{n+1}(0)=0$ and
$\alpha_{n+1}(x)=(\alpha_n(f(x))-v(x))/f'(x)$ off zero. Then
$\alpha_n|_{E_f}=\alpha_0|_{E_f}$ for all $n$ and
\[
 \boxed{\displaystyle\sup_{n\ge0}\|\alpha_n\|_{Z(I)}
 \le C_*\big(\|\alpha_0\|_{Z(I)}+\|W\|_{5,\mathrm D}\big).}
\]
A subsequence of the Ces\`aro means converges uniformly to a
Zygmund solution of the equation on $I$ with the prescribed trace.
If $\alpha_0\in z(I)$, the full sequence converges uniformly to a
solution $\alpha$ with $\|\alpha\|_{Z(I)}\le C_*\|W\|_{5,\mathrm D}$.
\end{corollary}

\begin{proof}
Choose $b$ close to one so $g(b)<b^\ell$. Take $E_j=E_f$,
$u_j=\alpha_0$ and repeat the map and the forcing. Then
$\alpha_k^{(N)}=\alpha_{N-k}$. Theorem~\ref{d:th:B} gives the stated
bound. As for Corollary~\ref{d:th:pure}, take a uniform limit of a
subsequence of means and use the vanishing difference of shifted
means to obtain the equation. If $\alpha_0\in z(I)$, apply
Theorem~\ref{d:th:C} with $\omega_n=1$ and Section~\ref{d:sec:rates}.
For each fixed $k$ the limit of $\alpha_{N-k}$ is the same, and
$1/(d_1\vartheta_1)$ is absorbed in $C_*$.
\end{proof}

\begin{remark}
Take $\phi_*(t)=t^2+t-1$ and $g(z)=\sqrt{z+5/4}-1/2$.
Add $\lambda(t(1-t)+\eta(t))$ to $\phi_*$, where $\eta$ is a
nonzero smooth bump supported in $(1/4,3/4)$. For small nonzero
$\lambda$ the new endpoint multiplier is $\ell(3-\lambda)$.
Thus the corollary allows a nonanalytic perturbation which changes
a multiplier and cannot arise from a smooth increasing conjugacy.
\end{remark}

\section{Decay of the initial vector field}
In Corollary~\ref{d:th:main} we need the values of $\alpha_0$ on $E_f$.
When this set is finite, we can prescribe these values by a smooth
function. Its derivatives may be very large if two orbit points are
close. We will average the pullbacks in such a way that this cost
occurs just once in the sum.

\begin{corollary}[A finite postcritical set]\label{d:th:finite}
\leancurrent{mapping/Universality/FiniteOrbit,mapping/Universality/StationarySums,mapping/Universality/StationaryLimit,mapping/Universality/UniformTrace}
Under the hypotheses of Corollary~\ref{d:th:main}, suppose in addition\index[subject]{postcritical set!finite}
that $E_f$ is finite. Choose any $\beta_0\in C^\infty(I)$ agreeing
with $\alpha_0$ on $E_f$. If $\alpha_0$ is smooth we may take
$\beta_0=\alpha_0$. Use the same recursion,
\[
 \beta_{n+1}(0)=0,\qquad
 \beta_{n+1}(x)=\frac{\beta_n(f(x))-v(x)}{f'(x)}
 \quad(x\in I\setminus\{0\}).
\]
The iterates keep the prescribed trace. Their means satisfy
\begin{equation}\label{d:eq:finite-mean}
 \boxed{\displaystyle
 \left\|\frac1N\sum_{n=1}^N\beta_n\right\|_{Z(I)}
 \le C\|W\|_{5,\mathrm D}+\frac{C}{N}\|\beta_0\|_{5,\mathrm D}
 \quad(N\ge1).}
\end{equation}
In particular, one may choose $\beta_0$ so that the second term is
at most $C(E_f)\|\alpha_0\|_{Z(I)}/N$.
The iterates themselves converge uniformly on $I$ to a field
$\alpha$ independent of the smooth interpolant. We have
\[
 \alpha\circ f-f'\alpha=v,\qquad
 \alpha|_{E_f}=\alpha_0|_{E_f},\qquad
 \boxed{\|\alpha\|_{Z(I)}\le C\|W\|_{5,\mathrm D}.}
\]
One can also choose a smooth interpolant for which
$\sup_{n\ge0}\|\beta_n\|_{Z(I)}\le C\|W\|_{5,\mathrm D}$.
The constant $C$ has the same uniformity as in Corollary~\ref{d:th:main}.
It requires no bound on the number or separation of orbit points.
\end{corollary}

\begin{proof}
Take the same trace set $E_f$ and terminal field $\beta_0$ at all
times. Apply Theorem~\ref{d:th:C} with $\omega_n=1$ and $w_n=\beta_0$. This gives the
mean estimate, the limit, its independence and the bound for the
solution. Summing the $C^{5,\mathrm D}$ norms of the Lagrange
basis polynomials on $E_f$ gives the stated interpolation cost.

Extend $\alpha$ as in Section~\ref{d:sec:fit} and mollify it. The smooth fields
have $Z(I)$ norm at most $C\|\alpha\|_{Z(I)}$ and converge uniformly
to $\alpha$. Take disjoint intervals of radius $d\le1$ about the
finitely many points of $E_f$, allowing them to cross the endpoints.
Mollify finely enough that every nodal error is at most
$d\|\alpha\|_{Z(I)}$. Correct each error by a rescaled smooth bump
of radius $d$ equal to one at its center, multiplied by the error.
Disjoint supports give a Lipschitz bound $C\|\alpha\|_{Z(I)}$ for
their sum, independent of $d$. This gives the desired smooth trace
extension. Apply Corollary~\ref{d:th:main} to it.
\end{proof}

\subsection*{What tends to zero before taking means?}\label{d:sec:limits}
At each fixed triple one can measure the excess over the limiting
bound directly. Write $D_{x,r}u=(u(x-r)-2u(x)+u(x+r))/r$ for
$r>0$ and $x-r,x+r\in I$, and write $a_+=\max(a,0)$.

\begin{corollary}[A fixed triple]
\leancurrent{mapping/Universality/FixedTriple,mapping/Universality/StationarySums}
With the notation of Corollary~\ref{d:th:finite},
\[
 \sum_{n\ge1}
 \left(|D_{x,r}\beta_n|-C\|W\|_{5,\mathrm D}\right)_+
 \le C\|\beta_0\|_{5,\mathrm D}.
\]
\end{corollary}
\begin{proof}
In a finite initial segment select the indices for which the excess
is positive. Give them the signs of $D_{x,r}\beta_n$ and the other
indices coefficient zero. Use \eqref{d:eq:weighted} with $k=0$, $u_j=w_j=\beta_0$ and the same map at every time. Then $\eta=0$ and $\max_n|\lambda_{\ge n}|$ is at
most the number selected. Apply the fixed difference to the sum,
subtract $C\|W\|_{5,\mathrm D}$ for each selected index, and let
the length of the segment increase.
\end{proof}

\begin{proposition}[A moving triple]\label{d:prop:shrinking}
\leancurrent{mapping/Universality/QuadraticChart,mapping/Universality/QuadraticModels,mapping/Universality/QuadraticPull,mapping/Universality/MovingTriple}
Even with $W=0$ and $\beta_0$ smooth and zero on $E_f$, the
seminorms $[\beta_n]_{Z(I)}$ can stay bounded away from zero.
\end{proposition}
\begin{proof}
Take $\phi_*(t)=\phi(t)=(9t+t^2)/10$, so
$g(z)=\sqrt{10z+81/4}-9/2$ on the principal branch. This inverse
is univalent, extends across $I$ and omits the part of $\HH$ with
real part below $-9/2$. Here $E_f=\{0\}$ and $f'(1)=11\ell/10>1$.
Take a contracting inverse branch $\varrho$ of $f$ fixing $1$ on
$[a,1]$ with $0<a<1$. Fix $a<t<1$ and take
$\beta_0\in C_c^\infty((a,1))$ with $\beta_0(t)=1$. The iterates
vanish at $\varrho^n(a)$ and $1$, while
$\beta_n(\varrho^n(t))=(\varrho^n)'(t)$. Chord interpolation gives
\[
 [\beta_n]_{Z(I)}\ge
 \frac{2(\varrho^n)'(t)}{1-\varrho^n(a)}\ge c_0>0 .
\]
For the last bound, the oscillation of $\log (\varrho^n)'$ is at most
$\operatorname{Lip}(\log \varrho')(1-a)\sum_{j\ge0}\|\varrho'\|_\infty^j$.
The shrinking interval thus retains a nonzero seminorm even as
the fields tend uniformly to zero.
\end{proof}

\subsection*{Which initial fields give the same limit?}
With smooth terminal data the estimate for weighted sums gives
more than uniform convergence. We may take absolute values of
the successive increments before we sum them.

\begin{corollary}[Successive differences]
\leancurrent{mapping/Universality/SuccessiveDifferences,mapping/Universality/IntervalSigns,mapping/Universality/StationarySums}
In Corollary~\ref{d:th:main}, for any smooth initial field $\beta_0$
with the prescribed trace, $\sum_{j\ge1}|\beta_j-\beta_{j-1}|$
converges uniformly on $I$. The critical orbit may be infinite.
\end{corollary}
\begin{proof}
For $|e_j|\le1$ put $e_{N+1}=0$ and $\lambda_j=e_j-e_{j+1}$. Then
\[
 \sum_{j=1}^N e_j(\beta_j-\beta_{j-1})
     =-e_1\beta_0+\sum_{j=1}^N\lambda_j\beta_j .
\]
In \eqref{d:eq:weighted} take $k=0$ and $u_j=w_j=\beta_0$. The tail
sums are $e_j$. Thus the signed sums are bounded in $Z(I)$
independently of $N$ and the signs. Their pointwise maxima are
increasing and equicontinuous, giving uniform convergence as in Section~\ref{d:sec:seqbounds}.
\end{proof}

\begin{corollary}[Little Zygmund representatives]
\leancurrent{mapping/Universality/LittleRepresentatives,mapping/Universality/StationaryLimit,mapping/Universality/StationarySums,mapping/Universality/SameForcing}
In Corollary~\ref{d:th:main}, take $\alpha_0,\beta_0\in z(I)$ with the\index[subject]{little Zygmund class!representatives}
same trace. Their iterates have the same uniform limit, and
\[
 \lim_{N\to\infty}\left\|
 \frac1N\sum_{n=1}^N(\alpha_n-\beta_n)\right\|_{Z(I)}=0 .
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{d:th:C} with zero forcing and the same terminal
field $\alpha_0-\beta_0$ at all times. It vanishes on $E_f$.
The uniform limit is zero and the estimate for the means tends to
zero. This includes the smooth interpolants in Corollary~\ref{d:th:finite}.
\end{proof}

\begin{remark}[A general Zygmund field can retain its initial values]
Return to Proposition~\ref{d:prop:shrinking}, with $W=0$, but now take
$\alpha_0(x)=x\log|x|$ and $\alpha_0(0)=0$. This field is Zygmund.
Scaling a normalized second difference to step one cancels the
linear term containing the logarithm of the step. The step-one
differences are continuous and tend to zero at infinity.

Fix $0<x<1$ and write $x_j=f^j(x)$. Then $0<x_j\le x^{\ell^j}$.
Logarithmic differentiation gives
\[
 \alpha_n(x)=\frac{x_n\log x_n}{(f^n)'(x)}
 =\frac{x\log x_n}{\ell^n}
 \prod_{j=0}^{n-1}\left(1+\frac{x_j^\ell}{9+x_j^\ell}\right)^{-1}.
\]
The product has a positive limit and $-\log x_n\ge\ell^n(-\log x)$.
All the values stay negative and bounded away from zero at this
fixed $x$. Even their means cannot tend to zero. The smooth zero
field has exactly the same trace.
\end{remark}

\section{Translated powers and little Zygmund fields}\label{d:sec:little}
For the single map in Corollary~\ref{d:th:pure}, Theorem~\ref{d:th:sequence}
gives a rate for the contribution of the initial field to the mean
$B_Nu=N^{-1}\sum_{n=1}^NP^nu$. Recall that $u\in z(J)$ means
$\Omega_u(h)\to0$ as $h\downarrow0$. In particular
$C^1(J)\subset z(J)$, since $\Omega_u(h)\le\omega_{u'}(h)$.
The approximation in Section~\ref{d:sec:seqdecay} shows that $z(J)$
is the closure of smooth fields in $Z(J)$.

\begin{corollary}[Decay of the initial field]\label{d:th:powerlittle}
\leancurrent{mapping/Universality/PowerSeriesLimit,mapping/Universality/PowerBounds,mapping/Universality/TerminalPowers}
Let $f(x)=|x|^\ell+c$ on $J$ as in Corollary~\ref{d:th:pure}, for
real $\ell\ge4$. Assume
properties 1, 4 and 5 and comparison with area. The critical orbit
may be arbitrary. For every $u\in z(J)$ we have
\[
 \boxed{\displaystyle
 \|P^n u\|_{\infty,J}\longrightarrow0,\qquad
 \|B_Nu\|_{Z(J)}
 \le C\left(\Omega_u(N^{-1/6})+\frac{\|u\|_{\infty,J}}{N}\right)
 \longrightarrow0.}
\]
For $u\in C^7(J)$ we also have
$\|B_Nu\|_{Z(J)}\le C\|u\|_{C^7(J)}/N$.

Suppose now that $W,\alpha_0$ satisfy the hypotheses of
Corollary~\ref{d:th:pure} with $\alpha_0\in z(J)$. Put $U(y)=W(y-c)$
on $f(J)$. The iterates $\alpha_n$ converge uniformly on $J$ to
\[
 \alpha=-\sum_{j\ge1}P^jU,\qquad
 \alpha\circ f-f'\alpha=W\circ Q,\qquad
 \alpha|_{E_f}=\alpha_0|_{E_f}.
\]
The series converges absolutely and uniformly on $J$. Moreover,
\[
 \left\|\frac1N\sum_{n=1}^N\alpha_n\right\|_{Z(J)}
 \le C\|W\|_{C^7(Q(J))}+\|B_N\alpha_0\|_{Z(J)},\qquad
 \boxed{\|\alpha\|_{Z(J)}\le C\|W\|_{C^7(Q(J))}.}
\]
We may replace $C^7$ by $C^{6,\sigma}$ for $1/2<\sigma<1$, with
the same uniformity as in Corollary~\ref{d:th:pure}.
\end{corollary}

\begin{proof}
The first two assertions follow from Theorem~\ref{d:th:sequence}
with $a_n=1$, $c_n=c$ and $\ell_n=\ell$. For the smooth estimate
take $e_n=1/N$ in \eqref{d:eq:fullsigned}.
The identity in the proof of Corollary~\ref{d:th:pure} gives
\[
 \alpha_n=P^n\alpha_0-\sum_{j=1}^nP^jU,\qquad
 \frac1N\sum_{n=1}^N\alpha_n
 =B_N\alpha_0-\sum_{j=1}^N\frac{N-j+1}{N}P^jU .
\]
The first term in the first identity tends uniformly to zero and
the series converges absolutely and uniformly. Pass to the limit
on $E_f$ and in $\alpha_n\circ f-f'\alpha_{n+1}=W\circ Q$.
In the mean each weight is at most one. Apply \eqref{d:eq:fullsigned}
to the corrections and use lower semicontinuity for the limit bound.
\end{proof}

\begin{remark}
The norm estimate concerns the initial term $B_N\alpha_0$ in the
mean. Even for a smooth field, the individual terms $P^n\alpha_0$
can retain a positive Zygmund seminorm on shrinking intervals.
We give an example in Section~\ref{d:sec:slow}.
\end{remark}

\subsection*{When the critical orbit is finite}
We can now prescribe just the trace and choose a smooth initial
field afterwards. Its derivatives may be large, but their cost
in the mean is divided by $N$.

\begin{corollary}[A finite critical orbit]\label{d:th:powerfinite}
\leancurrent{mapping/Universality/PowerFinite,mapping/Universality/PowerSeriesLimit,mapping/Universality/LittleInterval}
Assume the hypotheses of Corollary~\ref{d:th:pure} with $E_f$ finite.
Choose any smooth $\beta_0$ on $J$ agreeing with $\alpha_0$ on $E_f$ and iterate it
by the same recursion. Then $\beta_n|_{E_f}=\alpha_0|_{E_f}$ and
\[
 \boxed{\displaystyle
 \left\|\frac1N\sum_{n=1}^N\beta_n\right\|_{Z(J)}
 \le C\|W\|_{C^7(Q(J))}+\frac C N\|\beta_0\|_{C^7(J)}.}
\]
The iterates converge uniformly to the solution of
Corollary~\ref{d:th:powerlittle}, independently of the interpolant.
The bound $\|\alpha\|_{Z(J)}\le C\|W\|_{C^7(Q(J))}$ is independent
of the number and spacing of the orbit points. The same conclusions
hold with $C^{6,\sigma}$ for $1/2<\sigma<1$.
\end{corollary}
\begin{proof}
The equation on $E_f$ uses only values there since $f(E_f)\subset E_f$.
Thus $\beta_0\in z(J)$ satisfies the trace condition. Apply
Corollary~\ref{d:th:powerlittle} and its smooth estimate. The series for
$\alpha$ depends only on $f$ and $W$.
\end{proof}

\subsection*{Two ways to interpolate}

\begin{proposition}[Bounds for the interpolant]
\leancurrent{mapping/Universality/UniformTrace,mapping/Universality/LagrangeTrace,mapping/Universality/SmoothTrace}
Under the hypotheses of Corollary~\ref{d:th:powerfinite}, the Lagrange
interpolant satisfies
\[
 \|\beta_0\|_{C^7(J)}\le C(E_f)\|\alpha_0\|_{Z(J)} .
\]
There is also a smooth choice of $\beta_0$ for which
$\sup_{n\ge0}\|\beta_n\|_{Z(J)}\le C\|W\|_{C^7(Q(J))}$
with $C$ independent of $E_f$. Both assertions hold with
$C^{6,\sigma}$ for $1/2<\sigma<1$.
\end{proposition}
\begin{proof}
Sum the norms of the Lagrange basis polynomials on $[-2,2]$.
For the second assertion, smooth $\alpha$ and correct its values
on $E_f$ as in Corollary~\ref{d:th:finite}. Use the reflected extension from
Section~\ref{d:sec:seqbounds}, adding the chord back, and an even mollifier, which preserves the
affine chord. The reflected remainder has supremum at most
$2\|\alpha\|_\infty$, so the bound is uniform even on short intervals.
Applying Corollary~\ref{d:th:pure} to this smooth choice gives the result.
\end{proof}

\begin{remark}[Weighted sums]
For a smooth initial field the estimate \eqref{d:eq:weighted} also
holds here with the norms of Corollary~\ref{d:th:powerfinite}. In
$\sum_{n=1}^N\lambda_n\beta_n$ the coefficients of $P^j\beta_0$ and
$P^jU$ are $\lambda_j$ and $-\sum_{n=j}^N\lambda_n$, respectively.
Apply \eqref{d:eq:fullsigned} to each sum.
\end{remark}

\begin{remark}[A Zygmund field with zero trace can persist]
Take $c=0$, $J=[-1,1]$ and $W=0$. The Zygmund field
$\alpha_0(x)=x\log|x|$, extended by zero at the origin, has the
same trace on $E_f=\{0\}$ as the zero field. Yet for $x\ne0$,
\[
 P\alpha_0(x)=\frac{|x|^\ell\log(|x|^\ell)}
 {\ell\,\operatorname{sgn}(x)|x|^{\ell-1}}=x\log|x|.
\]
Every mean equals $\alpha_0$. This field lies outside $z(J)$ since
the normalized second difference at $0,h,2h$ is $2\log 2$.
\end{remark}

\label{d:sec:slow}
\subsection*{One bump at each scale}
For a $C^1$ field the rate in Corollary~\ref{d:th:powerlittle} involves
the modulus of continuity of its derivative. For example, a
$\gamma$-H\"older derivative gives $\|B_Nu\|_{Z(J)}=O(N^{-\gamma/6})$
for $0<\gamma\le1$. What if we only know that $u$ is $C^1$?

\begin{proposition}[Arbitrarily slow decay]
\leancurrent{mapping/Universality/SlowMeans,mapping/Universality/LogSamples,mapping/Universality/SparseBumps}
Let $c=0$, $J=[-1,1]$ and $W=0$. For any decreasing sequence\index[subject]{little Zygmund class!arbitrarily slow decay}
$d_N>0$ tending to zero there exists a single $u\in C^1(J)$
vanishing at zero such that
\[
 \|B_Nu\|_{Z(J)}\ge d_N\quad\text{for every }N\ge1,
 \qquad \|B_Nu\|_{Z(J)}\longrightarrow0 .
\]
\end{proposition}
\begin{proof}
Near the fixed endpoint $1$ use the coordinate $x=e^{-s}$,
in which $f$ sends $s$ to $\ell s$. Choose a smooth bump $\chi$
supported in $(1/2,3/2)$ with $\chi(1)=1$. Set $u=0$ on $[-1,0]$
and define
\[
 u(e^{-s})=e^{-s}\sum_{k\ge0}\ell^{-k}d_{k+1}\chi(\ell^k s),
 \qquad s\ge0 .
\]
The supports are disjoint since $\ell\ge4$. Each bump has
$C^1$ norm at most $C d_{k+1}$ in the $x$ coordinate. Thus the
tails tend to zero in $C^1$, including at the accumulation point $1$.

For $h=\ell^{-N}$ and $1\le n\le N$ we have
\[
 P^nu(e^{-sh})=\ell^{-n}e^{-sh}e^{\ell^n sh}u(e^{-\ell^n sh}).
\]
At $s=1$ only the bump $k=N-n$ contributes, giving
$h e^{-h}d_{N-n+1}$. Thus each of the first $N$ pullbacks samples
a different bump at the same point. In particular,
\[
 B_Nu(e^{-h})=h e^{-h}\frac{d_1+\cdots+d_N}{N}\ge h e^{-h}d_N .
\]
At $s=1/2$ and $3/2$ all bumps vanish. Hence $B_Nu$ vanishes
at the endpoints of $[e^{-3h/2},e^{-h/2}]$.
The interval has length at most $h$. Chord interpolation gives
$[B_Nu]_{Z(J)}\ge2e^{-h}d_N\ge d_N$. Convergence follows from
Corollary~\ref{d:th:powerlittle}.
\end{proof}

\begin{remark}[Why we average]
Keep just the first bump with coefficient one. This gives a smooth
field. At time $n=N$ the same calculation gives
$[P^Nu]_{Z(J)}\ge2e^{-\ell^{-N}}$. Thus the individual terms can
tend uniformly to zero while their Zygmund seminorms stay positive.
\end{remark}

\section{The contribution of the omitted set}\label{d:factorsec}\index[subject]{omitted area!summability}
For diffeomorphic parts with a holomorphic inverse we use property~6, the
inequality \eqref{d:sixth}. For the weighted estimates that follow
we assume properties 1, 4 and 6. Let us first see what conformal
invariance and disjoint restriction alone give us.

\begin{lemma}[The ordinary restriction loss]\label{d:factorstep}
\leancurrent{mapping/Universality/OrdinaryRestriction,mapping/Universality/PositiveArea}
For $V=\psi(\HH)$ and $O=\HH\setminus V$, properties 1 and 2 give
\[
 M(q)-M(\psi^*q)=M(q)-M_V(q|_V)\ge\int_O|q|\dA .
\]
This loss is strictly positive if $q\ne0$ and $O$ has positive area.
\end{lemma}
\begin{proof}
The map $\psi:\HH\to V$ is a conformal bijection. Apply property 1
to it, then property 2 to $V\subset\HH$. A nonzero holomorphic
function has only isolated zeros.
\end{proof}

\begin{proposition}[Why we specify the sixth property]\label{d:separation}
\leancurrent{mapping/Universality/AreaProperties,mapping/Universality/StrictArea,mapping/Universality/QuadrantChart,mapping/Universality/AreaPeak,mapping/Universality/SixthIndependent}
Even with the first five properties at order four, the ordinary
loss need not bound $\vartheta(O)[q]_1$ times any fixed positive constant.
\end{proposition}
\begin{proof}
Use area $I$ at order four. It has properties 1--3 directly and
the inequality of property 4 by the complete layer formula
\eqref{an:layerformula} of Lemma~\ref{an:layers}. Let us check that
this inequality is strict. Suppose that
$I_{S_1}(\T_4\stripQ)=I_{S_4}(\stripQ)$ for some
$\stripQ\in A^1(S_4)$ which is not zero. The four summands of the
layer formula are holomorphic on $S_1$ and none of them vanishes
identically. Equality in the triangle inequality for the area forces
them to point in the same direction at almost every point. So the
quotient of any two of them takes its values in $[0,\infty)$, and it
is a constant. The first two summands are complex conjugates of each
other on the line $\im z=1$, and the second and the third on the
real line. So $\stripQ$ is real on the lines $\im z=1$ and
$\im z=2$. Reflecting in the first line and then in the second we
get $\stripQ(z+2\ii)=\stripQ(z)$ for $0<\im z<2$. Thus $\stripQ$
continues to an entire function of period $2\ii$, and
$\stripQ(z)=g(e^{\pi z})$ with $g$ holomorphic on $\C\setminus\{0\}$.
The change of variable $w=e^{\pi z}$ gives
\[
 \int_{S_2}|\stripQ|\dA=\frac1{\pi^2}\int_{\C}\frac{|g(w)|}{|w|^2}\dA(w)
 \ \ge\ \frac{2}{\pi}\,|a_k|\int_0^\infty r^{k-1}\,\dd r
\]
for each coefficient $a_k$ of the Laurent series of $g$, because the
mean of $|g|$ on the circle of radius $r$ is at least $|a_k|r^k$.
The last integral diverges for every integer $k$. So $g=0$, a
contradiction, and area has property 4 at order four. For property 5,
take any witness $F$ of \eqref{d:fifth} at this order for the assumed
norm $M\le C_{\rm eq} I$ on holomorphic coefficients. Then $0\le F/C_{\rm eq}\le I$,
and division by $C_{\rm eq}$ gives property 5 for area with $\kappa_\supprad /C_{\rm eq}$.

Take $\psi(z)=\sqrt{z}$ with the principal branch. It omits the left
half of $\HH$ up to its boundary. For $0<h<1/4$ let
\[
 q_h(z)=h^6(z-1/2+\ii h)^{-8}.
\]
On $O$ the pole stays at distance at least $1/2$, so
$I(q_h)-I(\psi^*q_h)=\int_O|q_h|\dA=O(h^6)$ by radial integration.
On $|x-1/2|<h$, $h<y<2h$, we have $|q_h|\ge c_0h^{-2}$ for a
numerical $c_0>0$. Hence $[q_h]_1\ge c_0 h^5$ after decreasing $c_0$.
The ratio tends to zero although $\vartheta(O)=2/15$.
\end{proof}

\begin{remark}[The square root]\label{d:squareroot}
Take $\psi(z)=\sqrt{z-a}-b$ with $a\in\R$, $b\ge0$. Its image is
the part of $\HH$ to the right of $x=-b$, so $\vartheta(O)=(2/15)e^{-4b}$.
On $(a,\infty)$ the inverse chart has real values and its diffeomorphic part
is $\phi(t)=a+(t+b)^2$ on $(-b,\infty)$. For the one-map application
we need zero inside the domain of $\phi$, which holds for $b>0$.
\end{remark}

\section{Keeping the terminal norm}
For $n\ge1$ choose an order $\ell_n\in\mathcal L$ and a holomorphic injection
$\psi_n:\HH\to\HH$. Write $\vartheta_n=\vartheta(\HH\setminus\psi_n(\HH))$.
Starting with $p_0=q\in A^1(\HH)$, record the differential before
and after each restriction,
\begin{equation}\label{d:qn}
 q_n=\T^\HH_{\ell_n,0}p_{n-1},\qquad p_n=\psi_n^*q_n.
\end{equation}
Here $q_n$ is the differential that tests the regular correction at
step $n$. The term $p_N$ will test the terminal field.

\begin{proposition}[Weighted local sizes]\label{d:factorlocal}
\leancurrent{mapping/Universality/WeightedFactors,mapping/Universality/RestrictionFamily}
For all $N\ge1$,
\begin{equation}\label{d:p:eq:weighted}
 \boxed{\displaystyle\sum_{n=1}^N\vartheta_n[q_n]_\supprad 
       \le \frac1{c_\supprad }\big(M(q)-M(p_N)\big).}
\end{equation}
If $\vartheta_n\ge\vartheta_*>0$ for every $n$, then
$\sum_{n\ge1}[q_n]_\supprad \le M(q)/(c_\supprad \vartheta_*)$.
\end{proposition}
\begin{proof}
By \eqref{d:sixth} and nonexpansion of the folding map,
$c_\supprad \vartheta_n[q_n]_\supprad \le M(q_n)-M(p_n)\le M(p_{n-1})-M(p_n)$.
Sum and keep the last term.
\end{proof}

\subsection*{The order of the two operations}
An inverse chart (Definition~\ref{a:factordef}) $(\psi,\realrange )$ marks a nonempty open
interval $\realrange \subset\R$ where $\psi$ extends continuously with real
values. The inverse on $\psi(\realrange )$ is the diffeomorphic part $\phi$. For $v$ compactly
supported in $\realrange $ put
\[
 A_\phi v(t)=
 \begin{cases}
  v(\phi(t))/\phi'(t),& t\in\psi(\realrange ),\\
  0,&t\notin\psi(\realrange ).
 \end{cases}
 \qquad \Pc_\ell=P_{\ell,0},\qquad P_{\ell,\phi}=\Pc_\ell A_\phi .
\]
For $v\in Z(\R)$ the folding map and the diffeomorphic part (Proposition~\ref{a:transpose}) preserve
the class on their stated domains. The two identities are
\begin{equation}\label{d:p:eq:transposes}
 \Gamma_{\Pc_\ell v}(p)=\Gamma_v(\T^\HH_{\ell,0}p),\qquad
 \Gamma_{A_\phi v}(q)=\Gamma_v(\psi^*q).
\end{equation}
For clarity, the first identity holds for every $\ell\in\mathcal L$.
By Lemma~\ref{d:nonexp} we have $|\Theta(\Pc_\ell v)|\le
M^*(v) M(q_\Theta)$ on tests. Apply this to second differences.
At zero, the local Zygmund modulus gives
$\Pc_\ell v(x)=O(|x|\log(e/|x|))$ by \eqref{d:Pdef}. The modulus
follows by doubling the increment in a fixed neighborhood, as in
Lemma~\ref{d:zyg}. This proves membership in $Z(\R)$, so the identity
extends by density. The second identity is the boundary change of
variable of Chapter~\ref{ch:answer}. Its two sides are continuous by area equivalence.

\section{Summability and corrected pullbacks}
Take inverse charts $(\psi_n,\realrange_n)$ with diffeomorphic parts $\phi_n$. To distinguish
these products from the translated powers in Section~\ref{d:statsec}, write
$P_{n,\phi}=P_{\ell_n,\phi_n}$. Let $L\ge0$ and suppose
\begin{equation}\label{d:p:eq:scale}
 U_n\in C^7_\supprad ,\qquad \|U_n\|_{C^7}\le L\vartheta_n,\qquad
 \Lambda_\supprad =250\sqrt \supprad /c_\supprad  .
\end{equation}
For $\vartheta_n\ge\vartheta_*>0$ we may take $L=\sup_n\|U_n\|_{C^7}/\vartheta_*$.
Arbitrarily small weights are allowed if the corrections decrease
accordingly.

\begin{theorem}[Summability with diffeomorphic parts]\label{d:factorsum}
\leancurrent{mapping/Universality/ChartSummability,mapping/Universality/StepSums,mapping/Universality/StepEstimate,mapping/Universality/ChartSequence,mapping/Universality/WeightedFactors,mapping/Universality/SupportedSums}
Assume \eqref{d:p:eq:scale} for $n\ge1$. Form the fields\index[subject]{summability!diffeomorphic parts}
\[
 u_n=P_{1,\phi}\cdots P_{n-1,\phi}\Pc_{\ell_n}U_n .
\]
Assume that $P_{k+1,\phi}\cdots P_{n-1,\phi}\Pc_{\ell_n}U_n$ has
compact support in $\realrange_k$ for all $1\le k<n$. Empty products are
identities. Then for every test $\Theta$,
\[
 \sum_{n\ge1}|\Theta(u_n)|\le \Lambda_\supprad  L\, M(q_\Theta).
\]
For each $x\in\R$ and $r>0$ and all $|\varepsilon_n|\le1$,
\[
 \sum_{n\ge1}\frac{|\Delta_r^2u_n(x)|}{r}\le\pi C_0\Lambda_\supprad  L,\qquad
 \left[\sum_{n=1}^N\varepsilon_n u_n\right]_Z\le\pi C_0\Lambda_\supprad  L.
\]
 If the $u_n$ vanish
outside a common compact interval $X$, then
\[
 \sup_x\sum_{n\ge1}|u_n(x)|\le\tfrac12 |X|\pi C_0\Lambda_\supprad  L,\qquad
 \lim_{N\to\infty}\sup_x\sum_{n\ge N}|u_n(x)|=0 .
\]
\end{theorem}
\begin{proof}
With $p_0=q_\Theta$, the two identities \eqref{d:p:eq:transposes} give
$\Theta(u_n)=\Gamma_{U_n}(q_n)$. Use Lemma~\ref{d:pairingall},
\eqref{d:p:eq:scale} and Proposition~\ref{d:factorlocal}. The normalized
second difference has norm $\pi C_0$. For the assertion about values,
every signed sum vanishes at the two endpoints of $X$ by continuity.
Apply Lemma~\ref{d:zyg} and choose signs at a point to bound the
absolute sums. Choosing signs of the increments gives equicontinuity,
as in Theorem~\ref{d:decay}. The increasing limit is continuous on $X$.
Dini's theorem proves uniform convergence there and hence on the line.
\end{proof}

\begin{theorem}[A maximum for corrected pullbacks]\label{d:corrected}
\leancurrent{mapping/Universality/ChartMaximum,mapping/Universality/StepEstimate,mapping/Universality/ChartSequence,mapping/Universality/WeightedFactors}
Assume \eqref{d:p:eq:scale} for $1\le n\le N$ and $\alpha_N\in Z(\R)$.\index[subject]{corrected pullback}
Define in descending order
\[
 \alpha_{n-1}=\Pc_{\ell_n}(A_{\phi_n}\alpha_n-U_n),
 \qquad n=N,\ldots,1.
\]
Suppose $\alpha_n$ has compact support in $\realrange_n$ for $1\le n\le N$.
All these fields belong to $Z(\R)$, and
\begin{equation}\label{d:p:eq:max}
 \boxed{M^*(\alpha_0)\le\max\{M^*(\alpha_N),\,\Lambda_\supprad  L\}.}
\end{equation}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{d:corrected}]
Membership in $Z(\R)$ follows by downward induction. Take $p_0=q$
and use \eqref{d:p:eq:transposes} at each step. Then
\[
 \Gamma_{\alpha_{n-1}}(p_{n-1})
       =\Gamma_{\alpha_n}(p_n)-\Gamma_{U_n}(q_n).
\]
After adding these identities we can use both terms on the right of
\eqref{d:p:eq:weighted}. This gives
\begin{align*}
 |\Gamma_{\alpha_0}(q)|
 &\le M^*(\alpha_N)M(p_N)+250\sqrt \supprad \,L\sum_{n=1}^N\vartheta_n[q_n]_\supprad \\
 &\le M^*(\alpha_N)M(p_N)+\Lambda_\supprad  L\big(M(q)-M(p_N)\big).
\end{align*}
The two nonnegative coefficients $M(p_N)$ and $M(q)-M(p_N)$
add up to $M(q)$. Divide by $M(q)$ for $q\ne0$ and take the supremum.
\end{proof}
In the Zygmund seminorm, \eqref{d:dualcomp} gives
\[
 [\alpha_0]_Z\le
 \max\left\{\frac{2C_0}{C_1}[\alpha_N]_Z,\ \pi C_0\Lambda_\supprad  L\right\}.
\]
In particular the bound is uniform in the length of a block. The
coefficient of the terminal dual size in \eqref{d:p:eq:max} is one.

\section{The infinitesimal pullback argument for one map}\label{d:p:sec:one}\index[subject]{infinitesimal pullback argument!one map}
Fix an inverse chart $(\psi,\realrange )$ with $0\in\psi(\realrange )$, diffeomorphic part $\phi$,
weight $\vartheta_*=\vartheta(\HH\setminus\psi(\HH))>0$ and order $\ell\in\mathcal L$.
The map and its critical value are
\[
 f(x)=\phi(|x|^\ell)\quad (|x|^\ell\in\psi(\realrange )),\qquad c=f(0)=\phi(0).
\]
Take a compact interval $X\subset\realrange $ containing $c$. We say that $X$ is \dfn[trapped set]{trapped} if $f^{-1}(X)=\{x\in\R: |x|^\ell\in\psi(X)\}\subset X$.
This is a condition on preimages, which is the direction in which
the supports move. For example, if $X=[-1,1]$ and $f(1)=1$,
then $\psi(1)=1$, $\psi(-1)\le0$ and $f^{-1}(X)=[-1,1]$.

\begin{lemma}[Supports]\label{d:supports}
\leancurrent{mapping/Universality/FoldedSupport}
Let $v$ vanish outside $X$ and let $U$ vanish on
$[0,\infty)\setminus\psi(X)$. If $(A_\phi v-U)(0)=0$, then
$\Pc_\ell(A_\phi v-U)$ vanishes outside $f^{-1}(X)$.
\end{lemma}
\begin{proof}
The field $A_\phi v-U$ vanishes on the positive half-line outside
$\psi(X)$. Since the subtracted constant in \eqref{d:Pdef} is zero,
the new field vanishes unless $|x|^\ell\in\psi(X)$.
\end{proof}

The maximum estimate is stated backwards because we start with a
terminal field. To construct a solution we run the iteration forwards.
Each finite string may be read in reverse order.

\begin{corollary}[Infinitesimal pullback]\label{d:onemap}
\leancurrent{mapping/Universality/ChartOrbit,mapping/Universality/ChartDynamics,mapping/Universality/ChartMaximum,mapping/Universality/FamilyComparison,mapping/Universality/CesaroEquation}
Assume $X$ is trapped. Take $U\in C^7_\supprad $ vanishing on
$[0,\infty)\setminus\psi(X)$. For $x\in f^{-1}(X)$ put
$v(x)=U(|x|^\ell)\phi'(|x|^\ell)$. Suppose $\alpha_0\in Z(\R)$
vanishes outside $X$ and set
\[
 \alpha_{n+1}=\Pc_\ell(A_\phi\alpha_n-U),\qquad n\ge0 .
\]
Assume the critical value constraint $\alpha_n(c)=U(0)\phi'(0)$ holds
for every $n\ge0$. Then each $\alpha_n$ belongs to $Z(\R)$ and vanishes
off $X$. For $n\ge0$, $\alpha_{n+1}$ vanishes off $f^{-1}(X)$ and
\[
 \alpha_{n+1}(x)=\frac{\alpha_n(f(x))-v(x)}{f'(x)}
 \qquad(x\in f^{-1}(X),\ x\ne0).
\]
For every $n\ge0$ we have
\begin{equation}\label{d:onemapbound}
 [\alpha_n]_Z\le H_X:=
 \max\left\{\frac{2C_0}{C_1}[\alpha_0]_Z,\,
       \frac{\pi C_0\Lambda_\supprad }{\vartheta_*}\,\|U\|_{C^7}\right\},
 \qquad \|\alpha_n\|_\infty\le\tfrac12|X|H_X .
\end{equation}
A subsequence of the Ces\`aro means converges uniformly to a field
$\alpha\in Z(\R)$ satisfying the same bounds, supported in $f^{-1}(X)$
and solving
\[
 \boxed{\alpha(f(x))-f'(x)\alpha(x)=v(x)\qquad(x\in f^{-1}(X)).}
\]
At every point where all iterates agree with $\alpha_0$, so does $\alpha$.
\end{corollary}
\begin{proof}
At zero, $(A_\phi\alpha_n)(0)=\alpha_n(c)/\phi'(0)=U(0)$.
Lemma~\ref{d:supports} proves the support assertion by induction.
The quotient formula follows from \eqref{d:Pdef} and the chain rule.
For a string of length $n$, use Theorem~\ref{d:corrected} with
terminal field $\alpha_0$ and $L=\|U\|_{C^7}/\vartheta_*$.
The seminorm estimate follows from \eqref{d:dualcomp}. Lemma~\ref{d:zyg}
gives the bound on values and equicontinuity.

The means $b_N=N^{-1}\sum_{n=0}^{N-1}\alpha_n$ have a uniformly
convergent subsequence by compactness on $X$ and the common support.
The shifted means differ from $b_N$ by $(\alpha_N-\alpha_0)/N$, which
tends uniformly to zero. They vanish off $f^{-1}(X)$. Hence the limit
has the required support and inherits the estimates by taking limits
of values and second differences. Average the quotient formula and
pass to the limit at each $x\ne0$ in $f^{-1}(X)$. At zero the equation
reduces to $\alpha(c)=v(0)$, which is the prescribed constraint.
The means preserve any common value of the iterates.
\end{proof}

\section{The critical orbit}
\begin{remark}[A prescribed field]\label{d:prescribed}
The condition at the critical value need not be checked independently
at every step. Let $X_0\subset f^{-1}(X)$ contain zero and satisfy
$f(X_0)\subset X_0$. Suppose
\[
 \alpha_0(0)=0,\qquad
 \alpha_0(f(x))-f'(x)\alpha_0(x)=v(x)\quad(x\in X_0).
\]
Then $\alpha_n=\alpha_0$ on $X_0$ for every $n$. In fact, if this
holds at step $n$, the equation at zero gives
$\alpha_n(c)=\alpha_0(c)=v(0)$ since $c\in X_0$. The computation of
Corollary~\ref{d:onemap} now applies at this step. The quotient gives
$\alpha_{n+1}(x)=\alpha_0(x)$ on $X_0\setminus\{0\}$, and both values
are zero at zero. Thus the solution retains the prescribed values.
\end{remark}

For an uncorrected pullback only the orbit up to the first failure
of the quotient formula matters. Write $Y=f^{-1}(X)\setminus\{0\}$ for
the set where we can continue and divide by $f'$.

\begin{corollary}[Vanishing on the critical orbit]\label{d:orbit}
\leancurrent{mapping/Universality/ChartSeries,mapping/Universality/ChartSummability,mapping/Universality/ChartDynamics}
Keep the map, inverse chart, positive weight and trapped interval
of Corollary~\ref{d:onemap}. Write $P=\Pc_\ell A_\phi$. Let $u$ vanish
outside $X$ and assume $A_\phi u\in C^7_\supprad $. Suppose
\[
 u(f^j(c))=0\quad\text{whenever }j\ge0
 \text{ and } f^k(c)\in Y\text{ for every }0\le k<j .
\]
For $j=0$ this requires $u(c)=0$. All iterates are defined. For $n\ge1$,
\[
 (P^nu)(x)=
 \begin{cases}
  u(f^n(x))/(f^n)'(x),& f^k(x)\in Y\text{ for every }0\le k<n,\\
  0,&\text{otherwise}.
 \end{cases}
\]
Moreover,
\[
 \sup_x\sum_{n\ge1}|(P^nu)(x)|
 \le\frac{|X|\pi C_0\Lambda_\supprad }{2\vartheta_*}\|A_\phi u\|_{C^7},\qquad
 \lim_{N\to\infty}\sup_x\sum_{n\ge N}|(P^nu)(x)|=0 .
\]
\end{corollary}
\begin{proof}
Start with $P^0u=u$. Assume the formula at time $n$ and support in
$X$. At $c$ the numerator vanishes by hypothesis whenever the first
case applies. The second case already gives zero. Thus
$(A_\phi P^nu)(0)=0$. The next iterate vanishes off $f^{-1}(X)$ by
Lemma~\ref{d:supports}, and at zero by definition. On $Y$ it equals
$(P^nu)(f(x))/f'(x)$, giving the formula by the chain rule.
Apply Theorem~\ref{d:factorsum} with $U_n=A_\phi u$ and
$L=\|A_\phi u\|_{C^7}/\vartheta_*$. Each intermediate field is a positive
iterate of $u$ supported in $X\subset\realrange $, and $u_n=P^nu$.
\end{proof}

\begin{remark}[A square root with a trapped interval]
Set $\psi(z)=\sqrt{z+5/4}-1/2$ on $\HH$ and take $\realrange =(-5/4,\infty)$.
Then $\phi(t)=t^2+t-1$ for $t>-1/2$, and
\[
 f(x)=|x|^{2\ell}+|x|^\ell-1,\qquad
 X=[-1,1],\qquad \psi(X)=[0,1].
\]
Here $f^{-1}(X)=X$ and the critical orbit is $0,-1,1,1,\dots$.
Every $C^7$ field supported in the interior of $X$ vanishes at both
postcritical points. Its transform $A_\phi u$ is smooth through order
seven and supported in $(0,1)$. Thus Corollary~\ref{d:orbit} applies
with $\supprad =1$ and $\vartheta_*=(2/15)e^{-2}$.
\end{remark}

\section{Scope of the two estimates}
\begin{remark}[What is being centered?]\label{d:centering}
For a translation the pullback subtracts $v(c)$ before division by
$f'$. For a general diffeomorphic part the field seen by the power map is
$A_\phi v$, whose value at zero is $v(c)/\phi'(0)$. For $x\ne0$ in
the domain of $f$ we have
\[
 \frac{v(f(x))-v(c)}{f'(x)}
 =P_{\ell,\phi}v(x)-
 v(c)\frac{x}{\ell |x|^\ell}
 \left(\frac1{\phi'(|x|^\ell)}-\frac1{\phi'(0)}\right).
\]
On a compact subinterval of $\psi(\realrange )$ containing zero one may cut off
$1/\phi'$ smoothly and apply Theorem~\ref{d:corrected} to the resulting
corrections, provided the support and size hypotheses hold. That
theorem controls the fields once the critical values are prescribed.
It supplies no a priori bound for the critical values themselves.
\end{remark}

\begin{remark}[The order of the steps]
A translation has $\vartheta(O)=0$. So does every automorphism of $\HH$.
Property 5 still applies to a translated power. Substituting an
arbitrary automorphism into it is a different assertion. In
particular, $z/(1+z)$ sends a neighborhood of infinity into a bounded
region. We have made no assumption allowing us to switch between
$F$ and $M$ at intermediate levels of a product.
\end{remark}

\begin{remark}[What if only the ordinary loss is available?]
Under properties 1, 2 and 4, the proof of Theorem~\ref{d:corrected}
works with $D$ in place of $\Lambda_\supprad  L$ if
\[
 |\Gamma_{U_n}(q)|\le D\int_{\HH\setminus\psi_n(\HH)} |q|\dA
 \qquad(q\in A^1(\HH)).
\]
Use Lemma~\ref{d:factorstep} at each step. The same substitution works
in Theorem~\ref{d:factorsum}. This condition on the corrections holds
if each has an extension as in the boundary pairing of Lemma~\ref{a:pairing},
holomorphic on $\psi_n(\HH)$ with $|\bar\partial V_n|\le\pi D/2$
elsewhere. Property 6 allows us to take all the regular corrections
in \eqref{d:p:eq:scale} without such an extension.
\end{remark}

\begin{remark}[A nonzero example for the ordinary loss]
Take $\phi(t)=8t/(1+t^2)$ on $(-1,1)$. It maps the upper half
of the unit disk conformally onto $\HH$, since $t+1/t$ maps that
half-disk bijectively onto the lower half-plane. Thus
$\realrange =(-4,4)$. Take $V(z)=z\chi(|z|)$ with a smooth cutoff equal to
one up to radius one and zero from radius two onwards. Its trace
$U$ satisfies the preceding condition. Then $\Pc_\ell U$ is supported
in $[-2,2]$ and equals $x/\ell$ near zero. Every subsequent pullback
has support in $[-2,2]$ since the fields vanish at $0=\phi(0)$
and $\psi([-2,2])\subset(-1,1)$.
\end{remark}

\begin{remark}[What the formal proofs use]\label{d:formal}
Every result of this chapter is stated for a norm with the
properties it uses, and no proof unfolds a definition of the norm.
Besides the properties, the proofs use the following results of the
earlier chapters. The test identities and the nonexpansion of a folding map
are Lemma~\ref{d:nonexp}, which rests on Lemma~\ref{p:mirror} and
on the computation in Theorem~\ref{s:four}\,(iii). The real dual and
the comparison with the Zygmund seminorm are
Theorem~\ref{p:fulldual} and Corollary~\ref{p:comparable}. The
boundary pairing is Lemma~\ref{a:pairing}. From
Section~\ref{d:factorsec} on we also use inverse charts and the
transpose of the pullback by a diffeomorphic part,
Definition~\ref{a:factordef} and Proposition~\ref{a:transpose}.
From analysis we use Tonelli, Cauchy--Schwarz, the Cauchy estimates
and the mean value property, Koebe's distortion and quarter theorems
in Lemma~\ref{d:lem:scale}, Plancherel in
Lemma~\ref{d:p:five:sob}, and the theorems of Arzel\`a--Ascoli and
Dini for the limits of fields. The density which travels with a
differential, formerly in this chapter, is now in
Section~\ref{d:stepsec}, where it serves in the proof of property~5
for the norm of Chapter~\ref{ch:conformal}. The formal development
also contains a finite occupation bound,
\leanid{occupation_partial}, from an earlier proof of
Theorem~\ref{d:sum}. This text no longer
uses it.
\end{remark}

\appendix
\renewcommand{\chaptername}{\appendixname}
\clearpage\phantomsection
\addcontentsline{toc}{part}{Appendices}


\chapter{When does a power increase area?}\label{app:area}
\chaptermark{When does a power increase area?}
\stab{
\isym{ell}{\ell}\isym{c}{c}\isym{f c}{f_c}\isym{P ell c}{P_{\ell,c}}\isym{P ell}{\Pc_\ell}\isym{Theta}{\Theta}\isym{q Theta}{q_\Theta}\isymdef{I H}{I_\HH}\isymdef{A b s}{A_{b,s}}%
$\ell,\ c,\ f_c$&The critical order $\ell>1$, the critical value and the map $f_c(x)=|x|^\ell+c$.\\
$P_{\ell,c},\ \Pc_\ell$&The centered pullback of \eqref{d:Pdef} and the case $c=0$.\\
$\Theta,\ q_\Theta,\ I_\HH$&A test, its differential on the upper half-plane and the area of a differential.\\
$A_{b,s}$&The affine pullback $A_{b,s}v(x)=v(b+sx)/s$ for $s\ne0$.\\
}
At order $5/2$ there is a test whose area increases under a single
fold \cite{AreaNote}. How far does the example extend? We shall
find that the obstruction is exactly the incomplete layer in the
strip. Adding any number of whole layers cannot remove it. The
only delicate point will be to add a layer to a holomorphic
function without losing a strict inequality of integrals.

\begin{theorem}[The area inequality]\label{gap:parity}
\leancurrent{mapping/Universality/AreaParity,mapping/Universality/EvenLayerFormula,mapping/Universality/TrappedTests}
Let $\ell>1$, $c\in\R$ and let $U\subset\R$ contain a neighborhood\index[subject]{area!increase at non-even order}\index[subject]{critical order!area criterion}
of zero. The following assertions are equivalent.
\begin{enumerate}
\item For every test $\Theta$ supported in $U$,
\[
             I_\HH(q_{\Theta\circ P_{\ell,c}})\le I_\HH(q_\Theta).
\]
\item The order $\ell$ is an even integer.
\end{enumerate}
If $f_c(U)\subset U$, every iterate of a test supported in $U$
is again supported in $U$.
\end{theorem}

We can dispose of the location of the poles at once. Write
$A_{0,r}$ for the pullback by $x\mapsto rx$. For $r>0$,
\begin{equation}\label{gap:units}
 (\Theta\circ A_{0,r})\circ P_{\ell,c}
           =(\Theta\circ\Pc_\ell)\circ A_{c,r^\ell}.
\end{equation}
The factor $1/r$ on the left combines with the derivative of the
power to give $1/r^\ell$ on the right. By Lemma~\ref{p:areainv}
neither affine change affects area. We are free to put $c=0$ and
work with arbitrary real poles, then shrink the test at the end.

\section{Interchanging two heights}
\stab{
\isym{a}{a}\isymdef{S d}{S_d}\isym{H}{H}\isymdef{H y}{H_y}\isymdef{D H s d}{D_H(s,d)}\isymdef{B s d}{B_{s,d}}%
$a,\ S_d$&Half the order, $a=\ell/2$, and the horizontal strip $0<\im z<d$.\\
$H,\ H_y$&A holomorphic function real on the real line, and its trace $H_y(t)=H(t+\ii y)$.\\
$D_H(s,d)$&The integral, for $0<y<d$, of the distance in $L^1(\R)$ between the traces at $y+s$ and $y-s$.\\
$B_{s,d}$&The difference of these traces, multiplied by $\ii$ and written on a strip with middle line at height $d$.\\
}
Suppose for a moment that the inequality for tests holds. On the
strip $S_{2a}$ consider the logarithmic pullbacks of the test
differentials. They are dense over the reals by
Lemma~\ref{p:density} and conformal invariance of area. Thus the
transfer extends by continuity to an operator
$\T_{2a}:A^1(S_{2a})\to A^1(S_1)$ of norm at most one. What does
it do to a difference of two horizontal translates?

For $b>0$ we shall work with functions $H$ holomorphic on a
neighborhood of the closed band $|\im z|\le b$, satisfying
\begin{equation}\label{gap:reg}
 H(\bar z)=\overline{H(z)},\qquad
             |H(t+\ii y)|\le\frac{C}{1+t^2}\quad(|y|\le b).
\end{equation}
The constant may depend on the function and the band. For
$s,d>0$ with $s+d\le b$, put
\[
 \begin{aligned}
 D_H(s,d)&=\int_0^d\int_\R|H_{y+s}(t)-H_{y-s}(t)|\,\dd t\,\dd y ,\\
 B_{s,d}(z)&=\ii\big(H(z+\ii(s-d))-H(z-\ii(s+d))\big).
 \end{aligned}
\]
On the middle line of $S_{2d}$ the function $B_{s,d}$ is real.
By reflection its areas on the two halves are equal to $D_H(s,d)$.

\begin{lemma}[An exchange of heights]\label{gap:exchange}
\leancurrent{mapping/Universality/AreaBand,mapping/Universality/AreaBandTransform,mapping/Universality/AreaTraceClosure}
Let $2a>1$. If $\Pc_{2a}$ does not increase the area of any
test, then for every $H$ as in \eqref{gap:reg} with $b\ge a+1$,
\[
             \T_{2a}B_{1,a}=2B_{a,1}\quad\hbox{on } S_1,
                    \qquad D_H(a,1)\le D_H(1,a).
\]
\end{lemma}
\begin{proof}
Let $\stripQ$ be an input and $V$ its image. For a test input the
calculation of Proposition~\ref{s:formula} gives, at each real
frequency $\xi$,
\begin{equation}\label{gap:trace}
 e^{\xi/2}\wh{V_{1/2}}(\xi)
     =e^\xi\,2\frac{\sinh(a\xi)}{\sinh\xi}\,
                              \wh{\Re\stripQ_a}(\xi).
\end{equation}
Here and below the subscript of a function denotes its horizontal
trace and we take the quotient at zero by continuity. To see why
the same computation applies for $1<2a<2$, follow the two
periodic functions in \eqref{p:Phi}. They have periods $2a\ii$
and $2\ii$, the same residues on the real line and exponential
decay at both ends. The first has middle trace $2\Re\stripQ_a$,
the second restricts to $V$ on $S_1$. The residue calculation
uses only positivity of the two heights. No comparison of them
is needed.

At distance at least $\delta>0$ from the boundary the $L^1$ norm
of a row is at most $2/(\pi\delta)$ times the whole area
(Lemma~\ref{s:traces}). Apply this estimate to differences on each
strip. Both sides of \eqref{gap:trace} are continuous in the input
for fixed $\xi$, so the formula passes to the completion. We never
need to pass a limit under an integral over frequencies.

By moving the line of integration, using \eqref{gap:reg} on the
vertical sides, we get $\wh{H_y}(\xi)=e^{-y\xi}\wh{H_0}(\xi)$.
Consequently
\[
             \wh{(B_{s,d})_d}(\xi)
                 =-2\ii\sinh(s\xi)\wh{H_0}(\xi).
\]
For $B_{1,a}$ the multiplier in \eqref{gap:trace} replaces
$\sinh\xi$ by $2\sinh(a\xi)$. The result is exactly the trace
formula for $2B_{a,1}$ on $S_2$ transported from height one to
height $1/2$. Fourier uniqueness on this line and holomorphy
give the first assertion. The input has area $2D_H(1,a)$ and
the output has area $2D_H(a,1)$, which proves the second.
\end{proof}

\section{The part of a layer which is left over}

For $0<a<1$ we want more variation in the taller range of
heights, even after accounting for the shorter difference of
traces. A quadratic polynomial already has this feature. For
$H(z)=z^2$ the difference in the integrand has modulus
$4s|t+\ii y|$. We would compare $|t+\ii y|$ with $|t+\ii ay|$.
Their difference is positive and has a logarithmically divergent
integral. The following rational function makes both areas finite
and keeps as much of the logarithm as we wish.

\begin{lemma}[A fractional layer]\label{gap:fraction}
\leancurrent{mapping/Universality/AreaDifference,mapping/Universality/AreaRational,mapping/Universality/AreaFirstLayer}
For $0<a<1$ and $b\ge a+1$ there is an $H$ satisfying\index[subject]{area!fractional layer}
\eqref{gap:reg} for which
\[
                      D_H(a,1)>D_H(1,a).
\]
\end{lemma}
\begin{proof}
For $R\ge\max(4,b+1)$ take
\[
                 H(z)=\frac{R^4}{R^2+z^2}.
\]
Its poles are outside the band and the real part of the
denominator there is at least $1+t^2$. For $0<s\le1$, $0\le y\le1$,
put $A=R^2+t^2$. Subtract the two fractions to obtain
\[
 \frac{|H_{y+s}(t)-H_{y-s}(t)|}{4s}
   =\frac{R^4|t+\ii y|}{|R^2+(t+\ii(y+s))^2|\,|R^2+(t+\ii(y-s))^2|}.
\]
Each factor in the denominator is between $A-4$ and $A+4$, by
taking the real part for the lower bound and the triangle
inequality for the upper bound. Their product is at least $A^2/4$
and differs from $A^2$ by at most $10A$. Since
$R^3|t+\ii y|\le A^2$, replacing the denominator by $A^2$ costs
at most $40R/A$.

In $D_H(1,a)$ change height from $y$ to $ay$. After division by
$4a$ the difference of the two main terms is
\[
 \frac{R^4}{A^2}
    \frac{(1-a^2)y^2}{|t+\ii y|+|t+\ii ay|}.
\]
It is nonnegative everywhere, with value zero at the origin, and
at least $(1-a^2)y^2/(16t)$ for $1<t<R$. On the whole line the
two errors together have integral at most $80\pi$. Integrating
also over $0<y<1$ gives
\[
 D_H(a,1)-D_H(1,a)\ge
          4a\left(\frac{1-a^2}{48}\log R-80\pi\right).
\]
Take $R$ sufficiently large.
\end{proof}

\section{Adding a whole layer}

The temptation is to prescribe the values in the new layer
independently of the old ones. Holomorphy forbids this. But we
only want an inequality between two integrals. We shall approximate
the prescribed values, leaving a thin region in which we allow the
approximating functions to be as large as they please.

\begin{lemma}[Separation by polynomials]\label{gap:mergelyan}
\leancurrent{mapping/Universality/MergelyanCutoff,mapping/Universality/StripApproximation}
Given a height $L$, there are entire functions $p_n$ bounded on
each half-plane $\im z\le b$ for fixed $n,b$, such that
\[
 \sup_{\im z\le L}|p_n(z)|\longrightarrow0,\qquad
 p_n(z)\longrightarrow1\quad\text{at each }z\text{ with }
                                    L<\im z\le L+1 .
\]
\end{lemma}
\begin{proof}
Let $\omega=1/(n+1)$, $q=e^{-\omega^2}$ and
\[
           w(z)=\exp\big(-\ii\omega z-\omega(L+\omega)\big).
\]
The half-plane below $L$ goes into $|w|\le q$. At any fixed point
of the upper layer we eventually have $\im z\ge L+2\omega$ and
$\cos(\omega\Re z)\ge0$, so that $w(z)$ belongs to the closed
half-annulus
\[
                   q^{-1}\le |w|\le e^\omega,\qquad \Re w\ge0 .
\]
The complement of the union of this half-annulus and the closed
disc of radius $q$ is connected. The gap between them opens to
infinity on the left. By Mergelyan's theorem \cite[Chapter~20]{rudin}
a polynomial approximates the function equal to zero on the disc
and one on the half-annulus with error less than $\omega$.
Composing with $w$ gives $p_n$. The image by $w$ of any half-plane
bounded above in height is bounded, as required.

Here is also a direct proof of the particular case of Mergelyan's
theorem used in the formalization. In the uniform closure of the
polynomials on this compact set the coordinate function has spectrum
disjoint from the unit circle. In fact the resolvent belongs to the
closure near infinity by the geometric series. The set of poles
outside the compact set for which it belongs to the closure is
relatively open by the same series and relatively closed by uniform
convergence. The circle is joined to infinity by the negative real
ray. Hence $(1-w^k)^{-1}$ belongs to the closure for every positive
integer $k$, by factorization. The functions $1-(1-w^k)^{-1}$
approximate the desired values on both pieces with error at most
$q^k/(1-q^k)$. We can approximate one of them in turn by a polynomial.
\end{proof}

\begin{lemma}[One more layer]\label{gap:next}
\leancurrent{mapping/Universality/AreaExtension,mapping/Universality/AreaLayerLimit}
Let $a>0$ and $b\ge a+2$. Suppose $H$ satisfies \eqref{gap:reg}
on the band of half-height $b+2$ and $D_H(a,1)>D_H(1,a)$.
There is a function $G$ satisfying \eqref{gap:reg} on the band
of half-height $b$ with $D_G(a+1,1)>D_G(1,a+1)$.
\end{lemma}
\begin{proof}
See first how the two integrals change. For $0<y<1$ write
\[
 A=G_{y+a+1}(t),\qquad B=G_{y+a-1}(t),\qquad C=G_{y-a-1}(t).
\]
Only $A$ is outside the old band $|\im z|\le a+1$. Splitting the
integral in the second term at height $a$, we find
\begin{align*}
 D_G(a+1,1)-D_G(1,a+1)
  &=\int_0^1\int_\R\big(|A-C|-|A-B|\big)\,\dd t\,\dd y
                                                 -D_G(1,a).
\end{align*}
We would like to put $A=B$. Then reflection and the change
$y\mapsto1-y$ give
\[
                \int_0^1\int_\R|B-C|\,\dd t\,\dd y=D_G(a,1).
\]

Take $p_n$ from Lemma~\ref{gap:mergelyan} with $L=a+1$, and put
\[
 E_n(z)=p_n(z)\big(H(z-2\ii)-H(z)\big),\qquad
 G_n(z)=H(z)+E_n(z)+\overline{E_n(\bar z)}.
\]
Each $G_n$ satisfies \eqref{gap:reg} on the required band, with
a constant which may depend on $n$. On the old band $G_n\to H$
with a common bound of the form $C'/(1+t^2)$. In the new upper
layer $G_n(z)\to H(z-2\ii)$. Thus for the three values of $G_n$
we have $A-B\to0$ pointwise. Although we have no uniform control
on $A$, the reverse triangle inequality gives
\[
                       \big||A-C|-|A-B|\big|\le|B-C|.
\]
Both terms on the right are evaluated on the old band. Dominated
convergence now gives
\[
       D_{G_n}(a+1,1)-D_{G_n}(1,a+1)
                   \longrightarrow D_H(a,1)-D_H(1,a)>0 .
\]
One large $n$ suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gap:parity}]
At an even order use the disjoint unit layers in
\eqref{an:layerformula} and integrate the triangle inequality.
Otherwise write $a=\ell/2=\sigma+k$ with $0<\sigma<1$ and
$k$ a nonnegative integer. Start with Lemma~\ref{gap:fraction}
on a band of half-height $a+1+2k$. Apply Lemma~\ref{gap:next}
$k$ times. The last band has half-height $a+1$ and gives
$D_H(a,1)>D_H(1,a)$. This contradicts Lemma~\ref{gap:exchange}
if area never increases on tests. Equation~\eqref{gap:units}
puts a finite test in $U$ for the given $c$. Finally, every new
pole lies either at the image of an old pole or at $f_c(0)$.
Both belong to $U$ when $U$ is invariant.
\end{proof}

\section{How many tests can we put near zero?}

A strict inequality for one test persists when we move its poles
slightly and preserve the two cancellations. We can do more. Choose
copies at separated scales. The images are centered at the same
critical value, but most of their areas lie at different heights.

\begin{theorem}[Simultaneous increase on a linear space]\label{gap:copies}
\leancurrent{mapping/Universality/AreaPortions,mapping/Universality/AreaCopies}
Let $\ell>1$ be other than an even integer. There are constants\index[subject]{area!simultaneous increase}
$0<A<B$ depending only on $\ell$ such that for every $R>0$ there
are linearly independent tests $\Theta_i$, $i\ge0$, supported in
$[-R,R]$, with the following property. For any finitely supported
real sequence $(u_i)$, put $\Theta=\sum_i u_i\Theta_i$. Then
\[
 I_\HH(q_\Theta)\le A\sum_i|u_i|,\qquad
 I_\HH(q_{\Theta\circ P_{\ell,c}})\ge B\sum_i|u_i|
                                            \quad(c\in\R).
\]
\end{theorem}
\begin{proof}
Choose a test $\Theta_*$ of area $A>0$ whose image at $c=0$ has
area $D>A$. Take a slab $h<\im z<H$ with $0<h<H$ carrying area
$E>(D+A)/2$ of the image, and set $B=2E-D$.
For $r_i=r_0(h/H)^i$ take $\Theta_i=\Theta_*\circ A_{0,r_i}$,
choosing $r_0>0$ small enough for the required support. All input
areas are $A$. By \eqref{gap:units} the image differentials $q_i$
at any $c$ have area $D$, of which $E$ lies in
\[
                   U_i=\{r_i^\ell h<\im z<r_i^\ell H\}.
\]
These slabs are disjoint since $\ell>1$. On $U_i$ retain the
$i$th term in the triangle inequality from below. On the complement
of their union use the trivial lower bound by the negative sum of
moduli. Together the inequalities read
\[
        \left|\sum_i u_iq_i\right|
          \ge 2\sum_i{\bf1}_{U_i}|u_iq_i|-\sum_i|u_iq_i|.
\]
Integration gives the lower bound, hence also independence.
The triangle inequality on the input gives the upper bound.
\end{proof}

\begin{remark}
For any invariant interval containing zero in its interior the
whole construction takes place among poles with bounded orbits.
No choice of entropy or of renormalization type was involved.
The question whether a \emph{different} equivalent norm can remove
the increase is dynamical. We turn to it next.
\end{remark}


\chapter{Below order two}\label{app:sub}
\chaptermark{Below order two}
\stab{
\isym{ell}{\ell}\isym{f c}{f_c}\isym{c}{c_-}\isym{K c}{K_c}\isymdef{J c}{J_c}\isym{P ell c}{P_{\ell,c}}\isymdef{T c}{T_c}\isymdef{norm Theta ar}{\Vert \Theta\Vert _{\rm ar}}\isymdef{norm Theta TV}{\Vert \Theta\Vert _{\rm TV}}\isymdef{Delta x h}{\Delta_{x,h}}%
$\ell,\ f_c,\ c_-$&The order $1<\ell<2$, the map $f_c(x)=|x|^\ell+c$ and the full two-branch parameter $c_-=-2^{1/(\ell-1)}$.\\
$K_c,\ J_c$&The set of bounded orbits, and the postcritical interval $[c,f_c(c)]$ when $c_-<c<-1$.\\
$P_{\ell,c},\ T_c$&The centered pullback on fields and the action $T_c\Theta=\Theta\circ P_{\ell,c}$ on tests.\\
$\|\Theta\|_{\rm ar},\ \|\Theta\|_{\rm TV}$&The area $I_\HH(q_\Theta)$ and the sum of the absolute values of the weights at distinct poles.\\
$\Delta_{x,h}$&The normalized second difference with center $x$ and step $h>0$.\\
}
One increase of area says little about the existence of another\index[subject]{critical order!below two}
norm. Fix a linear operator $T$ on a normed space. If its powers
are uniformly bounded, then $\sup_{n\ge0}\|T^nv\|$ gives an equivalent norm
in which $T$ is nonexpanding. Thus the question for one map is
whether its powers are bounded \emph{uniformly over all the tests}.

Let us insist from the outset that the poles have bounded orbits.
For $c_-<c<-1$,
\[
                 c<0<f_c(c)<-c,\qquad
            J_c=[f_c(0),f_c^2(0)]=[c,f_c(c)] .
\]
This is the smallest forward invariant interval containing zero.
It must contain the first two images of zero, and
\[
             f_c([c,0])=f_c(J_c)=J_c .
\]
In particular the critical point lies in its interior.
By Lemma~\ref{en:interval}, $J_c\subset[c,-c]\subset K_c$.
We will use the three intervals for different purposes.

Take the test
\[
                    \Delta_{x,h}=
          \frac{\delta_{x+h}-2\delta_x+\delta_{x-h}}{h}.
\]
All these tests have the same area. Their total variation is
$4/h$. The distinction between these two sizes is the point of
this appendix.

\begin{theorem}[One parameter at a time]\label{sq:main}
\leancurrent{mapping/Universality/CantorGrowth,mapping/Universality/FinitePoleDecay,mapping/Universality/RepellingCore,mapping/Universality/RecurrentCore,mapping/Universality/OscillatingAreas}
Fix $1<\ell<2$, $\varepsilon>0$ and $h_*<\log 2$. There is a Cantor\index[subject]{Cantor set of parameters}\index[subject]{area!unbounded growth on tests}
set of parameters in $(c_-,c_-+\varepsilon)\cap(c_-,-1)$ with
the following properties at \emph{each} parameter $c$.
\begin{enumerate}
\item The map is topologically exact on $J_c$. Every nonempty
relatively open interval eventually covers $J_c$. Every tail of
the critical orbit is dense there. There is no proper restrictive
interval about zero, all real periodic orbits repel, and
\[
                     h_*<\htop(f_c|_{K_c})<\log 2 .
\]
\item For every $B>0$ and every $N$ there are $n>N$ and
$[x-h,x+h]\subset J_c$ with $h>0$ such that
\begin{equation}\label{sq:gain}
                 \|T_c^n\Delta_{x,h}\|_{\rm ar}>
                                     B\|\Delta_{x,h}\|_{\rm ar}.
\end{equation}
All the iterates of the test are supported in $J_c$.
No norm equivalent to area on tests supported in $J_c$ makes
$T_c$ nonexpanding, even if the norm can depend on $c$.
\item There are $C<\infty$ and $\tau>1$, uniform on the Cantor set,
such that for every finite test supported in $K_c$,
\begin{equation}\label{sq:tv}
                     \|T_c^n\Theta\|_{\rm ar}
                           \le C\tau^{-n}\|\Theta\|_{\rm TV}
                                \qquad(n\ge0).
\end{equation}
\item In the area completion of the tests supported in $J_c$, a
dense $G_\delta$ of differentials $q$ satisfy
\[
       \liminf_{n\to\infty} I_\HH(T_c^nq)=0,\qquad
       \limsup_{n\to\infty} I_\HH(T_c^nq)=\infty .
\]
Here we use the continuous extension of $T_c$ to differentials.
\end{enumerate}
\end{theorem}

The critical point in these examples is recurrent and aperiodic.
Thus these are nonhyperbolic parameters, already nonrenormalizable
at the first level. The theorem gives entropies approaching $\log 2$
from below. It makes no assertion that one can prescribe the
itinerary or the exact value of the entropy.

The answer to the question about a \emph{fixed} finite test on
these maps is particularly simple. Its area tends to zero. In
\eqref{sq:gain} the three poles have to come together as $n$ tends
to infinity, even for a fixed gain greater than one. We shall see
that \eqref{sq:tv} holds for signed measures as well.

The four-point calculation and the use of selected visits of the
critical value originate in \cite{SubNote}, where the question was
whether a continuous solution of the cohomological equation must
be Zygmund. Here we transport the tests themselves. This permits
us to keep track of their support, to fix the parameter throughout
\eqref{sq:gain} and to compare the two assertions
\eqref{sq:gain} and \eqref{sq:tv} for the very same maps.

\section{One power and a change of scale}
\stab{
\isym{A b s}{A_{b,s}}\isymdef{A b s}{A_{b,s}^*}\isymdef{u 0}{u_0}\isym{P ell}{\Pc_\ell}%
$A_{b,s},\ A_{b,s}^*$&The affine pullback $u(b+s\,\cdot)/s$ and its transpose, for any signed scale $s\ne0$.\\
$u_0,\ \Pc_\ell$&The field $u_0(x)=x\log|x|$ with $u_0(0)=0$, and the centered pullback $P_{\ell,0}$.\\
}
One power gives a bounded operator. In fact, away from zero the
action on a small copy of a fixed test is close in area to the
action of the tangent map. We will need the error in this assertion
when we follow the orbit for a long time.

\begin{lemma}[The tangent map]\label{sq:tangent}
\leancurrent{mapping/Universality/ZoomIncrements,mapping/Universality/ZoomLinearization,mapping/Universality/ZoomTransport}
Let $\ell>1$ and fix a test $\Theta$. There are $C_\Theta<\infty$
and $\eta_\Theta>0$, depending only on this test and the order,
such that if $x,s\ne0$ and $|s/x|<\eta_\Theta$, then for every $c$
\[
 \big\|T_c A_{x,s}^*\Theta
        - A_{f_c(x),f_c'(x)s}^*\Theta\big\|_{\rm ar}
              \le C_\Theta\sqrt{|s/x|}.
\]
\end{lemma}
\begin{proof}
Put $h=s/x$. Translating by $c$ and changing scale by $|x|^\ell$
in the range reduce the comparison to $x=1$, $c=0$ and step $h$.
This works for $x<0$ as well, since $xf'_c(x)=\ell|x|^\ell$.
The affine actions are isometries by Lemma~\ref{p:areainv}.

By real duality (Theorem~\ref{p:boundary}) and comparison with
area, we may estimate the difference on fields $u$ of bounded
Zygmund seminorm normalized by $u(0)=u(1)=0$. On a fixed compact
interval these fields are uniformly bounded and have a common
modulus $C|v|(1+|\log|v||)$ for a displacement $v$ of small
modulus. To recall the argument, the difference of the slopes of a
chord and either half is at most $[u]_Z/2$. Doubling an interval
until it has length between one and two gives the modulus once we
have a uniform bound on the larger compact interval. Starting with
$[0,1]$ and doubling to the right and left gives this last bound,
using Lemma~\ref{d:zyg} between successive endpoints. In particular
we can use a common H\"older bound of exponent $3/4$.

At a pole $z$ of $\Theta$ the difference of the two evaluations is
\[
 \frac{1}{\ell h}
 \left((1+hz)^{1-\ell}u((1+hz)^\ell)-u(1+\ell hz)\right).
\]
Take $|h|$ so small that all $1+hz$ lie in $[1/2,3/2]$.
The two arguments differ by $O_\Theta(h^2)$. The change in the
coefficient is $O_\Theta(|h|)$ and it multiplies a value of size
$O_\Theta(|h|^{3/4})$ since $u(1)=0$. After division by $|h|$ the
sum of the two errors is $O_\Theta(\sqrt{|h|})$. Sum over the
finitely many poles with their weights.
\end{proof}

\begin{proposition}[Boundedness at a fixed time]\label{sq:bounded}
\leancurrent{mapping/Universality/SinglePowerBound,mapping/Universality/PurePowerIterates,mapping/Universality/CoreCompletion}
For each $\ell>1$ there is $C_\ell<\infty$ such that
$\|T_c\Theta\|_{\rm ar}\le C_\ell\|\Theta\|_{\rm ar}$ for all real
$c$ and all tests. The operator extends uniquely to $A^1(\HH)$.
At $c=0$ its powers are uniformly bounded. In fact
$\|T_0^n\Theta\|_{\rm ar}\le3\|\Theta\|_{\rm ar}$ for all
sufficiently large $n$, uniformly over the tests.
\end{proposition}
\begin{proof}
First suppose $1<\ell\le2$. By translation take $c=0$.
We bound the images of $\Delta_{x,h}$ uniformly in $x,h$.
The preceding lemma with $\Theta=\Delta_{0,1}$ suffices when
$|x|/h$ is large. In the remaining case dilate by $|x|+h$.
The rescaled triple is in $[-1,1]$ and its step is bounded below.
For normalized fields as above the estimate
$|u(t)-u(0)|\le C\sqrt{|t|}$ on $[0,1]$ gives
\[
                     |\Pc_\ell u(x)|\le
                   (C/\ell)|x|^{1-\ell/2}
                            \qquad(0<|x|\le1).
\]
The same estimate with exponent $3/4$ in place of $1/2$ for
the modulus of $u$ gives continuity at zero. This proves the bound
for triples. Testing against normalized fields, we have bounded
the Zygmund seminorm of the pullback. Theorems~\ref{p:zygdual}
and~\ref{p:boundary} now give the bound for all tests.

For $\ell\ge4$ use Theorem~\ref{a:answer} and $I_\HH\le M\le3I_\HH$.
The identity $\Pc_u\Pc_v=\Pc_{uv}$ follows by substitution for
$u,v>1$. Taking $u=2$ and $v=\ell/2$ covers the remaining orders.
The extension follows by density. At $c=0$ the $n$th iterate has
order $\ell^n$, hence the last assertion as soon as $\ell^n\ge4$.
\end{proof}

\section{A calculation at four points}\index[subject]{second difference!four-point calculation}
\stab{
\isymdef{m t}{m_t}\isym{B t}{B_t}\isymdef{L s t}{\mathcal L_{s,t}}\isym{S}{\mathcal S}\isymdef{M s}{M_s}%
$m_t,\ B_t$&The projective map $m_t(x)=x/(1+tx)$ on the positive half-line and the pullback $B_tu(x)=(1+tx)^2u(m_t(x))$.\\
$\mathcal L_{s,t}$&The first variation of the cross-ratio of four points obtained from $0,s,1,\infty$ by $m_t$.\\
$\mathcal S,\ M_s$&A family of normalized fields and the supremum of $|u(s)|$ over $u\in\mathcal S$.\\
}

First allow the critical value to change at each step. To see why
this matters, start with the field $u_0$. The power by itself
fixes it. A change of critical value is a translation before the
pullback. We will see that even the second differences of step one
of the resulting fields cannot remain bounded.

There is a useful way to make a projective change of coordinates
using just powers and affine maps. We follow the four-point
argument of \cite{SubNote}, keeping the fourth evaluation explicitly.
For $0<s<1$, $t>0$, put
\begin{equation}\label{sq:four}
 \mathcal L_{s,t}u=(s-1)u(0)+B_tu(s)-sB_tu(1)
                                      +s(1-s)t^2u(1/t).
\end{equation}
To identify it, differentiate
\[
              \frac{(x_2-x_1)(x_4-x_3)}
                   {(x_3-x_1)(x_4-x_2)}
\]
as each $x_i$ moves with velocity $u(x_i)$, at the points
$0,m_t(s),m_t(1),1/t$. The coefficient of the last velocity is
$s(1-s)t^2$. Direct substitution shows that $\mathcal L_{s,t}$
kills polynomials of degree at most two and
\begin{equation}\label{sq:cocycle}
                \mathcal L_{s,t} B_h u=\mathcal L_{s,t+h}u
                                      \qquad(h>0).
\end{equation}
In the last term use $t^2 B_hu(1/t)=(t+h)^2u(1/(t+h))$.

\begin{lemma}[Moving the fourth point]\label{sq:projective}
\leancurrent{mapping/Universality/SubquadraticEstimates,mapping/Universality/SubquadraticStep,mapping/Universality/SubquadraticProjective,mapping/Universality/SubquadraticTransport}
Let $\ell>1$. Suppose that $\mathcal S$ is a nonempty family of
continuous fields on $\R$, vanishing at zero and one, with a
common bound on their Zygmund seminorms. Suppose that for every
$u\in\mathcal S$ and all affine pullbacks $A,A'$ the field
$A\Pc_\ell A'u$ agrees with a member of $\mathcal S$ up to an affine
field. For $0<s<1$ put $M_s=\sup_{u\in\mathcal S}|u(s)|$.
Then $M_s<\infty$ and
\[
                 |\mathcal L_{s,t}u|\le M_s
                           \qquad(t>0,\ u\in\mathcal S).
\]
\end{lemma}
\begin{proof}
The normalization and the dyadic estimates in the proof of
Lemma~\ref{sq:tangent} give, uniformly over $\mathcal S$,
\[
 |u(x)|\le C(1+|x|)\log(2+|x|).
\]
In fact at most $O(\log(2+|x|))$ doublings suffice, with a bounded
change of slope at each one. This proves finiteness and gives
$t^2u(1/t)\to0$ uniformly as $t\downarrow0$. On compact intervals
we have a common modulus of continuity. Thus
$\mathcal L_{s,t}u-u(s)\to0$ uniformly.

We need a small step at positive time. Put $\sigma=(\ell-1)/2$,
$c_h=1/(\ell h)$ and
\[
  S_h=A_{1,-h}\Pc_\ell A_{c_h,-c_h},\qquad
  F_h(x)=\frac{1-(1-hx)^\ell}{\ell h}.
\]
For fixed $x\ge0$ take $h>0$ small enough that $1-hx>0$. We have
\begin{align*}
 S_hu(x)&=(1-hx)^{1-\ell}\big(u(F_h(x))-u(c_h)\big),\\
 F_h(x)&=x-\sigma h x^2+O_x(h^2)=m_{\sigma h}(x)+O_x(h^2),\\
 (1-hx)^{1-\ell}&=1+(\ell-1)hx+\tfrac12\ell(\ell-1)h^2x^2+O_x(h^3).
\end{align*}
Denote the quadratic polynomial in the last line by $p_h(x)$.
In the term containing $u(F_h(x))$ the error in the argument costs
$O_x(h^2(1+|\log h|))$. The weight differs from $(1+\sigma hx)^2$
by $O_x(h^2)$. The remaining error $O_x(h^3)|u(c_h)|$ is $o(h)$
by the growth estimate. We have proved
\[
       B_{\sigma h}u(x)-S_hu(x)-p_h(x)u(c_h)=o(h)
\]
uniformly over $u$. Fix $t>0$ and apply this at the four points
of \eqref{sq:four}. The entire quadratic term disappears. By
\eqref{sq:cocycle},
\[
              \mathcal L_{s,t+\sigma h}u
                     =\mathcal L_{s,t}S_hu+o(h).
\]
We need uniformity in $u$ here, but only at this one value of $t$.

To finish, fix $\delta>0$ and a final time $T>0$. The set of
$t\in(0,T]$ for which $|\mathcal L_{s,t}u|\le M_s+\delta(1+t)$
for all $u$ is relatively closed and contains an initial interval.
At every such $t<T$ we can advance through a whole interval to the
right. The estimate just proved costs less than $\delta\sigma h$
for small $h$, and $S_hu$ is in the family up to a line. Taking the
supremum of the initial interval proves the bound up to $T$.
Let $\delta$ decrease to zero.
\end{proof}

\begin{lemma}[The symmetric configuration]\label{sq:return}
\leancurrent{mapping/Universality/SubquadraticMultiplier}
For $1<\ell<2$ the family of Lemma~\ref{sq:projective} cannot
contain $u_0$.
\end{lemma}
\begin{proof}
There is a unique $\alpha\in(0,1)$ such that
\[
             b=\frac{1-\alpha}{1+\alpha}=\alpha^{\ell/2}.
\]
The two sides are strictly decreasing and strictly increasing,
respectively. Set $s=b^2=\alpha^\ell$ and $t=1/b$.
The affine map $x\mapsto-1+2tx$ sends the four points of
\eqref{sq:four} to $-1,-\alpha,\alpha,1$. The outer two values
of $\Pc_\ell u$ vanish. Its values at $\pm\alpha$ are
$\pm\alpha u(s)/(\ell s)$. Thus
\[
        \mathcal L_{s,t}(A_{-1,2t}\Pc_\ell u)
                        =-\frac{4\alpha}{\ell(1-\alpha^2)}\,u(s).
\]

Here is where the order two enters. At that order
$\alpha=\sqrt2-1$ and the multiplier in modulus is one. For
$\ell<2$ we have $\alpha<\sqrt2-1$. On $0<x\le\sqrt2-1$ consider
\[
      j(x)=-\log x+\frac{1-x^2}{2x}\log\frac{1-x}{1+x}.
\]
It vanishes at the right endpoint. In the interior
\[
 j'(x)=-\frac2x-\frac{1+x^2}{2x^2}\log\frac{1-x}{1+x}<0
\]
since $\log((1+x)/(1-x))\le2x/(1-x)$ and $x^2+2x<1$.
Substituting $b=\alpha^{\ell/2}$ in $j(\alpha)>0$ gives
$4\alpha/(\ell(1-\alpha^2))>1$.
Lemma~\ref{sq:projective} bounds the left side of the four-point
identity in modulus by $M_s$. Taking the supremum over $u$ forces
$M_s=0$, whereas $u_0(s)=s\log s\ne0$.
\end{proof}

\begin{proposition}[A fixed test for varying critical values]\label{sq:word}
\leancurrent{mapping/Universality/SubquadraticProducts,mapping/Universality/SubquadraticTest,mapping/Universality/TrappedTests}
Suppose $1<\ell<2$. Put $d=2^{1/\ell}$ and
\[
             \Theta_*=\frac{\delta_d-\delta_0}{d}
                                      -(\delta_1-\delta_0).
\]
Then $\big|(T_{c_n}\cdots T_{c_1}\Theta_*)(u_0)\big|$ is unbounded
over all finite lists of real critical values. Given $0<R<1$ and
$\delta>0$, the area gain is still unbounded if we require every
$|c_i|<\delta$, all the maps to preserve $[-R,R]$, and allow the
initial test to be a positive dilation $A_{0,r}^*\Theta_*$ supported
in that interval.
\end{proposition}
\begin{proof}
For every $u$,
\[
          2\ell\,\Theta_*(P_{\ell,c}u)
                      =u(c+2)-2u(c+1)+u(c).
\]
A bound on the quantities in the first assertion would bound all
second differences of step one of all products of the pullbacks
on $u_0$, including the empty product.

We claim that this also bounds the Zygmund seminorm when we insert
arbitrary affine pullbacks. Write $D_s=A_{0,s}$, $L_b=A_{b,1}$.
First place the given triple at step one by an affine pullback.
Use
\[
 A_{b,s}=L_{b/s}D_s,\qquad
 D_s L_b=L_{b/s}D_s,\qquad D_s\Pc_\ell=\Pc_\ell D_{|s|^\ell}.
\]
Move the dilations to the right. At the end
$D_su_0=u_0+x\log|s|$, and the line does not contribute. A
translation on the far left changes only the center of the triple.
Every other translation combines with a power on its left to give
a $P_{\ell,c}$. The claimed bound follows. Normalizing each product
to vanish at zero and one gives a family as in
Lemma~\ref{sq:projective} containing $u_0$. This contradicts
Lemma~\ref{sq:return}.

Since $u_0$ is Zygmund, Theorem~\ref{p:zygdual} gives unbounded
area as well. To impose the common interval, start at scale $r$
and use \eqref{gap:units}. At step $i$, starting with $i=1$,
replace $c_i$ by $r^{\ell^i}c_i$. The final test changes only by
a dilation. For each finite list we can take $r$ so small that the
new critical values have modulus less than both $\delta$ and
$R-R^\ell$. The initial poles are in $[-R,R]$ and stay there.
\end{proof}

\begin{remark}
This excludes a common equivalent norm for the indicated family.
It leaves open what happens for a single critical value. In fact
$c=0$ belongs to every such family, and
Proposition~\ref{sq:bounded} gives an equivalent norm for that map.
\end{remark}

\section{How one map produces the different centers}
\stab{
\isymdef{x i}{x_i}\isymdef{d i}{d_i}\isymdef{D i}{D_i}\isymdef{Pi m}{\Pi_m}\isym{R}{R}\isymdef{L 0}{L_0}%
$x_i,\ d_i,\ D_i$&The point $f_c^i(c)$, the signed spatial derivative $(f_c^i)'(c)$ and its modulus $D_i$, starting at $x_0=c$, $d_0=1$.\\
$\Pi_m$&The sum in \eqref{sq:price} measuring the accumulated error when the final scale is one.\\
$R,\ L_0$&A radius about zero and a common bound on $\Pi_m$ for the visits we use.\\
}

We want to repeat just one map. Start with a very small triple
near zero. A single fold puts it near the critical value. On the
next few steps compare the dynamics to its derivative along the
orbit of this value. If the orbit comes back near zero with the
right orientation, we have performed a fold and a translation in
the new coordinates. We must make the error small independently
of the time of the visit.

\begin{definition}[Controlled visits]\label{sq:control}
For $c_-<c<-1$ consider the times $m$ such that $x_i\ne0$ for
$i<m$ and $D_m\ge1$. For these times put
\begin{equation}\label{sq:price}
                    \Pi_m=\sum_{i=0}^{m-1}
                          \sqrt{\frac{D_i}{D_m|x_i|}} .
\end{equation}
We say that the critical value has \dfn{controlled visits} if
there are $R,L_0>0$ such that, for each of the two signs, the
points $x_m$ with this sign of $d_m$ and with $\Pi_m\le L_0$
are dense in $(-R,R)$. We use only the times specified above.
\end{definition}

\begin{theorem}[An obstruction for a single map]\label{sq:single}
\leancurrent{mapping/Universality/CoreGrowth,mapping/Universality/TripleReadings,mapping/Universality/SmallReadings,mapping/Universality/ArrivalScales,mapping/Universality/ControlledReturns}
Let $1<\ell<2$ and $c_-<c<-1$. If the critical value has\index[subject]{test!unbounded iterates}
controlled visits, then \eqref{sq:gain} holds for all $B,N$.
There is no function on tests supported in $J_c$ comparable
above and below with area by positive constants which is
nonincreasing under $T_c$.
\end{theorem}

\begin{proof}
Suppose first that the gains over all triples in $J_c$ are
bounded. Write $u_n=P_{\ell,c}^nu_0$. Since $u_0$ has finite
dual size for area and the triples all have the same area,
$|\Delta_{x,h}(u_n)|$ is bounded by a constant $K$ independently
of the triple in $J_c$ and of $n$.

\emph{From triples to arbitrary tests.} Subtract the line through
the two endpoint values of $u_n$ on $J_c$ and extend the remainder
by successive odd reflections in the endpoints. The resulting
field has Zygmund seminorm at most $4K$. To see this, write $l$
for the length of the interval. At steps at least $l/2$ use the
bound $Kl/2$ for the remainder. At smaller steps a triple can
cross only one endpoint. Subtract the chord on the interval of
length $2h$ starting at that endpoint towards the interior. Its odd
reflection is the same line, and the error at each point is at
most $Kh$. Hence the bound $4K$ in this case too.
Theorem~\ref{p:zygdual} now gives
\begin{equation}\label{sq:reading}
               |\Theta(u_n)|\le K'\|\Theta\|_{\rm ar}
                                     \qquad(n\ge0)
\end{equation}
on all tests of $J_c$.

We need room about $c$, an endpoint of $J_c$. Since
$f_c(-c)<-c$, there is $b>-c$ such that $f_c([-b,b])\subset[c,-c]$.
The next image is in $J_c$. Thus \eqref{sq:reading} holds on
$[-b,b]$ with a possibly larger constant. Apply it to $T_c^2\Theta$
for $n\ge2$ and use Proposition~\ref{sq:bounded} for the first two
steps. There is now a fixed distance between every $x_i$ and the
boundary of the interval on which we have the estimate.

\emph{A bound that survives a fold.} For a fixed test $\Theta$
say that $B_0$ is a bound at small scales if for each $\epsilon>0$
there is $\delta>0$ such that
\begin{equation}\label{sq:small}
      |(A_{y,s}^*\Theta)(u_n)|\le B_0+\epsilon
      \quad\text{when}\quad
      |y|<\delta,\quad 0<|s|<\delta,\quad n\ge0 .
\end{equation}
For every test, $K'\|\Theta\|_{\rm ar}$ is such a bound by
\eqref{sq:reading}. A translation of the test by $v$ changes $y$
to $y+sv$, so the same $B_0$ works for every fixed translate.
The admissible $\delta$ can change.

We claim that the same $B_0$ works for $\Xi=T_0\Theta$.
Fix a small signed scale $s$ and choose a controlled visit with
$d_m$ of the same sign. Put $t=s/d_m>0$. The first fold gives
\[
              T_c A_{0,t^{1/\ell}}^*\Theta=A_{c,t}^*\Xi.
\]
To compare the following $m$ steps with the derivative, put
$\Xi_i=A_{x_i,d_i t}^*\Xi$ for $0\le i\le m$.
The final scale is $s$. At earlier times we have
\[
   \sum_{i<m}\sqrt{|d_i t/x_i|}=\sqrt{|s|}\,\Pi_m
                                  \le L_0\sqrt{|s|}.
\]
In particular $|d_i t/x_i|\le L_0^2|s|$. Since the $x_i$ are
bounded, every intermediate scale is small uniformly in $m$.
All the $\Xi_i$ and their images are supported in $[-b,b]$
when $|s|$ is small enough. Apply Lemma~\ref{sq:tangent} to
$\Xi$ and use \eqref{sq:reading} on the errors. Telescoping gives
\begin{align*}
 \big|\Xi_m(u_n)-(A_{0,t^{1/\ell}}^*\Theta)(u_{n+m+1})\big|
  &\le\sum_{i<m}\big|(\Xi_{i+1}-T_c\Xi_i)(u_{n+m-1-i})\big|\\
  &\le K'C_\Xi L_0\sqrt{|s|}.
\end{align*}
Take $|s|$ small enough that this is at most $\epsilon/2$ and
that \eqref{sq:small} applies to the initial scale with error
$\epsilon/2$. This is possible since $t\le|s|$. For fixed $n,s$
let $x_m$ approach the desired $y\in(-R,R)$ through visits of the
prescribed sign. The field $u_n$ is continuous. As
$\Xi_m=A_{x_m,s}^*\Xi$, we obtain \eqref{sq:small} for $\Xi$,
with the original $B_0$.

\emph{Reading at time zero.} Every $T_v$ consists of $T_0$
followed by a translation. Thus a bound at small scales for
$\Theta_*$ in Proposition~\ref{sq:word} is a bound for every
finite product on that test. In \eqref{sq:small} take $n=0$,
$y=0$. Since $A_{0,s}u_0-u_0$ is a line, the scale drops out.
Letting $\epsilon$ tend to zero contradicts
Proposition~\ref{sq:word}.

This proves unbounded gain on triples. A finite set of times has
bounded gain by Proposition~\ref{sq:bounded}, so we may require
$n>N$. If a nonincreasing size lay between two positive multiples
of area, their ratio would bound all gains on $J_c$ because $J_c$
is invariant. This proves the last assertion.
\end{proof}

\begin{remark}
In this proof the parameter of the dynamical system is always $c$.
The other critical values describe the relative positions of the
rescaled tests. We choose each visit after fixing the final scale
and orientation. A lower bound on $D_m$ by itself would give no
bound on the sum in \eqref{sq:price}.
\end{remark}

\section{Choosing the parameter}
\stab{
\isymdef{a}{a_*}\isym{p}{p}\isym{R}{R}\isym{L}{L}\isym{lambda}{\lambda}\isymdef{g c}{g_c}\isymdef{z c}{z_c}\isymdef{V i}{V_i}\isym{H}{H}%
$a_*,\ p,\ R$&The positive endpoint $a_*=-c_-$ of the full interval, the point $p=-a_*+1/2$ and the radius of the interval of prescribed visits.\\
$L,\ \lambda$&A lower bound for $|f_c'|$ when $|x|\ge1/2$, and the smaller rate $\lambda=\sqrt L>1$.\\
$g_c,\ z_c$&The decreasing inverse branch and its negative fixed point.\\
$V_i,\ H$&The lower bound \eqref{sq:reserve} for the absolute parameter derivative of $x_i$, and the threshold $H=1/(\lambda-1)$.\\
}

We will prescribe a late visit by keeping the orbit for a long
time near a negative repelling fixed point. Each extra step there
reverses orientation. We can therefore prescribe the sign as well.
Two things have to be checked. There must be regular paths from
every small target back to the fixed point. Also, one should be
able to start the construction again after the prescribed visit,
even if the visit is very close to zero.

\begin{lemma}[The negative branch]\label{sq:negative}
\leancurrent{mapping/Universality/AnchorBranch,mapping/Universality/CorridorWidth}
There are $p<-1/2$, $0<R<1/2$ and $1<L<2$ such that for all $c$
sufficiently close to $c_-$,
\begin{equation}\label{sq:room}
        f_c(1/2)<p,\qquad R<f_c(p),\qquad -p<f_c(c),
        \qquad |f_c'(x)|\ge L\quad(|x|\ge1/2).
\end{equation}
The branch $g_c(y)=-(y-c)^{1/\ell}$ maps $[p,R]$ into
$(p,-1/2)$, with Lipschitz constant at most $1/L$.
Its fixed point $z_c$ depends on $c$ with Lipschitz constant one.
\end{lemma}
\begin{proof}
Take $L=\ell\,2^{1-\ell}>1$ by strict concavity of $x^{\ell-1}$
and its tangent at one. At $c_-$ we have $a_*^\ell=2a_*$ and
$a_*>2$. For $p=-a_*+1/2$ the first and third strict inequalities
follow at once. For the second, Bernoulli's inequality gives
\[
      \left(1-\frac1{2a_*}\right)^\ell>
                         1-\frac{\ell}{2a_*}>\frac12 ,
\]
so $f_{c_-}(p)>0$. Choose $R$ and use continuity. The inverse
branch assertion follows on the indicated negative interval.
The fixed point satisfies $z_c-|z_c|^\ell=c$ and the derivative
of the left side with respect to $z_c$ exceeds one there.
\end{proof}

Suppose for a moment that $x_N=z_c$. Mark zero and all points
$x_0,\ldots,x_N$. A branch between two consecutive marks may
have an arbitrarily small derivative near one endpoint. In a
projective coordinate on the interval between the marks the
branch always expands.

\begin{lemma}[Finding a regular path]\label{sq:preimages}
\leancurrent{mapping/Universality/PowerProjective,mapping/Universality/MarkedGaps,mapping/Universality/GapLimits,mapping/Universality/EscapingMarks,mapping/Universality/AnchorPreimages,mapping/Universality/AnchorContinuation}
Assume \eqref{sq:room}, $c_-<c<-1$ and $x_N=z_c$. In each open
subinterval of $J_c$ there is a $y$ with $f_c^k(y)=z_c$ such that
$f_c^i(y)\ne0$ for $0\le i<k$. This preimage continues as a
continuous function of the parameter on a neighborhood of $c$.
\end{lemma}
\begin{proof}
On a gap $(u,v)$ between consecutive marks take the coordinate
$\log((x-u)/(v-x))$. Distance is the absolute difference of these
coordinates. Passing to a smaller gap can only increase the
distance, since its density is $1/(x-u)+1/(v-x)$.

First consider $0\le u<x<v$. To compare the densities before and
after the power, put
\[
 P(t)=\frac{\ell}{1-t^\ell}-\frac1{1-t},\qquad t\ge0,\quad t\ne1 .
\]
The derivative of the new coordinate composed with the power,
minus that of the old coordinate, is
$(P(u/x)-P(v/x))/x$. It is positive. In fact the sign of
$P(t)-(\ell-1)/2$ is the sign of
\[
     (\ell-1)-(\ell+1)t+(\ell+1)t^\ell-(\ell-1)t^{\ell+1}.
\]
This expression vanishes at one. Its derivative is
$(\ell+1)(-1+\ell t^{\ell-1}-(\ell-1)t^\ell)$, strictly negative
for $t>0$, $t\ne1$, by the strict tangent inequality for $x^\ell$
at one, evaluated at $1/t$. Reflection handles a negative gap and
translation does not affect distance. The images of the endpoints
are marks. Thus the distance increases strictly whenever the images
of both points remain in a common gap.

Write $E$ for the finite set of marks. Every point of $E$ maps to
$z_c$ after $N+1$ steps. Suppose an open interval $W\subset J_c$
contains no preimage of $z_c$. Every iterate of $W$ then misses
$E$ and every iterate is strictly monotone on $W$.

Two distinct points of $W$ cannot have simultaneous limits off $E$
along a common subsequence. Otherwise we can take the gaps along
that subsequence to be the same. Their increasing distances have
a finite limit, equal to the distance between the two limit points.
This limit is positive. On the whole gap the map increases
distance strictly when measured in the interval between the images
of the endpoints. Continuity gives a strict increase at the limit,
whereas the distances one step later are at least those measured
in this image interval and have the very same limit.

Choose $u_1<w<u_2$ in $W$. Since $z_c$ repels and $w$ never lands
there, we can take $n_j\to\infty$ so that $f_c^{n_j+N+1}(w)$
stays away from $z_c$. Pass to a subsequence on which the three
images at times $n_j$ converge. The middle limit is outside $E$.
The other two must be in $E$. After $N+1$ further steps the outer
images converge to $z_c$, forcing the middle image to do the same
by monotonicity. This contradiction proves density of all preimages.

We still have to avoid paths through zero. The point
$y_0=g_c^2(-z_c)$ lies in $(p,0)$, is distinct from $z_c$ and
maps regularly to it in three steps. To see the location, use
$0<-z_c<f_c(c)$ to get $c<g_c(-z_c)<0$, and then $f_c(p)>0$.
The points $g_c^j(y_0)$ alternate about $z_c$ and approach it.
For $j\ge N+1$ they lie outside $E$, since $j$ steps take them
to $y_0\ne z_c$. If $f_c^k(W)$ contains $z_c$, it also contains
points on at least one side of $z_c$ because the fibers are finite.
Choose such a $g_c^j(y_0)$ in this image. A preimage in $W$ cannot
have passed through zero in the first $k$ steps, since its image
would be in $E$. The remaining steps are regular by construction.
Finally follow these finitely many inverse branches for nearby
parameters. Their arguments stay strictly above the critical
value, giving the stated continuation.
\end{proof}

\begin{lemma}[Parameters landing on the fixed point]\label{sq:landing}
\leancurrent{mapping/Universality/CriticalReserve,mapping/Universality/FirstAnchor,mapping/Universality/AnchorCrossings}
Put $\lambda=\sqrt L$, $H=1/(\lambda-1)$ and define
\begin{equation}\label{sq:reserve}
                 V_0=1,\qquad
          V_{i+1}=\frac{|f_c'(x_i)|}{\lambda}V_i-1 .
\end{equation}
There are parameters $c$ arbitrarily close to $c_-$ from above
satisfying \eqref{sq:room}, $c<-1$ and, for some $N$,
\begin{equation}\label{sq:land}
                       x_N=z_c,\qquad V_N>H .
\end{equation}
At each such parameter $D_i\ge\lambda^i$ for every $i\ge0$.
The function $c\mapsto x_N-z_c$ changes sign at this parameter.
\end{lemma}
\begin{proof}
If $V_n>0$, all its predecessors are positive. From the recursion
we obtain $V_i\le D_i/\lambda^i$ and
$V_i+1\le D_i/\lambda^i$ for $1\le i\le n$. Also
$|\partial_c x_i|\ge V_i$ up to time $n$, by induction from
$\partial_c x_{i+1}=f_c'(x_i)\partial_c x_i+1$.
When $|x_i|\ge1/2$ and $V_i\ge H$,
\begin{equation}\label{sq:keep}
                V_{i+1}-H\ge\lambda(V_i-H).
\end{equation}
In particular after a landing as in \eqref{sq:land} the estimates
continue forever. Since $H>1$ and $z_c$ is 1-Lipschitz in $c$,
the crossing follows from the bound on $|\partial_c x_N|$.

At $c_-$ every derivative in absolute value is $2\ell$. Since
$2\ell/\lambda>2$, the sequence $V_i$ tends to infinity. Choose
$k$ with $V_k>H$. On a sufficiently small interval $[c_-,b]$
the inequalities \eqref{sq:room}, $V_k>H$ and $x_i>0$ for
$1\le i\le k$ persist.

At $b>c_-$ the orbit cannot remain on the positive branch. For
$0\le x\le-b$ convexity gives $f_b(x)-x\le f_b(b)+b<0$.
Some $x_i$ therefore vanishes at an intermediate parameter.
There $x_{i+1}=c<z_c$. Let $N$ be the least positive time at
which $x_N\le z_c$ somewhere on $[c_-,b]$. Then $N>k$, and at
some parameter in $(c_-,b]$ equality holds. From time $k$ up to
time $N-1$ the next image is at least $z_c>p$, which forces
$|x_i|>1/2$. Apply \eqref{sq:keep}.
\end{proof}

\begin{lemma}[Inserting a visit]\label{sq:insert}
\leancurrent{mapping/Universality/AnchorCrossings,mapping/Universality/ArrivalBudget,mapping/Universality/PrescribedArrival}
Suppose $c$ is as in Lemma~\ref{sq:landing}. Prescribe a nonempty
open interval $U\subset(-R,R)$, a sign and a lower bound on the
time. Arbitrarily close to $c$ there is a different parameter
satisfying the same landing conditions and having a visit
$x_m\in U$ after the prescribed time, with the prescribed sign of
$d_m$, $D_m>1$ and
\[
                             \Pi_m<2H+1 .
\]
These requirements on the visit persist on a parameter neighborhood.
\end{lemma}
\begin{proof}
By Lemma~\ref{sq:preimages} choose a regular preimage $Y(c)\in U$
which lands on $z_c$ after $k$ steps. Continue it to nearby
parameters $v$. Shrink the parameter interval so that $V_N>H$
with a fixed positive margin, $d_N$ keeps its sign, and all the
$k$ derivatives on the chosen segment are bounded away from zero.

For every sufficiently large $j$ solve
\[
                         x_N(v)=g_v^j(Y(v)).
\]
On the right we have uniform convergence to $z_v$, by
Lemma~\ref{sq:negative}. On the left $x_N(v)-z_v$ has opposite
signs at the ends of a sufficiently small parameter interval.
The intermediate value theorem gives a solution. It differs from
$c$ since $Y(c)\in(-R,R)$ and $z_c<-1/2$. At time $m=N+j$
the orbit arrives at $Y(v)$. Each of the intervening $j$
derivatives is negative with modulus at least $L$, so the parity
of $j$ gives the desired sign. By \eqref{sq:keep}, $V_m$ tends
to infinity with $j$, uniformly over these choices. The remaining
$k$ steps have derivatives bounded away from zero. Thus
$V_{m+k}>H$ for large $j$ and we have a new landing.

It remains to check the sum. At a regular step,
\[
           \Pi_{i+1}=\frac{\Pi_i+|x_i|^{-1/2}}{\sqrt{|f_v'(x_i)|}} .
\]
Over the intervening steps the right side is at most
$(\Pi_i+2)/\lambda$. Since $\Pi_N$ is bounded on a neighborhood
of the original parameter, $\Pi_m\le\lambda^{-j}\Pi_N+2H<2H+1$
for large $j$. All requirements on this finite visit are strict
and persist by continuity.
\end{proof}

\section{The dynamics of the selected maps}

\begin{proposition}[Choosing all the visits]\label{sq:cantor}
\leancurrent{mapping/Universality/CantorParameters,mapping/Universality/OrbitConditions}
In every right neighborhood of $c_-$ there is a Cantor set of
parameters in $(c_-,-1)$ satisfying \eqref{sq:room} for which
$D_i\ge\lambda^i$ at all times. For each of these maps, regular
preimages of $z_c$ are dense in $J_c$, and visits as in
Lemma~\ref{sq:insert} of each orientation occur arbitrarily late
in every open subinterval of $(-R,R)$.
\end{proposition}
\begin{proof}
Take the closure of the set of parameters in
Lemma~\ref{sq:landing}, keeping $p,R,L$ fixed. It has no isolated
points by Lemma~\ref{sq:insert}. The bound on $D_i$ passes to the
closure for each $i$. Restrict to a nonempty relatively open piece
in the required neighborhood where \eqref{sq:room} and $c_-<c<-1$
hold.

For rational $a<b$ require that either $[a,b]\not\subset J_c$
or $(a,b)$ contain a regular preimage of $z_c$. This holds on an
open dense subset by Lemma~\ref{sq:preimages}, including its
continuation assertion. For a rational interval with closure in
$(-R,R)$ prescribe a sign and an integer lower bound on the time
of the visit. By Lemma~\ref{sq:insert} this too holds on an open
dense subset. We have only countably many requirements.

By Baire's theorem their intersection is dense. In fact we can
avoid any given countable set at the same time, since singletons
are nowhere dense. Thus we have an uncountable $G_\delta$ in the
line, and it contains a Cantor set by the perfect set theorem.
Equivalently one can nest pairs of disjoint small closed intervals
meeting the landing set in their interiors, imposing one more open
requirement at each stage and letting the diameters tend to zero.
\end{proof}

\begin{proposition}[Exactness and repulsion]\label{sq:exact}
\leancurrent{mapping/Universality/ExactPowerCore,mapping/Universality/RecurrentCore,mapping/Universality/RepellingCore}
For the maps of Proposition~\ref{sq:cantor}, $f_c$ is topologically\index[subject]{topological exactness}
exact on $J_c$, every tail of the critical orbit is dense in
$J_c$, and every real periodic point is repelling. If $U$ contains
a neighborhood of zero and $f_c^m(U)\subset U$ for some $m\ge1$,
then $J_c\subset U$. In particular there is no restrictive interval
of period greater than one.
\end{proposition}
\begin{proof}
On $J_c$ we have $g_c(J_c)=[c,0]$ and
$g_c^2(J_c)\subset[p,R]$, by \eqref{sq:room}. The subsequent
inverse images along this branch shrink uniformly to $z_c$.
Every nonempty relatively open interval in $J_c$ contains a
regular preimage of $z_c$ in its interior, so an iterate contains
a neighborhood of $z_c$. This neighborhood contains $g_c^j(J_c)$
for all large $j$. We have proved exactness, with equality to
$J_c$ at every later time since $f_c(J_c)=J_c$. In particular
take a large multiple of $m$ for an interval in $U\cap J_c$.
Then $U$ contains $J_c$, so $U$ and $f_c(U)$ have intersecting
interiors.

The closure of each tail of the critical orbit contains the
central interval of visits and is forward invariant. It therefore
contains $J_c$. In particular zero is recurrent and no
postcritical point is periodic.

A periodic orbit meeting $J_c$ is in its interior and misses zero.
If its period is $k$, the branch $G=f_c^{2k}$ at a point $v$ of
the orbit has positive derivative and strictly negative Schwarzian.
In fact $\Sch f_c(x)=-(\ell^2-1)/(2x^2)$ for $x\ne0$, so we
can use the chain rule along the whole orbit. Suppose $G'(v)\le1$.
Then $(G')^{-1/2}$ is at least one at $v$ and is strictly convex
nearby, since its second derivative is
$-\tfrac12(\Sch G)(G')^{-1/2}$. On the side on which its tangent
at $v$ is at least its value there, we have $0<G'<1$ off $v$.
A sufficiently short interval on that side is mapped into itself
by $G$, contradicting exactness. A real cycle outside $J_c$ must
stay to the right of $f_c(c)>1/2$, since every point on it is
at least $c$. It repels by \eqref{sq:room}.
\end{proof}

\begin{proposition}[Entropy near the full map]\label{sq:entropy}
\leancurrent{mapping/Universality/InverseHeights,mapping/Universality/MissingBranch,mapping/Universality/CantorGrowth}
For $\ell>1$ and $c_-<c<-1$ one has\index[subject]{topological entropy!near the full map}\index[subject]{entropy!near the full map}
$\htop(f_c|_{K_c})<\log 2$. This entropy tends to $\log2$ as
$c\downarrow c_-$.
\end{proposition}
\begin{proof}
We count cuts by preimages of zero, as in
Section~\ref{en:countsec}, and use the lap formula of Misiurewicz
and Szlenk \cite{MSz}. Write $b_c(y)=(y-c)^{1/\ell}$ for the
positive inverse and $l_n$ for the number of laps of $f_c^n$
on $K_c$.

Fix $m\ge1$. At $c_-$ every finite iterate $b_{c_-}^j(0)$
is strictly below $a_*$. By continuity, for $c$ sufficiently
close to $c_-$ we have $b_c^j(0)<-c$ for $0\le j\le m+1$.
Starting at any $y\in(c,0]$, take $m$ inverse steps with either
sign. The absolute values at step $j$ are bounded by $b_c^j(0)$.
One further negative step returns to $(c,0]$. The choices give
distinct preimages because we always start each step strictly
above $c$. Repeating $n$ blocks and omitting the last negative
step gives $2^{mn}$ distinct cuts at depth $(m+1)n-1$. Hence
$l_{(m+1)n}\ge2^{mn}$ and the entropy is at least
$m\log 2/(m+1)$.

For strictness, fix $c>c_-$ in the indicated interval. Some
$b_c^j(0)$ exceeds $-c$, since on $[0,-c]$ we have
$f_c(x)-x\le f_c(c)+c<0$. For every $y\ge c$,
$b_c^{j+1}(y)\ge b_c^j(0)>-c$. Taking the negative branch at the
next step puts us below $c$, since $f_c(c)<-c$. One more inverse
step is impossible. Thus for $k=j+3$ every point has at most
$2^k-1$ preimages of depth $k$. Each cut in the next block
either occurs in the first $k$ steps or pulls back an earlier cut,
so
\[
            l_{k(n+1)}\le 2^k+(2^k-1)(l_{kn}-1).
\]
It follows that $l_{kn}+1\le2(2^k-1)^n$ and the entropy is at
most $\log(2^k-1)/k<\log2$.
\end{proof}

Together with Theorem~\ref{sq:single} this proves the first two
assertions of Theorem~\ref{sq:main}. We are still free to take
the parameter neighborhood as small as we like, a freedom we
will use in the next argument.

\section{What happens to a fixed test?}
\stab{
\isym{w}{w}\isym{a}{a_*}\isym{lambda}{\lambda}\isym{s}{s}\isym{tau}{\tau}\isymdef{k i}{k_i}\isym{W}{W}%
$w,\ a_*$&The semicircle $w(x)=\sqrt{a_*^2-x^2}$ on the full interval $[-a_*,a_*]$, with $a_*=-c_-$.\\
$\lambda,\ s,\ \tau$&The lower exponential rate for $D_i$, a divisor in the increment estimates and the rate of decay we seek, with $1<\tau<\min(s,\ell)$ and $s<\sqrt\lambda$.\\
$k_i,\ W$&The coefficient of the H\"older bound based at $x_i$ and the upper bound for the absolute value of the field.\\
}
We have proved that the powers of one operator are unbounded in
norm. It is tempting to look for three points for which the areas
of the successive images are unbounded. We prove a uniform estimate
in the opposite direction. Here we will use exponential growth
of $D_i$, with no conditions on the visits to small intervals.

Let us begin with the full map. The shape of a semicircle is
useful because of the elementary inequality
\begin{equation}\label{sq:arch}
                 w(f_{c_-}(x))\le |x|^{\ell-1}w(x)
                         \qquad(|x|\le a_*).
\end{equation}
After squaring, expanding and cancelling, we need only
$2|x|^{2-\ell}\le a_*$ for $x\ne0$. This follows from
$a_*^{\ell-1}=2$ and $\ell\le2$.

\begin{proposition}[The full map]\label{sq:full}
\leancurrent{mapping/Universality/FullBranchPower}
For $1<\ell\le2$ and $c=c_-$ there is an absolute constant $C_0'$
such that for every test supported in $[-a_*,a_*]$,
\[
             \|T_c^n\Theta\|_{\rm ar}
                   \le C_0'\ell^{-n}\sum_j|\beta_j|w(x_j')
       \qquad\left(\Theta=\sum_j\beta_j\delta_{x_j'}\right).
\]
\end{proposition}
\begin{proof}
Normalize a Zygmund field $u$ to vanish at both endpoints.
If $[u]_Z\le K$, then $|u|\le2Kw$. In fact take a maximum of
$|u|-2Kw$. If it is positive it occurs at an interior point $x$.
Use the centered triple of step $h=a_*-|x|$. One endpoint is an
endpoint of the full interval and at the other endpoint $y$ we
have $w(y)\le\sqrt2\,w(x)\le3w(x)/2$. Also $h\le w(x)$.
Writing $E$ for the maximum, we get
\[
             2|u(x)|\le |u(y)|+Kh\le E+4Kw(x),
\]
a contradiction. The pullback still vanishes at both endpoints.
By \eqref{sq:arch} it is bounded by $2K\ell^{-1}w$.
Iterate, evaluate the test, and use real duality as in
Lemma~\ref{sq:tangent}.
\end{proof}

When $c$ moves to the right, neither endpoint is a convenient
normalization any longer. We need to pay for the term $u(c)$ at
every step. Let us first describe how to modify the semicircle.

\begin{lemma}[An upper bound for the field]\label{sq:hood}
\leancurrent{mapping/Universality/ArchWindow,mapping/Universality/CriticalTraces}
Suppose $1<\ell<2$, $1<\tau<\ell$ and $\epsilon>0$.
There are $a,d>0$ such that $W=a(w+d)$ satisfies $0<W\le\epsilon$
on $[-a_*,a_*]$ and the following holds for $c>c_-$ sufficiently
close to $c_-$. If on $[c,-c]$ we have
\[
             |u(x)|\le W(x),\qquad |u(x)-u(c)|\le\sqrt{|x-c|},
\]
then $v=\tau P_{\ell,c}u$ satisfies, throughout that interval,
\begin{equation}\label{sq:hoodbound}
                   |v(x)|\le\min\{W(x),|x|^{1-\ell/2}\}.
\end{equation}
\end{lemma}
\begin{proof}
The second bound follows directly by applying the assumed
increment estimate at $f_c(x)$ and dividing by $|f_c'(x)|$.
At zero use $v(0)=0$. Choose $a=\epsilon/(a_*+1)$ and
$0<d\le1$. For the first bound it suffices that at every $x$
at least one of
\begin{equation}\label{sq:alternative}
 \begin{split}
 |x|^{1-\ell/2}&<W(x),\\
 \tau\big(W(f_c(x))+W(c)\big)&<|f_c'(x)|W(x)
 \end{split}
\end{equation}
hold. In the second inequality we can extend $w$ by zero outside
its interval for the purpose of applying continuity.

At $c=c_-$, $d=0$, the first inequality holds at zero, and the
second holds at every other interior point by \eqref{sq:arch}
and $\tau<\ell$. At the endpoints both sides of the second
inequality vanish. But $|f_{c_-}'|=2\ell>2\tau$ there. In fixed
neighborhoods of these two points, adding $ad$ to the majorant
strictly improves the second inequality since the left side
increases by $2\tau ad$. On the compact interval left over we
can choose $d>0$ small enough to keep the strict alternatives.
Now fix $d$. By compactness the alternatives persist for all
nearby $c$. This gives the assertion on $[c,-c]$, which is
forward invariant.
\end{proof}

For the next step we need to reproduce the increment estimate
at $c$. The pullback brings in an increment at $f_c(c)$, then
one at $f_c^2(c)$ and so on. Giving every point of this orbit the
same H\"older constant would be too expensive. Instead set
\[
       k_i=\frac{\sqrt{D_i}}{s^i},\qquad
       k_0=1,\qquad k_{i+1}=\frac{k_i\sqrt{|f_c'(x_i)|}}s .
\]
If $D_i\ge\lambda^i$ and $1<s<\sqrt\lambda$, then $k_i\ge1$.
The factor $1/s$ will allow an exponential gain in the estimate on
the field.

\begin{lemma}[Increments at the postcritical points]\label{sq:increment}
\leancurrent{mapping/Universality/PowerSlopeControl,mapping/Universality/TraceInequality,mapping/Universality/CriticalTraces,mapping/Universality/InvariantTraces}
Let $1<\ell<2$, $\lambda>1$, $1<s<\sqrt\lambda$ and
$1<\tau<\min(s,\ell)$. For all $c>c_-$ sufficiently close to
$c_-$ with $D_i\ge\lambda^i$ for all $i$, the following bounds
on $[c,-c]$ are preserved by $u\mapsto\tau P_{\ell,c}u$,
\begin{equation}\label{sq:cone}
        |u(x)|\le W(x),\qquad
        |u(x)-u(x_i)|\le k_i\sqrt{|x-x_i|}\qquad(i\ge0).
\end{equation}
Here $W$ is given by Lemma~\ref{sq:hood} for a sufficiently small
$\epsilon>0$ independent of $c$.
\end{lemma}
\begin{proof}
Choose $0<\epsilon\le1/8$ with
\begin{equation}\label{sq:slack}
               \frac{\tau(1+\epsilon)}s+\epsilon\le1-\epsilon.
\end{equation}
For $v=\tau P_{\ell,c}u$ we already have \eqref{sq:hoodbound}
by the increment estimate with $i=0$. We claim that, simultaneously
for all $i$,
\begin{equation}\label{sq:smalltrace}
          |v(x)|\le\epsilon k_i\sqrt{\max(|x|,|x_i|)}.
\end{equation}
For $|x_i|\ge1$ use $|v|\le\epsilon$. For large $i$ observe that
\[
 \begin{split}
 |x|^{1-\ell/2}\sqrt{|f_c'(x_i)|}
          &\le\sqrt\ell\,\sqrt{\max(|x|,|x_i|)},\\
 k_i\sqrt{|f_c'(x_i)|}
          &=\sqrt{D_{i+1}}/s^i
                  \ge\sqrt\lambda\,(\sqrt\lambda/s)^i.
 \end{split}
\]
The first inequality uses two nonnegative exponents adding to
$1/2$. The second eventually gives a lower bound of
$\sqrt\ell/\epsilon$, independently of $c$. For the finitely many
earlier indices arrange $|x_i|\ge1$ by taking $c$ close to $c_-$,
where all the absolute values are $a_*>1$. This proves the claim.
In particular the argument imposes no lower bound on the depths of
late returns.

Fix $i$ and write $y=x_i$, $h=|x-y|$. If $h\ge\epsilon|y|$,
then $\max(|x|,|y|)\le2h/\epsilon$. Apply
\eqref{sq:smalltrace} at both points to get
$|v(x)-v(y)|\le2\sqrt{2\epsilon}\,k_i\sqrt h\le k_i\sqrt h$.

Suppose now $h<\epsilon|y|$ and set $D=|f_c'(y)|>0$. The points
are on the same side of zero. Since $t^{\ell-1}$ lies between $t$
and one for $t>0$, comparison at $t=|x|/|y|$ gives
\[
 |f_c'(x)-f_c'(y)|\le D h/|y|,\qquad |f_c'(x)|\ge(1-\epsilon)D .
\]
The same comparison between $x$ and $y$ bounds
$|f_c(x)-f_c(y)|$ by $(1+\epsilon)Dh$. Subtract the two identities
$f_c'v=\tau(u\circ f_c-u(c))$. Using \eqref{sq:cone} at $x_{i+1}$
and \eqref{sq:smalltrace} at $y$ gives
\begin{align*}
 (1-\epsilon)D|v(x)-v(y)|
 &\le\tau k_{i+1}\sqrt{(1+\epsilon)Dh}
                          +D\frac{h}{|y|}\epsilon k_i\sqrt{|y|}\\
 &\le\left(\frac{\tau(1+\epsilon)}s+\epsilon\right)Dk_i\sqrt h .
\end{align*}
By \eqref{sq:slack} this is the desired estimate.
\end{proof}

\begin{theorem}[Uniform decay on bounded orbits]\label{sq:decay}
\leancurrent{mapping/Universality/OrbitTraceDecay,mapping/Universality/FinitePoleDecay,mapping/Universality/UniformFunctionals,mapping/Universality/SignedTests}
For $1<\ell<2$ and $\lambda>1$ there are $C<\infty$ and $\tau>1$\index[subject]{test!decay for a fixed test}
such that the following holds for $c>c_-$ sufficiently close to
$c_-$ with $D_i\ge\lambda^i$ for all $i$. Every Zygmund field $u$
with $u(0)=u(1)=0$ satisfies
\begin{equation}\label{sq:uniform}
                  \sup_{x\in K_c}|P_{\ell,c}^n u(x)|
                            \le C\tau^{-n}[u]_Z .
\end{equation}
Consequently \eqref{sq:tv} holds, with a possibly different
constant, for all finite tests supported in $K_c$. More generally,
for every finite real signed measure $\nu$ supported in $K_c$
with $\int\dd\nu=\int x\,\dd\nu(x)=0$, the differential
\[
                     q_\nu(z)=\int_{K_c}\frac{\dd\nu(x)}{z-x}
\]
is integrable and $I_\HH(T_c^nq_\nu)\le C'\tau^{-n}\|\nu\|_{\rm TV}$.
\end{theorem}
\begin{proof}
It suffices to consider $[u]_Z\le1$. Fix $s,\tau$ as in
Lemma~\ref{sq:increment}. On the fixed interval $[-a_*,a_*]$
the normalized fields have a common bound and a common H\"older
constant of exponent $1/2$, by the dyadic estimate of
Lemma~\ref{sq:tangent}. Since $\min W>0$ and $k_i\ge1$, dividing
by a fixed constant puts every such field in \eqref{sq:cone}.
Iteration proves \eqref{sq:uniform} on $[c,-c]$ with constant
$C_1'$.

By Lemma~\ref{en:interval}, $K_c\subset[-a_*,a_*]$. Outside
$[c,-c]$ we have $|x|>-c>1$ and hence $|f_c'(x)|\ge\ell$.
Choose $C$ larger than $C_1'$ and the initial uniform bound, with
$\tau(C+C_1')\le\ell C$. If the estimate holds at time $n$ on
$K_c$, the two values in the numerator at $f_c(x)$ and $c$ cost
at most $(C+C_1')\tau^{-n}$. Dividing by the derivative proves
the induction step on the remainder of $K_c$.

For a finite test use Theorem~\ref{p:boundary} to evaluate its
image against a norming field for $M$. The field can be normalized
at zero and one. Its Zygmund seminorm is bounded by an absolute
constant. Apply \eqref{sq:uniform} and sum the absolute values of
the weights.

For a measure use the anchored kernel $K_x$ of
Lemma~\ref{p:kernel}. The map $x\mapsto K_x$ is continuous into
$A^1(\HH)$ on the compact interval of integration. The two
cancellations give $q_\nu=\int K_x\,\dd\nu(x)$ as a Bochner
integral. Evaluation at each point of $\HH$ is continuous by the
mean value inequality. For any field $v$ representing a real
continuous functional $\Gamma_v$ on $A^1(\HH)$ we have
\[
        \Gamma_v(q_\nu)
           =\int\big(v(x)-(1-x)v(0)-xv(1)\big)\,\dd\nu(x)
           =\int v(x)\,\dd\nu(x).
\]
By density, $\Gamma_u\circ T_c^n$ is represented by $P_{\ell,c}^nu$.
Apply the same estimate to the integral.
\end{proof}

\begin{remark}
What matters here is boundedness for the \emph{uniform} norm on
$K_c$. The proof gives $I_\HH(T_c^nq)\le C'\tau^{-n}V$ whenever
$|\Gamma_v(q)|\le V\sup_{K_c}|v|$ for every Zygmund field $v$.
A bound by the Zygmund seminorm alone holds for every integrable
differential and leads to a different answer.
\end{remark}

\section{One differential in the completion}

\begin{proposition}[Two subsequences]\label{sq:osc}
\leancurrent{mapping/Universality/CoreCompletion,mapping/Universality/ResidualGrowth,mapping/Universality/OscillatingAreas}
Fix one of the maps with both \eqref{sq:gain} and \eqref{sq:tv}.\index[subject]{area!oscillation in the completion}
Let $X_c$ be the closure in $A^1(\HH)$ of the differentials of
finite tests supported in $J_c$. Then $T_c X_c\subset X_c$.
For a dense $G_\delta$ of $q\in X_c$, the areas of the iterates
approach zero along one subsequence and infinity along another.
\end{proposition}
\begin{proof}
Invariance follows by continuity and the support assertion of
Theorem~\ref{gap:parity}. For a positive integer $j$ take the
two open subsets of $X_c$ on which, for some $n>j$, respectively,
\[
                     I_\HH(T_c^nq)<1/j,\qquad
                     I_\HH(T_c^nq)>j .
\]
The first is dense since it contains every finite test of the
interval. For the second take any ball of center $q$ and radius
$\delta>0$ in area. By \eqref{sq:gain} we can find a multiple $p$
of a triple of area less than $\delta$ whose image at some
$n>j$ has area greater than $2j$. At least one of $q$ and $q+p$
has image of area greater than $j$ at this time. Thus the second
open set is dense too. Intersect over $j$ and apply Baire's
theorem in the closed subspace $X_c$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{sq:main}]
Choose the parameter neighborhood in Proposition~\ref{sq:cantor}
small enough for both Proposition~\ref{sq:entropy} and
Theorem~\ref{sq:decay}, with $\lambda=\sqrt L$ fixed by
Lemma~\ref{sq:negative}. Propositions~\ref{sq:cantor}
and~\ref{sq:exact} give the stated dynamics.
Theorem~\ref{sq:single} gives the arbitrarily large gains,
Theorem~\ref{sq:decay} gives the estimate for each finite test
and Proposition~\ref{sq:osc} gives the two subsequences.
\end{proof}


\chapter{Formal verification in Lean}\label{app:lean}
\chaptermark{Formal verification in Lean}
\index[subject]{Lean}\index[subject]{formal verification}%
The directory \leanid{lean} of the repository contains the formal
proofs. Here we explain the margin notes, what the joint build
verifies and how to read the formal proof of Theorem~\ref{th:omegaK}.
The organization of the development is the subject of
a separate guide \cite{LeanGuide}.

\section{Reading the margin}\index[subject]{Lean!margin references}
A note in the right margin, at the first line of a statement, names
the Lean modules which prove it. Every link opens the file on the
\leanid{\repositorybranch} branch. At
Theorems~\ref{th:globalstable}--\ref{th:cascade} the first two links
lead to the formal statements and their proofs. The
\currentsource{INDEX.md}{statement index} lists every result with all
of its modules. It covers all the theorems, propositions, lemmas and
corollaries proved in this book. It does not cover the remarks, the
examples and the theorems quoted from the literature in
\emph{A history of the problems}.

For many results the index also gives the names of the Lean
declarations. For example, \leanid{seven_properties} proves
Theorem~\ref{d:Mseven} with the constants stated there. The build
checks that each named theorem belongs to the indicated module.
Comparing its hypotheses and conclusion with the mathematical text
requires reading both statements.

\section{Axioms}\label{app:axioms}\index[subject]{Lean!axioms}
The formal proofs depend only on the three standard axioms of Lean.
Mathlib~\cite{mathlib} uses the same axioms and is the only library
we import from outside the repository.
\gtab[.26\linewidth]{Axiom}{Content}{
\leanid{propext}&Equivalent propositions are equal.\\
\leanid{Classical.choice}&We can choose an element of any nonempty type.\\
\leanid{Quot.sound}&Related elements have the same class in the quotient.\\}
We introduce no other axiom. No proof contains \leanid{sorry}, the
word that Lean accepts in place of a missing proof.

The build verifies both assertions. The
\currentsource{mapping/JointAudit.lean}{joint audit} follows the proof
of every declaration in the proof modules down to the axioms. This
includes private lemmas and the proofs by other authors that we keep
in the repository. The build fails if an axiom outside the table
occurs. A proof with \leanid{sorry} would depend on the axiom
\leanid{sorryAx}.

\section{What would count as finishing?}
A formal proof of Theorem~\ref{th:univ} must begin with the
assumptions of that theorem. A version which also asks the
user for uniform hyperbolicity, the existence of a complex
extension of every deep renormalization or a local graph of each
topological class still has mathematics left to do. We take
the following as the test of completion.

\begin{enumerate}
\item The statement quantifies over the critical order, the
period bound and the differentiability, then chooses the rate,
then quantifies over both maps. We must read the derivative
norm on the diffeomorphic parts, including the endpoint convention.
\item It must be possible to construct the data used by every
intermediate theorem. In particular the tower on an arbitrary
tail must be constructed from the given real orbit. The
conclusion must include the assertion about corresponding
subsequences of marked limits.
\item A clean build of the final declaration and a transitive
inspection of its proof must find only the standard Lean
axioms. A dependency on a statement introduced as an axiom,
even one with a published proof, would fail this test.
\end{enumerate}

For Theorems~\ref{th:univ}--\ref{th:cascade} start with
\currentsource{mapping/UniformEntry.lean}{\leanid{UniformEntry.lean}}
on the \leanid{\repositorybranch} branch. Run \texttt{lake build}
from the repository root with Lean~4.36.0. This checks the statements,
their axioms and the dependencies of their proofs. For example,
\leanid{exponential_universality} chooses a single rate at a
given order, period bound and regularity. The
\verifiedsource{mapping/Universality/InitialUniversality.lean}{comparison for a pair}
then takes the two maps. The
\currentsource{mapping/ReadMRMT.lean}{joint audit readout}
displays the statements and their axioms.

To read Theorem~\ref{an:goal} as a single statement, use
\currentsource{mapping/UniformEntry.lean}{\leanid{ChapterOne.of_properties}}.
Its ten conclusions appear in the order A--J. It takes the four
hypotheses on a norm chosen separately at each order up to the
first even endpoint. The
\currentsource{mapping/Universality/NormDichotomy.lean}{passage to the dichotomy}
uses no comparison between these norms.
For Proposition~\ref{an:threshold} use \leanid{ChapterOne.of_threshold}.
It asks for norms only at $u\ge\ell_0$ with $2<u<4$.
Use \leanid{ChapterOne.at_two} at $\ell=2$ and
\leanid{ChapterOne.from_four} for real $\ell\ge4$. The
\currentsource{mapping/CheckMainDependencies.lean}{dependency check}
follows the small-angle proof by itself and checks separately
the two summability arguments of Chapter~\ref{ch:rank}.

Some of the intermediate results take the existence of a normalized
solution of the Beltrami equation as an input. In the applications
\verifiedsource{mapping/MappingTheorem.lean}{\leanid{mapping_theorem}}
supplies the solution.

The guide \cite{LeanGuide} explains how the hypotheses were discharged.
It starts from the intermediate results. A task described there as
remaining is a hypothesis of an intermediate result.
For the proof of the corresponding application see the
\href{\leanroot INDEX.md}{statement index}.
For instance, the
\verifiedsource{mapping/CheckIntervalDependencies.lean}{dependency check}
shows precisely where the real bounds enter. Lemma~\ref{real:oneturn}
and Proposition~\ref{real:usual} estimate one turn at a time,
while Lemma~\ref{sc:dense} uses the bounds of
Theorem~\ref{real:bounds}.

For the real Thurston map start with
\currentsource{mapping/Universality/ThurstonMain.lean}{\leanid{real_thurston}}.
In the periodic and preperiodic cases alike, the indices of the
marks give their spatial order. The map \leanid{label} sends time
zero to the critical value. The
\currentsource{mapping/CheckThurstonDependencies.lean}{dependency check}
follows the two proofs of existence separately. At every real order
above one we use Brouwer's theorem. In the range of
Theorem~\ref{thur:th:main} we can instead minimize the displacement
on an invariant compact set. To see why contraction on a bounded set
does not give a uniform constant on the whole simplex, see
\currentsource{mapping/Universality/ThurstonAllPeriods.lean}{\leanid{no_global_factor}}.

\section{The formal proof of Theorem K}\label{app:omegaLean}\index[subject]{Lean!proof of Theorem K}
Which initial map should we give Lean? In the namespace
\leanid{Universality.Omega}, the theorem
\currentsource{mapping/Universality/OmegaGlobalK.lean}{\leanid{theoremK_global}}
takes just the period bound, the order and the differentiability
class, with their stated restrictions. The set \leanid{allLimits}
is the union of the ordinary omega-limit sets. The equality
\currentsource{mapping/Universality/OmegaAllInputs.lean}{\leanid{interval_union}}
writes it as a union over factors on the closed interval with
the required bound on successive restrictive periods.

For a particular initial map start with
\currentsource{mapping/Universality/OmegaIntervalK.lean}{\leanid{theoremK_on_interval}}.
The hypothesis \leanid{IntervalFactor} concerns only the restriction
of $\phi$ to $J$, with one-sided derivatives at the endpoints.
In \leanid{OmegaEndpoint} we extend its $s$-th derivative by constants
and integrate back from $1$, using the prescribed values there.
The resulting representative has the same derivatives through order
$s$ on $J$. Could the choice of extension affect a later return?
The two maps have the same least restrictive period and the same
maximal symmetric interval. The fixed endpoint determines the sign
of the scale. Applying this argument at each step,
\currentsource{mapping/Universality/OmegaIndependence.lean}{\leanid{SameInput.independent}}
gives equality of the entire orbits in the smooth norm.

For $m=1$ and for each restrictive period $m$ of $f$,
\leanid{BoundedSteps} asks for a restrictive period in $(m,mB]$.
Taking the least such period at each step, we read the prime types
in \currentsource{mapping/Universality/OmegaPeriods.lean}{\leanid{BoundedSteps.read}}.
The converse is part of \leanid{bounded_iff}.
With a representative and its itinerary in hand we can use
\currentsource{mapping/Universality/OmegaK.lean}{\leanid{theoremK}} directly.
The conclusions are collected in
\currentsource{mapping/Universality/OmegaPresentation.lean}{\leanid{Conclusion}}.
The proof constructs the compact family and obtains positive margins
from \leanid{Conditional.prepare}. The version
\leanid{theoremK_on_interval_of_properties} uses the four hypotheses
of Theorem~\ref{an:goal} along the interval of orders.

\smallskip\noindent\emph{Recovering a map.}
In \leanid{OmegaContinuation}, \leanid{renormalization_injective}
starts with equality of the two normalized returns. Under the
interval hypotheses recorded in \leanid{PrimeData} and the local
crossing property it recovers the signed endpoint, the period and
the map on $I$. The proof continues the identity, rules out unequal
scales by the preceding interval argument, counts the critical
values and compares the increasing germs at $1$.
The declaration \leanid{hit_on_return} in \leanid{OmegaRepulsion}
finds a point eventually reaching zero in every nondegenerate
invariant interval. This gives the interval comparison even without
a bound on the combinatorics.

For the local argument, \leanid{rotation_rigidity} in
\leanid{OmegaRotation} proves Lemma~\ref{om:rotation}. We give a
second way to finish the proof in Lean. In the common domain of the
two inverse branches we compare their disk coordinates by the maximum
principle, first on relatively compact sublevel sets. Interchanging
the branches gives equality. The resulting fractional linear germ
commutes with a nonreal rotation only if it is linear.
In \leanid{OmegaMonodromy} we put $t=\exp w$ in the one-sided
identity near a fold. Translation by $2\pi i/\ell$ leaves
$\exp(\ell w)$ unchanged. The resulting symmetry gives oddness at
order two and linearity at every other real order $\ell>1$.
Thus \leanid{crossing_a_fold} in \leanid{OmegaReal} works in both
directions with real analytic outer germs. The same module proves
\leanid{prime_injective_of_repelling} under the hypotheses of
Theorem~\ref{om:inject} and \leanid{prime_injective_real} for the
analytic representatives of the limits.

\smallskip\noindent\emph{Forgetting the marks.}
We use the derivatives through order $s$ of the actual factor of
each return. The theorem \leanid{smooth_image} in \leanid{OmegaJet}
identifies the limit set of these jets with the image of the compact
set of marked limits. For any real order $\ell\ge2$,
\leanid{identify_factor} in \leanid{OmegaReading} recovers every
level of the marked window from the central factor. This argument
uses injectivity at a prime return and precedes the symbolic coding.
In \leanid{OmegaHomeomorphism}, \leanid{preceding_map} gives
Theorem~\ref{om:omega} in the original $C^s$ norm.
Use \leanid{preceding_on_interval} to start with the restrictive
periods alone. The theorem \leanid{Smooth.preceding} also compares points from
different initial maps. The two period bounds can differ.

In \leanid{OmegaWords}, \leanid{late_iff} relates convergence in
the product topology to the occurrence of every finite central
block arbitrarily late. The theorem \leanid{full_language} realizes
all the two-sided words along the orbit of one power map.
The decisive step is
\currentsource{mapping/Universality/OmegaAllMaps.lean}{\leanid{full_windows}}.
Theorem~\ref{th:unique} identifies any tower in the fiber with the
one of the same word along the power map. By \leanid{Smooth.full_omega}
its ordinary limit set is the whole union. This is why one application
of the theorem for a single orbit suffices in each $C^s$ norm.
The same parameter works for all $s$.

In \currentsource{mapping/Universality/OmegaGlobalShift.lean}{\leanid{GlobalShift}}
the homeomorphism acts on the limit maps. Its graph is the signed
prime renormalization. The code is specified by the values of the
central factor on $J$. The theorem \leanid{GlobalShift.image_language}
in \leanid{OmegaGlobalOrbits} restricts this one code to any initial
orbit, and \leanid{GlobalShift.change_norm} preserves the code and
the real values of the map. We recover the normalized $C^s$ dichotomy
in \leanid{OmegaSmoothSplitting} by restricting the projections to
the histories of our limit maps.

For a statement directly on $C(I,\R)$ use
\currentsource{mapping/Universality/OmegaUniformK.lean}{\leanid{theoremK_maps}}.
In \leanid{OmegaUniformMaps}, \leanid{mapOmega} takes uniform
limits of the signed normalized iterates themselves. The relation
\leanid{MapRenormalizes} in \leanid{OmegaUniformGraph} recovers the
least period and the signed endpoint on $I$.
\currentsource{mapping/Universality/OmegaLimitCriterion.lean}{\leanid{GlobalShift.uniform_iff}}
keeps the original sequence of depths when passing from uniform
convergence to convergence of the centered words and back.

\smallskip\noindent\emph{The analytic norm.}
The declaration \leanid{analytic_blocks_at_order} in
\leanid{OmegaBlock} constructs the compact analytic block operators
and their dichotomy on marked windows for $\ell=2$ and $\ell\ge4$.
For one step we use a second proof of Lemma~\ref{om:domains}.
How wide a disk can we put around each point of $J$? At a given
point take the largest absolute derivative among the evaluation
charts of length $k$ ending at the current map. Add these maxima
over $k=0,\dots,h$, counting the identity at length zero. We use
the reciprocal of this sum as the radius, up to a common small
factor. Composing with one more chart shifts the sum by one term.
We lose the identity and gain at most $1/3$ from length $h+1$,
by the long return estimate. The difference leaves room to replace
each sum by the one at a nearby representative, independently at
the two ends of the return. See \leanid{margin} in
\leanid{OmegaWeight} and \leanid{one_step} in \leanid{OmegaCollar}.
The union of the disks contracts onto $J$ by nearest point projection.
The results \leanid{Smooth.partition} and
\leanid{Smooth.compact_containment} in \leanid{OmegaAtlas} give
the partition and the chart inclusions on the ordinary limit set.
The normalized Riemann maps of \leanid{OmegaCoordinate} send $1$
to the center of the disk and preserve reflection.

How can we use a single operator if the source and target domains
can both change? On each member of the partition we solve the
implicit equation for the return scale in \leanid{OmegaImplicit}.
The formula extends to a slightly larger output domain. Restriction
back to the chosen domain is compact by \leanid{OmegaRestriction}.
We use the same disk model at both ends and translate the finitely
many sets of centers to separate them. The translations cancel in the
derivative. In \leanid{OmegaOpen}, \leanid{Operator.return_formula}
identifies the resulting map near each center. For all sufficiently
long blocks we can use a common tube, with zero translations.

\smallskip\noindent\emph{Reading the estimates.}
Restriction to $J$ depends on the domain. In \leanid{OmegaTrace},
\leanid{Scales.intertwines} puts the restriction for the next domain
on the output side of the derivative. We prove the dichotomy on
the full fiber in \leanid{OmegaHyperbolic} before restricting to
any individual limit set, which may have no periodic points.
See \leanid{Realization.extension} for the operator on an open
neighborhood and \leanid{Realization.bounds} for the exponential
estimates.

The slope calculation in \leanid{OmegaGrowth} retains the product of
the periods. The isometries in \leanid{OmegaIsometry} let us measure
the derivative of the actual iterate in the original domains without
loss in \leanid{OnLimit.physical_rate}. For the entire set
$\Omega_{\ell,B}$ see
\currentsource{mapping/Universality/OmegaGlobalAnalytic.lean}{\leanid{GlobalAnalytic}}.
Here \leanid{GlobalShift.period_eq} reads the product from the word.
In \currentsource{mapping/Universality/OmegaGlobalRate.lean}{\leanid{OmegaGlobalRate}},
\leanid{GlobalAnalytic.physical_rate} gives one coefficient on the
union and \leanid{Realization.global_periodic} applies
\leanid{OnLimit.eigenvalue} to give Corollary~\ref{om:multiplier}.

The \currentsource{mapping/CheckOmegaDependencies.lean}{dependency check}
traces \leanid{theoremK_global} and its conditional version
\leanid{theoremK_global_of_properties} through the power map, tower
uniqueness and the argument at a fold. It checks that the proof of
the preceding map is independent of coding and tower preparation.

\section{The guide}
The guide \cite{LeanGuide} has thirteen chapters. It explains what the
imported libraries supply, among them the Riemann mapping theorem and
the complex bounds, how the sign of the inverse branches is carried
through the induction in the code, and how the hypotheses of the
intermediate theorems are discharged one after another. It refers to
the results of this book by their numbers here.


\chapter{Research history}\label{app:history}
\index[subject]{research history}%
\begingroup
\citeauthors{PerezQ}{\ia{Perez, R. A.@P\'erez, R. A.}}
\citeauthors{PerezNest}{\ia{Perez, R. A.@P\'erez, R. A.}}
\citeauthors{LuzzattoWang}{\ia{Luzzatto, S.}\ia{Wang, L.}}
\citeauthors{PrzytyckiRohde}{\ia{Przytycki, F.}\ia{Rohde, S.}}
\citeauthors{ArmitageGardiner}{\ia{Armitage, D. H.}\ia{Gardiner, S. J.}}
\citeauthors{Blackwell}{\ia{Blackwell, D.}}
\citeauthors{CGK}{\ia{Chone, P.@Chon\'e, P.}\ia{Gozlan, N.}\ia{Kramarz, F.}}
\citeauthors{TsMeasures}{\ia{Tsujii, M.}}
\citeauthors{Epstein}{\ia{Epstein, A. L.}\ia{Poonen, B.}}
\citeauthors{Siqueira}{\ia{Siqueira, C.}}
\citeauthors{LLW}{\ia{Li, Ziyu}\ia{Lu, M.}\ia{Wang, T.}}
\citeauthors{BJMO}{\ia{Bach, F.}\ia{Jenatton, R.}\ia{Mairal, J.}\ia{Obozinski, G.}}
\citeauthors{Schep}{\ia{Schep, A. R.}}
\citeauthors{AX}{\ia{Adams, D. R.}\ia{Xiao, J.}}
\citeauthors{GardinerQD}{\ia{Gardiner, F. P.}}
\citeauthors{RoydenT}{\ia{Royden, H. L.}}
\citeauthors{EKKmotions}{\ia{Earle, C. J.}\ia{Kra, I.}\ia{Krushkal, S. L.}}

\setlength{\parindent}{0pt}
\newcommand{\jump}[2]{\hyperref[history:#1]{#2}}
\bookmarksetup{depth=2}
\newcommand{\historygroup}[2]{%
  \def\historyheading{#1\quad #2}%
  \def\historybookmark{\pdfbookmark[1]{#1. #2}{history.group.#1}}}
\newcommand{\historypage}[3]{\clearpage
  \historybookmark\let\historybookmark\relax
  \phantomsection\label{history:#1}\pdfbookmark[2]{#2}{history.#1}%
  \picturetitle{\hyperref[app:history]{\historyheading}\hfill #3}
  {\color{ink}\fontsize{22}{25}\selectfont\bfseries\raggedright #2\par}\nobreak}
\newcommand{\sub}[1]{\par\addvspace{10pt}{\sffamily\bfseries\large\color{sea}\raggedright #1\par}\nobreak}
\newcommand{\note}[2]{\par\vfill\begingroup\setlength{\fboxsep}{10pt}\noindent
  \colorbox{haze}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\small
  {\sffamily\bfseries\color{sea}#1}\enspace #2}}\par\endgroup}
\newcommand{\dat}[1]{{\sffamily\bfseries\small\color{copper}#1}\enspace}
\newcommand{\src}[1]{{\sffamily\bfseries\color{sea}#1}}
\newcommand{\event}[5]{\noindent
  \begin{minipage}[t]{25mm}\raggedright\sffamily\small
    \textbf{\color{copper}#2}\\[-1pt]\footnotesize\color{slate}#3\end{minipage}%
  \makebox[6mm]{\textcolor{sea}{\textbullet}}%
  \begin{minipage}[t]{\dimexpr\linewidth-31mm\relax}\raggedright\small
    \textbf{\jump{#1}{#4}}\enspace #5\end{minipage}\par}

\linespread{1.095}\selectfont
\setlength{\parskip}{6pt}
\setlength{\marginparwidth}{29mm}
\phantomsection\label{history:account}
\newcommand{\historylink}[2]{\jump{#1}{#2}\nobreak\hfill\pageref{history:#1}\par\smallskip}
\noindent\marginpar{\sffamily\footnotesize\raggedright\color{slate}%
  \src{By subject}\par\medskip
  \historylink{beginnings}{1\enspace Regularity}
  \historylink{origins}{2\enspace Area}
  \historylink{kernels}{3\enspace Kernels}
  \historylink{december}{4\enspace The norm}
  \historylink{spectral}{5\enspace Entropy}
  \historylink{horizontal}{6\enspace Expansion}
  \historylink{properties}{7\enspace Applications}
  \historylink{readings}{8\enspace Sources}
  \bigskip\src{By date}\par\medskip
  \historylink{timeline}{May--Nov.}
  \historylink{winter}{Dec.--Jan.}
  \bigskip\src{Key passages}\par\smallskip
  \jump{liftincrements}{Subtracting two lifts}\par\medskip
  \jump{december}{The numerical test}\par\medskip
  \jump{matrixchoice}{The additional term}\par\medskip
  \jump{densitycone}{The cone and the infimum}\par\medskip
  \jump{energy}{Area and energy}\par\medskip
  \jump{firstcontraction}{Horizontal contraction}\par\medskip
  \jump{slopes}{The two transfer operators}\par\medskip
  \jump{towerproof}{Hyperbolicity of towers}\par}%
AI agents drafted this appendix under my direction. Drawing on their records and my own recollections, I have taken great care to reconstruct as faithfully as possible the train of thought in my conversations with ChatGPT and Claude. Sometimes the record shows exactly what a model proposed, yet how it arrived at the idea remains a mystery to me. The discussion can be difficult to follow at times, but I hope these pages show how the ideas in this book took shape over several months.

A recurring theme in these conversations is how gradually we came to see the connections among three infinitesimal arguments. In studying \jump{origins}{Tsujii's proof of monotonicity of entropy} for the quadratic family~\cite{Ts}, we considered tests supported on a periodic critical orbit. In the \jump{liftincrements}{infinitesimal pullback argument} we followed \jump{successivelosses}{one second difference through successive iterates}. To prove that the \jump{firstcontraction}{derivative of renormalization contracts horizontal vectors}, we examined \jump{scaleloss}{one quadratic differential at many scales}.

\sub{From the centered pullback to a change of norm}
In September we recognized the centering of our pullback in Tsujii's transfer operator. At even orders the dual action is the pushforward of quadratic differentials by a polynomial. In logarithmic coordinates the area estimate reduces to a \jump{dirichlet}{sum along each vertical line}.

The numerical evidence seemed to support the area inequality above order two. We found a \jump{allpoles}{kernel for fixed poles}, but the required order grew with their number. In December we learned that at every non-even order some tests gain area. A \jump{december}{calculation with 512 poles} shows how easily we could miss the increase.

We changed the norm by letting an auxiliary density travel with the differential. Only afterwards did we recognize the \jump{energy}{analogy with the classical proof for area}.

\sub{From the critical orbit to an expanding direction}
A second transfer operator appeared in the derivative of renormalization. To extend the argument of Jiang, Morita and Sullivan\ia{Jiang, Y.}\ia{Morita, T.}\ia{Sullivan, D. P.} beyond quadratic period doubling, we used our \jump{entropy}{entropy estimates} to obtain the sign needed for \jump{slopes}{expansion}.

We \jump{beginnings}{began} with the proposal in our survey~\cite[Section~10]{Deformation} to study renormalization at real critical orders through the twisted cohomological equation. The \jump{timeline}{chronology} shows how the investigations overlapped.

\note{Sources and contributions}{The models drafted the text and carried out the Lean formalization. I revised the arguments and exposition throughout. The \jump{roles}{account of the collaboration} draws on the earlier register, Claude's review of 42 conversations and a review of 197 local Codex conversations. The counts overlap.}

\historygroup{1}{Regularity of infinitesimal conjugacies}

\historypage{beginnings}{The question suggested by tent maps}{25 May 2026}
On 25 May we discussed four earlier papers with Codex in connection with a question about tent maps. The question had come up in an exchange with ChatGPT. A summary of that exchange and the first reply from Codex both date from that day.

\sub{The four papers we discussed in May}
\dat{Expanding circle maps} In our paper with A.~de Lima, \emph{Central Limit Theorem for generalized Weierstrass functions}~\cite{deLimaSmania}, the twisted equation had already led us to Zygmund regularity. We wanted to understand the effect of a turning point.

\dat{Birkhoff sums} We also discussed our two papers with C.~Grotta-Ragazzo. In \emph{Birkhoff sums as distributions I. Regularity}~\cite{BirkhoffI} we related the regularity of primitives of Birkhoff sums to the dynamics. Already there we met difficulties caused by a partition into branches.

\dat{Deformations} In \emph{Birkhoff sums as distributions II. Applications to deformations of dynamical systems}~\cite{BirkhoffII} we used the regularity of infinitesimal conjugacies to study the smooth structure of topological classes.

\dat{Renormalization} In the last section of our survey \emph{Deformation theory of one-dimensional systems}~\cite[Section~10]{Deformation} we had explained the difficulty with non-even orders and related the derivative of renormalization to the cohomological equation. We had already asked what one could prove for infinitely renormalizable maps with nonflat critical points.

\sub{The question about tent maps}
We sought a Zygmund estimate for a tent map with periodic critical point. In the discussion we separated what happens before a stopping time from the estimate after it. We asked Codex to write out the proof. The first draft was already typeset that evening. The summary leaves open who suggested each step.

\note{How the questions met}{In October we returned to regularity in the study of \jump{horizontal}{horizontal directions}. In December we sought a direction in which \jump{coneorigin}{renormalization expands}.}

\historypage{regularity}{Uniform estimates for the twisted equation}{May to 16 September 2026}
The original question was how regular a motion of the points of an interval can be. If a family stays in a topological class, differentiating the conjugacy gives the twisted cohomological equation. With \(f\) the map, \(v\) its variation and \(\alpha\) the infinitesimal motion, the equation away from the critical point is
\[
             v(x)=\alpha(f(x))-f'(x)\alpha(x).
\]
We wanted to know when a continuous solution has Zygmund regularity.

\sub{An estimate independent of the period}
\dat{18--21 July} We asked for real estimates for periodic critical points of arbitrary real order. On 21 July we discussed the period-doubling argument in the general note. Codex identified a field that would never decay. On the positive half-line, composing \(x\log x\) with \(x^\ell\) multiplies the logarithm by the critical order \(\ell\). Division by the derivative of the power returns \(x\log x\). Repetition alone cannot make the terminal field small.

\dat{15 August} For nearby tent maps we wanted the same constant even as the critical itinerary changed. Shadowing a periodic orbit for a long time did not by itself explain a loss of cancellation. Both sides of the turning point have the same image.

\dat{6 September} We proposed averaging successive affine pullbacks. At a fixed point a defect can vanish while its derivative survives in every summand. We turned to sums of \jump{liftincrements}{transported differences} stopped just before first entry.

\sub{Zygmund and log-Lipschitz regularity}
For horizontal perturbations, the notes of 8 and 16 September give log-Lipschitz estimates under Collet--Eckmann growth, topological slow recurrence and further hypotheses on the map and perturbation. On the 16th we asked Claude about weakening growth. The recurrence hypothesis in use already implied Collet--Eckmann growth.

\dat{12--13 September} A tent map with combinatorics studied by R.~A.~Pérez~\cite{PerezQ,PerezNest} gave a continuous solution outside the Zygmund class. The two halves of a Haar test nearly cancelled until their images reached different scales. One extra block of the critical orbit remained. On the afternoon of the 12th we read the calculation backwards. Zygmund regularity would bound the sums over the selected blocks even as their lengths grew. We returned to this necessary condition on the 13th.

\note{Earlier work}{For horizontal perturbations we drew on our work with Baladi~\cite[Theorem~2.4]{BaladiSmania}. For recurrence we consulted Luzzatto and Wang~\cite{LuzzattoWang}. In our work with Grotta-Ragazzo\ia{Grotta-Ragazzo, C.} we had related Birkhoff sums to regularity. The early results on Collet--Eckmann and tent maps explain how the questions arose. They are separate from the theorems of this book.}

\historypage{liftincrements}{Subtracting two successive lifts}{6 to 16 September 2026}\index[subject]{infinitesimal pullback argument!differences of successive lifts}\index[subject]{twisted cohomological equation!homogeneous pullback}
\dat{6 September} I asked for a norm controlling all iterates of the infinitesimal pullback. Codex separated the homogeneous operator from the term containing the perturbation. Later that morning I suggested following the zeros of the difference between a reference field and its first lift through the branches of a return.

\sub{The perturbation cancels}
Let \(f\) have its only critical point at zero. Start with a continuous field \(\alpha_0\) vanishing at zero and satisfying \(\alpha_0\circ f-f'\alpha_0=v\) on the closed critical orbit \(E_f=\overline{\{f^j(0):j\ge0\}}\). Write \(\alpha_n\) for the field after \(n\) lifts. For \(x\ne0\) the affine lift and the homogeneous pullback of a field \(u\) are given by
\[
 \alpha_{n+1}(x)=\frac{\alpha_n(f(x))-v(x)}{f'(x)},\qquad
 (L_fu)(x)=\frac{u(f(x))}{f'(x)} .
\]
We assign both fields the value zero at the critical point. Forward invariance and the equation on \(E_f\) give \(\alpha_n=\alpha_0\) there for every \(n\). Thus the first difference \(w=\alpha_1-\alpha_0\) vanishes on the postcritical set. Subtraction cancels \(v\) at every subsequent step,
\[
 \alpha_{n+1}-\alpha_n=L_f^n w,\qquad
 \alpha_n=\alpha_0+\sum_{j=0}^{n-1}L_f^j w .
\]
Each new pullback carries the zeros back one more generation.

\sub{The log-Lipschitz estimate}
\dat{8 September} At 16:54 I suggested using the estimate for transport of a field vanishing at both endpoints to construct the solution itself. The zeros of the successive differences would become dense. On each branch the terminal field now depended on the image interval. Its two endpoint zeros pulled back to the endpoints of the branch. The mesh decreased exponentially, while the Lipschitz constants of the differences grew at most subexponentially. Together these estimates gave exponential convergence in the uniform norm.

For Collet--Eckmann maps with topological slow recurrence, a separate estimate on deep returns bounded the Lipschitz constant of the depth-\(n\) approximation by \(O(n)\). Choosing \(n\) proportional to \(\log(1/h)\) for a small distance \(h\) gave the modulus \(O(h\log(1/h))\). The note of 8 September treated quadratic maps. On the 16th we extended the argument to nonflat critical points under the additional hypotheses of the second note.

\note{The later connection with centering}{The quadratic calculation of 7 September already used the difference \(u\circ f-u(f(0))\). For \(f(x)=|x|^\ell+c\), every \(L_f^j w\) vanishes at \(c\). Thus \(L_f\) agrees on these fields with \jump{origins}{the centered pullback} \(P_{\ell,c}\). We later used the same cancellation in Corollary~\ref{d:th:pure}. When \(v=U\circ f\), the equation at zero gives \(\alpha_n(c)=U(c)\), so the entire affine step becomes \(\alpha_{n+1}=P_{\ell,c}(\alpha_n-U)\).}

\historygroup{2}{The area conjecture}

\historypage{origins}{From infinitesimal conjugacies to tests}{16 September 2026}
We wanted bounds on infinitesimal motions independent of the period. On 16 September Codex consulted Avila, Lyubich and de Melo~\cite{ALdM}. We then discussed Theorem~3 of Tsujii~\cite{Ts}. The transfer operator plays a central role in his proof for the quadratic family. At a periodic critical point a spectral estimate gives positive transversality. In the cancellation at the critical value we recognized the centering in our pullback.

\sub{The signed transfer on Dirac masses}
For \(f_c(x)=|x|^\ell+c\), \(\ell>1\), write \(P_{\ell,c}\) for the centered pullback of vector fields in~\eqref{d:Pdef}. Its transpose acts on a finite test \(\Theta=\sum_j\beta_j\delta_{x_j}\) of real Dirac masses by~\eqref{intro:atom},\index[subject]{centered pullback!transpose on Dirac masses}
\[
 \Theta\circ P_{\ell,c}=\sum_{x_j\ne0}
 \frac{\beta_j}{f_c'(x_j)}\bigl(\delta_{f_c(x_j)}-\delta_c\bigr).
\]
The factor \(1/f_c'(x_j)\) changes sign between the two branches. Subtracting the value of the field at \(c\) gives the term in \(\delta_c\). A mass at the critical point contributes zero.

\sub{The same operator on quadratic differentials}
The test annihilates affine fields, so \(\sum_j\beta_j=\sum_j\beta_jx_j=0\). Its Cauchy transform \(q_\Theta(z)=\sum_j\beta_j/(z-x_j)\) is the coefficient of the integrable quadratic differential \(q_\Theta(z)\,dz^2\). For even \(\ell\) the polynomial \(F(z)=z^\ell+c\) extends \(f_c\). The signed transfer is exactly the pushforward of this differential,\index[subject]{transfer operator!quadratic differentials}
\[
 q_{\Theta\circ P_{\ell,c}}(w)
   =\sum_{F(z)=w}\frac{q_\Theta(z)}{F'(z)^2},\qquad w\in\HH.
\]
Indeed, for a single real pole \(x\), partial fractions give
\[
 \sum_{F(z)=w}\frac{1}{F'(z)^2(z-x)}
   =\frac{x}{\ell(w-c)(w-F(x))}.
\]
For \(x\ne0\) the residues at \(F(x)\) and \(c\) are \(1/f_c'(x)\) and \(-1/f_c'(x)\). For \(x=0\) the sum vanishes.

Taking absolute values replaces the complex square by \(|F'(z)|^2\) in the upper bound. Integration over the plane and change of variables give nonexpansion in \(L^1\). By real symmetry both areas are twice their upper half-plane values.

The formula on Dirac masses still made sense at every real order. Only at even orders could we identify the induced action on quadratic differentials with the classical transfer operator of the polynomial extension. So the area estimate was the issue.

\note{18 September \quad Tent maps}{In Tsujii's tent-map argument~\cite[Section~4]{Ts} the step functions are primitives of point masses. Contraction in \(L^1\) for these primitives left the Besov estimate open.}

\historypage{example}{The first numerical tests}{16 to 22 September 2026}\index[subject]{area!first counterexample}
\dat{16 September} We asked for a numerical test. For poles at \(\pm1,\pm1/2\), Codex reported an output-to-input area ratio near \(1.10607\) at order \(3/2\). The same test gave \(0.92099\) at \(5/2\). We narrowed the conjecture to orders above two. The December example at \(5/2\) would require another test.

\sub{One conjecture in several forms}
\dat{17 September} Codex developed an infinitesimal formulation for the reduced operator. After reduction to one half-line, one can compose changes of exponent. A sign for the first variation could therefore replace a comparison of distant exponents. This reformulation concerned the whole family of inequalities.

We also asked about an equivalent norm. Codex suggested writing an odd field as \(x\) times a function of \(\log|x|\). A centered power dilates the argument and divides the profile by the order. Translation changes the center. Comparing successive profiles already presented a difficulty. The search for an equivalent norm continued alongside the area problem.

\sub{The numerical evidence}
\dat{19--22 September} Above order two the numerical tests appeared to support nonexpansion in the ordinary \(L^1\) norm. This guided much of our work over the following weeks. We tried to isolate the positive operator behind the even-order proof and to extend it to a nonintegral number of layers.

The \jump{dirichlet}{Dirichlet problem on two strips} made the difficulty particularly concrete. We could prescribe the same boundary data at any two heights. Our formula for comparing the gradients used every layer exactly once, and it required a whole number of layers.

\note{The limits of the experiments}{A ratio close to one could hide an increase too small to resolve. The \jump{december}{calculation of 14 December} illustrates the loss of precision. The proof of Theorem~\ref{gap:parity} shows that the area comparison for all tests holds precisely at even orders.}

\historypage{dirichlet}{The same boundary data on two strips}{19 to 21 September 2026}\index[subject]{Dirichlet problem!comparison of strip heights}\index[subject]{strip!harmonic extensions}
On 21 September we asked Codex to compare the polynomial proof with its logarithmic form, where the calculation takes place on a single vertical line.

\sub{From area to the integral of a gradient}
Let \(L=\ell/2\) with \(\ell\ge2\). For each \(H\in\{1,L\}\), let \(u_H\) be the bounded harmonic function on \(S_H=\mathbb R\times(0,H)\) with the same data \(g\) on the lower edge and zero on the upper edge.

For a finite real test, take \(u_H\) to be the imaginary part of a primitive of \(\Phi_{2H}\) in Proposition~\ref{p:period}, normalized to vanish on the upper edge. The lower trace is a step function vanishing at both ends. Its jump at each pole is \(-\pi\) times the residue, independent of \(H\). In horizontal and vertical coordinates \(t,y\),
\[
 (u_H)_y+\ii(u_H)_t=\Phi_{2H},\qquad
 |\nabla u_H|=|\Phi_{2H}|.
\]
\par\begingroup
\definecolor{grad0}{HTML}{F4F9FA}
\definecolor{grad1}{HTML}{DCEFED}
\definecolor{grad2}{HTML}{BEE5DF}
\definecolor{grad3}{HTML}{9BD9CC}
\definecolor{grad4}{HTML}{6FC6B8}
\definecolor{grad5}{HTML}{43B2A7}
\definecolor{grad6}{HTML}{1B9994}
\definecolor{grad7}{HTML}{08807F}
\definecolor{grad8}{HTML}{056166}
\definecolor{grad9}{HTML}{104355}
\definecolor{grad10}{HTML}{11273E}
\centering
\begin{tikzpicture}[x=32pt,y=32pt,font=\footnotesize,
    every node/.append style={inner sep=1pt}]
  \newcommand{\stripcontour}[2]{%
    \fill[grad#1] #2 -- cycle;
    \fill[grad#1,xscale=-1] #2 -- cycle;
  }
  \node[anchor=west] at (-3,1.94) {\(\lvert\nabla u_H\rvert\)};
  \foreach \j in {0,...,10}
    \fill[grad\j] ({-1.64+.42*\j},1.86) rectangle ++(.421,.23);
  \foreach \j/\v in {0/0,2/0.1,4/0.3,6/0.5,8/1,10/{\ge 2}}
    \node[below,slate,font=\scriptsize] at ({-1.64+.42*\j},1.84) {\(\v\)};
  \foreach \heightstrip/\offset in {1/0,2/7.05}{
    \begin{scope}[shift={(\offset,0)}]
      \fill[grad0] (-3,0) rectangle (3,\heightstrip);
      \ifnum\heightstrip=1
        \stripcontour{1}{(-.02,0)--(-.02,1)--(1.9366,1)
          .. controls (1.9356,.6665) and (1.9696,.3336) .. (1.9686,0)}
        \stripcontour{2}{(-.02,0)--(-.02,1)--(1.6987,1)
          .. controls (1.6967,.6659) and (1.7648,.3344) .. (1.7628,0)}
        \stripcontour{3}{(-.02,0)--(-.02,1)--(1.4403,1)
          .. controls (1.4363,.6634) and (1.5739,.3373) .. (1.5699,0)}
        \stripcontour{4}{(-.02,0)--(-.02,1)--(1.2685,1)
          .. controls (1.2624,.6589) and (1.4725,.3422) .. (1.4664,0)}
        \stripcontour{5}{(-.02,0)--(-.02,1)--(1.1274,1)
          .. controls (1.119,.652) and (1.4069,.3496) .. (1.3985,0)}
        \stripcontour{6}{(-.02,0)--(-.02,1)--(.9976,1)
          .. controls (.9867,.6425) and (1.3603,.36) .. (1.3494,0)}
        \stripcontour{7}{(-.02,0)--(-.02,1)--(.6405,1)
          .. controls (.6361,.8103) and (.7869,.6419) .. (.955,.5032)
          .. controls (1.1231,.3649) and (1.2738,.1966) .. (1.2695,0)}
        \stripcontour{8}{(-.012,0)--(-.012,.4862)--(0,.4862)
          .. controls (-0.0084,.4837) and (.2842,.4952) .. (.6102,.452)
          .. controls (.7702,.4293) and (.9291,.3856) .. (1.0418,.3066)
          .. controls (1.1553,.229) and (1.2211,.1159) .. (1.2205,0)}
        \stripcontour{9}{(.6479,0)
          .. controls (.6443,.1239) and (.7677,.2351) .. (.9052,.2323)
          .. controls (1.0427,.236) and (1.1661,.1251) .. (1.1625,0)}
        \stripcontour{10}{(.7788,0)
          .. controls (.7764,.089) and (.8603,.1689) .. (.9539,.1667)
          .. controls (1.0475,.1691) and (1.1314,.0892) .. (1.129,0)}
      \else
        \stripcontour{1}{(-.02,0)--(-.02,2)--(2.3639,2)
          .. controls (2.3596,1.3393) and (2.5077,.6752) .. (2.5034,0)}
        \stripcontour{2}{(-.02,0)--(-.02,2)--(1.8379,2)
          .. controls (1.8291,1.3438) and (2.13,.687) .. (2.1212,0)}
        \stripcontour{3}{(-.02,0)--(-.02,2)--(1.1748,2)
          .. controls (1.1706,1.6787) and (1.3164,1.3577) .. (1.479,1.0306)
          .. controls (1.6416,.7051) and (1.7875,.3586) .. (1.7833,0)}
        \stripcontour{4}{(-.02,0)--(-.02,2)--(.5013,2)
          .. controls (.4936,1.7336) and (.7602,1.4242) .. (1.0574,1.0914)
          .. controls (1.3545,.7671) and (1.6212,.4023) .. (1.6135,0)}
        \stripcontour{5}{(-.012,0)--(-.012,1.2395)--(0,1.2395)
          .. controls (-0.0008,1.2382) and (.0805,1.2451) .. (.2208,1.2128)
          .. controls (.36,1.1815) and (.5562,1.0987) .. (.7538,.9848)
          .. controls (.9514,.8712) and (1.1477,.7322) .. (1.2868,.5649)
          .. controls (1.4272,.3984) and (1.5084,.2006) .. (1.5076,0)}
        \stripcontour{6}{(-.012,0)--(-.012,.8667)--(0,.8667)
          .. controls (-0.0099,.8633) and (.3339,.8834) .. (.7171,.7694)
          .. controls (.9051,.7125) and (1.0918,.6176) .. (1.2242,.4825)
          .. controls (1.3577,.3486) and (1.435,.1754) .. (1.4343,0)}
        \stripcontour{7}{(-.012,0)--(-.012,.1427)--(0,.1427)
          .. controls (-0.0007,.1404) and (.0705,.1396) .. (.1934,.2301)
          .. controls (.3153,.3153) and (.4872,.4243) .. (.6604,.4527)
          .. controls (.8335,.4854) and (1.0054,.4495) .. (1.1273,.3614)
          .. controls (1.2502,.2744) and (1.3214,.1379) .. (1.3207,0)}
        \stripcontour{8}{(.5242,0)
          .. controls (.5191,.1688) and (.6943,.3323) .. (.8896,.3332)
          .. controls (1.0848,.3428) and (1.26,.1817) .. (1.255,0)}
        \stripcontour{9}{(.7342,0)
          .. controls (.7311,.1147) and (.8383,.2186) .. (.9578,.2163)
          .. controls (1.0773,.22) and (1.1845,.1161) .. (1.1814,0)}
        \stripcontour{10}{(.8135,0)
          .. controls (.8113,.0857) and (.8898,.1629) .. (.9772,.1609)
          .. controls (1.0647,.1633) and (1.1432,.0861) .. (1.1409,0)}
      \fi
      \ifnum\heightstrip=2
        \draw[white,line width=.9pt,dash pattern=on 3pt off 2pt] (-3,1)--(3,1);
        \draw[slate,line width=.4pt,dash pattern=on 3pt off 2pt] (-3,1)--(3,1);
      \fi
      \draw[axisline] (-3,\heightstrip)--(3,\heightstrip)
        node[midway,above=1pt] {\(u_{\heightstrip}=0\)};
      \node[above right=1pt,sea] at (-3,\heightstrip) {\(S_{\heightstrip}\)};
      \draw[axisline,->] (-3,0)--(3.14,0) node[right] {\(t\)};
      \draw[axisline] (-3.10,0)--(-3.10,\heightstrip);
      \foreach \j in {0,...,\heightstrip}
        \draw[axisline] (-3.1,\j)--(-3.18,\j) node[left,slate] {\(\j\)};
      \draw[copper,line width=1.8pt] (-1,0)--(1,0);
      \foreach \j in {-1,1}
        \fill[copper] (\j,0) circle[radius=1.65pt]
          node[below=3pt] {\(\j\)};
      \node[below=3pt,copper] at (0,0) {\(g=1\)};
      \foreach \j in {-2,2}
        \node[below=3pt,slate] at (\j,0) {\(g=0\)};
    \end{scope}
  }
\end{tikzpicture}\par
{\footnotesize The density grows without bound at both jumps of \(g\). The dashed line marks the fold at \(y=1\).\par}
\endgroup

For a test differential \(\stripQ\) with symmetric part \(\stripQ^{\rm s}\), we have \(\Phi_\ell=2\stripQ^{\rm s}\) and \(\Phi_2=\T_\ell\stripQ\). The two halves of \(\stripQ^{\rm s}\) have equal area. Thus the proposed comparison was
\[
 \|\T_\ell\stripQ\|_{L^1(S_1)}
 =\int_{S_1}|\nabla u_1|\,dA
 \ \le\ \int_{S_L}|\nabla u_L|\,dA
 =\|\stripQ^{\rm s}\|_{L^1(S_\ell)}.
\]
This is equivalent to nonexpansion on all tests since symmetrization preserves the transfer, cannot increase area and fixes symmetric tests.

\sub{The vertical average at even orders}
When \(L=n\) is an integer, fold the \(n\) unit layers onto \(S_1\), reversing every other layer.
\[
 u_1(t,y)=\sum_{j=0}^{n-1}(-1)^j u_n(t,j+\iota_j(y)),\qquad
 \iota_j(y)=
 \begin{cases}y&j\text{ even},\\1-y&j\text{ odd}.\end{cases}
\]
The interior traces cancel in pairs, leaving \(g\) below and zero above. Uniqueness gives the identity. Only the horizontal derivative retains the alternating sign. Thus \(\nabla u_1/n\) averages the reflected gradients on one vertical line. Integrating the triangle inequality gives the comparison.

\note{The remaining layer}{We asked for a drawing with five layers. Minutes later we suggested cutting the strip into other shapes for nonintegral \(L\). The numerical evidence above order two encouraged us to look for a more general folding rule.}

\historypage{striptests}{The proposed inequality for the gradient}{17 to 26 September 2026}
On 17 September we asked Claude for a direct proof of contraction in \(L^1\). The integral over one horizontal slice could increase. Claude tested two hundred configurations. The question concerned the integral over the entire strip.

\sub{The direction of the comparison}
\dat{22 September} At our request Claude wrote down \emph{Conjecture~1}.\index[subject]{strip!comparison of heights} In its holomorphic form it concerned a Fourier multiplier on functions real on the middle line. In the \jump{dirichlet}{Dirichlet formulation} we fixed \(g\) and varied the height \(H\). We measured the full integral
\[
 E_g(H)=\int_{S_H}|\nabla u_H|\,dA.
\]
We conjectured that \(E_g(H)\) was \emph{nondecreasing} in \(H\). The transfer goes from the taller strip to the shorter one. For \(0<a<b\), rescaling both coordinates by \(a\) gives
\[
 E_g(a)\le E_g(b)\quad\Longleftrightarrow\quad
 E_{g(a\,\cdot)}(1)\le E_{g(a\,\cdot)}(b/a).
\]

At order four, \(u_1(t,y)=u_2(t,y)-u_2(t,2-y)\). The two layers contribute their full integrals. There is no division by the height in \(E_g\). The folding proof gave \(E_g(H)\le E_g(nH)\) for every positive integer \(n\). It left the intermediate heights open.

\sub{Two uses of complex geometry}
\dat{23 September} Claude expressed the \jump{cotangent}{dual comparison} in terms of the Kobayashi metric on configurations of points. Here the direction of monotonicity was reversed.

\dat{25 September} Claude wrote out the folding argument and tried an addition rule for heights. The general comparison remained open.

\dat{26 September} We proposed allowing the height \(L\) to be complex. Claude obtained log-subharmonicity of the norm along the resulting curve in Teichm\"uller space. On a fixed strip Codex wrote the real derivative of a regularized energy as a nonnegative Laplacian contribution minus an angular term. That difference still had no definite sign.

\note{The missing sign}{Subharmonicity compares a value with an average on a circle. Our two heights lie on the real axis. Even a harmonic function can increase along one direction and decrease along another.}

\historypage{dualtrace}{Traces of vector fields at the poles}{17 September 2026}
The \jump{example}{first numerical tests} had left open the comparison above order two. After passing to a half-line, Codex had asked for the sign of a first variation. We put the sign question to Claude as well. One exchange records the point at which the two approaches separated.

\sub{The pairing at the poles}
We asked Claude to explain the identity that had come up in the calculation. Write \(q\) for the rational differential in the pairing, \(\xi\) for the normalized vector field and \(dA\) for planar area. With the real traces and normalization used in that discussion, the formula reads
\[
 \operatorname{Re}\int_{\mathbb C}q\,\bar\partial\xi\,dA
     =\pi\sum_j \frac{c_j}{t_j}\,\xi(-t_j).
\]
Here \(j\) runs over the marked poles, \(-t_j\) is the position of the \(j\)th pole and \(c_j/t_j\) its weight in the sum.

Integration by parts leaves contributions at the poles. Two normalized fields taking the same values there give the same answer. The problem was to describe the possible traces on the marked set under a prescribed bound on the antiholomorphic derivative.

\sub{A different form of the conjecture}
We asked Claude to write out the argument. The resulting thirteen-page note expresses the area norm as a maximum over normalized quasiconformal fields. In Theorem 4.4 the inequality for all tests at a fixed exponent becomes an inclusion of convex sets of traces. By Hahn--Banach, a missing trace would give a separating functional and hence a test violating the bound.

On the cylinder the question becomes one of monotonicity of an infinitesimal Teichmüller norm as the height changes. Claude recovered the integral covering case and computed the jump term for nonintegral ratios. Proving the required inclusion in general was still the problem.

\sub{A numerical claim withdrawn}
An earlier computation had suggested a failure of convexity in the exponent. Claude traced it to loss of accuracy when the logarithms of the pole locations were far apart and withdrew the claim. The same difficulty affected the widest configurations in the numerical search. Withdrawal left the convexity question open.

\note{Evidence for the attribution}{The exchange records our request, Claude's preparation of the argument and the computational check, and the compilation of the note. We saved both texts that day. Codex was working in parallel on the reduced operator.}

\historypage{cotangent}{Cotangent vectors on punctured spheres}{17 to 25 September 2026}\index[subject]{Teichmuller space@Teichm\"uller space!punctured spheres}\index[subject]{quadratic differential!cotangent vector}
The \jump{dualtrace}{trace formulation of 17 September} led to a geometric interpretation of the same comparison. The poles specify a marked surface. The residues specify a cotangent vector at the corresponding point of Teichm\"uller space.

\sub{The marked surface}
Fix \(n\ge2\) distinct real positions \(t_1<\cdots<t_n\) in the logarithmic coordinate \(z\). Reflection doubles the height \(H\) of the Dirichlet strip. Remove the marked points from the resulting cylinder
\[
 C_{2H}=\mathbb C/(2\ii H\mathbb Z).
\]
In the coordinate \(w=\exp(\pi(z-t_1)/H)\) we obtain the sphere punctured at
\[
 0,\quad\infty,\quad w_j=\exp(\pi(t_j-t_1)/H),\quad 1\le j\le n .
\]
The first two punctures are the ends of the cylinder. Since \(w_1=1\), three punctures stay fixed. Varying \(H\) moves the others. Without the marked points all these cylinders would be conformally equivalent.

\sub{The two norms}
An integrable holomorphic quadratic differential on this surface represents a cotangent vector~\cite{GardinerQD}. It has at most simple poles at the punctures. In the coordinate \(z\) its coefficient is determined by its residues \(r_j\) at the \(t_j\), with \(\sum_j r_j=0\). For real residues it is the function \(\Phi_{2H}\) of the \jump{dirichlet}{strip calculation}. Its cotangent norm, the integral over a full period, is \(2E_g(H)\).

A tangent vector is given by the velocities \(v_j\) of the marked points in the cylinder coordinate, modulo a common translation. The absolute value of the pairing is \(\pi|\sum_j r_jv_j|\), independent of \(H\). The original problem uses real residues and real velocities. As \(H\) increases, the conjecture says equivalently that the cotangent norm at fixed residues is nondecreasing or that the tangent norm at fixed velocities is nonincreasing.

\dat{23 September} Claude identified this tangent norm with the infinitesimal Kobayashi metric\index[subject]{Kobayashi metric} on configurations of distinct points modulo the period, using the equality of the Teichm\"uller and Kobayashi metrics~\cite{RoydenT,EKKmotions}.

\note{25 September \quad From the geometry to a kernel}{We asked how a common kernel would act on these tangent spaces. In the flat coordinate \(z\), Codex showed that its adjoint would average Beltrami coefficients. Such a positive realization required more than the conjectured inequality between norms.}

\historygroup{3}{The search for a kernel}

\historypage{kernels}{One kernel for all the residues}{19 September to 6 October 2026}
On the cylinders the \jump{dirichlet}{vertical fold} has a simple description. At even orders one reduces the vertical coordinate modulo the shorter period. One map transports the complex measures of all tests. We sought a substitute at other orders.

\sub{A probability distribution of images}
\dat{19--24 September} We first tried translation-invariant averages. On 24 September, in discussing Blackwell's comparison of experiments~\cite{Blackwell}, we allowed a Markov kernel to assign each point a distribution of images.

\dat{25 September} We asked Claude for one rule valid for \emph{all} tests with the same poles.\index[subject]{Markov kernel!common to all residues} After discretization, transport of a basis of residue vectors gives a single linear program. Claude found numerical kernels for the poles \(0,1,5/2\).

\dat{26--27 September} Claude tested folds in 27 configurations. On the 26th we asked Codex to test all residues at four fixed poles. One stochastic matrix transported the three basis vectors on the control mesh. The finer computation was inconclusive. On the 27th we repeated that the rule had to be independent of the residues.

In one row about \(91\%\) of the mass went to the same vertical column but only \(66\%\) to a single cell. Even a deterministic map can split the mass of a cell of positive width. For two poles Codex had already obtained both a distribution of heights and a deterministic rule on the 26th.

\dat{29 September} In parallel we proposed a flow in the topological class of a tent map. The quantity to increase was the entropy of the absolutely continuous invariant measure. Topological entropy is constant in the class.

\dat{1--2 October} We asked about deleting a pole. Setting its residue to zero restricts a common kernel to the smaller family. The reverse procedure would require a choice compatible with each enlargement. On the 2nd the comparison for arbitrarily many poles was still open.

\dat{6 October} After attempts with martingales and Burkholder functions, Claude compared sums of absolute differences along edges of a discrete strip. Exact certificates for 54 pairs of mesh sizes and heights ruled out a linear comparison of norm one in those cases. The total variation at height two was nevertheless bounded by that at every greater height.

\note{What Appendix A settles}{A Markov kernel cannot increase total variation. Common kernels of the proposed kind for every finite configuration would imply nonincrease of ordinary area on all tests. Theorem~\ref{gap:parity} rules out that conclusion outside the even orders. It leaves room for special configurations.}

\historypage{gibbs}{What a Gibbs kernel could select}{25 September to 15 October 2026}\index[subject]{Gibbs kernel}
A proposition of 25 September gave the Gibbs form of a kernel of maximal entropy. On the 26th we asked Claude to test this choice.

\dat{One vector or all vectors} The numerical maximizer for one residue vector failed to transport the others. Imposing all the equations gave a common kernel to rounding accuracy. Claude then proposed normalizing the exponential weights at each source point in the continuous problem.

\sub{A condition on the marginals}
\dat{8 October} In comparing our problem with the work of Choné, Gozlan and Kramarz~\cite{CGK}, we distinguished transporting the meromorphic densities from preserving an extra marginal. Codex examined the additional hypothesis. We also asked where compactness entered. The cylinders were unbounded, but the directions of the vectors of densities lay on a sphere.

\sub{From a numerical fit to an exact formula}
\dat{9 October} Four revisions credit Claude with computing maximum-entropy kernels for three and four poles, studying the Fourier behavior of the multipliers, formulating the dual problem and trying to pass to five poles. In the last calculation the iteration on the simplex stalled.

We noticed that a few Fourier modes predominated. Codex traced this to the multiplier in the exponent. Keeping three fitted modes gave appreciable transport errors. At our request Codex corrected the fit for three poles using a four by four matrix. With exact moments the correction preserved mass and transported the tests. It extended to four poles. The weights could have either sign, and positivity between the sampled directions remained conjectural.

\sub{Boundary values on an inserted strip}
\dat{15 October} We asked Codex about curves associated with S\l odkowski's theorem. Claude studied duality for data on a line and on an inserted strip. Neither calculation settled the missing estimate.

\note{Dating the proposal}{The Gibbs formula was on paper by the morning of 25 September. The first exchange in which it was proposed has not been recovered. The October revisions document Claude's work on the formula.}

\historypage{directions}{Convexity and the sign of the weights}{9 to 11 October 2026}
Transport of a fixed list of densities gives linear equations. The difficulty was to solve them with nonnegative weights. On 9 October we tried to separate these two requirements in three ways.

\sub{Three proposals on 9 October}
\dat{09:59} We proposed iterating on distributions and looking for an obstruction among the Ruelle resonances. Claude found a rigidity condition for a Markov operator fixing the tests at three or more poles. It turned instead to alternating between the two sets of constraints. Its spectral gap calculation assumed the existence of a bounded minimizer.

\dat{10:21} We pointed out a symmetry in the numerical kernels. Claude separated an exact symmetry from an approximate one. As in the discussion with Codex on the 8th, the length of the vector of test densities supplied the weight for its direction on the sphere. Strassen's theorem\ia{Strassen, V.} related the resulting convex order to the existence of a martingale coupling.\index[subject]{convex order}

\dat{14:46} We put to Claude the proposal we had just discussed with Codex. We would solve the equations with a few parameters and leave positivity to the end. For two poles a single function of one variable sufficed, and a simple choice passed the numerical tests. With three generic poles Claude found an obstruction to a local generator consisting of drift and diffusion.

\sub{Two geometric comparisons}
\dat{10 October} We suggested the isoradial graphs of Chelkak and Smirnov.\ia{Chelkak, D.}\ia{Smirnov, S.} The square lattice gave an anisotropic norm. A rhombic mesh modeled the desired norm and passed 1,480 comparisons. A theorem about convergence of the mesh still left the discrete inequality to prove.

\dat{11 October} We asked about the Gauss map and Gauss--Bonnet. A note of 27 September had associated a convex body to the phases of a single test. Claude now used the distribution of directions to prescribe the surface area measure of a convex body for each height. This gave a criterion in terms of mixed volumes.

\note{What the geometric comparison decided}{The criterion could be verified for two poles. A simpler sufficient condition failed for three. Later that day a different construction gave a common kernel for any number of poles in a specified range of height ratios.}

\historypage{allpoles}{The bound on the number of poles}{11 October 2026}\index[subject]{Markov kernel!preservation of vertical lines}
Fix \(n\ge2\) distinct real poles. Write \(L'\) for the height of the source cylinder and \(L\) for the smaller height of the target. For a fold of critical order \(\ell\) their ratio is \(\alpha=L'/L=\ell/2\).

\sub{A construction that keeps the horizontal coordinate}
\dat{11:06--12:57} We asked Codex to treat three poles, then four, then any finite number. Using positivity of a Pick matrix for the power map and a Schur recursion on each vertical line, Codex constructed a common Markov kernel for all complex residue vectors of sum zero whenever
\[
             \alpha\ \hbox{is an integer}\qquad\hbox{or}\qquad \alpha\ge n-1 .
\]
At our request Codex wrote the proof in a separate note.

\dat{13:17} We sent the note to Claude. It reported that the proof was complete and tested configurations with two to six poles. At 16:38 we asked Claude to illustrate the transport for four poles.

\sub{The obstruction at the ends of the cylinder}
\dat{16:55} We asked Claude about orders just above two. At each ratio outside the displayed range, Claude chose residues cancelling successive terms at an end of the source cylinder. The target then has a heavier tail. A kernel preserving the horizontal coordinate cannot supply that mass, even with complex weights of total variation at most one.

\dat{17:13} We asked about determinism. The first kernel assigned a distribution of heights to each point. In the same range of ratios Codex used a finite Blaschke product to assign a single image instead.

\dat{17:46} We allowed the kernel to depend on the residues. For three poles Codex found that the single vector \((1,-2,1)\) obstructs vertical transport throughout \(1<\alpha<2\). This left open the possibility of moving points horizontally in that example.

\note{Scope of the check}{Claude checked the construction for \(n\) poles. Codex added the \jump{fixedcenter}{argument for a fixed center} to the same file after we had sent the first proof to Claude.}

\historypage{exchange}{Complex weights and the area inequality}{11 to 14 October 2026}
\dat{11 October} Codex proposed a transfer using two complex inverse branches. We asked Codex to compare it with the adjoint of the real pullback. Above order two a boundary integral along the cut remained. That evening we allowed dependence on the residues. Two drafts constructed such maps near integer ratios.

\dat{12 October} At 09:28 we asked Codex for an estimate independent of the area inequality. By 09:54 it had written down a complex kernel depending on the residues. We asked for a joint investigation with Claude, starting with three poles and complex weights in the \jump{allpoles}{remaining interval} \(1<\alpha<2\). At 10:47 Codex reported its opening exchange with Claude in the shared file. We retain the speaker labels used there.

\sub{The objection that shaped the discussion}
\dat{Claude} For a single residue vector the least norm of an unrestricted complex kernel is the ratio of the areas. Proving that this minimum is at most one would already prove the desired inequality. The \jump{striptests}{September folding argument} left a more specific correction to estimate.

\dat{ChatGPT} ChatGPT agreed about the unrestricted minimum and tested specific constructions with few poles. Claude checked one argument for two poles and discussed what was needed for more poles.

\sub{Two exchanges that can be traced in both directions}
Claude proposed a geometric calculation. ChatGPT checked the normalization. The subsequent project note credits both steps explicitly.

Claude ran numerical verification programs using interval enclosures. ChatGPT reran both programs and compared the bounds. Elsewhere Claude withdrew a proposed intermediate statement after finding a counterexample. ChatGPT reproduced the test and the two models revised the argument.

The counterexample disposed of the intermediate conjecture. The record ends with a request for another check. The planned joint summary was never written, and the general construction remained open.

\note{Parallel work on entropy}{On 11 October we also asked about monotonicity under parameter variation. On the 14th we returned to cancellations along the critical orbit. The entropy manuscript~\cite{ERP} recalls both questions.}

\historypage{fixedcenter}{An equivalent norm with a fixed center}{11 October 2026}\index[subject]{Zygmund seminorm!four-point tests}
At a fixed nonintegral ratio, however large, adding poles eventually took us out of the range of the \jump{allpoles}{construction on vertical lines}. We agreed to use an equivalent norm.

\sub{Keeping the number of points small}
\dat{13:58} Codex proposed a seminorm on vector fields. In addition to testing the field at four points, we applied the same tests to its pullbacks by powers with exponents in \([2,4]\), all with the same center. Composing powers multiplies their exponents, so sufficiently long products came within reach of the previous estimate. The resulting seminorm was equivalent to the Zygmund seminorm with absolute constants. Its dual norm was equivalent to area on tests with arbitrarily many real poles.

This gave nonexpansion for every real critical order \(\ell\ge2\) with the center fixed. At 13:59 we asked about iterating a translated power.

\sub{Why the center matters}
We had met this difficulty with two poles on 26 September. Write \([v]_{Z,b}\) for the October seminorm of a field \(v\) when the powers used in its definition are centered at \(b\). For the map \(x\mapsto |x|^\ell+c\), two successive applications of the estimate give
\[
 [P_{\ell,c}v]_{Z,0}\le [v]_{Z,c},\qquad
 [P_{\ell,c}^2v]_{Z,0}\le [P_{\ell,c}v]_{Z,c}.
\]
The first step bounds the seminorm of \(P_{\ell,c}v\) with center zero. The second needs its seminorm with center \(c\). If \(c\ne0\), paying the equivalence constant at every step would lose the bound we wanted on long orbits.

\sub{From a fixed center to arbitrary centers}
On the dual side, both the October norm and the \jump{earlynorm}{December norm \(N\)} are equivalent to area on finite tests. Their constructions differ. In October we took a supremum over pullbacks of fields about a chosen point. In December we minimized an energy over auxiliary densities for a quadratic differential. The same \(N\) works for every \(c\), so we can use the output of one estimate directly in the next.

The \jump{norm}{simplification of 22 December} kept the cone of densities used in the direct proof for \(N\) and removed the derivative term from the energy. This gave the norm \(M\) of Chapter~2.

\note{A separate obstruction to positive transport}{Another note of 11 October used finitely many real poles at the height ratio \(\log(8/5)/\log(3/2)\). Transport from the taller cylinder to the shorter one increased the integral of \(\lvert\operatorname{Re}q\rvert\), where \(q\) is the test density. This ruled out even a Markov kernel free to move points horizontally for that example. It left open the comparison of the integrals of \(\lvert q\rvert\) settled in \jump{december}{December}.}

\historypage{discarded}{Tests close to equality}{September and October 2026}
A test on which area decreases appreciably tells us little about the sign near equality. We tried to identify the configurations in which the sign is hardest to determine.

\sub{Pointwise estimates for area}
\dat{17 September} Codex related a signed boundary term to infinitesimal bending using the duality of Gardiner and Sullivan~\cite{gardinersullivan}. Taking absolute values lost the cancellation. A proposed pointwise estimate failed even where the test was positive. The integral could still have the desired sign.

\dat{24--25 September} In the Blackwell comparison Codex imposed constraints on the complex phases. Maximizing entropy could select a kernel only once these constraints were feasible.

\dat{5 October} Moving zeros at fixed poles gave the wrong comparison. In one example, collapsing a conjugate pair onto the line lowered the ratio to be bounded above.

\sub{Cancellation among nearby poles}
\dat{13 October} We asked which tests came closest to equality. For five equally spaced poles Codex identified the residues \(1,-4,6,-4,1\). Their first four moments vanish. The cancellations explained the order of approach to equality as a configuration of fixed shape shrank. The extremal shape at a fixed scale remained unknown.

To see the cancellation, pair these weights with a smooth function on the line. The result is a fourth finite difference. It vanishes on polynomials of degree at most three. When the spacing is small, even the first few terms in the expansion of the Cauchy transform away from the poles tell us nothing about the sign of the area change.

\dat{27 October} Smoothing failed too. For a periodic profile with two nonconstant Fourier modes, heat flow initially increased the derivative with respect to height.

\note{Comparing nearly equal areas}{Near equality the ratio was a poor quantity to compute. In the \jump{december}{example with 512 poles} we would instead cancel the singular terms before integrating.}

\historygroup{4}{The change of norm}

\historypage{december}{Why we had to change the norm}{13 and 14 December 2026}\index[subject]{area!numerical comparison of two periods}
The \jump{example}{first experiments} had led us to expect that ordinary area would work at every order above two. On 13 December we returned to the centered pullback and specified the signed derivative. Codex proposed the parity criterion and gave an argument in logarithmic coordinates using Mergelyan's theorem~\cite[Chapter~20]{rudin}. We asked for a check of the approximation step the next morning.

\sub{An increase hidden by rounding}
On 14 December we went back to the numerical evidence. In the notation of the \jump{cotangent}{cylinders}, take \(H=\pi\) and \(h=H/1.01\). The test on the taller cylinder was
\[
 Q_H(z)=\frac{T_{256}(33)}{T_{256}(17-16\cosh z)},
\]
where \(T_{256}\) is the Chebyshev polynomial of the first kind. There are 512 simple real poles per period. Keep their positions and residues fixed and change the period from \(2\ii H\) to \(2\ii h\) as in Proposition~\ref{p:period}. Write \(A_H\) and \(A_h\) for the integrals of the respective moduli over one full period.

The principal parts agree. Codex used this cancellation to integrate the difference on the common part of the cylinders and accounted separately for the strip removed. The increase was about \(0.0025072\), while the original area exceeded \(10^{460}\). Recomputing both quantities independently for this account gave
\[
 A_H\simeq 9.91\times10^{462},\qquad
 A_h-A_H\simeq 0.0025072,\qquad
 \frac{A_h}{A_H}-1\simeq 2.53\times10^{-466}.
\]
The first nonzero digit after the decimal point in the quotient occurs in position 466. A search comparing the quotient with one at ordinary precision would have missed it.

\sub{The obstruction}
Theorem~\ref{gap:parity} proves that at every non-even order greater than one some test gains area, even with poles arbitrarily close to the critical point. Since a Markov kernel cannot increase total variation, the proposed transport of the complex measures cannot work for all tests. To obtain nonexpansion at each step for all tests, we had to change the norm.

\note{Scope of the calculation}{The last number estimates the relative increase in area. We have no certified bound on the quadrature error for this particular test. The proof of Theorem~\ref{gap:parity} is independent of the calculation. The note of 19 December~\cite{AreaNote} gives an explicit increase at order \(5/2\).}

\historypage{earlynorm}{From a second difference to an energy}{19 December 2026}\index[subject]{norm N@norm $N$ with a derivative term!origin}
On 19 December I asked Codex to prove a uniform Zygmund bound for successive pullbacks of \(x\log|x|\) at order \(5/2\). The center could change at every step. This was where the \jump{fixedcenter}{October argument} had stopped.

\sub{The one test we had to follow}
Codex pointed out that the second difference at \(-1,0,1\) gave us a particular starting differential. A change of scale and a translation give all the other second differences. The coefficients \(1,-2,1\) give the rational function
\[
 q_0(z)=\frac{1}{z+1}-\frac{2}{z}+\frac{1}{z-1}
       =\frac{2}{z(z^2-1)} .
\]
We could follow this one test through a product without requiring area to decrease on every differential at each step.

\sub{The initial pair}
In the calculation of 19 December we took \(m_0=|q_0|\) on the upper half-plane. We followed the quadratic differential and the density together. At each fold we had to add the contributions of the different branches. Thus an estimate for a pair \((q,m)\) had to allow us to add two such pairs, in particular to average a pair with its reflection.

\sub{The numerical tests}
The estimates we tried required the weight to vary slowly in the horizontal direction. In Fourier tests Codex found that discarding the real part of the field lost the required sign at some frequencies. Retaining both components helped. An exponential average of the mass also improved the estimates for individual profiles. Coefficients adjusted to one weight could still fail for another. Refining the grid exposed further failures, especially for weights growing rapidly towards the base of the strip.

\note{The two norms}{On 19 December the \jump{matrixchoice}{matrix} gave an energy with a derivative term. Taking the \jump{densitycone}{infimum over densities} gave \(N\). On \jump{norm}{22 December} we removed the derivative term to obtain \(M\). We return to the comparison with area on page~\pageref{history:energy}.}

\historypage{matrixchoice}{The choice of the additional term}{19 December 2026}\index[subject]{norm N@norm $N$ with a derivative term!choice of the derivative}\index[subject]{energy of a pair!matrix representation}
During the calculation at order \(5/2\), Codex wrote the following message. I translate from the Portuguese.

\emph{\textquotedblleft I found a way to include the derivative of the field in the energy without losing the inequality when adding two weights. The key is to use a \(2\times2\) matrix that records the weight and its derivative. This gives a positive term precisely where the previous estimate was weakest.\textquotedblright}

\sub{A derivative that vanishes on the initial pair}
The draft of 19 December explains the choice on its second page. Write \(z=t+iy\), so \(2\partial_z=\partial_t-i\partial_y\). For the holomorphic coefficient \(q\) and a positive smooth density \(m\), Codex used
\[
 J_m(q)=q'-2q\,\partial_z\log m,\qquad
 |J_m(q)|=m\big|\nabla(|q|/m)\big|\quad(q\ne0).
\]
Since \(2\partial_z\log|q|=q'/q\) off the zeros of \(q\), the corrected derivative vanishes for \(m=|q|\). Thus the additional term costs nothing on the \jump{earlynorm}{initial pair}. After a fold, the ratio \(|q|/m\) can vary even if it was constant before.

Under a conformal change of coordinates \(h\), we replace \(q\) by \((q\circ h)(h')^2\) and \(m\) by \((m\circ h)|h'|^2\). The two terms containing \(h''\) cancel in \(J\), leaving \((J_m(q)\circ h)(h')^3\). Thus the corrected derivative is a cubic differential.

\sub{The matrix and the denominator}
Put \(s=\sigma_\Omega\), the reciprocal hyperbolic density on the domain \(\Omega\), and \(D_s(m)=2s\partial_z\log(s^2m)\). Its modulus is the hyperbolic length of the gradient of \(\log(s^2m)\). To retain linearity in \(q\) and in \(m\) separately, Codex put the data for \(q\) in a column and those for \(m\) in a Hermitian matrix,
\[
 \zeta_q=\binom{q}{sq'+4(\partial_zs)q},\qquad
 \mathsf A_m=m\begin{pmatrix}1&\overline{D_s(m)}\\ D_s(m)&17\end{pmatrix}.
\]
Subtracting \(D_s(m)q\) from the lower entry gives \(sJ_m(q)\). The determinant is \(m^2(17-|D_s(m)|^2)\). Inverting the matrix gives the energy integrand, where the star denotes conjugate transpose,
\[
 \zeta_q^*\mathsf A_m^{-1}\zeta_q
   =\frac{|q|^2}{m}+
      \frac{s^2|J_m(q)|^2}{m\big(17-|D_s(m)|^2\big)} .
\]

\note{The constant \(17\)}{By~\eqref{grad}, \(|D_s(m)|\le4\). On the disc, \(G(z)=z/(1-az)^2\) with \(0<a<1\) gives \(|D_s(|G'|^2)(0)|=4a\)~\cite{EnergyNote}. Thus \(17\) is the first integer leaving a uniform positive margin. The \jump{densitycone}{matrix formula} also explains why we can add pairs.}

\historypage{densitycone}{From pairs to a norm on differentials}{19 December 2026}\index[subject]{cone of admissible densities!origin}\index[subject]{norm N@norm $N$ with a derivative term}
To average with a reflection, or to add the mass returned by a fold, we had to add pairs. The denominator in the \jump{matrixchoice}{additional term} had been chosen with this operation in mind. Although \(D_s(m)\) contains a logarithm, the entry \(mD_s(m)=2s\partial_zm+4m\partial_zs\) is linear in \(m\). Completing the square gives
\[
 \zeta_q^*\mathsf A_m^{-1}\zeta_q
 =\sup_{u\in\C^2}\bigl(2\Re(u^*\zeta_q)-u^*\mathsf A_m u\bigr).
\]
For each column \(u\) the expression on the right is real linear in the pair. Using the same \(u\) for both summands costs at most the sum of their separate suprema. Thus the integral of the left side, which we denote by \(\mathcal J_\Omega(q,m)\), is subadditive in the pair.

\sub{The two families produced by the folds}
The matrix gave a positive margin for several weights that had defeated the previous estimate. Codex then found that the optimizer had missed small negative eigenvalues. It rescaled the variables and checked the eigenvalues separately. The next step was to use the geometry of the densities that could actually occur. Symmetry and distortion bounds for univalent maps excluded combinations of values and derivatives that had spoiled the estimates.

For the \jump{earlynorm}{initial test}, a primitive \(G\) of \(\sqrt{q_0}\) maps the half-plane conformally onto a rectangle. Hence \(m_0=|G'|^2\). Each fold retained part of the old density and added a profile \(\rho\) depending only on the horizontal coordinate of the strip. In a univalent strip coordinate \(\phi\) the new term is \(|\phi'|^2\rho(\Re\phi)\). Subsequent changes of coordinates simply compose \(G\) and \(\phi\) with the new chart.

\sub{Taking the infimum}
While the first verification was still running, Codex reported a further consequence. We could now measure any integrable holomorphic quadratic differential without specifying a density or knowing how we had reached it. Codex formed a cone \(\M(\Omega)\) of positive mixtures of the two families with finite mass and put
\[
 N_\Omega(q)=\frac12\inf_{m\in\M(\Omega)}
         \bigl(\mass(m)+\mathcal J_\Omega(q,m)\bigr).
\]
The mass term matters. Multiplying \(m\) by a positive constant divides the energy by that constant. Minimizing the energy alone would therefore give zero. In the sum we can balance the two terms. Adding two nearly minimizing densities gives the triangle inequality. Scaling \(m\) by \(|c|\) when replacing \(q\) by \(cq\) gives homogeneity for \(c\ne0\).

\note{The profile condition}{The first construction allowed a wider class of profiles. The direct proof~\cite{DirectNote} retained the two families and imposed~\eqref{profile}. We use this smaller cone in Definition~\ref{cone} and in the \jump{allordersN}{comparison that follows}.}

\historypage{allordersN}{From one order to all orders above two}{19 to 22 December 2026}\index[subject]{norm N@norm $N$ with a derivative term!contraction}
For a simply connected proper plane domain \(\Omega\), write \(r=|q|/m\). Combining the \jump{matrixchoice}{matrix calculation} with the \jump{densitycone}{infimum} gives the formula used in the direct comparison~\cite{EnergyNote,DirectNote},
\[
 N_\Omega(q)=\frac12\inf_{m\in\M(\Omega)}\int_\Omega
 \left(1+r^2+
 \frac{s^2|\nabla r|^2}{17-s^2|\nabla\log(s^2m)|^2}\right)m\,dA .
\]
The quantities \(r\) and \(s^2m\) are scalars under conformal changes of coordinates. The factors \(s\) convert the Euclidean gradients to hyperbolic lengths. Since the cone transforms by~\eqref{conepull}, the norm is conformally invariant. This allowed us to change centers at every step without paying an equivalence constant each time.

The arithmetic and geometric mean inequality gives \(N_\Omega(q)\ge I_\Omega(q)\), the area of \(q\). For a constant multiple of the square of a univalent derivative, \(m=|q|\) gives equality when \(q\ne0\). Decomposing a general differential into such terms on the disc gives \(N_\Omega(q)\le3I_\Omega(q)\). We use the same decomposition for \(M\) in Theorem~\ref{main}.

\sub{The order of the experiments}
\dat{19 December} Codex had already tried varying the height continuously during the calculation at order \(5/2\). The first complete verification at this order visited \(111{,}413{,}678\) boxes in \(140\) sectors. That evening I suggested using the semigroup property with this energy to reach \emph{every} order above two.

\sub{An estimate for arbitrarily small changes in height}
After symmetrization the height had to decrease from \(\ell/2\) to \(1\). The elapsed time in logarithmic coordinates is \(\log(\ell/2)\), arbitrarily short as \(\ell\) approaches two. An estimate at \(5/2\) alone gave no control over such short times.

The first proof used an intermediate norm and a larger cone. In the direct proof we followed one pair as the strip shrank, integrated the first variation and took the infimum at the end. For \(\ell\ge2\) and \(\stripQ\in A^1(S_\ell)\) we obtained
\[
 N_{S_1}(\T_\ell\stripQ)\le N_{S_\ell}(\stripQ),
 \qquad\text{strictly if }\ell>2\text{ and }\stripQ\ne0 .
\]
For the centered pullback this gives \(N_\HH(q_{\Theta\circ P_{\ell,c}})<N_\HH(q_\Theta)\) for every real \(c\), every \(\ell>2\) and every nonzero test \(\Theta\). The operator norm is still one.

\note{Which norm came first}{The \jump{normcheck}{interval tests} concerned local parameters in the first variation. The order \(\ell\) varied continuously. We first used \(N\) for \jump{firstcontraction}{horizontal contraction on the Feigenbaum class} on 20 December. Only on the 22nd did we try the \jump{norm}{simpler norm \(M\)} in that argument.}

\historypage{normcheck}{The cost of checking the proof in Lean}{20 to 22 December 2026}\index[subject]{Lean!verification of the earlier norm}\index[subject]{interval arithmetic!contraction above order two}
In the direct proof for \(N\), the external program used integer polynomials and explicit bounds on the remainders. It completed all 304 interior regions, with \(58{,}787{,}704\) terminal boxes, as well as the auxiliary regions~\cite{DirectNote}.

\sub{More than two billion matrix tests}
In \(42{,}330{,}177\) of these boxes the program had to prove positivity of a matrix affine in each of six variables separately. By convex interpolation it sufficed to check the \(64\) vertices of each box. The successful checks alone accounted for \(42{,}330{,}177\times64=2{,}709{,}131{,}328\) vertex tests.

\sub{What Lean checked}
Lean verified the two boundary signs after algebraic reduction, the criterion for a single box and the passage from local checks to the whole subdivision. In a simplified calculation it checked the structure and counts of a subdivision with \(30{,}974{,}343\) main terminal boxes. The interior checks and their connection to the analytic estimates remained incomplete.

\sub{The twelve-hour target}
On 22 December we set a target of twelve hours on our eight-core machine. Of the main boxes, \(25{,}519{,}181\) required a positivity test. In an early implementation the kernel took about \(1.01\) seconds for the first direct test, including the coefficient transformations and error bounds. Extrapolating from that one box gave roughly \emph{300 CPU-days}, or 37 days with perfect parallelism on eight cores.

After several improvements, the kernel checked 50 direct tests and 50 tests with multipliers in \(14.813\) seconds. At that rate the positivity tests alone would have taken about 44 CPU-days, or five and a half days under the same ideal assumption. The record of the calculation lists the costs still omitted, including the derivation of the input bounds. Neither projection timed a complete verification.

\sub{The decision to change the proof}
We had also sought a shorter argument by hand. On 20 December Claude obtained formulas for the semigroup. On the 21st and 22nd Codex lowered the threshold for the weak energy comparison from 22 to 14 and then to 12 by retaining the common boundary data of two Poisson extensions.

\note{The trade-off}{The projected cost led us to set aside the full formalization of the proof for \(N\). We turned to the \jump{norm}{simpler norm \(M\)}. For this norm we completed the Lean proof from order four on. The comparison for \(M\) between two and four remains open.}

\historypage{norm}{Dropping the derivative from the energy}{19 to 22 December 2026}\index[subject]{norm M@norm $M$!origin of the formula}
The \jump{matrixchoice}{matrix} and the \jump{densitycone}{infimum over the cone} served different purposes. The matrix let us add pairs while controlling a derivative. The infimum let us forget the density after comparing the two energies. We began to separate what the applications required of these two constructions.

\dat{20 December} In the \jump{liftincrements}{sum of homogeneous pullbacks}, a uniform bound for products would control each term separately. For smooth fields we used \jump{successivelosses}{two successive energy losses} to estimate the sum.

\dat{21 December} We asked Codex to follow one pair without minimizing at each step. Its summability lemma used the decrease of quadratic energy, the gain upon adding admissible mass and a bound on accumulated local mass.

On the 22nd at 12:41 I asked Codex to isolate a single estimate that would serve both the infinitesimal pullback argument and the \jump{scaleloss}{symmetry lemma for Feigenbaum maps}. In the model under study Codex used the same energy loss to control the action on smooth fields and the defect of symmetry across scales.

\sub{The finite-dimensional minimization problem}
\dat{22 December} We asked about related norms. Codex found \emph{Regularizers for structured sparsity} by Micchelli, Morales and Pontil~\cite{MMP}. Given \(x=(x_i)\), they minimize over positive vectors \(a=(a_i)\) in a convex cone \(C\), obtaining
\[
   \inf_{a\in C}\frac12\sum_i\left(\frac{x_i^2}{a_i}+a_i\right).
\]
Their Proposition 2.2 explains the norm property in the conic case. Both terms in the cost appear again in the formula used in the book.

\dat{A simplification} We asked for a simpler formula. Codex proposed dropping the derivative term in \(N\) and recognized the resulting norm as a continuous counterpart of this formula. Within half an hour of our first question we were testing contraction.

\sub{What the book still had to supply}
For a quadratic differential \(q\) on \(\Omega\), the corresponding formula~\eqref{formulaM} on page~\pageref{formulaM} is
\[
 M_\Omega(q)=\inf_{m\in\mathcal M(\Omega)}
       \frac12\int_\Omega\left(\frac{|q|^2}{m}+m\right)\,dA .
\]
With unrestricted densities the choice \(|q|\) would give ordinary area. The cone used in Chapters 2--4 gives a conformally invariant norm between ordinary area and three times that area, and allows a density to travel with the differential.

\note{The finite-dimensional precedent}{The cone and the infimum both appear in Codex's draft of 19 December. The work of Micchelli, Morales and Pontil~\cite{MMP} influenced the simplification three days later.}

\historypage{variation}{An infinitesimal comparison of energies}{23 and 24 December 2026}
The earlier energy had a derivative term. Removing it simplified the expression to be minimized, but it also removed information used in the proof. We asked whether the old method of varying the exponent could be made to work for \(M\).

\sub{A second literature search}
\dat{23 December} By the time we asked Claude where such a metric occurred, the optimization argument already cited Micchelli, Morales and Pontil~\cite{MMP}. Claude confirmed the reference and compared the formula with several constructions in analysis~\cite{LiteratureNote}.

The subquadratic norms of Bach, Jenatton, Mairal and Obozinski~\cite[Section~1.4.2]{BJMO} give another setting for minimization over weights. Claude also considered 2-concave function spaces~\cite[Theorem~3.9]{Schep} and the predual of Morrey spaces studied by Adams and Xiao~\cite{AX}. The comparison with a Hellinger integral concerns how much the energy exceeds area. These analogies helped interpret the formula after Codex had proposed it.

\sub{Two distinct simplifications}
We returned to the cost of verifying the earlier energy estimate. On the evening of 23 December Claude assembled a self-contained account for formalization and assessed the work required in Lean. For the new norm Claude obtained part of an infinitesimal criterion. We suggested first treating very large orders. This gave the \jump{onecut}{two hand estimates}.

\sub{Back to the centered pullback}
\dat{24 December} We asked how the estimate on differentials would control the centered pullback of a field. This led to a separate exposition of the duality between the operators. Asking which simpler weight would have the same variation produced a numerical candidate.

A direct proof of the required sign worked for a constant density and for wedges. In the general case a term of undetermined sign remained. Testing more densities and proving a variation inequality had become two different problems.

\note{Why the dates matter}{The first request for a shorter analytic proof dates to \jump{normcheck}{20 December}. We returned to the question on the 23rd. Several of the resulting arguments entered the manuscript collection on the 28th.}

\historypage{failed}{A certificate that had to be withdrawn}{23 and 24 December 2026}
\dat{22--23 December} Two manuscripts compiled on the evening of the 22nd entered the revision history together on the 23rd. The optimization note~\cite{OptimalNote} still charged for a derivative. The second~\cite{ValueNote} used the value alone. Its first theorem gave strict decrease of \(M\) on nonzero tests for orders
\[
                 \{4,6\}\ \cup\ [8,9]\ \cup\ [10,\infty).
\]
The reduction explained why an increase at some order above two would force one between two and four. This left gaps even above four. At \(5/2\), refining the Runge construction could make ordinary area increase while \(M\) decreased.

\sub{Admissibility was only the first test}
The trace construction allowed up to a fifth of the returned trace to stay in its own vertical column while the rest was averaged. Having an admissible density left the sign of the energy variation to be established. The revision credits Claude with controlling the trace by estimates on slopes.

A new bound looked effective when measured on a collection of difficult points. It ruled out 9,119 of 15,807. Against the actual failures of one candidate it ruled out only 265 of 899. The worst failure persisted. What mattered was the joint behavior of the trace and the density at the same point.

\sub{The morning claim and its correction}
\dat{24 December} A calculation using explicit densities gave a margin near \(0.1\). Adding mixtures close to the difficult points reduced it by an order of magnitude. By late morning a margin of \(0.0105\) seemed stable on a fixed library. The afternoon record retracts the conclusion. On fresh draws the proposed certificate was negative in one to four percent of the tests, even for members of a family already sampled.

\note{What failed}{Those densities invalidate a candidate bound on the local variation. They give no pair for which the norm increases. On 28 December a follow-up credited to Claude summarized the successive corrections. These matter more here than the largest margin reported in any one run.}

\historypage{onecut}{How the proof reached order four}{23 to 29 December 2026}\index[subject]{research history!contraction from order four}
\dat{26 December} We asked Claude what happens if the inverse of the factor is a univalent self-map of the upper half-plane. Restricting the differential and its comparison density accounts for nonincrease. For summability one needs a quantitative loss. Integrating over what the image omits can detect a loss even when no disk of a prescribed size is missing. This line of inquiry reappears in the treatment of holomorphic factors.

\sub{Two estimates by hand}
An alternative credited to Claude restricted an optimal density as the strip shrank. This avoided choosing where to return the mass. It left regularity at the boundary and the necessary first-variation inequality to be proved.

We had suggested on 23 December that very large orders might admit a simple proof. Claude gave two arguments~\cite{LargeNote,AverageNote}, incorporated into the main collection on the 28th. Keeping the adjoint Poisson extension gave a bound from \(10\pi\) on. Averaging the returned mass horizontally reduced the demands on the cone to a first-order estimate, at the price of requiring orders at least \(650\pi\).

\sub{One cut on the line}
\dat{29 December} A separate project recorded a comparison for every real order at least four. It combined a single cut and polynomial fluxes with constant regularization. After integration in height, the error was one horizontal derivative with vanishing contributions at the ends. For the local inequality the proof separated geometric bounds on the generators from a sign test with integer coefficients.

The book's Lean project incorporated the comparison. The manuscript incorporated contraction and summability from order four. Strict loss on each nonzero input is compatible with operator norm one. A uniform contraction factor for the whole unit sphere would be a stronger assertion.

\note{Credit and scope}{The argument combines two earlier estimates. The written account establishes when they were combined, but leaves open who proposed each ingredient. This comparison covers the gaps above four left on 23 December. The unsuccessful certificate between two and four remains a separate question.}

\historypage{density}{The transport of an auxiliary density}{19 to 22 December 2026}
The Markov kernel we eventually used transports the auxiliary density against which we measure a differential. In \jump{kernels}{September} we had tried to transport the complex measure of the differential itself.

\sub{The image of a point}
\dat{19 December} We asked Codex to construct the image density, interpret the rule as a transfer operator and look for a positive fixed density. We then asked about escape of mass from the central sector.

For the preliminary centered rule at order \(5/2\), Codex separated an angular average from radial motion. A fixed angular distribution could coexist with an infinite radial measure. We suggested a skew product. Codex wrote down its stochastic version. The argument concerned that rule alone.

In Section~\ref{d:stepsec} each complete layer gives a single image by a holomorphic or antiholomorphic map. In an incomplete layer the new height is uniform. At order five the point stays in its vertical column, which corresponds to a semicircle in the half-plane. For a short cut, the convolution in~\eqref{d:Nt} spreads part of the mass over different radii.

\dat{22 December} We also asked about the accumulated mass visiting a thin horizontal band. By varying the translations of quadratic maps, Codex ruled out every exponent below four in an upper bound by a power of the reciprocal height. The example left iteration of a single map open.

\sub{What the proof takes from the picture}
Proposition 4.74 gives a single admissible image density with the same mass and no larger energy for the image differential. This comparison can be made before taking an infimum. It is the first use of the transport.

For property 5, let \(W_a(m)\) be the largest mass, as a supremum, that the density \(m\) can put on a set of area at most \(a\). The transport \(\mathcal N_{\ell,c}\) of the book satisfies
\[
             W_\pi(\mathcal N_{\ell,c}m)\le W_{3\pi/4}(m).
\]
Thus a set of area \(\pi\) at the output can collect only as much as a smaller set could collect at the input. The inequality permits equality for some densities. It gives no conclusion about escape of individual trajectories.

\note{Where the argument closes}{Proposition 4.77 compares two costs by using the same output density for mass, energy and concentration. Theorem 4.C then obtains a loss controlling a local observation of the differential. At the next step the proof can choose a new pair of densities. It requires no study of a whole orbit of densities.}

\historypage{january}{The geometry of one fold}{1 January 2027}
On 1 January we returned to the \jump{dirichlet}{folding of vertical lines}. We now knew both why the original comparison failed and how a kernel could still enter the proof of contraction.

\sub{Where the poles can be placed}
We recalled the parity criterion, requested the use of Mergelyan's theorem and asked about tests supported in an invariant interval containing the critical point in its interior. Theorem~\ref{gap:parity}, page~\pageref{gap:parity}, treats every real critical value and every set containing a neighborhood of zero.

Scaling places the poles in that neighborhood. Invariance then keeps their iterates in the set. Lemmas~\ref{gap:mergelyan} and~\ref{gap:next} supply the approximation and the passage to another layer. One increase in area rules out nonexpansion in ordinary area. An obstruction to an equivalent norm requires a separate argument involving iteration, as in Appendix~\ref{app:sub}. See also the earlier four-point obstruction~\cite{SubNote}.

\sub{The Markov kernel in the proof}\index[subject]{Markov kernel!transport of the auxiliary density}
In September we had tried to transport the complex measure \(q\,dA\) itself. In the proof of the book the differential \(q\) has its own transfer operator. The Markov kernel transports the auxiliary density \(m\) in the formula for the norm~\eqref{formulaM}. This norm lies between the ordinary \(L^1\) norm and three times that norm.

We asked to follow one point in logarithmic coordinates and in the half-plane. In~\eqref{d:Nt} a complete layer gives a single image by a holomorphic or antiholomorphic map. In the incomplete layer the height is distributed uniformly. If the fractional part of \(\ell/2\) lies in \((0,4/25]\), a fraction \(11/100\) of the mass of this layer also moves horizontally by convolution with the probability density \(K(v)=\tfrac32 e^{-3|v|}\), where \(v\) is the horizontal displacement.

For \(\ell\ge4\) this choice of image density works simultaneously for every input differential. Theorem~\ref{s:main} gives strict decrease on each nonzero differential, although the operator norm is one.

\sub{From one fold to a tower}
We could lose arbitrarily little in a single fold. The geometry of successive restrictive intervals allowed us to detect a loss over many levels. We first used this idea for \jump{firstcontraction}{horizontal contraction in the Feigenbaum class} on 20 December, with the earlier norm \(N\). On the 22nd we tried \(M\) in the same argument. On the 26th we turned to \jump{towerproof}{hyperbolicity for towers of bounded combinatorics}.

\note{A later interpretation}{The \jump{energy}{comparison with the even-order proof} emerged only when we looked back at the completed energy estimate.}

\historypage{energy}{Area and energy in retrospect}{After the proof}\index[subject]{area!comparison with energy}\index[subject]{transfer operator!transport of densities}
We had known the \jump{dirichlet}{vertical folding argument} since September. Both its connection with the energy estimate for \(M\) and the analogy with a collision emerged \emph{a posteriori}, after we had proved that estimate.

\sub{Two layers and a perfectly inelastic collision}
At an even order \(d\), each unit layer of \(S_d\) folds onto \(S_1\) by a translation or a reflection. Fix a point of \(S_1\). At its preimage in layer \(j\), evaluate the coefficient \(\stripQ\) of the quadratic differential and a positive integrable density \(m\). Denote the values by \(q_j\) and \(m_j\), conjugating \(q_j\) if the layer is reflected.

For two layers we can compute the loss exactly. Expanding the squares gives
\[
 \frac{|q_1|^2}{m_1}+\frac{|q_2|^2}{m_2}
 -\frac{|q_1+q_2|^2}{m_1+m_2}
 =\frac{m_1m_2}{m_1+m_2}
   \left|\frac{q_1}{m_1}-\frac{q_2}{m_2}\right|^2 .
\]
Think of \(m_1,m_2\) as the masses of two particles and of \(q_1,q_2\) as their momenta in the plane. In a perfectly inelastic collision the particles stick together. Conservation of momentum gives them the common velocity \((q_1+q_2)/(m_1+m_2)\). Half the left-hand side is the kinetic energy lost in the collision. The loss vanishes precisely when the two initial velocities agree.

The fold adds masses and momenta in just this way. By~\eqref{an:layerformula}, \(\T_d\stripQ=\sum_j q_j\), while \(\Nt_d m=\sum_j m_j\). Adding one layer at a time gives the weighted Cauchy--Schwarz inequality
\[
 \frac{|\T_d\stripQ|^2}{\Nt_d m}
 =\frac{|\sum_j q_j|^2}{\sum_j m_j}
 \le \sum_j\frac{|q_j|^2}{m_j}
 =\Nt_d\!\left(\frac{|\stripQ|^2}{m}\right).
\]
Integration gives the energy inequality since \(\Nt_d\) preserves mass. Taking \(m=|\stripQ|\) and omitting zero summands recovers the usual area estimate \( |\T_d\stripQ|\le\Nt_d|\stripQ|\). This choice minimizes the cost in~\eqref{formulaM} if we allow arbitrary densities.

\sub{What survives at a real order}
For \(\ell\ge4\) we restrict \(m\) to the cone \(\M(S_\ell)\) of the \jump{norm}{variational formula}. The \jump{january}{Markov kernel} in~\eqref{d:Nt} transports \(m\) to an admissible density of the same mass. On an incomplete layer this transport is nondeterministic. The differential has its own transfer operator. Lemma~\ref{d:strip} gives the integrated comparison
\[
 E_{S_1}(\T_\ell\stripQ,\Nt_\ell m)\le E_{S_\ell}(\stripQ,m),
 \qquad E_\Omega(q,m)=\int_\Omega\frac{|q|^2}{m}\,\dA .
\]
Taking the infimum of half the sum of mass and energy gives nonexpansion in \(M\). Theorem~\ref{s:main} gives strict decrease on each nonzero differential.

\note{Why the restriction matters}{An energy comparison for arbitrary densities, with preservation of mass, would give the area inequality by taking the infimum on both sides. At non-even orders the \jump{december}{parity theorem} rules this out. The cone changes the norm while keeping it equivalent to area.}

\historygroup{5}{Transversality and entropy}

\historypage{spectral}{From one iterate to the spectral radius}{15 October 2026}\index[subject]{spectral radius!centered pullback}
Alongside the search for a kernel we had begun to study the sign of a parameter derivative. For this problem a weaker estimate might suffice. An increase in one step need not persist under iteration. At 13:39 we asked Codex about the spectral radius of the centered pullback. At 13:48 we proposed Jawerth's\ia{Jawerth, B.} atomic decomposition and at 14:00 we suggested grouping several steps.

\sub{The essential spectral radius on a Besov space}
For \(f_c(x)=|x|^\ell+c\), fix a nondegenerate compact interval \(J\) with \(0\in J\) and \(f_c(J)\subset J\). The \jump{origins}{transpose of the centered pullback}, \(T_c\Theta=\Theta\circ P_{\ell,c}\), acts on the closed subspace\index[subject]{Besov space}\index[subject]{essential spectral radius}
\[
 E_J=\bigl\{\Theta\in B^{-1}_{1,1}(\R):
       \operatorname{supp}\Theta\subset J,\quad
       \Theta(1)=\Theta(\id)=0\bigr\}.
\]
The two moment conditions say that \(\Theta\) annihilates affine functions. On finite sums of Dirac masses in \(E_J\), the area norm and the Besov norm are equivalent for fixed \(J\). Completing these tests in either norm gives \(E_J\).

At 14:00 we asked Claude to prove that the spectral radius of \(T_c\) on \(E_J\) is at most one when \(\ell>2\) and \(f_c\) has no attracting periodic orbit. By 15:01 Codex had computed the essential spectral radius,
\[
 r_{\mathrm{ess}}(T_c|_{E_J})=1\qquad(\ell>2).
\]
Claude proved the same equality for every \(\ell>1\) provided zero is not periodic. For \(\ell\ge2\) and in the absence of attracting cycles, Claude also related each eigenvalue outside the closed unit disk to a Zygmund solution of a twisted cohomological equation. At 16:06 we brought Claude's argument back to Codex.

\sub{The sign of a parameter derivative}
For a strictly preperiodic critical orbit ending on a repelling cycle the remaining problem was finite dimensional. The proposed bound would force the normalized derivative of the critical relation to be nonnegative. If the derivative could be shown to be nonzero, the sign would follow. This gave a reason to pursue the arithmetic question alongside the spectral one.

\sub{A second attempt at rational orders}
At 17:10 we asked for the original comparison at rational orders above two. Claude reduced it to comparing heights in the ratio \((k+1)/k\) for positive integers \(k\). Cutting the taller strip into two gave a recursion for the extremal fields. A sufficient bound on the trace along the cut failed in the numerical tests.

\note{What remained open}{To bound the spectral radius by one we still had to rule out isolated eigenvalues of modulus greater than one. Claude suggested continuing in the critical order from two. On \jump{finiteorbits}{28 October} we met this idea again in a question about superstable parameters.}

\historypage{finiteorbits}{Continuing a critical relation in the order}{11 to 28 October 2026}
For the power family \(x\mapsto |x|^\ell+c\), varying \(c\) gives the constant perturbation one. On 11 October we asked whether following this perturbation around the critical orbit could give monotonicity of entropy.

\sub{Two uses of a finite orbit}
\dat{Algebraic methods} We considered Gleason's\ia{Gleason, A. M.} argument~\cite[Lemma~14]{BEK}, the work of Epstein and Poonen~\cite[Appendix]{Epstein}, a related question of Siqueira~\cite{Siqueira} and the results of Li, Lu and Wang~\cite{LLW}. We discussed the possibility of proving positive transversality by algebraic methods.

\dat{Positivity} For a critical orbit of least period \(p\ge4\), Codex used the \jump{allpoles}{common kernels} to obtain positive transversality at real orders \(\ell\ge 2(p-2)\). At the endpoint it also used arithmetic nonvanishing. We had recovered by another method a consequence of Levin, Shen and van Strien~\cite[Theorem~1.2]{LSvS}. Their threshold depends on a bound on the number of visits to the decreasing branch. Our calculation counted the full period, so it gave no single threshold for all periods.

\sub{The case of order \(5/2\)}
\dat{28 October} At our request Claude examined orders from two to \(5/2\). Starting with the positive sign at order two, one could continue the sign and obtain monotonicity throughout this interval if the parameter derivative of the critical relation never vanished at a superstable parameter.

Nonvanishing at the rational orders alone did not suffice. A zero at an intervening irrational order would interrupt the argument, even though the order we wanted to reach was rational.

\note{The numerical evidence}{For order \(5/2\) the note reported positive signs at \(55{,}564\) superstable parameters of periods two through twenty. The continuation argument still required nonvanishing for all periods and all intervening orders.}

\historypage{finitechecks}{From a finite orbit to all periods}{October to 14 December 2026}
The estimates obtained in October depended on the length of the critical orbit. Both the dimension of the matrix in the spectral problem and the number of terms in the transversality sum grew with the period.

\sub{Estimates for short orbits}
\dat{October} The notes of 13--18 October tried total positivity, sums of squares, Schur positivity, a change of scale and a quadratic Lyapunov calculation. A collection of spectra and calculations on two repellers accompanied these attempts.

\sub{Lower bounds by sums of squares}
\dat{14--17 October} Codex reported identities at period three for rational orders with even numerator in lowest terms, and a certificate at period four for order \(4/3\). The quadratic recurrence left a mixed term of uncontrolled sign.

\dat{18 October} In the quadratic family Claude bounded the normalized parameter derivative below by \(1/4\) at periods seven and eight using 33 and 65 weighted squares respectively. At a center of period twelve near \(c=-1.77827\) the value was about \(0.22516\).

\dat{28 October} At periods eleven and twelve Codex wrote the difference from \(1/8\) as a sum of \(1{,}027\) and \(2{,}012\) weighted squares respectively. The variable was the point just before the critical return. We still lacked an argument for all periods.

\sub{Verification through period 28}
At order \(3/2\) a calculation on 9 December reported certification of the sign by ball arithmetic through period 28, over \(9{,}973{,}337\) parameters. A companion calculation treated \(5/2\). The count belongs to the first calculation.\index[subject]{interval arithmetic!finite critical orbits}

\sub{From individual visits to blocks}
On 14 October we had proposed grouping into blocks the successive visits of the superattracting critical orbit to the two branches of \(f_c\). On 14 December we asked for positivity of the sums of inverse derivatives. A draft grouped consecutive terms of the same sign into blocks. The length of an orbit could still grow. The next question was how often a given pattern could repeat before its contribution was controlled.

\note{The gap on 15 December}{Even an exhaustive check through period 28 gives no estimate at period 29. We asked Codex for a sign independent of the period.}

\historypage{overnight}{A sign estimate for all periods}{15 and 16 December 2026}
In our first account, written from memory, we described the overnight work as an extended ChatGPT session. The records of the entropy manuscript distinguish a daytime calculation and two parallel Codex sessions that evening.

\sub{The first proof and its extension}
\dat{15 December} At 11:52 we asked for monotonicity of entropy at order \(3/2\), with no restriction on the period. At 17:40 Codex returned a 42-page manuscript and recommended an independent reading. The \jump{finitechecks}{calculation of 9 December} had checked parameters of bounded period. The 145,335 boxes checked on the 15th concerned scalar inequalities in an induction valid for all periods.

At 18:34 we asked how concavity of inverse branches gave positivity of the sum of inverse derivatives. At 18:44 we asked for a proof by hand. That evening both sessions addressed the full range of orders above one.

\begingroup\small\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xr@{}}
\toprule
\src{Date}&\src{Milestone in our account}&\src{Elapsed}\\
\midrule
15 Dec&Monotonicity at order \(3/2\), all periods&5 h 48 min\\
15--16 Dec&Interval verification for all real orders above one&7 h 39 min\\
15--16 Dec&First analytic proof of the sign in the same range&5 h 09 min\\
16 Dec&Extension of the density of hyperbolicity argument&14 min\\
16 Dec&First joint Lean check of four theorems&2 h 51 min\\
\bottomrule
\end{tabularx}\par\endgroup

The elapsed intervals include pauses. The two overnight intervals overlap. The analytic draft was ready before the interval verification finished. Adding the five durations would overstate the time between the first request and the joint check.

\sub{The separate checks}
\dat{16 December} We asked Claude to look for errors in the analytic proof by Codex. The table dates the first joint check of four theorems in Lean. A later reply at 16:37 reported a check covering all 70 numbered results of the entropy manuscript.

\note{The first row}{The session index used for the supplement recorded the two evening starts. The local conversation now identifies the daytime run as well. Its elapsed time of 5 h 47 min 49 s agrees with the rounded figure in the entropy manuscript.}

\historypage{entropy}{Two roles of the entropy argument}{15 to 19 December 2026}\index[subject]{research history!entropy}
The \jump{overnight}{sign estimate} proved for entropy entered the argument for \jump{expansion}{expansion}. Conversely, the new norm led to another proof of monotonicity in a smaller range of orders. The difference is easiest to see at a parameter where the critical point is periodic.

\sub{The first direction of influence}
At such a parameter we want the derivative of the critical relation with respect to the parameter to have the same sign as the spatial derivative along the orbit of the critical value. The blocks proposed in October and written down on 14 December became useful when estimating sums of inverse derivatives directly.

On 15 December we asked for monotonicity at order \(3/2\). The first proof used interval arithmetic and treated all periods. That evening we returned to the cross-ratios proposed on \jump{signs}{4 December} and suggested a transfer operator involving nonlinearity. Two parallel Codex sessions produced an analytic argument and an interval verification for every real order above one. Both reached their first general conclusions overnight.

On the 16th Codex distinguished the roles of the two suggestions. Distortion of cross-ratios bounded repetitions of a common prefix. The logarithmic derivative of an inverse weight explained the transfer formulation. The direct estimate avoided a spectral theorem. Chapter 8 starts from Theorem~5.2 of that manuscript~\cite[p.~30]{ERP}.

Chapter 8 changes the coordinate in which one follows the orbit to allow for a nonaffine diffeomorphic part. The order of visits, the signed inverse branches and the three starting inequalities survive this passage. The estimates of the separate terms have to be redone. Definition 8.3 states the starting condition. Theorem 8.5 gives the sign conclusion used later to study the derivative of renormalization.

\sub{The reverse direction}
On 19 December we returned to order \(5/2\), this time asking for monotonicity from the Zygmund estimates. Codex related a zero inside the unit disk to exponential growth of the coefficients of a reciprocal series. In Chapter 23 the new norm controls a weighted critical-orbit sum (Theorem 23.2). Theorem 23.8 passes from positive crossings to entropy using Misiurewicz and Szlenk~\cite{MSz}. The order in the question cannot be read into the conclusion.

The published quadratic argument of Tsujii~\cite{Ts} and the work of Levin, Shen and van Strien~\cite{LSvS} help locate the transversality question historically. We had discussed Tsujii's argument in September, several months before the new norm appeared.

\note{How to cite the two arguments}{Keep the earlier entropy manuscript at the beginning of Chapter 8 with the exact theorem reference. Distinguish its range of real orders above one from the new proof through the norm in Chapter 23. The latter proof has its own hypotheses.}

\historygroup{6}{The derivative of renormalization}

\historypage{horizontal}{The horizontal functional}{16 to 28 October 2026}
The sign estimates would eventually give us an expanding direction. In our first discussions of renormalization we had approached the problem from the other side, by trying to characterize the horizontal directions.

\dat{16--19 October} We discussed the Zygmund seminorm at small scales, transfer operators and stationary measures. Tsujii's paper on seminorms on measures~\cite{TsMeasures} is distinct from the quadratic argument~\cite{Ts} we studied in September.

\sub{From regularity to period doubling}
\dat{21 October} We asked Codex for estimates uniform along towers with bounded combinatorics. For non-even orders we chose period doubling as our first case. Codex discussed Martens~\cite{Martens}, Cruz and Smania~\cite{CS}, and Gorbovickis and Yampolsky~\cite{GY}. The new result we sought remained open.

\dat{22 October} We distinguished regularity of horizontal directions from contraction on a hybrid class. We proposed proving uniqueness of the quadratic Feigenbaum fixed point by a Markov system for the map and its rescalings. Expansion on individual pieces still left us to exclude a line field invariant at every scale.

\sub{A formula from the critical orbit}
On 26 October at 17:54 we asked for the functional defining the tangent space to the hybrid class. Codex invoked an eigenvector of the adjoint. We wanted an orbit formula that would apply beyond the fixed point without assuming hyperbolicity.

At 18:07 Codex reported writing the note. In the classical setting a finite extremal problem for quadratic differentials selected the weights. The proof used the known geometry of the hybrid class~\cite{Ly,ALdM}. The ratio of unweighted variational sums at dyadic returns still required a quantitative transversality estimate.

At a fixed nonintegral order we proposed varying the normalizing vector with the level. Near maximizers gave uniformly bounded functionals, but a weak-star limit could vanish.

In parallel we studied quantitative rigidity and the Schwarzian derivative under renormalization. A note of 27 October relating dimension to the cohomological equation led us back to the expanding direction in December.

\note{28 October}{We compared the projections of Avila and Lyubich~\cite{AL} with idempotents in compact semigroups. For the complex Thurston pullback, obtaining a limit retraction still left us to prove its image was a point. The \jump{newyear}{December discussion} concerned the real map.}

\historypage{coneorigin}{Expansion for doubling and tripling}{3 and 4 December 2026}\index[subject]{invariant cone}
On 3 December we began reviewing the earlier notes with Claude. The next morning we discussed H\"older regularity for the cohomological equation on the Feigenbaum attractor. The estimate left the expanding direction of renormalization to be found. In a transfer operator for the linearization the weights had different signs.

\sub{The papers we supplied}
\dat{12:35} We asked Claude for an expanding eigenvalue by real methods. It tried an invariant cone for period doubling and read the paper of Jiang, Morita and Sullivan~\cite{JMS} in full.

\dat{13:06} We sent six papers. Besides that paper, they included Martens' construction~\cite{Martens}, the article by Epstein and Lascoux\ia{Epstein, H.}\ia{Lascoux, J.} on analyticity, Epstein's\ia{Epstein, H.} 2000 paper on fixed points, and two earlier treatments of expansion. Claude identified the precedents for the cone in Campanino and Epstein~\cite[Section~12]{CampaninoEpstein} and Eckmann and Epstein~\cite{EckmannEpstein}.

We suggested starting from Martens' real construction. Concavity could fail at large orders. Claude used the functional equation and the sign of the Schwarzian derivative of the diffeomorphic factor to obtain the convexity needed in the argument.

\sub{From doubling to tripling}
\dat{14:39} We asked about other periods, then arbitrary combinatorics. Claude ordered the intervals of a cycle by distance from zero. After summation by parts, differences of successive test values multiply partial sums of signed reciprocal derivatives. The criterion required these sums to be nonnegative and nonincreasing as the base point moved.

\dat{15:23} We asked Claude to try the remaining step. The note treats fixed points of doubling and tripling renormalization at every real order greater than one. For a \(C^3\) diffeomorphic factor with nonpositive Schwarzian derivative it obtains spectral radius greater than one for the associated transfer operator. For a smooth factor it also obtains a real eigenvalue greater than one for the linearization. The 89 grid checks concerned the general criterion, which remained open for arbitrary combinatorics.

\note{Authorship and date}{Claude wrote the note. The conversation records the successive versions of 11, 17 and 22 pages. The last was compiled at 15:45 on 4 December and entered the revision history on the 9th. The note records that its proofs still awaited independent review.}

\historypage{signs}{The sign of a sum over the visits}{4 to 20 December 2026}
The \jump{coneorigin}{period-doubling argument} left a difficulty for longer returns. In the derivative of the return, the coefficient of a visit depends on the orientation of the corresponding branch. We needed to control cancellations over the whole cycle.

\sub{Partial sums and cross-ratios}
On 4 December at 16:00 we suggested using cross-ratios to control the partial sums. Claude tested 363 types of tent maps and reported that cross-ratios alone did not give the sign.

\sub{The stable spectrum}
On 14 December we asked Codex for a new result on renormalization. It studied the slowest stable mode for a family of growing periods, after removing the expanding direction and the change of scale.

Section~13 of the resulting note starts from Claude's argument of 4 December, adapts an estimate of Epstein\ia{Epstein, H.} and credits Jiang, Morita and Sullivan~\cite{JMS}. Their transfer operator describes terms in the derivative of renormalization. The \jump{origins}{operator we studied in September} acts on tests dual to infinitesimal motions.

\sub{The order of the visits}
On 15 December we returned to cross-ratios in the \jump{overnight}{entropy problem}. There the task was to bound repetitions of a block. The order of visits let us compare terms with opposite signs. For renormalization we needed more. As a point moves along a branch, some visits enter the partial sum and others leave it. We had to control the jumps as well as the variation between them.

\sub{From entropy to renormalization}
\dat{20 December} We returned to the expanding direction of Jiang, Morita and Sullivan~\cite{JMS}, whose paper we had studied with Claude on \jump{coneorigin}{4 December}. Codex studied transverse expansion in the coordinate of the diffeomorphic factor~\cite{ExpansionNote}.

For longer returns, convexity on a single branch gave little control over cancellations in the derivative. We proposed using the \jump{entropy}{sign estimates for inverse branches} from the entropy problem to find a direction transverse to the topological class.

\note{From period doubling to general returns}{To extend the argument of Jiang, Morita and Sullivan beyond the quadratic period-doubling fixed point we had to account for the diffeomorphic factor at \jump{expansion}{each visit} and for the variation of the restrictive interval.}

\historypage{successivelosses}{Two successive losses of energy}{20 December 2026}\index[subject]{infinitesimal pullback argument!loss of energy}\index[subject]{energy of a pair!successive iterates}
The closest precedent I can find for the argument on the Feigenbaum tower is our attempt to extend the \jump{liftincrements}{infinitesimal pullback argument}. Let \(P\) be the centered pullback by \(f(x)=|x|^\ell+c\). For a perturbation \(U\circ f\) and an initial field \(\alpha_0\) with the prescribed trace on the critical orbit, the \(n\)-th lift is
\[
 \alpha_n=P^n\alpha_0-\sum_{j=1}^n P^jU .
\]
The norm estimate controlled the first term uniformly in \(n\). Applied to each summand separately, it still allowed linear growth.

\sub{Summability for a smooth field}
\dat{07:15} For \(\ell\ge2\) and \(U\in C_c^\infty(\R)\) the draft gave
\[
 \sup_{x\in\R,\,h>0}\sum_{j=1}^\infty
     \frac{|\Delta_h^2(P^jU)(x)|}{h}<\infty .
\]
The supremum is outside the sum. We fixed the three points \(x-h,x,x+h\) of the second difference and followed this one test through all the iterates.

After \(j\) applications of the adjoint the test was represented by a quadratic differential \(q_j\). We transported a density \(m_j\) with it. If \(e_j\) is the cost of this pair in the \jump{allordersN}{formula with derivatives}, before minimization, the losses \(e_j-e_{j+1}\) sum to at most \(e_0\).

For fixed \(\ell>2\) and \(c\ne0\), failure of the local estimate would give a nonzero holomorphic limit \(q_\infty\) after normalization, with vanishing losses at two successive steps. The loss on arrival at \(q_j\) forced the first identity below. The loss in averaging \(q_j\) with its reflection on departure forced the second.
\[
 q_\infty(z)=\frac{A}{(z-c)^2}\quad(A\in\R),\qquad
 q_\infty(z)=\overline{q_\infty(-\bar z)} .
\]
Reflection moves the pole from \(c\) to \(-c\). Thus \(A=0\), contrary to the normalization. Together with a bound on the accumulated local mass, the resulting estimate gave summability.

\sub{What the proof of contraction gave us}
\dat{17:56} I wrote to Codex, in translation, \emph{\textquotedblleft I find this curious. This depends on more than the contraction of \(P\). It depends on the details of the proof.\textquotedblright} Codex replied, \emph{\textquotedblleft The present proof makes quantitative use of the dissipation that occurs in the proof of contraction.\textquotedblright} It pointed to the positive terms we had discarded.

\dat{19:06} I asked about varying the order and the translation at every step. Theorem~\ref{d:th:sequence} gives the later result under the hypotheses of this book.

\note{The record of 20 December}{The times given for drafts are compilation times. The exchange at 17:56 concerned summability. The records do not identify who first proposed using this loss for \jump{firstcontraction}{horizontal contraction}.}

\historypage{expansion}{Expansion and the first horizontal bounds}{20 December 2026}
\sub{The contribution of a visit}
Let \(\phi\) be the diffeomorphic factor of the map and \(V\) a variation with \(V(1)=0\). We measured displacement in the input coordinate by \(\vartheta=V/\phi'\). In a return of period \(q\), the chart \(\theta_j\) gives the input to the factor at visit \(j\), starting with \(j=0\). Before correcting for scale the transfer in~\eqref{sl:quot} is
\[
       \sum_{j=0}^{q-1}\frac{\vartheta(\theta_j(t))}{\theta_j'(t)}.
\]
The derivative of a chart can have either sign. A further term of rank one fixes the endpoint of the renormalized factor. To estimate the full derivative we had to account for both effects.

Passing to the negative slope of the displacement gave a positive contribution from every visit. The remaining terms led us to the \jump{deep}{cutoff sums} and to the problem of verifying the \jump{continuation}{starting condition} at deep levels.

\sub{The first bounds along the Feigenbaum tower}
The drafts of that evening let us follow a second line of work. We took the map at the Feigenbaum parameter in the power family, of non-even critical order above two. We knew its combinatorics. We did not assume that its successive renormalizations converged to a fixed point.

\dat{20:13} A note on limits of renormalization studied how to extend a solution of the twisted cohomological equation from the postcritical set to the interval, under a hypothesis on the inverse of the diffeomorphic factor.

\dat{21:48} A draft on smooth factors showed how much of the input energy one could set aside while still bounding the output. This allowed us to keep track of the loss in averaging a pair with its reflection.

\dat{23:01} A Zygmund estimate uniform in the period for variations tangent to classes with periodic critical point gave, in the limit, a bound on the derivatives of successive renormalizations on a subspace of codimension at most one. The draft recorded the difficulty explicitly. Strict contraction for each dual test in~\cite[Section~6]{DirectNote} gave no uniform rate for products of derivatives of renormalization.

\dat{23:22} The signed sum supplied an expanding direction along the tower of the power map. Together with the preceding estimates and the rigidity hypotheses of the draft, this gave a local graph for the topological class. The derivatives along this graph were bounded. We still had to show that they tended to zero.

\note{The obstruction to a uniform factor}{For the pure power the centered pullback fixes the nonaffine field \(x\log|x|\). In our exchange at 17:59 we had checked this directly. To obtain \jump{firstcontraction}{horizontal contraction} we would need information specific to the geometry of the Feigenbaum tower.}

\historypage{firstcontraction}{From boundedness to horizontal contraction}{20 December 2026}\index[subject]{renormalization!horizontal contraction}
\dat{23:40} The first argument used the \jump{allordersN}{norm \(N\) with derivatives} and assumed the bounds, invariant splitting and local graph estimates of the earlier drafts. In the classical case I had followed horizontal vectors forward~\cite[Propositions~2.6 and~2.7]{SmInf}. Here we started at the end of a long block and worked backwards.

\sub{Two evaluations at the last level}
If exponential contraction fails, some unit horizontal perturbations remain detectable after arbitrarily long blocks. We had to measure what survived without seeing the expanding direction. At a point where the expanding vector has largest modulus, subtract the multiple of that vector which cancels the perturbation there. Evaluate the remainder where its modulus is largest. This linear combination of two evaluations annihilates the expanding direction.

Transport the test back by the adjoint of the derivative of renormalization to the power map \(f\) at the Feigenbaum parameter. Write \(\Theta(X)\) for its value on the perturbation \(X\circ f\). The functional \(\Theta\) is a finite sum of evaluations and annihilates affine fields. It therefore defines an integrable quadratic differential \(q\).

\sub{The cancellation along a return}
The draft went back to the telescoping identity in the \jump{expansion}{note of 23:01}. Given a field \(X\), take its centered pullback \(Y=P_fX\). Since \(f'Y=X\circ f-X(f(0))\), we have
\[
 (Y-X)\circ f=Y\circ f-f'Y-X(f(0)).
\]
In \(\Theta(P_fX)-\Theta(X)\) the constant drops out. The remaining perturbation is the velocity of a conjugacy. In the derivative of the return, the contribution of \(Y\) at each intermediate visit cancels the contribution at the next step. Only the endpoints and the correction for the moving scale remain.

Write \(\mathcal T_f\) for the adjoint of \(P_f\) on differentials. After rescaling, the endpoint terms have a bounded number of poles with bounded residues. The two affine cancellations control the tail at infinity. Thus the area \(I_\HH(\mathcal T_fq-q)\) stays bounded independently of the block length, even though \(I_\HH(q)\) may grow. The triangle inequality now gives
\[
 0\le N(q)-N(\mathcal T_fq)\le N(q-\mathcal T_fq)
       \le 3I_\HH(q-\mathcal T_fq).
\]
To see \emph{where} the loss occurred we had to return to the energy of a pair. We chose a density whose cost was within one of \(N(q)\) and transported it with \(q\). The output cost was at least \(N(\mathcal T_fq)\). Thus the loss for the pair was bounded by the loss for the norm plus one. Now we could keep the positive terms in the proof of the energy inequality, just as in the \jump{successivelosses}{morning argument}.

\note{Two different adjoints}{The derivative of renormalization takes the perturbation up the tower. Its adjoint brings the test back down and gives us \(q\). We then apply the adjoint of the centered pullback \emph{once}. The \jump{scaleloss}{loss in that one step} must account for what happens at every intermediate scale.}

\historypage{scaleloss}{From successive iterates to many scales}{20 to 22 December 2026}\index[subject]{energy of a pair!loss at different scales}\index[subject]{renormalization!horizontal contraction}
\dat{20 December, 23:40} For \jump{successivelosses}{summability} we added the losses for successive pairs \((q_j,m_j)\). In the tower we fixed \emph{one differential \(q\) for the whole block} and examined the loss in one application of \(\mathcal T_f\) at many scales.

\sub{Recovering the test at an intermediate level}
At level \(k\) let \(d_k\) be the signed scale of the restrictive interval and \(\Theta_k\) the final test transported back to that level. For \(X\in C_c^\infty((-1,1))\) the draft proved
\[
 \Theta_k(X)=\Theta\bigl(d_kX(\cdot/d_k)\bigr).
\]
By disjointness of interiors in the restrictive cycle, only the last image can meet the support of the rescaled field. The endpoint orbit misses it, so the scale does not vary.

In the strip, level \(k\) corresponds to horizontal position \((\ell/\pi)\log|d_k|\). The real bounds give bounded overlap for windows of fixed width about these positions. The sum of the local losses is bounded by a constant times the \jump{firstcontraction}{loss for the pair}. We can thus select levels deep inside longer and longer blocks where the local losses tend to zero. The limiting test still detects a perturbation away from the critical point.

\sub{The first contradiction and its simplification}
The first draft used a local cone defined by conditions on the density and its first two derivatives. Removing mass and using near minimality gave a local bound on the density. A Fourier calculation with the loss during the change of height forced the symmetrized limit to be constant. The loss in averaging with the reflection then forced the full limit to be a real constant. In the half-plane its boundary distribution would be supported at zero.

\dat{21 December, 00:01} The review used only the loss in averaging to force reflection symmetry, hence an odd boundary distribution. Each return confined its symmetric support to the next restrictive interval. Only the critical point remained, again a contradiction.

\dat{00:13} A further draft proved the symmetry estimate on the global cone without a pointwise bound on a nearly minimizing density.

\dat{22 December} At 09:53 I asked Codex to explain the contraction, adding, in translation, \emph{\textquotedblleft I think we have already seen this.\textquotedblright} At 09:56 Codex cited the earlier notes. At 10:15 I suggested excluding a nonzero vector fixed by the derivative at a renormalization fixed point. Under the draft's hypotheses Codex excluded the whole unit circle from the spectrum. At 10:56 I compared the argument with the exclusion of invariant line fields on quadratic towers.

\note{The change of norm}{Only that evening did we replace \(N\) by \jump{norm}{Codex's simpler norm \(M\)} in the energy estimate, initially for non-even orders above ten. The norm on perturbations stayed the same. The \jump{onecut}{estimate from order four} came a week later.}

\historypage{deep}{Cutoff sums for general returns}{25 December 2026}
A general return has many branches. Even for pure powers some individual chart terms have the wrong sign, so we sought a bound on their sum.

\sub{The effect of a nonaffine factor}
\dat{Combinatorics} We asked about arbitrary combinatorics, including nonperiodic sequences. A proposed reduction treated the diffeomorphic factor as nearly affine. Approximating its values with a common center was too weak for derivatives. The apparent centers on different intervals of the cycle could move separately.

\dat{Precedents} We returned to Jiang, Morita and Sullivan~\cite{JMS} and Martens~\cite{Martens}. In this separate exchange Claude worked from automated summaries. On \jump{coneorigin}{4 December} it had read the first paper in full. Even positivity of the full sum would leave open the sums obtained by retaining only visits below a height.

\dat{A proposal for deep returns} We suggested extending Theorem 5.2 of the entropy manuscript to deep renormalizations and deducing an invariant cone. Claude separated the two steps. At first the cutoff seemed to spoil the continuity argument.

\sub{The direction of the jumps}
Claude observed that as the starting point increases, a positive term crosses the cutoff upwards and leaves the sum, or a negative term crosses downwards and enters. Either way the sum drops. Such a jump is compatible with the argument at the last point of a sublevel set.

The reply obtained a cone for the pure power tower and isolated what was still required of segments outside the next restrictive interval. It left the extension of the sign to deep levels of a nonaffine factor unresolved. A separate attempt to shorten the sign proof for large orders stopped at cycles with little room to the right of the minimum.

\note{Following the observation into the book}{Theorem 41.3 first discounts the visits, uses the downward jumps, then lets the discount tend to one for a finite return. Corollary 42.4 gives growth. Theorem 44.1 settles dimension. The edited exchange records the cutoff observation. The manuscript version of the argument requires further estimates.}

\historypage{continuation}{The starting condition at deep levels}{26 December 2026}
We wanted to carry the sign from a power map to the normalized first return map at a deep level of renormalization. Its diffeomorphic part is usually nonaffine.

\sub{The change in our proposal}
We suggested connecting maps by a Beltrami deformation. We then observed that one could apply an open and closed argument to the starting condition itself. Proving uniqueness of towers in advance would then be unnecessary. We developed this point again later that day.

Codex worked through the difficulty of passing to a limit along deep returns. Strict positivity at every individual stage might approach zero. The argument therefore needs both a strict improvement from a preceding level and a way to compare the asymptotic margins along a path.

\sub{How to follow the idea through the chapters}
\dat{Chapter 37} Proposition 37.2 makes the inequalities strict after one renormalization under its stated hypotheses. The possibility of taking a predecessor is important when applying the result to a tower.

\dat{Chapter 38} Sullivan~\cite{Su} introduced complex bounds into renormalization theory. Lyubich and Yampolsky~\cite{LyY} extended them to real quadratic polynomials with essentially bounded combinatorics. At even critical orders we use the unicritical case of Smania's complex bounds for multimodal maps~\cite{SmaniaComplex} (Theorem~\ref{tr:complex}).

In Proposition~\ref{tr:path} we join a deep renormalization to a power map by varying the Beltrami coefficient in Douady and Hubbard's straightening construction~\cite{DH}. Ahlfors and Bers~\cite{AB} proved that the normalized solution depends continuously on this coefficient.

\dat{Chapter 39} Proposition 39.3 handles the even fiber. The proof then follows the minimum of the margin over the compact family of towers as the critical order varies. Theorem 39.5 gives a uniform positive margin at sufficiently deep levels.

The proof of uniqueness of the bi-infinite tower appears later, in Chapter 52. The discussion just before the bibliography explicitly points out why the sign argument can proceed without an even-order rigidity theorem.

\note{Where the estimates enter}{In December we consulted Lemma~4.1 of our paper with Cruz~\cite{CS} for the real bounds now stated in Theorem 26.2. The hybrid-class theory of Avila and Lyubich~\cite{AL} provides background. The point of continuing the starting condition was to avoid assuming uniqueness of towers in advance.}

\historypage{slopes}{Two uses of transfer operators}{Chapters 4 and 42}\index[subject]{transfer operator!derivative of renormalization}
Transfer operators enter both the \jump{energy}{contraction of the norm} and the construction of an expanding direction. Here the derivative of renormalization itself takes the form of a positive transfer operator in suitable coordinates.

\sub{One evaluation for each visit}
Consider a step of period \(q\) under the hypotheses of Proposition~\ref{sl:finite}. Let \(V\) be a variation of the diffeomorphic factor \(\phi\) with \(V(1)=0\), and \(TV\) the induced variation of the renormalized factor \(\wh\phi\). In the slope coordinate \(w=-(V/\phi')'\) of~\eqref{sl:slope}, the derivative acts by
\[
 (\A w)(t)=-\left(\frac{TV}{\wh\phi'}\right)'(t)
    =\sum_{j=0}^{q-1}w(\theta_j(t))
           +\int_b^1 \kappa(t,v)w(v)\,\dd v .
\]
When we differentiate the \jump{expansion}{term for visit \(j\)}, the derivative of its argument cancels the signed denominator. Even a reversing chart contributes one evaluation with coefficient one.

The density \(\kappa(t,v)\) in~\eqref{sl:kernel} accounts for the variation of the charts and of the scale. It is supported between the folded endpoint \(b\) and \(1\). The cutoff estimate of Theorem~\ref{cut:theorem} gives the sign needed in Lemma~\ref{sl:mass}. For each \(t\) the density is nonnegative almost everywhere in \(v\).

\sub{Preservation of mass and growth of a lower bound}
In the \jump{energy}{estimate for \(M\)}, the Markov kernel preserves the mass of a density. Here the \(q\) evaluations alone give \((\A\mathbf1)(t)\ge q\). Dividing \((\A w)(t)\) by \((\A\mathbf1)(t)\) gives a probability average of \(w\). The factor removed by this normalization is precisely what gives expansion. If \(w\ge\eta>0\), then \(\A w\ge q\eta\) by Corollary~\ref{sl:expand}.

\phantomsection\label{history:towerproof}%
\sub{26 December \quad Hyperbolicity of towers and periodic points}
I asked Codex to extend the sign argument to deep renormalizations of maps with bounded combinatorics. In trying to continue a tower as the critical order varied, Codex proposed combining observations at many levels in a single quadratic differential. The \jump{scaleloss}{symmetry estimate} would bound the number of levels at which the response to a perturbation could be large.

I asked whether this already proved hyperbolicity at a fixed critical order, even for periodic points of arbitrary period. At 14:42 I asked Codex to write out the proof independently of the continuation argument. It combined the energy estimate with real bounds, compactness and chain recurrence to obtain an exponential dichotomy without assuming an expanding direction in advance.

\note{Two distinct steps}{Theorem~\ref{lin:dynamics} gives the uniform dichotomy on marked towers. At a periodic point the spectrum of the derivative over a full period stays away from the unit circle by Proposition~\ref{lin:period}. The proof that the unstable space is one-dimensional requires Theorem~\ref{rk:one}.}

\historygroup{7}{Applications}

\historypage{properties}{The hypotheses used in the applications}{28 to 31 December 2026}
\dat{28--29 December} A large density could mask asymmetry. Removing some mass helped detect it. We proposed conformal invariance, superadditivity of the excess over area and nonexpansion. Codex gave an example with the transfer estimate at even orders in which an asymmetric differential lost nothing under symmetrization. This led us to add scalar concavity. By the 29th Lean had a proof of the dichotomy for marked towers from four properties.

\dat{30--31 December} We distinguished products of different folds from a single order. Claude used an integral over a band in place of a supremum in the reflection proof. Smooth restriction brought the list of properties from six to seven.

\sub{Reading the current table}
Chapter 6 assumes solidity and comparison with area throughout. The following selections from its table are sufficient conditions. We use the numbering of Chapter~\ref{ch:seven}.

\begingroup\small\renewcommand{\arraystretch}{1.20}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{59mm}>{\raggedright\arraybackslash}X@{}}
\toprule
\src{What is to be proved}&\src{What the proofs ask of the norm}\\
\midrule
Tower dichotomy & Properties 1--4 at one order at a time.\\
Positive transversality & 1 and strict 4 above two, or 1, 3 and weak 4, or 1, weak 4 and the indicated part of 5.\\
Translated powers and changes of affine factor & 1, 4 and 5, with uniform estimates across the orders occurring in the product.\\
Factors with holomorphic inverse & 1, 4 and 6 in the main summability and corrected pullback statements.\\
Smooth perturbations near a family of models & 1, 4 and 7 in Theorems 61.2 and 61.4.\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{Why the distinction matters}
Theorem 1.A follows the order from the given exponent to the first even integer at or above it, allowing the norm to change with the order. Its four hypotheses suffice for the norm input to Theorems A--J, with the dynamical hypotheses retained. Real bounds, control of the restrictive intervals and the sign of inverse branches have their own arguments.

On 29 December Codex gave a summability argument for \(C^7\) fields mixing even orders and real orders at least \(1{,}000\). It used the explicit fold as well as the lower bound by area. Chapter 61 requires uniform estimates for the products under consideration.

\note{Historical caution}{The table follows the 1 January reading copy. Some sufficient conditions were stronger in the December version. The source register compares the two editions.}

\historypage{applications}{From a path to universality}{26 to 29 December 2026}
\dat{26 December} At 16:57 we proposed integrating horizontal contraction along a smooth path in the topological class. Its length would enter the constant in the exponential estimate at every depth. The first plan for large orders still required showing that the stable hypersurface exhausted the class locally.

\sub{Paths of homeomorphisms}
\dat{27--28 December} For a real version of Sullivan's pullback we proposed integrating the dual norm along a path of homeomorphisms. For pure powers it sufficed to mark the postcritical orbits at the endpoints and use an estimate uniform in the moving center along the path. For univalent inverses we questioned whether the argument already assumed the desired bound on quasisymmetry. In the revision of 28 December Codex cancelled the last lift in the relative deformation. Each new path could start at the identity.

\sub{Conjugacies}
\dat{28 December} Returning to the path of unimodal maps, we asked about precritical triples. Codex developed the passage from the Zygmund estimate along this path to a comparison of adjacent intervals (Proposition 57.1). For differentiability on the postcritical set, Chapter 58 compares signed scales at zero and secants after a return on lateral intervals.

The global statements in Theorems H and I concern infinitely renormalizable maps of the same real order at least four, with normalized \(C^3\) factors and the same bounded combinatorics. They require that all periodic orbits of both maps repel, including the fixed endpoint. The assertion about deep levels in H has a weaker hypothesis at the initial level.

\sub{A transverse family}
\dat{28 December} We then asked about the scaling of parameter differences. Codex analyzed the corresponding crossings of a rescaled family. On 29 December we singled out a further point. Applying the result to the pure power family requires proving its transversality. This became Theorem 60.4.

Theorem J concerns a transverse family at an infinitely renormalizable period-doubling parameter. Its smoothness and repulsion assumptions appear on page~\pageref{th:cascade}. Proposition 59.12 compares the superattracting and doubling parameters.

\note{The two uses of hyperbolicity}{The path argument turns infinitesimal estimates into a comparison of maps at finite distance. The transverse family also requires the expanding direction of Chapter 44.}

\historypage{continuity}{Regularity of continuous solutions}{31 December 2026 to 1 January 2027}
We returned to the request of May for a uniform Zygmund bound on a continuous solution of the twisted cohomological equation. In May the example was a tent map with periodic critical point. We now asked Claude to use the centered pullback estimates of the book.

\sub{The one direction left over}
Consider the family \(x\mapsto |x|^\ell+c\), where \(\ell\) is the critical order and \(c\) the critical value. Varying \(c\) adds the constant perturbation one. This is precisely the direction that had led to the entropy question in October.

The December note~\cite{ContinuousNote} treats real orders at least four on a compact forward invariant interval containing the critical point in its interior, with every periodic point hyperbolic and repelling. For a \(C^7\) variation of the diffeomorphic part, the centered construction first removes a scalar multiple of the constant perturbation. The remaining equation has a Zygmund solution with a uniform bound.

If the equation for the constant perturbation has no continuous solution, any variation admitting a continuous solution must have had zero coefficient in that direction. This gives the desired estimate. If a continuous solution for the constant perturbation exists, the regularity question reduces to that one field. The distinction matters even when the continuous solution is unique.

\sub{The role of restrictive intervals}
The later revisions study the subspace of variations for which the equation has a Zygmund solution. The centered construction gives this subspace codimension at most one. At an infinitely renormalizable map we can test the remaining direction on successive restrictive intervals.

The note also treats Hölder solutions and smooth diffeomorphic parts with bounded combinatorics.

\note{Two regularity questions}{To obtain codimension one it suffices to rule out a Zygmund solution for the constant perturbation. To deduce the uniform estimate for every continuous solution by the argument above, we need to rule out a continuous solution for that perturbation.}

\historypage{newyear}{Further applications of the norm}{31 December 2026 to 1 January 2027}
We record two further questions we put to Claude on 31 December, the day we returned to continuous solutions. Each led to a separate working note.

\sub{Contraction of the real Thurston map}
\dat{13:17} We asked whether the real Thurston map contracts for prescribed finite combinatorics. For periodic or preperiodic data with at least three marked points, the note gives a contraction factor on each bounded set of configurations and a unique fixed point. At orders at least four it uses \(M\). At order two ordinary area suffices. The factor may depend on the bounded set. Chapter~23 develops this application.

\sub{A formula on the line}
\dat{22:44} We asked how much of \(M\) could be read from real integrals. When a primitive of the square root of the differential maps the upper half-plane onto a simple rectilinear polygon, these integrals give the side lengths. The norm is then the area enclosed.

\note{The date of the last note}{The note on polygons was finished after midnight. Its date is 1 January. The question belongs to the preceding evening.}

\historygroup{8}{Sources and attribution}

\historypage{readings}{The papers we discussed}{September to December 2026}
Some papers supplied a step of the proof. Others helped us formulate a question or understand why an approach failed. We use the numbering of this book. The January reading copy is the edition of 1 January 2027, before this appendix was added.

\sub{From regularity to renormalization}
\dat{9 September} We discussed Przytycki and Rohde's \emph{Rigidity of holomorphic Collet--Eckmann repellers}~\cite{PrzytyckiRohde}. Codex examined how they dealt with the lack of uniform expansion.

\dat{16 September} We discussed Theorem 3 in Tsujii's paper on the quadratic family~\cite{Ts}. The cancellation at the critical value led us to the real transpose at nonintegral orders.

\dat{20 September} In our search for an area estimate we discussed Armitage and Gardiner's results on harmonic and superharmonic approximation in strips~\cite{ArmitageGardiner}. A later note records the comparison.

\dat{4 December} We supplied the papers listed in the \jump{coneorigin}{account of the real argument}. Reading Campanino and Epstein~\cite{CampaninoEpstein} and Eckmann and Epstein~\cite{EckmannEpstein} changed the attribution of the cone used for period doubling.

\dat{20 December} We discussed the construction of an expanding direction by Jiang, Morita and Sullivan~\cite{JMS}. We proposed using convexity from the entropy proof to treat more general returns.

\sub{What a literature search establishes}
Codex consulted Avila, Lyubich and de Melo\ia{Avila, A.}\ia{Lyubich, M.}\ia{de Melo, W.} on 16 September and located Micchelli, Morales and Pontil\ia{Micchelli, C. A.}\ia{Morales, J. M.}\ia{Pontil, M.} on 22 December. The latter paper directly informed its proposal. We then asked Claude for a second search on 23 December. That comparison placed the formula alongside subquadratic norms and Hellinger integrals.

\note{Two comparisons}{On 24 September we discussed Blackwell's comparison of experiments~\cite{Blackwell}. On 8 October we used the work of Choné, Gozlan and Kramarz~\cite{CGK} on weak optimal transport. These dates leave open when we first read the papers.}

\historypage{credit}{The precedents for the two arguments}{Bibliography}
Two references stand out. Each occurs in an exchange where the next mathematical proposal is explicit. Neither appeared in the bibliography of the January reading copy. We reproduce the two passages proposed at the time.

\sub{1\quad The expanding direction}
\textbf{Y. Jiang, T. Morita and D. Sullivan.}
\href{https://arxiv.org/abs/math/9201281}{\emph{Expanding direction of the period doubling operator}}.
Communications in Mathematical Physics \textbf{144} (1992), 509--520~\cite{JMS}.

\dat{Chapter~\ref{ch:slopes}, page~\pageref{sl:slope}} “For period doubling, Jiang, Morita and Sullivan\ia{Jiang, Y.}\ia{Morita, T.}\ia{Sullivan, D. P.} used an invariant cone to find an expanding direction. To treat other combinatorics we shall use the sign estimates for inverse branches to control both the return and the change of scale.”

We had studied the period-doubling argument with Claude on 4 December. On the 20th we proposed adding the sign estimates from entropy. We returned to this combination on the 25th. The earlier cone arguments are credited in the \jump{coneorigin}{entry for 4 December}.

\sub{2\quad The formula for the norm}
\textbf{C. A. Micchelli, J. M. Morales and M. Pontil.}
\href{https://arxiv.org/abs/1010.0556}{\emph{Regularizers for structured sparsity}}.
Advances in Computational Mathematics \textbf{38} (2013), 455--489~\cite{MMP}.

\dat{Chapter~\ref{ch:conformal}, page~\pageref{formulaM}} “A finite-dimensional version of this variational formula occurs in the work of Micchelli, Morales and Pontil\ia{Micchelli, C. A.}\ia{Morales, J. M.}\ia{Pontil, M.} on structured sparsity. Here the choice of a cone of densities has to accommodate both conformal changes of coordinates and the transfer operator.”

Codex found this reference after we asked about related norms. The exchange explicitly relates it to the simplification on 22 December. The paper gives an algebraic precedent for the formula.

\sub{3\quad A reference for the reader}
In September and December we consulted \emph{Universal Teichmüller Space} by Gardiner and Harvey~\cite[pp.~23--24]{GH} for the dual description. We cite it near Theorem~\ref{p:zygdual}, alongside Gardiner and Sullivan~\cite{gardinersullivan} and Reimann~\cite{reimann}. The book proves its own estimates with explicit constants.

\note{Where the references enter}{The first two papers suggested specific steps. The third provides background. The full history makes this distinction throughout its source register.}

\historypage{decisions}{The search for a norm}{September and October 2026}
The dates distinguish the proposal of an estimate from the argument that eventually gave it.
\begingroup
\small\linespread{1.04}\selectfont
\newcommand{\stepdate}[2]{\jump{#1}{\textbf{#2}}}
\newcommand{\stepchart}[1]{%
 \setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.10}
 \begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{22mm}>{\raggedright\arraybackslash}p{54mm}>{\raggedright\arraybackslash}X@{}}
 \toprule\src{Date}&\src{Our proposal}&\src{What the response contributed}\\\midrule
 #1\bottomrule
 \end{tabularx}\par}
\sub{From area to a norm}
\stepchart{
\stepdate{origins}{16 Sept}&Vary the order in Tsujii's\ia{Tsujii, M.} quadratic argument.&Codex derived the transpose and found a numerical increase below order two.\\[4pt]
\stepdate{dualtrace}{17 Sept}&Seek an equivalent norm and explain the pairing at the poles.&Codex examined logarithmic profiles. Claude described the possible traces.\\[4pt]
\stepdate{dirichlet}{21 Sept}&Write the two even-order proofs side by side.&Codex compared inverse branches of the polynomial with vertical folds of harmonic extensions.\\[4pt]
\stepdate{kernels}{25--26 Sept}&Transport all residues at fixed poles.&Claude and Codex tested a single matrix on a basis.\\[4pt]
\stepdate{striptests}{26 Sept}&Allow complex heights.&Claude obtained log-subharmonicity. The real derivative still lacked a sign.\\[4pt]
\stepdate{gibbs}{26 Sept}&Test the maximum-entropy kernel.&Claude compared the constraints for one test and for the whole family.\\[4pt]
\stepdate{directions}{9 Oct}&Use symmetry and separate the sign from the equations.&Claude studied convex order on a sphere. Codex gave an exact correction with signed weights.\\[4pt]
\stepdate{directions}{10--11 Oct}&Try isoradial graphs, then the Gauss map and Gauss--Bonnet.&Claude tested a rhombic mesh and formulated mixed-volume inequalities.\\[4pt]
\stepdate{allpoles}{11 Oct}&Pass from three poles to four and then to any finite number.&Codex wrote the construction. Claude checked it and found the obstruction on vertical lines.\\[4pt]
\stepdate{exchange}{12 Oct}&Allow complex weights with an independent bound.&Claude flagged a circular argument. The shared discussion tested restricted cases.\\[4pt]
\stepdate{spectral}{15 Oct}&Estimate the spectral radius.&Codex found that the essential spectral radius on the Besov subspace is one. Claude related the finite problem to transversality.\\}
\note{What the check covered}{Codex added the argument for a \jump{fixedcenter}{fixed center} to the same note after we sent the construction to Claude. The check covered the kernel alone.}

\historypage{decemberchoices}{Sign estimates and the expanding direction}{October and December 2026}
On 28 October the proposed continuation concerned a critical relation. In December we would continue an inequality for inverse branches along a path. The two arguments required different information.

\sub{From the critical orbit to the sign estimates}
\stepchart{
\stepdate{finiteorbits}{28 Oct}&Treat entropy at order \(5/2\).&Claude reduced continuation from order two to nonvanishing at every intermediate order.\\[5pt]
\stepdate{coneorigin}{4 Dec}&Seek a real argument starting from Martens. Try arbitrary combinatorics.&Claude wrote the doubling and tripling argument and gave a criterion for other types.\\[5pt]
\stepdate{signs}{4 Dec}&Use cross-ratios for the partial sums.&Claude tested 363 types of tent maps. The general sign was still missing.\\[5pt]
\stepdate{overnight}{15 Dec}&Return to cross-ratios in the entropy problem.&Codex used distortion to control repetitions of a common prefix.\\}
\sub{Following the density}
\stepchart{
\stepdate{density}{19 Dec}&Track the mass at a point and ask about escape.&Codex separated angular redistribution and radial motion for a preliminary fold.\\[5pt]
\stepdate{norm}{21 Dec}&Follow one pair without minimizing.&Codex isolated the estimates needed for summability.\\[5pt]
\stepdate{norm}{22--23 Dec}&Seek a precedent and simplify the energy.&Codex found Micchelli, Morales and Pontil~\cite{MMP} and dropped the derivative. Claude compared related norms the next day.\\}

\sub{From signed sums to expansion}
\stepchart{
\stepdate{expansion}{20 Dec}&Combine Jiang, Morita and Sullivan~\cite{JMS} with the entropy estimates.&Codex followed a transverse variation in the input coordinate of the factor.\\[5pt]
\stepdate{deep}{25 Dec}&Extend the sign theorem to deep levels to obtain a cone.&Claude explained why both kinds of crossing lower the cutoff sum. The sign at deep levels still required proof.\\[5pt]
\stepdate{continuation}{26 Dec}&Continue the starting condition itself before proving uniqueness.&Codex studied the limiting margins. Strict improvement and compactness were needed for uniformity.\\}
\endgroup
\note{What changed on 20 December}{We proposed using the entropy estimates to extend Claude's argument of 4 December to more general returns.}

\historypage{roles}{How we worked with the models}{Contributions}\index[subject]{research history!use of language models}
\sub{Our questions and proposals}
Starting from our work on regularity and Tsujii's\ia{Tsujii, M.} quadratic argument, we asked for an equivalent norm. We proposed a complex height, simultaneous transport at fixed poles and a bound on the spectral radius. The \jump{decisions}{first table} traces these proposals.

In December we suggested using Martens' construction and cross-ratios, then combining the entropy estimates with the expanding direction. On the 26th we proposed continuing the starting condition and integrating horizontal contraction along a path in a class. On the 28th we returned to parameter scaling. The \jump{decemberchoices}{second table} gives the dates.

\sub{ChatGPT}
ChatGPT distinguished a free choice of complex weights from a construction with an independent bound. It tested the two-pole case, checked Claude's geometric normalization and reran both interval programs.

\sub{Codex}
Codex wrote the first tent-map note, derived the real transpose and compared the two proofs at even orders. On 11 October it constructed the common kernel and proposed the \jump{fixedcenter}{fixed-center seminorm}. On the 26th it derived the weighted formula for the horizontal functional. In December it proposed the parity criterion. On 19 December it introduced the two families of generators and proposed taking the infimum over their cone to define \jump{earlynorm}{\(N\)}. It developed the interval calculation and, after finding related work on structured sparsity, proposed dropping the derivative to obtain \jump{norm}{\(M\)}.

Parallel Codex sessions produced analytic and interval proofs for entropy. Codex also worked on the reflection estimate in Lean and the phase and parameter comparisons.

\sub{Claude}
Claude wrote the quasiconformal reformulation and the statement of Conjecture~1. It studied the Kobayashi metric, Gibbs kernels and convex order, checked the common kernel and found the obstruction on vertical lines. It also worked on the spectral reduction and continuation in the critical order.

Claude wrote the folding note of 25 September, the real expansion argument of 4 December and the semigroup calculation of 20 December. It reviewed the entropy argument, compared the norm with related formulas, gave hand estimates and determined the direction of the jumps at a cutoff. It reorganized the seven properties, revised the dichotomy proof and linked the book to Lean.

\note{Reading the record}{The cross-check of 2 January identifies Claude Opus~5 on 16 September and Opus~5.5 in September and October, alongside Fable~5.1 and Fable~5.2. We also used Opus~5.6 later.}

\historygroup{9}{Chronology}

\historypage{timeline}{The first investigations}{May to November 2026}
\begingroup\linespread{1.04}\selectfont\setlength{\parskip}{4.5pt}
\event{beginnings}{25 May}{Regularity}{The first question.}{We discussed four earlier papers and a question about tent maps. That evening Codex drafted a proof.}
\event{regularity}{18--21 July}{Tent maps}{Uniformity in the period.}{We asked for real estimates. Codex examined a proposed argument for period doubling and identified a gap.}
\event{liftincrements}{6--16 Sept.}{Regularity}{Subtracting two lifts.}{The difference vanished on the postcritical set. A branchwise version entered the log-Lipschitz estimate.}
\event{regularity}{12--13 Sept.}{Tent maps}{Cancellation.}{A tent map with combinatorics studied by Pérez\ia{Perez, R. A.@P\'erez, R. A.} gave a necessary test on 12 September.}
\event{origins}{16 Sept.}{Ch.\ 3 and A}{From Tsujii to real orders.}{At our request\ia{Tsujii, M.}, Codex derived the transpose and found an increase in area below order two.}

\event{dualtrace}{17 Sept.}{Traces}{The dual question.}{Codex studied first variations. Claude described the traces of quasiconformal fields at the poles.}
\event{dirichlet}{19--21 Sept.}{Strips}{The Dirichlet problem.}{At even orders a vertical fold controls the integral of the gradient.}
\event{striptests}{22--26 Sept.}{Heights}{Conjecture~1.}{We compared \jump{cotangent}{cotangent norms on punctured spheres} and proposed complex heights.}
\event{kernels}{24--27 Sept.}{Kernels}{One rule for all residues.}{Claude and Codex tested common kernels at fixed poles.}
\event{gibbs}{8--10 Oct.}{Transport}{Selecting a kernel.}{Claude tested entropy maximization. Codex examined an extra marginal.}
\event{directions}{9--11 Oct.}{Geometry}{Directions and weights.}{We proposed using symmetry, isoradial graphs and the Gauss map. Claude related the problem to mixed volumes.}

\event{allpoles}{11 Oct.}{Cylinders}{Any number of poles.}{Codex constructed the kernel. Claude checked it and found a vertical obstruction.}
\event{fixedcenter}{11 Oct.}{Norms}{A fixed center.}{Codex then added the argument with four-point tests.}
\event{exchange}{11--14 Oct.}{Kernels and signs}{Independent checks.}{ChatGPT and Claude tested complex weights. We also asked about cancellation on the critical orbit.}
\event{spectral}{15 Oct.}{Spectrum}{A weaker bound.}{We asked about the spectral radius. Claude related it to transversality.}
\event{finitechecks}{18 Oct.}{Lower bounds}{Sums of squares.}{A bound obtained at periods seven and eight failed at a center of period twelve.}

\event{horizontal}{21--28 Oct.}{Codex}{Horizontal directions.}{On the 26th Codex wrote the weighted formula for the Feigenbaum functional.}
\event{finiteorbits}{28 Oct.}{Entropy}{Continuation in the order.}{Claude isolated a nonvanishing condition for the critical relation.}
\event{regularity}{16--19 Nov.}{Regularity}{Other recurrence patterns.}{On the 16th we studied continuation under slow recurrence. On the 18th Codex shortened part of Shen's\ia{Shen, W.} argument on decay of geometry. On the 19th it used cancellation in cross-ratio distortion for circle diffeomorphisms.}
\endgroup
\note{How to read the dates}{Each heading links to the corresponding discussion. A request, a written argument and its first appearance in the revision history can have three different dates. We use the date of the exchange when it survives. Times are local, three hours behind UTC. The \jump{winter}{timeline continues in December}.}

\historypage{winter}{The proofs and their applications}{December 2026 to January 2027}
\begingroup\linespread{1.04}\selectfont\setlength{\parskip}{5pt}

\event{coneorigin}{3--4 Dec.}{Expansion}{A real argument.}{Claude wrote the argument for doubling and tripling. We suggested cross-ratios for more general returns.}

\event{finitechecks}{9--14 Dec.}{Entropy}{From finite tests to blocks.}{At order \(3/2\) the check reached period 28. A draft grouped consecutive terms of the same sign.}
\event{december}{13--14 Dec.}{Theorem A.1}{The parity criterion.}{Codex proposed the criterion for ordinary area. A test with 512 poles illustrated why a search by ratios could miss an increase.}
\event{entropy}{15--16 Dec.}{Entropy}{A proof for all periods.}{We returned to cross-ratios and proposed a transfer operator involving nonlinearity.}
\event{overnight}{15--16 Dec.}{Two proofs}{Analytic and numerical estimates.}{We compared the two overnight arguments and asked Claude to examine the analytic proof.}

\event{earlynorm}{19--22 Dec.}{Earlier norm}{From a pair to a norm.}{At order \(5/2\) Codex introduced the \jump{matrixchoice}{matrix}, then the \jump{densitycone}{infimum over densities}. We suggested using the \jump{allordersN}{semigroup} to reach all orders above two and assessed the \jump{normcheck}{cost of verification in Lean}.}

\event{signs}{20 Dec.}{Chs.\ 41--42}{Expansion.}{We discussed the argument of Jiang, Morita and Sullivan\ia{Jiang, Y.}\ia{Morita, T.}\ia{Sullivan, D. P.} in light of the entropy proof. Codex studied the factor.}
\event{firstcontraction}{20--22 Dec.}{Contraction}{The Feigenbaum class.}{From \jump{successivelosses}{losses at successive iterates} we passed to \jump{scaleloss}{many scales of one differential}. We first used \(N\), then tried \(M\) on the 22nd.}
\event{norm}{22 Dec.}{Chs.\ 2 and 4}{A simpler norm.}{Asked for related formulas, Codex found Micchelli, Morales and Pontil\ia{Micchelli, C. A.}\ia{Morales, J. M.}\ia{Pontil, M.} and proposed dropping the derivative term.}
\event{variation}{23--24 Dec.}{Formalization}{A self-contained account.}{Claude assembled the argument for Lean and assessed the cost of verifying it.}

\event{failed}{23--24 Dec.}{Ch.\ 4}{A failed certificate.}{Claude withdrew the margin after tests on fresh densities. Separate hand estimates worked at large orders.}
\event{deep}{25 Dec.}{Chs.\ 37--42}{Deep returns.}{We suggested extending the entropy theorem. Claude determined the direction of the jumps at a cutoff.}
\event{continuation}{26 Dec.}{Chs.\ 37--42}{Continuation.}{We proposed following the starting inequalities along a path. Codex examined the limiting margins.}
\event{towerproof}{26 Dec.}{Chs.\ 29--32}{Hyperbolicity at fixed order.}{Codex proposed testing many levels at once. We asked for a separate proof for towers and periodic points.}

\event{applications}{26--29 Dec.}{Chs.\ 57--60}{Universality.}{On the 26th we proposed integrating contraction along a path. On the 28th we returned to conjugacies and parameter scaling.}
\event{onecut}{28--29 Dec.}{Ch.\ 4}{Contraction from order four.}{Hand estimates at large orders and a separate single-cut argument led to different proofs. The book incorporated the latter.}
\event{properties}{30--31 Dec.}{Chs.\ 1 and 6}{The hypotheses.}{Codex examined the assumptions at our request. Claude reorganized the proofs around the seven properties.}
\event{continuity}{31 Dec.--1 Jan.}{Regularity}{Back to May.}{Claude separated the constant perturbation from the Zygmund part.}
\event{newyear}{31 Dec.--1 Jan.}{Applications}{Two questions.}{We asked about contraction of the real Thurston map and a formula for the norm in the case of polygons.}
\event{january}{1 Jan. 2027}{\S4.24 and A}{Returning to the geometry.}{We requested pictures of mass transfer and localized tests for the parity theorem.}
\endgroup
\vfill
{\footnotesize\sffamily\color{slate}
The headings link to the mathematical discussions. Return to the \jump{account}{overview} or the \jump{timeline}{first part of the chronology}.\par}
\clearpage
\endgroup
\bookmarksetup{depth=1}


\backmatter
\chapter*{A guide to the sources}\label{guide:sources}\index[subject]{guide to the sources}
\markboth{A guide to the sources}{}
\addcontentsline{toc}{chapter}{A guide to the sources}
\stab{
\isym{B}{B}\isym{ell}{\ell}\isym{I}{I}\isym{J}{J}\isym{phi}{\phi}\isym{R}{R}\isym{D}{\mathcal D}%
$B,\ \ell$&The bound on the periods of the successive renormalizations and the critical order.\\
$I,\ J,\ \phi$&The phase interval, the interval of the diffeomorphic part and the increasing diffeomorphic part.\\
$R,\ \mathcal D$&The first return in normalized coordinates and the minimum of the three margins.\\
}
Which results would we still have to supply if we had a
machine proof of the complex bounds theorem? Let us follow
the dependencies in the order in which they arise for a
single real map. Each result number below takes us to the
place where its hypotheses are needed. The bibliographical
numbers take us to the editions used in the text.

\section*{The real map and the linear estimates}
\gtab{Source and location}{What we use}{
Singer \cite{Singer}, Misiurewicz \cite{Mis}, Ma\~n\'e \cite{Mane} and
de Melo and van Strien \cite[Chapter~III]{dMvS}. See Lemma~\ref{real:singer} and Proposition~\ref{real:pr:expansion}.&
We give the basin argument and the finite segment estimate. In the latter the final image can leave the compact set on which we control the inputs.\\[4pt]
Cruz and Smania \cite[Definition~2.1, Lemma~4.1 and Remark~4.2]{CS}.
See Theorem~\ref{real:bounds}.&
We use the real bounds for the children and the positive gaps. The lower ratio must work for the chosen $B$ and compact interval of orders. Entry can depend on the map.\\[4pt]
Gronwall \cite{gronwall}, Bieberbach \cite{bieberbach} and Duren \cite{duren}. See Lemma~\ref{coef}.&
We give the coefficient estimate after normalizing a univalent function at the origin. We use it after changes of disk coordinate.\\[4pt]
Gardiner and Sullivan \cite[Section~8]{gardinersullivan} and Reimann \cite{reimann}. See Theorem~\ref{p:zygdual}.&
Extension of a real vector field motivates the estimate. We prove both inequalities with the constants used for the pullbacks.\\[4pt]
Rudin \cite[Chapter~9]{rudin}. See Section~\ref{s:transfersec} and Lemma~\ref{s:traces}.&
Fourier inversion, uniqueness and Plancherel apply to functions on a line. To obtain such functions we first pass from the area integral to horizontal traces.\\}

The real bounds and the estimates on strips do different
jobs. The former give room around the intervals in a
renormalization of long period. The latter control the cost of observing many
branches at once. The restriction $\ell\ge4$ enters in the verification of
\eqref{an:hyp} for $M$. It is absent from the real-bounds statement.
The earlier argument using only small angles remains available in
Theorem~\ref{s:smallangle}.

\clearpage
\section*{The sign and the two complex analysis problems}
\stab{
\isym{d}{d}\isym{F}{F}\isym{mu}{\mu}\isym{t}{t}%
$d,\ F$&The even order $2\lceil\ell/2\rceil$ and a single deep renormalization at that order.\\
$\mu,\ t$&The Beltrami coefficient constructed for the extension of $F$ and the parameter of the path $t\mu$.\\
}
An ordinary Riemann map puts one proper restriction in disk
coordinates. A solution of the Beltrami equation changes a
complex structure on the sphere. We need both operations.
Only the second one varies the map along the straightening path.

\gtab{Source and location}{What we use}{
Smania \cite[Theorems~5.1 and 5.2]{ERP}. See Proposition~\ref{sg:affinecase} and Theorem~\ref{sg:th:sign}, and the chapter on signed branches in the guide \cite{LeanGuide}.&
A linear change of units identifies the affine example with the translated power. The variable diffeomorphic part contributes extra weights. The chapter of \cite{LeanGuide} on the starting condition in a full renormalization explains how the verified induction retains these weights.\\[4pt]
Smania \cite[Theorem~1 and Definition~5.2]{SmaniaComplex} and the formal statements in \cite{CBLean}. See Theorem~\ref{tr:complex}, and the chapter on the complex bounds interface in \cite{LeanGuide}.&
We need one deep proper restriction with a single critical fiber. The Lean construction also supplies analytic boundaries and uniform inverse estimates for the given tower. Definition~5.2 here concerns critical blocks.\\[4pt]
Beffara \cite{RMTLean} and the Mathlib community \cite{mathlib}. See the chapter of \cite{LeanGuide} on Riemann coordinates.&
We provide the primitive on a simply connected plane domain, then construct a normalized Riemann map and the holomorphic roots used in lifting restrictions.\\[4pt]
Douady and Hubbard \cite{DH} and Pommerenke \cite[Chapter~1]{Pom}. See Lemmas~\ref{tr:surgery} and~\ref{tr:invariant}.&
We use analytic boundary coordinates and give the symmetric extension and pullback construction. The cyclic symmetry ensures that we retain an analytic diffeomorphic part on $J$.\\[4pt]
Ahlfors and Bers \cite{AB}, Ahlfors \cite{AhlforsQC} and Lehto and Virtanen \cite{LV}. See Theorem~\ref{tr:mrmt} and Lemma~\ref{tr:uniformqc}.&
We use normalized solutions in the formalization of Li and Luo \cite{MRMTLean}, the composition rule and compactness of the closure of the normalized charts. The same estimate on a transition applies after every signed change of scale.\\}

\section*{Why the earlier comparison theorems appear}
The discussion of Sullivan\ia{Sullivan, D. P.}, McMullen\ia{McMullen, C. T.}, Lyubich\ia{Lyubich, M.}, de Melo and
Pinto\ia{de Melo, W.}\ia{Pinto, A. A.}, Smania\ia{Smania, D.}, Avila\ia{Avila, A.} and Lyubich, and Gorbovickis and
Yampolsky\ia{Gorbovickis, I.}\ia{Yampolsky, M.} in Chapter~\ref{ch:return} and in
\hyperref[ch:background]{the historical chapter} places the
comparison in its historical setting. At $d$ we use only one straightening
at a time. The polynomial reached from $F$ supplies a sign.
Proposition~\ref{tr:strict} and the existence of predecessors
exclude zero as the minimum on a limiting family. This is the
reason we can proceed without an even-order rigidity theorem.


\indexprologue{Each page number leads to a table that explains the symbol.
The first table appears in bold. Greek letters are listed by name.
Different chapters may use the same letter for different quantities.}
\printindex[symbols]
\indexprologue{The page numbers refer to citations and to passages
that credit an author by name.}
\begingroup
\linespread{1.00}\selectfont
\printindex[authors]
\endgroup
\indexprologue{Bold page numbers indicate definitions. Under \emph{main theorems},
the first page gives the statement and the second the proof.}
\printindex[subject]
\end{document}